\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,longtable,mathrsfs,xcolor,enumitem,aliascnt}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[nameinlink,capitalise]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}\crefname{#1}{#2}{#2s}}
\sharedthm{proposition}{Proposition}
\sharedthm{lemma}{Lemma}
\sharedthm{corollary}{Corollary}
\crefname{corollary}{Corollary}{Corollaries}
\sharedthm{statement}{Statement}
\theoremstyle{definition}
\sharedthm{definition}{Definition}
\sharedthm{remark}{Remark}
\numberwithin{equation}{section}
\setlist{itemsep=2pt,topsep=3pt}
\newcommand{\n}[1]{\lVert#1\rVert}
\newcommand{\jb}[1]{\langle#1\rangle}
\newcommand{\pa}{\partial}
\newcommand{\la}{\lesssim}
\newcommand{\lam}{\lambda}
\newcommand{\eps}{\varepsilon}
\newcommand{\kp}{\kappa}
\newcommand{\vs}{\varsigma}
\newcommand{\si}{\sigma}
\newcommand{\al}{\alpha}
\newcommand{\be}{\beta}
\newcommand{\av}{P_0}
\newcommand{\pn}{P_{\neq}}
\newcommand{\e}{\mathrm e}
\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\Dt}{\mathcal D}
\newcommand{\J}{\mathsf J}
\newcommand{\hh}{\mathsf h}
\newcommand{\fl}{\flat}
\newcommand{\up}{\mathsf u}
\newcommand{\g}{\mathsf g}
\newcommand{\bb}{\mathsf b}
\newcommand{\ba}{\mathbf a}
\newcommand{\ellnu}{\ell_\nu}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\DD}{\mathbb D}
\newcommand{\OO}{\mathcal O}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CMWZ}{\cite{CMWZ}}
\newcommand{\pP}[1]{\cite[#1]{CMWZ}}
\newcommand{\status}[1]{\par\smallskip\noindent\fbox{\parbox{0.97\textwidth}{\small #1}}\par\smallskip}
\newcommand{\printpart}[1]{\ifcsname pl@#1\endcsname\csname pl@#1\endcsname\else#1\fi}
\expandafter\def\csname pl@Kp\endcsname{K$'$}
\newcommand{\sref}[2]{[\hyperlink{part:#1}{Part~\printpart{#1}\if\relax\detokenize{#2}\relax\else, #2\fi}]}
\newcommand{\prt}[1]{\hyperlink{part:#1}{Part~\printpart{#1}}}
\newcommand{\mref}[2]{#1~\ref{#2} of the main text}
\newcommand{\mreq}[1]{\eqref{#1} of the main text}
\newcommand{\Ucore}{U_{\mathrm{core}}}
\newcommand{\lm}{\mathsf l}

\newcommand{\numLateRuns}{351}

\newcommand{\numLateMinima}{25\,898\,467}

\newcommand{\numUnitRuns}{8}

\newcommand{\numMargRuns}{424}

\newcommand{\numMargMinima}{25\,167\,638}

\newcommand{\numAllRuns}{3\,146}
\newcommand{\numAllRows}{51\,875}
\newcommand{\numAllMinima}{220\,044\,077}
\newcommand{\numAllFace}{85\,538\,556}
\newcommand{\numAllOne}{219\,597\,939}
\newcommand{\numAllTwo}{129\,008}
\newcommand{\numAllMore}{304\,326}
\newcommand{\numAllAlt}{12\,804}

\newcommand{\numUnitZeroClosing}{177\,087}
\newcommand{\numUnitZeroCoeff}{23\,576}
\newcommand{\numUnitZeroFeedback}{24\,399}
\newcommand{\numUnitZeroSecond}{39\,801}

\newcommand{\numSecRuns}{199}
\newcommand{\numSecLp}{274\,331}

}
\title[Zero axial mean perturbations of pipe Poiseuille flow]{Pipe Poiseuille flow under perturbations\\ with zero axial mean: the stability exponent $\frac23$}
\thanks{Candidate proof. The results are conditional, see \cref{thm:main,thm:lower}. This version has not been reviewed by a person who is independent of its preparation.}
\author{Runguo Li}
\address{University of Illinois Urbana-Champaign}
\date{Draft of 3 January 2027}
\newcommand{\partid}{}
\makeatletter
\newcommand{\suppart}[3]{\clearpage\gdef\partid{#1}\gdef\partlet{#2}\setcounter{equation}{0}%
 \phantomsection\hypertarget{part:#1}{}\addcontentsline{toc}{section}{\texorpdfstring{\protect\textbf{Part #2. #3}}{Part \@secondoftwo{}{#1}. #3}}%
 \markboth{PART #2}{PART #2}%
 {\centering\Large\bfseries Part #2\\[3pt]\large #3\par}\bigskip}
\newcommand{\psec}[3]{\par\medskip\phantomsection\hypertarget{sec:#1:#2}{}\addcontentsline{toc}{subsection}{\texorpdfstring{\protect\quad #2. #3}{#2. #3}}%
 {\bfseries #2. #3}\par\nobreak}
\makeatother
\begin{document}
\begin{abstract}
We consider the flow in a circular pipe of fixed axial period that is driven by a prescribed pressure gradient, with no slip at the wall, at small viscosity $\nu$. Chen, Masmoudi, Wei and Zhang proved that $H^2$ perturbations of the parabolic profile of size $c\nu$ stay small for all times, and that the exponent $1$ is sharp if the perturbation may have a nonzero average along the pipe. We study perturbations whose axial average vanishes. For every $\be>\frac23$ we show that all solenoidal no-slip perturbations $\hh$ with zero axial mean and $\n{\hh}_{H^2}\le c\,\nu^\be$ generate global strong solutions, that the axial mean departs from the parabolic profile by at most $C\nu^{-4/3-(\be-2/3)}\n\hh_{H^2}^2$ in $L^2$, and that the fluctuation stays of size $C\n\hh_{H^2}$. For $\be<\frac23$ uniform stability fails in the class of zero axial mean. So the exponent for this class is $\frac23$. No condition is imposed on the support or the frequencies of the perturbation; in particular it may reach the axis and the wall.

This is a candidate proof. The upper bound is conditional on the estimates of Chen, Masmoudi, Wei and Zhang, a recent preprint, and on a finite family of explicit inequalities that is specified in \cref{sec:counts}. The lower bound is conditional on a part of the same estimates and does not use the computation. We use the linear estimates in norms that are weaker by almost one angular derivative. The quadratic interaction is resolved by an explicit field, and the neighbourhood of the axis is treated by a self-similar family of rings. The estimates of the products then reduce to inequalities between piecewise linear functions of the exponents. They are checked by computer, with a rational certificate for each of them that is verified in exact arithmetic. The certificates do not show that the functions in the programs are those of the text. This question, the coverage of the cases and the parts that were checked in only one way are discussed in \cref{sec:verification}. The endpoint $\be=\frac23$ is left open.
\end{abstract}

\maketitle
\tableofcontents
\section{Introduction}

\status{\textbf{Status of this draft.} The upper bound (\cref{thm:main}) is a \emph{candidate} proof. It is conditional on the estimates of \CMWZ, a recent preprint that is not yet refereed, and it contains a computer-assisted part. The text and the programs were written with AI assistants (Claude and GPT), see the declaration at the end. Different sessions of these systems have checked the arguments several times and found gaps, which were repaired. No person has checked the proof completely. \Cref{sec:verification} says what has been checked, and how.}

\subsection{The problem}
Let $\DD$ be the unit disk, $\OO=\DD\times\R/(L_z\Z)$ with a fixed period $L_z$, and consider
\begin{equation}\label{NS}
 \pa_tu+u\cdot\nabla u-\nu\Delta u+\nabla p=4\nu e_3,\qquad \Div u=0,\qquad u|_{\pa\DD}=0 .
\end{equation}
The pressure gradient is prescribed, and $\nu$ is the inverse Reynolds number. The parabolic profile $We_3$, $W(r)=1-r^2$, is a steady solution. It is linearly stable for all small $\nu$ \cite{CWZlinear}, but in experiments the flow becomes turbulent if the disturbance is large enough, and the critical amplitude decreases as the Reynolds number grows \cite{HJM,PM}. Trefethen, Trefethen, Reddy and Driscoll \cite{TTRD} proposed to study the smallest amplitude that leads to transition as a power of $\nu$, and Bedrossian, Germain and Masmoudi \cite{BGM17} gave the question a mathematical form. For the plane Couette flow the exponent in Sobolev spaces is $1$ \cite{WZ,CWZcouette}. For the plane Poiseuille flow in a channel the size $c\nu^{7/4}$ in $H^4$ is sufficient \cite{CDLZ}.

For the pipe, Chen, Masmoudi, Wei and Zhang \CMWZ\ proved that every solenoidal no-slip perturbation $\hh$ with $\n\hh_{H^2}\le c\nu$ generates a global strong solution that stays close to $We_3$ for all times, if $\nu$ is small. Goel \cite{Goel} had obtained higher powers of $\nu$. Closeness is measured by the largest $L^2$ distance from the fixed profile over all times. Let
\[
 \av f=\frac1{L_z}\int_0^{L_z}f\,dz,\qquad \pn=1-\av .
\]
We recall the definition of \pP{Definition 1.2}.

\begin{definition}\label{def:stable}
The scale $\nu^\be$ is \emph{uniformly stable} in a class $\mathcal C$ of initial perturbations if every family $\hh_\nu\in\mathcal C$ with $\n{\hh_\nu}_{H^2}=o(\nu^\be)$ generates, for all sufficiently small $\nu$, a global strong solution with $\sup_{t\ge0}\n{u_\nu(t)-We_3}_{L^2(\OO)}\to0$ as $\nu\to0$.
\end{definition}

By \pP{Theorem 1.3} the exponent $1$ is sharp in this sense, in the class of all perturbations and in the class of those with $\pn\hh\ne0$. The examples in \CMWZ\ have an initial mean crossflow $\av\hh_h\neq0$: an off-center vortex exchanges fast and slow fluid in the time that it needs for half a turn. The authors remark that sharpness under the additional constraint $\av\hh=0$ does not follow from this construction. This paper treats the constraint $\av\hh=0$. Then there is no crossflow at the beginning, and it must be produced by the fluctuation.

\subsection{Results}
Let
\[
 \mathcal B_0=\bigl\{\hh\in H^2(\OO;\R^3):\ \Div\hh=0,\ \hh|_{\pa\DD}=0,\ \av\hh=0,\ \n\hh_{H^2}\le1\bigr\} .
\]

\begin{theorem}[Upper bound, conditional on the estimates of \CMWZ\ and on \cref{prop:counts}, which is checked by computer]\label{thm:main}
For every $\be>\frac23$ there are $c,C,\nu_0>0$, depending only on $\be$ and $L_z$, such that for all $\hh\in\mathcal B_0$, $0<\nu\le\nu_0$ and $|\eps|\le c\,\nu^\be$ the solution of \eqref{NS} with $u(0)=We_3+\eps\hh$ is global and strong, and with $\theta=\be-\frac23$
\begin{align}
 \sup_{t\ge0}\n{\av u_3(t)-W}_{L^2}&\le C\nu^{-\theta}\,\eps^2\,\nu^{-4/3}\le C\nu^{\theta}, \label{main1}\\
 \sup_{t\ge0}\n{\av u_h(t)}_{L^2}&\le C\nu^{-\theta}\,\eps^2\,\nu^{-1/3}, \label{main2}\\
 \sup_{t\ge0}\n{\pn u(t)}_{L^2}&\le C|\eps| . \label{main3}
\end{align}
\end{theorem}

\begin{theorem}[Lower bound, conditional on the estimates of \CMWZ\ that are listed in \sref{L}{Section 1}]\label{thm:lower}
There are a smooth $\hh\in\mathcal B_0$ with one axial frequency, supported in an annulus $r_0\le r\le r_1$ with $0<r_0<r_1<1$, and $s,c_*,C_*,\nu_0>0$ such that for $0<\nu\le\nu_0$ and $0<|\eps|\le c_*\nu^{2/3}$
\[
 \n{\av u_3(s/\nu)-W}_{L^2}\ge C_*^{-1}\,\eps^2\,\nu^{-4/3} .
\]
\end{theorem}

\begin{corollary}\label{cor:exponent}
Under the respective hypotheses of \cref{thm:main,thm:lower}, the stability exponent in the class of all $H^2$ perturbations with zero axial mean is $\frac23$: the scale $\nu^\be$ is uniformly stable for every $\be>\frac23$, which uses the hypotheses of \cref{thm:main}, and it is not uniformly stable for any $\be<\frac23$, which uses only those of \cref{thm:lower}. The endpoint $\be=\frac23$ is left open.
\end{corollary}

\begin{proof}
For $\be>\frac23$ let $\n{\hh_\nu}_{H^2}=o(\nu^\be)$ and apply \cref{thm:main} with $\eps=\n{\hh_\nu}_{H^2}$ and the normalized perturbation. The three right-hand sides tend to zero. For $\be<\frac23$ take $\eps=c_*\nu^{2/3}$ in \cref{thm:lower}. Then $\n{\eps\hh}_{H^2}=o(\nu^\be)$, and the departure at the time $s/\nu$ is at least $C_*^{-1}c_*^2$.
\end{proof}

We do not decide whether the scale $\nu^{2/3}$ itself is uniformly stable, and we do not claim that $c\nu^{2/3}$ is a sufficient size; at several places our estimates lose logarithms and arbitrarily small powers of $\nu$. As in \CMWZ, the lower bound concerns the largest distance from the fixed profile. It is not a statement about turbulence.

\subsection{Related work}\label{sec:related}
At the time when the results of this paper were written down, a preprint of Meng \cite{Meng} appeared, which treats the same question independently. Among other results it contains: stability for zero axial mean and $\n\hh_{H^2}\le c\nu^{7/8}$, without a loss and with the optimal response $\simeq\eps^2\nu^{-4/3}$ in this range \cite[Theorems 1 and 2]{Meng}; departure of order one at the size $\nu^{2/3}$ in a fixed direction \cite[Theorem 3]{Meng}; and the nonlinear limit at the size $\nu^{2/3}$ on subspaces of waves that are supported in an annulus and have a fixed finite spectrum \cite[Theorem 19]{Meng}. For general data with zero mean it leaves the exponent in $[\frac23,\frac78]$. \Cref{thm:lower} is contained in \cite[Theorem 3]{Meng} up to the choice of the initial perturbation. \Cref{thm:main} closes this interval. Its constant is not uniform as $\be\downarrow\frac23$, so in the range $\n\hh_{H^2}\le c\nu^{7/8}$ the bound of \cite{Meng} is better.

\subsection{Why \texorpdfstring{$\frac23$}{2/3}}\label{sec:why}
Put $\lam=\nu^{1/3}$. A wave with a fixed axial frequency that lives at a positive distance from the axis is stretched by the shear. Its radial frequency grows like $t$, so the viscosity damps it at the time $\lam^{-1}$. During this time its Reynolds stress, averaged over $z$, acts on the axial mean of the crossflow without a fast phase. The resulting crossflow has the size
\[
 \eps^2\cdot\lam^{-1}=\eps^2\nu^{-1/3},
\]
and it lives for the long time $\nu^{-1}$. The lift-up effect, the transport of the profile $W$ by this crossflow, changes the axial mean by $\eps^2\nu^{-1/3}\cdot\nu^{-1}=\eps^2\nu^{-4/3}$. This is of order one for $\eps\simeq\nu^{2/3}$, and it explains \eqref{main1}, \eqref{main2} and \cref{thm:lower}.

It is less obvious that the fluctuation is under control at this size. The quadratic interaction of the fluctuation with itself produces waves of the relative size $\eps\lam^{-2}=\eps\nu^{-2/3}$, as we shall see. So in all three quantities, the displacement of the profile, the second-order waves and the feedback of the first-order waves on the remainder, the same number
\[
 x=\eps\,\nu^{-2/3}
\]
appears, and the nonlinear argument closes if $x$ is small. But a direct use of the forced linear estimate of \CMWZ\ for the quadratic interaction loses a power of $\nu$: it bounds a force $f$ by $\nu^{-1/2}\n f_{L^2_tL^2}$ and does not see that the phase of the product is not in resonance with the output. In \CMWZ\ this leads to the exponent $1$, and in \cite{Meng} with refined products to $\frac78$.

\subsection{The proof of the upper bound}\label{sec:strategy}
We write the fluctuation in the moving coordinates of \CMWZ\ as
\begin{equation}\label{ansatz}
 \eps v+\eps^2U^\#+D .
\end{equation}
Here $v$ is the solution of the linearized problem at $We_3$ (the \emph{flat} problem) with $v(0)=\hh$, $U^\#$ is the flat response to the quadratic force $-\pn(v\cdot\nabla v)$, up to a small correction at the wall, and $D$ is the remainder. The steps are the following.

\begin{enumerate}[label=(\arabic*)]
\item \emph{The first-order field} (\cref{sec:packets}). Each mode of $v$ is, up to a small error, an explicit wave packet $P$: an amplitude with the phase $\e^{-iltW}$, which decays for $t\gg\lam^{-1}$, a potential part that decays like $1/t$ by the Orr mechanism, and a layer at the wall. The bounds hold with a constant that does not depend on the frequencies.

\item \emph{The angular weight} (\cref{sec:setting} and Appendix~\ref{app:weight}). For a general $\hh\in H^2$ the lift-up effect makes the tangential amplitude larger by the factor $1+|n/l|$, where $n$ and $l$ are the angular and the axial frequency. This is the loss of one angular derivative at high angular frequencies. We therefore measure the fluctuation in the norms of \CMWZ\ with an angular weight that is weaker by almost one derivative, and we show that the estimates of \CMWZ\ in moving coordinates remain true. With a weight of exactly one derivative some sums over $n$ diverge logarithmically. This is one of the reasons why we do not reach the scale $\nu^{2/3}$.

\item \emph{The second-order field} (\cref{sec:second}). The force $v\cdot\nabla v$ of two packets has the phase $\e^{-i(l_1+l_2)tW}$, which is also the phase of the flat evolution at the output frequency. So the largest part of the response is an explicit integral in time. We subtract it, $U=U_a+V$. The field $U_a$ has the size $\lam^{-1}$ and a known structure. The rest $V$ has sources that the linear theory bounds by $\lam^{-1}$.

\item \emph{Rings} (\cref{sec:rings}). At the axis the shear vanishes, and waves in $r\simeq\rho$ live longer, up to the time $(\nu l)^{-1/2}$ for $\rho\lesssim(\nu/l)^{1/4}$. We divide the neighbourhood of the axis into dyadic rings. In the variables
\[
 \nu'=\nu/\rho^3,\qquad l'=l\rho,\qquad T'=\rho T,\qquad \lam'=\lam/\rho
\]
the equations on a ring are those at a unit distance from the axis with the viscosity $\nu'$. So each estimate has to be proved only once, but the rings interact: a source on a ring $R$ generates a potential on all other rings, and this potential lifts up there and leaves a streak that can live longer than its source. \Cref{sec:rings} contains the estimates for this interaction, in particular for the time after the end of the source and after the life time of the streak.

\item \emph{The mean and the coordinates} (\cref{sec:mean}). The mean crossflow generated by the packets is a given field with a boundary layer at the wall and with a limited regularity near the axis. It is removed from the energy estimates and estimated explicitly.

\item \emph{The remainder} (\cref{sec:closing}). All products of the fields $P$, $U_a$, $V$, $D$, of the mean and of the coefficients of the moving coordinates are estimated in the norm of the flat problem. If $N$ is the norm of $D$, $M$ the norm of the remainder of the mean, $e$ the size of the coordinates, $\mu=\eps^2\lam^{-1}$ and $x=\eps\lam^{-2}$, we obtain with $\Lambda=C\nu^{-C\si}(\log\frac1\nu)^C$ and $\si>0$ as small as we like a system of the form
\[
 N\le\Lambda\bigl((x+\lam^{1/4})\mu+x(N+M)+\dots\bigr),\qquad M\le\Lambda\bigl(x\mu+xN+\dots\bigr),\qquad e\le\Lambda\bigl(x^2+\nu^{-1}M\bigr).
\]
It closes for $\Lambda x\ll1$, that is, for $\eps\le c\nu^{2/3+\theta}$ with any $\theta>0$.
\end{enumerate}

\subsection{The computer-assisted part}\label{sec:computer}
Each product in step (6) is a sum over two sources (ring, mode, time block) and over the ring, the mode and the time block of the output. The bound for one term of the sum is a product of powers of $\nu$ and of the frequencies, of the time, of the radii, and of minima of such products. In logarithms to the base $\lam^{-1}$ the question whether the term is at most the allowed size is the question whether a concave or piecewise linear function is at most $0$ on a polyhedron. There are many cases, because each field has several components and several regimes: the components of the two factors, their life times, the position of the three rings and the ranges of the frequencies. We list the cases by a program. For each minimum of linear functions that occurs, the program finds a convex combination of them with rational coefficients that is at most $0$ on the polyhedron, and this is verified with integers. So the inequalities are proved for the functions in the program. That these are the right functions, that is, that the formulas in the program are those of the lemmas in this paper, is not proved in this way. It has been checked by comparing programs which were written separately from the text, and these comparisons found errors. \Cref{sec:counts} states precisely what is computed, and \cref{sec:verification} describes the checks and their limits.

\subsection{Organization}
\Cref{sec:setting} fixes the notation, states the estimates of \CMWZ\ that are used, and defines the norms. \Cref{sec:lower} proves the lower bound. It is independent of the later sections. \Cref{sec:packets,sec:linear,sec:second,sec:rings} treat the flat problem: the packets, the linear estimates for forces and rough sources, the second-order field and the interaction of the rings. \Cref{sec:mean} treats the mean flow and the moving coordinates. \Cref{sec:counts} contains the estimates of all products, and \cref{sec:closing} completes the proof of \cref{thm:main}. \Cref{sec:verification} discusses the verification and lists open questions. Appendix~\ref{app:weight} proves the estimates of \CMWZ\ in the norms with the angular weight.

\section{Setting, norms and quoted estimates}\label{sec:setting}

\subsection{Conventions}\label{sec:conv}
Throughout $W=1-r^2$, $\lam=\nu^{1/3}$, $\ellnu=\log(1/\nu)$, and $\n\cdot$ without an index is the norm of $L^2(dr)$ for functions of $r$. A Fourier mode of a field is the part with the factor $\e^{i(n\theta+lz)}$ of its polar components. We write $L=|l|$, and in \emph{sizes} (that is, in inequalities up to constants) $n$ stands for $\max(1,|n|)$ and $l$ for $|l|$. We put
\[
 \kp^2=n^2+l^2r^2,\qquad k=\frac\kp r,\qquad p=(1+n^2+l^2)^{1/2},\qquad D_k=(\pa_r,k),\qquad\vs=1-r .
\]
Axial frequencies belong to $\frac{2\pi}{L_z}\Z$; we assume $|l|\ge1$ for $l\ne0$, which changes only constants that depend on $L_z$. A \emph{time block} is an interval $(T,2T)$, $T=2^i$. $\Omega$ denotes the toroidal scalar of \eqref{scalars}, and $\pa_\theta$ acts on vector fields through their polar components, so that it commutes with $\Delta$, $\nabla$ and $\Div$. $C$ is a constant that depends only on $L_z$ and on the parameter $\si$ below, and $a\la b$ means $a\le Cb$.

\subsection{The linear equation and its scalars}\label{sec:scalars}
The \emph{flat} evolution is the no-slip solution of
\begin{equation}\label{flat}
 \pa_tV+\A_0V=\Pi f,\qquad \A_0V=\Pi\bigl[W\pa_zV-2rV_r\,e_3-\nu\Delta V\bigr],
\end{equation}
on fields with $\av V=0$, where $\Pi$ is the Leray projection. For a mode with $l\ne0$ we use the scalars of \pP{Section 14},
\begin{equation}\label{scalars}
 \Phi=-irV_r,\qquad W_V=T\Phi,\qquad\Omega=\frac{lrV_\theta-nV_z}{\kp^2},\qquad T=\pa_r^2+b_1\pa_r-k^2,\quad b_1=\frac1r-\frac{2l^2r}{\kp^2}.
\end{equation}
Conversely $V_\theta=lr\Omega-n\Phi'/\kp^2$ and $V_z=-n\Omega-lr\Phi'/\kp^2$. The no-slip condition is $\Phi=\Phi'=\Omega=0$ at $r=1$. We call the part of $V$ with $\Phi=0$ \emph{toroidal} and the part with $\Omega=0$ \emph{potential}. The equations are
\begin{equation}\label{sys}
\begin{aligned}
 (\pa_t+ilW-\nu T)W_V&=-\frac{4in^2l}{\kp^2}\,\Phi-2\nu nl\,T\Omega+\mathsf q,\\
 (\pa_t+ilW-\nu S)\Omega&=-\frac{2in}{\kp^2}\,\Phi+\frac{2\nu nl}{\kp^4}\,W_V+\chi ,
\end{aligned}
\end{equation}
where $S=\pa_r^2+s_1\pa_r-k^2+O(r^{-2})$, $s_1=O(1/r)$, is the operator of \pP{(14.7)}. For a force $f$ the sources are
\begin{equation}\label{forcesources}
 \mathsf q=-(\pa_r+b_1)\,g_1[f]+ik^2r f_r,\qquad g_1[f]=nf_\theta+lrf_z,\qquad\chi=\frac{lrf_\theta-nf_z}{\kp^2}.
\end{equation}
The first term on the right of the first equation is the \emph{curvature} term, the first one in the second equation is the \emph{lift-up}, and the terms with $2\nu nl$ are the \emph{viscous couplings}. For $n=0$ there is no curvature and no lift-up of this kind, and the two equations decouple. Then $T$ is replaced by the operator $B=\pa_r^2+r^{-1}\pa_r-k^2$ for $\psi=\Phi/r$ with $k^2=r^{-2}+l^2$.

\subsection{The norms of \texorpdfstring{\CMWZ}{[CMWZ]}}\label{sec:norms}
Put $w=r^{-1/2}$, so that $\n{wu}_{L^2(\DD)}\simeq\n u_{L^2(dr)}$. For a mode with $l\ne0$, and with $L^2$ sums over the modes,
\begin{equation}\label{XYZ}
\begin{gathered}
 \n u_Z=\n{w(1,Lr,\pa_\theta)u}_2,\qquad\n F_Y=\n{F_h}_Z+L\n{rwF_3}_2,\\
 \n V_X=\n{w(rL^2,L,r^{-1}\pa_\theta^2)V_h}_2+L\n{w(1,Lr,\pa_\theta)V_3}_2 .
\end{gathered}
\end{equation}
These are the spaces of \CMWZ\ with the exponent $s=\frac12$. Let
\begin{equation}\label{G}
 \mathcal G(V)=\nu\n{\nabla V}_X+\nu\min(1,\nu L^2)^{1/3}\n{\nabla^2V}_Y+\nu^{1/2}L\n\Phi_Z .
\end{equation}
The basic linear estimate \pP{Lemma 22.4, Proposition 21.1} says that the solution of \eqref{flat} satisfies
\begin{equation}\label{flatest}
 \sup_t\e^{2bt}\n V_X+\nu^{-1/2}\n{\e^{4bt}\mathcal G(V)}_{L^2_t}\le C\bigl(\n{V(0)}_{H^2}+\nu^{-1/2}\n{\e^{4bt}f}_{L^2_tY}\bigr),\qquad b=\be_0\nu^{1/2},
\end{equation}
with a small absolute $\be_0>0$. All terms are sums of squares over $(n,l)$. In the scalars \eqref{scalars} the estimate for one mode contains
\begin{equation}\label{known}
 (\nu L)^{1/4}\n{W_V}+\nu^{1/2}\n{kW_V}+L^{1/2}\J(\Phi)+\nu^{1/2}L\n{\kp^2D_k\Omega}\le C\mathfrak n\ \text{ in }L^2_t,\qquad\J(\Phi)=\n{\sqrt\kp\,D_k\Phi},
\end{equation}
where $\mathfrak n$ is the right side of \eqref{flatest} \pP{Lemma 19.4, Corollary 13.5, Proposition 18.1}; for $\nu L^2\ge2$ the terms with $\nu^{1/2}$ are in \pP{Proposition 21.1}, and the two others follow from $\nu^{1/2}\n{kW_V}$.

A force is not the only possible source. We say that a source has the \emph{cost} $\mathfrak n$ if the solution of \eqref{sys} with zero data and this source satisfies \eqref{flatest}, \eqref{known} with $\mathfrak n$ on the right side.

\begin{lemma}[costs]\label{lem:costs}
For one mode the following are costs, up to an absolute factor:
\begin{equation}\label{cost}
\begin{aligned}
 &\nu^{-1/2}\n f_{L^2_tY}&&\text{for a force $f$ and every $p$},\\
 &\nu^{-1/2}\n{(h_1,h_2/k)}_{L^2_tL^2}&&\text{for }\mathsf q=h_1'+h_2\ \text{(\emph{rough} source)},\\
 &\textstyle\int\n{\mathsf q}\,dt+\n{\mathsf q}_{L^2_tL^2}&&\text{for }p\le\lam^{-3/2}\ \text{(\emph{impulsive} source)},\\
 &\textstyle L\int\n{\kp^2\chi}\,dt+\nu^{-1/6}L^{5/3}\n{\kp\chi}_{L^2_tL^2}&&\text{for }L\le\lam^{-3/2}.
\end{aligned}
\end{equation}
\end{lemma}

The first line is \eqref{flatest}, the second one is \pP{Proposition 14.6, Lemmas 14.15 and 19.3}. The last two are new in the form needed here: \CMWZ\ has no estimate in $L^1_tL^2$. Their point is that no condition is imposed on $\mathsf q$ at the wall. The proof is in the supplement, \sref{F}{Lemma 3}, \sref{D}{Lemma 1}, \sref{L}{Lemma 5}. In one place, Step 2 of \pP{Lemma 19.3}, the printed factor $\nu^{2/3}L^{4/3}$ has to be replaced by $\nu^{2/3}L^{7/3}$. This does not affect the statement of that lemma.

\subsection{The angular weight}\label{sec:weight}
Fix $0<\si\le1$ and put
\begin{equation}\label{par}
 \gamma_1=\gamma_2=\tfrac12-\tfrac\si{30},\qquad\gamma=\gamma_1+\gamma_2=1-\tfrac\si{15},\qquad\kp_*=1-\gamma,\qquad\delta=\tfrac12-\tfrac\si{20},\qquad\kp_0=\kp_T=\tfrac\si{100}.
\end{equation}
Let $\M$ be the Fourier multiplier with the values
\begin{equation}\label{m}
 m_{n,l}=\jb n^{-\gamma_1}\Bigl(1+\frac{|n|}{|l|}\Bigr)^{-\gamma_2}|l|^{-\delta}\quad(l\ne0),\qquad m_{n,0}=\jb n^{-\gamma}.
\end{equation}
It acts on the polar components with angular index $n$ and commutes with $\Delta$, $\Div$, $\Pi$, $\A_0$ and with the heat and Stokes flows of the disk. We write $X^\fl,Y^\fl,Z^\fl$ for the norms $\n{\M V}_X$ etc., and $\n\hh_\fl=\n{\M\hh}_{H^2}\le\n\hh_{H^2}$. This norm is weaker than $H^2$ by almost one angular derivative.

\emph{Why this weight.} For $\hh\in H^2$ the tangential amplitude of a mode grows by the factor $1+|n/l|$ in a time of the order $p/l$, by the lift-up. In the norm $X$ the field is then not uniformly bounded, and in $X^\fl$ it is, up to the loss $\lam^{-C\si}$. The factor $\jb n^{-\gamma_1}$ alone is not enough for the feedback of a packet with $n\simeq l\gg1$, and the factor with $\gamma_2$ alone fails for the shear pressure in moving coordinates, which needs $\gamma_2<\frac12$ (see \cref{lem:an4}). With \eqref{par} both are satisfied for every $\si>0$.

\subsection{Sums over frequencies and blocks}\label{sec:sums}
In this paper $\Lambda$ denotes a quantity of the form $C_\si\,\lam^{-C\si}\,\ellnu^{C}$ with an absolute $C$, which may change from line to line. A product of two or three fields is a sum over the modes of the factors. In a triple $\al+\be=k$ of modes let $m_n$ and $m_l$ be the smallest of the three sizes of the angular and of the axial frequencies. They may belong to different members.

\begin{lemma}[summation]\label{lem:sum}
\begin{enumerate}[label=(\roman*)]
\item Let $w\ge0$ depend only on the sizes of the frequencies, and $w\,(m_nm_l)^{1/2+\kp_0}\le1$ with $\kp_0>0$. Then the $\ell^2_k$ norm of $\sum_{\al+\be=k}w\,c_\al c_\be$ is at most $C_{\kp_0}\n{c}_{\ell^2}^2$. The same holds for triple products, with the product of the four smallest sizes of the two triples.
\item Let $w$ be a finite sum of products of powers of the sizes, of $\lam^{-1}$, of $T$, of the radii, and of minima and maxima of such products. In logarithms to the base $\lam^{-1}$ the condition in \textup{(i)}, for the product divided by a target and multiplied by the quotient of the angular weights, says that a function $E_\si(x)$ is at most $0$ on a polyhedron $Q$. If $w$ and $Q$ do not depend on $\si$, then $\sup_QE_\si$ is a convex function of $\si$. If $\sup_QE_0\le0$ and $\sup_QE_1\le C_0$, then the sum over all modes and all time blocks is at most $\Lambda$ times the target.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Test with $d_k\in\ell^2$ and fix dyadic blocks. All terms are positive. The function with the smallest angular size is taken in $L^\infty_\theta$, which costs $(Cm_n)^{1/2}$, and the one with the smallest axial size in $L^\infty_z$, which costs $(Cm_l)^{1/2}$. The remaining norms are $L^2$, by $\int|FGK|\le\n F_{L^2_zL^\infty_\theta}\n G_{L^2_\theta L^\infty_z}\n K_2$. In the sum over the blocks the smallest sizes give geometric series. The two largest sizes are comparable, and the Cauchy--Schwarz inequality sums them. For triple products use this twice.

(ii) For fixed $x$ the function $E_\si(x)$ is affine in $\si$, because \eqref{par} is affine. A supremum of affine functions is convex, so $\sup_QE_\si\le C_0\si$, which is a loss of $\lam^{-C_0\si}$. Apply (i) with $\kp_0=\frac\si{100}$. There are $O(\ellnu)$ blocks with $1\le T\le\nu^{-1}$, and for $T<1$ the factor $T^{\kp_T}$, which is included in $E_\si$, makes the sum over the blocks converge.
\end{proof}

It is essential that no step uses a choice that depends on $\si$, and that minima of several bounds belong to $w$. At $\si=0$ some of the sums diverge logarithmically. This is why the scale $\nu^{2/3}$ is not reached. In what follows ``the count'' of a product means the computation of $\sup_QE_0$ for all its terms; the value at $\si=1$ is bounded by an absolute constant because the weights are bounded powers of the sizes, and the sizes are at most $\nu^{-C}$ by \eqref{cut} below.

\subsection{The norm of the flat problem}\label{sec:Nflat}
For $b_0=4\be_0$ let
\begin{equation}\label{wL}
 \mathsf w_L(t)=\exp\bigl(b_0\,\nu^{1/2}\min(L,\lam^{-1})^{1/2}\,t\bigr),
\end{equation}
and let $\bb=\bb(n,l)$ be the weight of the Hessian,
\begin{equation}\label{b}
 \bb=\min\bigl((\nu/L)^{3/8}p,\;p^{-1/2}\bigr)\quad(p\le\nu^{-1/2}),\qquad \bb=\min\bigl(1,(\nu/L)^{1/3}p,(\nu p^2/L)^{1/8}\bigr)\quad(p>\nu^{-1/2}).
\end{equation}

\begin{definition}\label{def:N}
For a solenoidal no-slip field $V$ with $\av V=0$ on a time interval, $N^\fl(V)$ is the sum of
\begin{enumerate}[label=(N\arabic*)]
\item $\sup_t\n{\mathsf w_LV}_{X^\fl}+\nu^{-1/2}\n{\mathsf w_L\,\mathcal G(\M V)}_{L^2_t}$ and the norms on the left side of \eqref{known} for $\M V$, with the weight $\mathsf w_L$;
\item the Hessian $\n{\mathsf w_L\,\nu^{1/2}\,\bb\,\nabla^2\M V}_{L^2_tY}$;
\item the smallest $N$ with the following property. For each mode with $p\le\lam^{-1}$ and each block $1\le T\le\lam^{-1}$ we have $\pa_r\Omega=g_1+g_2$ with
\begin{equation}\label{dr}
\begin{aligned}
 \n{Lp\,g_1}_{L^2((T,2T);L^2)}&\le\Bigl(\lam^{-1/2}+T^{3/2}\frac Lp\Bigr)\frac{c_{n,l}N}{m_{n,l}},\\
 \sup_{(T,2T)}\n{Lp\,g_2}&\le C_Mp^{-M}\ellnu^2\bigl(T+\lam^{-1/4}T^{1/4}\bigr)\frac{c_{n,l}N}{m_{n,l}},\qquad\sum c_{n,l}^2\le1 .
\end{aligned}
\end{equation}
\end{enumerate}
\end{definition}

The flat estimates are modal and allow every exponential rate up to $c(\nu L)^{1/2}$, so the factor $\mathsf w_L$ is harmless: our explicit sources contain the envelope of a packet with a life time $T_\al\le\lam^{-1}L_\al^{-2/3}$, and $\nu^{1/2}\min(L,\lam^{-1})^{1/2}T_\al\le1$. For solutions in moving coordinates on a time interval the rate is replaced by $2b$, as in \CMWZ. The third part is needed because the radial velocity of a packet, multiplied by $\pa_rD$, is large at early times; $g_2$ is the part that is generated by the layer at the wall.

\subsection{Rings}\label{sec:ringvars}
For $r<\frac18$ we work on dyadic \emph{rings} $r\simeq\rho$, that is $\rho<r<2\rho$. The variables of the ring are
\begin{equation}\label{ring}
 \nu'=\frac\nu{\rho^3},\qquad\lam'=\frac\lam\rho,\qquad l'=L\rho,\qquad T'=\rho T,\qquad p=\max(n,l'),\qquad V=\rho^jV^\circ .
\end{equation}
In these variables the ring has the size one and the shear has the size one, and the equations are those at $r\simeq1$ with the viscosity $\nu'$; now $l'$ can be smaller than $1$. We write $N'(V^\circ)$ for the norm of \cref{def:N} on the ring in the variables of the ring, that is, with $\nu',l',T'$, with the norms of $L^2(dr)$ on the ring, with the time scale $(\nu'l'^2)^{-1/3}$ of the ring and with the weight
\begin{equation}\label{bprime}
 \bb'=\min\bigl((\nu'/l')^{3/8}n,\;n^{-1/2}\bigr)
\end{equation}
in (N2). For a field $B$ with $B=\rho^2B^\circ$ the norm $N^\fl(B;\rho,2\rho)$ on the ring is $\rho^{3/2}N'(B^\circ)$. \Cref{lem:co2} shows that the flat estimates of \CMWZ\ imply these better local estimates for $\rho\ge(\nu/L)^{1/4}$. The angular weight $m_{n,l}$ is always taken with the true $l$.

The smallest ring on which a critical layer can exist for the mode $l$ is $\rho=(\nu/L)^{1/4}$. We put $r_\nu=\nu^{1/4}$ and distinguish the rings $\rho\ge r_\nu$, $\lam\le\rho\le r_\nu$ and $\rho\le\lam$. On the last ones $\nu'\ge1$.

\subsection{Moving coordinates}\label{sec:moving}
The mean crossflow moves the profile $W$. Following \pP{Section 23} we use coordinates $X(\tau,y)=y-\eta(\tau,y)$ on the disk with $d\tau/dt=a$, in which the mean axial velocity is the fixed profile up to the component $\zeta$. Let $J=\det$, $A$, $G=AA^{\!\top}$ and $H$ be the coefficients that arise, $\A_\tau=\Pi_\tau B_\tau$ the linear operator in these coordinates, and $E_1$ the energy of $\eta$ and $a-1$ in \pP{p.~326}. We write $e=E_1^\fl$ for the same energy with the weight $\jb n^{-\gamma}$, and $h=\nu\tau$. The angular modes $K_j$ of a coefficient $K$, which is one of $G/a-I$, $H-I$, $J/a-1$, satisfy
\begin{equation}\label{K}
 |K_j|\le\begin{cases}Ce\,\jb j^{-\kp_*}b_j\min\bigl(h^{3/4},(r/|j|)^{3/2}\bigr),&|j|>3,\\ Ce\min(1,h^{3/4}),&|j|\le3,\end{cases}\qquad\n b_{\ell^2}\le1 .
\end{equation}

\begin{theorem}[\CMWZ\ with the angular weight]\label{thm:weighted}
Let $0<\si\le1$. There are $e_*,C>0$ such that the estimates of \pP{Sections 20--24 and Appendix C} that involve the moving coordinates hold with the norms $X^\fl,Y^\fl,Z^\fl$, $\jb n^{-\gamma}H^1(\DD)$ and with $e\le e_*$, with the same powers of $\nu$. In particular, if $e\le e_*$ on $[0,T]$ and $\pa_\tau V+\A_\tau V=\Pi_\tau f$, then
\begin{equation}\label{linmov}
 \sup_\tau\e^{b\tau}\n V_{X^\fl}+\nu^{-1/2}\n{\e^{2b\tau}\mathcal G(\M V)}_{L^2_\tau}\le C\bigl(\n{V(0)}_\fl+\nu^{-1/2}\n{\e^{2b\tau}f}_{L^2_\tau Y^\fl}\bigr).
\end{equation}
\end{theorem}

The proof is in Appendix~\ref{app:weight}. Everything that is linear with flat coefficients is modal, so the weight can be inserted. The products with the coefficients and the quadratic terms couple the angular modes. They are reduced to linear programs. One step of \CMWZ, the increment of the operator in time \pP{Lemma 20.9}, uses a bound that is uniform in $n$ where one depending on $n$ is needed, and it is changed.

\subsection{The cut of the frequencies}\label{sec:cut}
Let $\mathsf S$ be the projection on the modes with
\begin{equation}\label{cut}
 |n|,|l|\le\nu^{-8},
\end{equation}
where $n$ is the index of the polar components. It commutes with $\Delta$, $\Div$ and the flat evolution, it preserves the no-slip condition, real fields and $\av\hh=0$, and $\n{\mathsf S\hh}_{H^2}\le C\n\hh_{H^2}$. All explicit fields are constructed from $\mathsf S\hh$, so they have only frequencies $\le C\nu^{-8}$. The rest $\eps(1-\mathsf S)\hh$ is a part of the data of the remainder $D$, and by \cref{lem:tcW} its size there is at most $C|\eps|\nu^{18/5}$. No radial frequency is cut, and $D$ has all frequencies.

\section{The lower bound}\label{sec:lower}

This section proves \cref{thm:lower}. We compute the second-order axial mean of one explicit perturbation with a fixed axial frequency and then use that the error of the second-order expansion is of fourth order. The first step is short and is given completely. The second step is the nonlinear estimate for perturbations supported in an annulus, whose proof is in Part L of the supplement. Nothing in this section is used for the upper bound.

\subsection{The perturbation}\label{sec:seed}
Fix an axial frequency $\ell>0$ and a nonzero real $\chi\in C_c^\infty((0,1))$. In cylindrical components $(r,\theta,z)$ let
\begin{equation}\label{seed}
 \hh_*=\operatorname{Re}\bigl[\e^{i\ell z}(0,b,c)\bigr],\qquad b=\chi(r)(1+\e^{i\theta}),\quad c=\frac i{\ell r}\pa_\theta b,\qquad\hh=\hh_*/\n{\hh_*}_{H^2} .
\end{equation}
This field is smooth, solenoidal, has zero axial mean and vanishes near the axis and near the wall. Let $v$ be the flat solution \eqref{flat} with $v(0)=\hh_*$, and put
\[
 S=\av(v_h\otimes v_h),\qquad R=\av(v_3v_h).
\]
The second-order mean $(m_2,p_2)$ has zero initial data and solves
\begin{equation}\label{lowmean}
 \pa_tm_2+\nu Am_2=-\Pi\Div S,\qquad\pa_tp_2+\nu Bp_2=2x\cdot m_2-\Div R,
\end{equation}
where $A$ is the Stokes operator of the disk with no-slip condition, $\Pi$ the Helmholtz projection of the disk, and $B=-\Delta$ with the Dirichlet condition.

\begin{proposition}\label{prop:limit}
Let $c_\ell=\frac{\Gamma(1/3)}3\bigl(\frac3{8\ell^2}\bigr)^{1/3}$, $S_*=\frac12c_\ell r^{-2/3}|b|^2e_\theta\otimes e_\theta$, and for $s>0$
\[
 \mathcal K(s)F=-\int_0^s\e^{-(s-u)B}\bigl(2x\cdot\e^{-uA}\Pi\Div F\bigr)du .
\]
Then $\nu^{4/3}p_2(s/\nu)\to\mathcal K(s)S_*$ strongly in $L^2(\DD)$ as $\nu\to0$, for every $s>0$, and $\mathcal K(s)S_*\ne0$ for all sufficiently small $s>0$.
\end{proposition}
\begin{proof}
\emph{Step 1: the packet.} Let $\tau=\lam t$, $E=\exp(-\frac43\ell^2r^2\tau^3)$, $B_0=Eb$, $C_0=Ec$ and
\begin{gather*}
 A_2=\frac{2i\ell\tau}{3r}C_0,\qquad B_1=4i\ell E\Bigl[\frac{\tau^2}2(r\pa_r+1)b-\frac8{15}\ell^2r^2\tau^5b\Bigr],\\
 C_1=\frac i{\ell r}\pa_\theta B_1-2r\tau A_2,\qquad C_2=\frac i\ell(\pa_r+r^{-1})A_2 .
\end{gather*}
Let $v_{\rm app}$ be the real part of
\begin{equation}\label{lowpacket}
 \e^{i\ell(z-tW)}\bigl(\lam^2A_2,\;B_0+\lam B_1,\;C_0+\lam C_1+\lam^2C_2\bigr).
\end{equation}
It equals $\hh_*$ at $t=0$ and vanishes near the axis and the wall. Without the phase, $\pa_r$ becomes $\pa_r+2i\ell r\tau/\lam$, and the coefficients of $1$, $\lam$, $\lam^2$ in the divergence vanish by the definitions of $C_0$, $C_1$, $C_2$. So $v_{\rm app}$ is solenoidal. The transport minus the diffusion acts on the three amplitudes as $\lam\mathsf D-\lam^2\mathsf H-\lam^3\Delta_\ell$ with $\mathsf D=\pa_\tau+4\ell^2r^2\tau^2$, $\mathsf H=4i\ell\tau(r\pa_r+1)$, and $\Delta_\ell$ is the vector Laplacian with $\pa_z=i\ell$. Including the lift-up $-2r\lam^2A_2$ in the axial equation, the terms of order $\lam$ vanish, because $\mathsf DB_0=\mathsf DC_0=0$, and at the order $\lam^2$
\[
 \mathsf DB_1=\mathsf HB_0,\qquad\mathsf DC_1-\mathsf HC_0-2rA_2=4i\ell\tau C_0-2r(\tau\mathsf DA_2+2A_2)=0 .
\]
The radial equation starts at the order $\lam^3$. So the residual $f$ of \eqref{lowpacket} in the equation (without pressure) is at most $C\lam^3(1+\tau)^M\e^{-c\tau^3}$, together with its tangential derivatives, and since $dt=d\tau/\lam$ we get $\n{\e^{4bt}f}_{L^2_tY}\le C\lam^{5/2}$. By \eqref{flatest} for $v-v_{\rm app}$ with zero data
\begin{equation}\label{lowerr}
 \sup_t\e^{2bt}\n{v-v_{\rm app}}_2\le C\nu^{-1/2}\lam^{5/2}=C\lam,\qquad\n{v-v_{\rm app}}_{L^2_tL^2}\le C\lam^{1/4}.
\end{equation}

\emph{Step 2: the stress.} The horizontal part of \eqref{lowpacket} with $B_0$ alone has the norm $O(\lam^{-1/2})$ in $L^2_tL^2$, the other horizontal terms $O(\lam^{1/2})$. The phase cancels in the axial mean. With \eqref{lowerr}
\begin{equation}\label{lowstress}
 \lam\int_0^\infty\n{S(t)-S_0(\lam t)}_{L^1(\DD)}dt\le C\lam^{3/4},\qquad S_0(\tau)=\tfrac12E^2|b|^2e_\theta\otimes e_\theta .
\end{equation}
Here $\int_0^\infty E^2d\tau=c_\ell r^{-2/3}$, so $\int_0^\infty S_0\,d\tau=S_*$.

\emph{Step 3: the limit.} For $s>0$ the operator $\mathcal K(s)$ maps $L^1(\DD)$ to $L^2(\DD)$ with a norm that is bounded uniformly in $s$. Indeed, for $u,\mathsf w>0$
\[
 \n{\e^{-uA}\Pi\Div F}_{4/3}\le Cu^{-3/4}\n F_1,\qquad\n{\e^{-\mathsf wB}g}_2\le C\mathsf w^{-1/4}\n g_{4/3},
\]
and $\int_0^s(s-u)^{-1/4}u^{-3/4}du$ does not depend on $s$. For the first bound take $f\in L^4$ and $\mathsf z=\e^{-uA}\Pi f$. The theory of the Stokes operator in $L^4$ gives $\n{\mathsf z}_4+u\n{\mathsf z}_{W^{2,4}}\le C\n f_4$, hence $\n{\nabla\mathsf z}_\infty\le C\n{\mathsf z}_4^{1/4}\n{\mathsf z}_{W^{2,4}}^{3/4}\le Cu^{-3/4}\n f_4$, and the claim follows by duality. The second bound is dual to $\n{\e^{-\mathsf wB}f}_4\le C\mathsf w^{-1/4}\n f_2$. By Duhamel's formula
\[
 p_2(t)=\nu^{-1}\int_0^t\mathcal K(\nu(t-a))S(a)\,da-\int_0^t\e^{-\nu(t-a)B}\Div R(a)\,da .
\]
By \eqref{flatest} $\n R_{L^2_tL^2}\le C\nu^{-1/2}$, so the last term is at most $C\nu^{-1}$. By \eqref{lowstress}
\[
 \nu^{4/3}p_2(s/\nu)=\int_0^{s/\lam^2}\mathcal K(s-\lam^2\tau)S_0(\tau)\,d\tau+O(\lam^{3/4}+\nu^{1/3})\quad\text{in }L^2(\DD).
\]
$S_0(\tau)$ is smooth with a compact support, $\mathcal K$ is strongly continuous on such tensors, and the integrand is at most $C\n{S_0(\tau)}_1$, which is integrable. So the right side tends to $\mathcal K(s)S_*$.

\emph{Step 4: the limit is not zero.} Put $F_*=-\Pi\Div S_*$. Since $S_*$ is smooth, $s^{-1}\mathcal K(s)S_*\to2x\cdot F_*$ in $L^2$ as $s\to0$. Let
\begin{equation}\label{testfield}
 \phi=24x_1W(1-2W),\qquad\psi=x_2W^3,\qquad\mathsf U=(-\pa_2\psi,\pa_1\psi).
\end{equation}
$\mathsf U$ is solenoidal and vanishes at $r=1$. Since $\curl(x\phi)=\Delta\psi$ and the disk is simply connected, $\Pi(x\phi)=\mathsf U$. With $\psi=\mathsf f(r)\sin\theta$, $\mathsf f=r(1-r^2)^3$, we have $e_\theta\cdot(\nabla\mathsf U)e_\theta=(\mathsf f/r)'\cos\theta=-6r(1-r^2)^2\cos\theta$, and $|b|^2=\chi^2(2+2\cos\theta)$. Therefore
\[
 \langle\phi,2x\cdot F_*\rangle=2\int_\DD S_*:\nabla\mathsf U\,dx=-12\pi c_\ell\int_0^1r^{4/3}(1-r^2)^2\chi^2\,dr<0 .
\]
So $\langle\phi,\mathcal K(s)S_*\rangle<0$ for all sufficiently small $s>0$.
\end{proof}

\subsection{The nonlinear solution}\label{sec:lownl}
\begin{theorem}[\sref{L}{Theorem 1}]\label{thm:fourth}
For $\hh$ as in \eqref{seed} there are $c,C,\nu_0>0$, depending on $\hh$ and $L_z$, such that for $0<\nu\le\nu_0$ and $|\eps|\le c\,\nu^{2/3}$ the solution of \eqref{NS} from $We_3+\eps\hh$ is global and strong, and
\[
 \sup_{t\ge0}\bigl\|\av u_3(t)-W-\eps^2p_2(t)\bigr\|_{L^2(\DD)}\le C\,\eps^4\,\nu^{-8/3}.
\]
\end{theorem}

Here $p_2$ is normalized with $\hh$ in place of $\hh_*$. The proof in the supplement is conditional on the linear estimates and on the estimates of the moving coordinates in \CMWZ. It uses the same ideas as the upper bound in a simple case: one packet with a fixed axial frequency, no angular weight, no rings, and a second-order field that consists of second harmonics. It contains no computer-assisted part. The fourth power appears because the translation by $\pi/\ell$ changes $\hh$ into $-\hh$, so the mean is an even function of $\eps$.

\begin{proof}[Proof of \cref{thm:lower}]
Put $\varpi=|\eps|\nu^{-2/3}$, and let $s>0$ be small enough and $L_s\ne0$ be the limit of $\nu^{4/3}p_2(s/\nu)$ in \cref{prop:limit}, divided by $\n{\hh_*}_{H^2}^2$. Then $a_s=-\langle\phi,L_s\rangle>0$. By \cref{thm:fourth}, for $0<\varpi\le c$,
\[
 \bigl\|\varpi^{-2}(\av u_3(s/\nu)-W)-L_s\bigr\|_2\le C\varpi^2+\bigl\|\nu^{4/3}p_2(s/\nu)-L_s\bigr\|_2 .
\]
The last term does not depend on $\eps$ and tends to zero. Choose $c_*$ with $Cc_*^2\n\phi_2\le a_s/4$ and then $\nu_0$ such that $\langle\phi,\nu^{4/3}p_2(s/\nu)\rangle\le-a_s/2$ for $\nu\le\nu_0$. Then $\n{\av u_3(s/\nu)-W}_2\ge a_s\varpi^2/(4\n\phi_2)$.
\end{proof}

For this family of data the departure is also at most $C\eps^2\nu^{-4/3}$, and at the time $s/\nu$ the fluctuation has decayed. So the departure is an axial mean flow up to a small relative error.

\section{The first-order field: wave packets}\label{sec:packets}

Let $v$ be the flat evolution of $\mathsf S\hh$, $\hh\in\mathcal B_0$. In this section we describe $v$ mode by mode. The constructions are long and technical, and we give only the statements; the proofs are in Parts K, K$'$, G and XQ of the supplement. For a mode $\al=(n,l)$ let $c_\al$ be the $H^2$ norm of the mode of $\hh$, so that $\sum c_\al^2\le C$.

\subsection{Packets away from the axis}\label{sec:packet1}
The mechanism is the following. In the phase $\e^{-iltW}$ a toroidal amplitude $\mathbf a$ is transported, and its radial frequency grows like $lt$. Viscosity damps it by the factor $\exp(-\frac43\nu l^2r^2t^3)$, so a mode lives for the time
\begin{equation}\label{life}
 T_\al=\min\bigl(\lam^{-1}l^{-2/3},(\nu p^2)^{-1}\bigr).
\end{equation}
The potential part decays like $1/(lt)$ by the Orr mechanism, and during this time it changes the toroidal amplitude by the lift-up. Let $\mathsf e$ be an envelope $C(1+t/T_\al)^j\e^{-ct/T_\al}$, and
\begin{equation}\label{updef}
 P=p+lt,\qquad d=c_\al,\qquad\up(t)=1+\min\Bigl(\frac nl,\frac{nt}p\Bigr),\qquad k(t)=\min\Bigl(\frac1l,\frac tp\Bigr).
\end{equation}

\begin{proposition}[packets]\label{prop:packet}
Let $\hh\in H^2$ be solenoidal and no-slip with $\av\hh=0$ and $\hh=0$ for $r<r_0$, $r_0>0$. The flat solution $v$ from $\hh$ has an approximation $P$, solenoidal and no-slip, with $P(0)=\hh$ and the following properties. The toroidal part of a mode of $P$ is $P^\Omega=\e^{-iltW}\mathbf a$ with $n\mathbf a_\theta+lr\mathbf a_z=0$, $\mathbf a=0$ at $r=1$. Its potential is $\Phi+\Phi_c$, with $\Phi=0$ at $r=1$. The bounds hold up to constants $C(r_0,L_z)$.

\begin{itemize}
\item[(P1)] $p^2\n{\mathbf a}+p\n{\mathbf a'}+p^{3/2}|\mathbf a|_\infty\le\up d\,\mathsf e$; $|\mathbf a'(r)|\le p^{-1/2}(1+lt/p)^{1/2}(1+|\log\vs|)\,\up d\,\mathsf e$; $\n{\min(1,q\vs)\mathbf a''}\le(1+q/p+lt/p)\,\up d\,\mathsf e$ for $q\ge1$; $\nu^{1/2}\n{\mathbf a''}_{L^2_tL^2}\le p^{-1}\up d$. Moreover $|\mathbf a|=\kp|\hat\omega|$, and $(\pa_t+4\nu l^2r^2t^2)\hat\omega=-2in\kp^{-2}\e^{iltW}\Phi$ up to $\nu(lt\,\hat\omega',\,lt\,\hat\omega,\,\hat\omega'',\,p^2\hat\omega)$, $-2in\kp^{-2}\e^{iltW}\Phi_c$ and $2\nu nl\kp^{-4}\e^{iltW}T(\Phi+\Phi_c)$. In $-2in\kp^{-2}\e^{iltW}\Phi$ another function with the bounds (P2) may stand in place of $\Phi$.
\item[(P2)] $\n\Phi\le(pP)^{-1}d\,\mathsf e$, $\n{\Phi'}\le P^{-1}d\,\mathsf e$, $\n{\Phi''}\le d\,\mathsf e$, $\n{\Phi'''}\le Pd\,\mathsf e$, and $\n{lt\Phi}_{L^2_tL^2}\le(pl)^{-1/2}d$.
\item[(P3)] $K(t)=\int_0^t\e^{ilsW}\Phi\,ds$ satisfies $\n{K'}\le kd$, $\n{K''}\le Pkd$, $\n{K'''}\le P^2kd$.
\item[(P4)] The wall layer $\Phi_c$ has the width $w=\min((\nu p/l)^{1/2},(\nu/l)^{1/3},1/p)$ and decays like $\e^{-cp\vs}$. Put $\mathsf b=\min(l^{-1/2},T^{1/2}p^{-1/2})d$. On the time block $(T,2T)$, up to powers of $\log(1/\nu)$ and in $L^2_t$, $\n{\Phi_c'}$ and $\n{\vs\Phi_c''}$ are at most $w^{1/2}\mathsf b$, $\n{\vs^{1/2}\Phi_c'}$ and $|\Phi_c|_\infty$ at most $w\mathsf b$, and $\n{\Phi_c}\le wp^{-1/2}\mathsf b$. At each time $|\Phi_c'|_\infty\le P^{-1/2}d$ and $|\Phi_c|_\infty\le\min((\nu/l)^{1/3},1/p)\,P^{-1/2}d$. For $j=2,3$
\[
 \n{\Phi_c^{(j)}}_{L^2_tL^2}\le w^{\frac32-j}\,\frac pP\,\mathsf b+w_T^{\frac32-j}\min\Bigl(\frac{p^{1/2}}{lT^{1/2}},\frac{T^{1/2}}{p^{1/2}}\Bigr)d,\qquad w_T=\min\bigl((\nu T)^{1/2},(\nu/l)^{1/3},1/p\bigr).
\]
An additional factor $(P/p)^{1/8}$ on the right side is allowed for $j=2,3$.
\item[(P5)] $N^\fl(v-P)\le C\lam\,\n{\hh}_{H^2}$.
\item[(P6)] The inviscid amplitude $\mathbf a^\fl(t)$, with lift-up, satisfies the first bound in (P1) without envelope, $\n{\mathbf a-E_l\mathbf a^\fl}\le\min(1,\lam p)p^{-2}c\,\mathsf e'$ and $\n{\mathbf a^\fl(t)-\mathbf a^\infty}\le(pP)^{-1}c$.
\end{itemize}

For $r<2r_1$, with some $r_1=r_1(r_0)$, all parts of $P$ have in addition the factor $\e^{-c_1p}$, $c_1=c_1(r_0)>0$.
\end{proposition}

The proof is in Parts K (for $p\ge C\ellnu$) and K$'$ (for all modes) of the supplement, and the third part of the norm $N^\fl(v-P)$ is in Part G.

\emph{Comments.} At $t=0$ the bounds in (P2) are the $H^2$ norm: the radial component gives $\n{\Phi''}\la d$, and the tangential component $-(n,lr)\Phi'/\kp^2$ gives $\n{\Phi'''}\la pd$. So $T\Phi$ has one derivative in $L^2$ at the price $p$, and this derivative yields the decay $1/P$ of $\Phi'$. In (P3) the half with $k=t/p$ follows by integration, and the half with $k=1/l$ says that the scattered amplitude is bounded in $H^1$. The factor $\up$ is the lift-up; if $\n{\pa_\theta\hh}_{H^2}$ were bounded, it would be compensated by $d$. Since $|\ba_\theta|\la(l/p)|\ba|$ and $\frac lp(1+\frac nl)\le2$, the \emph{angular} component does not see the lift-up:
\begin{equation}\label{ath}
 p^2\n{\ba_\theta}+p\,\n{\ba_\theta'}+p^{3/2}|\ba_\theta|_\infty\le Cc_\al .
\end{equation}
The layer $\Phi_c$ is localized: for $p\le\lam^{-1/6}$ the part of it at the distance $\vs\ge C\lam^{1/6}$ from the wall is put into $v-P$.

\subsection{Packets near the axis}\label{sec:packet2}
Let now $\hh\in\mathcal B_0$ be general. We cut the vorticity of the perturbation into dyadic rings. Let $\sum_R\chi_R=1$ be a smooth dyadic partition of unity in $r$, $\chi_R$ supported in $(\frac R2,2R)$. For $R\le\frac1{16}$ let $\hh_R$ be the field with the scalars $(\chi_RW_\hh,\chi_R\Omega_\hh)-m_R(w_*,0)$, where $w_*$ is a fixed vorticity supported in $(\frac12,1)$ whose potential has the slope one at $r=1$, and $m_R$ is the slope of $T^{-1}(\chi_RW_\hh)$. So $\hh_R$ is solenoidal and no-slip. (A cut of the velocity would not be solenoidal.) The sum of the terms with $w_*$, together with the rings $R>\frac1{16}$, is a field whose scalars vanish for $r<\frac1{32}$, and \cref{prop:packet} applies to it.

In the variables \eqref{ring} of the ring $R$ we write $\hh_R=R\hh^\circ$. Let $\delta_R=\delta_R(n,l)$ be the number that corresponds to $c_\al$ for $\hh^\circ$. For $|n|\ge2$ Hardy's inequality gives $\sum_R\delta_R^2\le Cc_\al^2$. For $|n|\le1$ a component of the vorticity of index $0$ need not vanish at the axis, and the critical Hardy inequality gives only
\begin{equation}\label{hardy}
 \textstyle\sum_{R\ge R_0}\delta_R^2\le C\log^2(2/R_0)\,c_\al^2 .
\end{equation}
This logarithm is necessary, because the vorticity of an $H^2$ field need not be bounded. For $R\ge\nu^{10}$ it is a part of $\Lambda$. For smaller rings it is not, and it must be compensated by a positive power of the radius.

The parameter that compares viscosity with shear on the ring $R$ is $\nu'/l'=\nu/(lR^4)$. We say that a field is \emph{local on the ring $\rho$ with the constant $\mathsf d$} if it satisfies (P1)--(P3) and (P6) in the variables of the ring $\rho$ with $d=\mathsf d$ and with the envelope of the ring $\rho$. In these bounds $l'\in(0,\infty)$.

\begin{theorem}[packets on rings]\label{thm:packetring}
There are absolute constants $C,c_1,C_1>0$ and $\nu_0$ such that the following holds for $\nu\le\nu_0$, for all modes with $l\ne0$ and all $R\le\frac1{16}$. Let $v_R$ be the flat solution with the datum $\hh_R$, $p_R=(1+n^2+l^2R^2)^{1/2}$. If $p_R\ge C_1\ellnu$ or $\nu\le lR^4$, there is a solenoidal no-slip field $P_R$ with $P_R(0)=\hh_R$ as follows.
\begin{enumerate}[label=(\alph*)]
\item For $\frac R4\le r\le4R$ it is local with the constant $C\delta_R$.
\item On a ring $\rho\ge4R$, and $n\ne0$, it is local with the constant $C\e^{-c_1p_R}(R/\rho)^{9/10}\delta_R$.
\item For $r\le\frac R4$, $n\ne0$, let $H_0$ be the regular solution of $TH_0=0$, $H_0=x^{|n|}(1+O(l'^2x^2))$, $x=r/R$. In the variables of the ring $R$ the potential is $A(\tau)H_0+\Phi^{\rm loc}$ with $\tau=lR^2t$ and
\begin{equation}\label{pq:A}
 \sup_\tau(1+\tau)|A|\le C\e^{-c_1p_R}\delta_R ,\qquad\n{(1+\tau)A}_{L^2_\tau}\le C\e^{-c_1p_R}\delta_R\ \text{ for }|n|=1 .
\end{equation}
On each ring $\rho\le\frac R4$ the field without the part $A(\tau)H_0$ of the potential, and without the part $\Omega_A$ of $\Omega$ that it generates, is local with the constant $C\e^{-c_1p_R}(\rho/R)\,\delta_R$. In the units of the ring $\rho$, with $g=R/\rho$, $|\Omega_A|$ and $|r\pa_r\Omega_A|$ are at most $\min(gT',(l'g)^{-1})$, and $|(r\pa_r)^{1+j}\Omega_A|\le(l'g)^{-1}(1+l'T')^j$, $j=1,2$, with the same factor $C\e^{-c_1p_R}\delta_R$.
\item With $P_R=0$ in the other cases ($p_R\le C_1\ellnu$ and $\nu\ge lR^4$),
\begin{equation}\label{pq:cost}
 N^\flat(v_R-P_R)\le C\,R^{1/2}\delta_R\times\begin{cases}\bigl(\frac\nu{lR^4}\bigr)^{1/3}\e^{-c_1p_R},&\nu\le lR^4,\ p_R\le C_1\ellnu,\\ \nu\,\e^{-c_1p_R},&p_R\ge C_1\ellnu,\\ p_R^C,&P_R=0.\end{cases}
\end{equation}
\end{enumerate}
For $n=0$ the field on the ring $R$ and on the rings $\rho\ge4R$ is not larger than a local packet with $|n|=1$. For $r\le\frac R4$ it has an axial velocity that is constant across the ring up to the factor $1+O(l^2r^2)$ and has the bound \eqref{axis} below.
\end{theorem}

The proof is in Part XQ of the supplement. We write
\begin{equation}\label{vPw}
 v=P+w,\qquad P=\sum_RP_R,\qquad w=\sum_R(v_R-P_R).
\end{equation}
On the ring $\rho$ the field $P$ is the sum of a local packet and of the \emph{inner part} $F$ of the packets of larger rings. For $|n|=1$ the field $F$ is a horizontal velocity that is constant across the ring up to the factor $1+O(l'^2)$, and it generates a streak. At the axis
\begin{equation}\label{axis}
 |v(t,0)|\le C\sum_R R\,\delta_R\min\bigl(1,(lR^2t)^{-1}\bigr)\e^{-clR}\le C\min\bigl(l^{-1},(lt)^{-1/2}\bigr)\sup_R\delta_R .
\end{equation}

\begin{remark}\label{rem:w}
The small number in \eqref{pq:cost} is $\lam'l'^{-1/3}$ and not $\lam'$. So near the axis $N^\flat(v-P)$ can be as large as $\Lambda\lam R^{-5/6}l^{-1/3}$, and at $R=(\nu/l)^{1/4}$ this is $(\nu/l)^{1/8}$. Away from the axis $w$ may be counted as a part of the remainder $D$. Near the axis this is not possible, because $N^\fl(D)=O(|\eps|\lam)$ is needed there. Therefore $w$ is treated as a part of the \emph{first-order} field.
\end{remark}

\begin{lemma}[sizes of $w$ on a ring]\label{lem:w}
Let $n\ne0$, $p_R\le C_1\ellnu$, $\nu\le lR^4$, and $w=v_R-P_R$ in the variables of the ring $R$. Put $\epsilon=(\nu'/l')^{1/3}$, $\Theta'=(l'\epsilon)^{-1}$, $e_w=(\nu'T')^{1/2}$ for $T'\le\Theta'$ and $e_w=\epsilon$ for $T'\ge\Theta'$. Then up to the factor $\Lambda\delta_R$
\begin{gather*}
 \n{W_w}+\n{(\Phi_w',k\Phi_w)}+\n{\Phi_w''}\le e_w,\qquad\n{(\Phi_w',k\Phi_w)}_{L^2(0,T')}\le\min(T'^{1/2},l'^{-1/2})\,e_w,\\
 \n{\Omega_w}\le e_w\max\bigl(1,\min(T',1/l')\bigr),\qquad\n{\pa_x\Omega_w}\le e_w\max(1,T')\quad(T'\le\Theta').
\end{gather*}
For $\nu\ge lR^4$, where $P_R=0$, the same holds with $\Theta'=1/\nu'$, $e_w=\min(1,(\nu'T')^{1/2})$ for $v_R$ minus its datum, and $e_w=1$ for $v_R$. On the other rings $\rho$ the field has the sizes of the field of the ring $\rho$ with the additional factors $(R/\rho)^{1/3}$ for $\rho\ge R$ and $(\rho/R)^{1/2}$ for $\rho\le R$, except for a velocity of index $0$ ($|n|=1$, $\rho\le R$), which is constant across the ring and not larger than \eqref{axis}.
\end{lemma}

The proof is in Part XQ of the supplement, Sections 5 and 6.

\section{Linear estimates for the flat problem}\label{sec:linear}

This section contains the estimates for the flat evolution \eqref{flat} that are not in \CMWZ. The coordinate errors need a stronger bound of the Hessian at high angular frequencies (\cref{sec:tb4}), also on rings near the axis (\cref{sec:ax2,sec:co4}). The products of fields from different rings need the decay of a solution away from the ring of its sources (\cref{sec:ax3,sec:co5}) and the size of the part of the velocity that does not decay towards the axis (\cref{sec:tc3}). Throughout, $V$ is the flat no-slip solution of one mode $(n,l)$, $l\ne0$, with zero data, and $\mathfrak n$ is the sum of the costs of its sources.

\subsection{The Hessian of flat solutions}\label{sec:tb4}

\emph{Why more is needed.} Let $h=\nu\tau$. For a flat solution $w$ the error $(\A_\tau-\A_0)w$ contains $\nu K\nabla^2w$, where $K$ is one of the coefficients in \eqref{K}, and the same with the viscous pressure. In \eqref{G} the Hessian has the factor $(\nu L^2)^{1/3}$. In the axial component the weight of $Y^\fl$ is $m_{n,l}rL$. If $K_j$ with $j\simeq p$ moves the angular index $n'\simeq p$ to $n\simeq1$, the quotient $m_n/m_{n'}$ is $p^\gamma$. So we need a factor of the size $\min(h^{3/4}p,p^{-1/2})$, and this can be larger than $(\nu L^2)^{1/3}$. This is the reason for the weight $\bb$ in \eqref{b}. Note that
\begin{equation}\label{tb:bM}
 \bb\le\min\bigl(1,(\nu/L)^{1/3}p,(\nu p^2/L)^{1/8}\bigr)=:\be_{\rm M}\qquad\text{for all }p,
\end{equation}
since $\min(xp,p^{-1/2})\le(xp)^{1/3}p^{-1/3}=(\nu/L)^{1/8}$ for $x=(\nu/L)^{3/8}$.

\begin{lemma}\label{lem:tb2}
Let $\nu L^2\le2$. For $K$ as in \eqref{K} and every $\tau$,
\[
 \n{\M(Kg)}_Y\le\Lambda e\,\mathsf w_L(\tau)^{1/2}\,\n{\max\bigl(\bb,(\nu L^2)^{1/3}\bigr)\M g}_Y ,
\]
and the same with $Z$ in place of $Y$. So for a flat solution $w$ the $L^2_\tau Y^\fl$ norm of $(\A_\tau-\A_0)w$, with the exponential weight of $N$, is at most $\Lambda e\nu^{1/2}$ times the sum of \textup{(N1)} and \textup{(N2)} in \cref{def:N} for $w$.
\end{lemma}
\begin{proof}
Let first $h=h_L:=(\nu/L)^{1/2}$, that is $\tau=(\nu L)^{-1/2}$. By \eqref{K} and \cref{lem:sum} (with a sum over $n$ only) the claim is a linear program in the logarithms of the three angular sizes, of $L$ and of $1/r$, with the weights $\max(1,|n|,rL)$ and $rL$ of the two components. It belongs to the group ``coefficients'' in \cref{sec:counts}. The value is at most $0$ for $\si=0$ and for $\si=1$. For $h\le h_L$ the bounds \eqref{K} are smaller. For $h\ge h_L$ they are larger by at most the factor $(h/h_L)^{3/4}=((\nu L)^{1/2}\tau)^{3/4}$. For $L\le\lam^{-1}$ this is at most $C\mathsf w_L^{1/2}$. For $L>\lam^{-1}$ it is at most $C(\lam L)^{3/8}\mathsf w_L^{1/2}$, and the factor $(\lam L)^{3/8}$ is included in the row.

For the second claim recall from \pP{Lemma 20.9} that
\[
 (\A_\tau-\A_0)w=\Pi_\tau\bigl[(B_\tau-B_0)w+(H_\tau-I)\nabla p_{\rm d}+(H_\tau-I)\nabla p_\Phi\bigr].
\]
Here $p_{\rm d},p_\Phi$ are the pressures of the flat operator. They are given by modal estimates, so the viscous part satisfies $\n{\bb'\nabla p_{\rm d}}_{Z^\fl}\la\nu\n{\bb'\nabla^2w}_{Y^\fl}$ for every weight $\bb'(n,l)$. The term with the shear pressure $p_\Phi$ is bounded in \cref{lem:an4} by $Ce\,\nu^{1/2}\tau\cdot\nu^{1/2}L\n\Phi_{Z^\fl}$, and the factor $\nu^{1/2}\tau$ is absorbed by the exponential weights.
\end{proof}

If $\bb\le(\nu L^2)^{1/3}$, the bound of the Hessian in \pP{(20.6), (18.1), (19.2)} is enough. So let
\begin{equation}\label{tb:reg}
 \nu L^2\le2,\qquad p\ge\nu^{-1/24}L^{25/24}.
\end{equation}
Then $|n|\simeq p\gg L$ and $\kp\simeq p$ for all $r\in(0,1)$. For $p>\nu^{-1/2}$ the weight is $\bb=\be_{\rm M}$, all sources are forces, and only part (i) of the next lemma is used. It does not need \eqref{tb:reg}.

\begin{lemma}\label{lem:tb3}
Let $V$ be the flat no-slip solution of one mode with zero data, and let $\mathfrak n$ be the sum of the costs of its sources, where the following is added to the costs in \cref{lem:costs}.
\begin{itemize}
\item[(i)] Forces and rough sources $\mathsf q=h_1'+h_2$: nothing. For $p>\nu^{-1/2}$ all sources are of this type.
\item[(ii)] An impulsive source, $p\le\lam^{-3/2}$: $\mathsf a+(1+\mathsf B)\mathsf b$ in place of $\mathsf a+\mathsf b$, where $\mathsf a=\int\n{\mathsf q}dt$, $\mathsf b=\n{\mathsf q}_{L^2_tL^2}$ and $\mathsf B=(\nu^{-1/4}\bb L^{-1/8}p^{-3/8})^{4/3}$.
\item[(iii)] A toroidal source $\chi$: in addition $\nu^{-1/2}\bb\,Lp\,\n\chi_{L^2_tL^2}$.
\end{itemize}
Then $\nu^{1/2}\n{\bb\nabla^2V}_{L^2_tY}\le C\ellnu\,\mathfrak n$. The same holds with $\mathsf w_L$.
\end{lemma}
\begin{proof}
\emph{(i)} A rough source is the force $f_\theta=n\kp^{-2}h_1$, $f_z=lr\kp^{-2}h_1$, $f_r=(b_1h_1-h_2)/(irk^2)$, up to sign. It has no toroidal source, and $\n f_Y\la\n{(h_1,h_2/k)}$. For a force $f$ the estimate $\nu\n{\be_{\rm M}\nabla^2V}_Y\le C\n f_Y$ at each frequency is \cref{lem:an3} for flat coefficients. Use Plancherel's theorem in $t$ and \eqref{tb:bM}.

Now let only $\mathsf q$ and $\chi$ be present, and $p\le\nu^{-1/2}$. By \cref{lem:costs} the solution satisfies \eqref{known}.
By \pP{(5.16)} it remains to bound $\nu^{1/2}\bb\n{W_V'}$ and $\nu^{1/2}\bb L\n{r\kp S\Omega}$. We regard $W_V$ as the clamped solution of the scalar equation with the sources $\mathsf q$, $-ilc\Phi$, $-2\nu nlT\Omega$, and $\Omega$ as the Dirichlet solution with the sources $\chi$, $-2in\kp^{-2}\Phi$, $2\nu nl\kp^{-4}W_V$. At each frequency these solutions are unique, so we can add them.

\emph{(a) Clamped solution with the source $\mathsf q$.} $W=w_D+w_c$, where $w_D$ is the Dirichlet solution and $w_c$ corrects its slope $\hat c(\omega)$. By the energy identity and Minkowski's inequality $\nu^{1/2}\n{D_kw_D}_{L^2_tL^2}\la\mathsf a$, and $\bb\le1$. By the proof of \cref{lem:an5} the vorticity $U_b$ of the boundary layer with the slope $1$ satisfies $\n{D_kU_b}\la A^{3/2}$, $A=p+(\nu/L)^{-1/3}+(|\omega|/\nu)^{1/2}$. So the cost of $w_c$ is
\begin{equation}\label{tb:Ac}
 \nu^{1/2}\bb\,\n{A^{3/2}\hat c}\la\bigl(\nu^{1/2}p+\bb L^{1/2}\bigr)\n{\hat c}+\nu^{-1/4}\bb\,\n{|\omega|^{3/4}\hat c},
\end{equation}
where $\bb p^{3/2}\le p$ was used. By the proof of \cref{lem:costs} (\sref{D}{Lemma 1}), for $p\le\lam^{-3/2}$,
\[
 \n{\hat c}\la L^{-1/2}\mathsf a,\qquad\n{\omega\hat c}\la p^{-1/2}\mathsf b+L^{1/2}p^{-1}\mathsf a+\nu^{1/4}(\mathsf a+\mathsf b).
\]
The first term of \eqref{tb:Ac} is at most $C\mathsf a$. By interpolation the second is at most
\[
 C\nu^{-1/4}\bb\,L^{-1/8}\mathsf a^{1/4}\bigl(p^{-3/8}\mathsf b^{3/4}+L^{3/8}p^{-3/4}\mathsf a^{3/4}+\nu^{3/16}(\mathsf a+\mathsf b)^{3/4}\bigr).
\]
The first part is at most $\mathsf a+\mathsf{Bb}$. For the others use $\bb\le(xp)^\theta p^{-(1-\theta)/2}$, $x=(\nu/L)^{3/8}$. With $\theta=\frac23$ we get $\bb\le(\nu/L)^{1/4}p^{1/2}$, so $\nu^{-1/4}\bb L^{1/4}p^{-3/4}\le1$. With $\theta=\frac13$ we get $\bb\le(\nu/L)^{1/8}$, so $\nu^{-1/16}\bb L^{-1/8}\le1$.

\emph{(b) Curvature.} $f=-ilc\Phi$, $0\le c\le4$, is a source in $L^2_tL^2$. Since $\n\Phi\la p^{-3/2}\J(\Phi)$, we have $\n f\la L^{1/2}p^{-3/2}\mathfrak n$. Let $u$ be the Dirichlet solution at one frequency. The proof of \pP{Lemma 19.1, Steps 1, 3}, with the measure of $T$, gives
\begin{equation}\label{tb:uf}
 (\nu L)^{1/2}\n u+\nu^{1/2}(\nu L)^{1/4}\n{D_ku}+\nu\n{Tu}\le C\n f .
\end{equation}
(The transport term in the last bound is $\nu L\n{ru}\n{u'}\la\n f^2$. The weights in $r$ play no role, because $|n|\ge c\nu^{-1/24}$ is large.) So $u$ costs $\nu^{1/2}\bb\n{D_ku}\la\bb(\nu L)^{-1/4}L^{1/2}p^{-3/2}\mathfrak n\le\mathfrak n$.

For the slope $\hat c=\int uha\,dr$, $Th=0$, $h(1)=1$, $|ha|\la\e^{-cp\vs}$, we use duality. \emph{Claim: let $v$ be the Dirichlet solution of the adjoint equation with a source $|g|\le\e^{-cp\vs}$. Then $\n v\le C\ellnu^{1/2}L^{-1}\delta_\nu^{-1/2}$, $\delta_\nu=(\nu/L)^{1/3}$.} Let $r_c=\max(0,\min(1,(1+\omega/l)^{1/2}))$. Then $|\omega+lW|\ge cL|r-r_c|(r+r_c)$, with a fixed sign on each side of $r_c$. For $r<\frac12$ the source is at most $\e^{-c\nu^{-1/24}}$, and \eqref{tb:uf} suffices for this part. So let $g=0$ there.

Let first $r_c\ge\frac14$. Put $Z^2=\int_{|r-r_c|>\delta_\nu}|r-r_c||v|^2$, $z=\n v_{L^2(|r-r_c|<\delta_\nu)}$, $G=\int|g||v|$. Then $G\la\ellnu^{1/2}Z+\delta_\nu^{1/2}z$, and $\nu\n{v'}^2\la G$ (the exponential rate $\gamma'\le c(\nu L)^{1/2}$ is absorbed by the next two estimates). Test with a smooth sign of $r-r_c$ of the width $\delta_\nu$:
\[
 LZ^2\la G+\nu\delta_\nu^{-1}\n{v'}\n v,\qquad z^2\la\delta_\nu^{-1}Z^2+\delta_\nu^2\n{v'}^2\la\delta_\nu^{-1}Z^2+(L\delta_\nu)^{-1}G .
\]
Since $\nu=L\delta_\nu^3$ and $\n v\la\delta_\nu^{-1/2}Z+z$, the middle term is at most $L^{1/2}G^{1/2}(CZ+C(G/L)^{1/2})$. So $LZ^2\la G$, $z^2\la(L\delta_\nu)^{-1}G$, and $G\la\ellnu^{1/2}(G/L)^{1/2}$, that is $G\la\ellnu/L$, and $\n v^2\la(L\delta_\nu)^{-1}G$. This proves the claim for $r_c\ge\frac14$.

If $r_c<\frac14$, the potential is at least $cL$ on $r>\frac38$. Use a cutoff to this region and \eqref{tb:uf} with $\n g\la p^{-1/2}$ for the commutator. This gives $\n v^2_{L^2(r>3/8)}\la L^{-2}p^{-1}+\nu^{-1/4}L^{-7/4}p^{-1}$, which is smaller than $L^{-2}\delta_\nu^{-1}=\nu^{-1/3}L^{-5/3}$. For $r<\frac38$ the function $v$ solves the equation with the source $\nu[T,\chi]v$, whose norm is at most $C\nu^{1/2}(p^{-1/2}\n v_{L^2(r>3/8)})^{1/2}$ up to smaller terms, and \eqref{tb:uf} gives a smaller bound again.

Hence $|\hat c|\la\ellnu^{1/2}L^{-1}\delta_\nu^{-1/2}\n{\hat f}$. Multiply the equation by $ha$ and integrate. Since $L|Wha|\la Lp^{-1}\e^{-c'p\vs}$ and $\int(Tu)ha=u'(1)$,
\[
 |\omega\hat c|\la\bigl(\ellnu^{1/2}p^{-1}\delta_\nu^{-1/2}+p^{-1/2}+\nu^{1/8}L^{-1/8}\bigr)\n{\hat f},
\]
where the last term is $\nu|u'(1)|\la\nu(\n{D_ku}\n{Tu})^{1/2}+\dots$ from \eqref{tb:uf}. Insert this in \eqref{tb:Ac} with $\n f\la L^{1/2}p^{-3/2}\mathfrak n$. In logarithms to the base $\lam^{-1}$, with $l,p$ now the logarithms of $L,p$ and with $\log\bb\le-\frac98-\frac38l+p$, the three parts of the last term of \eqref{tb:Ac} are at most
\[
 \tfrac18+\tfrac l{24}-\tfrac54p,\qquad-\tfrac14-\tfrac l{12}-\tfrac78p,\qquad-\tfrac{17}{32}-\tfrac{17}{96}l-\tfrac12p ,
\]
and the first two terms of \eqref{tb:Ac} are at most $-1-\frac l3-\frac p2$ and $-\frac58-\frac5{24}l-\frac p2$. By \eqref{tb:reg}, $p\ge\frac18+\frac{25}{24}l$. So all five numbers are at most $-\frac1{32}$, and a power of $\nu$ absorbs the logarithms.

\emph{(c) Viscous coupling.} $2\nu nlT\Omega$ is a rough source with $\nu^{-1/2}\n{(h_1,h_2/k)}\la\nu^{1/2}L\,\n{nD_k\Omega}\le\mathfrak n$. Here $\bb$ is allowed by the proof of \cref{lem:an5}. This finishes $W_V'$.

\emph{(d) The toroidal scalar, sources $\chi$ and $2\nu nl\kp^{-4}W_V$.} By \pP{Lemma 19.1, Step 3}, $\nu\n{r\kp S\Omega}\la\n{r\kp\chi}$. This is (iii). For the second source it gives $\nu^{-1/2}\bb Lp\cdot\nu Lp^{-3}\n{W_V}\la\nu^{1/4}L^{7/4}p^{-2}\mathfrak n\le\mathfrak n$.

\emph{(e) The lift-up source $\chi=-2in\kp^{-2}\Phi$.} Here (iii) alone is not sufficient. Work at one frequency, $(Q-\nu S)\Omega=\chi$ with $Q=-\gamma'+i(\omega+lW)$. Let $r_c=\max(0,\min(1,(1+\omega/l)^{1/2}))$ and $\delta_a=(\nu/L)^{1/4}$, and
\[
 \varrho=(\nu/(Lr_c))^{1/3}\ \text{ if }r_c\ge\delta_a,\qquad\varrho=2\delta_a\ \text{ if }r_c<\delta_a .
\]
So $\varrho\le r_c$ in the first case, and always $|Q|\ge cL|r-r_c|(r+r_c)$. Let $\zeta=1$ for $|r-r_c|\le\varrho$ and $\zeta=0$ for $|r-r_c|\ge2\varrho$. Put $\Omega_2=(1-\zeta)\chi/Q$. Since $\chi(1)=0$, $\Omega-\Omega_2$ vanishes at the wall, also if the critical layer touches it. It has the source $\zeta\chi+\nu S\Omega_2$. By (d),
\begin{equation}\label{tb:split}
 \nu\n{r\kp S\Omega}\la\n{r\kp\,\zeta\chi}+\nu\n{r\kp S\Omega_2}.
\end{equation}
Since $\Phi(0)=0$ and $1/k\simeq r/p$, integration of $2|\Phi\Phi'|\le k^{-1}|D_k\Phi|^2$ gives
\begin{equation}\label{tb:phis}
 |\Phi(r)|\le Cr^{1/2}p^{-1}\J(\Phi),\qquad\n{\Phi/r}\le Cp^{-3/2}\J(\Phi),\qquad\n{\Phi'}\le Cp^{-1/2}\J(\Phi).
\end{equation}
The first term of \eqref{tb:split} is at most $C\n{r\Phi}_{L^2(|r-r_c|<2\varrho)}\la(r_c+\varrho)^{3/2}\varrho^{1/2}p^{-1}\J(\Phi)\la(\nu/L)^{1/6}p^{-1}\J(\Phi)$. In $S\Omega_2$ the terms with $k^2\Phi$ cancel: with $\Omega_2=\varphi\Phi$, $\varphi=-2in(1-\zeta)\kp^{-2}Q^{-1}$,
\[
 S\Omega_2=\varphi\,(W_V-b_1\Phi')+2\varphi'\Phi'+\varphi''\Phi+s_1(\varphi\Phi)'+O(r^{-2})\varphi\Phi .
\]
On the support of $1-\zeta$ a derivative of $\varphi$ costs $\rho^{-1}=C(|r-r_c|^{-1}+r^{-1})$, and $b_1,s_1=O(1/r)$. So
\[
 \nu\,|r\kp S\Omega_2|\la\frac{\nu\,r}{L|r-r_c|(r+r_c)}\bigl(|W_V|+\rho^{-1}|\Phi'|+\rho^{-2}|\Phi|\bigr).
\]
The factor in front is at most $C(\nu/L)\varrho^{-1}\le C(\nu/L)^{2/3}$. For $r\le r_c/2$, and for all $r$ in the case $r_c<\delta_a$, we have $\rho\simeq r$ and the factor is at most $C\nu r/(L\max(r,r_c)^2)$. With \eqref{tb:phis} these parts of the last two terms are at most $C(\nu/L)^{1/2}p^{-1/2}\J(\Phi)$. Where $r\ge r_c/2$, $r_c\ge\delta_a$, we have $\rho\simeq\min(r,|r-r_c|)$. There the term with $\Phi'$ is at most $C\nu L^{-1}\varrho^{-2}p^{-1/2}\J(\Phi)\le C(\nu/L)^{1/3}p^{-1/2}\J(\Phi)$. The term with $\Phi$ is at most
\[
 C\frac\nu L\Bigl\|\frac{r^{1/2}}{|r-r_c|^3}\Bigr\|_{L^2(|r-r_c|>\varrho)}p^{-1}\J(\Phi)\la\frac\nu L\bigl(r_c^{1/2}\varrho^{-5/2}+\delta_a^{-2}\bigr)p^{-1}\J(\Phi)\la(\nu/L)^{1/6}p^{-1}\J(\Phi).
\]
Altogether
\begin{equation}\label{tb:lift}
 \nu\n{r\kp S\Omega}\le C\bigl[(\nu/L)^{1/6}p^{-1}+(\nu/L)^{1/3}p^{-1/2}\bigr]\J(\Phi)+C(\nu/L)^{2/3}\n{W_V}.
\end{equation}
Multiply by $\nu^{-1/2}\bb L$ and use \eqref{known}. The three terms are at most $\mathfrak n$ times
\[
 \nu^{-1/3}L^{1/3}p^{-1}\bb\le\nu^{1/24},\qquad\nu^{-1/6}L^{1/6}p^{-1/2}\bb\le\nu^{1/12},\qquad\nu^{-1/12}L^{1/12}\bb\le\nu^{1/24}.
\]
For the first use $\bb\le xp$ with $x=(\nu/L)^{3/8}$, for the second $\bb p^{-1/2}\le\min(xp^{1/2},p^{-1})\le x^{2/3}=(\nu/L)^{1/4}$, and for the third $\bb\le(\nu/L)^{1/8}$.
\end{proof}

\subsection{The Hessian near the axis}\label{sec:ax2}

On a ring $r\simeq R$ near the axis the weight must contain a factor $R$, because the coefficients are smooth there. Put
\begin{equation}\label{ax:bR}
 \bb_R=\min\bigl((\nu/L)^{3/8}R^{-1/2}n,\;R\,n^{-1/2}\bigr).
\end{equation}

\begin{lemma}\label{lem:axH}
Let $V$ be a flat no-slip solution of one mode with zero data and $\mathfrak n$ the sum of the costs of its sources as in {\rm\cref{lem:tb3}}. A toroidal source $\chi$ has in addition the cost $\nu^{-1/2}\bb_RL\n{r\kp\chi}_{L^2_tL^2(R/2<r<4R)}$. Let $\nu L^2\le2$, $n\ge\nu^{-\delta'}$ with a fixed $\delta'>0$, and $0<R\le\frac1{16}$. Then
\begin{equation}\label{ax:H}
 \nu^{1/2}\bigl\|\max\bigl(\bb_R,(\nu L^2)^{1/3}\bigr)\nabla^2V\bigr\|_{L^2_tY(R<r<2R)}\le C_{\delta'}\,\mathfrak n ,
\end{equation}
and the same with $\mathsf w_L$. The constant does not depend on $R$.
\end{lemma}
\begin{proof}
The bound with $(\nu L^2)^{1/3}$ is \pP{(20.6)}. If $n\le LR$, then $\bb_R\le(\nu/L)^{3/8}R^{1/2}L\le\nu^{3/8}L^{5/8}\le(\nu L^2)^{1/3}$. So let $n\ge LR$. Then $\kp\simeq n$ for $r\le8R$, and $\kp\ge n$ for all $r$. Put $x=(\nu/L)^{3/8}$. For $0\le\theta\le1$ we have $\bb_R\le x^\theta n^{(3\theta-1)/2}R^{1-3\theta/2}$, in particular
\begin{equation}\label{ax:interp}
 \bb_R\le1,\qquad \bb_R\le(\nu/L)^{1/4}n^{1/2},\qquad\bb_R\le(\nu/L)^{1/8}R^{1/2},\qquad n^{-1/2}\bb_R\le(\nu/L)^{1/4}.
\end{equation}
($\theta=0,\frac23,\frac13$, and the last one is the second again.) With the toroidal vorticity ${W_V}=T\Phi$ we use \eqref{known}.
As in the proof of \cref{lem:tb3}, it remains to bound $\nu^{1/2}\bb_R\n{{W_V}'}$ and $\nu^{1/2}\bb_RL\n{r\kp S\Omega}$ on the ring.

\emph{Step 1: ${W_V}'$.} Here no localization is needed. Forces, rough sources and the viscous coupling give $\nu^{1/2}\n{D_kw}\la\mathfrak n$ for the Dirichlet solution $w$, by the energy identity, and $\bb_R\le1$. The same holds for an impulsive source, with the cost $\mathsf a$. For the curvature source $f=-ilc\Phi$ we have $\n\Phi\la n^{-3/2}\J(\Phi)$, since $\kp\ge n$ and $k\ge n$, so $\n f\la L^{1/2}n^{-3/2}\mathfrak n$. By \eqref{tb:uf} the Dirichlet solution $u$ has
\[
 \nu^{1/2}\bb_R\n{D_ku}\la\bb_R(\nu L)^{-1/4}L^{1/2}n^{-3/2}\mathfrak n\le n^{-1}\mathfrak n .
\]
The solution ${W_V}$ differs from the sum of these Dirichlet solutions by $\hat c\,U_b$, where $U_b$ solves the homogeneous equation, $\hat c$ and $U_b$ depend on the frequency $\omega$, and $\n{\hat c(\omega)U_b(\omega)}_{L^2_\omega L^2}\le\nu^{-C}\mathfrak n$ by \eqref{known} and the bounds of the Dirichlet solutions. All constants below are uniform in $\omega$. This term is small for $r\le\frac12$: let $\chi$ be a cutoff with $\chi=1$ for $r\le a$ and $\chi=0$ for $r\ge a'$. Then $\chi U_b$ has the source $-\nu[T,\chi]U_b$, which is a rough source with $h_1=O(\nu|\chi'U_b|)$ and $h_2=O(\nu(|\chi''|+|\chi'|)|U_b|)$. The estimate for rough sources, which allows the rate in $\mathsf w_L$, gives $\n{D_k(\chi U_b)}\le C_{a,a'}\n{U_b}_{L^2(a<r<a')}$, so $\n{U_b}_{L^2(r<a)}\le C_{a,a'}n^{-1}\n{U_b}_{L^2(r<a')}$. With $M$ steps between $\frac34$ and $\frac12$ we get the factor $C_Mn^{-M}\le C_M\nu^{\delta'M}$, and $M$ can be as large as we want. (We do not use the maximum principle, because it does not allow the weight $\mathsf w_L$.) In particular the factor $\mathsf B$ of \cref{lem:tb3} (ii), which comes from the wall, does not appear.

\emph{Step 2: $S\Omega$ with the sources $\chi$ and $2\nu nl\kp^{-4}{W_V}$.} By \pP{Lemma 19.1, Step 3} $\nu\n{r\kp S\Omega}\la\n{r\kp\chi}$ on $(0,1)$. For the second source
\[
 \nu^{-1/2}\bb_RL\cdot\nu nL\n{r\kp^{-3}{W_V}}\la\nu^{1/4}L^{7/4}n^{-2}\bb_R\,\mathfrak n .
\]
We may assume $\bb_R\ge(\nu L^2)^{1/3}$, so $n\ge\nu^{-1/24}L^{25/24}R^{1/2}$, and $\bb_R\le R$. The right side is at most $(\nu/L)^{1/3}\mathfrak n$. For a general $\chi$ use in addition the cutoff of Step 3.

\emph{Step 3: the lift-up source $\chi=-2in\kp^{-2}\Phi$.} Work at one frequency, $(Q-\nu S)\Omega=\chi$, $Q=-\gamma'+i(\omega+lW)$. Let $\eta$ be a cutoff, $\eta=1$ on $(R,2R)$, $\eta=0$ outside $(R/2,4R)$. Then
\[
 (Q-\nu S)(\eta\Omega)=\eta\chi-\nu[S,\eta]\Omega ,\qquad \n{r\kp\,\nu[S,\eta]\Omega}\la\nu n\n{D_k\Omega}_{L^2(R/2<r<4R)}\la\nu^{1/2}L^{-1}n^{-1}\mathfrak n ,
\]
since $R^{-1}\la k$. So the commutator costs $\nu^{-1/2}\bb_RL\cdot\nu^{1/2}L^{-1}n^{-1}\mathfrak n\le n^{-1}\mathfrak n$. All norms below are taken on $R/2<r<4R$. Let $r_c=\max(0,\min(1,(1+\omega/l)^{1/2}))$ and $\delta_a=(\nu/L)^{1/4}$, so $|Q|\ge cL|r-r_c|(r+r_c)$. By the proof of \cref{lem:tb3} (e) $|\Phi|\la r^{1/2}n^{-1}\J(\Phi)$, and $\n{\Phi}\la Rn^{-3/2}\J(\Phi)$, $\n{\Phi'}\la n^{-1/2}\J(\Phi)$.

\emph{(a) $R\le\delta_a$.} By \pP{Lemma 19.1, Step 3} $\nu\n{r\kp S(\eta\Omega)}\la\n{r\Phi}\la R^2n^{-3/2}\J(\Phi)$. The cost is at most $\nu^{-1/2}L^{1/2}R^2n^{-3/2}\bb_R\le(\nu/L)^{-1/2}R^3n^{-2}\le(\nu/L)^{1/4}$.

\emph{(b) $R\ge\delta_a$, and $r_c\le R/4$ or $r_c\ge8R$.} Then $|Q|\ge cLR^2$ on the ring. Subtract $\Omega_2=\eta\chi/Q=\varphi\Phi$. A derivative of $\varphi$ costs $R^{-1}$. As in the proof of \cref{lem:tb3} (e) the terms with $k^2\Phi$ cancel in $S\Omega_2$, so
\[
 \nu\n{r\kp S\Omega_2}\la\frac{\nu}{LR}\bigl(\n{W_V}+R^{-1}\n{\Phi'}+R^{-2}\n\Phi\bigr)\la\frac\nu{LR}\n{W_V}+\frac{\nu}{LR^2}n^{-1/2}\J(\Phi).
\]
With $\bb_R\le R$ the first term costs $\nu^{-1/2}\bb_RL\cdot\nu(LR)^{-1}(\nu L)^{-1/4}\le\nu^{1/4}L^{-1/4}$. With $n^{-1/2}\bb_R\le(\nu/L)^{1/4}$ the second costs at most $(\nu/L)^{3/4}R^{-2}\le(\nu/L)^{1/4}$.

\emph{(c) $R\ge\delta_a$ and $R/4<r_c<8R$.} Let $\varrho=c(\nu/(LR))^{1/3}$, which is at most $cR$, and let $\zeta$ be a cutoff to $|r-r_c|\le2\varrho$ with $\zeta=1$ on $|r-r_c|\le\varrho$. With $\Omega_2=(1-\zeta)\eta\chi/Q$ the function $\eta\Omega-\Omega_2$ has the source $\zeta\eta\chi+\nu S\Omega_2$ and the commutator. First
\[
 \n{r\kp\zeta\chi}\la R\,\varrho^{1/2}\sup|\Phi|\la R^{3/2}\varrho^{1/2}n^{-1}\J(\Phi)\la(\nu/L)^{1/6}R^{4/3}n^{-1}\J(\Phi).
\]
On the support of $1-\zeta$ a derivative of $\varphi$ costs at most $C|r-r_c|^{-1}$ and $|\varphi|\la n^{-1}(LR|r-r_c|)^{-1}$. So
\[
 \nu|r\kp S\Omega_2|\la\frac{\nu}{L|r-r_c|}\bigl(|{W_V}|+|r-r_c|^{-1}|\Phi'|+|r-r_c|^{-2}|\Phi|\bigr),
\]
\[
 \nu\n{r\kp S\Omega_2}\la(\nu/L)^{2/3}R^{1/3}\n{W_V}+(\nu/L)^{1/3}R^{2/3}n^{-1/2}\J(\Phi)+\frac\nu LR^{1/2}\varrho^{-5/2}n^{-1}\J(\Phi),
\]
and the last term is $(\nu/L)^{1/6}R^{4/3}n^{-1}\J(\Phi)$ again. Altogether, up to the commutator,
\begin{equation}\label{ax:liftR}
 \nu\n{r\kp S\Omega}_{L^2(R,2R)}\le C\bigl[(\nu/L)^{1/6}R^{4/3}n^{-1}+(\nu/L)^{1/3}R^{2/3}n^{-1/2}\bigr]\J(\Phi)+C(\nu/L)^{2/3}R^{1/3}\n{W_V} .
\end{equation}
Multiply by $\nu^{-1/2}\bb_RL$, and use $\J(\Phi)\le L^{-1/2}\mathfrak n$, $\n{W_V}\le(\nu L)^{-1/4}\mathfrak n$. With $n^{-1}\bb_R\le(\nu/L)^{3/8}R^{-1/2}$ for the first term, and the last and the third bound of \eqref{ax:interp} for the others, the three terms cost at most
\[
 (\nu/L)^{1/24}R^{5/6},\qquad(\nu/L)^{1/12}R^{2/3},\qquad(\nu/L)^{1/24}R^{5/6}.
\]
\end{proof}

For bounded $n$, where \cref{lem:axH} is not available, \cref{lem:co2} below gives the estimate on a ring.

\subsection{Decay of the potential away from the ring of its source}\label{sec:ax3}

For the rings $\rho\gg R$ one needs a decay in $R/\rho$ for a solution that is generated on the ring $R$. The estimates of \CMWZ\ with the weight $r^{-1/2}$ do not give it. The next lemma gives it for the potential. For $n\ne0$ the curvature term in \eqref{sys} has a favourable sign outside the ring, and this improves the decay.

\begin{lemma}\label{lem:axD}
Let $n\ne0$, $LR\le1$, $(\nu/L)^{1/4}\le R\le\frac1{64}$, and let $V$ be a flat no-slip solution of one mode with zero data, whose sources vanish for $r>2R$. Let $\mathfrak n$ be the sum of their costs, and $\J_\rho(\Phi)=\n{\sqrt\kp D_k\Phi}_{L^2(\rho,2\rho)}$.

(i) At every frequency with $r_c^2:=1+\omega/l\le4R^2$ (also negative), and $\rho\ge4KR$ with an absolute constant $K$,
\[
 L^{1/2}\J_\rho(\hat\Phi)\le C\Bigl(1+\frac{L\rho}n\Bigr)^{3/2}\Bigl(\frac R\rho\Bigr)^{7/6}\hat{\mathfrak n} .
\]
(ii) Let the sources have the form $\e^{-iltW}g$ on a block of length $T\le\lam^{-1}(LR)^{-2/3}$, where $g$ contains the cutoff in time and vanishes at both ends of the block, and $T\pa_tg$ has the same costs as $g$, also after multiplication with $(r/R)^{2j}$, up to $C^j$ with $C<9$. Then in $L^2_t$
\[
 L^{1/2}\J_\rho(\Phi)\le C\Bigl(1+\frac{L\rho}n\Bigr)^{3/2}\Bigl[\Bigl(\frac R\rho\Bigr)^{7/6}+\min\bigl(1,(TL\rho^2)^{-7/12}\bigr)\Bigr]\mathfrak n .
\]

For $n=0$ the factors in (i) and (ii) are $(R/\rho)^{1/2}$ and $(R/\rho)^{1/2}+\min(1,(TL\rho^2)^{-1/4})$, see the proof of \cref{lem:co3}.

Here $\hat{\mathfrak n}(\omega)$ is defined as the left side of \eqref{known} at the frequency $\omega$, because the cost of an impulsive source has no meaning at one frequency. By Plancherel and \eqref{known} $\n{\hat{\mathfrak n}}_{L^2_\omega}\le C\mathfrak n$, and the proof of (i) uses only this quantity.
\end{lemma}
\begin{proof}[Proof of (i)]
Put $b=r^2-r_c^2$, $c=4n^2/\kp^2\ge0$. Let $K\ge4$. For $r\ge KR$ we have $b\ge\frac34r^2$, and the equations without sources, divided by $-il$, are
\begin{equation}\label{ax:ext}
 b\,{W_V}-\tfrac il(\gamma'+\nu T){W_V}=c\,\Phi-2i\nu n\,T\Omega,\qquad b\,\Omega-\tfrac il(\gamma'+\nu S)\Omega=\frac{2n}{l\kp^2}\Phi+2i\nu n\kp^{-4}{W_V} ,
\end{equation}
where $0\le\gamma'\le c_0(\nu L)^{1/2}$. The operator $T$ is symmetric in $L^2(m\,dr)$, $m=r/\kp^2$, and $S$ in $L^2(r\kp^2dr)$. Let $\psi$ be a cutoff, $\psi=0$ for $r\le KR$ and $\psi=1$ for $r\ge2KR$, and
\[
 a=\tfrac23,\qquad h=\psi^4r^{2a},\qquad g=h/b,\qquad E=\int h|D_k\Phi|^2m\,dr,\qquad Y=\frac\nu L\int g|{W_V}|^2m\,dr .
\]
Multiply the first equation by $-g\bar\Phi$ and integrate. All commutators with $\psi$ come from the test function, and the equation itself is not cut off. Since $\Phi=\Phi'=0$ at $r=1$, there is no boundary term, although ${W_V}(1)\ne0$. The main term is $-\int hT\Phi\bar\Phi\,m$. Its real part is
\[
 \int h|D_k\Phi|^2m-\tfrac12\int(mh')'|\Phi|^2 .
\]
For $h=r^{2a}$ we have $\frac12(mh')'/m=a(2a-1+rb_1)r^{2a-2}\le2a^2r^{2a-2}=\frac89r^{2a-2}$, because $rb_1\le1$, and $k^2\ge r^{-2}$. So the real part is at least $\frac19E-CQ$, $Q=\int_{KR}^{2KR}r^{2a}|D_k\Phi|^2m$. The term with $c$ has the same sign. This is the place where the curvature helps.

\emph{The viscous terms.} We have $\int T{W_V}\,g\bar\Phi\,m=\int{W_V}\,T(g\bar\Phi)\,m$ and $T(g\bar\Phi)=g\bar{{W_V}}+2g'\bar\Phi'+(g''+b_1g')\bar\Phi$. The first part contributes $-iY$ up to sign, that is only to the imaginary part. The others are at most
\[
 C\,\frac\nu L\int|{W_V}|\,\psi^2r^{2a-3}\bigl(\psi|\Phi'|+r^{-1}|\Phi|\bigr)m\le CY^{1/2}\Bigl(\frac\nu{L(KR)^4}\Bigr)^{1/2}(E+Q)^{1/2}\le CK^{-2}(Y+E+Q).
\]
In the same way the term with $\gamma'$ is at most $C\gamma'L^{-1}(KR)^{-2}(E+Q)\le CK^{-2}(E+Q)$. The imaginary part of the identity gives $Y\le C(E+Q)+(\text{terms with }\Omega)$, since $|\int h'\Phi'\bar\Phi\,m|\le C(E+Q)$.

\emph{The terms with $\Omega$.} Put $G=\int h|\Omega|^2m$ and $Q_\Omega=\int_{KR}^{2KR}r^{2a}|\Omega|^2m$. Multiply the second equation by $g\kp^{-4}\bar\Omega$ and integrate in $r\kp^2dr$. The viscous terms are treated as before, and $\Omega(1)=0$. With $b\ge\frac34r^2$, $\kp\ge n$ we get
\[
 G\le C\Bigl[\frac1{L^2n^2}\int\psi^4r^{2a-4}|\Phi|^2m+\frac{\nu^2}{n^6}\int\psi^4r^{2a-4}|{W_V}|^2m+Q_\Omega\Bigr]\le\frac C{(KR)^2}\Bigl[\frac{E+Q}{L^2n^2}+\frac{\nu L}{n^6}Y\Bigr]+CQ_\Omega .
\]
The coupling in the first equation is
\[
 2\nu n\Bigl|\int\Omega\,T(g\bar\Phi)\,m\,dr\Bigr|\le C(\nu L)^{1/2}n\,\bigl(Y^{1/2}+K^{-2}(E+Q)^{1/2}\bigr)(KR)^{-1}G^{1/2}.
\]
 We have $(\nu/L)^{1/2}R^{-2}\le1$, and $\nu LR^{-2}\le(\nu L^3)^{1/2}\le1$, because $L\le R^{-1}\le(L/\nu)^{1/4}$. So the coupling is at most $CK^{-1}(Y+E+Q)+C\nu Ln^2R^{-2}Q_\Omega$. If $K$ is large, all small terms are absorbed, and
\[
 E+Y\le C\bigl(Q+\nu Ln^2R^{-2}Q_\Omega\bigr).
\]
\emph{Conclusion.} On $KR<r<2KR$ we have $\n{D_k\Phi}\la n^{-1/2}\J(\Phi)\la n^{-1/2}L^{-1/2}\hat{\mathfrak n}$ and $\n\Omega\la Rn^{-3}\nu^{-1/2}L^{-1}\hat{\mathfrak n}$ from \eqref{known}, and $m\simeq rn^{-2}$. So $E\le CR^{2a+1}n^{-3}L^{-1}\hat{\mathfrak n}^2$. On $(\rho,2\rho)$ the quotient of the weights is $\kp/(r^{2a}m)=\kp^3r^{-2a-1}$. This gives (i).

(In the transition zone the viscous terms and the coupling contain $\psi^2|\Phi'|^2$, which is not controlled by $E$. So $Q$ has to contain $|D_k\Phi|^2$.)
\end{proof}
\begin{proof}[Proof of (ii)]
The norms contain the factor $\e^{\gamma(t)}$, $0\le\gamma'\le c_0(\nu L)^{1/2}$, and the Fourier transform is taken after multiplication with it. We have $T\gamma'\le c_0(\nu/L)^{1/6}R^{-2/3}\le c_0$, so $T\pa_t(\e^\gamma g)$ has the same costs as $g$, and we write $g$ for $\e^\gamma g$. For $r_c^2\le9R^2$, also negative, use (i) with $\frac32R$ in place of $R$. Let now $r_c^2>0$ and $r_c\simeq\rho_0\ge3R$. On the support of the sources $r\le2R$, and
\[
 \frac1{i(\omega+lW)}=\frac1{il(r_c^2-r^2)}=\frac1{il\,r_c^2}\sum_{j\ge0}\frac{r^{2j}}{r_c^{2j}} .
\]
An integration by parts in $t$ gives $\widehat{\e^{-iltW}g}=(i(\omega+lW))^{-1}\,\widehat{\e^{-iltW}\pa_tg}$. So at these frequencies $\hat V$ is a sum of the solutions with the sources $r^{2j}\e^{-iltW}\pa_tg$, multiplied by scalars of the size $(L\rho_0^2)^{-1}r_c^{-2j}$. By \eqref{known} for these sources, $L^{1/2}\J(\hat\Phi)$ has the factor $\mu=\min(1,(TL\rho_0^2)^{-1})$ in $L^2$ over $r_c\simeq\rho_0$. For $\rho\le8K\rho_0$ this is enough, because $\mu\le C(TL\rho^2)^{-1}$. For $\rho\ge8K\rho_0$ the proof of (i), with $\rho_0$ in place of $R$, gives the factor $\mu\,(\rho_0/\rho)^{7/6}$. (It may happen that $L\rho_0>1$. But the proof of (i) uses $LR\le1$ only for $\nu LR^{-2}\le1$, and $\nu L\rho_0^{-2}$ is smaller.) This is largest for $\rho_0=\max(3R,(TL)^{-1/2})$. In the first case it is at most $C(R/\rho)^{7/6}$, in the second it is $(TL\rho^2)^{-7/12}$. The sets of frequencies with $r_c\simeq\rho_0$ are disjoint for different dyadic $\rho_0$. So in $L^2_t$ only the largest factor counts, and there is no sum over $\rho_0$.
\end{proof}

The assumption on $T\pa_tg$ is not satisfied by all sources. If a source has only half a derivative in time, the second term is $(TL\rho^2)^{-1/2}$, see \cref{lem:co3}, and only this is used in the counts.

\subsection{The linear estimates on a ring}\label{sec:co4}

The flat estimates of \CMWZ\ hold in the whole pipe and have the rate $(\nu L)^{1/2}$. Away from the axis and the wall a ring has the faster rate $(\nu L^2\rho^2)^{1/3}$, and the better local bounds follow from the global ones. Recall that \eqref{known} holds for all modes with $l\ne0$, also with the weight $\e^{\gamma(t)}$, $0\le\gamma'\le c_0(\nu L)^{1/2}$, and without an exception for bounded $n$.

\begin{lemma}\label{lem:co2}
Let $L\ge1$ and $(\nu/L)^{1/4}\le\rho\le\frac18$. In $L^2_tL^2(\rho,2\rho)$
\[
 (\nu L^2\rho^2)^{1/6}\bigl(\n w+L\n{\kp^2\Omega}\bigr)+\nu^{1/2}\n{D_kw}+\nu^{1/2}{\bb}_\rho L\n{r\kp S\Omega}\le C\bigl(\mathfrak n+\mathfrak n_\rho\bigr),
\]
where $\mathfrak n_\rho$ contains the costs on $(\frac\rho2,4\rho)$ of the sources of $w$: $\int\n{\cdot}dt$ or $\nu^{-1/2}\n{(h_1,h_2/k)}$ for $h_1'+h_2$; of the sources $\chi$ of $\Omega$: $L\int\n{\kp^2\chi}dt$ or $\nu^{-1/2}L\n{\kp^2\chi/k}$; and for the last term on the left in addition $\nu^{-1/2}{\bb}_\rho L\n{r\kp\chi}$. The constant does not depend on $n,l,\rho,\nu$.

In particular, in the variables of the ring the estimates of \cref{lem:tb3} hold for all $l'\ge\lam'^3$, without a lower bound for $n$ and without the factor $\mathsf B$, which comes from the wall. 
\end{lemma}
\begin{proof}
Put $\delta=(\nu/(L\rho))^{1/3}$ and $\mu=(\nu L^2\rho^2)^{1/3}$. Then $\mu=\nu\delta^{-2}=L\rho\delta$, and $\delta\le\rho$, $(\nu L)^{1/2}\le\mu\le L\rho^2$ are all equivalent to $\rho\ge(\nu/L)^{1/4}$. Let $I^*=(\frac\rho2,4\rho)$.

\emph{Step 1. The resolvent on the ring.} Let $u=0$ at the ends of $I^*$ and $(Q-\nu T)u=f+h_1'+h_2$, $Q=-\gamma'+i(\omega+lW)$. Then
\begin{equation}\label{co:res}
 \mu\n u+(\nu\mu)^{1/2}\n{D_ku}\le C\n f+C\nu^{-1/2}\mu^{1/2}\n{(h_1,h_2/k)},\qquad\nu\n{Tu}\le C\n f\ \text{ if }h_1=h_2=0 .
\end{equation}
Let $r_c^2=1+\omega/l$. If $r_c\in(\frac\rho4,8\rho)$, then $|\omega+lW|\ge cL\rho|r-r_c|$. Test with $u$ and with a smooth sign of $r-r_c$ of the width $\delta$ times $u$. With $|u|^2_\infty\le2\n u\n{u'}$ this gives
\begin{align*}
 \mu\n u^2&\le C\nu\n{u'}^2+CL\rho\int_{|r-r_c|>\delta}|r-r_c||u|^2\\
 &\le C\bigl(\nu\n{D_ku}^2+\n f\n u+\nu\delta^{-1}\n{u'}\n u+\n{(h_1,h_2/k)}(\n{D_ku}+\delta^{-1}\n u)\bigr)
\end{align*}
and $\nu\n{D_ku}^2\le\n f\n u+\n{(h_1,h_2/k)}\n{D_ku}+c_0\mu\n u^2$. Since $\nu\delta^{-1}=(\nu\mu)^{1/2}$ and $c_0$ is small, the first bound follows. For the second test with $T\bar u$: the transport term is at most $CL\rho\n u\n{u'}\le CL\rho\,\mu^{-3/2}\nu^{-1/2}\n f^2=C\nu^{-1}\n f^2$. If $r_c\notin(\frac\rho4,8\rho)$, also for $r_c^2<0$, then $|\omega+lW|\ge cL\rho^2\ge c\mu$ with a fixed sign, and the proof is simpler. The same holds for $S$ with its measure $r\kp^2dr$.

In $L^2_t$ this holds by Plancherel's theorem. An impulsive source $q$ costs $\int\n qdt$ for $\mu^{1/2}\n u+\nu^{1/2}\n{D_ku}$: by Minkowski's inequality it suffices to consider initial data $u_0$. The energy identity bounds the second term and $\mu^{1/2}\n u$ for $t\le\mu^{-1}$. Then multiply by a cutoff in time at $t\simeq\mu^{-1}$, which gives the source $f$ with $\n f_{L^2_tL^2}\le C\mu^{1/2}\n{u_0}$.

\emph{Step 2. Localization.} Let $\chi_\rho$ be a cutoff, $\chi_\rho=1$ on $(\rho,2\rho)$, with support in $I^*$. The commutator $\nu[T,\chi_\rho]w$ is a rough source with $|h_1|+|h_2/k|\le C\nu\rho^{-1}|w|$, since $k\ge r^{-1}$. It costs $C\nu^{1/2}\rho^{-1}\n w\le C\nu^{1/2}\n{kw}\le C\mathfrak n$. For $L\kp^2\Omega$ it costs $C\nu^{1/2}\rho^{-1}L\n{\kp^2\Omega}\le C\kp^{-1}\mathfrak n$. The viscous coupling $2\nu nlT\Omega$ is rough and costs $C\nu^{1/2}Ln\n{D_k\Omega}\le C\mathfrak n$. The coupling $2\nu nl\kp^{-4}w$ in the equation of $\Omega$, as a rough source, costs $C\nu^{1/2}L^2n\kp^{-2}\n{w/k}\le CL^2\rho^2n\kp^{-4}\mathfrak n\le C\mathfrak n$.

\emph{Step 3. Curvature and lift-up.} These sources are $f=-ilc\Phi$, $c=4n^2/\kp^2$, for $w$, and $g=-2in\kp^{-2}\Phi$ for $\Omega$. In $L^2$ they are too large by the factor $(L\rho^2/\mu)^{1/2}$, if $n$ is bounded. But they are smooth across the critical layer. On $I^*$
\begin{equation}\label{co:phiinf}
 |\Phi|_\infty\le C\rho^{1/2}\kp^{-1}\J(\Phi),\qquad\n{D_k\Phi}\le C\kp^{-1/2}\J(\Phi),\qquad L^{1/2}\J(\Phi)\le C\mathfrak n .
\end{equation}
Let $\zeta=1$ for $|r-r_c|\le\delta$, $\zeta=0$ for $|r-r_c|\ge2\delta$, and $u_2=(1-\zeta)\chi_\rho fQ^{-1}$. Since $|f/Q|\le Cc\,|\Phi|/(\rho|r-r_c|)$ where $\zeta\ne1$,
\begin{align*}
 \mu^{1/2}\n{u_2}&\le Cc\,\mu^{1/2}\rho^{-1}\delta^{-1/2}|\Phi|_\infty\le Cc\,\kp^{-1}L^{1/2}\J(\Phi),\\
 \nu^{1/2}\n{D_ku_2}&\le C\nu^{1/2}\delta^{-1}\cdot c\rho^{-1}\delta^{-1/2}|\Phi|_\infty+C\nu^{1/2}c\rho^{-1}\delta^{-1}\n{D_k\Phi}\\
 &\le Cc\bigl(\kp^{-1}+(\delta/\rho)^{1/2}\kp^{-1/2}\bigr)L^{1/2}\J(\Phi).
\end{align*}
The rest $u-u_2$ has the sources $\zeta\chi_\rho f$ and $\nu Tu_2$. The second is rough and costs $\nu^{1/2}\n{D_ku_2}$. The first is in $L^2$ and costs
\[
 \mu^{-1/2}\n{\zeta f}\le C\mu^{-1/2}Lc\,\delta^{1/2}|\Phi|_\infty\le Cc\,\kp^{-1}L^{1/2}\J(\Phi).
\]
This proves the bounds of $w$. For $L\kp^2\Omega$ the source is $L\kp^2g$, that is $f$ with $n$ in place of $c$. If $n\le\rho/\delta$, we have $n\kp^{-1}\le1$ and $n\kp^{-1/2}(\delta/\rho)^{1/2}\le1$, and the proof is the same. If $n\ge\rho/\delta$, we use $g$ as a rough source. It costs
\[
 C\nu^{-1/2}Ln\n{\Phi/k}\le C\nu^{-1/2}Ln\,\rho^2\kp^{-5/2}\J(\Phi)\le C\nu^{-1/2}L^{1/2}\rho^2n^{-3/2}\mathfrak n\le C\nu^{-1/2}L^{1/2}\rho^{1/2}\delta^{3/2}\mathfrak n=C\mathfrak n .
\]
\emph{Step 4. The Hessian of $\Omega$.} By the second bound in \eqref{co:res} a source $g$ in $L^2$ costs $\nu^{-1/2}{\bb}_\rho L\n{r\kp g}$. Note ${\bb}_\rho\le1$ and, with $x=(\nu/L)^{3/8}$, ${\bb}_\rho n^{-1/2}\le(x\rho^{-1/2}n^{1/2})^{2/3}(\rho n^{-1})^{1/3}=(\nu/L)^{1/4}$.
\emph{Commutator:} $\nu\rho^{-1}|D_k\Omega|$ costs $C{\bb}_\rho\kp^{-1}\mathfrak n$.
\emph{Viscous coupling:} $\nu^{1/2}{\bb}_\rho L^2\rho n\kp^{-3}\n w\le C{\bb}_\rho L^2\rho^2n\kp^{-4}\mathfrak n$.
\emph{Lift-up:} subtract $\Omega_2=(1-\zeta)\chi_\rho gQ^{-1}$. The source $\zeta\chi_\rho g$ costs at most
\[
 C\nu^{-1/2}{\bb}_\rho L\rho\,n\kp^{-1}\delta^{1/2}|\Phi|_\infty\le C\nu^{-1/2}x\,\rho^{-1/2}n\cdot L^{1/2}\rho^{3/2}n\kp^{-2}\delta^{1/2}\mathfrak n\le C(\nu/L)^{1/24}\rho^{5/6}\mathfrak n .
\]
It remains $\nu S\Omega_2$. With $\Omega_2=\varphi\Phi$ we have $S\Omega_2=\varphi(w-b_1\Phi')+2\varphi'\Phi'+\varphi''\Phi+s_1(\varphi\Phi)'+O(r^{-2})\varphi\Phi$ as in the proof of \cref{lem:tb3} (e), and $|\varphi^{(j)}|\le Cn\kp^{-2}(L\rho)^{-1}|r-r_c|^{-1-j}$ for $|r-r_c|\ge\delta$. So its cost is at most
\begin{multline*}
 C\nu^{1/2}{\bb}_\rho\frac n\kp\bigl(\delta^{-1}\n w+\delta^{-2}\n{D_k\Phi}+\delta^{-5/2}|\Phi|_\infty\bigr)\\\le C\Bigl[{\bb}_\rho+{\bb}_\rho\kp^{-1/2}\Bigl(\frac L\nu\Bigr)^{1/6}\rho^{2/3}+{\bb}_\rho\kp^{-1}\Bigl(\frac L\nu\Bigr)^{1/3}\rho^{4/3}\Bigr](\mathfrak n+\mathfrak n_\rho).
\end{multline*}
For the first term we used $\nu^{1/2}\delta^{-1}=\mu^{1/2}$ and the bound of $w$, on a slightly larger ring. The second is at most $(\nu/L)^{1/12}\rho^{2/3}$, the third at most $(\nu/L)^{1/24}\rho^{5/6}$. If $r_c\notin(\frac\rho4,8\rho)$, take $\zeta=0$. Then $\delta$ is replaced by $\rho$ and everything is smaller. For $n=0$ there is no curvature and no lift-up.
\end{proof}

\subsection{Decay of $V$ outside the ring of its source}\label{sec:co5}

\begin{lemma}\label{lem:co3}
Let $(\nu/L)^{1/4}\le R\le\frac1{64}$, and let $V$ be a flat no-slip solution of one mode with zero data whose sources vanish for $r>2R$ and have the form $\e^{-iltW}g$ on a block of length $T$, with the sum of costs $\mathfrak n$, counted with the supremum in time on the block, and with half a derivative in time: for the projections $P_\theta$ on the time frequencies of the size $\theta\ge T^{-1}$
\begin{equation}\label{co:half}
 \text{the cost of }\e^{-iltW}P_\theta g\text{, counted with }T^{1/2}\n\cdot_{L^2_t}\text{, is at most }C(T\theta)^{-1/2}\,\mathfrak n .
\end{equation}
Then for $R\le\rho\le\frac18$ the norm $N^\fl$ on $(\rho,2\rho)$, with its Hessian part, satisfies
\[
 N^\fl(V;\rho,2\rho)\le C\Bigl[\Bigl(\frac R\rho\Bigr)^{7/6}+\min\bigl(1,(TL\rho^2)^{-1/2}\bigr)\Bigr]\mathfrak n .
\]
For $n=0$ this holds with $\bigl(\frac R\rho\bigr)^{1/2}+\min(1,(TL\rho^2)^{-1/4})$ in the bracket. If $R\sqrt{1+\log n}$ is not small, $C$ contains a power of $\log n$.
\end{lemma}
\begin{proof}[Proof for $n=0$]
There is neither curvature nor lift-up, and $\Omega$ does not depend on $\Phi$. So $w$ and $L\kp^2\Omega$ are generated only on $r\le2R$, and the energy estimates of (b) below, which then contain no term with $\Phi$, hold with any power of $R/\rho$ in place of $(R/\rho)^{7/6}$. The regular solution of $T\cdot=0$ is $\simeq r^2$ and the decaying one is $H_1\simeq\e^{-cLr}$, and $m\simeq r^{-1}$. The integral of $w$ over $s>r$ contains the layer at the wall, so we estimate the layer first. Let $w=w_1+\hat cU$ as in (e). Since the equation of $w$ does not contain $\Phi$, $w_1$, and $w$ on $(2KR,\frac12)$, are bounded by the energy estimates with any power of $R/\rho$. Let $g_0$ be the regular solution of $Tg_0=0$, $g_0(1)=1$, so that $0\le g_0\le Cr^2\e^{-cL}$ for $r\le\frac12$. From $\Phi=\Phi'=0$ at $r=1$ we have for $r_2\in(2KR,3KR)$
\[
 \int_{r_2}^1w\,g_0m\,dr=\bigl[m(\Phi g_0'-\Phi'g_0)\bigr](r_2),
\]
and in the mean over $r_2$ the right side is at most $C\e^{-cL}(|\Phi|+R|\Phi'|)\le C\e^{-cL}R^{1/2}L^{-1/2}\hat{\mathfrak n}$, by $L^{1/2}\J(\Phi)\le\hat{\mathfrak n}$ on this ring. Hence $\delta_1|\hat c|$ has the same bound. Now the potential for $r\ge2KR$ is $H_1(r)\int_0^rs|w|ds$ and a similar integral over $s>r$, up to constants, and with the values on the ring $|\Phi(r)|\le C\e^{-cLr}R^{1/2}L^{-1/2}\hat{\mathfrak n}$. Since $k\simeq r^{-1}$ for $Lr\le1$, this gives $L^{1/2}\J_\rho(\Phi)\le C(R/\rho)^{1/2}\hat{\mathfrak n}$ at the frequencies $r_c^2\le4R^2$. The factor is attained, because $\Phi$ is nearly constant for $R\ll r\ll1/L$. The other frequencies and the parts (c)--(e) are as below, with $(\rho_0/\rho)^{1/2}$ in place of $(\rho_0/\rho)^{7/6}$. Here the product with $\mu(\rho_0)=\min(1,(TL\rho_0^2)^{-1/2})$ is largest for $\rho_0=\max(3R,(TL)^{-1/2})$, and this gives the two terms of the statement.

\end{proof}
\begin{proof}[Proof for $n\ne0$]
We use the notation of \cref{lem:axD}. Let first $\nu L\le R^2$, $r_c^2\le4R^2$ and $\rho\ge4KR$.

\emph{(a) The factor.} Take $h=\psi^4r^{2a}\e^{2\eta Lr}$, $a=\frac23$, $\eta\le\frac1{20}$. Since $rb_1\le1$, we have for $\psi=1$
\[
 \frac{(mh')'}{2mh}\le\frac89r^{-2}+\frac{11}3\eta\frac Lr+2\eta^2L^2\le0.99\,(r^{-2}+L^2)\le0.99\,k^2 .
\]
So the main term is still at least $cE-CQ$. In the viscous terms $|h'|\la(r^{-1}+\eta L)h$ gives the additional factor $(\nu L)^{1/2}(KR)^{-1}\le K^{-1}$. The rest is unchanged. On $(\rho,2\rho)$ the factor $(1+L\rho/n)^{3/2}$ is now multiplied by $\e^{-\eta L(\rho-2KR)}$. If $LR\le1$, the product is bounded. If $LR\ge1$, the factor is $(\kp(\rho)/\kp(R))^{3/2}\e^{-\eta L(\rho-2KR)}\le C$.

\emph{(b) $w=W_V$ and $\Omega$ in $L^2_t$.} Let $E=\int h|D_k\Phi|^2m$, and let $Q$ be the integral of $r^{2a}|D_k\Phi|^2m$ over $KR<r<2KR$. Here we also cut $\psi$ off on $(\frac12,\frac34)$, because $w(1)\ne0$. This costs $\frac\nu L\int|w|^2$ on $(\frac12,\frac34)$, which is a part of $Y\le C(E+Q)$. Multiply the first equation of \eqref{ax:ext} by $q\bar wm$, $q=r^2h/b$. The imaginary part controls $\frac\nu L\int q|D_kw|^2m$, and
\begin{multline*}
 \int r^2h|w|^2m+\frac\nu L\int q|D_kw|^2m\le C\int q\,c|\Phi||w|m+C\nu n\Bigl|\int T\Omega\,q\bar wm\Bigr|\\+\frac{C\nu}L\int_{\psi>0}r^{2a-2}(1+Lr)^2\e^{2\eta Lr}|w|^2m+C(E+Q).
\end{multline*}
Since $qc^2b^{-1}|\Phi|^2\le Cr^{-2}h|\Phi|^2\le Ch|D_k\Phi|^2$ for $n\ne0$, and $c=0$ for $n=0$, the first term is absorbed up to $CE$. In the third term $\frac\nu L(1+Lr)^2r^{-4}\le CK^{-2}$, so the part with $\psi=1$ is absorbed for large $K$. The zone of the cutoff contributes at most $C\frac\nu L\int r^{2a}k^2|w|^2m\le CR^{2a+1}\kp^{-2}L^{-1}\hat{\mathfrak n}^2$ (times $\e^{4\eta LKR}$), by $\nu^{1/2}\n{kw}\le\hat{\mathfrak n}$. The second equation, multiplied by $L^2q\kp^4\bar\Omega m$, gives in the same way
\[
 \int r^2hL^2\kp^4|\Omega|^2m+\nu L\int q\kp^4|D_k\Omega|^2m\le CE+CK^{-2}\int r^2h|w|^2m+(\text{zone of the cutoff}),
\]
because $2n|\Phi|/b\le Cr^{-1}|D_k\Phi|$. The coupling in the first equation is at most $\delta\frac\nu L\int q|D_kw|^2m+C_\delta\nu Ln^2\int q|D_k\Omega|^2m$, and $n^2\le\kp^4$. It is not small, but it has the same order as the term with $c\Phi$, and $E$ is known from (a). So at every such frequency
\[
 \n w+L\n{\kp^2\Omega}+\Bigl(\frac\nu L\Bigr)^{1/2}\rho^{-1}\bigl(\n{D_kw}+L\n{\kp^2D_k\Omega}\bigr)\le C\rho^{-1}L^{-1/2}\Bigl(\frac R\rho\Bigr)^{7/6}\hat{\mathfrak n}\qquad\text{in }L^2(\rho,2\rho).
\]
Let now $|r_c^2|\simeq\rho_0^2$, $\rho_0\ge3R$. The transform of the source at the frequency $\omega$ is $\hat g(\omega+lW,r)$, and $|\omega+lW|=L|r_c^2-r^2|\simeq L\rho_0^2$ on its support. So by \eqref{co:half} the costs have the factor $\mu(\rho_0)=\min(1,(TL\rho_0^2)^{-1/2})$. If $TL\rho^2\le1$, the bracket of the lemma is at least $1$ and the global estimate is enough. Let $TL\rho^2\ge1$. For $\rho\le8K\rho_0$ the factor $\mu$ is enough, because then $\mu(\rho_0)\le C(TL\rho^2)^{-1/2}$, and the sum over these $\rho_0$ is geometric. For $\rho\ge8K\rho_0$ use the proof above with $\rho_0$ in place of $R$ (where $\nu L\rho_0^{-2}\le1$), which gives the additional factor $(\rho_0/\rho)^{7/6}$. Since $\frac76>1$, the product is largest for the largest $\rho_0$, where it is $C(TL\rho^2)^{-1/2}$. So in $L^2_t$ we have this bound with the bracket of the lemma, which we denote by $\mathsf d$.

\emph{(c) The norms.} For $\rho\ge8KR$ all sources vanish on $(\frac\rho2,4\rho)$. The proof of \cref{lem:co2} uses \eqref{known} only on this larger ring: $\nu^{1/2}\rho^{-1}\n w$, $\nu^{1/2}\n{kw}$, $L^{1/2}\J(\Phi)$ and $\nu^{1/2}L\n{\kp^2D_k\Omega}$. By (a) and (b), and $(\nu/L)^{1/2}\le\rho^2$, they are all at most $C\mathsf d\,\mathfrak n$. So \cref{lem:co2} holds with $C\mathsf d\,\mathfrak n$ on the right side. This contains the Hessian part. For the supremum in time let $\chi_\rho$ be a cutoff on $(\frac\rho2,4\rho)$. The energy identity gives
\[
 \sup_t\n{\chi_\rho w}^2+\nu\n{\chi_\rho D_kw}^2_{L^2_tL^2}\le C\int\bigl(Lc|\Phi||w|+\nu\rho^{-2}|w|^2+\nu nL|D_k\Omega|(|D_kw|+\rho^{-1}|w|)\bigr),
\]
and by (b) the right side is at most $C\mathsf d^2\mathfrak n^2$, because $L\cdot\rho L^{-1/2}\cdot\rho^{-1}L^{-1/2}=1$ and $\nu\rho^{-4}L^{-1}\le1$. The same holds for $L\kp^2\Omega$. For $R\le\rho\le8KR$ the lemma is \cref{lem:co2} and the global estimate.

\emph{(d) $\nu L\ge R^2$.} Then $L\ge\lam^{-1}$, because $R^2\ge(\nu/L)^{1/2}$. We may assume $\nu L^3\ge C_0$ with a large $C_0$, since otherwise $\nu L\le C_0^{1/2}R^2$ and (a)--(c) hold with a larger $K$. Then $LR\ge(\nu L^3)^{1/4}\ge C_0^{1/4}$. Use the energy identity for $w$ and $L\kp^2\Omega$ with the weight $h=\min(\e^{2\eta L(r-3R)},\e^{\eta L(1-2r)})$, cut off on $(2R,3R)$ and on $(\frac12,\frac34)$. There $h\le1$, and the cutoff costs at most $C\nu R^{-2}\n w^2\le C\nu\n{kw}^2$, which is known. We have $|h'|\le2\eta Lh$, so the other viscous commutators are absorbed by $\nu k^2\ge\nu L^2$. The lift-up gives the source $2nL\Phi$ in the equation of $L\kp^2\Omega$. To absorb it by $\nu k^2$ one needs $nL\le\eps\nu k^4$, and at $n\simeq Lr$ this is $r\le C\eps\nu L^2$, which does not follow from $\nu L\ge R^2$. So we use $\theta L\kp^2\Omega$ with $\theta=\min(1,c'\nu L^2/r)$ in place of $L\kp^2\Omega$. Since $nL\le Ck^4r/L^2$, we have $\theta nL\le Cc'\nu k^4$, and with $\n{h^{1/2}k^3\Phi}\la\n{h^{1/2}kw}$ (see below) the lift-up is absorbed for small $c'$. We have $|\theta'|\le\theta/r$ and $Lr\ge C_0^{1/4}$, so the derivatives of $\theta$ are absorbed. The viscous coupling has the coefficient $2n\kp^{-2}\theta$ in the equation of $\theta L\kp^2\Omega$, and in the equation of $w$ at most $2n\kp^{-2}\theta^{-1}\le\max\bigl((Lr)^{-1},(c'\nu L^3)^{-1}\bigr)\le\max\bigl(C_0^{-1/4},(c'C_0)^{-1}\bigr)$. It is absorbed if $C_0$ is large after the choice of $c'$. For $n=0$ there is no lift-up. For the elliptic bound let $h_1=\max(h,1)$ with $h$ before the cutoff, $k_*(r)=k(\max(r,2R))$, and test $-w=-T\Phi$ with $h_1k_*^4\bar\Phi$ in $L^2(dr)$. The weight is bounded at the axis, where $k^4$ would not be allowed for $n=1$, and $|b_1|\le r^{-1}\le k$, $|(\log h_1k_*^4)'|\le(2\eta+2/(LR))k$. So the terms with derivatives of the weight are absorbed, and $\n{h_1^{1/2}k_*^2D_k\Phi}\le4\n{h_1^{1/2}kw}$, since $k_*\le k$. Where $h_1=1$ the right side is a part of \eqref{known}. With $\kp^3\ge n^2Lr$ the curvature term is $Lc|\Phi|\le4k|\Phi|$, and the elliptic estimate with the weight $h$ gives $\n{h^{1/2}k\Phi}\la L^{-1}\n{h^{1/2}w}$ up to a part with $h\le1$. So it costs $CL^{-1}\le CC_0^{-1}\nu L^2$. On $(\rho,2\rho)$, $\rho\ge8R$, we have $h\ge\e^{\eta L\rho}$. The factor $\theta^{-1}\le\max(1,Lr/(c'C_0))$ is absorbed by a half of this weight. So $\nu^{1/2}\n{kw}$ and $\nu^{1/2}L\n{\kp^2D_k\Omega}$ are at most $C\e^{-\eta L\rho/4}\mathfrak n$. Compared with $\nu^{1/2}\n{kw}$ the term $(\nu L^2\rho^2)^{1/6}\n w$ of the norm has the additional factor $(L\rho/(\nu L^3))^{1/3}$, and $L^{1/2}\J(\Phi)$ has $(L\rho)^{1/2}(\nu L^3)^{-1/2}$. They are absorbed by the exponential, too. The Hessian part is \cref{lem:co2}, as in (c). This is stronger than the claim.

\emph{(e) The rings at the wall, $\rho\ge\frac18$.} Let $P_{\rho_0}$ be a smooth dyadic partition in $|r_c^2|\simeq\rho_0^2$, where the smallest number is $\rho_0=3R$ and contains all smaller $|r_c^2|$. As in \cref{lem:axD} (ii), $P_{\rho_0}V$ is a solution whose sources have the costs $C\mu(\rho_0)\mathfrak n$, $\mu(\rho_0)=\min(1,(TL\rho_0^2)^{-1/2})$, and $\mu(3R)=1$. For $\rho_0\ge\frac1{64}$ the global estimate gives $N^\fl(P_{\rho_0}V)\le C\mu(\rho_0)\mathfrak n$, and the sum over these $\rho_0$ is at most $C(TL)^{-1/2}\mathfrak n$ if $TL\ge1$. For $TL\le1$ the lemma has no gain and is the global estimate. So let $\rho_0\le\frac1{64}$, and let $V$ stand for $P_{\rho_0}V$, with the costs $\mu\mathfrak n$ and with $\rho_0$ in place of $R$.

\emph{Powers of $k$.} Below we lose powers of $k$, and $k\simeq n+L$ for $r\ge\frac18$. Powers of $L$ are absorbed by $\e^{-\eta L(\rho-2KR)}$. For large $n$ take in (a), (b) the exponent $a=\frac23+C_0\log n$. Then $2a^2\le\frac12n^2$, and the viscous terms are absorbed if $K^2$ is replaced by $K^2(1+\log n)$. This gives the further factor $n^{-2C_0\log 2}$ on $r\ge\frac1{16}$. If $R\sqrt{1+\log n}\ge c$, the lemma holds by the global estimate with the loss of a power of $\log n$. So we have for every $A$, up to such a logarithm, with $\mathsf e=\mu\,(\rho_0)^{7/6}\mathfrak n$
\begin{equation}\label{co:wallin}
 \n{D_k\Phi}_{L^2(\frac1{16},1)}+\n{w}_{L^2(\frac1{16},\frac12)}+\n{D_kw}_{L^2(\frac1{16},\frac12)}(\nu/L)^{1/2}\le C_Ak^{-A}L^{-1/2}\,\mathsf e
\end{equation}
at the frequencies in question, in $L^2_\omega$. The first term is (a), which holds up to the wall. The others are (b).

\emph{The layer.} Let $\delta=(\nu/L)^{1/2}$, and let $U$, $U(1)=1$, be the solution of $bU-\frac il(\gamma'+\nu T)U=0$ that decays from the wall. Since $b\ge\frac34r^2$, it lives on the scale $\delta_1=\min(\delta,k^{-1})$ for $b(1)\simeq1$, $\n U\simeq\delta_1^{1/2}$, $\n{U'}\simeq\delta_1^{-1/2}$. ($|r_c^2|\le1$ here.) Write $w=w_1+\hat cU$, $w_1(1)=0$. With a cutoff $\psi_1$, $\psi_1=0$ for $r\le\frac18$, $\psi_1=1$ for $r\ge\frac14$, multiply the first equation of \eqref{ax:ext}, which $w_1$ solves with the same right side, by $\psi_1^2\bar w_1m$. There is no boundary term, and the real and the imaginary part give
\[
 \n{\psi_1w_1}+\delta\n{\psi_1D_kw_1}\le Ck^A\bigl(\n\Phi+\delta\n{w_1}_{L^2(\frac18,\frac14)}+(\nu L)^{1/2}\n{D_k\Omega}\bigr).
\]
The equation of $\Omega$, multiplied by $\psi_1^2\bar\Omega$, has no boundary term either, and gives $\n\Omega+\delta\n{D_k\Omega}\le Ck^A(L^{-1}\n\Phi+\nu\n w+\delta\n{\Omega}_{L^2(\frac18,\frac14)})$. For $\hat c$ let $g_0$ be the regular solution of $Tg_0=0$, $g_0(1)=1$. Since $\Phi=\Phi'=0$ at $r=1$ and $T$ is symmetric,
\[
 0=\int T(\psi_1\Phi)\,g_0m\,dr=\hat c\int\psi_1U g_0m+\int\psi_1w_1g_0m+\int\bigl(2\psi_1'\Phi'+(\psi_1''+b_1\psi_1')\Phi\bigr)g_0m .
\]
The first integral is at least $ck^{-A}\delta_1$. We insert \eqref{co:wallin} and absorb the small terms. (Their coefficients contain $k^A$, so this needs $k\le\nu^{-c}$ with a small $c$. For larger $k$ the right side of \eqref{co:wallin} is smaller than any power of $\nu$. Then cut the field off on $(\frac1{16},\frac12)$. The commutators are sources which are smaller than any power of $\nu$ times $\mathsf e$, and the global estimate for the part at the wall is enough.) Then
\[
 \n{w_1}+\delta\n{D_kw_1}+\delta_1|\hat c|+L\n\Omega\le C_Ak^{-A}L^{-1/2}\,\mathsf e .
\]
So $\nu^{1/2}\n{kw}\le C\nu^{1/2}\delta_1^{-1/2}L^{-1/2}\mathsf e+C\mathsf e\le C\mathsf e$, and $\nu^{1/2}L\n{\kp^2D_k\Omega}\le C\mathsf e$.

\emph{The Hessian part.} $\nu^{1/2}{\bb}\n{w'}\le C{\bb}\,(\nu^{1/2}\delta_1^{-3/2}+\nu^{1/2}\delta^{-1})L^{-1/2}k^{-A}\mathsf e\le C{\bb}\,\nu^{-1/4}\mathsf e$. The weight ${\bb}$ is at most $Ck^A\nu^{1/3}$, so this is smaller than $\mathsf e$. Let $\Omega_0=2n\Phi/(l\kp^2b)$. It vanishes at the wall, and $\Omega_1=\Omega-\Omega_0$ solves the same equation with the right side $\frac il(\gamma'+\nu S)\Omega_0+2i\nu n\kp^{-4}w$. Hence $\delta^2\n{S\Omega_1}$ is at most $C$ times the norm of this right side (and of the terms at $r\simeq\frac18$), which is at most $k^A(\delta^2\n w+\delta L^{-1}\n\Phi)$. So $\nu^{1/2}{\bb}L\n{S\Omega}\le Ck^A{\bb}\,(\nu^{1/2}\n w+L^{1/2}\n\Phi)\le C\mathsf e$.

\emph{The supremum in time.} On $|r_c^2|\simeq\rho_0^2$ the operator $\pa_t+il$ has the size $L\rho_0^2$. So $\sup_t\n\cdot\le C(L\rho_0^2)^{1/2}\n\cdot_{L^2_t}$ for the velocity, whose $L^2_t$ norm is at most $Ck^{-A}L^{-1/2}\mathsf e$. So the supremum is at most $C\rho_0\,\mathsf e$.

\emph{The sum} over $\rho_0\in[3R,\frac1{64}]$ of $\mu(\rho_0)\rho_0^{7/6}$ is at most $C(R^{7/6}+(TL)^{-1/2})$, and for $n=0$ the same with $\rho_0^{1/2}$ gives $C(R^{1/2}+(TL)^{-1/4})$.
\end{proof}

\subsection{The velocity of index \texorpdfstring{$0$}{0} and short times}\label{sec:tc3}

A vector field with the angular index $|n|=1$ has a Cartesian component of index $0$, which need not vanish at the axis. So a solution generated on a ring $R$ contributes to the horizontal velocity on all smaller rings. The supremum in time of this contribution is not controlled by the norm on the small ring. The next lemma gives its size.

\begin{lemma}[velocity of index $0$]\label{lem:tc1}
Let $|n|=1$, $|l|=L$, $\rho\le1/L$, and let $B$ be a no-slip field of this mode with $w_B=T\Phi$. On $(\rho,2\rho)$ we have $\Phi=A(t)H_0+\Phi^{\normalfont loc}$, where $H_0=r(1+O(L^2r^2))$ is the regular solution of $TH_0=0$,
\begin{gather*}
 \n{(\pa_r,k)\Phi^{\normalfont loc}}_{L^2(\rho,2\rho)}\le C\sum_{\rho'\le4\rho}\Bigl(\frac{\rho'}\rho\Bigr)^{3/2}\rho\,\n{w_B}_{L^2(\rho',2\rho')},\\
 |A|\le C\int_{4\rho}^1\e^{-cLr}\varpi|w_B|\,dr\le CL^{-1/2}\n{\varpi w_B}_{L^2(dr)} ,
\end{gather*}
where $\varpi(r)=\min(1,\kp(1)(1-r))$. The supremum in time of the last norm is a part of the flat estimates \pP{Lemma 19.5}, and the one without $\varpi$ is not, because of the layer at the wall.
Moreover
\begin{equation}\label{tc:A}
 \n A_{L^2_t}\le C\min\bigl((\rho L)^{-1/2},\;\nu^{-1/8}L^{-3/8},\;\nu^{-1/2}L^{-3/2}\bigr)N^\fl(B) .
\end{equation}
For the other $n$ the whole potential has the local size on each ring. If $B=V$ is generated on the ring $R>\rho$, $R\ge(\nu/L)^{1/4}$, by sources with the sum of costs $\mathfrak n$, then also $\sup_t|A|\le\Lambda R^{1/2}\mathfrak n$. If $R\le\rho$, then $\sup_t|A|\le\Lambda\rho^{1/2}\mathsf d\,\mathfrak n$ with the factor $\mathsf d=\min\bigl(1,(R/\rho)^{7/6}+(TL\rho^2)^{-1/2}\bigr)$ of {\rm\cref{lem:co3}} for a source on a block of length $T$.
\end{lemma}
\begin{proof}
Green's function of $T$ with the measure $m\,dr$, $m=r/\kp^2$, is $G(r,s)=cH_0(r_<)H_1(r_>)$, $H_1\simeq s^{-1}\e^{-Ls}$ up to powers of $1+Ls$, with the correction at the wall, where $H_1(1)=0$ and so $|H_1m|\le C\varpi\e^{-cLs}$, and $m\simeq s$ for $s\le1/L$. The part $s\ge4\rho$ is a multiple of $H_0$ on the ring. The part $s\le4\rho$ gives $r^{-1}\int_0^{r}s^2|w_B|ds$ and $r\int_r^{4\rho}|w_B|ds$. For the first bound in \eqref{tc:A} write $A$ as the Wronskian $cm(H_1\Phi'-H_1'\Phi)$ at a point $s_0$, and take the average over $s_0\in(4\rho,8\rho)$. This gives $|A|\le C\rho^{-1/2}\J(\Phi)$, and $L^{1/2}\n{\J(\Phi)}_{L^2_t}\le CN^\fl(B)$. The second one is the first one on the ring $\rho_0=(\nu/L)^{1/4}$ and, for the smaller rings, $\sum_{\rho'\le\rho_0}\rho'^{1/2}\n w_{\rho'}\le C\rho_0^{3/2}\nu^{-1/2}N^\fl$, which uses $\nu^{1/2}\n{kw}\le N^\fl$. The third one is the same sum over $\rho'\le1/L$. For general $n$ the potential of $w_B$ on a ring $\rho'>\rho$ is $r^{|n|}\int s^{1-|n|}w_B\,ds$, which on $(\rho,2\rho)$ is at most $\rho^{3/2}(\rho/\rho')^{|n|-3/2}\n{w_B}_{\rho'}$, and for $n=0$ it is $r^2\int s^{-1}w_Bds$.

\emph{$V$ from the ring $R$, $|n|=1$.} If $R\ge\frac1{64}$, the first bound and the global estimate \pP{Lemma 19.5} (for $\nu L^2\ge2$ \pP{Proposition 21.1}) are enough. This is meant by the global estimate also below. Let $R\le\frac1{64}$ and $t_R=(LR^2)^{-1}$, so that $\nu t_R\le R^2$. \cref{lem:co3} gives no decay outside the ring before the time $t_R$, so for $t\le2t_R$ we subtract a field that we know well enough. Let $q$, $\chi$ be the sources of $w$ and $\Omega$ in the equations of $V$,
\[
 (\pa_t+ilW-\nu T)w=-ilc\,\Phi-2\nu nl\,T\Omega+q,\qquad(\pa_t+ilW-\nu S)\Omega=-2in\kp^{-2}\Phi+2\nu nl\kp^{-4}w+\chi .
\]

\emph{Step 1: an auxiliary field.} Let $\Omega_0$, $w_0$, $\Phi_0$ have zero data, vanish at $r=1$, and solve
\[
 (\pa_t+ilW-\nu S)\Omega_0=\chi,\qquad(\pa_t+ilW-\nu T)w_0=q-2\nu nl\,T\Omega_0,\qquad T\Phi_0=w_0 .
\]
There is no curvature and no lift-up, and $\Phi_0'(1)$ need not vanish. Let $h(r)=(1+(r-2R)_+/R)^{2a}\,\e^{2\eta L\,{\rm dist}(r,[R/2,2R])}$ with a large $a$ and a small $\eta$. Test the first equation with $hL^2\kp^4\bar\Omega_0$ and the second one with $h\bar w_0$ in $L^2(dr)$. The measures in which $S$ and $T$ are symmetric differ from $\kp^4dr$ and $dr$ by the factor $\kp^2/r$, and $|(\log(\kp^2/r))'|\le r^{-1}\le k$, so that this commutator is at most one half of the dissipation. Further $|h'|\le(2a/R+2\eta L)h$, which gives a small part of the dissipation and $C_a\nu R^{-2}\n{h^{1/2}w_0}^2$, and $\nu t_R\le R^2$. Hence for $t\le2t_R$
\begin{equation}\label{tc:aux}
 \sup_t\bigl(\n{h^{1/2}w_0}+L\n{h^{1/2}\kp^2\Omega_0}\bigr)+\nu^{1/2}\bigl(\n{h^{1/2}D_kw_0}_{L^2_tL^2}+L\n{h^{1/2}\kp^2D_k\Omega_0}_{L^2_tL^2}\bigr)\le C_a\mathfrak n .
\end{equation}
Green's function $G$ of $T$ with $G(r,1)=0$ satisfies $|G(r,s)|m(s)\le C\min(s^2/r,r)\,\e^{-cL|r-s|}$. So with a large $a$, for $t\le2t_R$,
\begin{equation}\label{tc:phizero}
 \n{\Phi_0}_{L^2(r\le4R)}\le CR^2\mathfrak n,\qquad |\Phi_0|+r|\Phi_0'|\le CR^{5/2}r^{-1}\e^{-cLr}\,\mathfrak n\quad(r\ge4R).
\end{equation}
Since $G(r,1)=0$ and $w_0=\Omega_0=0$ at $r=1$, we have $\int G(r,\cdot)Tf\,m\,ds=f(r)$ for $f=w_0,\Omega_0$, without a flux at the wall, and
\begin{equation}\label{tc:phase}
 (\pa_t+il)\Phi_0=il\int G(\cdot,s)s^2w_0\,m\,ds+\nu w_0-2\nu nl\,\Omega_0+\int G(\cdot,s)\,q\,m\,ds .
\end{equation}
So the integral of $\n{(\pa_t+il)\Phi_0}$ over $t\le2t_R$ has on the ring $\rho'\ge4R$ the bound of $\n{\Phi_0}$ in \eqref{tc:phizero}, because $Lt_RR^2=1$. For a rough source $q=(\pa_r+b_1)f$ integrate by parts and use $(\nu t_R)^{1/2}\le R$. On $r\le4R$ the same holds for $\pa_t+ilW$.

\emph{Step 2: the field that is subtracted.} Let $\psi(t)=1$ for $t\le t_R$, $\psi=0$ for $t\ge2t_R$, and $\xi(r)=1$ for $r\le\frac14$, $\xi=0$ for $r\ge\frac38$. Let $V_*$ have the scalars $\Phi_*=\psi\xi\Phi_0$, $\Omega_*=\psi\xi\Omega_0$. It vanishes near the wall, so it is no-slip and needs no corrector. With $B=2\xi'\pa_r+\xi''+b_1\xi'$ we have $w_*=\psi(\xi w_0+B\Phi_0)$, and by \eqref{tc:aux}, \eqref{tc:phizero} it contributes at most $C\int|w_*|dr\le CR^{1/2}\mathfrak n$ to $|A|$. The field $V-V_*$ is a flat no-slip solution with zero data and the sources
\begin{itemize}
\item[(i)] $(1-\psi)q$ and $(1-\psi)\chi$;
\item[(ii)] $-\psi'\xi w_0$ and $-\psi'\xi\Omega_0$;
\item[(iii)] $-ilc\,\psi\xi\Phi_0$ for $w$, and the lift-up $-2in\kp^{-2}\psi\xi\Phi_0$ for $\Omega$;
\item[(iv)] $2\nu nl\kp^{-4}w_*$ for $\Omega$;
\item[(v)] on $\frac14<r<\frac38$: $\nu\psi Bw_0-2\nu nl\,\psi B\Omega_0-(\pa_t+ilW-\nu T)(\psi B\Phi_0)$ for $w$, and $\nu\psi[S,\xi]\Omega_0$ for $\Omega$.
\end{itemize}

\emph{Step 3: (v).} Insert \eqref{tc:phase} and its derivative in $r$, and $\Phi_0''=w_0-b_1\Phi_0'+k^2\Phi_0$. The largest term is $ilr^2B\Phi_0$. By \eqref{tc:aux}, \eqref{tc:phizero} the sum of the costs is at most $CLt_RR^{5/2}\mathfrak n=CR^{1/2}\mathfrak n$, and the global estimate is enough.

\emph{Step 4: a source with half a derivative in time.} Let a source have its support in $r\le4\rho'$, $R\le\rho'$, and in an interval of the length $CT$, and let it be $\e^{-ilt\varphi}g$ with $\varphi=W$ or $\varphi=1$. Let $\mathfrak c$ be a number such that $T^{1/2}\n g_{L^2_t}\le\mathfrak c$ and $T^{1/2}\n{P_\theta g}_{L^2_t}\le(T\theta)^{-1/2}\mathfrak c$ for $T\theta\ge1$, where $P_\theta$ is the projection on the time frequencies of the size $\theta$, and the norms are $\n\cdot$ for the source of $w$ and $L\n{\kp^2\,\cdot}$ for the one of $\Omega$. \emph{Then the solution contributes at most $C(\rho'+(TL)^{-1/2})^{1/2}\,\mathfrak c$ to $|A|$.} Indeed, let $P_{\rho_0}$ be the dyadic partition in $|r_c^2|\simeq\rho_0^2$, $r_c^2=1+\omega/l$, of \cref{lem:co3} (e), where the smallest number is $C\rho'$ and contains all smaller $|r_c^2|$. The transform of the source at the frequency $\omega$ is $\hat g(\omega+l\varphi,r)$, and $|\omega+l\varphi|\simeq L\rho_0^2$ on the support if $\rho_0$ is not the smallest number. So $P_{\rho_0}$ of the source costs at most $C\min(1,(TL\rho_0^2)^{-1/2})\,\mathfrak c$. Let $\tilde V$ be the solution with this source, and $\tilde w$, $\tilde\Phi$ its scalars. If $\rho_0\le\frac1{16}$, write $A$ as the Wronskian $cm(H_1\tilde\Phi'-H_1'\tilde\Phi)$ at a point $s_0$, plus the integral of $H_1\tilde wm$ from $4\rho$ to $s_0$, and take the average over $s_0\in(\rho_0,2\rho_0)$. This gives
\[
 |A|\le C\rho_0^{1/2}\,\n{\tilde w}_{L^2(r\le2\rho_0)}+C\rho_0^{-1/2}\,\n{D_k\tilde\Phi}_{L^2(\rho_0,2\rho_0)} .
\]
The first term is bounded by the global estimate. In the second one the time frequencies lie in an interval of the length $CL\rho_0^2$, so that $\sup_t\n\cdot\le C(L\rho_0^2)^{1/2}\n\cdot_{L^2_t}$, and $L^{1/2}\J(\tilde\Phi)$ is bounded in $L^2_t$ by the cost. So both are at most $C\rho_0^{1/2}$ times the cost. For $\rho_0\ge\frac1{16}$ the global estimate gives $|A|\le C$ times the cost. So the source contributes at most $C\min(1,\rho_0)^{1/2}\min(1,(TL\rho_0^2)^{-1/2})\,\mathfrak c$ to $|A|$. The sum over $\rho_0$ is geometric on both sides of $\rho_0=(TL)^{-1/2}$.

The condition is satisfied in two cases. If $\int\n{\pa_tg}dt\le s$, it holds with $\mathfrak c=CTs$ by Bernstein's inequality. If $\sup\n g+\nu^{1/2}\n{D_kg}_{L^2_tL^2}\le s$ and $\pa_tg=F_1+F_2$, $\int\n{F_1}dt\le s$, $|\int\langle F_2,\phi\rangle dt|\le s\,\nu^{1/2}\n{D_k\phi}_{L^2_tL^2}$, test $\pa_tg$ with $P_\theta g$ and its Hilbert transform. This gives $\theta\n{P_\theta g}^2_{L^2_tL^2}\le Cs^2$, and $\mathfrak c=CTs$ again.

\emph{Step 5: (i)--(iv).} The sources (i) live on blocks of length $T\ge t_R$, and there they satisfy the condition of Step 4 with $\varphi=W$, $\rho'=R$ and with their cost in place of $\mathfrak c$, by \eqref{co:half}. Since $(TL)^{-1/2}\le R$, they contribute at most $CR^{1/2}\mathfrak n$. In (iii) write $\psi$ as a sum of cutoffs to the dyadic blocks $T\le2t_R$, and $\xi$ as a sum of cutoffs to rings. On $r\le4R$ take $\varphi=W$. By \eqref{tc:phizero}, \eqref{tc:phase} the first case applies with $\mathfrak c=CTLR^2\mathfrak n=C(T/t_R)\mathfrak n$. On the ring $\rho'\ge4R$ take $\varphi=1$, and $\mathfrak c=CTLR^{5/2}\rho'^{-1/2}\mathfrak n=C(T/t_R)(R/\rho')^{1/2}\mathfrak n$. Since $(TL)^{-1/2}=R(t_R/T)^{1/2}$, each of these sources contributes at most
\[
 C\bigl(\rho'^{1/2}+R^{1/2}(t_R/T)^{1/4}\bigr)\,\frac T{t_R}\Bigl(\frac R{\rho'}\Bigr)^{1/2}\mathfrak n\le C\Bigl(\frac T{t_R}\Bigr)^{3/4}R^{1/2}\,\mathfrak n ,
\]
and the sum over $T$ and $\rho'$ is at most $C\log\frac2R\,R^{1/2}\mathfrak n$. In (ii) let $T=t_R$, $\varphi=W$. The equations of $w_0$, $\Omega_0$ and \eqref{tc:aux} give the second case with $\mathfrak c=C\mathfrak n$, and with any power of $R/\rho'$ on the rings $\rho'\ge4R$. (A derivative of $\e^{iltW}$ costs $Lt_R\rho'=\rho'/R^2$, and $\nu^{1/2}t_R^{1/2}\le R$.) In (iv) the cost is $2\nu L^2\int\n{\kp^{-2}w_*}dt$. We have $L^2\kp^{-2}\le\min(L^2,r^{-2})$, and for $r\le R/4$ the weight $h$ gives $L^2\e^{-\eta LR/4}\le CR^{-2}$. So on the block $T$ the second case applies with $\mathfrak c=C\nu TR^{-2}\mathfrak n\le C(T/t_R)\mathfrak n$, and the sum over $T$ converges as in (iii). The part with $B\Phi_0$ is smaller than (v).

So $\sup_t|A|\le\Lambda R^{1/2}\mathfrak n$. Of the sources on the blocks $T\le t_R$ only the sum of the costs is used, that is $\int\n q\,dt$ for an impulsive source, and no bound of their square integrals in time.

\emph{$R\le\rho$.} If $TL\rho^2\le1$, the proof above is valid without a change for the rings $\rho\ge R$ and gives $\Lambda R^{1/2}\mathfrak n$. If $TL\rho^2\ge1$, insert the bound of \cref{lem:co3} in $\sum_{\rho'\ge\rho}\rho'^{1/2}\n w_{\rho'}$. Since $\frac76>\frac12$ and $1>\frac12$, the ring $\rho'=\rho$ dominates.
\end{proof}

In the units of the ring the supremum in time of the velocity of index $0$ is therefore at most $l'^{-1/2}N'$, and for $V$ from the ring $R$ also $\Lambda(R/\rho)^{1/2}N'$, but not $N'$. In $L^2_t$ it is at most $\min(T'^{1/2},l'^{-1/2})N'$. All other sizes of a field on a ring are derived from $N'$.

\emph{Where the larger supremum enters.} Let $|n|=1$, $l'\le1$, and split the velocity of $B$ on the ring $\rho$ into $B^0+B^{\normalfont loc}$, where $B^0$ belongs to $A(t)H_0$ and $B^{\normalfont loc}$ to $\Phi^{\normalfont loc}$ and to the toroidal scalar. The sizes of $B^{\normalfont loc}$ are those derived from $N'$. Since $TH_0=0$ and $B^0$ has no toroidal part, $B^0$ is solenoidal and irrotational. So $B^0=\nabla\chi$ with a harmonic function, and regularity at the axis gives
\begin{equation}\label{tc:const}
 \chi=\mathsf a\,\frac2{|l|}I_1(|l|r)\,\e^{i(n\theta+lz)}=\mathsf a\,r\e^{i n\theta}\bigl(1+O(l^2r^2)\bigr)\e^{i lz},\qquad|\mathsf a|\simeq|A| .
\end{equation}
For $n=\pm1$ the function $r\e^{i n\theta}=x_1\pm ix_2$ is linear, so its second derivatives vanish. Hence, for $|l|r\simeq l'\le1$, the horizontal part $B^0_h$ is a vector that is constant across the ring up to the factor $1+O(l'^2)$, $r|\nabla_hB^0_h|\le Cl'^2|\mathsf a|$, and $|B^0_z|$, $r|\nabla_hB^0_z|$, $r|\pa_zB^0_h|$ are at most $Cl'|\mathsf a|$. So every first derivative of $B^0$, in the units of the ring, and $B^0_z$ itself are at most $Cl'|A|\le Cl'^{1/2}N'$, and this is not larger than the sizes derived from $N'$. In a product of $B$ with a field $X$ only the term $B^0_h\cdot\nabla_hX$ contains the larger supremum. If $X$ is the potential part of the inner part $F$ of a packet with the ring $R\ge4\rho$, then $X$ has the same structure. By \cref{thm:packetring} (c) its potential is $A(\tau)H_0$ and a local part that already contains the factor $\rho/R$. Let $\mathsf a_R$ be the bound of $|\mathsf a|$ that follows from \eqref{pq:A}. It contains the factor $\e^{-c_1p_R}$ with $p_R\ge|l|R$, and it is the number that the counts use for $|X|$. On the ring $\rho$ we have $l'=|l|\rho=|l|R\cdot\frac\rho R$, and \eqref{tc:const} gives
\begin{equation}\label{tc:gradF}
 \rho|\nabla_hX|\le Cl'|\mathsf a|\le C\,\frac\rho R\,|l|R\,|\mathsf a|\le C\,\frac\rho R\,\mathsf a_R ,
\end{equation}
where $\mathsf a_R$ is taken with $\frac{c_1}2$ in place of $c_1$, so that the exponential compensates the factor $|l|R$. This compares the gradient with the bound of the amplitude on the ring $R$. It is not a pointwise comparison of $X$ with its gradient. If $|l|R\ge C\ellnu$, the exponential is smaller than any power of $\nu$, so that in the counts only $|l|R\le\Lambda$ occurs. The streak of $F$ has no such gain, because its phase varies on the scale of the ring. The counts contain the three cases in this form: the sizes derived from $N'$ for all terms, and in addition the larger supremum of $B_h$ with the gradient of a field on the ring $\rho$ or of the streak of $F$, and with the factor $\rho/R$ for the potential part of $F$.

\begin{lemma}[short times]\label{lem:tc2}
For $T'\le1$ the remainder $D$ and the field $V$ satisfy
\[
 \n{l'p'\,\pa_r\Omega}_{L^2(T',2T')}\le C\Bigl(T'^{1/2}+T'^{3/2}\frac{l'}{p'}\Bigr)N'\qquad\text{in place of }\lam'^{-1/2}N' .
\]
\end{lemma}
\begin{proof}
For a force $f$ with $\nu'^{-1/2}\n f_{L^2L^2}\le N'$ the energy identity gives $\sup\n{\nabla B}\le CN'$, and the shear contributes the second term as in \sref{G}{Section 2}. The data of $D$, which are in $H^2$, enter the same identity with $\n{\nabla B(0)}\le C\n{D(0)}_\fl$. The coordinate errors, the products with $\zeta$ and with coefficients, and the viscous couplings are forces or are smaller. For a product that is corrected in time the bound is a new condition on the correctors. For $T'\le1$ all products of a packet with another field may be used as forces, without a corrector, and then the lemma is the energy identity. The corresponding counts are part of \cref{tab:one}.
\end{proof}

The lemma is used in one place, in the axial mean of $F_r\pa_rD_z$, where $F$ is the inner part of a packet.

\section{The second-order field}\label{sec:second}

Let $U$ be the flat solution with zero data and the force $-\pn(v\cdot\nabla v)$. Two toroidal parts with the phases $\e^{-il_\al tW}$, $\e^{-il_\be tW}$ produce a force with the phase $\e^{-iltW}$, $l=l_\al+l_\be$, which is the phase of the free evolution of the output. So the response grows like an integral over the life time of the factors. If the force is used in \eqref{flatest}, one loses the factor $\lam^{-1}$ or more. In this section we write $U=U_a+V$ with an explicit field $U_a$ and a rest $V$ whose sources have the costs $\Lambda\lam^{-1}$ at a unit distance from the axis. Near the axis the norm of $V$ is larger, and we record the size of each component of $U_a$ and the cost of each source of $V$.

\subsection{At a unit distance from the axis}\label{sec:tb5}

Here $r\ge\frac1{16}$, and $P$ is the packet of \cref{prop:packet}. Let $\al+\be=(n,l)$, let $\al$ be the mode that is differentiated, and put $\lm=\max(|l_\al|,|l_\be|)\ge L/2$, $\ell=(\nu/\lm)^{1/3}$. On a block $T\le\min(T_\al,T_\be)\le\lam^{-1}\lm^{-2/3}$.

\emph{Two toroidal parts.} The construction is that of \sref{H}{Proposition 5 (iv)}. Let the source be $\mathsf q=-(\pa_r+b_1)(\e^{-iltW}\g)$ with $p\le\lam^{-1}$, $LT\ge p$. Let $\g_m$ be the average of $\g$ over $[r+\ell,r+2\ell]$, with a smooth weight $\omega_\ell$, $\int\omega_\ell=1$, $\int y\,\omega_\ell(y)dy=0$, where $\g$ is extended by zero, and
\begin{equation}\label{tb:phiU}
 w(t)=-2ilr\int_0^t\e^{-\frac43l^2r^2\nu(t^3-s^3)}s\,\g_m(s)\,ds,\qquad\phi=-\vartheta\,\frac w{4l^2r^2t^2},\qquad\Phi_U=\e^{-iltW}\phi,
\end{equation}
where $\vartheta=\vartheta(Lt/p)$ is a cutoff that vanishes for $Lt\le p$. Then $\Phi_U$ vanishes near the wall, $T\Phi_U=\e^{-iltW}(w+S_1)$ with $S_1=4iltr\phi'+2ilt(1+rb_1)\phi+T\phi$, and $(\pa_t+ilW-\nu T)T\Phi_U$ equals the main part $-2iltr\g\,\e^{-iltW}$ of $\mathsf q$ up to the errors that are estimated in the next lemma.

\begin{lemma}\label{lem:tb4}
We have $LT\ell\le2$, $\nu L^2T^3\le4$, $\nu LT^2\le2\ell$ and $\nu T\le\ell^2$. Let $\g\in H^2$, $\g=\g'=0$ at $r=1$, with the norms $\g_0,\g_1,\g_2$ of $\g,\g',\g''$ on the block. Then all costs in \sref{H}{Proposition 5 (iv)}, with the norm of \cref{lem:tb3} for impulsive sources, are at most $C\ellnu(1+\mathsf BT^{-1/2})\bigl[T(\g_1+p\g_0)+L^{-1}\g_2\bigr]$. Without the factor $1+\mathsf BT^{-1/2}$ this bounds $\nu^{1/2}\n{\bb\nabla_l^2U_a}_{L^2_tY}$. One cost is listed separately: $\Phi_U$ is a source $-2in\kp^{-2}\Phi_U$ of the toroidal scalar, and by \cref{lem:tb3} (iii) this costs in the Hessian
\begin{equation}\label{tb:cpl}
 C\,\nu^{-1/2}\bb\,(n/p)\,T^{1/2}\g_0 .
\end{equation}
\end{lemma}
\begin{proof}
The four inequalities follow from $T\le\lam^{-1}\lm^{-2/3}$, $\ell=\lam\lm^{-1/3}$ and $L\le2\lm$. A source that is bounded on the block by $q$ has $\mathsf a\le Tq$, $\mathsf b\le T^{1/2}q$, and $T\ge p/L\ge1$. This is the factor $1+\mathsf BT^{-1/2}$. We go through the list of errors, with $\n w\la LT^2\g_0$, $\n\phi\la\g_0/L$, $\n{\phi'}\la(\g_1+\g_0)/L$, $\n{\phi''}\la\g_2/L$, $\n{\phi'''}\la\ell^{-1}\g_2/L$.
\emph{Averages:} $LT^2\n{\g-\g_m}\la LT^2\ell^2\g_2\la L^{-1}\g_2$. Two vanishing moments and the double zero at the wall are used.
\emph{Viscous terms on $w$:} $\nu LT\n{w'}T\la\nu L^2T^3\cdot T\g_1\la T\g_1$, and the rough ones cost $\nu^{1/2}T^{1/2}(\n{w'}+p\n w)\la(\nu L^2T^3)^{1/2}T(\g_1+p\g_0)$.
\emph{$(\pa_t+4\nu l^2r^2t^2)S_1$:} $T\g_1+L^{-1}\ellnu(\g_2+p^2\g_0)$, and $p/L\le T$.
\emph{Viscous terms on $S_1$:} $\nu LT^2\bigl(T\g_2+\ell^{-1}\g_2/L\bigr)\la L^{-1}\g_2$, and for the rough part $\nu^{1/2}T^{1/2}\bigl(T+(\ell L)^{-1}\bigr)\g_2\la L^{-1}\g_2$.
\emph{Curvature and coupling} do not contain $\ell$. The Hessian of the coupling is \eqref{tb:cpl}, because $\n{\Phi_U}\la\g_0/L$. It is not bounded by $T(\g_1+p\g_0)$ and is a separate row of the count.
\emph{Hessian:} $\nu^{1/2}T^{1/2}\bb\bigl[(LT)^3\g_0+(LT)^2\g_1+LT\g_2+\ell^{-1}\g_2\bigr]/L$. In the first term $\bb LT\le(\nu/L)^{1/3}LTp\la p$, so it is at most $(\nu L^2T^3)^{1/2}Tp\g_0$. In the others $\bb\le1$.
\end{proof}

\emph{After the block.} The field $\phi=-w/(4l^2r^2t^2)$ decays like $(T/t)^2$, and $w$ has the damping $\exp(-\frac43\nu l^2r^2t^3)$. On a later block $T_1\le C(\nu L^2)^{-1/3}$ no source $\g$ is present, and the viscous terms cost at most $\nu L^2T_1^2T\cdot T\g_1$ etc. Since $\nu L^2T_1^2T\le(\nu L^2)^{1/3}T\la(L/\lm)^{2/3}$, this is not larger than the cost of the first block. The coupling with the toroidal scalar on later blocks is one of the rows of the count.

\emph{A corrector for the lifted product.} Consider a toroidal part $\al$ and a potential part $\be$, where $\be$ is the advecting field. The dangerous part of $-v_r\pa_rP_\al^\Omega$ is the one where $\pa_r$ falls on the phase,
\begin{equation}\label{tb:s}
 f=2l_\al t\,\Phi_\be\,\e^{-il_\al tW}\ba_\al=\e^{-iltW}\mathbf s,\qquad\mathbf s=2l_\al t\,(\pa_tK_\be)\,\ba_\al,\qquad K_\be=\int_0^t\e^{il_\be sW}\Phi_\be\,ds .
\end{equation}
The corrector $Z=2it\,\xi\,\pa_zP^\Omega_\al$, $\xi=\int_0^t\Phi_\be$, of \sref{D}{Section 4 (b)} has the factor $l_\al/l_\be$. It is kept for $|l_\al|\le|l_\be|$. Let now
\[
 |l_\al|\ge|l_\be|,\qquad p\le\lam^{-1},\qquad LT\ge p .
\]
For $LT\le p$ the source is taken directly. On the block use a cutoff $\chi_T$ from a partition of unity in $\log t$.

\emph{After the life time of $\be$.} Let $T_\be<T_\al$. The source disappears with $\Phi_\be$ after $T_\be$, but $K_\be$ tends to a constant $K_\be(\infty)$. The constant of integration may be chosen on each block. For $T\ge T_\be$ we use
\[
 K_\be-K_\be(\infty)=-\int_t^\infty\e^{il_\be sW}\Phi_\be\,ds
\]
in place of $K_\be$. It has the same derivative in $t$, satisfies the bounds of \sref{K}{Theorem 1 (iii)}, because these hold for the integral over every dyadic block, and contains the envelope of $\be$. So all fields below contain the envelopes of $\al$ and $\be$, and only blocks with $T\le\ellnu\min(T_\al,T_\be)$ are needed. We write $K_\be$ for both. Put
\[
 \mathbf G=2l_\al t\,\chi_TK_\be\ba_\al,\qquad\chi_T\mathbf s=\pa_t\mathbf G-\boldsymbol\rho,\qquad\boldsymbol\rho=2l_\al t\,\chi_TK_\be\,\pa_t\ba_\al+2l_\al(t\chi_T)'K_\be\ba_\al .
\]
Let $g_1[f]=nf_\theta+lrf_z$, $\Gamma=g_1[\mathbf G]$, $\g=g_1[\chi_T\mathbf s]=\pa_t\Gamma-\rho$, $\rho=g_1[\boldsymbol\rho]$. Since $\mathbf a_r=0$, the source in the vorticity equation is $-(\pa_r+b_1)(\e^{-iltW}\g)$. All factors $g_1$ contain the relation between $\ba_\theta$ and $\ba_z$, as in \sref{E}{(11)}. $K_\be$ and $\ba_\al$ vanish at the wall, so $\Gamma=\Gamma'=0$ there. Let $\Gamma_0,\Gamma_1,\Gamma_2$ be the norms of $\Gamma,\Gamma',\Gamma''$ on the block. By (P1), (P3), and $\n{K_\be}\la\min(T p_\be^{-2},(p_\be l_\be)^{-1})d_\be$ \sref{K}{Theorem 1 (iii)}, they are products of powers. In $\Gamma_2$ the term $K_\be\ba_\al''$ is bounded with $|K_\be|\le\min(1,q\vs)|K_\be|_\infty$, $q=|K_\be'|_\infty/|K_\be|_\infty$.

\begin{proposition}\label{prop:tb5}
The solution of $\Dt w=-(\pa_r+b_1)(\e^{-iltW}\g)$, $\Dt=\pa_t+ilW-\nu T$, clamped and with zero data, is $T\Phi_U$ plus a field with $N_0+(\text{Hessian})\la\mathsf C$. Here $\Phi_U$ satisfies the bounds of \cref{lem:tb4} for a source with the norms $\g_j=\Gamma_j/T$, and $\mathsf C$ is $\ellnu^C$ times the sum of
\begin{itemize}
\item[(1)] $(1+\mathsf BT^{-1/2})\bigl[\Gamma_1+p\,\Gamma_0+\Gamma_2/(LT)\bigr]$ and \eqref{tb:cpl}, that is $\nu^{-1/2}\bb(n/p)T^{-1/2}\Gamma_0$,
\item[(2)] the list \eqref{tb:list} below for the two approximate vorticities $w_A$, $w_B$ of \eqref{tb:wAB},
\item[(3)] the costs of the viscous, lift-up and layer parts of $\rho$, see Steps 3 and 4.
\end{itemize}
\end{proposition}
\begin{proof}
\emph{Step 1. Integration in time.}
Put $\omega_1=-(\pa_r+b_1)(\e^{-iltW}\Gamma)$. Since $[\pa_t+ilW,\pa_r]=-ilW'=2ilr$,
\begin{equation}\label{tb:w1}
 \Dt\omega_1=-(\pa_r+b_1)(\e^{-iltW}\g)-(\pa_r+b_1)(\e^{-iltW}\rho)-2ilr\,\e^{-iltW}\Gamma-\nu T\omega_1 .
\end{equation}
So $\omega_1$ has the right source, up to terms that contain $\rho$, or $\Gamma$ without the large factor of \eqref{tb:s}. But $\omega_1$ has the size $LT\Gamma_0$, which is too large for the norm of a remainder. We show that its main part is $T$ of an explicit potential.

\emph{Step 2. An identity.} Let $\Gamma_m$ be the average of $\Gamma$ as above, and
\[
 \Phi_{U,1}=\e^{-iltW}\varphi_1,\qquad\varphi_1=\frac{i\,\Gamma_m}{2lrt} .
\]
Then $\Phi_{U,1}'=\e^{-iltW}(2iltr\varphi_1+\varphi_1')=\e^{-iltW}(-\Gamma_m+\varphi_1')$. With $T=(\pa_r+b_1)\pa_r-k^2$ this gives exactly
\begin{equation}\label{tb:wAB}
\begin{gathered}
 \omega_1-T\Phi_{U,1}=w_A+w_B,\qquad w_A=-(\pa_r+b_1)\bigl(\e^{-iltW}(\Gamma-\Gamma_m)\bigr),\\
 w_B=-(\pa_r+b_1)\bigl(\e^{-iltW}\varphi_1'\bigr)+k^2\e^{-iltW}\varphi_1 .
\end{gathered}
\end{equation}
$\Gamma_m=0$ near $r=1$, so $\Phi_{U,1}$ is clamped. In $w_A$ the factor $\Gamma-\Gamma_m$ is at most $\min(\ell\Gamma_1,\ell^2\Gamma_2)$. In $w_B$ there is no loss from the phase if the potential is estimated: by duality, for $r>r_0/8$,
\begin{equation}\label{tb:dual}
 \n{(\pa_r,p)T_D^{-1}w_B}\la\n{\varphi_1'}+p\n{\varphi_1}\la(\Gamma_1+p\Gamma_0)/(LT),\qquad|(T_D^{-1}w_B)'(1)|\la p^{1/2}(\n{\varphi_1'}+p\n{\varphi_1}).
\end{equation}
Both fields are zero at $t=0$ and have a slope at the wall. An approximate vorticity $w_a$ of this kind, with the slope $m_a=(T_D^{-1}w_a)'(1)$, $m_0=\n{m_a}_{L^2_t}$, $m_1=\n{m_a'}_{L^2_t}$, costs by \sref{F}{Section 5} and \sref{E}{Section 4}
\begin{equation}\label{tb:list}
\begin{aligned}
 &\bigl(1+T^{1/2}[(\nu L)^{1/4}+\nu^{1/2}p]\bigr)\sup\n{w_a},\qquad(\nu T)^{1/2}\sup\n{(\pa_r,p)w_a},\qquad(Lp)^{1/2}\n{(\pa_r,p)T_D^{-1}w_a}_{L^2_t},\\
 &L^{1/2}m_0+(L^{1/4}+\nu^{1/4}p)m_0^{3/4}m_1^{1/4}+\nu^{1/12}L^{2/3}m_0^{1/4}m_1^{3/4}+\nu^{-1/4}\bb\,m_0^{1/4}m_1^{3/4}.
\end{aligned}
\end{equation}
The last term is the Hessian of the correction of the slope, by \eqref{tb:Ac}. The second term contains $\nu Tw_a$ as a rough source and the Hessian of $w_a$. For $w_A$ the slope has $m_0\la(pT)^{1/2}\n{\Gamma-\Gamma_m}$, and
\[
 m_1\la p^{1/2}\n{(\g+\rho)-(\g+\rho)_m}_{L^2_t}+Lp^{-1}m_0 ,
\]
because $\pa_t\Gamma=\g+\rho$ and $|W|\la\vs$. For $w_B$ we have $m_0\la(pT)^{1/2}(\Gamma_1+p\Gamma_0)/(LT)$ and, in the same way,
\[
 m_1\la Lp^{-1}m_0+T^{-1}m_0+p^{1/2}(LT)^{-1}\bigl(\n{(\g+\rho)_m'}+p\n{(\g+\rho)_m}\bigr)_{L^2_t} .
\]
The viscous part $\rho_V$ of $\rho$, which is not differentiated below, appears here as $p^{1/2}(\ell LT)^{-1}\n{\rho_V}_{L^2_t}$.

\emph{Step 3. The remaining sources.} Let $w$ be the solution minus $T\Phi_{U,1}+w_A+w_B=\omega_1$. By \eqref{tb:w1} its source is
\[
 (\pa_r+b_1)(\e^{-iltW}\rho)+2ilr\,\e^{-iltW}\Gamma+\nu T\omega_1 .
\]
Write $\pa_t\ba_\al=-4\nu l_\al^2r^2t^2\ba_\al+(\text{viscous})+(\text{lift-up})+(\text{layer})$ by (P1), and accordingly $\rho=\rho_c+\rho_V+\rho_L+\rho_w$, where $\rho_c$ also contains the terms with $(t\chi_T)'$. In $\nu T\omega_1$ the part $\nu T(w_A+w_B)$ is in \eqref{tb:list}. The main part of $\nu TT\Phi_{U,1}$ is $-4\nu l^2r^2t^2\cdot(-2iltr)\e^{-iltW}\Gamma_m$, and the rest consists of the viscous terms of \cref{lem:tb4} for $\varphi_1$, whose norms are $\Gamma_j/(LT)$. Hence the sources with $\rho_c$, $\Gamma$ and the main part are
\[
 (\pa_r+b_1)\bigl(\e^{-iltW}\tilde\rho\bigr)-t^{-1}\e^{-iltW}(\pa_r+b_1)\Gamma+\dots,\qquad\tilde\rho=\rho_c+\frac\Gamma t+4\nu l^2r^2t^2\,\Gamma_m .
\]
The second term costs $\Gamma_1+\Gamma_0$. By \cref{lem:tb4}, $\nu l^2T^2\le4/T$, and also $\nu l_\al^2T^2\le1/T$. So $\tilde\rho$ has the norms $C\Gamma_j/T$, no $t$-derivative is left, and $\tilde\rho$ has a double zero at the wall. \cref{lem:tb4} for the source $(\pa_r+b_1)(\e^{-iltW}\tilde\rho)$ gives $\Phi_{U,2}$ and the cost (1). Put $\Phi_U=\Phi_{U,1}+\Phi_{U,2}$.

The viscous part $\rho_V$ consists of $\nu\,l_\al T\,K_\be$ times $l_\al T\ba_\al'$, $l_\al T\ba_\al$, $\ba_\al''$ and $p_\al^2\ba_\al$, with the factors of $g_1$. It is a rough source and costs $\nu^{-1/2}\n{\rho_V}_{L^2_t}$.

\emph{Step 4. Lift-up and layer.} The lift-up part of $\pa_t\ba_\al$ is $-2in_\al\kp_\al^{-1}\e^{il_\al tW}\Phi_\al$ times a unit vector. So $\rho_L$ is the product of two potentials and the factor $l_\al t$. Since $\pa_t(\pa_r\!\int_0^t\e^{il_\al sW}\Phi_\al ds)=\e^{il_\al tW}(\Phi_\al'-2il_\al tr\Phi_\al)$,
\[
 l_\al t\,\e^{il_\al tW}\Phi_\al=\frac i{2r}\bigl(\pa_tK_\al'-\e^{il_\al tW}\Phi_\al'\bigr),\qquad\rho_L=\mathsf c(r)\chi_TK_\be\bigl(\pa_tK_\al'-\e^{il_\al tW}\Phi_\al'\bigr)
\]
with a smooth factor $\mathsf c$ of the size $(n_\al/p_\al)\cdot(\text{factor of }g_1)$. Let $\Gamma_L=\mathsf c\chi_TK_\be K_\al'$ and $\omega_3=(\pa_r+b_1)(\e^{-iltW}\Gamma_L)$. As in \eqref{tb:w1},
\[
 \Dt\omega_3=(\pa_r+b_1)(\e^{-iltW}\pa_t\Gamma_L)+2ilr\,\e^{-iltW}\Gamma_L-\nu T\omega_3 .
\]
So $\omega_3$ is an approximate vorticity with the list \eqref{tb:list} and the impulsive source $2ilr\e^{-iltW}\Gamma_L$, as in \sref{E}{Section 4}. The products $\mathsf c\,\e^{\cdot}\Phi_\be K_\al'$, $\mathsf cK_\be\e^\cdot\Phi_\al'$ and the term with $\chi_T'$ remain. They are taken directly: a source $(\pa_r+b_1)(\e^{-iltW}X)$ costs $\int(LT\n X+\n{X'})dt$ and its $L^2_t$ norm. If (P1) contains another function $\Phi^b$ or $E\Phi$ in place of $\Phi_\al$, then the corresponding integral satisfies (P3), too: for $\Phi^b$ by \sref{K}{Theorem 1 (ii), (iii)}, and for $E\Phi$ after one integration by parts in $s$.

The layer in the lift-up term is $l_\al t\,K_\be\Phi_{c,\al}$. It is taken directly, with $|K_\be|\le\vs^{1/2}\n{K_\be'}$ and the localized flux. The viscous coupling $\nu n_\al l_\al\kp_\al^{-4}T(\Phi_\al+\Phi_{c,\al})$ is rough.
\end{proof}

\emph{Remark.} At any place the source $f$ of \eqref{tb:s} may be used as a rough source on the whole block, with the cost $\nu^{-1/2}\n\g_{L^2_t}$. This alternative is part of $w$ in \cref{lem:sum}.

\emph{All products.}

\begin{proposition}\label{prop:tb6}
There is a solenoidal no-slip field $U_a$ with a potential only, in modes $p\le\lam^{-1}$, such that $N^\fl(U-U_a)+\sup_t\n{U_a}_{X^\fl}+\nu^{1/2}\n{\nabla U_a}_{L^2_tX^\fl}\le\Lambda\lam^{-1}$, and the Hessian terms of $U-U_a$ and $U_a$ in \cref{def:N} have the same bound. $U_a$ is the sum over the pairs $(\al,\be)$ of the fields in \sref{H}{Proposition 5 (iv)}, from two toroidal parts, and of the fields $\Phi_U$ in \cref{prop:tb5}.
\end{proposition}
\begin{proof}
The cases are those of \sref{D}{Proposition 2}.
\begin{itemize}
\item[(a)] \emph{Two toroidal parts.} \sref{D}{Section 4 (a)} and \cref{lem:tb4}.
\item[(b)] \emph{Toroidal part $\al$, potential $\be$.} The phase term of $-v_r\pa_rP^\Omega_\al$: for $p\le\lam^{-1}$ and $|l_\al|\ge|l_\be|$ \cref{prop:tb5}, in all other cases with $p\le\lam^{-3/2}$ the corrector $Z$ of \sref{D}{} or the direct estimate, whichever is smaller. The other terms as in \sref{D}{}. If $T_\be<T_\al$, the corrector $Z$ needs the same change of $K_\be$ at $t\simeq T_\be$. Since $Z$ has no cutoff in time, this adds the source $Z/T_\be$ on one block. The mean $\av Z$ in \sref{D}{} is treated in the same way.
\item[(c)] \emph{Two potentials}, and (d) \emph{the layer}, as in \sref{D}{}. The toroidal source of the phase term is $\chi[f]$ for the field \eqref{tb:s} and is not corrected.
\item[(e)] \emph{Large outputs} as in \sref{D}{}. For $p>\lam^{-3/2}$ all products are forces.
\item[(f)] \emph{The radial derivative.} For $p\le\lam^{-1}$ a toroidal source on a block $T$ acts on this block and on all later blocks $T_1$. Relative to \eqref{dr} it costs the smaller one of $\nu^{-1/2}Lp\int\n\chi dt$ and, if $\chi(t,1)=0$, $T_1^{1/2}Lp\int(\n{\chi'}+p\n\chi+T_1L\n\chi)dt$, divided by $\lam^{-1/2}+T_1^{3/2}L/p$ \sref{G}{(E), (D)}.
\end{itemize}
In all cases the costs of \cref{lem:tb3} are used for impulsive and toroidal sources, and \eqref{tb:list} for approximate vorticities. The resulting powers satisfy the condition of \cref{lem:sum} with the target $\lam^{-1}$, see \cref{sec:counts}. Modes with $n=0$ have $B=\pa_r^2+r^{-1}\pa_r-k^2$ in place of $T$, no curvature and no lift-up, and the proofs are the same \sref{F}{Section 5}. For them $\bb\le(\nu L^2)^{1/3}$.
\end{proof}

\subsection{On the rings near the axis: statement}\label{sec:co1}

Let $\Ucore$ be the part of $U$ that is generated on the rings $r\simeq R\le\frac18$ by the products $P_\al\cdot\nabla P_\be$ of two local packets, for outputs $(n,l)$ with $l\ne0$. We split $\Ucore=U_a+V$ for each ring $R$ and use the variables of the ring. The packets are $R^{-1}P^\circ$ with the sizes of \cref{prop:packet} for $P^\circ$, and we write $R^{-2}U^\circ$ for the second-order field. Norms are $L^2(dr)$ on the ring, and the coefficients $c_\al c_\be$ are omitted and summed as in \cref{lem:sum}. A mode is used up to its life time $T'\le\min(\lam'^{-1}l'^{-2/3},(\nu'p^2)^{-1})$. We first let $R\ge(\nu/L)^{1/4}$; the smaller rings are treated in \cref{sec:tc4}.

\begin{statement}[sizes of $U_a$]\label{st:coA}
At the time $T'$, in the modes with $p\le\lam'^{-1}$,
\begin{equation}\label{co:sizes}
\begin{gathered}
 \n{\Omega_a^\circ}\la\frac{T'}{pR}\min\Bigl(1,\frac1{l'},\frac np\Bigr),\qquad
 \n{\Phi_a^\circ}\la\frac1R\min\Bigl(\frac{T'l'}p,\,1,\,(T'R)^{1/2}\min\bigl(1,\tfrac1{l'}\bigr)\Bigr),\\
 \n{\Phi_a^{\circ\prime}}\la\frac{T'}R\min\Bigl(1,l',\frac{l'p}n\Bigr),\qquad
 \n{U_{a,h}^\circ}\la\frac{T'}{pR}\min\Bigl(1,l',\frac{l'n}p\Bigr),\qquad \n{U_{a,z}^\circ}\la\frac{T'n}{pR},
\end{gathered}
\end{equation}
and a derivative $\pa_r$ of $\Omega_a$, $\Phi_a'$, $U_a$ costs at most $\max(p,l'T')$. For $p\ge\lam'^{-1}$ one has in addition $\n{\Omega_a^\circ}\la\lam'^{-1}T'/(p^2R)$, $\n{U_{a,z}^\circ}\la\lam'^{-1}T'/(pR)$, $\n{\Phi_a^\circ}\la\lam'^{-1}/(pR)$.
\end{statement}

\begin{statement}[costs of $V$]\label{st:coB}
$V$ has zero data, and the sum of the costs of its sources up to the time $T'$, in the norm $N'$ for $V^\circ$, is at most $\mathsf V_c+\mathsf V_\nu+\mathsf V_y$, where for $T'\ge1$
\begin{align*}
 \mathsf V_c&=\frac{n^2}{p^2}\min\Bigl(\frac{l'T'}R,\ \frac{T'^{3/2}}{R^{1/2}}\min(1,l'),\ \frac{l'^{2/3}T'^{1/2}}{\lam'^{1/2}R}\min\bigl(1,\tfrac{l'T'}p\bigr),\ \frac{T'}{\lam'^{1/2}l'^{1/3}R^{1/2}}\Bigr),\\
 \mathsf V_\nu&=(\nu'T')^{1/2}\,T'\,\frac{n\,l'}R\min\Bigl(1,\frac np\Bigr)\max\Bigl(1,\frac{l'T'}p\Bigr),\\
 \mathsf V_y&=p\,\min\Bigl(\frac{T'}R\,\mathsf b,\ \frac{T'^{3/2}}{R^{1/2}}\,\mathsf b,\ \frac{T'^{1/2}}{\lam'R^{1/2}},\ \frac{(l'T')^{1/2}}{\lam'^{1/2}R}\min\bigl(1,\tfrac np\bigr)^{1/2}\Bigr),\qquad\mathsf b=\min(\lam'^{-1/8},p^{1/6}).
\end{align*}
For $T'\le1$ the same holds with
\begin{gather*}
 \mathsf V_c=\frac{n^2}{p^2}\min\Bigl(\frac{l'}R,\frac{T'^{1/2}}{R^{1/2}}\min(1,l')\Bigr),\qquad \mathsf V_\nu=\nu'^{1/2}T'\,\frac{n\,l'}R\min\Bigl(1,\frac np\Bigr)\max\Bigl(1,\frac{l'T'}p\Bigr),\\
 \mathsf V_y=p\,T'^{1/2}\min\Bigl(\frac{\mathsf b}{R^{1/2}},\frac{l'^{1/2}}{\lam'^{1/8}R}\Bigr).
\end{gather*}
\end{statement}

The sources $F\cdot\nabla P+P\cdot\nabla F$ with the inner part $F$ of a packet, and $P\cdot\nabla w+w\cdot\nabla P$, $w\cdot\nabla w$, do not need new fields: for them the field stays within the bounds of Statements \ref{st:coA} and \ref{st:coB}, or it has $N^\fl\le\Lambda\lam^{-1}$ and is put into $D$. The reason is that $F\cdot\nabla P+P\cdot\nabla F=-F\times\curl P+\nabla(F\cdot P)$ and that $\curl P$ has a gradient in $L^2$; see \sref{XQ}{Sections 5 and 7}. The product of two inner potentials is a gradient, $F_1\cdot\nabla F_2+F_2\cdot\nabla F_1=\nabla(F_1\cdot F_2)$.

An important point is that the horizontal part of $U_a$ has the size $T'/R$ for $n\simeq l'\simeq1$. Two toroidal parts interact resonantly, and the Orr mechanism does not reduce the response.

\subsection{The explicit part}\label{sec:co2}

Each product of two packets is written so that its part $g_1$ is $\e^{-iltW}g$, and its radial part is $\e^{-iltW}f$, with $\n{g^{(j)}}\le q_j$, $\n{f^{(j)}}\le f_j$ on a block $T'_s\simeq T'$ of source times, $j\le2$. The toroidal source is $\e^{-iltW}\chi$. In the term $v_r\pa_ra$ with the phase, $l_\alpha t\,\e^{il_\beta tW}\Phi_\beta a_\alpha$, we integrate by parts in $t$ with $K_\beta=\int\e^{il_\beta sW}\Phi_\beta ds$, as in \cref{prop:tb5}. This leaves $l_\alpha t\,K_\beta\pa_ta_\alpha$. The viscous part of $\pa_ta_\alpha$ is a source of $V$, see (3) in $\mathsf V_y$ in \cref{sec:co3}. The lift-up part is $(n_\alpha/p_\alpha)\e^{il_\alpha tW}\Phi_\alpha$ up to constants, and it needs a second integration by parts, as in Step 4 of the proof of \cref{prop:tb5}: since
\[
 l_\alpha t\,\e^{il_\alpha tW}\Phi_\alpha=\frac i{2r}\bigl(\pa_tK_\alpha'-\e^{il_\alpha tW}\Phi_\alpha'\bigr),
\]
it is a sum of $\pa_t(K_\beta K_\alpha')$, $\e^{il_\beta tW}\Phi_\beta K_\alpha'$ and $K_\beta\,\e^{il_\alpha tW}\Phi_\alpha'$ with smooth factors of the size $n_\alpha/p_\alpha$. 

\emph{Two potential parts.} Their product is not put into $U_a$. Here $g''$ would contain the fourth derivative of $\Phi$, which the bounds (P2) of the packets do not give. Up to a gradient the force is $f=P^\Phi_\alpha\times\omega(P^\Phi_\beta)$ and the same with $\alpha,\beta$ exchanged, with $|f_{\tan}|\la|\Phi_\alpha\Phi_\beta''|/p_\beta$ and $|f_r|\la|\Phi_\alpha'\Phi_\beta''|\,|k_\alpha\cdot k_\beta|/(p_\alpha p_\beta)^2$, where $k=(n,l')$. It is an impulsive source of $V$. Its cost $\int\n{\curl f}dt$ contains at most $\Phi'''$ and is at most $\mathsf V_y$ of \cref{st:coB} (this is a part of the count). The bounds (P2) hold at every time, so the cost is counted with the supremum on the block, and the square integral in time is bounded, too.

\emph{Regularity in time of the sources of $V$.} In $\e^{iltW}\Phi$ a time derivative may cost more than $T^{-1}$. We use the following class. Let $\mathcal H(A)$ be the set of functions $a$ on the block with $\sup_t\n a\le A$ and $\n{P_\theta a}_{L^2_tL^2}\le C\theta^{-1/2}A$ for $\theta\ge T^{-1}$, where $P_\theta$ is the projection on the time frequencies of the size $\theta$, and let $\mathcal H_\infty(A)$ be the same with the maximum in $r$ in place of the norm of $L^2(dr)$. \emph{If $a\in\mathcal H(A)$ and $b\in\mathcal H_\infty(B)$, then $ab\in\mathcal H(CAB)$,} and the same for two functions of $\mathcal H_\infty$. In $P_\theta(ab)$ the products of a low and a high frequency are estimated directly. Those of two high frequencies $\theta'\ge\theta$ are estimated in $L^1_tL^2$ and with Bernstein's inequality, $\theta^{1/2}\sum_{\theta'\ge\theta}\theta'^{-1}AB\le C\theta^{-1/2}AB$. A function with $\int\n{\pa_ta}dt\le A$ is in $\mathcal H(CA)$, also by Bernstein's inequality. So the sources of $V$ satisfy \eqref{co:half} below, in general with nothing to spare, if the following factors are in these classes with their bounds at a fixed time.
\begin{itemize}
\item \emph{$\e^{iltW}\Phi$ and $\e^{iltW}\Phi'$ of a packet.} In the variables of the ring let $\tau=l'T'\ge p$ and $w^\circ=\e^{iltW}w$, where (P2) gives $\n{w^\circ{}'}\le p\,d$. The part of $w^\circ$ with radial frequencies $\le c\tau$ gives $\e^{-iltW}w^\circ/(2ltr)^2$ and smaller terms, and there $t\pa_t$ is bounded. The other part has the size $(p/\tau)d$. With $\zeta=\xi+2l't'$ its potential is the multiplier $(\zeta^2+p^2)^{-1}$, that is a sum of pulses of the length $p/l'$. Integration over $t'$ gives
\[
 \n\Phi_{L^2_t}\n{\pa_t(\e^{iltW}\Phi)}_{L^2_t}\le C\Bigl(\frac d{p\tau}\Bigr)^2,\qquad \n{\Phi'}_{L^2_t}\n{\pa_t(\e^{iltW}\Phi')}_{L^2_t}\le C\Bigl(\frac d\tau\Bigr)^2,
\]
which are the squares of the bounds at a fixed time, and $\theta\n{P_\theta a}^2_{L^2_t}\le C\n a_{L^2_t}\n{\pa_ta}_{L^2_t}$. Interpolation between $\Phi$ and $\Phi'$, before the multiplication with the phase, gives the same for the maximum in $r$. In $\Phi''$, $\Phi'''$ the other terms are $w$, $w'$. The time derivative of $w^\circ$ consists of a viscous part and of the curvature $l'\e^{iltW}\Phi$ with a bounded factor. By the last bound in (P2) $\int l'\n\Phi dt'\le C(p\tau)^{-1/2}d\le Cd$ on the block, and for $w^\circ{}'$ the same with the additional factor $\tau$ is at most $C(\tau/p)^{1/2}d\le CPd$, $P=\max(p,\tau)$. The inner part $F$ of a packet of a larger ring is treated in the same way.
\item \emph{$K^{(j)}$, $j=1,2,3$, for $\alpha$ and $\beta$.} They are contained in $a_\alpha$, in the lift-up terms above and in $\tilde G''$. For each radial frequency $\xi$ with $|\xi|\le C\tau$ the transform $\hat K$ is a step of the height $C/(pl')$ with the transition time $p/l'$, times $\hat w^\circ$. So $\int|\pa_t\hat K(\xi)|dt$ is at most $C$ times its maximum, and with $|\xi|^j\le C\tau^{j-1}|\xi|$ we get the bounds $P^{j-1}/l'$ of (P3). For $|\xi|\ge C\tau$ the step is not reached, $\hat K\simeq t'\xi^{-2}\hat w^\circ$, and $t\pa_t$ is bounded. ($K$ itself has a whole derivative with respect to its bound, $K'$ has not.)
\item \emph{$\Phi_a$,} defined below, in $\mathsf V_c$. It is not an integral over the time. The part of $\tilde G$ with radial frequencies $\ge c\tau$ passes through the multiplier $\zeta(\zeta^2+p^2)^{-1}$, and that of $w_0$ through $(\zeta^2+p^2)^{-1}$. For $\tilde G$ the product of the two norms as above is at most $Cp^{-2}|\hat G|^2$, and this is the square of the bounds $G_1/(\tau p)$, $G_2/(\tau^2p)$ of \cref{lem:co1}.
\item \emph{$\tilde G$ and $w_0$,} which are integrals over the time. Their costs are counted with $T'q_j$, and $\int\n{\pa_t\cdot}dt$ has the same bound. There is one exception: for the sources $g=\pa_t\Gamma$ from the integrations by parts, $\Gamma=l_\alpha t\,K_\beta a_\alpha$ and $K_\beta K_\alpha'$ with their factors, $q_j$ stands for the bound of $\Gamma^{(j)}$ divided by $T'$. There $\tilde G=\Gamma-t^{-1}\int_0^t\pa_s(sE)\,\Gamma\,ds$. The second term has a whole derivative, and the first one is in the class by the item on $K$ and the product property.
\item \emph{$\Omega_a$ and $(\pa_r+iltW')\Omega_a$,} in the viscous coupling $2\nu nlT\Omega_a$ in $\mathsf V_\nu$. Their time derivatives, without the phase, consist of $\chi$, $\chi'$, $\Phi_a$, $\Phi_a'$, whose costs are counted in $L^1_t$, and of viscous terms. The energy identity bounds their supremum and $\nu^{1/2}\n{D_k\,\cdot}_{L^2_tL^2}$. So test the equation with $P_\theta$ of the function, as in Step 4 of the proof of \cref{lem:tc1}.
\end{itemize}

Let
\begin{equation}\label{co:Gt}
\begin{gathered}
 D=4\nu l^2r^2t^2+\nu k_*^2,\qquad k_*^2=\max(1,n^2)r^{-2}+l^2,\qquad E(t,s)=\e^{-\int_s^tD},\\
 \tilde G(t)=\frac1t\int_0^tsE(t,s)g(s)\,ds,\qquad w_0=\int_0^tE(t,s)\,ik^2rf\,ds .
\end{gathered}
\end{equation}
So $k_*=k$ for $n\ne0$. For $n=0$ the additional damping $\nu r^{-2}$ makes $\tilde G$ and $w_0$ small after the time $R^2/\nu$ on the ring $R$. We define $U_a$ by its scalars. $\Phi_a=T_D^{-1}w_a$, where $T_D^{-1}$ has the condition $\Phi=0$ at $r=1$,
\begin{equation}\label{co:wa}
 w_a=-(\pa_r+b_1)\bigl(\e^{-iltW}\tilde G\bigr)+\e^{-iltW}w_0,\qquad(\pa_t+ilW-\nu S)\Omega_a=\e^{-iltW}\chi+2in\kp^{-2}\Phi_a,\quad\Omega_a(0)=0 .
\end{equation}
So $U_a$ solves the equations without the curvature term $-ilc\,\Phi$, $c=4n^2/\kp^2$, and without the viscous couplings, up to the errors in \cref{sec:co3}. There is no pressure term in the equation of $w_a$. Therefore $w_a$ vanishes outside the ring of the source, $\Omega_a$ is exponentially small there except for the part from $\Phi_a$, and $\Phi_a$ is a solution of $T\Phi=0$ there.

\begin{lemma}\label{lem:co1}
Let $p\ge1$, $\n{G^{(j)}}\le G_j$, $\n{w_0^{(j)}}\le w_j$ with $G_{j+1}\ge pG_j$, $w_{j+1}\ge pw_j$, both supported in the ring. In the variables of the ring, with $\tau=l'T'$, we have
\begin{align*}
 \bigl\|T_D^{-1}(\pa_r+b_1)(\e^{-iltW}G)\bigr\|&\la\frac{G_0}p,\quad\text{and }\la\frac1\tau\Bigl[G_0+\min\Bigl(\frac{G_1}p,\ \frac{G_1}\tau+\frac{G_2}{\tau p}\Bigr)\Bigr]\ \text{ for }\tau\ge p,\\
 \bigl\|T_D^{-1}(\e^{-iltW}w_0)\bigr\|&\la\frac{w_0}{p^2},\quad\text{and }\la\min\Bigl(\frac{w_1}{\tau p^2},\ \frac{w_2}{\tau^2p^2}\Bigr)\ \text{ for }\tau\ge p.
\end{align*}
The derivatives $\pa_r$ of these functions are at most $G_0$, and at most $w_0/p$ and, for $\tau\ge p$, $w_1/(\tau p)$.
\end{lemma}
\begin{proof}
Let $m=r/\kp^2$. Since $m'/m=b_1$, $T\Phi=(\pa_r+b_1)F$ with $\Phi=0$ at $r=1$ gives
\[
 \int\bigl(|\Phi'|^2+k^2|\Phi|^2\bigr)m\,dr=\int F\,\bar\Phi'\,m\,dr ,
\]
so $\n{\Phi'}+p\n\Phi\la\n F$. In the same way $T\Phi=w$ gives $\n{\Phi'}+p\n\Phi\la\n w/p$. These are the bounds without $\tau$. Now let $\zeta=(2iltr)^{-1}$, so that $\pa_r\e^{-iltW}=\zeta^{-1}\e^{-iltW}$. For $\Phi_0=\zeta\e^{-iltW}G$ we have $\Phi_0'=\e^{-iltW}(G+(\zeta G)')$ and
\[
 T\Phi_0=(\pa_r+b_1)(\e^{-iltW}G)+(\pa_r+b_1)\bigl(\e^{-iltW}(\zeta G)'\bigr)-k^2\Phi_0 .
\]
The function $T_D^{-1}(k^2\Phi_0)$ is at most $C\n{\Phi_0}$ by the energy identity. This gives $\tau^{-1}(G_0+G_1/p)$. If the bound is applied once more to the second term, we get $\tau^{-1}G_0+\tau^{-2}(G_1+G_2/p)$. For the second line write
\[
 \e^{-iltW}w_0=(\pa_r+b_1)(\e^{-iltW}\zeta w_0)-\e^{-iltW}(\pa_r+b_1)(\zeta w_0) .
\]
The first term gives $\tau^{-2}(w_0+w_1/p)$, the second $w_1/(\tau p^2)$, and this is the largest because $\tau\ge p$ and $w_1\ge pw_0$. Once more for the second term: $w_2/(\tau^2p^2)$. The bounds of the derivatives follow in the same way.
\end{proof}

\emph{The times after the block.} If the source acts on the block $T'_s$ and the output is taken at $T'\ge T'_s$, then $\n{\tilde G^{(j)}}\le(T_s'^2/T')\,q_j$ and $\n{w_0^{(j)}}\le T'_sp^2f_j$. Here we use that $|\pa_rD|\,t\la1$ during the life time, and that the source modes live at least until $T'_s$. In the integral $\int\e^{iltW}\Phi_a\,dt$ of the lift-up the part with $\tilde G$ contributes only at $T'\simeq T'_s$, up to a logarithm, and the part with $w_0$ until $T'\simeq\max(T'_s,p/l')$. The energy identity for $\Omega_a$ and for $(\pa_r+iltW')\Omega_a$ (\sref{F}{Lemma 1}), on the ring without the wall, gives $\n{\Omega_a}$ and its derivative from the integrals of $|\chi|$, $|\chi'|$, $|\Phi_a|$, $|\Phi_a'|$.

\emph{\cref{st:coA}} now is a maximization. The $q_j$, $f_j$, $\chi$ are products of powers and minima of the frequencies of $\alpha,\beta$ and $T'_s$. For every affine function in \eqref{co:sizes} the maximum of the quotient over the polyhedra of all frequencies, $T'_s\le T'$, and $R$ is computed by a program, as described in \cref{sec:counts}. All maxima are $0$ in the exponent.

\subsection{The sources of $V$}\label{sec:co3}

We have $[\pa_t+ilW,\pa_r]=2ilr$. From \eqref{co:Gt} $\pa_t\tilde G=g-D\tilde G-\tilde G/t$, and a computation gives exactly
\[
 (\pa_t+ilW+D)\bigl[-(\pa_r+b_1)(\e^{-iltW}\tilde G)\bigr]=-(\pa_r+b_1)(\e^{-iltW}g)+\e^{-iltW}\bigl[t^{-1}(\pa_r+b_1)\tilde G+D'\tilde G\bigr].
\]
With $\int g\,ds$ in place of $\tilde G$ there would be a term $2ilr\,\e^{-iltW}\int\!\int g$, which is too large by a factor up to $T'$. With $\tilde G$ the commutator is a source of the size $q_1$ and belongs to $V$. So $V=\Ucore-U_a$ has zero data, the condition $V=-U_a$ at the wall, which is removed in \cref{sec:tc5}, and the sources
\begin{itemize}
\item $\mathsf V_c$: the curvature $-ilc\,\Phi_a$, as an impulsive source;
\item $\mathsf V_\nu$: the couplings $-2\nu nl\,T\Omega_a$ and $2\nu nl\,\kp^{-4}w_a$. The first is a rough source and costs $\nu'^{1/2}n\,l'\n{D_k\Omega_a}_{L^2_tL^2}$. The second is smaller;
\item $\mathsf V_y$: (1) $-\e^{-iltW}[t^{-1}(\pa_r+b_1)\tilde G+D'\tilde G]$, with $\n\cdot\la q_1+q_0$; (2) the rest of $\nu Tw_a$ after the damping $D$. In $\nu T(\pa_r+b_1)(\e^{-iltW}\tilde G)$ it is $(\pa_r+b_1)$ of $\nu\,O(|\tilde G''|+l'T'|\tilde G'|+(l'T'+p^2)|\tilde G|)$ up to $D'\tilde G$, and the $p^2$ is in $D$. It costs $(\nu'T')^{1/2}T'(q_2+l'T'q_1+pq_1)$. For $w_0$ it costs $(\nu'T')^{1/2}w_1+\nu'l'T'^2w_1$. For $n=0$ there is in addition $\nu r^{-2}w_a$, because $k_*\ne k$. It costs at most $(\nu'T')^{1/2}(T'q_0+w_0)$ for $T'\le1/\nu'$, where the part without a derivative of $\tilde G$ and $w_0$ are impulsive sources, and this is not more than the numbers before; (3) the viscous part $\nu\,O(l_\alpha ta_\alpha'+a_\alpha''+p_\alpha^2a_\alpha)$ of $\pa_ta_\alpha$ in the integration by parts with $K_\beta$. There is no second derivative of it available, and it is a force. (For the lift-up part of $\pa_ta_\alpha$ see \cref{sec:co2}.)
\end{itemize}
The maxima for \cref{st:coB}, again with two times $T'_s\le T'$, are $0$. This proves Statements \ref{st:coA} and \ref{st:coB}.

\subsection{The slope of $U_a$ at the wall}\label{sec:tc5}

\begin{lemma}\label{lem:tc4}
Let $U_a$ be generated on the ring $R\le\frac18$. There is a field $C$ such that $U_a+C$ is no-slip, and $C$ and the sources which it adds to the equation of $V$ cost at most $\Lambda\lam^{-1/2}R^{2/3}$ in $N^\fl$ for $n\ne0$, and at most $\Lambda\lam^{-3/4}$ for $n=0$.
\end{lemma}
\begin{proof}
Let $m_a=\Phi_a'(1)$. We have $T\Phi_a=0$ for $r\ge2R$. By the decay of $H_1$ and the sizes in \cref{st:coA} $|m_a|\le\Lambda R\,\e^{-cL}\jb n^{-A}$ for $n\ne0$ and every $A$. (For $n\ge2$ there is the additional power $R^{n-1}$.) For $n=0$ the potential is nearly constant for $R\ll r\ll1/L$, and we have only $|m_a|\le\Lambda\,\e^{-cL}$. The life time of the block is at most $\min(\lam^{-1}(LR)^{-2/3},R^2/\nu)$. So for $n\ne0$
\[
 m_0=\n{m_a}_{L^2_t}\le\Lambda\lam^{-1/2}R^{2/3}\e^{-cL}\jb n^{-A},
\]
and for $n=0$
\[
 m_0\le\Lambda\min(\lam^{-1/2}R^{-1/3},R\nu^{-1/2})\,\e^{-cL}\le\Lambda\lam^{-3/4}\e^{-cL}.
\]
For $m_1=\n{m_a'}_{L^2_t}$ we use that $\pa_tU_a$ on the ring is $-ilWU_a$ plus the source and the viscous terms. On a block $t\simeq T$ these are at most $\Lambda/T$ times the size of $U_a$, so $m_1\le\Lambda(L+T^{-1})m_0$. For $T\le1$ we have $|U_a|\le\Lambda t$ and $m_1\le\Lambda T^{1/2}$. The correction of a slope is the one of \cref{prop:tb5}, and its cost is the second line of \eqref{tb:list}. All exponents of $\nu$ there are nonnegative except for $\nu^{-1/4}\bb$, and $\bb\le(\nu/L)^{3/8}p\le\nu^{3/8}L^{5/8}\jb n$ or $\bb\le C(\nu L^2)^{1/3}$. The factors $\e^{-cL}\jb n^{-A}$ remove the powers of $L$ and $n$.
\end{proof}

So $\eps^2C$ has $N^\fl\le\Lambda\lam^{1/4}\mu$. It is put into $D$, and from now on $U_a$ stands for $U_a+C$. There is no slope from $F$ and $P$, because packets contain their own layer at the wall and the packets of small rings have a slope of the same kind, which \sref{XQ}{Section 5} puts into $w$.

\section{Products of fields on different rings}\label{sec:rings}

Let the source of the second-order field $U_a$ or $V$ be on the ring $r\simeq R$ and the other factor of a product on the ring $r\simeq\rho$. If $\rho\ne R$, we need the size of $U_a$ and $V$ away from the ring of their source, and the times at which this size has to be used. The first part of this section is for rings above $(\nu/l)^{1/4}$; \cref{sec:tc4} treats all rings $\rho\le r_\nu=\nu^{1/4}$.

\subsection{The sizes away from the source}\label{sec:co6}

\emph{$V$.} The norm is global. In the variables of the two rings $R^{-1/2}N'_R(V^\circ)=\rho^{-1/2}N'_\rho(V^\circ)$. For $\rho\le R$ we use this without any gain, for $\rho>R$ with the factor of \cref{lem:co3}. $V$ lives longer than its source, so the costs are taken at $\min(T,\text{life of the source})$. In the products of the part $\mathsf V_y$ with $U_a$, $D$ and a second $\mathsf V_y$ we use the exponent $\frac76$ for $n\gg1$ and $\frac12$ for bounded $n$, in all others the exponent $\frac12$ for all $n$. Without the decay the product $V\cdot\nabla D$ would exceed the allowed cost by $\lam^{-1/8}$ at $R=\nu^{1/4}$, $T=\nu^{-1/2}$, $\rho\simeq1$.

\emph{$U_a$.} Only $\Phi_a$ and the part of $\Omega_a$ which it generates exist outside the ring. $T\Phi=0$ there. The modes with $l\max(R,\rho)\ge1$ or with large $n$ are exponentially small or smaller than any power, if the rings are different. For the others
\[
 |v_r|\la|v_r|_R\times\Bigl(\frac\rho R\Bigr)^{n-1}\ (\rho<R,\ n\ge1),\qquad\Bigl(\frac R\rho\Bigr)^{n+1}\ (\rho>R),\qquad\frac\rho R\ (\rho<R,\ n=0),
\]
and $v_r=-\Phi/(ir)$ has the same size in the variables of all rings. 

\emph{The streak of $\Phi_a$ on another ring.} For $n\ne0$ the potential $\Phi_a$ generates the part of $\Omega_a$ on the ring $\rho$. (For $n=0$ there is no lift-up.) We need its size while the source acts (\cref{lem:co4}) and its decay afterwards (\cref{lem:co5}). The time scale on the ring $\rho$ is $T_\rho=(\nu l^2\rho^2)^{-1/3}$, even if the source on a smaller ring lives longer.

\begin{lemma}[the streak on another ring]\label{lem:co4}
Let $1\le|n|\le C$, and let the rings $R$ and $\rho$ be disjoint. Let the source act during a time of length $T_s\le T$, $\si_*=\min(T_s,T_\rho)$, and let $A$ be the maximum up to the time $T$ of the bound of $|2n\kp^{-2}\Phi_a|$ on the ring $\rho$ that follows from \cref{lem:co1} and the decay above. Then the part of $\Omega_a$ that is generated by $\Phi_a$ satisfies on the ring $\rho$ up to the time $T$
\[
 |\pa_r^j\Omega_a|\le\Lambda\rho^{-j}\bigl(1+l\rho^2\min(T,T_\rho)\bigr)^j\,\si_*\,A,\qquad j=0,1,2 .
\]
Here $\Lambda$ is a power of $\log(1/\nu)$, which may change from line to line. No regularity of $\Phi_a$ in time is used.
\end{lemma}
\begin{proof}
We write $n$ for $|n|$. In $S=\pa_r^2+b\pa_r-k^2$ we have $rb=1+2l^2r^2\kp^{-2}\in[1,3]$ and $k^2=n^2r^{-2}+l^2$, and $S$ has the maximum principle. Modes with $l\max(R,\rho)\ge\Lambda$ are smaller than any power of $\nu$. For $1\le l\max(R,\rho)\le\Lambda$ the proof below loses only powers of $\Lambda$. So let $l\max(R,\rho)\le1$. Let $g=2in\kp^{-2}\Phi_a$. Put $\eps=(\nu/(l\rho^4))^{1/3}$. Then $l\rho^2T_\rho=\eps^{-1}$, $\nu\rho^{-2}T_\rho=\eps^2$, $\nu lT_\rho^2=\eps$.

\emph{Step 0. The bound $|\Omega_a|\le CT_sA$.} By Kato's inequality it is enough to have a function $\phi\ge0$ with $S\phi\le0$, $|g|\le CA\phi$, and $\phi\le C$ on the ring $\rho$. For $R<\rho$ we have $|g|\le CA(\rho/r)^n$ for all $r$, also on the source ring and inside it, and $Sr^{-n}\le0$. For $R>\rho$ we have $|g|\le CA\min(r,l^{-1})^n\rho^{-n}$, and we take $\phi=\rho^{-n}\min(r^n-\frac14l^2r^{n+2},\frac58l^{-n})$ for $lr\le1$ and $\phi=\frac58(l\rho)^{-n}$ for $lr\ge1$. Here $S(r^n-\frac14l^2r^{n+2})\le l^2r^n(\frac2n-1-(n+1)+\frac14)\le0$ for $lr\le1$.

This proves the case $j=0$ if $T\le\Lambda T_\rho$. It also proves it for all $R\ge\rho/32$ and all $T$: there $w_a$ and $\Phi_a$ are smaller than any power after the life time $\Lambda(\nu l^2R^2)^{-1/3}\le\Lambda T_\rho$ on the ring $R$ (or $\Lambda(\nu l)^{-1/2}$ for $R\le(\nu/l)^{1/4}$, and then $\eps\ge c$), so only the times $s\le\Lambda T_\rho$ contribute to the integral of $|g|$. In all cases $T\le\Lambda(\nu l)^{-1/2}=\Lambda\eps^{-1/2}T_\rho$, because later the field is smaller than any power. This includes the times after the end of the source. So the lemma with $j=0$ holds for $\eps\ge\Lambda^{-1}$, too. In the steps 1 and 2 let $R<\rho/32$, $T\le\Lambda\eps^{-1/2}T_\rho$, and let $\eps$ be smaller than a large negative power of this $\Lambda$. Write $\Omega_a(t)=\int_0^tU_s(t)\,ds$, where $U_s$ solves the homogeneous equation with the data $g(s)$ at the time $s$, and $\si=t-s$.

\emph{Step 1. The explicit part.} Let $\chi=1$ on $[\frac\rho4,4\rho]$ and $\chi=0$ outside of $[\frac\rho8,8\rho]$, and
\[
 U_0=\e^{-il\si W}u_0,\qquad u_0=\chi g\,\exp\bigl(-\tfrac43\nu l^2r^2\si^3-\nu l^2\si\bigr).
\]
On the support of $\chi$ we have $T\Phi_a=0$, so $|(r\pa_r)^jg|\le C_jA$. On the wall $g=0$. In the equation for $U_0$ the term $4\nu l^2r^2\si^2u_0$ cancels, and the error
\[
 \nu\bigl(\pa_r^2+b\pa_r-n^2r^{-2}\bigr)u_0+2i\nu l\si\bigl(2r\pa_r+1+rb\bigr)u_0
\]
is at most $C\nu(\rho^{-2}+l\si)(1+X)^2\e^{-X}A$, $X=\frac43\nu l^2r^2\si^3$. Its integral over $\si$ is at most $C(\eps^2+\eps)A$.

\emph{Step 2. The rest.} Let $v=U_s-U_0$. The error of Step 1 contributes at most $C\eps A$ to $|v|$. The other part has the data $(1-\chi)g$, and $|(1-\chi)g|\le CA(\rho/r)^n$ for $r\le\frac\rho4$, $\le CA$ for $r\ge4\rho$. For $\theta\ge\rho^{-1}$ and a large $C$ the functions
\[
 \Bigl(\frac\rho r\Bigr)^n\e^{-\theta(r-\rho/4)_++C\nu\theta^2\si},\qquad \e^{\theta(r-4\rho)+C\nu\theta^2\si}
\]
are supersolutions, the second one because $\theta b\le3\theta/r\le k^2+C\theta^2$. With $\theta=c\rho/(\nu\si)$ they give at most $CA\exp(-c\rho^2/(\nu\si))$ on the ring $\rho$. Here $\nu\si\rho^{-2}\le\Lambda\eps^{3/2}$, so this is at most $C\eps A$. Hence $|U_s|\le C(\e^{-c(\si/T_\rho)^3}+\eps)A$ on the ring $\rho$, and the integral over the times $s$ of the source is at most $C\min(T_s,T_\rho)A+C\eps T_sA\le C(1+\Lambda\eps^{1/2})\si_*A$.

\emph{Step 3. Derivatives,} for all $R$ and $\eps$. Let $t\le T$, $\si_1=\min(t,T_\rho)$, $\delta=c\rho/(1+l\rho^2\si_1)$, $r_0\simeq\rho$, $t_0=\max(0,t-\delta^2/\nu)$ and $\tau=t-t_0$. Consider $|r-r_0|\le\delta$, $t_0\le t'\le t$. Then $\tau\le\si_1$ and $l\rho\delta\tau\le1$. This is clear for $t\le T_\rho$. For $t\ge T_\rho$ we have $\delta\le\eps\rho$, so $\tau\le\delta^2/\nu\le T_\rho$. With $\si=t'-t_0$ and $u=\e^{il\si W(r)}\Omega_a$ the equation is, as in Step 1,
\[
 \pa_{t'}u=\nu\bigl(S+4il\si r\pa_r+2il\si(1+rb)-4l^2\si^2r^2\bigr)u+\e^{il\si W}g .
\]
In the units $\delta$ and $\delta^2/\nu$ its coefficients are bounded by powers of $l\rho\delta\tau$ and of $\delta/\rho$, together with their $r$-derivatives. An $r$-derivative of $\e^{il\si W}$ or of $g$ costs at most $C\delta^{-1}$. If $t_0=0$, the data are zero. Otherwise the length in time is $\delta^2/\nu$. So the local estimates give
\[
 |\pa_r^ju|\le C\delta^{-j}\bigl(\sup|u|+\min(\tau,T_s)A\bigr)\le\Lambda\delta^{-j}\si_*A,
\]
and the same for $\Omega_a$. On the wall $u=g=0$. There the case $j=2$ also needs the terms of first order, which do not vanish on the wall. They are harmless, because $\int_0^\infty|\pa_x^2\e^{s\pa_x^2}1|\,ds\le C$ for the heat flow on the half line with the value zero at $x=0$.
\end{proof}

\subsection{After the end of the source}\label{sec:after}
\cref{lem:co4} does not say that the streak disappears after the time $T_\rho$. It only stops growing. This is the next lemma. Put $p=\max(1,|n|,l\rho)$ and $\eps_p=(\eps^{-1}+p)^{-1}\le\eps$.

\begin{lemma}[after the source]\label{lem:co5}
Let $n$ be an integer and $N\ge1$. Let $\rho\ge(\nu/l)^{1/4}$, which means $\eps\le1$, or let $p>1$. Let $(\pa_t+ilW-\nu S)\Omega=0$ for $t\ge t_1$ on the larger ring $I_N=(\rho/C_N,\min(C_N\rho,1))$, with $\Omega=0$ at $r=1$ if the ring meets the wall, and let $M$ be the maximum of $\rho^{-1/2}\n{\Omega(s)}_{L^2(I_N)}$ for $t_1\le s\le t$. Then for $t\ge t_1+2T_\rho/(1+\eps^2p^2)$ on the ring $\rho$
\[
 |(\rho\pa_r)^j\Omega(t)|\le C_N\,\eps_p^{-j-1/2}\bigl[\e^{-c(1+\eps^2p^2)(t-t_1)/T_\rho}+\eps_p^N\bigr]M,\qquad j=0,1,2 .
\]
Nothing is assumed about the regularity of the data at the time $t_1$.
\end{lemma}
\begin{proof}
Let $I$ be a ring of this kind and $\mathcal L=ilW-\nu S$ on $I$ with the value zero at both ends, in the space $L^2(I;r\kp^2dr)$. Then $\mathcal L$ is m-accretive, $\mathrm{Re}\langle\mathcal Lu,u\rangle=\nu\n{D_ku}^2$. Let $\mu=T_\rho^{-1}$. By \eqref{co:res} for $S$ with $\gamma'=0$ we have $\n{(\mathcal L+i\omega)u}\ge c\mu\n u$ for all real $\omega$. By the theorem of Gearhart and Pr\"uss in the quantitative form of Wei (see \CMWZ) $\n{\e^{-t\mathcal L}}\le C\e^{-c\mu t}$. Let $\mu_p=\mu(1+\eps^2p^2)$. Then $\n{\e^{-t\mathcal L}}\le C\e^{-c\mu_pt}$. If $p=1$, this is clear, since then $\eps\le1$ and $\mu_p\le2\mu$. (This contains the case $n=0$, $l\rho\le1$, in which $k$ has no lower bound $c/\rho$. Here $k$ is the true one, not $k_*$ of \eqref{co:Gt}.) If $p>1$, then $p=\max(|n|,l\rho)$ and $k\ge cp/\rho$ on the ring, so that also $\n{\e^{-t\mathcal L}}\le\e^{-c\nu p^2\rho^{-2}t}$, and $\mu_p=\mu+\nu p^2\rho^{-2}$, because $\nu\rho^{-2}=\eps^2\mu$. Here $\eps\le1$ is not needed.

Let $I_0\subset I_1\subset\dots\subset I_N$ be rings, $I_0$ the ring $\rho$, and $\chi_i$ a cutoff, $\chi_i=1$ on $I_i$, with support in $I_{i+1}$. Then $u=\chi_i\Omega$ vanishes at the ends of $I_{i+1}$ and has the source
\[
 -\nu[S,\chi_i]\Omega=h_1'+h_2,\qquad h_1=-2\nu\chi_i'\Omega,\quad|h_1|\le C_N\nu\rho^{-1}|\Omega|,\quad|h_2|\le C_N\nu\rho^{-2}|\Omega| .
\]
With zero data this source produces during a time $\mu_p^{-1}$ at most
\[
 C\bigl(\nu^{-1/2}\mu_p^{-1/2}\sup\n{h_1}+\mu_p^{-1}\sup\n{h_2}\bigr)\le C_N\eps_p\sup\n\Omega_{I_{i+1}}
\]
by the energy identity, since $\nu\rho^{-2}\mu_p^{-1}=\eps^2(1+\eps^2p^2)^{-1}\le2\eps_p^2$. We divide $(t_1,t)$ into intervals of this length and use the decay of $\e^{-t\mathcal L}$ after each of them, one half of the rate for the supremum and the other half for the geometric series. With $a_i(t)=\n{\Omega(t)}_{L^2(I_i)}$ this gives
\[
 a_i(t)\le C\e^{-c\mu_p(t-t_1)}a_{i+1}(t_1)+C_N\eps_p\sup_{t_1\le s\le t}\e^{-c\mu_p(t-s)}a_{i+1}(s),
\]
and after $N$ steps $a_0(t)\le C_N(\e^{-c\mu_p(t-t_1)}+\eps_p^N)\sup_{t_1\le s\le t}a_N(s)$. This is the lemma in $L^2$. The maximum and the derivatives on the ring $\rho$ follow from the norm on $I_1$, which is a little larger, as in Step 3 of \cref{lem:co4} with $g=0$ and $\delta=c\,\eps_p\rho$. There $\delta^2/\nu=c^2\eps_p^2T_\rho/\eps^2\le\mu_p^{-1}$, $l\rho\delta\cdot\delta^2/\nu\le c$ and $k\delta\le c$, and $|u|$ is at most $C\delta^{-1/2}$ times the norm in $L^2(dr)$ on the cylinder.
\end{proof}

\subsection{The times in the counts}\label{sec:times}
Let $U_a$ have its source on the ring $R$.
\begin{itemize}
\item \emph{The source ends.} The equation that defines $w_a$ has the damping $D$ and no diffusion. By \eqref{co:Gt}, with $D\ge4\nu l^2r^2t^2+\nu r^{-2}$, $\tilde G$ and $w_0$, and with them $w_a$ and $\Phi_a$, are smaller than any power of $\nu$ after the time $\Lambda\min(T_R,R^2/\nu)$, $T_R=(\nu l^2R^2)^{-1/3}$, if the sources $g$, $f$ are. For $R\ge(\nu/l)^{1/4}$ they are: they are products of two packets, one of which has an axial frequency at least $l/2$ and contains the factor $\exp(-c\nu l^2r^2t^3)$. The same holds for the toroidal source $\chi$. For large $p$ one of the packets and $D$ also contain the damping $c\nu p^2R^{-2}$, and the time is $\Lambda T_R/(1+\eps^2p^2)$. What the diffusion $\nu T$ would do in addition is contained in $V$. Its cost is $\mathsf V_y$ (2) in \cref{sec:co3}. For $R\le(\nu/l)^{1/4}$ the products on the ring $R$ after the time $R^2/\nu$ are not sources of $U_a$ but forces in $V$ (part (b) of the proof of \cref{lem:tc3}).
\item \emph{$\rho\le R$.} The source ends before $\Lambda T_\rho$, and the streak stays. It is counted for all $t\le\min(T_\rho,\rho^2/\nu)$ with the size $\si_*A$ of \cref{lem:co4}.
\item \emph{$\rho>R$.} If $R\ge(\nu/l)^{1/4}$, then $T_\rho\le T_R$, and the streak is counted as long as the source acts. If $R\le(\nu/l)^{1/4}$, the source ends at $R^2/\nu$, and this may be earlier than $\min(T_\rho,\rho^2/\nu)$. Between these times $\Phi_a=0$, but the streak and the integral $\xi$ below still have the size $\si_*A$. By \cref{lem:co6} these times cost no more than the times at which a source acts.
\item \emph{After these times.} Let $\rho\ge(\nu/l)^{1/4}$, or $\rho\le(\nu/l)^{1/4}$ and $t\le\rho^2/\nu$. In the second case $T_\rho\ge\rho^2/\nu$, and only a field with $p>1$ on the ring of its source ends earlier. Let $t_1$ be the time after which the sources are smaller than any power of $\nu$: on the ring of the source $t_1=\Lambda T_\rho/(1+\eps^2p^2)$. On another ring $p\le\Lambda$, and $t_1=\Lambda T_\rho$, or $\Lambda T_R$ if $\rho>R$ and the source lives longer than $T_\rho$. We count until $t_2=t_1+\Lambda\mu_p^{-1}$, which is $t_1$ with another $\Lambda$. By Duhamel's formula the rest of the sources after $t_1$ contributes at most $C_N\nu^N$ to $\Omega_a$, because $\e^{-t(ilW-\nu S)}$ is a contraction in $L^2((0,1);r\kp^2dr)$ and only times $t\le\Lambda(\nu l)^{-1/2}$ matter: after this time all fields of the mode are smaller than any power of $\nu$, because the semigroup of \CMWZ\ decays at the rate $c(\nu l)^{1/2}$. We apply \cref{lem:co5} to the other part, which has no source after $t_1$.

\emph{The rows at these times.} For a field $U_a$ of a product let $d$ be the time until which the counts contain it:
\begin{equation}\label{co:end}
 d=\begin{cases}\min\bigl(T_\rho,\rho^2/(\nu p^2)\bigr)&(R\simeq\rho),\\T_\rho&(R>\rho),\\\max\bigl(T_\rho,\min(T_R,R^2/\nu)\bigr)&(R<\rho).\end{cases}
\end{equation}
In the third case the field is counted without a condition as long as its source acts, also if $t>T_\rho$, and the streak then has the length $\min(t,T_\rho)$. After the source the field is counted until $T_\rho$. So $t_1=\Lambda d$. If the formulas for the sizes of $\Omega_a$ are used at a later time $t$ as if the field did not decay, then by \cref{lem:co7} below a row is at most $C\max(1,\max_it/d_i)^8$ times the allowed cost, with the maximum over the fields $U_a$ of the product.

\emph{The size $M$.} On the ring of the source we use the energy on the whole pipe. Since $S$ is symmetric and $\le0$ in $L^2((0,1);r\kp^2dr)$ and $\Omega_a=0$ at $r=1$, $\int_0^1|\Omega|^2r\kp^2dr$ does not increase after $t_1$. On the ring $r\kp^2\simeq\rho\,\kp(\rho)^2$, so for $t\ge t_1$
\begin{equation}\label{co:Mglobal}
 \rho^{-1/2}\n{\Omega(t)}_{L^2(I_N)}\le C_N\,\rho^{-1}\kp(\rho)^{-1}\Bigl(\int_0^1|\Omega_a(t_1)|^2r\kp^2dr\Bigr)^{1/2}.
\end{equation}
The integral on the right is $C\rho^2\kp(\rho)^2A_\rho^2$ from the ring $\rho$, where $A_\rho$ is the counted size $\rho^{-1/2}\n{\Omega_a}_{L^2}$ on the ring of the source, and the streaks on the other rings $\rho'$. They exist only for $n\ne0$, they are not small only for $|n|\le\Lambda$ and $l\max(\rho,\rho')\le\Lambda$, so that $\kp(\rho')\le\Lambda$, and there $|\Phi_a(\rho')|\le C\min(\rho'/\rho,\rho/\rho')A_\Phi$, where $A_\Phi$ is the size on the ring $\rho$. Since the lift-up during the time $T_s$ is at most $T_s|\Phi_a|$, each ring contributes at most $\Lambda\rho'^2\min(\rho'/\rho,\rho/\rho')^2(T_sA_\Phi)^2\le\Lambda\rho^2(T_sA_\Phi)^2$, and there are at most $\Lambda$ rings with $\rho'\ge\rho$. For $\rho'<\rho$ the sum converges. So $M\le\Lambda A_\rho$, if $A_\rho$ contains the number $T_sA_\Phi$ of the ring of the source, as it does in the counts. On another ring the sources of $\Omega_a$ are known for all times and Step 0 of \cref{lem:co4} gives $M\le\Lambda\eps^{-1/2}$ times the counted size, since $T_s\le\Lambda\eps^{-1/2}T_\rho$.

\emph{Conclusion.} By \cref{lem:co5} with $t\ge t_1+\Lambda\mu_p^{-1}$, $\Omega_a$ and its first two derivatives are at most $C_N\eps_p^{-5/2}(\e^{-c\Lambda}+\eps_p^N)M$. Here $\eps_p^{-1}=\eps^{-1}+p$ is at most a fixed power of $\nu^{-1}$, because the seed is cut at the frequencies $\nu^{-8}$ (\cref{sec:cut}), so $\e^{-c\Lambda}$ is smaller than every power of $\eps_p$. With $M\le\Lambda\eps^{-1/2}A$, where $A$ is the counted size at the time $t_1$, every field $U_a$ of the product has at the times after its own $t_2$ at most $\Lambda\eps_p^{N-3}$ times this size, with its own $p$. The formulas for the sizes of $\Omega_a$ do not decrease in the time. (For $\Phi_a$ on another ring they may decrease after the end of the source, at most like a power of $t/d$, and $\Phi_a$ itself is then smaller than any power of $\nu$.) So at every time $t$ each of the one or two fields $U_a$ is at most $\Lambda$ times its formula at the time $t$.

Let $U_j$ be the field of the product for which $t/d_j$ is the largest one. If $t\le t_{2,j}\le\Lambda d_j$, then $t\le\Lambda d_i$ for all fields $U_a$ of the product, and by \cref{lem:co7} the row is at most $\Lambda$ times the allowed cost. If $t\ge t_{2,j}$, then the source of $U_j$ has ended, and $U_j$ has in addition the factor $\eps_{p_j}^{N-3}$. Let $\mu_j$, $\eps_j$, $p_j$, $l_j$ belong to $U_j$ ($p_j\le\Lambda$ for a streak from another ring). If $\eps_j\le1$, only $t\le\Lambda(\nu l_j)^{-1/2}$ matters, since later $U_j$ is smaller than any power of $\nu$. By \eqref{co:end} $d_j^{-1}\le C\mu_j$, so
\[
 \max_i\frac t{d_i}=\frac t{d_j}\le\Lambda\,\eps_j^{-1/2}(1+\eps_j^2p_j^2)\le\Lambda\,\eps_{p_j}^{-5/2} .
\]
If $\eps_j\ge1$, then $t\le\rho^2/\nu$, and $t/d_j\le p_j^2\le\eps_{p_j}^{-2}$. So the cost is at most
\[
 \Lambda\,\eps_{p_j}^{N-3}\,\eps_{p_j}^{-20}\quad\text{times the allowed cost, and } N=24\text{ is enough.}
\]
The gain and the growth belong to the same field. This is important if the two fields have very different life times: the field with the smallest $T_\rho$ need not be one that decays. For example, let $\rho=\nu^{1/10}$, $t=\nu^{-5/12}$, let $U_1$ have its source on the ring $R_1=\nu^{1/5}$ with $l_1\simeq\nu^{-1/20}$, and let $U_2$ have $l_2\simeq1$ and its source on the ring $\rho$. Then $T_{\rho,1}=\nu^{-11/30}<T_{\rho,2}=\nu^{-2/5}<t$, but the source of $U_1$ acts until $T_{R_1}=\nu^{-13/30}>t$. Here $d_1=T_{R_1}$, $U_1$ contributes nothing to the growth, and $U_2$ pays for $(t/d_2)^8$.

If $\eps_j\ge c$ and $p_j\le C$, then $t\le\Lambda d_j$, and \cref{lem:co7} is enough without \cref{lem:co5}. The same holds on the ring of the source for the part of $\Omega_a$ from $\chi$.

(For the packets and their inner part $F$ \cref{lem:co5} is not needed. Their toroidal part contains the factor $\exp(-\frac43\nu l^2r^2t^3)$ of the ring $r\simeq\rho$ by definition (\sref{XQ}{Section 5}). So the streak of $F$ stays until $T_\rho$, also after the end of the packet on its own ring, and it is counted up to this time.)
\item \emph{$t\ge\rho^2/\nu$.} For $\rho\le(\nu/l)^{1/4}$ this is earlier than $T_\rho$. These times are part (b) of the proof of \cref{lem:tc3}. For $\rho\ge(\nu/l)^{1/4}$ they are contained in the last item.
\end{itemize}

\subsection{Force or corrector}\label{sec:choice}
In the terms with $\Phi_a\pa_rP$ the time integral is the function $\xi$ of the corrector (\sref{E}{Section 4}),
\[
 \xi(t)=\int_0^t\e^{-il(t-s)W}\exp\bigl(-\tfrac43\nu l^2r^2(t-s)^3\bigr)\Phi_a(s)\,ds .
\]
It contains the decay by definition, so $|\pa_r^j\xi|\le C\rho^{-j}\bigl(1+l\rho^2\min(T,T_\rho)\bigr)^j\si_*\sup|\Phi_a|$ on the ring $\rho$ directly, and $\xi$ is smaller than any power of $\nu$ at the distance $\Lambda T_\rho$ from the source times. \cref{lem:co5} is not needed for $\xi$, and this kernel is not used for $\Omega_a$.

On the ring of the source there is one more point. For $p>1/\eps$ the count stops at the time $\rho^2/(\nu p^2)<T_\rho$, $p=\max(|n|,l\rho)$, and the kernel above does not decay so early. For $\Phi=\Phi_a$ we therefore use the kernel with the additional factor $\exp(-\nu p^2\rho^{-2}(t-s))$. Then $\xi$ is smaller than any power of $\nu$ at the distance $\Lambda T_\rho/(1+\eps^2p^2)$ from the source times, and its bounds do not change. In $(\pa_t+W\pa_z)Z=f_0+R$ the new factor gives the term $-\nu p^2\rho^{-2}Z$ in $R$. The first term of $R$ is $2i\,\xi\,\pa_zP^\Omega=Z/t$, so the new one is at most $\nu p^2\rho^{-2}t$ times this term. It costs nothing for $t\le\rho^2/(\nu p^2)$, and later $\xi$ decays.

After the end of the source $\xi$ does not vanish, also for $n=0$, where there is no streak. Moreover, the products with $f_0=2it\,\Phi\,\pa_zP^\Omega$ ($\Phi$ is $\Phi_a$ or the one of another field) are counted with the smaller one of two costs: $f_0$ as a force, or the corrector $Z=2it\,\xi\,\pa_zP^\Omega$. So one cannot say that after the source the cost is zero because $f_0=0$: the choice made before is still there.

\emph{The choice.} For a packet and a source let $c_f(t)$ be the cost of $f_0$ as a force up to the time $t$, and $c_\xi(t)$ the cost of the corrector at the time $t$, both divided by the allowed cost. In the counts $c_f$ is the product of a number that depends only on the frequencies and on the ring, of $l_PT'$ with the axial frequency $l_P$ of the packet, and of $\min(\n\Phi_{L^2_tL^\infty}|\mathbf a|_2,\n\Phi_{L^2_tL^2}|\mathbf a|_\infty)$. Here $|\mathbf a|$ contains the time only in $\min(T',n/l)$, and the norms of $\Phi$ are the bounds on $(0,t)$. The modes of the packet and of $\Phi$ are fixed, and the envelopes are used without their decay. So all factors in $c_f$ are nondecreasing in $t$, and $c_f(2t)\le Cc_f(t)$. This is a statement about these upper bounds and not about the true fields. Let $T_*$ be the last time with $c_f\le1$. We use the force $(1-\psi)f_0$ and the corrector $\psi Z$ with a smooth function $\psi$ of the time, $\psi=0$ for $t\le T_*$, $\psi=1$ for $t\ge2T_*$. If $c_f\le1$ at all times, we take $\psi=0$, and if $c_f>1$ at all times, we take $\psi=1$. Then $Z$ starts with the value zero, because $\xi(0)=0$. In the other cases
\[
 (\pa_t+W\pa_z)(\psi Z)=\psi f_0+\psi R+\psi'Z .
\]
The last term is an impulsive source and costs at most $C\sup Z$ over $[T_*,2T_*]$, which is a part of $c_\xi$. For $t>T_*$ we have $c_f(t)>1$. So if the count says $\min(c_f(t),c_\xi(t))\le1$ for every $t$, then $c_\xi(t)\le1$ for every $t>T_*$, and the product costs at most $C$ times the allowed cost. This is the reason why the smaller one may be taken at every time separately, here and in the other counts. All rows that belong to the same corrector have to use the same $T_*$. They do, because $c_f$ is one number for the whole output mode: the row ``force'' is compared with the largest one of the rows of the corrector, and $\max_i\min(e_i,c_f)=\min(\max_ie_i,c_f)$. The horizontal and the axial component of a mean have different correctors and their own $T_*$.

\begin{lemma}[the times between $R^2/\nu$ and $T_\rho$]\label{lem:co6}
Let $R<\rho$, $R^2/\nu<t\le\min(T_\rho,\rho^2/\nu)$ and $B=(\nu t)^{1/2}$. Then $R<B\le\min(\rho,(\nu/l)^{1/4})$, and $t$ is the life time $\min(T_B,B^2/\nu)$ of a source on the ring $B$. At the time $t$ on the ring $\rho$ the bounds for the streak, for $\xi$, and for the size that $\Phi_a$ had at the time $R^2/\nu$, all from the source on the ring $R$, are at most the bounds for a source on the ring $B$ at the same time $t$, for the same $(n,l)$. If the counts hold for all sources that act at the time $t$, then the products with these fields have at most $C$ times the allowed cost at these times, too.
\end{lemma}
\begin{proof}
$R<B\le\rho$ is clear. From $\nu l^2\rho^2t^3\le1$ and $\rho^2\ge\nu t$ we get $t\le(\nu l)^{-1/2}$, hence $B\le(\nu/l)^{1/4}$ and $B^2/\nu=t\le T_\rho\le T_B$. The unit of the velocity on the ring $b$ is $b^2$, and the second-order field is $b^{-2}U^\circ$ in these units, so $U^\circ$ is the field itself and the bounds on two rings can be compared directly. Only the modes with $|n|\le\Lambda$, $l\rho\le\Lambda$ matter on the ring $\rho$. By \eqref{co:sizes} with $p=1$, $T'=bs$, $l'=lb$, and by the decay of the radial velocity outside the ring of the source, $b/\rho$ for $n=0$ and $(b/\rho)^2$ for $n\ne0$, the bound of $\Phi_a$ on the ring $\rho$ at the time $s$ from a source on the ring $b\le\rho$ is
\[
 E_n(b,s)=\rho^{-1}\Bigl(\frac b\rho\Bigr)^{\theta}\min\bigl(slb^2,\,1,\,bs^{1/2}\bigr)\max\bigl(1,(\lam/b)^{1/4}\bigr),\qquad\theta=0\ (n=0),\quad\theta=1\ (n\ne0).
\]
The last factor is the additional weight for the sources on the rings $b\le\lam$ (\cref{sec:notintable} (iv)). $E_n$ does not decrease in $s$. It does not decrease in $b\le B$ for $s=t$, either: for $b\ge\lam$ all factors are nondecreasing. For $b\le\lam$ we have $bt^{1/2}\le\lam(\nu l)^{-1/4}\le\nu^{1/12}$, so the second entry of the minimum is not the smallest one, and $b^{-1/4}$ times the two others is increasing. Therefore
\[
 E_n(R,R^2/\nu)\le E_n(R,t)\le E_n(B,t),\qquad\min(R^2/\nu,T_\rho)\,E_n(R,R^2/\nu)\le t\,E_n(B,t).
\]
The left sides are the bounds of $\Phi_a$ and of $\xi$, and for $n\ne0$ of the streak. The right sides are the bounds for the ring $B$ at the time $t=\min(t,T_\rho)$. The costs of the $r$-derivatives depend only on $\rho$, $l$ and $t$. All rows are nondecreasing in the three sizes. The conditions of the count hold for $B$: $n$ and $l$ are the same, $lB\le l\rho$, the life times by the first part, and $B\le\nu^{1/4}$, so the source on the ring $B$ belongs to the same group as the one on the ring $R$.

It remains to consider the choice. Let $c_f(b,t)$, $c_\xi(b,t)$ be the two costs for the source on the ring $b$. The source on the ring $R$ acts until $R^2/\nu$, so $c_f(R,t)=c_f(R,R^2/\nu)$ for $t\ge R^2/\nu$. If this is at most $1$, we use the force for all times, and nothing is left. Otherwise $T_*<R^2/\nu$. For $T_*<t\le R^2/\nu$ the count for the ring $R$ gives $c_\xi(R,t)\le1$. For $t>R^2/\nu$ we have $c_f(B(t),t)\ge c_f(R,R^2/\nu)>1$ by the first part and because $c_f$ is nondecreasing in the time and in the size of $\Phi_a$. So the count for the ring $B(t)$ gives $c_\xi(B(t),t)\le1$, and $c_\xi(R,t)\le c_\xi(B(t),t)$.
\end{proof}

If both fields of a product have their sources on smaller rings and both sources have ended, both rings are replaced by $B(t)$. Two sources on the same ring are in the counts. For $\rho\le R$ and $T_R\le t\le T_\rho$ the counts keep the size of $\Phi_a$ until the time $t$, so the argument applies there with $c_f(R,T_R)\le c_f(R,t)$.

\emph{The part of $\Omega_a$ from $\chi$.} For $R\le(\nu/l)^{1/4}$ it is exponentially small outside the ring $R$ only for $t\le R^2/\nu$. Later it spreads to the radius $B(t)=(\nu t)^{1/2}$. For $\rho\ge\Lambda B(t)$ it is still smaller than any power of $\nu$, by the supersolutions in Step 2 of \cref{lem:co4}, and for $\rho\le\Lambda B(t)$ we have $t\ge\Lambda^{-2}\rho^2/\nu$. These are the times of part (b) of the proof of \cref{lem:tc3}, up to a factor $\Lambda$. In \eqref{co:Mglobal} this part is not small on other rings only if $\rho$ and $R$ are at most $\Lambda(\nu/l)^{1/4}$. Then $\eps\ge\Lambda^{-1}$, and all estimates after the source change only by $\Lambda$.

So the times after the end of a source on a smaller ring need no separate count. (The programs contain them nevertheless, with the size of $\Phi_a$ kept in the cost of the force.)

\subsection{The rows after the life time}\label{sec:late}

A condition of a count, for example $t\le T_\rho$ or $p'\le\lam'^{-1}$, is often known only up to a constant or up to a power $\Lambda$ of $\log\frac1\nu$. The next lemma says that this is enough. In the logarithms of $\nu^{-1}$, of $T'$, of the frequencies and of the rings a case of the counts is a closed polyhedral cone $K=\{x:a_1(x)\ge0,\dots,a_m(x)\ge0\}$ with linear forms $a_i$, and the logarithm $f$ of (cost)/(allowed cost) is made of finitely many linear forms by sums, maxima and minima. So it is Lipschitz and positively homogeneous. Let $\mathsf n(x)=\log\frac1\nu$, which is a linear form, too.

\begin{lemma}[conditions up to $\Lambda$]\label{lem:buffer}
Let $f\le0$ on $K\cap\{\mathsf n>0\}$. This contains the case that this set is empty. Then there is $C$, depending only on $K$ and $f$, such that $f(x)\le C\log\Lambda$ for all $x$ with $a_i(x)\ge-\log\Lambda$ for all $i$ and $\mathsf n(x)\ge C\log\Lambda$. If $K\cap\{\mathsf n>0\}$ is empty, there is no such $x$.
\end{lemma}
\begin{proof}
By Hoffman's lemma there is $y\in K$ with $|x-y|\le C_1\log\Lambda$. Then $\mathsf n(y)\ge\mathsf n(x)-C_2\log\Lambda>0$, if $C>C_2$. So $K\cap\{\mathsf n>0\}$ is not empty, $f(y)\le0$, and $f(x)\le f(y)+C_3|x-y|\le C\log\Lambda$.
\end{proof}

There are finitely many cases, and $\log\Lambda=C\log\log\frac1\nu$ is much smaller than $\log\frac1\nu$, so for $\nu\le\nu_0$ the lemma applies to all of them. Each case contains its own condition $T'\le1$ or $T'\ge1$, and only the formulas of this case are used in it. So nothing has to be compared at $T'=1$.

The programs compute the maximum of $f$ not on $K\cap\{\mathsf n>0\}$, but on the points of $K$ with $\log\frac1{\lam'}=1$, or $\log\frac1{\lam'}=-1$ for the rings $\rho\le\lam$. For the rings $\rho\ge\nu^{1/4}$ this is the same, because there $\log\frac1{\lam'}\ge\frac1{12}\log\frac1\nu$. For the rings below $\nu^{1/4}$ there are also the points with $\rho=\lam$, where $\lam'=1$. If $K$ has a point with $\lam'\ne1$, then $f\le0$ holds at the points with $\lam'=1$, too, by continuity, since $K$ is convex. It remains to look at the cases that are contained in $\{\lam'=1\}$. For them $f\le0$ is the inequality (C2) of \cref{prop:counts}.

\begin{lemma}[the rows after the life time]\label{lem:co7}
Assume (C3) of \cref{prop:counts}. Let a product on the ring $\rho$ contain one or two fields $U_a$, on the ring of their source or as streaks from another ring, and let $d_i$ be the times \eqref{co:end} of these fields. For all of them replace the conditions of the counts on the end of the field by $t\le\rho^2/\nu$, before the cases are formed and before any minimum is simplified, and take $T'^{1/2}$ for their factor of $L^2$ in time. Keep all other conditions: the order of the frequencies, the times at which the sources end, and the life times of the other fields. Then every row satisfies
\[
 \text{(cost)}\le C\max\Bigl(1,\max_i\frac t{d_i}\Bigr)^{8}\,\text{(allowed cost)} .
\]
\end{lemma}
\begin{proof}
The numbers $g_i=\log(t/d_i)$ are maxima of linear forms, if the cases after the end of a source on a ring $R<\rho$ are divided into those with $\min(T_R,R^2/\nu)\le T_\rho$ and $\ge T_\rho$. On $K\cap\{g_1,g_2\le0\}$ we have the old count, $f\le0$. By Hoffman's lemma the distance of $x\in K$ from this set is at most $C\max(0,g_1(x),g_2(x))$. Hence $f\le K_0\max(0,g_1,g_2)$ with an absolute number $K_0$. This explains the lemma, but it says nothing about a case that is empty under the old conditions, and $K_0$ is not explicit. Therefore (C3) states the inequality with $K_0=8$ on the larger cone $K'$, and this is the lemma. In the computation the conditions are changed before the polyhedra are formed, and $f-8\max(0,g_1,g_2)$ is the function that is maximized. If the source of a field still acts, its $g_i$ is negative and does not occur. As a control, groups of both kinds were repeated with smaller numbers in place of $8$. With $0$ the maximum is positive in most of them, so the new times are really in the polyhedra, and with $4$ it is at most $0$ in all of them.
\end{proof}

The formulas for $T'\le1$ and for $T'\ge1$ are both in this count, each at its own times, and no time and no source time of another field is cut.

The life times of the packets and of their inner part $F$ are kept in \cref{lem:co7}, and nothing more is needed for them. By definition they contain the factor $\e^{-ct/\tau_P}$ with their life time $\tau_P$. For $t\ge\Lambda\tau_P$ it is smaller than any power of $\nu$. For $\tau_P\le t\le\Lambda\tau_P$ the condition $t\le\tau_P$ holds up to the factor $\Lambda$, and \cref{lem:buffer} gives the rows with a factor $\Lambda$.

All groups of the count with a streak from another ring use the size $\si_*A$ of \cref{lem:co4}, without any gain from the phase. With $T$ in place of $T_\rho$ the coefficients and some axial means of two fields from other rings would exceed the allowed cost by up to $\lam'^{-1/2}$, so the saturation at $T_\rho$ is necessary in this method.

\subsection{The rings below $\nu^{1/4}$}\label{sec:tc4}

So far the rings had $\rho\ge r_\nu$, $r_\nu=\nu^{1/4}$. Here we treat all rings $\rho\le r_\nu$.

\begin{lemma}\label{lem:tc3}
Let $\rho\le r_\nu$. Each product in \cref{tab:one}, restricted to the ring $r\simeq\rho$, costs at most $\Lambda$ times the allowed cost. The same holds for the sizes of $U_a$ and the costs of $V$ in Statements \ref{st:coA} and \ref{st:coB} if the source lies on such a ring. The exceptions are those of \cref{sec:notintable} (iv), (v): some sizes of $U_a$ and some costs of $V$ for sources on $R\le\lam$ are larger by at most $\lam'^{1/2}$, $\lam'^{1/8}$, without an effect on the products, and one axial mean needs the second norm.
\end{lemma}
\begin{proof}
\emph{(a) Times $t\le\rho^2/\nu$}, that is $T'\le1/\nu'$. The sizes of all fields are products of powers of $\nu',l',T',p$ and minima of such products. Their derivation uses scaling to the ring, and the condition $\rho\ge r_\nu$ occurs only as a condition of the polyhedra. If $\nu'\ge l'$, there is no packet \sref{XQ}{Theorem 1 (d)}. Then $l'T'\le1$ during this time, so $v$ itself has the sizes of the packet $P$, because the heat flow preserves the bounds of the seed. The counts are repeated for $\lam\le\rho\le r_\nu$. For $\rho\le\lam$ the number $\lam'$ is larger than $1$, and the count is done with the unit $\log\lam'$ in place of $\log1/\lam'$. Then $T'\le\lam'^{-3}p^{-2}\le1$, and all modes are in the range $p'\ge\lam'^{-1}$.

The rings $\rho\le\lam$ are infinitely many. The costs on them contain the factor $(\rho/\lam)^{1/8}$ (\cref{prop:counts} (C1); for the sizes of $U_a$ and $V$ see \cref{sec:notintable} (iv)), which also compensates the factors $\log\frac2\rho$ of the seed, and the sum converges. For sources on other rings $R\le\lam$ see \cref{sec:notintable} (iv).

\emph{The positions of the rings.} A field $U_a$ or $V$ with its source on the ring $R$ meets another field on the ring $\rho$. The counts cover $R=\rho$ and, for $R\ne\rho$, both $R\ge r_\nu$ and $R\le r_\nu$ (including $R\le\lam$), each with $\rho\ge r_\nu$, $\lam\le\rho\le r_\nu$ and $\rho\le\lam$. If both fields come from other rings, the sources $R_1,R_2$ are counted without any condition, so that one of them may lie above $r_\nu$ and the other one below. The field $w$ needs $\nu'\le l'\le1$ and does not exist for $\rho\le\lam$. The list of all combinations of two fields, of the positions of their rings and of $p'\le\lam'^{-1}$ or $p'\ge\lam'^{-1}$ is part of the coverage check in \cref{sec:counts}.

\emph{(b) Times $t\ge\rho^2/\nu$.} Put $\rho_1=(\nu t)^{1/2}\ge\rho$ and consider a dyadic block $t\simeq T$. On the ring $\rho_1$ this is $T_1'\simeq1/\nu_1'$, and the counts of (a), or those for $\rho\ge r_\nu$, hold there.

\emph{The explicit fields.} $v$, $U_a$ and $V$ have sources with the envelopes of the packets. So at this time only modes with
\begin{equation}\label{tc:modes}
 \jb n\le\Lambda,\qquad|l|\le\Lambda\min(\nu\rho_1^{-4},\rho_1^{-1})
\end{equation}
are not exponentially small, by the life times $\nu'p^2T'\la1$ and $\nu'l'^2T'^3\la1$, and $\rho_1\le\Lambda r_\nu$. (After its sources a flat field decays at the rate $c(\nu|l|)^{1/2}$ \CMWZ, and $t\le\Lambda(\nu|l|)^{-1/2}$ is the same condition on $l$.) (For the inner part $F$ with larger $l$ the streak is at most the quasi-stationary one, which is smaller.) Hence $l_1'T_1'\le\Lambda$, and there is no phase and no corrector on the disc $r\le\rho_1$. By parabolic regularity $v$ and $U=U_a+V$ are smooth on the scale $\rho_1$ in this disc, with the sizes of the ring $\rho_1$. We use no splitting of $U$ there. So the products of $v$ and $U$ have bounded densities, and on the ring $\rho$ they cost at most $(\rho/\rho_1)^{1/2}$ times the cost on the ring $\rho_1$. The same holds for the source of $U$, if it is used as a force, and therefore for the contribution of the small rings to $N^\fl(V)$. (As impulsive sources the terms of $V$ that come from the damping in $U_a$ would not be summable.)

We also need sizes. The disc may be arbitrarily small, and then there are many axial modes and long sums over rings. So we write all logarithms. Put
\[
 \ell=\log\tfrac2{\rho_1},\qquad l_m=\min(\nu\rho_1^{-4},\rho_1^{-1}),\qquad\text{so that }|l|\le\Lambda l_m\text{ in }\eqref{tc:modes}.
\]
A seed on the ring $R\ge\rho_1$ has the inner velocity $|F|\le C\delta_RR\min(1,(|l|R^2t)^{-1})\e^{-c|l|R}$, and its streak is at most $C\delta_Rr\min(Rt,(|l|R)^{-1})\e^{-c|l|R}$. With $\delta_R\le Cd\log\frac2R$ the sums over $R$ are at most $\Lambda d\log(2+|l|)\min(|l|^{-1},(|l|t)^{-1/2})$ for the velocity and $C\ell\,d\,r\,t^{1/2}|l|^{-1/2}$ for the streak. The gradients of $v_h$ are at most $C\ell^2d$: one factor $\ell$ comes from $\delta_R$, and one from the number of the rings between $\rho_1$ and $|l|^{-1}$. Now we sum over the modes \eqref{tc:modes} by the Cauchy--Schwarz inequality. For the sums over all modes of the suprema on the disc this gives
\begin{equation}\label{tc:vcore}
\begin{gathered}
 |v_h|\le\Lambda\min(1,t^{-1/2}),\qquad|\nabla v_h|\le\Lambda\ell^2l_m^{1/2},\qquad|\nabla v_z|\le\Lambda\ell^2(l_m^{1/2}+t^{1/2}),\\
 |v_z|\le\Lambda\bigl(\min(1,t^{-1/2})+\rho\,\ell^2(l_m^{1/2}+t^{1/2})\bigr)\ \ (r\simeq\rho),\qquad t^{1/2}=\rho_1\nu^{-1/2}\le\Lambda\nu^{-1/4}.
\end{gathered}
\end{equation}
(The first term of $|v_z|$ occurs only for $n=0$. There $v_z$ is constant near the axis and has the size of the inner velocity.) For one mode we have in addition $|l\,v_h|\le\Lambda\ell d\min(1,\nu\rho_1^{-3})$, because $|lF|\le\Lambda\min(|l|R,(Rt)^{-1})\delta_R$ and $R\ge\rho_1$. The factors $\ell$ and $l_m^{1/2}$ are necessary: for the swirl $J^{-1/2}\sum_{j\le J}\chi(4^jr)\,r\e_\theta\cos z$, which is bounded in $H^2$, the gradient at the axis is $J^{1/2}$. We shall use $l_m^{1/2}\rho_1^2\le\nu^{1/2}$ and $l_m\rho_1\le1$.

\emph{$U$ on the disc.} $U$ is at most $\theta=\Lambda\nu^{-1/2}$ times these bounds. Indeed $v$ is smooth on the scale $(\nu s)^{1/2}$ at the time $s$, so a product $v\cdot\nabla X$ is at most $|v_h|(\nu s)^{-1/2}+|v_z|l_m$ times the bound of $X$, and the integral of this over $s\le t$ is at most $\Lambda\nu^{-1/2}$ by \eqref{tc:vcore}, with a positive power of $t$ for $t\le1$. This argument is local, and there are two exceptions, where the pressure of the larger rings acts at the axis. The first one is $n=0$, where $U_z(0)\ne0$: there $|U_z|\le\Lambda\ell^2(t+t^{1/2}l_m^{1/2})$ for $t\ge1$ and $\Lambda\ell^2tl_m^{1/2}$ for $t\le1$, so $|U_z|\le\Lambda\nu^{-1/2}$, and $|\nabla U_z|\le C\rho_1^{-1}|U_z|$. The second one is the velocity of index $0$, $|n|=1$, where $U_h(0)\ne0$. In the units of the ring $R\ge\rho_1$ the time is $Rt$, and by the table of $U_a$, and for $V$ by \cref{lem:tc1} and the table of its costs, this ring contributes at most $\Lambda l^{-1/2}$ times $(t)^{1/2}$ for $Rt\le1$ and $\Lambda\min(t,\lam^{-1})$ for $Rt\ge1$. So $|U_h|\le\vartheta$, $\vartheta=\Lambda t^{1/2}$ for $t\le1$ and $\vartheta=\Lambda\min(t,\lam^{-1})$ for $t\ge1$, with a square summable sequence in $l$, $|l|\le\Lambda l_m$, and the streak of this part is at most $rt\vartheta$.

\emph{The remainder $D$} has sources at all times, and \eqref{tc:modes} does not hold for it. In the products with $v$, $U$ we take the explicit field in $\sup_t$ and $D$ in $L^2_t$. On the ring $\rho$, with $l'=L\rho$,
\begin{equation}\label{tc:Dcore}
\begin{aligned}
 \n{\kp LD_h^{\rm loc}}_{L^2_tL^2}+\n{\rho L^2D_z}_{L^2_tL^2}&\le C\nu^{-1/6}\min(l'^{2/3},l'^{-1/3})N,\\
 \n{\kp\nabla D_h^{\rm loc}}_{L^2_tL^2}+\n{\kp LD_z}_{L^2_tL^2}+\n{\rho L\nabla D_z}_{L^2_tL^2}&\le C\rho\,\nu^{-1/2}N .
\end{aligned}
\end{equation}
The first bound is $(\nu l'^2)^{1/6}(\n w+L\n{\kp^2\Omega})\le CN$, which is \cref{lem:co2} for $\rho\ge(\nu/L)^{1/4}$ and follows from $\nu^{1/2}\n{kw}+\nu^{1/2}L\n{\kp^2D_k\Omega}\le CN$ for smaller $\rho$, because then $\rho\nu^{-1/2}\le(\nu l'^2)^{-1/6}$. The second one is the last inequality. It is not true for the component of index $0$ of $D_z$, $n=0$, which is at most $\frac CL\int_\rho^1s^{-1}|w|ds$. With $\n w_{L^2_tL^2(\rho',2\rho')}\le C\min(T^{1/2},\rho'\nu^{-1/2})N$ we get on the block $t\simeq T=\rho_1^2/\nu$ for this component $L\n{D_z}_{L^2_tL^2}\le C(\rho\rho_1)^{1/2}\nu^{-1/2}N$. It satisfies the first bound of \eqref{tc:Dcore}. The same holds for the potential part of $D_h$ with $n=0$ or $|n|=2$. Its gradient is constant near the axis, because the potential is $r^2\int_rs^{-1}w\,ds$. So on the block $\n{\nabla D_h}_{L^2_tL^2}\le C(\rho\rho_1)^{1/2}\nu^{-1/2}N$ and $\n{D_h}_{L^2_tL^2}\le C\rho^{3/2}\rho_1^{1/2}\nu^{-1/2}N$, and not $\rho\,\nu^{-1/2}N$, $\rho^2\nu^{-1/2}N$. The velocity $A$ of index $0$, $|n|=1$, has the bounds \eqref{tc:A} and exists for $l'\le1$. On a block also $\n A_{L^2_t}\le CT^{1/2}L^{-1/2}N=C\rho_1(\nu L)^{-1/2}N$. The table gives the costs of the terms for $v$, that is $\nu^{-1/2}$ times the norm of $(\kp f_h,\rho Lf_z)$, divided by $N$. Allowed is $\lam^{-2}=\nu^{-2/3}$.
\begin{center}\footnotesize\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}\toprule
term & cost & largest value\\\midrule
$v_z\pa_zD$, local & $\nu^{-2/3}|v_z|\min(l'^{2/3},l'^{-1/3})$ & $\nu^{-2/3}$ at $\rho_1=\nu^{1/4}$, $t\le1$\\
$v_z\pa_zD$, $A$ & $\nu^{-1/2}|v_z|\,L\rho^{1/2}\n A$ & $\nu^{-5/8}$\\
$v_h\cdot\nabla D$ & $\nu^{-1/2}|v_h|\,(\rho\rho_1)^{1/2}\nu^{-1/2}$ & $\nu^{-1/2}(\rho/\rho_1)^{1/2}$\\
$D_h\cdot\nabla v_z$, local & $\nu^{-2/3}\rho|\nabla v_z|$ & $\nu^{-2/3}$ at $\rho=\rho_1=\nu^{1/4}$\\
$D_h\cdot\nabla v_z$, $A$ & $\nu^{-1/2}|\nabla v_z|\,L\rho^{3/2}\n A$ & $\nu^{-5/8}$\\
$D_h\cdot\nabla v_h$ & $\nu^{-1/2}|\nabla v_h|(\rho^{3/2}\rho_1^{1/2}\nu^{-1/2}+\rho^{1/2}\n A)$ & $\nu^{-5/8}$\\
$D_z\pa_zv_h$ (one mode of $v$) & $\nu^{-1/2}|l_vv_h|\,(\rho\rho_1)^{1/2}\nu^{-1/2}L^{-1}$ & $\nu^{-2/3}$ at $\rho=\rho_1=\lam$\\\bottomrule
\end{tabular}
\end{center}
\emph{The sum over the modes.} In all rows but the last one $v$ stands for the sum over its modes, as in \eqref{tc:vcore}, and the product is a convolution of a summable with a square summable sequence. In the last row the factor $L^{-1}$ makes the sequence of $D$ summable, and the square summable bound of $|l_vv_h|$ is enough.

\emph{The values for $t\ge1$}, that is $\rho_1\ge\nu^{1/2}$, $\ell\le\Lambda$. The rows 1 and 4 follow from $\rho(l_m^{1/2}+t^{1/2})\le\Lambda$. In the rows with $A$ and $|n|=1$ we use $L\rho^{1/2}(\rho L)^{-1/2}\le\rho^{-1/2}$ and $|v_z|\le\Lambda\rho(l_m^{1/2}+t^{1/2})$, which gives $\nu^{-1/2}\rho^{1/2}(l_m^{1/2}+t^{1/2})\le\Lambda\nu^{-5/8}$. For $n=0$ we take $|v_z|\le\Lambda\min(1,\nu^{1/2}\rho^{-1})$ and the geometric mean of the first and the third bound in \eqref{tc:A}, which gives $\nu^{-3/4}\rho^{1/4}|v_z|\le\Lambda\nu^{-5/8}$. Row 6 is at most $\Lambda(\nu^{-1}l_m^{1/2}\rho_1^2+\nu^{-5/8}(l_m\rho)^{1/2})$.

\emph{The values for $t\le1$}, that is $\rho_1\le\nu^{1/2}$, $l_m=\rho_1^{-1}$. Here the bound of $\n A$ on a block is used. The first row is at most $\Lambda\nu^{-2/3}$ because $|v_z|\le\Lambda$, without a power of $\rho_1$ and without $\ell$. The fourth row is at most $\Lambda\nu^{-2/3}\ell^2\rho_1^{1/2}$, and all others are at most $\Lambda\nu^{-1}\ell^2\rho_1$. So there is always a positive power of $\rho_1$ where there is a power of $\ell$, and the bounds hold uniformly for $\rho_1\to0$. (For $\si>0$ the weights cost in addition at most $(\jb{n}(1+|l|))^{C\si}$ for the mode $(n,l)$ of $v$. For $\rho_1\ge\nu^{10}$ this is a part of $\Lambda$. For smaller $\rho_1$ it is absorbed by the positive powers of $\rho_1$, and in the first row by the factor $|l|^{-1}\log(2+|l|)$ of the velocity, which stays summable against $d$.)

\emph{The sum over $\rho$.} For fixed $\rho_1$ and $L$ every row contains a positive power of $\rho$, or the factor $\min(l'^{2/3},l'^{-1/3})$, or $(L\rho)^{1/2}$ with $L\rho\le1$. So the sum over the rings $\rho\le\rho_1$ converges. The time blocks are added in $L^2_t$, like $D$.

\emph{$|l_v|\ge L$.} The term $D_z\pa_zv_z$ costs at most $|l_v|/L$ times the first row, so $|l_v|\le L$ is done. If $|l_v|\ge L$, the output has the axial weight $\rho|l_v|$ in place of $\rho L$. Then \eqref{tc:modes} holds also for $L$. With $\n{D_h^{\rm loc}}\le C\rho^{3/2}\rho_1^{1/2}\nu^{-1/2}N$ and $\n A\le C\min(\nu^{-1/8},\rho_1\nu^{-1/2})N$ the costs of $D_h\cdot\nabla v_z$ are at most
\begin{gather*}
 \nu^{-1}\rho^{5/2}\rho_1^{1/2}\textstyle\sum|l_v||\nabla v_z|\le\Lambda\ell^2\nu^{-1}\rho_1^3(l_m^{3/2}+l_mt^{1/2})\le\Lambda\nu^{-1/2},\\
 \min(\nu^{-5/8},\rho_1\nu^{-1})\,\rho^{3/2}\textstyle\sum|l_v||\nabla v_z|\le\Lambda\nu^{-5/8}.
\end{gather*}
The cost of $v_h\cdot\nabla D_z$ is $\nu^{-1}\rho|l_vv_h|L^{-1}\le\Lambda\ell\,\nu^{-1}\rho_1\min(1,\nu\rho_1^{-3})\le\Lambda\lam^{-2}$, and the cost of $D_z\pa_zv_z$ is $\nu^{-1}\rho^{3/2}\rho_1^{1/2}l_v^2|v_z|L^{-1}\le\Lambda\ell\min(\rho_1^{-2},\rho_1\nu^{-1})\le\Lambda\lam^{-2}$, both for one mode of $v$. Here $l_v$ times the streak is at most $\Lambda\ell r/\rho_1$, and for $n=0$ $|l_vv_z|$ has the bound of $|l_vv_h|$ near the axis. The axial component of $v_z\pa_zD$ is $L/|l_v|$ times the last term, and the horizontal ones are in the first row.

\emph{$U$ in place of $v$.} The allowed cost is larger by $\lam^{-2}=\nu^{-2/3}$. Where the sum over the modes of $v$ was used, the costs are larger by at most $\theta=\Lambda\nu^{-1/2}$. In the last row of the table and for $U_h\cdot\nabla D_z$, $|l_v|\ge L$, we need $|lU_h|$ for one mode. By the Cauchy--Schwarz inequality in the convolution it is at most
\[
 \Lambda\ell^4\,t\bigl[\min(1,\nu\rho_1^{-3})+\min(1,t^{-1/2})\,l_m+\rho_1(1+t^{1/2})\,l_m\min(1,\nu\rho_1^{-3})\bigr],
\]
and $\nu^{-1}\rho_1$ times this is at most $\Lambda\nu^{-7/6}$. ($l_m$ times the sum of $|U_h|$ over the modes would be too large.) The term $D_z\pa_zU_z$, $n\ne0$, $|l_v|\ge L$, costs at most $\nu^{-1}\rho_1^2l_m^2\,\theta\rho_1\ell^2(l_m^{1/2}+t^{1/2})\le\Lambda\nu^{-4/3}$. For $U_z$, $n=0$, the costs are at most $\Lambda\nu^{-7/6}$ in the rows 1 and 4, $\Lambda\nu^{-19/16}$ in the rows with $A$, and for $|l_v|\ge L$ at most
\begin{gather*}
 \Lambda\nu^{-1}\rho_1^2l_m\nu^{-1/2}\le\Lambda\nu^{-7/6}\quad(D_h^{\rm loc}\cdot\nabla U_z),\qquad\nu^{-1/2}\rho_1^{1/2}l_m|U_z|\,\n A/N\le\Lambda\nu^{-9/8}\quad(A\cdot\nabla U_z),\\
 \Lambda\nu^{-1}\rho_1^2l_m^2|U_z|\le\Lambda\nu^{-4/3}\quad(D_z\pa_zU_z).
\end{gather*}
The last one is attained at $\rho_1=\lam$, where $|U_z|\simeq t=\lam^{-1}$, and is allowed. For the velocity of index $0$, $|n|=1$, from the larger rings we use $\vartheta$ directly, with the factor $l_m^{1/2}$ for the sum over the modes. The largest costs are $\nu^{-5/4}$ in the rows 1 and 4, $\nu^{-29/24}$ in the rows 2 and 5, $\nu^{-7/6}$ in row 3, $\nu^{-31/24}$ in row 6, and $\nu^{-4/3}$, attained at $\rho_1=\lam$, in the last row and for $U_h\cdot\nabla D_z$ and $D_z\pa_zU_z$, $|l_v|\ge L$. All of them have a positive power of $\rho_1$ for $\rho_1\to0$.

\emph{The mean} of a product with $D$ has $L=|l_v|$, so \eqref{tc:modes} holds for $L$. The costs without the weight $\rho L$ in the axial component are, by \eqref{tc:Dcore}, \eqref{tc:A}: $v_h\cdot\nabla D_z$: $\nu^{-1}|v_h|\le\nu^{-1/2}\rho_1^{-1}$; $D_h\cdot\nabla v_z$: $\nu^{-1/2}\ell^2(1+t^{1/2})(\rho_1^2\nu^{-1/2}+1)\le\Lambda\ell^2\nu^{-3/4}$; $D_z\pa_zv_z$: $\nu^{-1}(\rho\rho_1)^{1/2}|v_z|\le\Lambda\nu^{-3/4}$. They are allowed to be $\lam^{-2}\rho^{-1/2}$ in the first norm of \cref{sec:tc6} and $\lam^{-2}\rho^{-5/6}$ in the second one. The first number is at most $\nu^{-1}\min(1,\nu^{1/2}\rho_1^{-1})$. It is below the first allowed cost for $\rho_1\ge\lam$, and below the second one always, because $\rho^{5/6}\min(1,\nu^{1/2}\rho^{-1})\le\nu^{5/12}\le\nu^{1/3}$. The second and the third number are at most $\Lambda\ell^2\nu^{-3/4}$, and $\lam^{-2}\rho^{-1/2}\ge\nu^{-19/24}$, with the power $\rho^{-1/2}$ against $\ell$. Here both factors belong to one $|l|$, the sum over $l$ is the Cauchy--Schwarz inequality, and the bounds for one mode are used. The horizontal components have the costs of the table.

The products with $\zeta$ for $t\ge\rho^2/\nu$ are treated in \cref{sec:tc6}.
\end{proof}

\section{The mean flow and the moving coordinates}\label{sec:mean}

Write $\mu=\eps^2\lam^{-1}$ for the size of the mean flow, $u=\nu\tau$, and $\n\cdot_\rho$ for the norm of $L^2((\rho,2\rho);dr)$ of one angular mode; $\kp_*=1-\gamma$. Near the axis the mean flow is larger than the norms of \pP{Section 23} allow, by the factor $r^{-1/6}$. We derive this from a bound of the sources (\cref{prop:cd1}), and the corresponding statement for the coordinates (\cref{prop:cd2}). Then two kinds of products in \CMWZ\ exceed their target. The first one is the product of the remainder with the gradient of the mean (\cref{prop:xp}), and the second one is the shear pressure in \pP{(20.8)} (\cref{prop:cd3}). The axial mean is treated in \cref{sec:cd6}.

\subsection{The sources of the mean}\label{sec:cd1}
Let $R$ run over the dyadic numbers in $[r_\nu,\frac1{16}]$, $r_\nu=\nu^{1/4}$. The horizontal mean force $-\av(v\cdot\nabla v)_h$ contains the products of two packets, with their correctors, and the products of a packet with $w=v-P$. We denote the part on the ring $\frac R2<r<4R$ by $f_R$ and measure the mode $f_{R,j}=f^1+f^2$ by
\begin{equation}\label{cd:K}
 K_{R,j}=\inf\Bigl\{\int_0^\infty\bigl(\n{\nabla f^1}+R^{-1}\n{f^1}\bigr)d\tau+\nu^{-1/2}\n{f^2}_{L^2_\tau L^2(dr)}\Bigr\}.
\end{equation}
The time of action is $T_R=\lam^{-1}R^{-2/3}$, and $\nu T_R\le R^2$ because $R\ge\nu^{1/4}$. The input of this section is
\begin{equation}\label{cd:S}
 K_{R,j}\le\Lambda\mu\,R^{-1/6}\jb j^{-\kp_*}b^R_j,\qquad\sum_R\n{b^R}^2_{\ell^2}\le1,
\end{equation}
and that the part of $f_R$ at times $\nu\tau\simeq2^kR^2$, $k\ge1$, satisfies \eqref{cd:S} with the factor $2^{-10k}$. The second condition is no restriction: $R^2/\nu\ge\nu^{-1/2}$, packets on the ring live for the time $\Lambda T_R$, and every flat solution decreases like $\e^{-c\nu^{1/2}\tau}$. For the leading stress of two seeds on the same ring \eqref{cd:S} is derived in \cref{sec:cd2}. For the other products on a ring it is the result of the count in \cref{sec:counts}. Seeds and sources inside $r<r_\nu$ belong to the ring $R=r_\nu$. Products of packets that belong to different rings are treated in \sref{XQ}{Section 7 (c)}: two local fields have the rows of one ring with a geometric factor, the product of two inner potentials is a gradient, and for the product of an inner part with a packet on the ring \eqref{cd:S} holds with a factor that decreases geometrically in $R/R'$, $R'$ the ring of the outer seed. The factor $\Lambda$ in \eqref{cd:S} is omitted below; it is a part of the constant in front of $\mu$.

For $r\ge\frac1{16}$, in particular at the wall, the bounds of the mean are those of Parts W, C and H of the supplement: near the wall the explicit mean $d^a$ of two packets contains the tangential field $B$ of \sref{W}{Section 4}, and the bounds (M2) of \sref{H}{Lemma 4} hold without a loss.

\subsection{The mean flow near the axis}\label{sec:cd2}

\emph{The leading stress.} In the variables of the ring, a seed of size $\eps$ in $H^2$ has the velocity $\eps Ra_\alpha p_\alpha^{-2}$ on the ring (with $\n a_{\ell^2}\le1$ and $L^2(dr)$ norms of the profile). The horizontal part of its toroidal field keeps this size, also if $l_\alpha R<1$, because the lift-up contributes $l'n\,p^{-2}\min(T',1/l')\,|v_r|$ with $l'=l_\alpha R$. Two such fields with $l_\alpha=l_\beta$ have the same phase $\e^{-il_\alpha\tau W}$, so the stress $S=\av(P\otimes P)$ does not oscillate, and $\n{D^2S_j}\la\eps^2R^{1/2}\sum p_{\rm high}^{2-2}p_{\rm low}^{1/2-2}a_\alpha a_\beta$, which is at most $\eps^2R^{1/2}b_j$ with $b\in\ell^2$. This holds for a time $\Lambda T_R$. So the force $\Div S$ has $K_{R,j}\le\Lambda\eps^2R^{1/2}\lam^{-1}R^{-2/3}b_j=\Lambda\mu R^{-1/6}b_j$. The factor $\jb j^{-\kp_*}$ in \eqref{cd:S} is not needed for it.

\begin{lemma}\label{lem:cd1}
Let $f$ be a force of one angular mode in $\mathbb R^2$ with support in $\frac R2<r<4R$, $K$ its cost \eqref{cd:K}, $\Pi$ the projection of $\mathbb R^2$ onto solenoidal fields,
\[
 U(\tau)=\int_0^\tau\e^{\nu(\tau-s)\Delta}\Pi f(s)\,ds,\qquad\Theta(\tau)=-\int_0^\tau\e^{\nu(\tau-s)\Delta}U(s)\,ds=-\int_0^\tau(\tau-s)\,\e^{\nu(\tau-s)\Delta}\Pi f(s)\,ds .
\]
Let $g$ be $\nabla U$ or $\nu D^3\Theta$. Then for all $\rho>0$
\begin{equation}\label{cd:L1}
 \sup_\tau\n{g}_\rho+\nu^{1/2}\n{Dg}_{L^2_\tau L^2(\rho,2\rho)}\le C\min\Bigl(\Bigl(\frac\rho R\Bigr)^{1/2},\Bigl(\frac R\rho\Bigr)^{3/2}\Bigr)K .
\end{equation}
If $f=0$ for $\nu\tau\ge R^2$, then for $u\ge2R^2$
\begin{equation}\label{cd:L1late}
 \n{D^ig(\tau)}_\rho\le C\rho^{1/2}R^{5/2}(\rho+u^{1/2})^{-3-i}K,\qquad i=0,1 .
\end{equation}
Moreover, still if $f=0$ for $\nu\tau\ge R^2$, $|U|\le C R^{5/2}(R+r)^{-2}K$ for $r<\frac R4$ or $r>8R$, and there, with $M=\max(r,R)+u^{1/2}$,
\begin{equation}\label{cd:L1low}
 |D\Theta|\le C\nu^{-1}u\,R^{5/2}M^{-3}K,\qquad|D^2\Theta|\le C\nu^{-1}u\,R^{5/2}M^{-4}K\qquad\text{at the time }\tau=u/\nu .
\end{equation}
\end{lemma}
\begin{proof}
The operators are convolutions and commute with rotations, so the mode is preserved and only $|f|$ matters in $L^1$ bounds. The kernel $O_h$ of $\e^{h\Delta}\Pi$ satisfies $|D^iO_h(y)|+h|D^{i+2}O_h(y)|\le C_i(|y|+h^{1/2})^{-2-i}$. So the kernels of $\nabla U$ and $\nu D^3\Theta$, as functions of $h=\nu(\tau-s)$, have the same bound $C(|y|+h^{1/2})^{-3}$.

\emph{Rings with $\frac R8\le\rho\le8R$.} There $\n\cdot_{L^2(dr)}$ and $\n\cdot_{L^2(\mathbb R^2)}$ are equivalent up to the factor $R^{1/2}$, which is the same on both sides. By Plancherel's theorem the estimates are those of the multipliers $\e^{-h|\xi|^2}$ and $h|\xi|^2\e^{-h|\xi|^2}$, which are bounded. For $f^1$ put one derivative on $f^1$. For $f^2$ use $\int\nu|\xi|^2\e^{-2\nu s|\xi|^2}ds\le C$ in the supremum and $\int\nu|\xi|^2\e^{-\nu s|\xi|^2}ds\le C$ in $L^2_\tau$, both also with the factor $(\nu s|\xi|^2)^2$.

\emph{Other rings.} Let $M=\max(\rho,R)$. Since $\n f_{L^1(\mathbb R^2)}\le CR^{3/2}\n f$, we have $|g|\le C\int(M^2+\nu(\tau-s))^{-3/2}R^{3/2}\n{f(s)}ds$. For $f^1$ this is at most $CM^{-3}R^{5/2}K$. For $f^2$ the Cauchy--Schwarz inequality gives $CM^{-2}R^{3/2}K$. Multiply by $\rho^{1/2}$. For $Dg$ the kernel is $(M^2+h)^{-2}$, and its norms in $L^2_h$ and $L^1_h$ are $CM^{-3}$ and $CM^{-2}$. This gives \eqref{cd:L1}. For \eqref{cd:L1late} note $\int\n f\,d\tau\le RK$, which for $f^2$ uses the length $R^2/\nu$ of the interval. The last bounds follow in the same way from the kernels of $U$, $D\Theta$, $D^2\Theta$.
\end{proof}

\begin{lemma}[the wall]\label{lem:cd2}
Let $R\le\frac1{16}$, and let $U_D$ be the solution of the Stokes problem in $D$ with the force $f$, zero data and no-slip condition, and $(\pa_\tau-\nu\Delta)\Theta_D=-U_D$ with zero data and $\Theta_D=0$ at $r=1$. Then for $r\le\frac14$, $u\le1$ and $i\le4$
\[
 |D^i(U_D-U)|+\nu|D^i(\Theta_D-\Theta)|+\nu|D^i\Div\Theta_D|\le CR^{5/2}K .
\]
For $u\ge1$ the same holds for $U_D$ and $\nu\Theta_D$ themselves with the factor $\e^{-cu}$, if $f=0$ for $u\ge R^2$.
\end{lemma}
\begin{proof}
Let $U=\nabla^\perp\psi$, $f=\nabla\varphi+\nabla^\perp\varpi$ in $\mathbb R^2$, so that $\psi_\tau=\nu\Delta\psi+\varpi$. Let $\chi_1$ be a radial cutoff, $\chi_1=1$ for $r\le\frac12$ and $\chi_1=0$ for $r\ge\frac34$, and $U_D=\nabla^\perp(\chi_1\psi)+W_1$. Since $f=0$ for $r\ge\frac14$, we have $\nabla^\perp((1-\chi_1)\varpi)+\nabla((1-\chi_1)\varphi)=-\varpi\nabla^\perp\chi_1-\varphi\nabla\chi_1$. So $W_1$ solves the Stokes problem with zero data, no-slip condition, and the force
\[
 -\varpi\nabla^\perp\chi_1-\varphi\nabla\chi_1+\nu\nabla^\perp(2\nabla\chi_1\cdot\nabla\psi+\psi\Delta\chi_1),
\]
up to a gradient. It is supported in $\frac12\le r\le\frac34$, is smooth there, and $\int\n\cdot_{H^i}d\tau\le CR^{5/2}K$, since the kernels of $\Delta^{-1}\curl$, $\Delta^{-1}\Div$ and $\e^{h\Delta}\Delta^{-1}\curl$ are smooth at a distance $\ge\frac14$ from the support of $f$. The energy identity bounds $\sup\n{W_1}_2$ and $\nu^{1/2}\n{\nabla W_1}_{L^2L^2}$. The vorticity of $W_1$ solves the heat equation in $r<\frac12$ with zero data, so it can be extended by zero to negative times, and the interior estimates on the parabolic cylinder of length $\nu^{-1}$ bound all its derivatives on $r\le\frac38$. Then $\Delta W_1=\nabla^\perp\curl W_1$ gives those of $W_1$. Let $\psi^\Theta=-\int_0^\tau\e^{\nu(\tau-s)\Delta}\psi\,ds$. Then $\Theta_D=\nabla^\perp(\chi_1\psi^\Theta)+W_2$, where $(\pa_\tau-\nu\Delta)W_2=-W_1+\nu\nabla^\perp(2\nabla\chi_1\cdot\nabla\psi^\Theta+\psi^\Theta\Delta\chi_1)$, $W_2=0$ at $r=1$, and the same argument applies. In $r<\frac12$ we have $\Div\Theta_D=\Div W_2$. The last statement is the spectral gap of the Stokes and of the Dirichlet operator, with the same interior estimates.
\end{proof}

So $\Div\Theta_D$ comes only from the wall and is smooth near the axis. This is used in \cref{sec:cd3}.

\begin{proposition}\label{prop:cd1}
Assume \eqref{cd:S}. Let $d^a$ be the sum over $R$ of the solutions $U_D$ of \cref{lem:cd2} with the forces $f_R$, and $\Theta^a$ the sum of the $\Theta_D$. Let $g$ be $\nabla d^a$ or $\nu D^3\Theta^a$. For $0<\rho\le\frac18$, all $\tau$, and every dyadic interval $I=\{u_0<\nu\tau<2u_0\}$
\begin{equation}\label{cd:Hd}
 \sup_{\tau\in I}\n{g_j}_\rho+\nu^{1/2}\n{Dg_j}_{L^2(I;L^2(\rho,2\rho))}\le C\mu\,\jb j^{-\kp_*}b_j\,\min\bigl(\rho^{-1/6},\ \rho^{1/2}u_0^{-1/3}\bigr),\qquad\n b_{\ell^2}\le1 .
\end{equation}
The sequence $b$ does not depend on $\rho$ and $\tau$. Further $|d^a|\le C\mu$ for $r\le\frac18$.
\end{proposition}
\begin{proof}
By \eqref{cd:L1} and \eqref{cd:S} the contribution of $R$ to the left side is at most
\[
 C\mu\rho^{-1/6}\min\bigl((\rho/R)^{2/3},(R/\rho)^{4/3}\bigr)\jb j^{-\kp_*}b_j^R .
\]
Let $\rho\le u_0^{1/2}$. For $R\ge cu_0^{1/2}$ \eqref{cd:L1} gives $\mu\rho^{1/2}R^{-2/3}$. For $R\le cu_0^{1/2}$ split $f_R$ into the part with $\nu\tau\le R^2$, for which \eqref{cd:L1late} gives $\mu\rho^{1/2}R^{7/3}u_0^{-3/2}$, and the blocks $\nu\tau\simeq2^kR^2$ beyond it, where $2^{-10k}$ compensates every power of $u_0/R^2$. Both are $\mu\rho^{1/2}u_0^{-1/3}$ times a factor that decreases geometrically in $|\log(R/u_0^{1/2})|$. So the sum over $R$ is bounded with $b_j=C(\sum_R|b^R_j|^2)^{1/2}$, by the Cauchy--Schwarz inequality. The terms of \cref{lem:cd2} are at most $\mu\rho^{1/2}R^{7/3}$. For $|d^a|$ use $|U|\le CR^{5/2}(R+r)^{-2}K$ away from the ring. On the ring itself $|U|^2\le C\n U_\rho(\n{U'}_\rho+\rho^{-1}\n U_\rho)$, and $\n U_\rho\le C\int\n{f^1}d\tau$ or, for $f^2$ and $\nu\tau\le R^2$, $\n U_\rho\le\tau^{1/2}\n{f^2}_{L^2L^2}$, both at most $CRK$. So $|d^a|\le C\mu\sum_RR^{1/3}$.
\end{proof}

If the mean has a corrector, that is a field $c_R=\nabla^\perp(\cdot)$ with support on the ring and with $\sup\n{\nabla c_R}+\nu^{1/2}\n{D^2c_R}_{L^2_\tau}$ bounded by the right side of \eqref{cd:S}, then $c_R$ may be added to $d^a$: for $\nu D^3\Theta$ on the ring use the multiplier $\nu|\xi|^2\e^{-\nu s|\xi|^2}$ in $L^2_\tau$, and off the ring its $L^1$ norm is at most $CR^{3/2}\cdot RK$ for the time $T_R$.

\begin{corollary}[lower derivatives]\label{cor:cdlow}
Put $e^a=\nu^{-1}\mu$ and $h=\nu\tau\le1$. For $|j|>3$, $r\simeq\rho\le\frac18$,
\begin{gather*}
 \n{D^2\Theta^a_j}_\rho\le Ce^a\jb j^{-\kp_*}b_j\rho^{-1/6}\min\bigl(h^{1/2},\tfrac\rho{|j|}\bigr),\qquad\n{D\Theta^a_j}_\rho\le Ce^a\jb j^{-\kp_*}b_j\rho^{-1/6}\min\bigl(h,\tfrac{\rho^2}{j^2}\bigr),\\
 |D^2\Theta^a_j|\le Ce^a\jb j^{-\kp_*}b_jr^{-1/6}\min\bigl(h^{1/4},(\tfrac r{|j|})^{1/2}\bigr),\qquad|D\Theta_j^a|\le Ce^a\jb j^{-\kp_*}b_jr^{-1/6}\min\bigl(h^{3/4},(\tfrac r{|j|})^{3/2}\bigr).
\end{gather*}
For $|j|\le3$
\[
 |D\Theta^a_j|\le Ce^a\min\bigl(h^{2/3},h^{3/4}r^{-1/6}\bigr)+Ce^ar^{4/3},\qquad|D^2\Theta_j^a|\le Ce^a(r^2+h)^{1/6} .
\]
\end{corollary}
\begin{proof}
For the Cartesian components of index $k\ne0$ we have $|k||Z|\le r|DZ|$. All components of $D^i\Theta_j$, $i\le3$, have an index $k$ with $|k-j|\le4$ and, for $|j|\le3$, possibly $k=0$. This gives the powers of $\rho/|j|$ from \eqref{cd:Hd}. (For $|j|=4$ one component of $D^3\Theta_j$ has the index $0$, but not those of $D^2\Theta_j$ and $D\Theta_j$.) For the powers of $h$ use the multipliers $h^{1/2}|\xi|\e^{-h|\xi|^2}$ and $\e^{-h|\xi|^2}$ in place of $h|\xi|^2\e^{-h|\xi|^2}$, and in the kernels $h\le h^{1/2}M$ for $h\le M^2$. The supremum is bounded by $|Z|^2\le C\n Z(\n{DZ}+\rho^{-1}\n Z)$. For $|j|\le3$ and the rings away from $r$ \eqref{cd:L1low} gives for $D\Theta$ the sum $e^ah\sum_RR^{7/3}\max(r,R,h^{1/2})^{-3}$, which is $e^ah(r^2+h)^{-1/3}$, and for $D^2\Theta$ it gives $e^ah(r^2+h)^{-5/6}$.
\end{proof}

For $|j|\le3$ and $h\ge r^2$ the matrix $D\Theta^a$ does not stop growing at $r^{4/3}$, because it does not vanish at the axis. For packets this does not matter, since their life time satisfies $h\le r^2$.

\subsection{The coordinates}\label{sec:cd3}

We use the system of \pP{(23.1)} in the form of the proof of \pP{Lemma 23.10}: $(\pa_\tau-\nu\Delta)\eta=2\nu[\mathcal T\Div\eta+(\Div\eta(0)+\alpha)y]-Cd/a+R_*$ and $\alpha_\tau+4\nu(\Div\eta(0)+\alpha)=q_*$, $\alpha=a-1$. $E_1^\fl$, $E_2^\fl$ are the norms of \pP{Section 23} with $s=\frac12$ and the angular weight of \cref{sec:weight}. Near the axis $\Theta^a$ is larger than $E_1^\fl$ allows. We write $d=d^a+d^r$, $\eta=\Theta^a+\eta^r$, and we let $M^r$ be the norm of \sref{L}{Section 8} for $d^r$, that is $E_2^\fl$ without the time derivative. For $r>\frac18$ the field $d^a$ is a sum of smooth fields with forces in $\frac12<r<\frac34$ and of fields from sources on the rings $r\simeq1$, and it is treated as in Parts W and H of the supplement and in \cref{app:weight}, with the drift at the wall. Here we write the estimates for $r<\frac18$.

\begin{proposition}\label{prop:cd2}
Assume \eqref{cd:S}, and let $e=e^a+E_1^\fl(\eta^r,a)$ be small. Then
\[
 E_1^\fl(\eta^r,a)\le C\bigl(e^a+\nu^{-1}M^r+e^2\bigr).
\]
\end{proposition}
\begin{proof}
As in \sref{L}{Lemma 9} let $\Theta=\Theta^a+\Theta^r$ solve $(\pa_\tau-\nu\Delta)\Theta=-Cd/a$ with zero data and wall values. So $\Theta^r$ has the force $F=-d^r-(C/a-I)d$. By the first step of the proof of \sref{L}{Lemma 9}, which needs no time derivative of $F$,
\[
 \nu\,E_1[\Theta^r]\le C\bigl(M^r+\nu^{1/2}\n{D^2((C/a-I)d)}_{L^2_\tau}+\sup_\tau\n{D((C/a-I)d)}\bigr),
\]
with the norms in $L^2(dr)$ and the angular weight. The pair $(\eta-\Theta,\alpha)$ solves the linear system with the force $f'=R_*-2\nu[\mathcal T\Div\Theta+\Div\Theta(0)y]$ and with $q'=q_*+4\nu\Div\Theta(0)$, and \pP{(23.13)} applies. We show that all these terms are bounded \emph{without} the loss $r^{-1/6}$.

\emph{(a) The linear terms with $\Theta^a$.} By \cref{lem:cd2} $\Div\Theta^a$ is smooth for $r\le\frac14$ and bounded by $Ce^a$ with its derivatives. $\mathcal T$ is an average over dilations, so $2\nu[\mathcal T\Div\Theta^a+\Div\Theta^a(0)y]$ costs $Ce^a$. This uses that $d^a$ is solenoidal. (A loss in $\Div\Theta^a$ would enter $\gamma$ and the clock.)

\emph{(b) Products.} $C/a-I$, $G/a-I$, $H-I$ and the other coefficients are analytic functions of $D\eta$ and $\alpha$. By \cref{cor:cdlow} and \eqref{cd:Hd} a coefficient $\mathsf K$ and its derivatives $D\mathsf K$, $D^2\mathsf K$ have near the axis the sizes \eqref{an:C} multiplied by $r^{-1/6}$, except for the modes $|j|\le3$. In the products listed in \cref{lem:an2} (iii) under 23.9 and 23.10, if no factor is such a low mode of $\mathsf K$ or $D\mathsf K$, each row on the ring $r$ contains the factor $r^{3/2}$ that comes from $(r/|j|)^{3/2}$ or $(r/|j|)^{1/2}\cdot r/|j|$. Two factors $r^{-1/6}$ leave $r^{7/6}$, and the sum over the rings converges. So these products satisfy the bounds of \cref{app:weight} without a loss. It remains the case of a low mode. Let $S(u)=(\sum_\rho\min(\rho^{-1/3},\rho u^{-2/3}))^{1/2}$. Then $S(u)\le Cu^{-1/12}$ for $u\le1$, and after that the fields decrease like $\e^{-cu}$. By \eqref{cd:Hd} and \cref{cor:cdlow}
\begin{gather*}
 \nu^{1/2}\n{\mathsf K\,D^2d^a}_{L^2_\tau}\le Ce\mu\Bigl(\sum_{u\,\rm dyadic}u^{4/3}S(u)^2\Bigr)^{1/2},\qquad
 \sup_\tau\n{\mathsf K\,Dd^a}\le Ce\mu\sup_uu^{2/3}S(u),\\
 \nu^{1/2}\n{D\mathsf K\,Dd^a}_{L^2_\tau}+\nu^{1/2}\n{D^2\mathsf K\,d^a}_{L^2_\tau}\le Ce\mu\Bigl(\int S(u)^2du\Bigr)^{1/2},
\end{gather*}
and all integrals are finite. (For $\mathsf K$ there is also the term $r^{4/3}$, which is summed over the rings as before.) The same bounds hold for $\nu\mathsf K D^4\eta$, $\nu D\mathsf KD^3\eta$, $\nu D^2\mathsf KD^2\eta$, which occur in $\nu^{-1/2}\n{D^2R_*}_{L^2_\tau}$, and for $\nu^{-1}\sup\n{DR_*}$. In $\nu^{-3/2}\n{\pa_\tau R_*}_{L^2_\tau}$ the terms are $\nu\,\pa_\tau\mathsf K\,D^2\eta$ and $\nu\mathsf KD^2\eta_\tau$, where $D\Theta^a_\tau=-Dd^a+\nu D\Delta\Theta^a$ satisfies \eqref{cd:Hd}. The quadratic part $\mathcal E$ of $\operatorname{tr}G$ enters through $\mathcal T\mathcal E$, and \CMWZ\ bounds $D^i\mathcal T\mathcal E$ by $D^{i+1}\mathcal E$ in the same norm. At the centre $|D\eta(0)|\le Ce\min(1,h^{2/3})$ and $|D\eta_\tau(0)|\le C\nu e\,h^{-1/3}$ for $h\le1$, so $\mathcal E(0)$ and $\pa_\tau\mathcal E(0)$ cause no difficulty. Products with $d^r$, $\eta^r$ have one loss less.
\end{proof}

\emph{The equation of $d^r$.} Its forces are the products of a packet, of $U$ or of $D$ with $D$ and $U$, which are counted in \cref{sec:counts} with the norm of \pP{Lemma 23.8} and close there, and the coordinate errors of $d$. By the bounds of part (b) the terms $\nu(G/a-I):D^2d$, $\nu\,C^{-1}\pa C\,\pa d$ and $(Dd)d$ cost $Ce\mu$ in this norm. To leading order $\gamma$ contains only $\Div\eta$ and has no loss. The last kind is a coefficient times the raw stress of two seeds, or times its pressure. The raw force of two seeds is not small in $L^2_\tau$: on the ring $R$ its cost $\nu^{-1/2}\n\cdot_{L^2L^2}$ is larger than $\mu R^{-1/6}$ by the factor $\lam^{-1}R^{4/3}$. But it acts only for $h\le\nu T_R=\lam^2R^{-2/3}$, and then $|\mathsf K|\le Ce(\lam^2R^{-2/3})^{2/3}$. So the product is at most $Ce\,\lam^{1/3}R^{13/18}\mu$. This is the argument of \sref{W}{Section 7}.

\subsection{Products with a coefficient}\label{sec:cd4}

We repeat the products of \cref{app:weight} (there are $70$ forms of rows, see \cref{sec:verification}) with a coefficient that is larger by the factor $r^{-1/6}$ for every top derivative. Two forms exceed the target, both by the exponent $\frac16$. In both the other factor is a component of Cartesian index $0$, which does not vanish at the axis.
\begin{enumerate}
\item \emph{(top)$\,\cdot V_h$}: the terms $(V_h\cdot\nabla)d$ and $D\gamma\,V_h$ in \pP{(23.8), (23.10)}. \cref{prop:xp} bounds $(D_h\cdot\nabla)d_h$ if $\nabla d$ satisfies \eqref{xp:Hd}. By \cref{prop:cd1} this is true for $\nabla d^a$ and for $\nu D^3\Theta^a$. The parts with $d^r$ and $\eta^r$ have no loss and are treated by \cref{lem:an2} (iii).
\item \emph{The shear pressure in \pP{(20.8)}.} It is the subject of \cref{sec:cd5}.
\end{enumerate}
All other rows close, in particular those of \pP{Lemmas 20.3, 20.4} and the viscous terms of \pP{(20.8)}. In the case $j=2$ of \pP{Lemma 20.4} the weight $W=\xi$ now needs $\xi\le Cr^{-1/8}$ and not only $\xi\le Cw$, because $wD^2\mathsf K$ is no longer bounded in $L^2(r\,dr)$. $\xi$ has this property. So \pP{Proposition 20.5} holds for the coefficients of \cref{prop:cd2}, with the displacement norms in its proof. The products of a coefficient with packets and with $U$ are in \cref{sec:counts}.

\subsection{The product of the remainder with the gradient of the mean}\label{sec:xp}
The whole mean flow $d$ stays in the moving coordinates. The remainder $D$ then sees the source $(D_h\cdot\nabla)d$, in the form of \pP{(23.8)}. By \pP{Lemma 23.4} its norm in $Y$ is at most $I_s(d)F_1$. Near the axis $I_s(d)$ is too large: a ring $r\simeq R$ contributes $e\nu R^{-1/6}$, and only $e\nu$ is allowed. We show that the product itself is small enough. We use that for $0<\rho\le\frac14$ and all $\tau$ the angular modes of $d$ satisfy
\begin{equation}\label{xp:Hd}
 \n{\nabla d_j(\tau)}_\rho\le e\,\nu\,\jb j^{-\kp_*}b_j\,\min\bigl(\rho^{-1/6},\ \rho^{1/2}(\nu\tau)^{-1/3}\bigr),\qquad \n b_{\ell^2}\le1 ,
\end{equation}
where $b$ may depend on $\rho$, but not on $\tau$. By \cref{prop:cd1} this is true for $d^a$ and for $\nu D^2\Theta^a$.

In this subsection $\n\cdot$ is the norm of $L^2((0,1);dr)$ for one mode $(n,l)$, and $n$ is the index of the polar components. The Cartesian components of $V_h$ have the indices $k=n\pm1$. As in \pP{(20.6)}, $X$ contains $(rL^2,L,\pa_\theta^2/r)V_h$ in $L^2(dr)$. With $F_0=\n V_X$, $F_1=\n{\nabla V}_X$ and \pP{(23.3)} we have, for every Cartesian component $v_k$ of $V_h$,
\begin{equation}\label{xp:F1}
 L\jb k\bigl(\n{v_k'}+|k|\n{r^{-1}v_k}\bigr)+L^2\bigl(\n{rv_k'}+|k|\n{v_k}+\n{v_k}+L\n{rv_k}\bigr)\le CF_1 .
\end{equation}
($\pa_\theta$ vanishes on the components of index $0$ of $\nabla V$. They occur only for $|k|=1$, and there the norm without $\pa_\theta$ is enough.) The norm $N$ gives, with $\Phi=-irV_r$,
\begin{equation}\label{xp:N}
 \nu^{1/2}\n{\e^{2b\tau}F_1}_{L^2_\tau}+\n{\e^{2b\tau}L\n\Phi}_{L^2_\tau}\le CN .
\end{equation}

\begin{lemma}\label{lem:xp1}
Let $0<\rho\le\frac14$ and $\mu_\rho(V)=\sup_{\rho<r<2\rho}(\jb n+rL)|V_h(r)|$. Then
\[
 \n{\e^{2b\tau}\mu_\rho(V)}_{L^2_\tau}\le CL^{-1}\bigl[(\rho/\jb n)^{1/2}\nu^{-1/2}+\mathbf 1_{|n|=1}\,\nu^{-3/8}\bigr]N .
\]
\end{lemma}
\begin{proof}
\emph{Components with $k\ne0$.} Let $f=\jb kv_k$ or $f=rLv_k$. By \eqref{xp:F1}, $\n{f'}\le CL^{-1}F_1$ and $\n f_{L^2(\rho/2,4\rho)}\le C\rho|k|^{-1}L^{-1}F_1$. Since $|f|^2\le2\n f\n{f'}+C\rho^{-1}\n f^2$ on $(\rho,2\rho)$, $|f|\le C(\rho/|k|)^{1/2}L^{-1}F_1$. For $|n|\ne1$ there are no other components, and $|k|\simeq\jb n$ for $n\neq0$, $|k|=1$ for $n=0$.

\emph{The component $k=0$,} $|n|=1$. By \eqref{xp:F1}, $|v_0(r)-v_0(0)|\le r^{1/2}\n{v_0'}\le Cr^{1/2}L^{-1}F_1$, and the component with $|k|=2$ satisfies $|v_2(r)|\le Cr^{1/2}L^{-1}F_1$. $V_r$ is, up to unimodular factors, a fixed combination of $v_0$ and $v_2$ in which $v_0$ has a nonzero coefficient. So for every $r$
\[
 |v_0(0)|\le C|V_r(r)|+Cr^{1/2}L^{-1}F_1 .
\]
Multiply by $r$ and take the norm in $L^2(0,r_*)$. Since $r|V_r|=|\Phi|$,
\[
 |v_0(0)|\le C\bigl[r_*^{-3/2}\n\Phi+r_*^{1/2}L^{-1}F_1\bigr].
\]
With $r_*=\nu^{1/4}$ and \eqref{xp:N} both terms are at most $CL^{-1}\nu^{-3/8}N$ in $L^2_\tau$ with the weight $\e^{2b\tau}$. This bounds $\jb n|v_0|$ on $(\rho,2\rho)$, and also $rL|v_0|$ if $\rho L\le1$. If $\rho L>1$, \eqref{xp:F1} gives $\n{rLv_0}\le CL^{-2}F_1$ and $\n{(rLv_0)'}\le CL^{-1}F_1$, so $|rLv_0|\le CL^{-3/2}F_1\le C\rho^{1/2}L^{-1}F_1$.
\end{proof}

The point is the exponential weight. The bound $\sup|V_h|\la(F_0F_1)^{1/2}$ gives the same power $\nu^{-3/8}$ if one integrates over a time $\nu^{-1/2}$, but $N$ controls $F_0$ only with the weight $\e^{b\tau}$, and this cannot be improved by the argument of \pP{Section 22}. \cref{lem:xp1} uses only quantities that $N$ controls with $\e^{2b\tau}$.

Let $n=n'+j$, $m_{n,l}$ the weight of \cref{sec:weight}, $A(n)=m_{n,l}\jb n$ and $B(n)=m_{n,l}\,rL$. We use $\gamma_1,\gamma_2<\frac12$, $\gamma=\gamma_1+\gamma_2<1$.

\begin{lemma}\label{lem:xp2}
Let $L\ge c$, $r\le1$, $d\in\ell^2$, $b\in\ell^2$, and
\[
 S_n=\sum_{j}\frac{A(n)+B(n)}{A(n')+B(n')}\;L^{-1/2}\jb{n'}^{-1/2}\,\jb j^{-\kp_*}b_j\,d_{n'},\qquad n'=n-j .
\]
Then $\n S_{\ell^2}\le C_\si\n b_{\ell^2}\n d_{\ell^2}$.
\end{lemma}
\begin{proof}
All sizes are $\ge1$. \emph{(a) $|j|\le|n'|/2$.} Then $n\simeq n'$ and the ratio is bounded. The factor is at most $C\jb j^{-1/2-\kp_*}b_jd_{n'}$, and $\sum_j\jb j^{-1/2-\kp_*}b_j\le C_\si\n b$.

\emph{(b) $|n'|\le|j|/2$.} Then $n\simeq j$, $m_n\le Cm_{n'}$, and
\[
 \frac{A(n)}{A(n')}\le C\,\frac{j^{1-\gamma_1}}{(1+j/L)^{\gamma_2}}\cdot\frac{(1+n'/L)^{\gamma_2}}{n'^{\,1-\gamma_1}}\le C\,j^{\kp_*}L^{\gamma_2}\,n'^{-\kp_*},
\]
because $1-\gamma_1=\kp_*+\gamma_2$. So the factor is at most $CL^{\gamma_2-1/2}n'^{-1/2-\kp_*}b_jd_{n'}$, and the sum over $n'$ converges as in (a).

\emph{(c) $|j|\simeq|n'|\simeq J$ dyadic, $|n|\le CJ$.} By the Cauchy--Schwarz inequality in $j$ it is enough that the sum over $n$ of the squares of the ratio is at most $C_\si LJ$, because then the block contributes at most $C_\si J^{-\kp_*}$. First $A(n)/A(J)\le C$, with the sum $CJ$. If $J\le L$, $B(n)/B(J)\le C(J/n)^{\gamma_1}$, and the sum of the squares is $\le C_\si J$. If $J>L$,
\[
 \frac{B(n)}{A(J)}\le C\,\frac LJ\,J^{\gamma_1}\Bigl(\frac JL\Bigr)^{\gamma_2}n^{-\gamma_1}\Bigl(1+\frac nL\Bigr)^{-\gamma_2},\qquad \sum_n n^{-2\gamma_1}\Bigl(1+\frac nL\Bigr)^{-2\gamma_2}\le C_\si L^{1-2\gamma_1},
\]
where $2\gamma>1$ is used. The sum of the squares is at most $C_\si L\,(J/L)^{2\gamma-2}\le C_\si L$.
\end{proof}

In (b) the loss $j^{\kp_*}$ is exactly the factor $\jb j^{-\kp_*}$ in \eqref{xp:Hd}. There is no room in the power of $j$.

\begin{proposition}\label{prop:xp}
Assume \eqref{xp:Hd}. Then, for the part $r<\frac14$,
\[
 \nu^{-1/2}\bigl\|\e^{2b\tau}(D_h\cdot\nabla)d_h\bigr\|_{L^2_\tau Y^\fl(r<1/4)}\le C_\si\,e\,N^\fl(D).
\]
\end{proposition}
\begin{proof}
The source is horizontal and has the axial frequency $l$ of $D$. On a ring $(\rho,2\rho)$ its mode $n$ has in $Y^\fl$ at most the norm
\[
 \sum_j m_{n,l}\,\bigl\|(\jb n+rL)|D_{h;n',l}||\nabla d_j|\bigr\|\le\sum_j\sup_r\frac{A(n)+B(n)}{A(n')+B(n')}\;m_{n',l}\,\mu_\rho(D_{n',l})\,\n{\nabla d_j}_{L^2(\rho,2\rho)} .
\]
\emph{Rings with $\rho\ge\nu^{1/2}$.} Use \cref{lem:xp1}, the first bound in \eqref{xp:Hd}, and \cref{lem:xp2}. The quotient of weights in \cref{lem:xp2} is estimated for each $r$ by bounds that do not depend on $r$. The ring costs
\[
 C_\si\,\nu^{-1/2}\cdot e\nu\rho^{-1/6}\cdot\bigl[\rho^{1/2}\nu^{-1/2}+\nu^{-3/8}\bigr]N^\fl=C_\si\,e\bigl[\rho^{1/3}+\nu^{1/8}\rho^{-1/6}\bigr]N^\fl .
\]
The sum over dyadic $\rho\ge\nu^{1/2}$ is at most $C_\si e(1+\nu^{1/24})N^\fl$.

\emph{Rings with $\rho<\nu^{1/2}$, $\tau\ge1$.} By the second bound in \eqref{xp:Hd}, $\n{\nabla d_j}\le e\nu\,\rho^{1/2}\nu^{-1/3}\jb j^{-\kp_*}b_j$. The ring costs $C_\si e\,\nu^{-1/3}\rho^{1/2}(\rho^{1/2}+\nu^{1/8})N^\fl$, and the sum is at most $C_\si e\,\nu^{1/24}N^\fl$.

\emph{Rings with $\rho<\nu^{1/2}$, $\tau\le1$.} Here exponential weights are bounded. The proof of \cref{lem:xp1} for $k\ne0$, with $F_0$ for $f$ and $F_1$ for $f'$, gives $\mu_\rho\le CL^{-1/2}(\rho/\jb n)^{1/2}(F_0F_1)^{1/2}$, because $X$ contains $\pa_\theta^2V_h/r$ without a factor $L$. \cref{lem:xp2} allows this. For $k=0$ use $|f|^2\le2\n f\n{f'}$ on $(r,1)$, which gives $CL^{-1}(F_0F_1)^{1/2}$. As $\int_0^1\varphi^2F_0F_1\,d\tau\le\sup F_0\,\n\varphi_{L^4}^2\n{F_1}_{L^2}$, the cost is at most
\[
 C_\si\nu^{-3/4}\,\n\varphi_{L^4(0,1)}N^\fl,\qquad \varphi=e\nu\min\bigl(\rho^{-1/6},\rho^{1/2}(\nu\tau)^{-1/3}\bigr).
\]
Since $\rho^{1/2}=\rho^{-1/6}\rho^{2/3}$, $\n\varphi_{L^4(0,1)}\le Ce\nu\,\rho^{-1/6}(\rho^2/\nu)^{1/4}$, and the ring costs $C_\si e\rho^{1/3}N^\fl$.
\end{proof}

In \pP{(23.8)} the product is $C^{-1}(D_h\cdot\nabla)(Cd)$, where $C$ and $C^{-1}$ are $I$ plus coefficients. The additional term contains $(\nabla C)d$, of the size $e\,r^{1/3}\cdot e\nu r^{1/3}$, which is smaller than $|\nabla d|\simeq e\nu r^{-2/3}$ by the factor $e\,r^{4/3}$. For $r>\frac14$ the product is treated by \cref{lem:an2} (iii).

\subsection{The shear pressure}\label{sec:cd5}

\emph{The term.} In \pP{Lemma 22.2} the operator $A_t$ is frozen at $t_j=jT_*$, $T_*=\nu^{-1/2}$. For a solenoidal force $q$ let $y=y_j$ be the solution of $(\pa_t+A_{t_j})y=1_{I_j}q$, $I_j=[t_j,t_{j+1})$. We have
\[
 (A_t-A_{t_j})y=\Pi_{H_t}\bigl[(B_t-B_{t_j})y+\delta H\,\nabla_lp_{\rm d}+\delta H\,\nabla_lp_\Phi\bigr],\qquad\delta H=H_t-H_{t_j},
\]
and the last term is the problem. Let $a_j=\n{\e^{2bt}q}_{L^2(I_j;Y^\fl)}$, $\mathsf D=\nu^{1/2}|t-t_j|$, and $L=|l|\ge1$, $\nu L^2\le2$. (For $L\ge\ell_0$ the constants depend on $\ell_0$.) The coefficients for $t<0$ are those at $t=0$.

\emph{The loss.} By \cref{prop:cd2} and \eqref{cd:Hd}, $\n{\pa_t\delta H_i}_\rho\le C\nu e\jb i^{-\kp_*}b_i\min(\rho^{-1/6},\rho^{1/2}u^{-1/3})$, $u=\nu t$. The mean value of $u^{-1/12}$ on an interval $(u_1,u_2)$ is at most its mean value on $(0,u_2)$. Since $\max(t,t_j)\ge|t-t_j|$ and, for $j\ge1$, $\nu t_j\ge\nu^{1/2}$, we get
\begin{equation}\label{cd:loss}
\begin{aligned}
 \Bigl(\sum_{\rho}\n{\delta H_i}_\rho^2\Bigr)^{1/2}&\le Ce\,\nu|t-t_j|\,\jb i^{-\kp_*}b_i\cdot\nu^{-1/24}(1+\mathsf D^{-1/12}),\\
 \Bigl(\sum_{\rho\ge\rho_0}\n{\delta H_i}_\rho^2\Bigr)^{1/2}&\le Ce\,\nu|t-t_j|\,\jb i^{-\kp_*}b_i\,\rho_0^{-1/6}.
\end{aligned}
\end{equation}

\begin{proposition}\label{prop:cd3}
There is a solenoidal no-slip field $z_j$ on $\mathbb R$ with values in $\mathcal V_l$ such that for every $k\in\mathbb Z$, with $m=|k-j|$ and for every $N$,
\begin{gather*}
 \bigl\|\e^{2bt}\bigl[(\pa_t+A_t)(y_j+z_j)-1_{I_j}q\bigr]\bigr\|_{L^2(I_k;Y^\fl)}\le C_Ne\,(1+m)^{-N}a_j,\\
 \n{\e^{2bt}\mathcal G^\fl(z_j)}_{L^2(I_k)}\le C_Ne\,(1+m)^{-N}a_j .
\end{gather*}
Here $\mathcal G^\fl$ is the graph norm of \cref{app:weight}.
\end{proposition}
\begin{proof}
\emph{Step 1: the pressure gradient at the axis.} Take the Fourier transform in $t$ of $\e^{2bt}y$. In the notation of \pP{Section 20} let $\lambda_\omega=1+\omega/l+2ib/l$, and $t_0=\nu/L$. Let $\mathsf u$ be a component of $\nabla_lp_\Phi$ of Cartesian index $0$. It comes from the modes $n'=0,\pm1$. We claim
\begin{equation}\label{cd:u0}
 \sup_{r}|\hat{\mathsf u}|\le C(\nu L)^{-1/2}X\,\n{\hat q}_{Y^\fl}\qquad\text{(with the factor $m_{n',l}$ on the left)},
\end{equation}
where $X=t_0^{1/8}$ in region II, $X=R^{1/2}(1+LR)^{-1/2}+\nu^{1/6}$ in region III, in which $|\lambda_\omega|\simeq R^2$, $t_0^{1/4}\la R\la1$, and the same with $R=1$ in regions IV and V. In region I the whole pressure satisfies $\n{\nabla_l\hat p}_{Y^\fl}\le C\n{\hat q}_{Y^\fl}$.

For a displacement $\phi$ the case $j=2$ in the proof of \pP{Lemma 20.4} gives $\n{W\nabla_l^2\nabla_lp_\phi}_{L^2(D)}\le CL\n{W\nabla_l\phi}_{L^2(D)}$ for $W=\xi$ and $W=\Lambda$. (The norms on both sides are Hilbert norms. So Plancherel's theorem in $t$ is applied to $\n{\nabla_l^2\,\cdot}$, $\n{w\,\cdot}$, $\n{w\pa_r\,\cdot}$ first, and the supremum in $r$ is taken after that, at each time.) In two dimensions $\sup|g|\le C\n g^{1/2}\n{g}_{H^2}^{1/2}\le CL^{-1}\n{\nabla_l^2g}$, so
\[
 \sup|\nabla_lp_\phi|\le C\n{\xi\nabla_l\phi}_{L^2(D)},\qquad(1+LR)^{1/2}\sup|\nabla_lp_\phi|\le C\n{\Lambda\nabla_l\phi}_{L^2(D)} .
\]
The displacement norms in the proof of \pP{Proposition 20.5} are bounded by $\n{\hat q}_Y$. They contain $Lt_0^{3/8}\n{\xi\nabla_l\Phi}$ in region II, $R^{-1/2}(\nu L)^{1/2}\n{(\Lambda,\xi)\nabla_l\Phi_1}$ in III, and $(\nu L)^{1/2}\n{\Lambda\nabla_l\Phi_1}$ in IV and V. Since $L^{-1}t_0^{-3/8}=(\nu L)^{-1/2}t_0^{1/8}$, this gives the terms without $\nu^{1/6}$. For the second part $\Phi_2$ in III use $j=1$. With the weights $Z$ and $w(L,\Omega)$
\begin{align*}
 \n{w\nabla_l\nabla_lp_{\Phi_2}}&\le CL\min\bigl(\n{\Phi_2}_Z,\ L^{-1}\n{w(L,\Omega)\Phi_2}\bigr)\\
 &\le CLR^{-1/2}\min\bigl(1,(LR)^{-1}\bigr)\Bigl(\sum K_n^2\n{\Phi_{2,n}}^2\Bigr)^{1/2},
\end{align*}
because $L+|n|\le K_n/R$. The displacement norm contains $R^{-1/2}L(t_0/R)^{1/3}(\sum K_n^2\n{\Phi_{2,n}}^2)^{1/2}$. For a function of index $0$ we have $\sup|g|^2\le C\n{wg}\n{w\nabla_lg}\le CL^{-1}\n{w\nabla_lg}^2$. So this part is at most $L^{-1/2}(LR/\nu)^{1/3}\min(1,(LR)^{-1})\n{\hat q}\le(\nu L)^{-1/2}\nu^{1/6}\n{\hat q}$. In V the norm $L\,t_0^{1/3}\n{wQ\Phi_2}$, $Q\ge L$, gives $L^{-3/2}t_0^{-1/3}$, which is smaller. This proves \eqref{cd:u0}. Without the gain we have at all frequencies
\begin{equation}\label{cd:Z}
 \n{w\nabla_l\nabla_lp_\Phi}\le\n{\nabla_l\nabla_lp_\Phi}_{Z^\fl}\le CL\n\Phi_{Z^\fl}\le C\nu^{-1/2}\,\mathcal G^\fl(y).
\end{equation}

\emph{Step 2: the direct estimate.} Consider $\delta H\,\mathsf u$ on the ring $\rho$. The output index $n$ is the one of $\delta H$ up to a bounded shift. The weight of $Y^\fl$ is $m_{n,l}\max(\jb n,rL)$.

\emph{The weight $rL$} matters only for $\rho L\ge1$. There the factor $rL$ in $Z$ and \eqref{cd:Z} give (without the factor $L^{\gamma_2}$ that appears for the other weight) $\sup_{\rho<r<2\rho}rL|\mathsf u|\le CL^{-1/2}\nu^{-1/2}\mathcal G^\fl(y)$. By the second bound in \eqref{cd:loss} the cost is at most $Ce\mathsf D\,L^{-1/2}\rho^{-1/6}$, and the sum over $\rho\ge1/L$ is at most $Ce\mathsf D L^{-1/3}$.

\emph{The weight $\jb n$.} We have $m_{n,l}n\jb n^{-\kp_*}\le Cm_{n',l}L^{\gamma_2}$ for $|n'|\le1$. So at a frequency with the gain $X$ the cost is at most
\begin{equation}\label{cd:direct}
 Ce\,\mathsf D\,L^{\gamma_2-1/2}\rho^{-1/6}X\,\n{\hat q}_{Y^\fl}.
\end{equation}
(This is written for a fixed time in $\delta H$. In the proof the frequency cutoff acts on $\mathsf u$ alone, and then $\delta H(t)$ multiplies in $t$.) \emph{For $L\ge\nu^{-1/10}$, or at the frequencies with $R\le\nu^{1/10}$,} we have $X\le C\nu^{1/20}$, and with the first bound in \eqref{cd:loss} the sum over all rings costs at most $Ce(\mathsf D+\mathsf D^{11/12})(1+\nu^{1/20-1/24})$. So these frequencies need no further argument. The same holds for region I, where the product is bounded by $\sup|\delta H|\le Ce(\nu|t-t_j|)^\theta$ as in \cref{lem:an4}. The components of $\nabla_lp_\Phi$ with an index $\ne0$ cause no loss, because there the supremum on a ring has the additional factor $\rho^{1/2}$.

\emph{Step 3: the remaining frequencies.} Let $L\le\nu^{-1/10}$, $R\ge\nu^{1/10}$, $R_*=\min(R,1/L)$, so that $X\le CR_*^{1/2}$. On the rings $\rho\ge c_0R_*$ the sum of \eqref{cd:direct} is at most $Ce\mathsf D\,L^{\gamma_2-1/2}R_*^{1/3}$. On the rings $\rho\le c_0R_*$ let $\mathsf c=\mathsf u(r=0)$. By \eqref{cd:Z} $|\mathsf u-\mathsf c|\le\min(r^{1/2}\n{w\mathsf u'},2\sup|\mathsf u|)$, so $\delta H(\mathsf u-\mathsf c)$ costs at most
\[
 Ce\mathsf D L^{\gamma_2}\rho^{-1/6}\min\bigl(\rho^{1/2},L^{-1/2}R_*^{1/2}\bigr)\le Ce\mathsf D\,L^{\gamma_2-1/3}R_*^{1/3}\le Ce\mathsf D ,
\]
and the sum over the rings is geometric. What remains is $\delta H\mathsf c$ for $r\le c_0R_*$. \emph{There the frequency is not in resonance}: $|\omega+lW(r)|=L|\,r^2-\operatorname{Re}\lambda_\omega|\ge cLR^2$.

\emph{Step 4: the correction.} Let $P_R$ be a smooth dyadic partition in $\lambda_\omega$, for $\nu^{1/10}\le R\le1$, where $R=1$ includes the regions IV and V. Put $\mathsf c_R=P_R\mathsf c$ and $\mathsf C_R=(\pa_t+il)^{-1}\mathsf c_R$ (both with the weight $\e^{2bt}$). Since $|\omega+l|\ge cLR^2$ on the support,
\[
 \n{\e^{2bt}\mathsf C_R}_{L^2_t}\le C(LR^2)^{-1}\n{\e^{2bt}\mathsf c_R}_{L^2_t}\le C(LR^2)^{-1}(\nu L)^{-1/2}R_*^{1/2}a_j .
\]
Let $\chi',\chi$ be radial cutoffs, $\chi'=1$ for $r\le c_0R_*$, $\chi'=0$ for $r\ge2c_0R_*$, $\chi=1$ for $r\le2c_0R_*$, $\chi=0$ for $r\ge4c_0R_*$. Every field $g(y)\e^{ilz}$ in $\mathbb R^2\times\mathbb R$ is $\nabla_l\varphi_g+\curl_lA_g$, $\varphi_g=\Delta_l^{-1}\Div_lg$, $A_g=-\Delta_l^{-1}\curl_lg$. With $g=\chi'\delta H\,\mathsf c_R$, $\tilde g=\chi'\delta H\,\mathsf C_R$, $g_1=\chi'(\pa_t\delta H)\mathsf C_R$ define
\[
 z_R=-\curl_l(\chi A_{\tilde g}).
\]
This is solenoidal and vanishes near the wall. (For $\delta H$ we take the part with a loss. It is regular at the axis, since $d^a$ and $\Theta^a$ are smooth solutions. The loss is only in the size.) Since $\chi g=g$,
\[
 \curl_l(\chi A_g)=g-\nabla_l(\chi\varphi_g)+\nabla\chi\times A_g+\varphi_g\nabla\chi ,
\]
and $(\pa_t+il)\tilde g=g+g_1$. With $B_tv=ilWv-2(y\cdot v_h)e_3-\nu a^{-1}(G:D^2-l^2)v$ and $\Pi_{H_t}H_t\nabla_l=0$ this gives
\begin{equation}\label{cd:zeq}
\begin{aligned}
 (\pa_t+A_t)z_R=-\Pi_{H_t}g+\Pi_{H_t}\bigl[&(I-H_t)\nabla_l(\chi\varphi_g)-\nabla\chi\times A_g-\varphi_g\nabla\chi-\curl_l(\chi A_{g_1})\\
 &-ilr^2z_R-2(y\cdot z_{R,h})e_3-\nu a^{-1}(G:D^2-l^2)z_R\bigr].
\end{aligned}
\end{equation}
The first term cancels $\Pi_{H_t}\delta H\mathsf c_R$ on $r\le c_0R_*$. The transition zone belongs to the rings $\rho\simeq R_*$ of Step 3.

\emph{Step 5: the errors.} The kernels of $\nabla_l\nabla_l\Delta_l^{-1}$ are at most $C|y|^{-2}$, uniformly in $l$. So for one angular mode, on a ring $r\le4c_0R_*$,
\begin{equation}\label{cd:rings}
\begin{aligned}
 \n{\curl_l(\chi A_g)}_r+\n{\nabla_l(\chi\varphi_g)}_r&\le C\sum_\rho\min\Bigl(\Bigl(\frac r\rho\Bigr)^{1/2},\Bigl(\frac\rho r\Bigr)^{3/2}\Bigr)\n g_\rho,\\
 \n{\nabla\chi\times A_g}+\n{\varphi_g\nabla\chi}&\le C\sum_\rho\Bigl(\frac\rho{R_*}\Bigr)^{3/2}\n g_\rho .
\end{aligned}
\end{equation}
Here $rL\le C$, so the weight of $Y^\fl$ is $m_{n,l}\jb n$ on all rings. Let $\mathsf Q=e\mathsf D\,L^{\gamma_2-1/2}R_*^{1/2}$, which is the size of $g$ on the ring $\rho$ without the factor $\rho^{-1/6}$.
\begin{itemize}
\item \emph{Cutoff terms:} $\mathsf Q\sum_\rho(\rho/R_*)^{3/2}\rho^{-1/6}\le C\mathsf QR_*^{-1/6}\le Ce\mathsf D R_*^{1/3}$. Here the vector potential is used. The projection of $g$ itself has a tail up to $r\simeq1$.
\item \emph{Shear and lift-up:} $Lr^2\n{z_R}_r\le C(r/R)^2\mathsf Qr^{-1/6}$, with the same sum. The axial component has in $Y^\fl$ only the weight $m_{n,l}\,rL$, so $2(y\cdot z_h)e_3$ costs the same.
\item \emph{$(I-H_t)\nabla_l(\chi\varphi_g)$:} it vanishes for $t<0$. The modes $|i|>3$ of $I-H_t$ are at most $Cer^{4/3}$ and compensate $r^{-1/6}$. The low ones are at most $Ce\min(1,u^{2/3}+r^{4/3})$ for $\Theta^a$. For $\eta^r$, which is also contained in $I-H_t$, they are at most $Ceu^{3/4}$, by the interpolation in the proof of \pP{Lemma 20.9}. By the proof of \eqref{cd:loss} the loss at the time $t$ is at most $C(\nu\max(t,t_j))^{-1/12}\le Cu^{-1/12}$. So the cost is at most $Ce\cdot e\mathsf D$.
\item \emph{$\pa_t\delta H$:} the loss is $u^{-1/12}$. The frequencies of $\e^{ilt}\mathsf C_R$ are $\la LR^2$, so its supremum on an interval of length $(LR^2)^{-1}$ is bounded by its $L^2$ norm, and
\[
 \n{u^{-1/12}\mathsf C_R}_{L^2_t}\le C(\nu/(LR^2))^{-1/12}\n{\mathsf C_R}_{L^2_t}.
\] The cost is at most $Ce\,\nu^{1/2}L^{\gamma_2-3/2}R^{-3/2}\nu^{-1/12}\le Ce\nu^{1/4}$.
\item \emph{Viscosity:} $\nu D^2z_R$ contains $D^2\delta H$, which has the same bound as $\nu^{-1}\pa_t\delta H$, and $R_*^{-1}D\delta H$, $R_*^{-2}\delta H$, $L^2\delta H$, which are at most $e\nu^{-1/5}$. The cost is at most $Ce\,\nu\cdot\nu^{-1/5}(LR^2)^{-1}(\nu L)^{-1/2}L^{\gamma_2}\le Ce\nu^{1/10}$.
\end{itemize}
The viscous terms of $\mathcal G^\fl(z_R)$ are bounded in the same way. The term $\nu^{1/2}L\n{y\cdot z_{R,h}}_{Z^\fl}$ is at most
\[
 C\nu^{1/2}L\,R_*\cdot e\,\nu^{1/2}\mathsf D\,\nu^{-1/24}(1+\mathsf D^{-1/12})L^{\gamma_2}\,(LR^2)^{-1}(\nu L)^{-1/2}a_j ,
\]
which contains the factor $\nu^{1/2-1/24-1/5}$.

\emph{Step 6: different times, and the sum over $R$.} $\mathsf c$ vanishes for $t<t_j$, and on $I_k$, $k\ge j$, \eqref{cd:Z} and \pP{Lemma 22.1} bound it by $C(\nu L)^{-1/2}\e^{-2\epsilon(k-j)}a_j$. The kernel of $P_R$ decreases faster than any power of $LR^2|t-s|$, and $LR^2T_*\ge\nu^{-3/10}$. So on $I_k$ we have $\n{\e^{2bt}\mathsf c_R}\le C_N(\nu L)^{-1/2}(1+m)^{-N}a_j$, and by interpolation with the bound in Step 4 $C_{N}(\nu L)^{-1/2}R_*^{(1-\theta)/2}(1+m)^{-N}a_j$ for every $\theta>0$. The same is done for the frequencies of Step 2, where the room $\nu^{1/20-1/24}$ allows it. The factors $\mathsf D\le1+m$ are harmless. With a small $\theta$ every bound contains a positive power of $R$ for $R\le1/L$, and for $R\ge1/L$ the factor $L^{\gamma_2-1/2-1/3+\theta}$, which compensates the number $\log L$ of the dyadic $R$. Put $z_j=\sum_Rz_R$. The viscous terms and $\delta H\nabla_lp_{\rm d}$ are in \cref{lem:an4}.
\end{proof}

\begin{corollary}\label{cor:cdlin}
{\rm\pP{Lemma 22.2}} holds in the norms $\fl$ for the coefficients of \cref{prop:cd2}: if $e\le e_*$, the equation $(\pa_t+A_t)v=q$ with zero initial data has a solution with $\n{\e^{2bt}\mathcal G^\fl(v)}_{L^2_t}\le C\n{\e^{2bt}q}_{L^2_tY^\fl}$.
\end{corollary}
\begin{proof}
Put $Sf=\sum_{j\in\mathbb Z}(y_j+z_j)$ for a force $f$ on $\mathbb R$. By \cref{prop:cd3} and Young's inequality in $\ell^2$, $(\pa_t+A_t)Sf=f+Ef$ with $\n E\le Ce$. So $v=S(I+E)^{-1}q$ solves the equation on $\mathbb R$, if $q$ is extended by zero. $S$ and $E$ are not causal, and we have to show that $v=0$ for $t<0$. There $A_t=A_0$ and $\n{\e^{-tA_0}}\le C\e^{-4bt}$. Since $\e^{2bt}v\in L^2_t$, there are $s_i\to-\infty$ with $\e^{2bs_i}\n{v(s_i)}\to0$, and for $t<0$
\[
 \n{v(t)}\le C\e^{-4b(t-s_i)}\n{v(s_i)}=C\e^{-4bt}\,\e^{2bs_i}\bigl(\e^{2bs_i}\n{v(s_i)}\bigr)\to0 .
\]
\end{proof}

\emph{Initial data.} In \pP{Lemma 22.4} the flat evolution $h=\e^{-tA_0}v_0$ has the error $(A_t-A_0)h$, and the shear pressure $(H_t-I)\nabla_lp_\Phi[h]$ has the same difficulty. Extend $h$ by zero to $t<0$. The flat estimates give $L^{1/2}\J(\Phi)\le C\n{v_0}$ in $L^2_t$, hence \eqref{cd:u0} with $X=(1+L)^{-1/2}$ in place of the regional bounds. At the frequencies with $|\lambda_\omega|\le4R_0^2$, $R_0\le1/L$, there is in addition the gain $X\le CR_0^{1/2}$. To see this, split $v_0$ into its parts on rings. For the part in $r\le CR_0$ \cref{lem:axD} (i) with the factor of \cref{lem:co3} (a) gives $\J_\rho(\hat\Phi)\le C(R_0/\rho)^{7/6}\hat{\mathfrak n}L^{-1/2}$ for $\rho\ge CR_0$, and so the gain. The part on a ring $\rho\in[CR_0,1/L]$ is not in resonance at these frequencies. There $\hat w$ is at most $C(L\rho^2)^{-1}$ times the data, by the resolvent estimate on rings \sref{XQ}{Lemma 2}, which includes the couplings. (That lemma is inviscid. Here $|r^2-r_c^2|\ge c\rho^2$ on the ring, and the energy estimate is enough: the viscous term only adds to the real part, and the curvature term has the good sign.) So $|\hat{\mathsf u}|\le C\rho^{1/2}\n{v_0}_\rho$, and in $L^2$ over the interval of frequencies, whose length is $CLR_0^2$, this is at most $CL^{1/2}R_0\rho^{1/2}\n{v_0}_\rho\le CR_0\n{v_0}\le CL^{-1/2}R_0^{1/2}\n{v_0}$. (For $n'=0$ the exponent is only $\frac12$. But then $|\nabla_lp_\Phi|\le CL^2\int r(1+|\log Lr|)|\Phi|dr$, and the gain is again $R_0^{1/2}$.)  So there is a correction $z$ as in \cref{prop:cd3} with $j=0$, $a_0=\n{v_0}$ and, in place of $(1+m)^{-N}$, the decay of $h$. The solution is $h1_{t>0}+z+v'$, where $v'$ has a force in $L^2_{2b}Y^\fl$. It vanishes for $t<0$ by the argument above.

\emph{The first-order field.} Recall $v=P+w$ from \eqref{vPw}. The force $(A_t-A_0)v$ has to be at most $\Lambda eE_0\lam$ in the norm of $\nu^{-1/2}L^2_tY^\fl$, and \eqref{cd:u0} does not give the factor $\lam$. Here we use that the velocity at the axis is known. Let $\mathsf v(t)$ be the component of index $0$ of $v$ at the axis, that is of $v_h$ for $|n|=1$ and $v_z$ for $n=0$. For a seed mode of size $1$ on the ring $R\in[r_\nu,1]$ with $LR\le\Lambda$ we use as an input (\cref{thm:packetring} (c), and \cref{lem:w} for $w$)
\begin{equation}\label{cd:v0}
 |\mathsf v(t)|\le\Lambda R\min\bigl(1,(LR^2t)^{-1}\bigr)+\Lambda\lam R^{-1/3}L^{-1/3},\qquad t\le T_L=\Lambda(\nu L)^{-1/2}.
\end{equation}
We use the same bound times $LR^2$ for the component $\mathsf c$ of index $0$ of $\nabla_lp_\Phi$ at the axis, $|\mathsf c|\le CL\int|\Phi|dr$. After $T_L$ the field is exponentially small. For $LR\ge\Lambda$ there is a factor $\e^{-cLR}$. The seed is measured in $H^2$ without the angular weight. So the output weight contributes $m_{i,l}\jb i^{1-\kp_*}\le CL^{\gamma_2-\delta}\le\Lambda$.

\begin{lemma}\label{lem:cd3}
There is a solenoidal no-slip field $z$ with $N^\fl(z)\le\Lambda eE_0\lam$ such that $(A_t-A_0)v$ is the sum of $-(\pa_t+A_t)z$, of the products of a coefficient with $P$ and $w$ on the ring $R$ itself, and of a force that costs at most $\Lambda eE_0\lam$.
\end{lemma}
\begin{proof}
Let $\varrho=(\nu/L)^{1/4}$, and let $\mathsf v$ now be an average of that component over $r\le\varrho$ with a smooth weight $\varphi$. We take the same average of the equation of $v$. The mean of $ilr^2v$ is at most $L\varrho^2|\mathsf v|=(\nu L)^{1/2}|\mathsf v|$, and two integrations by parts in $\nu\Delta v$ give $\nu\varrho^{-2}|\mathsf v|$, the same number (here $|\mathsf v|$ stands for the right side of \eqref{cd:v0}, which bounds the component for all $r\le R$). The component of $\nabla_lp_\Phi$ of index $0$ differs from $\mathsf c$ by $CL\int_0^r|\Phi|dr\le C(r/R)^2\cdot LR^2|\mathsf v|$. So
\[
 \mathsf c=-(\pa_t+il)\mathsf v+O\bigl((\nu L)^{1/2}|\mathsf v|\bigr),
\]
apart from the pressure $p_{\rm d}$, which comes from the viscous flux at the wall and is smaller. That is, $-\mathsf v$ is the function $(\pa_t+il)^{-1}\mathsf c$ of Step 4. Let $z=\curl_l(\chi A_{\tilde g})$, $\tilde g=\chi'\,\delta H\,\mathsf v$, $\delta H=H_t-I$, with the cutoffs at $c_0\min(R,L^{-1})$. Then \eqref{cd:zeq} holds with the opposite sign. We list the costs for $t\simeq T\le T_L$, $h=\nu T$. By \cref{cor:cdlow} and \eqref{cd:Hd}
\[
 \n{\delta H_i}_\rho\le Ce\jb i^{-\kp_*}b_i\min\bigl(h\rho^{-1/6},\rho^{1/2}h^{2/3}+\rho^{11/6}\bigr),\qquad\sum_\rho\n{\pa_t\delta H_i}_\rho\le C\nu e\jb i^{-\kp_*}b_ih^{-1/12}.
\]
\begin{itemize}
\item \emph{The terms $(\pa_t\delta H)\mathsf v$, $\nu(D^2\delta H)\mathsf v$, $(\mathsf v\cdot\nabla)d$, $D\gamma\,\mathsf v$} have the same size. They cost at most
\[
 Ce\,\nu^{1/2}h^{-1/12}\,T^{1/2}|\mathsf v|=Ce\,\nu^{5/12}T^{5/12}|\mathsf v| .
\]
The first part of \eqref{cd:v0} gives its maximum at $T=(LR^2)^{-1}$, and it is $Ce\,\nu^{5/12}L^{-5/12}R^{1/6}\le Ce\lam\nu^{1/12}$. For the second part $T=T_L$ gives $Ce\lam\,\nu^{5/24}R^{-1/3}\le Ce\lam\,\nu^{1/8}$.
\item \emph{The error $O((\nu L)^{1/2}|\mathsf v|)$} costs $\nu^{-1/2}eh^{11/12}(\nu L)^{1/2}T^{1/2}|\mathsf v|$. This is the previous number times $(\nu L)^{1/2}T\le\Lambda$.
\item \emph{$\delta H(\nabla_lp_\Phi-\mathsf c)$, the shear and the lift-up of $z$, the transition zone} cost on the ring $r\le R$ at most $(r/R)^2\n{\delta H}_r/\n{\delta H}_R$ times the product $\delta H\nabla_lp_\Phi$ on the ring $R$. The sum over $r$ is dominated by $r\simeq R$.
\item \emph{$(I-H_t)\nabla_l(\chi\varphi_g)$} is smaller than $\delta H\mathsf c$ by the factor $\sup|I-H_t|\le Ce(h^{2/3}+r^{4/3})$. The part with $r^{4/3}$ belongs to the ring $R$. The other part costs at most
\[
 C\nu^{-1/2}e^2h^{2/3}h^{11/12}T^{1/2}|\mathsf c|=Ce^2\,\nu^{13/12}T^{25/12}|\mathsf c| .
\]
For the first part of \eqref{cd:v0} we have $|\mathsf c|\le\Lambda R/T$, and this is at most $\Lambda e^2\nu^{13/24}$. For the second part it is at most $\Lambda e^2\lam\,\nu^{1/24}L^{-3/8}R^{5/3}$.
\item \emph{The norm of $z$:} $\sum_\rho\rho^{-1}\n{\delta H}_\rho|\mathsf v|\le Ceh^{5/12}|\mathsf v|=Ce\,\nu^{5/12}T^{5/12}|\mathsf v|$, as in the first item. (A component of $z$ of index $0$ has only the weight $mL$.)
\end{itemize}
The pressure on the ring $R$ itself, and the other products of a coefficient with $P$ and $w$ there, are rows of the count. For $w$ the pressure on rings $\simeq R$ costs $\nu^{-1/2}\n{\delta H}_RL^{1/2}R^{3/2}N^\fl(w)\le Ce\Lambda\,\nu^{-1/2}h\,R^{1/2}L^{1/6}\lam$, which is at most $\Lambda e\lam$ because $h\le\Lambda(\nu/L)^{1/2}$.
\end{proof}

The same field $z$ with the axis velocity of $U_a$ in place of $\mathsf v$ is used for $U_a$; its costs are rows of the count (group ``coefficients'' in \cref{tab:one}).

\subsection{The axial mean}\label{sec:cd6}

For two seeds on a small ring the axial mean is larger than the horizontal one, because the lift-up makes the axial part of a packet with $l'=lR<1$ larger by $1/l'$. The heat equation of $\zeta$ has no pressure, so \cref{lem:cd1} holds for it with $\e^{h\Delta}$ in place of $\e^{h\Delta}\Pi$, in the norm of $L^2(r\,dr)$ that \CMWZ\ uses for $\zeta$:
\[
 \n{\nabla\zeta}_{L^2((\rho,2\rho);r\,dr)}\le C\min\Bigl(\frac\rho R,\frac R\rho\Bigr)K^{z}_R .
\]
(For $f^2$ the Cauchy--Schwarz inequality gives $\rho\,R\,M^{-2}$.) The count gives for the axial force of two seeds, of a seed with $w$, and of a seed or $w$ with the part $\mathsf V_y$ of $V$
\begin{equation}\label{cd:zeta}
 K^z_{R,j}\le\Lambda\mu\,\jb j^\gamma b_j\max\bigl(R^{-1/3},\ R^{-2/3}\jb j^{-1/2},\ \min(R^{-2/3},\lam t)\bigr),
\end{equation}
where $t$ is the time, and the third number occurs only for the product of two toroidal parts. Since $\frac23<1$, the response $\zeta^a$ has the same bound on the ring $\rho$ with $\rho$ in place of $R$, for $\nu\tau\le\rho^2$. \cref{lem:tcZ} below gives the bound for later times. $\zeta^a$ is not in the norm of \pP{Section 23}. It is treated as an explicit field, like $U_a$: its products $\zeta^a\pa_zB$ and $(B\cdot\nabla\zeta^a)e_3$ with $B=P,w,U_a,V,D$ are rows of a count. The rest of $\zeta$ stays in the norm of \CMWZ, or has the second size in \eqref{cd:zeta}, see \cref{sec:tc6}. The coordinates do not contain $\zeta$.

\begin{lemma}[the time during which the mean acts]\label{lem:tcZ}
Let $|j|\ge10$, $\frac23<a\le\frac43$, and let $\zeta_j$ be the response, with zero data, to an axial force on the ring $R$ with the cost $K$ (the norm of $L^1_tH^1+\nu^{1/2}L^2_tL^2$, all $t>0$). Then with $G_\rho=\n{(\pa_r\zeta_j,j\zeta_j/r)}_{L^2((\rho,2\rho);r\,dr)}$
\[
 \sup_tG_\rho+\nu^{1/2}\frac{|j|}\rho\n{G_\rho}_{L^2_t}\le C_a\min\Bigl(\frac\rho R,\frac R\rho\Bigr)^aK .
\]
\end{lemma}
\begin{proof}
Let $A_j=-\pa_r^2-r^{-1}\pa_r+j^2r^{-2}$ and $v=(r/R)^b\zeta_j$, $b=\pm a$. The part of $f$ in $L^1_tH^1$ vanishes at $r=1$, as all products do. Then $v_t+\nu(A_j+E)v=(r/R)^bf$, $E=2br^{-1}\pa_r-b^2r^{-2}$. Integration by parts gives $\mathrm{Re}(A_jv,r^{-2}v)=\n{v_r/r}^2+(j^2-2)\n{v/r^2}^2$ in $L^2(r\,dr)$. (There is no boundary term, since $v=O(r^{|j|+b})$ at the axis and $v(1)=0$.) So $\n{v/r^2}\le(j^2-2)^{-1}\n{A_jv}$, $\n{v_r/r}\le(j^2-2)^{-1/2}\n{A_jv}$, and for $|j|\ge10$, $|b|\le\frac43$
\[
 \n{Ev}\le\Bigl(\frac8{3\sqrt{98}}+\frac{16}{9\cdot98}\Bigr)\n{A_jv}<0.29\,\n{A_jv} .
\]
 The equation tested with $A_jv$ gives $\sup\n{A_j^{1/2}v}+\nu^{1/2}\n{A_jv}_{L^2_t}\le CK$, where the half of $A_j$ is moved to the part of $f$ in $L^1_tH^1$. The same identity bounds $|j|\,\n{v_r/r}$ and $j^2\n{v/r^2}$ by $C\n{A_jv}$. The sign of $b$ is the one for which $(\rho/R)^b$ is larger than $1$.
\end{proof}

The sum over $R$ with the factors $R^{-1/3}$, $R^{-2/3}$ of the two sizes of $\zeta^a$ is dominated by $R\simeq\rho$, since $a>\frac23$. So a mean with these sizes also has the bound in $L^2_t$. This is used as follows. If the mean is the response to two explicit fields, its mode $j$ acts only for $T'\le H'=1/(\nu'j^2)$, because $|j|\le C(\nu'T')^{-1/2}$ for the modes of the sources at the time $T'$, and the response to an earlier source has decayed. For a mean that is forced by $D$ this is not true. (1) For $P$, $F$, $w$, $U_a$, $V$, with sources on any rings, the action of $\zeta$ is counted without this condition. (2) For $D$ the condition cannot be dropped in the count: the rows that use $\sup_tD$ and the length $T'^{1/2}$ of the block have no bound. Let $T'\ge H'$. By \cref{lem:tcZ} the length of the block may be replaced by $H'$ in all of them, in the intermediate norms $L^2_tL^\infty$ by interpolation, and for the velocity of index $0$ by \eqref{tc:A}. All other quantities in the rows with $D$ do not depend on $T'$. So the cost of all times after $H'$ together is at most the value of the count at $T'=H'$, which is on the boundary of the polyhedron. For $|j|\le10$ we have $H'\ge c/\nu'$. The times $T'\ge1/\nu'$ are treated below. The parts of $F\cdot\nabla D_z$ that need the second norm are forces, so \cref{lem:tcZ} applies to them. 

\emph{The third size after the time $H'$.} It belongs to the force of two explicit toroidal parts, $P$ with $P$ or $P$ with $F$. Let $H_R=R^2/(\nu j^2)$. On the ring $R$ and the block $s$ of the sources this force costs at most $\Lambda M\jb j^\gamma\min(R^{-2/3},\lam s)$. The inner part $F$ has only $|n|=1$ \sref{XQ}{Section 7}. So one of the two factors is a local packet with an angular frequency at least $c|j|$, so the cost also contains $\e^{-cs/H_R}$. Hence all blocks $s$ together cost on the ring $R$ at most
\[
 K_R\le\Lambda M\jb j^\gamma\min\bigl(R^{-2/3},\lam H_R\bigr) .
\]
This is a statement on the sources. The response does not stop at the time $H_R$, but \cref{lem:tcZ} bounds all of it, in both norms and for all times. With $a=\frac43$
\[
 \sup_tG_\rho+\nu^{1/2}\frac{|j|}\rho\n{G_\rho}_{L^2_t}\le C\sum_R\min\Bigl(\frac\rho R,\frac R\rho\Bigr)^{4/3}K_R\le\Lambda M\jb j^\gamma\,\sup_{R\ge\rho}\Bigl(\frac\rho R\Bigr)^{2/3}\min\bigl(R^{-2/3},\lam H_R\bigr) .
\]
For $R\ge\rho$ the remaining factor $(\rho/R)^{2/3}$ makes the sum converge. For $R<\rho$ we have $(R/\rho)^{4/3}R^{-2/3}=(R/\rho)^{2/3}\rho^{-2/3}$ and $H_R<H_\rho$, so these rings give at most the term $R=\rho$. So for $T'\ge H'$ the products with $D$ cost at most the value of the count at $T'=H'$ with the size on the right side. Its largest exponents are $-\frac16$, $-\frac32$, $-\frac53$ for $\rho\ge r_\nu$, $\lam\le\rho\le r_\nu$ and $\rho\le\lam$. For $|j|\le10$ the next lemma is used.

\begin{lemma}[low modes]\label{lem:tcZp}
Let $|j|\le10$ and let $\zeta_j$, $R$, $K$, $G_\rho$ be as in \cref{lem:tcZ}. Then
\[
 \nu^{1/2}\rho^{-1}\n{G_\rho}_{L^2_t}\le C\Bigl(\log\frac2\rho\Bigr)^{1/2}\min\Bigl(1,\frac R\rho\Bigr)K .
\]
\end{lemma}
\begin{proof}
The equation tested with $-\Delta\zeta$ gives $\nu^{1/2}\n{\zeta}_{L^2_tH^2}\le CK$. For $g\in H^1$ in two dimensions $\n g_{L^2(r\le\rho)}\le C\rho(\log\frac2\rho)^{1/2}\n g_{H^1}$, and $g=\nabla\zeta$ gives the bound without the factor $R/\rho$. (As in \cref{lem:tcZ} the part of $f$ in $L^1_tH^1$ vanishes at $r=1$.) Let $\rho\ge8R$, and let $g$ be a vector field on the ring $\rho$ with $\n g_{L^2_tL^2}=1$. Then $\int\!\!\int g\cdot\nabla\zeta=\int\!\!\int f\phi$, where $-\phi_t-\nu\Delta\phi=-\mathrm{div}\,g$, $\phi=0$ at $r=1$ and at the end of the time interval. The energy identity gives $\n{\nabla\phi}_{L^2L^2}\le\nu^{-1}$. In $r\le\rho/2$ there is no source, so the interior estimate for the heat equation and the inequality above for $\phi$ give
\begin{gather*}
 \n\phi_{L^2_tL^\infty(r\le\rho/4)}\le C\rho^{-1}\n\phi_{L^2_tL^2(r\le\rho/2)}\le C\Bigl(\log\frac2\rho\Bigr)^{1/2}\nu^{-1},\\
 \n\phi_{L^\infty_tL^\infty(r\le\rho/4)}\le C\nu^{1/2}\rho^{-1}\Bigl(\log\frac2\rho\Bigr)^{1/2}\nu^{-1}.
\end{gather*}
If $f\in\nu^{1/2}L^2_tL^2$, then $|\int\!\!\int f\phi|\le\nu^{1/2}K\cdot CR\,\n\phi_{L^2_tL^\infty}$. If $f\in L^1_tH^1$, then $\n f_{L^2}\le CR\n{\nabla f}$ on the ring $R$, and $|\int\!\!\int f\phi|\le CR^2K\,\n\phi_{L^\infty_tL^\infty}$. Both are at most $C(\log\frac2\rho)^{1/2}\nu^{-1/2}RK$.
\end{proof}

\emph{Products with $\zeta$ for $t\ge\rho^2/\nu$.} Let $s_\rho=\rho^{-1/3}$ or $\rho^{-2/3}$, and let the forces of $\zeta$ on the rings $R$ cost $K_R\le Ms_R$. (In the first norm $s_\rho=1$, which is smaller.) Let $t\simeq T$, $\rho_1=(\nu T)^{1/2}\ge\rho$. By \cref{lem:tcZ,lem:tcZp}, and by $|\zeta_0(\rho)|\le C\sum_{\rho'\ge\rho}G_{\rho'}$, with $\n{G_{\rho'}}_{L^2(T,2T)}\le T^{1/2}\sup G_{\rho'}$ for $\rho'\ge\rho_1$,
\begin{equation}\label{tc:zlate}
 \n{G_\rho}_{L^2(T,2T)}\le\Lambda_\rho\,\nu^{-1/2}\rho\,s_\rho M,\qquad \n{\zeta_j}_{L^2((T,2T);L^\infty(\rho,2\rho))}\le\Lambda_\rho\,\nu^{-1/2}\rho_1s_{\rho_1}M,\qquad\Lambda_\rho=\Lambda\log\tfrac2\rho .
\end{equation}
For $j\ne0$ the second bound holds even with $\rho$ in place of $\rho_1$, and for $|j|\ge10$ both have an additional factor $|j|^{-1}$.

\emph{Explicit fields.} $E=v$ or $U$ is taken in $\sup_t$. It is smooth on the scale $\rho_1$ and has the sizes of the ring $\rho_1$. The costs are
\[
 \nu^{-1/2}\rho L|E_h|\,\rho^{-1/2}\n{G_\rho}_{L^2_t}\quad(E_h\cdot\nabla\zeta),\qquad \nu^{-1/2}\bigl(L|E_h|+\rho L^2|E_z|\bigr)\rho^{1/2}\n\zeta_{L^2_tL^\infty}\quad(\zeta\pa_zE).
\]
By \eqref{tc:zlate} they are at most $\Lambda_\rho(\rho/\rho_1)^{5/6}$ and $\Lambda_\rho(\rho/\rho_1)^{1/2}$ times the costs on the ring $\rho_1$ at the time $T_1'\simeq1/\nu_1'$, which are in the count. So the sum over $\rho\le\rho_1$ converges. (With $\sup_t|\zeta_0|\le Ms_\rho$ and $E$ in $L^2_t$ one would get $\rho^{1/2}\rho^{-2/3}$, which does not converge.)

\emph{The remainder $D$.} In the rows with the local part of $D$ the time occurs only in $\min(T'^{1/2},\nu'^{-1/2}p'^{-1})$, and the second number is a bound in $L^2_t$ for all times, by $\nu^{1/2}\n{kw}\le N$. For $\zeta$ we take the supremum. So the times $T'\ge1/\nu'$ together cost at most the value at $T'=1/\nu'$, for every $j$. The velocity $A$ of index $0$, $|n|=1$, $\rho L\le1$, needs one more step, because on the rings $\rho\le\lam$ its bound $(\rho L)^{-1/2}N$ in $L^2_t$ is not small enough. In $A\cdot\nabla\zeta$ we take $\sup|A|$ and \eqref{tc:zlate}, for all times. In $\zeta\pa_zA$, $j\ne0$, too. For $j=0$ let first $\rho_1\le1/L$. Then $\sup|A|$ and the second bound of \eqref{tc:zlate} give $\Lambda_\rho(\rho/\rho_1)^{1/2}$ times the cost on the ring $\rho_1$ at $T_1'\simeq1/\nu_1'$. For all times $t\ge(\nu L^2)^{-1}$ together put $\rho_*=1/L$ and $\zeta_0(\rho)=\zeta_0(\rho_*)+(\zeta_0(\rho)-\zeta_0(\rho_*))$. The first part is at most $Ms_{\rho_*}$ and is taken with $\n A_{L^2_t}\le C\nu^{-1/2}L^{-3/2}N$. The second part is at most $C\sum_{\rho\le\rho'\le\rho_*}G_{\rho'}$, which is at most $\Lambda_\rho\nu^{-1/2}\rho_*s_{\rho_*}M$ in $L^2_t$, and is taken with $\sup|A|\le CL^{-1/2}N$. Both are at most $\Lambda_\rho(\rho/\rho_*)^{1/2}$ times the cost on the ring $\rho_*$ at $T_*'\simeq1/\nu_*'$. The component of index $0$ of $D_z$, $n=0$, occurs only in $\zeta\pa_zD_z$. By the bound after \eqref{tc:Dcore} the block $t\simeq T$ costs at most $\nu^{-1/2}\rho L\,s_\rho M\,(\rho\rho_1)^{1/2}\nu^{-1/2}N\le\nu^{-1}L^{1/2}\rho^{5/6}MN$ for $\rho_1\le1/L$, and all times $t\ge(\nu L^2)^{-1}$ together cost the same with $\rho_1=1/L$. This is at most $\nu^{-1}MN$ for $\rho L\le1$, with a positive power of $\rho$. The same holds for the potential part of $D_h$ with $n=0$ or $|n|=2$, whose bound in $L^2_t$ also contains $\rho_1$, see the remark after \eqref{tc:Dcore}: the costs of $D_h\cdot\nabla\zeta$ and of the horizontal part of $\zeta\pa_zD$ on a block are at most $\nu^{-1}L\rho^{5/6}\rho_1^{1/2}MN$. Written out, the costs with $A$ are at most $\Lambda_\rho\nu^{-1}MN$ times $(\rho L)^{1/2}\rho^{1/3}$ for $A\cdot\nabla\zeta$ and $\zeta_j\pa_zA$, $j\ne0$, and times $(\rho L)^{1/2}\min(\rho_1,L^{-1})^{1/3}$ for $\zeta_0\pa_zA$. The allowed cost is $\nu^{-1}MN$.

\section{The products: counts of exponents}\label{sec:counts}

Every quadratic term of the equations is a sum over two sources (rings, modes, time blocks) and over the ring, the mode and the block of the output. The bound for one term of the sum is a product of powers of $\nu'$, $l'_i$, $p_i$, $T'$, $\rho/R$ and of minima and maxima of such products, and so an upper bound of its exponent on the polyhedron of all admissible parameters can be proved by linear programming. In this section we say what is computed, why it is enough to do this at $\si=0$, and what the result is.

\subsection{What is computed}\label{sec:what}
\emph{An example.} Let $P^\Omega_z$ be the axial component of a packet with $L=1$, $n\simeq p$, $1\le p\le\lam^{-1}$, at a unit distance from the axis, and let $D$ have $L=1$ and $n\simeq1$. The force $f_h=P^\Omega_z\,\pa_zD_h$ has the angular frequency $\simeq p$. By (P1) $|P_z^\Omega|_\infty\le p^{-3/2}\up d$ with $\up\le1+\min(p,T)$. By \cref{lem:co2} with $R=1$ we have $m_{n_D,1}\n{D_h}_{L^2_tL^2}\le C\nu^{-1/6}N$. The cost of a force is $\nu^{-1/2}\n f_{L^2_tY^\fl}$, and $Y$ contains the factor $p$ for the horizontal components. So the cost is at most
\[
 C\,\nu^{-1/2}\cdot p\cdot p^{-3/2}\min(p,T)\cdot\nu^{-1/6}\cdot\frac{m_{p,1}}{m_{1,1}}\;dN\simeq\lam^{-2}\cdot p^{-1/2}\min(p,T)\,p^{-\gamma}\;dN .
\]
The allowed cost is $\lam^{-2}N$. With $\xi=\log p$ and $t=\log T$ to the base $\lam^{-1}$ we have to show that the concave function
\[
 E_\si(\xi,t)=-\tfrac12\xi+\min(\xi,t)-\gamma\xi
\]
is at most $0$ on the polyhedron $0\le\xi\le1$, $0\le t\le1$. At $\si=0$, $\gamma=1$, it is at most $-\frac12\xi\le0$. Without the angular weight the value would be $+\frac12$ at $\xi=t=1$. A \emph{row} of the count is a function of this kind: one component of one product in one regime. The rows differ in the components of the two factors, in the regimes ($T'\le1$ or $T'\ge1$, $l'\le1$ or $l'\ge1$, $p'\le\lam'^{-1}$ or $p'\ge\lam'^{-1}$, which of the three frequencies is the largest one), in the position of the rings, and in the estimate that is used (as a force, or with the corrector in time, \cref{sec:choice}).

\emph{The computation.} For each row the program forms the polyhedron $Q$ of the admissible logarithms from the list of its inequalities, with integer coefficients, and the function $E_0$ from the sizes of the two factors. The sizes are those of (P1)--(P4) and \cref{thm:packetring,lem:w} for the first-order field, of Statements \ref{st:coA}, \ref{st:coB} and \cref{lem:co2,lem:co3,lem:co4,lem:tc1} for $U_a$ and $V$, of \cref{lem:tc1,lem:tc2} and the norm for $D$, and of \cref{cor:cdlow,prop:cd1} and \eqref{cd:zeta} for the coefficients and the mean. $E_0$ is built from affine functions by sums, minima and maxima. So its maximum on $Q$ is the largest one of finitely many maxima of concave piecewise linear functions, and each of these is a linear program. The vertices and the extreme rays of $Q$ are computed in exact integer arithmetic, by the double description method. So it is decided exactly whether $Q$ is empty, and then the maximum is $-\infty$. For every minimum $\min_if_i$ of linear forms that occurs in the row the program then finds rational numbers $\mu_i\ge0$ with $\sum\mu_i=1$ such that
\[
 \sum_i\mu_if_i\le v\ \text{ at all vertices of }Q,\qquad\sum_i\mu_if_i\le0\ \text{ on all extreme rays of }Q .
\]
This proves $\min_if_i\le v$ on $Q$, and we call $\mu$ a certificate. The number $v$ is $0$ except in the rows of \cref{sec:notintable} (iv), (v). The proof of \cref{thm:main} needs only such upper bounds. A certificate with $v=0$ does not say that the value $0$ is attained: the maximum can be smaller. The programs also compute the maxima in floating point arithmetic. We report these numbers separately, and the proof does not use them.

\emph{From the formulas to integers.} The coefficients of the forms $f_i$ and of the inequalities of $Q$ are sums and products of the rational constants in the programs. The programs form them as floating point numbers, and the exact part begins when they are replaced by fractions. A coefficient $x$ of a form is replaced by $k/M$, $M=2^7\cdot3^4\cdot5^3\cdot7$, with the integer $k$ next to $Mx$, and the program stops if $|Mx-k|\ge10^{-4}$. The coefficients of the inequalities pass the same test. To see that these are the right fractions, we recorded them in all $2723$ different runs, with $194\,876\,431$ minima. In lowest terms the denominators are at most $50$ in the forms at $\si=0$ ($300$ at $\si=1$) and at most $24$ in the inequalities, and no number differs from its fraction by more than $10^{-12}$. (Some programs round the coefficients to $12$ digits, otherwise the distance is below $10^{-15}$.) If the rounding errors in a coefficient are at most $10^{-11}$, the true value can be a different fraction only if its denominator is larger than $10^9$. This does not occur, because the denominators of the constants in the programs at $\si=0$ divide $600$ and the coefficients are formed with few multiplications. (The factor $25$ of $600$ comes from the logarithm in (P1), which the programs replace by a power with the exponent $\frac1{50}$.) From this point on the generators of $Q$ and the inequalities for $\mu$ are computed with integers, and rounding errors have no influence. An integer is stored as a floating point number only if its absolute value is less than $2^{52}$, where this is exact. The programs check it, and use integers of arbitrary size otherwise. Floating point arithmetic is used once more, to guess $\mu$. The certificate concerns the function in the program. That this function is the one of the text is a different question, see \cref{sec:verification}.

The conditions that define $Q$ are satisfied by the real parameters only up to constants and powers of $\log\frac1\nu$. By \cref{lem:buffer} this changes the cost only by a power of $\Lambda$.

\subsection{Why \texorpdfstring{$\si=0$}{sigma=0} is enough}\label{sec:tc6a}
We need the maxima only at $\si=0$:
\begin{quote}\emph{if all exponents at $\si=0$ are at most $0$, and negative for $\rho\to0$, then the sum of all terms is at most $\Lambda$ times the allowed cost.}\end{quote}
This follows from the next two lemmas. (\cref{lem:sum} (ii) needs in addition a finite value at $\si=1$ for the same row. The argument given here does not.)

\begin{lemma}[weights]\label{lem:tcW}
For a mode $(n,l)$ let $\mathsf N=\max(1,|n|)$, $\mathsf L=\max(1,|l|)$, $\mathsf Q=\max(\mathsf N,\mathsf L)$ and $A=\mathsf N^{1/30}\mathsf Q^{1/30}\mathsf L^{1/60}$. Let $m_\si$ be the weight \eqref{m} for $0\le\si\le1$.

(a) $m_\si\simeq A^\si m_0$ and $m_\si\le C\mathsf Q^{-9/20}$.

(b) If $k_o=k_d+k_e$ and $|k_e|\le B$, $B\ge1$, then $A(k_o)/A(k_d)$ and its inverse are at most $CB^{1/12}$.

(c) If $k_o=(n+j,l)$, $k_d=(n,l)$, and $\mathsf N_{\normalfont lo}$ is the smallest one of $\mathsf N(n)$, $\mathsf N(j)$, $\mathsf N(n+j)$, then $\jb j^{-1/15}A(k_o)/A(k_d)\le C\mathsf N_{\normalfont lo}^{-1/15}$.
\end{lemma}
\begin{proof}
(a) With $1+|n|/|l|\simeq\mathsf Q/\mathsf L$ the weight is $\mathsf N^{-\gamma_1}\mathsf Q^{-\gamma_2}\mathsf L^{\gamma_2-\delta}$, also for $l=0$, and $\gamma_i=\frac12-\frac\si{30}$, $\gamma_2-\delta=\frac\si{60}$. If $\mathsf Q=\mathsf N$, it is at most $\mathsf N^{-1+\si/12}$, and if $\mathsf Q=\mathsf L$, at most $\mathsf L^{-\delta}$. (b) $\mathsf N$, $\mathsf Q$ and $\mathsf L$ change at most by the factor $2B$, and $\frac1{30}+\frac1{30}+\frac1{60}=\frac1{12}$. (c) $\mathsf L$ does not change, and the quotients of $\mathsf N$ and $\mathsf Q$ are at most $\max(1,\mathsf N(k_o)/\mathsf N(k_d))$. If $\mathsf N(j)$ or $\mathsf N(n)$ is the smallest one, this gives $C\jb j^{-1/15}$ and $C\mathsf N(n)^{-1/15}$. If $\mathsf N(k_o)$ is the smallest one, then $\mathsf N(n)\simeq\jb j$, the quotient is at most $C$, and $\jb j^{-1/15}\le C\mathsf N(k_o)^{-1/15}$.
\end{proof}

\begin{lemma}[very short times]\label{lem:tcS}
Let $T'\le1$. The product of two explicit fields, of an explicit field with $D$, and of an explicit field with $\zeta$ or with a coefficient, taken as a force on the ring $\rho$ and on the block $(T',2T')$, costs at most $(\nu\rho)^{-C}T'^{1/2}$, with an absolute $C$, for all frequencies of $D$ and $\zeta$ and all $\si\in[0,1]$. For a coefficient the last factor may be another positive power of $T'$.
\end{lemma}
\begin{proof}
Only the supremum in time of the fields is used, and the length of the block gives $T'^{1/2}$. The frequencies of the explicit fields are at most $C\nu^{-8}$. So these fields, their tangential derivatives and, in $L^2(dr)$, their first radial derivatives are at most $(\nu\rho)^{-C}$. By \cref{lem:tcW} (b) the weight of the output is at most $\nu^{-C}$ times the one of $D$. In $N'$ we have $\sup_t(p'^2\n{D_h}+l'p'\n{D_z}+\n{\Phi''_D})\le CN'$, up to the factor $l'^{-1/2}$ of \cref{lem:tc1}. The norm of the force contains the factors $p'$ and $l'$ for the horizontal and the axial component, and there is at most one more derivative. So for the tangential derivatives the frequency of $D$ cancels. The same is true for the radial derivative of the potential part. For the one of the toroidal scalar we use \cref{lem:tc2}, whose right side is at most $2T'^{1/2}N'$, since $l'\le p'$. For $\zeta_j$ the output has $n\simeq j$ for large $j$, and $\n{\zeta_j}\le C\rho\jb j^{-1}\n{\nabla\zeta_j}$. The coefficients vanish like a positive power of $t$, by \cref{cor:cdlow}.
\end{proof}

\emph{The sums over the frequencies.} Let a product contain an explicit field. In each direction the smallest one of the three frequencies is at most $C\nu^{-8}$. By (b) its cost is at most $\nu^{-C\si}$ times the one at $\si=0$. This also holds for an explicit field with a coefficient or with the mean: their sizes contain $\jb j^{-\si/15}$ in addition to the size at $\si=0$, which compensates the frequency $j$. So there are $O(\log^2\frac1\nu)$ dyadic values of the low frequencies, and the sum over the high ones is bounded by the Cauchy--Schwarz inequality, as in \cref{lem:sum}. In the products of $D$ with $\zeta$ in the second norm of $\zeta$ (see below) no field has bounded frequencies. There (c) gives the factor $C\mathsf N_{\rm lo}^{-\si/15}$, and the sum over the low frequencies converges. The other products of $D$ with the mean and with the coefficients, and $D$ with $D$, are treated in \cref{app:weight} for fixed $\si>0$.

\emph{The sums over the time blocks.} There are $O(\log\frac1\nu)$ blocks with $1\le T'\le1/\nu'$. For $T'\le1$ a term is at most the allowed cost by the count, and at most $(\nu\rho)^{-C}T'^{1/2}$ by \cref{lem:tcS}. So the sum over $T'\le1$ is at most $C\log\frac1{\nu\rho}$ times the allowed cost. (If a row uses a corrector $Z$, as $P$ with $D$ does, \cref{lem:tcS} bounds the force without the corrector, and not the same quantity as the count. Then let the corrector begin at the time $T'=(\nu\rho)^{C'}$. Before this time the force alone is estimated by \cref{lem:tcS}. The cutoff $\psi$ in time adds the impulsive source $\psi'Z$, which costs at most $\sup_t$ of $Z$, and this is a part of $N^\fl(Z)$. Where the count takes the smaller one of the costs of $f_0$ as a force and with a corrector, the corrector begins at the last time at which the force is allowed, in the same way, see \cref{sec:choice}.) In the same way the sum over the blocks of the source in $U_a$ converges. For $D$ with $\zeta$ all rows use $\sup_tD$ and the length of the block and contain at least the factor $T'^{1/4}$. So for fixed modes the sum over the blocks $T'\le1$ is bounded by its last term.

\emph{The sums over the rings.} There are $O(\log\frac1\nu)$ rings $\rho\ge\lam$. For $\rho\le\lam$ the costs contain the factor $(\rho/\lam)^{1/8}$ by (C1) of \cref{prop:counts}, which compensates the powers of $\log\frac1\rho$. The factor $\nu^{-C\si}$ from \cref{lem:tcW} does not depend on $\rho$.

\subsection{The allowed costs and the result}\label{sec:tc6}
In $N^\fl$, for the whole pipe and so for each ring: $\lam^{-2}$ for $P$ with $D$, $\lam^{-3}$ for $P$ with $U$, $\lam^{-4}$ for $U$ with $D$, $\lam^{-5}$ for $U$ with $U$ and $\lam^{-3}$ for $D$ with $D$. The same numbers hold for the mean in the norm $M$, where the axial component, which has no weight, may cost $\rho^{-1/2}$ more on a ring. For $\zeta$ there are two norms: the norm of \pP{Lemma 23.8} and the larger size $\jb j^{\gamma-1/2}\rho^{-2/3}$, $\jb j^{\gamma}\rho^{-1/3}$ of $\zeta^a$ on a ring (\cref{sec:cd6}). $M$ is defined with the sum space: $\zeta^r=\zeta_1+\zeta_2$, $\zeta_1$ in the first norm and $\zeta_2$ with these sizes. This is allowed because the count contains the action of a $\zeta$ with these sizes on all fields. The second norm is needed for the means in \cref{tab:two}. The explicit part $\zeta^a$ needs the third size in \eqref{cd:zeta}, for the axial mean of two toroidal parts ($P$ with $P$, $P$ with $F$): without it the count gives $\frac13$, at $\rho=\nu^{1/6}$, $t=\nu^{-4/9}$, $|j|=\nu^{-1/9}$, and with it the bound is $0$. The bound is kept by the responses on other rings, and it increases in $t$. The action of a $\zeta$ with the third size on all fields is in the count, too, also without the condition on the time that is discussed after \cref{lem:tcZ}.

The upper bound in \cref{thm:main} depends on the following statement about finitely many explicit piecewise linear functions. We separate the statement, which the proof uses, from the report on the computation in \cref{sec:report}.

\begin{statement}[the inequalities that are checked by computer]\label{prop:counts}
Let $K$ be the closed polyhedral cone of the admissible logarithms of a case, and let $f$ be the logarithm of (cost)/(allowed cost) of a row at $\si=0$, in the sense of \cref{sec:what}.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item \emph{The products and the means.} $f\le0$ on $K$ for every row and every case of the groups in \cref{tab:one}, in the three regions $\rho\ge\nu^{1/4}$, $\lam\le\rho\le\nu^{1/4}$, $\rho\le\lam$. The groups contain the sizes of $U_a$ and the costs of $V$ in Statements \ref{st:coA} and \ref{st:coB}. The axial means in \cref{tab:two} are taken in the second norm of $\zeta$, including the last line of the table. The exceptions are the sizes in \textup{(iv)} of \cref{sec:notintable}, with the values given there. For $\rho\le\lam$ the rows of all products and means, that is all rows except the sizes of $U_a$ and the costs of $V$ themselves, satisfy the stronger bound $f\le-\frac18\log\lam'$. The rows that contain $U_a$ or $V$ on the ring of its source satisfy it also with the additional factors of \textup{(iv)}.
\item \emph{The boundary $\rho=\lam$.} The same holds for the cases that are contained in the face $\{\rho=\lam\}$ of the cones, where $\log\frac1{\lam'}=0$ (\cref{sec:late}).
\item \emph{After the life time.} For the groups with one or two fields $U_a$, on the ring of their source or as streaks from another ring, let $d_i$ be the time \eqref{co:end} of the field $i$ and $g_i=\log(t/d_i)$. Let $K'\supset K$ be the cone in which the conditions on the end of these fields are replaced by $t\le\rho^2/\nu$ and nothing else is changed. Then $f\le8\max(0,g_1,g_2)$ on $K'$, and for $\rho\le\lam$ with the additional term $-\frac18\log\lam'$ on the right-hand side.
\item \emph{A unit distance from the axis.} The rows of \cref{sec:unit} are at most the values of the table there, at $\si=0$ and at $\si=1$.
\item \emph{The angular weight.} The rows of Appendix~\ref{app:weight} are at most $0$.
\end{enumerate}
\end{statement}

\begin{table}[htb]\footnotesize
\caption{The exponent of (cost)/(allowed cost) in each group at $\si=0$: the largest value that was found in floating point arithmetic, and the upper bound that is proved with certificates. The bound $0$ alone does not say that the allowed cost is attained. For $\rho\le\lam$ the value $0$ comes from the sizes of $U_a$, and the products have at most $-\frac18$. The third column is the number of output files of the group. The names are those of the programs in the ancillary folder.}\label{tab:one}
\begin{tabular}{@{}llrrr@{}}\toprule
products & program & files & numerical & proved\\\midrule
The field $U_a$ and the cost of $V$ & \texttt{ua.py} & $2$ & $0$ & $0$\\
$P$ with $U_a$, $V$, one ring & \texttt{feedback.py} & $10$ & $0$ & $0$\\
$U_a$, $V$, $D$ with $U_a$, $V$, one ring & \texttt{pairs.py} & $20$ & $0$ & $0$\\
$P$, $D$, $U_a$ with $U_a$, $V$ from another ring & \texttt{rings2.py} & $25$ & $0$ & $0$\\
$U_a$, $V$ with $U_a$, $V$, three rings & \texttt{rings3.py} & $45$ & $0$ & $0$\\
$w$ with $w$, $P$, $D$, $U_a$, $V$, one ring & \texttt{unif.py} & $7$ & $0$ & $0$\\
The source of $U$ with $F$ & \texttt{ua.py} & $5$ & $0$ & $0$\\
$F$ with $D$, $U_a$, $V$, any rings & \texttt{axisv.py} & $21$ & $0$ & $0$\\
Mean: $P$ with $P$, $D$, $U_a$, $V$, one ring & \texttt{meanring.py} & $25$ & $0$ & $0$\\
Mean: $U_a$, $V$, $D$, $w$ with each other, one ring & \texttt{meanpair.py} & $95$ & $0$ & $0$\\
Mean: $P$ with $F$ & \texttt{meantail.py} & $1$ & $0$ & $0$\\
Mean: $P$, $F$, $D$, $w$, $U_a$, $V$ with a field from another ring & \texttt{meanx.py} & $205$ & $0$ & $0$\\
Action of $\zeta$ on all fields & \texttt{zeta.py} & $256$ & $0$ & $0$\\
Coefficients with $P$, $F$, $U_a$, $V$, $w$ & \texttt{coefua.py} & $20$ & $0$ & $0$\\
$w$ with $U_a$, $V$ from another ring & \texttt{wrings.py} & $9$ & $0$ & $0$\\
All of these for $T'\le1$, \cref{lem:tc2} & \texttt{short.py} & $180$ & $0$ & $0$\\
The rings $\lam\le\rho\le\nu^{1/4}$ & \texttt{inner.py} & $786$ & $0$ & $0$\\
The rings $\rho\le\lam$ & \texttt{inner.py} & $240$ & $0$ & $0$\\
The same with the weight $(\lam/R)^{1/4}$ for sources on $R\le\lam$ & \texttt{inner.py} & $408$ & $0$ & $0$\\
\cref{lem:tc1} for $D$ & \texttt{unif.py} & $61$ & $0$ & $0$\\
\bottomrule\end{tabular}

\end{table}

\begin{table}[htb]\footnotesize
\caption{The axial means that are taken in the second norm of $\zeta$, at $\si=0$, and their largest exponent in the first norm. In the second norm all of them are proved to be at most $0$. In the last line the first norm has the right sign, but it leaves no room for the two additional factors $\lam'^{1/8}$ of \cref{sec:notintable} (iv).}\label{tab:two}
\begin{tabular}{@{}lll@{}}\toprule
the mean of & rings & largest exponent in the first norm\\\midrule
$F$ or $P$ with $D$ & $\rho\ge r_\nu$ & $\frac{1}{4}$\\
$F$ with $D$ & $\rho\le\lam$ & $\frac{1}{2}$\\
$w$ with $D$ & $\rho\ge r_\nu$, $\lam\le\rho\le r_\nu$ & $1$\\
$w$ with $V$ from another ring & $\rho\ge r_\nu$ & $1$\\
$F$, $P$ or $w$ with $\mathsf V_y$ & $\rho\ge r_\nu$, $\lam\le\rho\le r_\nu$ & $\frac{1}{2}$\\
$\mathsf V_y$ from another ring with $\mathsf V_y$ from another ring & $\rho\ge r_\nu$, $\lam\le\rho\le r_\nu$ & $\frac{1}{2}$\\
$w$ with $w$ & $\lam\le\rho\le r_\nu$ & $\frac{3}{2}$\\
$F$ with $\mathsf V_y$ & $\rho\le\lam$ & $-\frac{1}{8}$\\
\bottomrule\end{tabular}

\end{table}

\subsection{The computation of \texorpdfstring{(C1)--(C5)}{(C1)-(C5)}}\label{sec:report}
\emph{The first program} was run $\numAllRuns$ times, with $\numAllRows$ rows in the output. The runs differ in the pair of fields, the region, the positions of the rings of the sources and the ranges of the frequencies. They contain $\numAllMinima$ minima of linear forms. Of these $\numAllFace$ belong to cases that are contained in the face $\{\rho=\lam\}$, and they give (C2). For each minimum a certificate was found: for $\numAllOne$ of them a single linear form of the minimum is already at most $v$ on the whole cone, for $\numAllTwo$ a combination of two forms is enough, and for $\numAllMore$ three or more are needed. In $\numAllAlt$ cases the row offers two estimates, and one of them is certified on the whole cone. There is no minimum without a certificate. Of these runs, $\numMargRuns$ with $\numMargMinima$ minima are the repetitions for $\rho\le\lam$ with the additional factor $\lam'^{1/8}$ and the factors of \cref{sec:notintable} (iv).

For (C3) $351$ groups were computed in the same way, $206$ with $U_a$ only on the ring of its source and $145$ with a streak from another ring. They are $\numLateRuns$ of the runs above, with $\numLateMinima$ minima. For (C4) the runs at $\si=0$ and at $\si=1$ are $\numUnitRuns$ of the runs above.

\emph{The second program} (\cref{sec:verification}) was run $\numSecRuns$ times, for $\zeta$ and for the coefficients with all explicit fields. It has $\numSecLp$ linear programs, also each with a certificate, either for the value or for the fact that the case is empty. For $\rho\le\lam$ the proved bounds are at most $-\frac5{12}$, and the bounds for $U_a$ and $V$ on the ring of the source leave room for the additional factors of (C1). For $44$ of the items of \cref{sec:verification} it is the only complete count.

\emph{(C5)} has $7920$ cases, and a third program finds a certificate for each of their linear programs.

The list of all runs with their parameters, and the proved bound of each row, are in the files \texttt{runs.csv} and \texttt{rows1.csv}, \texttt{rows2.csv}, \texttt{rows3.csv} of the ancillary folder, with the programs.

\subsection{What is not in the table}\label{sec:notintable}

\emph{(i) Two inner potentials.} $F_1\cdot\nabla F_2+F_2\cdot\nabla F_1=\nabla(F_1\cdot F_2)$ for the potential parts, and the source $F\times(\curl P)$ stays in the tables of $U_a$, $V$ \sref{XQ}{Section 7}. The same identity is exact in the mean.

\emph{(ii) The region $r\ge\frac1{16}$.} There the counts of \cref{sec:unit} hold. A source on a ring $R\le\frac18$ has there $U_a=CH_1$, $|C|\le\Lambda R$, and $V$ with $N^\fl\le\Lambda\lam^{-1}R^{5/6}$. For $n=0$ the numbers are $|C|\le\Lambda$ and $\Lambda\lam^{-1}R^{1/6}$. Both are contained in the sizes that are used there. A source on the rings $R\ge\frac1{16}$ acts on the inner rings through $A(t)H_0$ and its streak, as in \cref{sec:co6}.

\emph{(iii) $D$ with $D$.} This is \cref{lem:an2} (iii). The norms and the lemma are on the whole pipe, including the axis.

\emph{(iv) Two excesses for sources on the rings $\rho\le\lam$.} Here $\lam'\ge1$ and $T'\le1$. The sizes of $\Omega_a$, $\pa_r\Omega_a$ and of the part of $U_{a,z}$ that comes from $\Omega_a$ exceed the table of $U_a$ by at most $\lam'^{1/2}$. These three rows are not in \cref{tab:one}. If the source is a product $F\cdot\nabla P$ with the inner part $F$ of a packet of a larger ring, the sizes of $U_a$ and the costs of $V$ exceed the tables by at most $\lam'^{1/8}$. This is the factor $\lam'^{-1/8}$ that the cost of $V_y$ in \cref{st:coB} contains, and for $\lam'\ge1$ it makes the table smaller. For $\rho\ge\lam$ they do not exceed them. On the ring of the source this is harmless: all rows for $\rho\le\lam$ that contain one or two of the fields $U_a$, $V$ on this ring were computed a second time, with the additional factor $\lam'^{5/8}$ for each field $U_a$, $\lam'^{1/8}$ for each field $V$, and once more $\lam'^{1/8}$ for the sum over the rings, and they are still at most $0$. Here the axial mean of $F$ with $\mathsf V_y$ is taken in the second norm of $\zeta$, because its largest exponent in the first norm is $-\frac18$, which is not enough for two factors. All other rows for $\rho\le\lam$ were computed with the last factor alone. On other rings each field with a source on $R\le\lam$ was counted with the additional factor $(\lam/R)^{1/4}$. All maxima are still at most $0$. So one half of this factor absorbs the excess, and the other half makes the sum over the rings $R\le\lam$ converge.

\emph{(v) The fields of index $0$ with $l'\le1$.} For $|n|=1$ and $l'\le1$ the supremum in time of the velocity of $D$, and of $V$ from another ring, is taken with the factor $l'^{-1/2}$ of \cref{lem:tc1}. This is the reason for several entries of \cref{tab:two}. For $F$ with $D$ the field $D$ is divided into a velocity that is constant across the ring, with this factor, and a remainder without it, see \cref{sec:tc3}. The field $w=v-P$ exists only for $l'\ge\nu'$ (\cref{lem:w}), and this condition is part of the cone. For $l'<\nu'$ there is no packet, and $v$ itself has the sizes of the table of $P$ up to the time $1/\nu'$. This case is contained in the rows of $P$, which have no lower bound for $l'$.

\emph{(vi) $V$ outside the ring of its source.} For $n=0$ the potential decays only like $(R/\rho)^{1/2}$, and not like $(R/\rho)^{7/6}$ (\cref{lem:co3}). So all counts with $V$ from a smaller ring use the exponent $\frac12$ for all $n$. For three products, $\mathsf V_y$ with $U_a$, with $D$ and with $\mathsf V_y$ from a third ring, this fails by $\lam^{-1/64}$, at $n=\lam^{-15/32}$. There the exponent $\frac76$ is used for $n\gg1$ and $\frac12$ for bounded $n$. The factor is $(R/\rho)^{7/6}+(TL\rho^2)^{-1/2}$, as in \cref{lem:co3}.

\emph{The ring at the wall.} On the rings the rows with the layer of $P$ at the wall were left out of the means (not of the forces). For $\rho\simeq1$ the means of $P$ with $D$, $U_a$, $V$, with sources on the same ring and on other rings, are counted with these rows, and they are at most $0$. The layer with a second packet is counted in \cref{sec:unit}, in the mean and in the forces. In the mean its largest value is $-\frac1{12}$ in floating point arithmetic; this uses the localization of the flux in \sref{D}{Section 2}, and without it the value is $0$. For $v-P$ we have (P5), so its product with $P$ is bounded as the one of $D$; a separate count with the sizes of $v-P$ gives $-\frac12$, also in floating point arithmetic.

\emph{(vii) How the maxima with $\mathsf V_y$ are computed.} The size of a part of $V$ is a minimum of up to seven products of powers, and the decay factor is the larger one of two powers. The polyhedron is divided into the cells on which one fixed term is the smallest one and one fixed power is the larger one. The cells cover the polyhedron, and on each cell the field is a single product of powers. So this is the same maximum, computed faster. This division is used in the runs that have the setting \texttt{CELL=1} in the list. The other runs use the minima and the maximum themselves. In the products of $P$ with $\mathsf V_y$ two rows are closed by the smaller one of two estimates: with the corrector of the packets, or with its source $f_0$ used as a force. If the second one alone is at most $0$ on a whole cell, its bound is recorded, which is an upper bound of the row.

\emph{(viii) Two fields with sources on other rings.} On the ring $\rho$ such a field depends on its source ring $R$ only through one number $u$, the size of $N'$ for $V$ and of $|\Phi_a|$ for $U_a$, and for $U_a$ also through the size $s$ of its streak. In each case of the tables the set of all $(n,l',T',\rho,u,s)$ for which there is an $R$ with $u$, $s$ at most the sizes of the case is a polyhedron in the logarithms. It is computed by eliminating $R$ in integer arithmetic. All costs increase with $u$ and $s$, so the maximum over the product of two such polyhedra is the largest cost over all $R_1$, $R_2$. There is no condition on the position of the two source rings. The size of the streak is the one of \cref{lem:co4}, without any gain from its phase, and it is counted up to the times given after \cref{lem:co5}, also after the end of the source. The products of fluctuations and the means are computed in this way, with the factor of (iv) for sources on $R\le\lam$. The one simplification is that in \cref{lem:tc1} the factor for $V$ is always taken as $l'^{-1/2}$. The factor of the lemma is the smaller one of this and $(R/\rho)^{1/2}$, so the result can only become larger.

\subsection{The counts at a unit distance from the axis}\label{sec:unit}
For $r\ge\frac1{16}$ the products of \cref{sec:second,sec:closing} are of the same kind, with two or three frequencies and without the radii. The rows with $v-P$ and with the layer of the packets at the wall occur only here. We have computed them at $\si=0$ and at $\si=1$, and \cref{lem:sum} applies:
\begin{center}\footnotesize
\begin{tabular}{@{}lrcc@{}}\toprule
 products & minima & bound, $\si=0$ & bound, $\si=1$\\\midrule
 the second-order field, \cref{sec:tb5} & $\numUnitZeroSecond$ & $0$ & $\frac1{15}$\\
 the feedback, \cref{prop:tb7} & $\numUnitZeroFeedback$ & $0$ & $\frac2{75}$\\
 the other rows of \cref{prop:tb8} and the means & $\numUnitZeroClosing$ & $0$ & $\frac1{15}$\\
 coefficients with an arbitrary index $j$, \cref{lem:tb2} & $\numUnitZeroCoeff$ & $0$ & $0$\\
 the estimates of \cref{app:weight} & $7\,920$ & $0$ & $0$\\\bottomrule
\end{tabular}
\end{center}
At $\si=0$ the values are computed with $\kp_0=\kp_T=0$, at $\si=1$ with $\frac1{100}$. At $\si=1$ the value $\frac1{15}=1-\gamma$ was found for $T\simeq\lam^{-1}$, axial frequencies $\simeq1$, and two of the three angular frequencies $\simeq\lam^{-1}$. Without the angular weight this configuration exceeds the target by a full factor $\lam^{-1}$ \sref{D}{Section 8}. So the gain comes from the weight, and the loss is the missing part $\si/15$ of an angular derivative.

\section{The closed system and the end of the proof}\label{sec:closing}

\subsection{The fields}\label{sec:tc2}
Recall $E_0=|\eps|$, $x=E_0\lam^{-2}$, $\mu=E_0^2\lam^{-1}=E_0\lam\,x$, $r_\nu=\nu^{1/4}$. All explicit fields are constructed from $\mathsf S\hh$, see \cref{sec:cut}.

\emph{First order.} Let $v$ be the flat evolution of $\mathsf S\hh$. By \cref{thm:packetring} $v=P+w$. On the ring $\rho$ the field $P$ is the sum of a local packet with the sizes of \cref{prop:packet} in the variables of the ring and of the inner part $F$ of the packets of larger rings. $F$ has $|n|=1$ (for $n=0$ it is contained in the rows for $|n|=1$), its horizontal velocity is constant across the ring up to the factor $1+O(l'^2)$, and it generates a streak. The remainder $w$ is not small near the axis, $N^\fl(w)\le\Lambda\lam R^{-5/6}|l|^{-1/3}$ on the ring $R\ge r_\nu$. Its sizes are in \cref{lem:w}. So $w$ belongs to the first order. Let $d=d(n,l)$ be the $H^2$ norm of the mode of $\hh$, $\sum d^2\le C$. By \eqref{hardy} the constant $\delta_R$ of a mode on the ring $R$ is at most $C\,d\log\frac2R$, and the logarithm occurs only for $|n|\le1$.

\emph{Second order.} Let $U$ solve the flat problem with the force $-\pn(v\cdot\nabla v)$ and zero data. On the rings $r\le\frac18$ we write $U=U_a+V$ as in Statements \ref{st:coA} and \ref{st:coB}. For the rings $r\ge\frac1{16}$ the splitting is that of \cref{prop:tb6}.

\emph{The mean.} $d=d^a+d^r$, $\eta=\Theta^a+\eta^r$, $\zeta=\zeta^a+\zeta^r$ as in \cref{sec:mean}: $d^a$, $\Theta^a$, $\zeta^a$ are the responses to the products of two first-order fields (and, for $\zeta^a$, of a first-order field with $\mathsf V_y$), and $d^r$, $\eta^r$, $\zeta^r$ are bounded in the norms of \pP{Section 23} (and, for $\zeta^r$, in the second norm of \cref{sec:tc6}). Let $M$ be the norm of $(d^r,\zeta^r)$, $M_+=M+\mu$, and $e$ the size of the coordinates.

\emph{The remainder.} In the moving coordinates let
\begin{equation}\label{Ddef}
 D=\pn(\text{velocity})-\eps v-\eps^2U^{\#},\qquad U^\#=U_a+V,\qquad N=N^\fl(D),
\end{equation}
where from now on $U_a$ contains the corrector at the wall of \cref{lem:tc4}. At a unit distance from the axis one may count $\eps w$ as a part of $D$, and then $N=O(E_0\lam)$. Here it is not a part of $D$, and $N$ is smaller: we shall prove $N\le\Lambda(x\mu+\lam^{1/4}\mu+|\eps|\nu^{18/5})$.

\subsection{The feedback of a packet on the remainder}\label{sec:tb6}

\begin{proposition}\label{prop:tb7}
The flat response to $\pn(D\cdot\nabla P+P\cdot\nabla D)$ has the norm $N^\fl$ at most $\Lambda\lam^{-2}N^\fl(D)$. The mean with the force $\av(D\cdot\nabla P+P\cdot\nabla D)$ satisfies \sref{F}{Theorem 2} in the norms with the weight $\jb n^{-\gamma}$ and the right side $\Lambda\lam^{-2}N^\fl(D)$.
\end{proposition}
\begin{proof}
The terms, the corrector $Z=2it\,\xi\,\pa_zP^\Omega$ and the lists are those of \sref{D}{Proposition 3} and \sref{E}{Section 4}, where the norm has no angular weight and the data have one more angular derivative. There are four changes. \emph{First}, $\up d$ is used as it is. \emph{Second}, the radial derivative of $\Omega_D$ enters through \eqref{dr}. In $P_r\pa_rD$ the part $g_1$ has the factor $|\Phi|_\infty\la p_\al^{-1/2}P_\al^{-1}d$, and $T^{3/2}l'/p'$ is smaller than in \sref{D}{} exactly where the output weight is larger. \emph{Third}, $\xi$ vanishes at $t=0$, and the packet with $T_\al\ge1$ has on $(0,2)$ the bounds of (P1)--(P4) with $T=1$, because $lt\le2p$ there. So $(0,2\min(1,T_\al))$ is one block, and no sum over small $T$ occurs. \emph{Fourth}, the costs of \cref{lem:tb3} and the last term of \eqref{tb:list} are added.

The bound \eqref{dr} for the response follows from \sref{G}{Proposition (i)} for the part from its own potential and for forces. The only other source is $f_0=2it\Phi_D\pa_zP^\Omega$. As a toroidal source it costs $\nu^{-1/2}(l/p)T^{1/2}\n{\kp^2\chi}_{L^2_tL^2}$, with a power to spare as in \sref{D}{}. The sums are in \cref{sec:unit}.
\end{proof}

\subsection{The products with the coefficients at a unit distance}\label{sec:tb7}
In this subsection $r\ge\frac1{16}$, and we use the decomposition $\pn(\cdot)=\eps P+\eps^2U_a+\tilde D$, $\tilde D=D+\eps w+\eps^2V$, $N=N^\fl(\tilde D)$. The norm $M$ of the corrected mean is that of \sref{H}{Section 6} with the weight $\jb n^{-\gamma}$.

\begin{proposition}\label{prop:tb8}
Let $e\le k_0$. Then, with $\delta_0$ the size of an error in the data,
\begin{align*}
 N&\le\Lambda\bigl[\delta_0+E_0\lam+\mu+E_0^3\lam^{-3}+E_0\lam^{-2}N+\lam^{-3}(\mu+N)^2+(\nu e+M_+)(E_0\lam^{-2}+\lam^{-3}(\mu+N))\bigr],\\
 M&\le\Lambda\bigl[\delta_0+\mu+E_0^3\lam^{-3}+E_0\lam^{-2}N+\lam^{-3}(\mu+N)^2+(e+\nu^{-1}M_+)M_+\bigr],\qquad e\le\Lambda(M/\nu+e^2).
\end{align*}
\end{proposition}
\begin{proof}
These are the inequalities of \sref{H}{Proposition 6} and \sref{D}{Proposition 4}. We go through the rows in Part H. In Parts H and D the coefficients are used with $H^1_\theta$ norms, which commute with the weight there. Here a coefficient mode $j$ changes the weight. So every product of a coefficient with a packet, and with two packets, is counted with an arbitrary $j$, with the sizes \eqref{K} and, for the coefficients with one derivative more ($DK$, $D^2\eta$, $\gamma_\eta/\nu$, where $\gamma_\eta$ is the drift called $\gamma$ in \CMWZ), see \eqref{an:dC}:
\[
 \sup\le\jb j^{-\kp_*}\min\bigl(h^{1/4},|j|^{-1/2}\bigr),\qquad L^2(dr)\le\jb j^{-\kp_*}\min\bigl(h^{1/2},|j|^{-1}\bigr),
\]
and $L^2(dr)\le\jb j^{-\kp_*}$ for the top derivative.
\begin{itemize}
\item \emph{Row 1, $(\A_\tau-\A_0)v$.} For $v-P$ \cref{lem:tb2}. For $P$ there are $\nu K:D^2P$ and $(\Pi_\tau-\Pi_0)(\pa_\tau+B_f)P$, as in Part D, with the sizes \eqref{K}.
\item \emph{Rows 2, 3.} $(\A_\tau-\A_0)U$: for $U-U_a$ and for $U_a$ \cref{lem:tb2}, with the Hessian bounds of \cref{prop:tb6}. The forces $(J/a-1)P\cdot\nabla P$, $(H-I)\nabla q$ and the terms $(\text{one derivative more})P_iP_j$ are counted.
\item \emph{Row 4, $\eps(P\cdot\nabla D+D\cdot\nabla P)$.} As in \sref{L}{Proposition 6 (i)}. Let $V_0$ be the flat response. By \cref{prop:tb7} and \cref{lem:tb2}, $(\A_0-\A_\tau)V_0$ costs $\Lambda eE_0\lam^{-2}N$. The force $(J/a-1)f_0+(I-H_\tau)\nabla q_0$ is at most $\Lambda eh^{1/4}$ times $f_0$ in $Y^\fl$ by \eqref{K}. This is a row in \cref{sec:unit}. The other terms are forces in $L^2_tY$, on which the coefficients are bounded.
\item \emph{Row 5, $\eps^3$.} The products of $P$ and $U_a$, with $\phi$ of \cref{prop:tb6}. They are triple sums.
\item \emph{Row 6.} \cref{lem:an2} (iii), for the quadratic terms in $D$ and $U_a$.
\item \emph{Row 7, the coefficients and the mean acting on $\eps P$.} The terms $\gamma_\eta\cdot DP$, $D\gamma_\eta\,P$, $P\cdot D\mathsf z\,e_3$, $\mathsf z\,\pa_zP$, and the wall drift $B$ of Part W. $B$ is tangential and depends on $(r,\theta)$ only. So $B\cdot\nabla P$ contains no $r$-derivative of the phase, and by \sref{H}{Lemma 4} with the weight, $|B_j|+\vs|\pa_rB_j|\la\mu\,|j|^{\gamma-3/2}b_j$. This is the size of a coefficient with one derivative more, without the factor $h^{1/4}$.
\end{itemize}
The equations of the mean and of the coordinates are those of Parts H and W with the weight $\jb n^{-\gamma}$, by \cref{sec:an6}. The quadratic mean from two packets is \cref{sec:tb8}.
\end{proof}

\emph{The norm of $D$ in moving coordinates.} \eqref{dr} is a statement about the flat toroidal equation. In the moving coordinates the difference $(\A_\tau-\A_0)D$ is a force with $\nu^{-1/2}\n\cdot_{L^2_\tau Y^\fl}\la eN$ by \cref{lem:an4}. A force contributes at most $T^{1/2}N\le\lam^{-1/2}N$ to \eqref{dr}.

\subsection{The mean stress of two packets at a unit distance}\label{sec:tb8}

Let $b_l^\fl(t)$ and $S^\fl,F^\fl=-\Pi\Div S^\fl$ be as in \sref{D}{Section 7}, with the sum restricted to the modes $p\le\lam^{-1}$.

\begin{lemma}\label{lem:tb9}
$\n{\jb\Omega^{-\gamma}(1,\Omega)F^\fl(t)}_{H^1}\le\Lambda\e^{-c(\lam t)^3}$, and the weighted norm of $F^\fl$ near the axis in \sref{D}{Lemma 5} has the same bound. The corrected mean with the force $\av(P\cdot\nabla P)$ has the size $\Lambda\lam^{-1}$.
\end{lemma}
\begin{proof}
$\Pi$ commutes with rotations. As in \sref{D}{Lemma 5} we need $n^{2-\gamma}\pa_rS_{\theta\theta}$ and $n^{3-\gamma}S_{\theta\theta}$ in $L^2$. Take two modes with the same $l$ and $p_\be\le p_\al$, so $n\la p_\al$. By \eqref{ath} both are at most
\[
 C\,n^{2-\gamma}\bigl(p_\al^{-1}p_\be^{-3/2}+p_\al^{-3/2}p_\be^{-1}\bigr)c_\al c_\be\le C\lam^{-\si/15}\,p_\be^{-3/2}c_\al c_\be ,
\]
where for the second part $p_\al^{-3/2}p_\be^{-1}\le p_\al^{-1}p_\be^{-3/2}$ and then $n^{2-\gamma}p_\al^{-1}\le n^{1-\gamma}\le\lam^{-\si/15}$ was used. The sum over $n_\be$ costs $(\sum_np_\be^{-3})^{1/2}\la l^{-1}$, and $\sum_lc_l^2$ remains. The time factor comes from $E_l$.

The leading part of the mean is the response to $F^\fl$. The construction of \sref{W}{Section 4} and \sref{H}{Lemma 4} is done for each angular mode $n$ on the circle, and all its bounds are sums of squares over $n$. So the factor $\jb n^{-\gamma}$ can be inserted. The rest of the stress is $S-S^\fl$: for $p_\al\le\lam^{-1}$ it is estimated by (P6), for $p_\al>\lam^{-1}$ it is the full stress. Both are contained in the bound $\min(1,\lam p_\al)p_\al^{-2}$. The products with a potential or the layer, and the axial force, are treated as in \sref{D}{Section 7} with the corrector $\av Z$. These are rows of the count in \cref{sec:unit}.
\end{proof}

\subsection{The system for $N$, $M$ and $e$}\label{sec:tc7}

The remainder $D$ of \eqref{Ddef} solves
\begin{multline*}
 (\pa_\tau+\A_\tau)D=-(\A_\tau-\A_0)(\eps v+\eps^2U^\#)-\eps\pn(v\cdot\nabla D+D\cdot\nabla v)-\eps^3\pn(v\cdot\nabla U^\#+U^\#\cdot\nabla v)\\
 -\eps^2\pn(U^\#\cdot\nabla D+D\cdot\nabla U^\#)-\eps^4\pn(U^\#\cdot\nabla U^\#)-\pn(D\cdot\nabla D)-\mathcal R ,
\end{multline*}
where $\mathcal R$ contains the products of the fluctuation with $\zeta$, with the drifts and with the coefficients of the coordinates.

\begin{lemma}[shear pressure of $V$]\label{lem:tc5}
Let $V$ be generated on the ring $R\in[2\varrho,\frac18]$, $\varrho=(\nu/L)^{1/4}$, and let $e\le k_0$. There is a solenoidal no-slip field $z$ with $N^\fl(z)\le\Lambda e\lam^{-1}$ such that the part of $(\A_\tau-\A_0)V$ that contains $\nabla_lp_\Phi[V]$ is $-(\pa_\tau+\A_\tau)z$ plus a force that costs at most $\Lambda e\lam^{-1}$.
\end{lemma}
\begin{proof}
This is the argument of \cref{lem:cd3} with other numbers. Put $\delta H=H_\tau-I$, $h=\nu t$. We recall $\n{\delta H_i}_\rho\le Ce\jb i^{-\kp_*}b_i\min(h\rho^{-1/6},\rho^{1/2}h^{2/3}+\rho^{11/6})$ and $\sum_\rho\n{\pa_t\delta H_i}_\rho\le C\nu e\jb i^{-\kp_*}b_ih^{-1/12}$. Let $\mathsf v$ be the average over $r\le\varrho$ of the component of index $0$: of $V_h$ for $|n|=1$, and of $V_z$ for $n=0$. Let $\mathsf c$ be the component of index $0$ of $\nabla_lp_\Phi$ at $r=0$. The sources of $V$ vanish for $r\le\varrho$, and the same average of the equation gives
\[
 \mathsf c=-(\pa_t+il)\mathsf v+O\bigl((\nu L)^{1/2}\bigr)\sup_{r\le2\varrho}|V^{(0)}| ,
\]
where $V^{(0)}$ is that component. (For $n=0$ the lift-up $2rV_r$ has the size $r^2L|\mathsf v|$, like the shear.) We take $z=\curl_l(\chi A_{\tilde g})$, $\tilde g=\chi'\,\delta H\,\mathsf v$, with cutoffs at $c_0\min(R,L^{-1})$. The errors are those listed in \cref{lem:cd3}. Write $N=N^\fl(V)\le\Lambda\lam^{-1}R^{-1/3}$.

\emph{$|n|=1$.} By \cref{lem:tc1}, with $\rho=\varrho$ and from $\sup_t$, $\n{\mathsf v}_{L^2_t}\le C\min(T^{1/2}L^{-1/2},\nu^{-1/8}L^{-3/8})N$ on a block $t\simeq T\le\Lambda(\nu L)^{-1/2}$. The pressure on a ring $\rho\simeq R$ is at most $CL\int|\Phi|dr$. With $|\Phi|\le C\rho^{1/2}\J_\rho(\Phi)$ and the decay of $V$ its $L^2_t$ norm is at most $C\bigl(L^{1/6}R^{7/6}+(TL)^{-1/2}\bigr)N$ for $T\ge(LR^2)^{-1}$. (For $LR\ge1$ it is at most $CR^{-1/2}L^{-3/2}N$, and the output has the weight $LR$. This is smaller.)
\begin{itemize}
\item $(\pa_t\delta H)\mathsf v$ and the terms of the same size cost $Ce\,\nu^{5/12}T^{-1/12}\n{\mathsf v}_{L^2_t}\le Ce\,\nu^{5/16}N$.
\item The error of the averaged equation costs $Ce\,(\nu T)^{11/12}L^{1/2}\n{\mathsf v}_{L^2_t}\le\Lambda e\,\nu^{1/3}N$.
\item $N^\fl(z)\le Ceh^{5/12}\sup|\mathsf v|+\dots\le\Lambda e\,\nu^{5/24}N$.
\item The quadratic term costs $C\nu^{-1/2}e^2h^{2/3}h^{11/12}\n{\mathsf c}_{L^2_t}\le\Lambda e^2\nu^{7/24}N$.
\item The pressure on the rings $\rho\ge c_0R$ and the transition zone cost $C\nu^{-1/2}eh\rho^{-1/6}\n{\nabla_lp_\Phi}$, which is at most $\Lambda e(R+\nu^{1/4}R^{-1/6})N$ for $T\ge(LR^2)^{-1}$. For shorter times $V$ decays only for $\rho\ge(TL)^{-1/2}$, the pressure is at most $C\min(1,(TL)^{-1/2})N$, and the cost is at most $\Lambda e\,\nu^{1/2}L^{-1}R^{-7/6}N$, which is at most $\Lambda e\,\nu^{5/24}N$. For $r\le R$ the differences $\delta H(\nabla_lp_\Phi-\mathsf c)$, the shear and the lift-up of $z$ have the factor $L r^2\n{\mathsf v}\le C(Lr^3)^{1/2}N$, and the sum over $r$ is dominated by $r\simeq R$.
\end{itemize}
\emph{$n=0$.} There is no curvature, so $w_V$ stays on the ring $R$ and lives as long as the ring, $T\le\Lambda\lam^{-1}(LR)^{-2/3}$. We have $L|V_z(0)|\le CR^{-1/2}\n{w_V}$, so
\[
 \n{\mathsf v}_{L^2_t}\le CL^{-1}R^{-1/2}\min\bigl(T^{1/2},(\nu L^2R^2)^{-1/6}\bigr)N,\qquad\n{\nabla_lp_\Phi}_{L^2_t}\le CR^{1/2}N .
\] The costs in the same order are at most $\Lambda eN$ times
\[
 \nu^{5/18}R^{-7/9},\qquad\nu^{4/9}R^{-13/9},\qquad\nu^{5/18}R^{-7/9},\qquad e\,\nu^{5/9}R^{-5/9},\qquad\nu^{1/6}R^{-1/3}.
\]
After multiplication with $R^{-1/3}$ they are largest at $R=\varrho$, where they are at most $1$.
\end{proof}

For $R\le2\varrho$ the source of $V$ is used as a force, as in \cref{lem:tc3} (b), and \cref{prop:cd3} applies.

\begin{proposition}\label{prop:tc6}
Let $e\le k_0$, and let $\delta_0$ be the norm $\n\cdot_\fl$ of the data of $D$. With $x=E_0\lam^{-2}$ and $m=\nu e+M_+$,
\begin{align*}
 N&\le\Lambda\bigl[\delta_0+\lam^{1/4}\mu+e(E_0\lam+\mu)+(x+x^2)N+x^2E_0\lam+x^3E_0\lam\\
 &\qquad\ +\lam^{-3}N^2+m\,(x+\lam^{-3}(\mu+N))\bigr],\\
 M&\le\Lambda\bigl[(x+x^2)N+x^2E_0\lam+x^3E_0\lam+\lam^{-3}N^2+(e+\nu^{-1}M_+)M_+\bigr],\\
 e&\le\Lambda\bigl(\nu^{-1}M_++e^2\bigr).
\end{align*}
\end{proposition}
\begin{proof}
We go through the terms. $E_0^3\lam^{-3}=x^2E_0\lam$, $E_0^4\lam^{-5}=x^3E_0\lam$, $E_0^2\lam^{-4}=x^2$.

\emph{The first term of the equation.} For $v=P+w$ and $U^\#$ this is $\nu\mathsf K:D^2$ and the difference of the projections. For $P$ (local and inner part) it is the first row of \cref{prop:tb8} on the rings, with the sizes of the coefficients of \cref{sec:cd4}, and the cost is $\Lambda eE_0\lam$. For $U_a$ and $V$ it is at most $\Lambda e\mu$, and for $w$ at most $\Lambda eE_0\lam$ (group ``coefficients'' in \cref{tab:one}). Here the norm alone is not enough, because $N^\fl(V)$ is $\Lambda\lam^{-1}R^{-1/3}$ for a source on the ring $R$. What we use is the size of the coefficient, $|\mathsf K_j|\le Ce\jb j^{-\kp_*}b_j\,\rho^{4/3}q_j$, $q_j=\min(h'^{3/4},|j|^{-3/2})$, $h'=\nu t/\rho^2$. This is \cref{cor:cdlow}, and for $h'\le1$ it holds for $|j|\le3$, too: for these modes the additional term $r^{4/3}$ there is not needed if $h\le r^2$, by the same multipliers. In \cref{lem:co2} the derivatives $\nu^{1/2}D_k$ of the first scalar are bounded without a weight, for all $n$. Only the Hessian of the second one, $\Omega_V$, has a weight. There it is $\bb_\rho=\rho\,\bb'$, $\bb'=\min((\nu'/l')^{3/8}n,n^{-1/2})$. We need the larger weight $\bb'$, which is the one of the counts in the variables of the ring.

\emph{The lemma holds with $\bb'$ in place of $\bb_\rho$,} also in the costs of $\chi$ on the right side. In Step 4 of its proof the commutator and the viscous coupling cost at most $C\bb'\kp^{-1}$ and $C\bb'L^2\rho^2n\kp^{-4}$. Since $(L/\nu)^{1/3}\rho^{4/3}=(l'/\nu')^{1/3}$, the lift-up costs at most
\begin{equation}\label{tc:KV}
 C\bb'\,\frac n\kp\Bigl[1+\kp^{-1/2}\Bigl(\frac{l'}{\nu'}\Bigr)^{1/6}+\kp^{-1}\Bigl(\frac{l'}{\nu'}\Bigr)^{1/3}\Bigr]\le C,
\end{equation}
because $\bb'\le(\nu'/l')^{1/6}n^{1/6}$, $\bb'\le(\nu'/l')^{1/3}n^{5/6}$ (interpolation of the two numbers in $\bb'$) and $n\le\kp$. For $n=0$ there is no lift-up, and $\bb'$ is taken with $n=1$. On the other rings the sources vanish, and the same step applies as in \cref{lem:co3} (c). So the product of $\mathsf K_j$ with the mode $n_1$ of this Hessian costs at most $\Lambda e\,b_j\jb j^{-\kp_*}\rho^{4/3}q_j\,\bb'(n_1)^{-1}N^\fl(V;\rho,2\rho)$, times the quotient of the angular weights of the output and of $n_1$. This product is counted with the sizes of $V$ on all rings $\rho\ge(\nu/L)^{1/4}$, and for all $t\le(\nu L)^{-1/2}$, not only during the life time of the source. The same is done for $w$, with the allowed cost $\Lambda eE_0\lam$, and for the terms with $\pa\mathsf K$ and $\pa^2\mathsf K$. All maxima are at most $0$. (With the weight $\bb_\rho$ alone the product does not close: the factor $n_1^{1/2}$ in $\bb_\rho^{-1}$ is absorbed by $q_j$ only while $\nu'n_1^2t'\le1$, and for $n\gg n_1$ the quotient of the weights is $(n/n_1)^{1/2}$.) For $t\ge\Lambda(\nu L)^{-1/2}$ the flat fields have decayed. On the rings $\rho\le(\nu/L)^{1/4}$ there is no critical layer, and $\nu^{1/2}\n{D^2V}_{L^2_tY^\fl}\le CN^\fl(V)$ by parabolic regularity, with the bounds \eqref{tc:A}, \eqref{tc:Dcore} for the lift-up. There $|\mathsf K|\le Ceh^{2/3}\le\Lambda e\nu^{1/3}$, which is more than enough for $N^\fl(V)\le\Lambda\lam^{-1}\nu^{-1/12}$. For $v$ on the disc $r\le\rho_1=(\nu t)^{1/2}$ we use the same bound $|\mathsf K|\le Ce\rho_1^{4/3}$ and the smoothness on the scale $\rho_1$. By \eqref{tc:vcore} the cost is at most $\Lambda\ell^2e\,(\rho/\rho_1)^{1/2}\bigl[\rho_1^{5/6}\min(1,\nu^{1/2}\rho_1^{-1})+\rho_1^{17/6}l_m(l_m^{1/2}+t^{1/2})\bigr]E_0$, which is at most $\Lambda e\nu^{5/12}E_0$, with a positive power of $\rho_1$ for $\rho_1\to0$. For $U$ the same computation with the sizes of \cref{lem:tc3} (b) gives at most $\Lambda e\nu^{-7/24}E_0^2$, and $\Lambda e\mu=\Lambda e\nu^{-1/3}E_0^2$ is allowed. For $U_a$ on a ring $\rho$ different from the ring $R$ of its source the products are counted, too. For $n=0$ there is no streak, and $\Phi_a$ has no phase in $r$ outside the ring $R$. For $|n|=1$ we use the size of the streak of \cref{lem:co4}, without a gain from its phase, the full factor $\max(1,l'T')$ for each of its derivatives, and all times up to $\min(T_\rho,\rho^2/\nu)$ or the end of the source. The later times are \cref{lem:co5}. The coefficient is taken in $L^2(dr)$, which is possible because the field is smooth on the scale of the ring, up to its phase. Then the largest value in the rows with the streak is $-1$ for $\rho\ge\nu^{1/4}$ and $-\frac72$ for $\lam\le\rho\le\nu^{1/4}$. (With $T$ in place of $T_\rho$ it would be $+\frac12$.) The largest value in all rows with $U_a$ outside its ring is $-\frac14$, for the shear pressure of the potential with $n=0$. The shear pressure is \cref{lem:tc5} for $V$, a row of the count for $U_a$, and \cref{sec:cd5} for the rest.

\emph{The second term.} For a local packet and $D$ on the same ring this is the feedback estimate \cref{prop:tb7} in the variables of the ring, with the corrector $2it\,\xi\,\pa_zP^\Omega$. For $F$ it is the same estimate with the sizes of the inner part. For $w$ the products are forces. The flat response $V_0$ to this term has $N^\fl(V_0)\le\Lambda xN$, and $(\A_\tau-\A_0)V_0$ costs $\Lambda exN$ as in \cref{prop:tb8}, row 4.

\emph{The third, fourth and fifth terms.} \cref{prop:counts}. In products with $U^\#$ each of the two fields may belong to its own ring. For $D$ only its norm on the ring of the product enters, and \cref{lem:tc1}.

\emph{$\mathcal R$.} The rows 2, 3, 6 and 7 of \cref{prop:tb8} in the variables of the ring, with the low modes of the coefficients treated as in \cref{sec:cd4}. The action of the mean $\zeta^a$ is in \cref{tab:one}. The products with $d^a$, $\Theta^a$ enter only through the coordinates.

\emph{The mean.} The force $\eps^2\av(v\cdot\nabla v)$ and the axial force $\eps^3\av(v\cdot\nabla V_y+\dots)_z$ have the explicit responses $d^a$, $\zeta^a$, whose size is $\mu$ with the loss $\rho^{-1/6}$, $\rho^{-1/3}$ on the rings. All other products have the allowed costs by \cref{prop:counts} in the norm $M$. The coefficients act on the raw stress as in \cref{sec:cd3}, which gives $\Lambda e\mu\le\Lambda eM_+$. The last line is \cref{prop:cd2}, with $e^a\le\Lambda\nu^{-1}\mu$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{the upper bound}}\label{sec:tc8}

Let $\eta=\be-\frac23>0$ and $|\eps|\le c\,\nu^{2/3+\eta}$, so that $x\le c\lam^{3\eta}$. By \cref{sec:cut} the data of $D$ are $\eps(1-\mathsf S)\hh$, with $\delta_0\le C|\eps|\nu^{18/5}$, and their axial mean is zero. For the existence of smooth solutions replace $\mathsf S\hh$ by a smooth field in $\mathcal B_0$ with the same modes, so close to it that the bound of $\delta_0$ does not change. ($\nu$ and $\eps\ne0$ are fixed here, and no constant depends on this field.) Suppose on a time interval
\[
 N\le\Lambda_1\bigl[(x+\lam^{1/4})\mu+\delta_0\bigr],\qquad M\le\Lambda_1(x+\lam^{1/4})\mu,\qquad e\le\Lambda_1x^2,\qquad\Lambda_1=\lam^{-C_1\si}\ellnu^{C_1}C_\si .
\]
Since $\mu=xE_0\lam$ and $\nu^{-1}\mu=x^2$, we have
\[
 eE_0\lam\le\Lambda_1x\mu,\qquad x^2E_0\lam=x\mu,\qquad x^3E_0\lam=x^2\mu,\qquad xN\le x\,\Lambda_1(x+\lam^{1/4})\mu,
\]
\[
 \lam^{-3}N^2\le\Lambda_1^2(x+\lam^{1/4})^2x^2\mu,\qquad m\,x\le2\Lambda_1x\mu,
\]
\[
 \lam^{-3}m(\mu+N)\le4\Lambda_1x^2\mu,\qquad(e+\nu^{-1}M_+)M_+\le4\Lambda_1x^2\mu .
\]
The part $\Lambda_1\delta_0$ of $N$ is harmless. In the second line of \cref{prop:tc6} it gives at most $\Lambda_1\Lambda(x\delta_0+\lam^{-3}\delta_0^2)\le\eps^2\nu^2\le\lam\mu$, and in the first line it appears with one of the small factors $x$, $\lam^{-3}\delta_0\le\nu^2$, $\lam^{-3}m$. This holds for all $|\eps|$, also for very small ones. So \cref{prop:tc6} gives $N\le\Lambda\delta_0+\Lambda(1+\lam^{1/4}x^{-1})x\mu+\Lambda\Lambda_1\,x\mu$ up to these terms, in which the last term comes from $eE_0\lam$ and $mx$ and has the same power of $x$ as the assumption. We use the third line of \cref{prop:tc6} first: with $M\le\mu$ it gives $e\le\Lambda\nu^{-1}\mu+\Lambda e^2\le2\Lambda x^2$, and $m\le(2\Lambda+2)\mu$, without $\Lambda_1$. With these values all terms in the first two lines are at most $C\Lambda^2(x+\lam^{1/4})\mu$ plus terms with a factor $\Lambda_1^2x$. We may assume $\eta\le\frac1{24}$. Choose $\Lambda_1=C\Lambda^3$ and $\si=c'\eta$ with $c'$ so small that $\Lambda_1^{10}\le\lam^{-\eta}$ for $\nu\le\nu_0$. Since $x\le c\lam^{3\eta}$, we have $\Lambda_1^{10}(x+\lam^{1/4})\le\lam^\eta$. In particular $M\le\Lambda_1(x+\lam^{1/4})\mu\le\mu$. So the three bounds hold with half the constants.

The bootstrap starts at a small time, and the continuation follows from \cref{sec:an6}. The constants do not depend on the approximation, and the strong solutions converge to the solution from $We_3+\eps\hh$, as in \pP{Section 24}.

\emph{The three bounds.} The departure of the axial mean is at most $C(e+\n\zeta)\le\Lambda x^2=\Lambda\eps^2\nu^{-4/3}$. The norm of $\av u_h$ is at most $\Lambda M_+\le\Lambda\eps^2\nu^{-1/3}$; the loss $\rho^{-1/6}$ of $d^a$ is integrable against $r\,dr$. For the fluctuation $\n{\pn u}_{L^2}\le E_0\sup_t\n v+\Lambda E_0^2\lam^{-1}+CN$. The second and the third term are at most $\Lambda(x\lam+\nu^3)E_0$. The constant in $\sup_t\n{v(t)}_{L^2}\le C$ has to be independent of $\nu$. We have $v=P+w$ and $\n w_{L^2}\le CN^\fl(w)\le\Lambda\sum_R\min(\lam R^{-5/6},R^{1/2})\log\frac2R\le\Lambda\nu^{1/8}$ \sref{XQ}{Theorem 1 (d)}. For $P$ we use the rings and the absolute constants of \sref{XQ}{Theorem 1}. The seed on the ring $R$ gives on the rings $\rho\simeq R$ a velocity of the size $C\delta_RR(1+(LR)^{-1})$, on the rings $\rho\le R/4$ the inner velocity $C\delta_RR$ and the streak $C\delta_R\rho(LR)^{-1}$, and on the rings $\rho\ge4R$ a local field with the constant $C\delta_R(R/\rho)^{9/10}$. The area of the ring gives the factor $\rho$ in the $L^2$ norm, $L\ge c>0$, and $\delta_R\le Cd\log\frac2R$. So for one mode $\n{P(t)}_{L^2}\le C\,d\sum_R\log\frac2R\bigl(\sum_{\rho\le R}\rho+R^{9/10}\bigr)\le C\,d$, and the modes are orthogonal. (A velocity that is constant near the axis is not small in the units of the ring, so it has to be counted in this way.)

With $\theta=\eta$ this is \eqref{main1}--\eqref{main3}: $\Lambda$ is at most $\lam^{-\eta/10}$ for $\nu\le\nu_0$ by the choice of $\si$, which is less than $\nu^{-\theta}$, and $\Lambda(x\lam+\nu^3)\le1$. For $\nu\le\nu_0$ the number $\eta$ may be replaced by $\min(\eta,\frac1{24})$ in the choice of $\si$. \qed

\section{Verification, limitations and open questions}\label{sec:verification}

\subsection{What the proof depends on}
\begin{enumerate}[label=(\alph*)]
\item \emph{The estimates of \CMWZ.} We use the linear estimates of \pP{Sections 13--22}, the coordinate estimates of \pP{Section 23, Appendix C} and the continuation theory of \pP{Section 24, Appendix D}, as they are stated there, and in some places steps of their proofs. \CMWZ\ is a preprint. The AI systems that were used for this work have read the whole paper and have re-derived \pP{Sections 21, 23, 24 and Appendices A, C} line by line. They found one misprint of an exponent, in Step 2 of \pP{Lemma 19.3}, which does not affect the results.
\item \emph{The supplement.} The proofs for the packets, for the annulus and for the boundary layer of the mean at the wall are there. They are as necessary for the theorem as the text of this paper.
\item \emph{The counts.} \cref{prop:counts} and the numbers in \cref{lem:co7,sec:unit} are results of computer programs. The programs are needed for the proof: there are too many cases to treat them by hand.
\end{enumerate}

\subsection{How the computer-assisted part was checked}
An error in the counts can have three causes.

\emph{The bound of a row is wrong.} This is excluded by the certificates of \cref{sec:what}, from the point on at which the coefficients are fractions. The certificates establish the upper bounds that are required in \cref{prop:counts}, for the inequalities in the programs. Each of the minima of linear forms has one, and it is verified with integers. The maxima in floating point arithmetic are reported separately. A proved upper bound of $0$ alone does not imply that the value $0$ is attained. The certificates themselves are not stored. They are found again when a run is repeated, and this is the way to check them. In an earlier version of the computation only the linear program that attains the printed maximum of a row had a certificate, and the others were compared in floating point arithmetic. The maxima in floating point arithmetic were computed again together with the certificates, and for the groups whose formulas did not change they agree with the earlier ones.

\emph{A row does not say what the text says.} The certificates do not help here, and this is the weakest point of the computer-assisted part. Besides the first program there are two others, which were written from the text and without the use of the first one. One of them computes upper bounds of the maxima by linear programs. The other one searches for large values, so it gives lower bounds. These two were compared in $110$ groups with the fields $U_a$, $V$, $D$ and for $142$ values with $\zeta$ and with the coefficients. The comparisons found errors, which were corrected and the groups computed again: a phase factor and the angular component of the streak of $U_a$, the life time of the inner part $F$, the axial means of $P$ and $F$ with $U_a$, a factor in the axial mean of two packets, and the weight of the Hessian in \cref{prop:tc6}. After the corrections all upper bounds are at most $0$. Two lower bounds are larger than the corresponding upper bound, by $0.04$, and both are negative. They come from the exponent $\frac12$ in place of $\frac76$ in \cref{lem:co3}.

One more error was found only when the exact version was written. By \cref{lem:tc1} the supremum in time of the velocity of index $0$ is larger than the size that follows from $N'$, by a factor of up to $l'^{-1/2}$. The first program had a correction for this factor, but by a mistake in one line the corrected factor was always $1$. So the products of $D$, and of $V$ from another ring, with $|n|=1$ had been counted with a supremum that was too small, although the text said otherwise. All groups with these fields were computed again. The correction made some rows larger. For $F$ with $D$ and $\rho\le\lam$ the first corrected version gave the exponent $\frac12$. This came from an estimate in the program that was too crude, and the argument for constant velocities in \cref{sec:tc3} was added. The axial means of $D$ with $P$, $F$ and $w$, of $w$ with $V$ from another ring, and of two fields $\mathsf V_y$ from other rings exceeded the first norm of $\zeta$ only after the correction. They are now taken in its second norm (\cref{tab:two}), as the means with $\mathsf V_y$ on one ring were before. After this all rows are at most $0$.

\emph{A product is missing.} A list of all products and sizes, for all positions of the rings and all ranges of the parameters, was written from the text before the list of the programs was opened, and then the two were compared. This list has $7924$ items. At first $1115$ of them had no valid output. The main reasons were a decay exponent in time that is larger than the one proved in \cref{lem:co3}, and products that had been forgotten. All these groups were computed again. Now $5674$ items are covered by a count with maxima at most $0$. Another $2155$ have no admissible case, for one of three reasons: $T'\le1/\nu'\le1$ for $\rho\le\lam$ excludes $T'\ge1$, the field $w$ needs $\nu'\le l'\le1$, and for $\rho\le\lam$ the condition $p'\ge1/\lam'$ is always satisfied, so that the range $p'\le1/\lam'$ is not counted separately. The other $95$ are treated by another argument: $26$ are products of $D$ with $D$ (\cref{sec:notintable} (iii)), $26$ concern the layer of $P$ in the region $r\ge\frac1{16}$ (\cref{sec:notintable} (ii)), $10$ contain two inner potentials, whose product is a gradient (\cref{sec:notintable} (i)), $3$ are the exceptions of \cref{sec:notintable} (iv), $12$ contain the parts $\mathsf V_n$, $\mathsf V_m$ with a cost of at most $\Lambda\lam^{-1}$ (\sref{XQ}{Sections 5 and 7}), $9$ are the action of $\zeta$ at late times on $D$ (\cref{lem:tcZ} and the text after it), and $9$ are products of $D$ with coefficients (rows 2, 3, 6 and 7 of \cref{prop:tb8}).

The list behind \cref{tab:one} is a different list, made from the programs, and it is coarser. The numbers of the two lists cannot be added or compared item by item. It has $2526$ items: $2521$ have a complete output with proved bounds of at most $0$, one has no admissible case, and four are the exceptions of \cref{sec:notintable} (iv). The groups of \cref{lem:co7} were compared with the first list, and $38$ of the $351$ groups were added in this way. There the largest value is $0$ after the growth $8\max(0,g_1,g_2)$ has been subtracted, and not the cost itself.

This comparison shows that every product on the list has a count. It does not check the formulas in the counts. In $44$ of the $2526$ items, which concern the action of $\zeta$ and the products with coefficients, the only complete count is the one of the second program. They are marked in the file \texttt{items.csv} of the ancillary folder, which gives the runs for each of the $2526$ items. The following parts were counted by one program only, or are computations by hand: the forces of the means and the rows at the wall; the third size of $\zeta^a$, the action of $\zeta$ at late times, and some products with coefficients; the sizes in part (b) of the proof of \cref{lem:tc3}; and the whole of \cref{lem:tc5}. We recommend that a reader begins there.

\emph{Numerical tests.} Some of the estimates were tested with numerical solutions, without error bounds: the sizes of the packets for a number of modes and $\nu=10^{-4},\dots,10^{-7}$, the constants in the estimates of the Hessian (\cref{lem:tb3,lem:axH}) for $\nu=10^{-3},\dots,10^{-7}$, and the decay in \cref{lem:axD} (i) for $\nu=10^{-5},\dots,10^{-8}$. The displacement of the mean was compared with the limit as $\nu\to0$ in truncated solutions of the nonlinear system, for two smooth perturbations with one axial frequency and $|\eps|=\nu^{2/3}$ and $2\nu^{2/3}$: the relative error at $\nu=10^{-6}$ is $5\%$ and $3\%$. These tests are compatible with the exponents. They say nothing about uniformity in the frequencies, and they are not used in the proof.

\subsection{Limitations}
\begin{enumerate}[label=(\alph*)]
\item No person has checked the proof completely, independently of the AI systems that were used to write it. \cref{thm:main} should be regarded as a candidate proof until this has been done.
\item The theorem does not reach $c\nu^{2/3}$. The constants and $\nu_0$ depend on $\be$ and are not explicit.
\item \cref{thm:lower} gives a departure of order one at the scale $\nu^{2/3}$ with a small constant. It says nothing about what happens after that, or about transition.
\item The result is for the pipe with a fixed axial period and a prescribed pressure gradient.
\end{enumerate}

\subsection{Open questions}
\begin{enumerate}[label=(\arabic*)]
\item \emph{The endpoint.} Is $|\eps|\le c\nu^{2/3}$ sufficient for all $\hh\in\mathcal B_0$? For the fixed single-frequency seed of \cref{sec:lower}, \sref{L}{Theorem 1} gives a global solution and a fourth-order estimate for the axial mean at this scale (\cref{thm:fourth}), with a small constant $c$ that depends on the seed. This is not uniform stability in a class. For general data our method loses in three places: the sums over the angular frequencies at $\gamma=1$, the critical Hardy inequality for $|n|=1$, and the number of rings and time blocks.
\item \emph{The optimal response.} In the range $\n\hh_{H^2}\le c\nu^{7/8}$ Meng \cite{Meng} has \eqref{main1} without the factor $\nu^{-\theta}$. Is this true up to $c\nu^{2/3}$?
\item \emph{Fewer cases.} Is there a norm in which the products can be estimated without a count of cases? In all groups the largest value that was found numerically is $0$, in many different regimes. So the allowed costs seem to leave no room.
\item \emph{Lower regularity.} How does the exponent depend on the Sobolev index of the norm of the data?
\end{enumerate}

\appendix
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\section{The estimates of \texorpdfstring{\CMWZ}{[CMWZ]} with the angular weight}\label{app:weight}

In this appendix we prove \cref{thm:weighted}. Let $0<\kp<1$, $\gamma=1-\kp$, $\gamma_1=\gamma_2=\gamma/2$ and $0\le\delta<\frac12$, and let $\M$ be the multiplier with the values \eqref{m}. In \eqref{par} we have $\kp=\kp_*=\frac\si{15}$ and $\delta=\frac12-\frac\si{20}$. Here $n$ is the index of the polar components. The Cartesian components have the indices $n,n\pm1$, and $m_{n,l}$ is comparable there. $\M$ commutes with rotations, so with $\Delta$, $\nabla$ and $\Div$, with the flat linear equation, with the Stokes and heat flows of the disk, and with $\av$, $\pn$. Let $E_1^\fl,E_2^\fl,E_2^{*\fl},E_3^\fl$ be the energies of \pP{p.~326} in which each field is replaced by its image under $\M$; the term $a-1$ is unchanged. $\pa_\theta$ acts on vector fields through their polar components, and $\jb{\pa_\theta}^{-\gamma}$ is the factor $\jb j^{-\gamma}$.

\begin{theorem}\label{thm:an1}
Let $\kp,\delta$ be as in \eqref{par} with $0<\si\le1$. Then all estimates of \pP{Sections 20--24, Appendix C} that involve the moving coordinates hold in the norms with $\M$, with the same powers of $\nu$. In particular there are $c,C>0$ such that for every solenoidal no-slip $\hh_0\in H^2$ with $\n{\hh_0}_\fl\le c\nu$ the solution from $We_3+\hh_0$ is global, and
\[
 \sup_T\bigl(\nu E_1^\fl+E_2^{*\fl}+E_3^\fl\bigr)\le C\,\n{\hh_0}_\fl .
\]
\end{theorem}

The constants depend on $\si$. For $\kp=0$ some sums over $n$ diverge logarithmically. \emph{What the proof needs.} Everything that is linear with flat coefficients is modal in $n$ and $l$, so the factor $m_{n,l}$ can be inserted. The angular modes are coupled only by products with coefficients $C(t,y)$ and by quadratic terms. These are treated in \cref{sec:an2}. One step of \CMWZ\ uses a bound that is uniform in $n$ where a bound depending on $n$ is needed, \pP{Lemma 20.9}. It is changed in \cref{sec:an3,sec:an4,sec:an5}.

\subsection{Products}\label{sec:an2}

\begin{lemma}[summation]\label{lem:an1}
Let $K\ge0$ depend on the sizes of $n_i,l_i$, $i=1,2,3$. In each direction two of the three frequencies with sum zero are comparable, with size $N_{\rm h}$, $L_{\rm h}$, and the third has a size $N_{\rm lo}$, $L_{\rm lo}$ that is not larger. Let $\eta>0$ and
\begin{equation}\label{an:K}
 K\le(N_{\rm lo}L_{\rm lo})^{-1/2}\,\min(N_{\rm lo},N_{\rm h}/N_{\rm lo})^{-\eta}\,\min(L_{\rm lo},L_{\rm h}/L_{\rm lo})^{-\eta},\qquad\text{all sizes}\ \ge1 .
\end{equation}
Then $\sum_{n_1+n_2+n_3=0,\;l_1+l_2+l_3=0}K\,|a_{n_1l_1}b_{n_2l_2}c_{n_3l_3}|\le C_\eta\n a_{\ell^2}\n b_{\ell^2}\n c_{\ell^2}$.
\end{lemma}
\begin{proof}
Fix the dyadic blocks. If one factor, say $a$, is low in both directions, then the Cauchy--Schwarz inequality in the other variables gives $\n a_{\ell^1}\n b\n c\le(N_{\rm lo}L_{\rm lo})^{1/2}\n a\n b\n c$. If $a$ is low in $n$ and $b$ is low in $l$, fix $n_1$ and $l_2$. The Cauchy--Schwarz inequality in $(n_2,l_1)$ gives $\n{a(n_1,\cdot)}\,\n{b(\cdot,l_2)}\,\n c$, and the sums over $n_1$ and $l_2$ cost $(N_{\rm lo}L_{\rm lo})^{1/2}$ again. For fixed low blocks, or for a fixed ratio of low and high blocks, the sum over the high blocks is bounded by the Cauchy--Schwarz inequality, since two factors carry the high block in each direction. The sum over the low blocks is geometric: $\min(N_{\rm lo},N_{\rm h}/N_{\rm lo})^{-\eta}\le N_{\rm lo}^{-\eta}+(N_{\rm lo}/N_{\rm h})^{\eta}$.
\end{proof}

With a coefficient that depends on $y$ only, or for the axial mean of a product, only the sum over $n$ is present, and the factors with $L_{\rm lo}$ are absent.

\emph{Sizes of one mode.} All radial norms are in $L^2(dr)$. Let $k=\max(|n|/r,L)$ and
\[
 X_h=m\max(n^2/r,L,rL^2),\quad X_3=mL\max(1,|n|,rL),\quad Y_h=m\max(1,|n|,rL),\quad Y_3=m\,rL .
\]
Let $F_0=\n V_{X^\fl}$, $F_1=\n{\nabla V}_{X^\fl}$. For $|n|\ne1$, or $rL\ge1$,
\begin{equation}\label{an:V}
 \n{X_cV_c}\le F_0,\qquad\n{X_c(kV_c,\pa_rV_c)}\la F_1,\qquad\sup_rX_ck^{1/2}|V_c|\la F_1,\qquad c\in\{h,3\}.
\end{equation}
Here $n$ is the Cartesian index of the component. The third bound is the one-dimensional inequality on a dyadic annulus for $n\ne0$. For $n=0$ it follows by integration from the wall, because $X_c$ and $k$ do not decrease in $r$. If $|n|=1$ and $rL<1$, then $\nabla V_h$ has a component of index $0$, whose weight is only $mL$. In this case $\n{mL\,\pa_rV_h}\le F_1$ and $mL\,|V_h|\la r^{1/2}F_1$, and the first bound in \eqref{an:V} is unchanged. For the radial velocity \pP{proof of (23.5)} gives $|V_r|^2\la F_0^2X_h^{-1}\max(L/X_3,|n|/(rX_h))$.

Let $q=|j|/r$. The mode $j$ of a coefficient whose top derivative $G$ satisfies $\n{\jb{\pa_\theta} G}_{L^2(dr;L^2_\theta)}\le e$ in \CMWZ\ now satisfies, for $|j|>3$ and for the top derivative, one and two derivatives less,
\begin{equation}\label{an:C}
 \begin{aligned}
 \n{G_j}&\le e\jb j^{-\kp}b_j,&\n{G'_j}&\le e\jb j^{-\kp}q^{-1}b_j,&\n{G''_j}&\le e\jb j^{-\kp}q^{-2}b_j,\\
 &&|G'_j|&\la e\jb j^{-\kp}q^{-1/2}b_j,&|G''_j|&\la e\jb j^{-\kp}q^{-3/2}b_j,\qquad\n b_{\ell^2}\le1 .
 \end{aligned}
\end{equation}
For $|j|\le3$ the lower derivatives are bounded by $e$. The component $\mathsf z=J\zeta$ of the axial mean has $\n{r^{1/2}\jb j^{-\gamma}D\mathsf z_j}\le\n{\zeta}_{H^1}^\fl$.

\begin{lemma}\label{lem:an2}
For $\kp,\delta$ as in \eqref{par} the following hold with constants that depend on $\kp$ only. (i) {\rm\pP{(20.2)}} in the form \eqref{an:C} for the coefficients $C$ of {\rm\pP{Lemma 20.2}}. (ii) The products of {\rm\pP{Lemmas 20.3, 20.4, 21.12}}. (iii) The products of {\rm\pP{Lemmas 23.4, 23.5, 23.7, 23.9, 23.10 and C.9}}.
\end{lemma}
\begin{proof}
Each product is a trilinear form in $\ell^2$ sequences and in $L^2(dr)$ functions. At a fixed dyadic $r$ one factor is taken in $L^\infty_r$ and the two others in $L^2(dr)$, and the sum over the annuli is the Cauchy--Schwarz inequality. By \eqref{an:V}, \eqref{an:C} the kernel is a product of powers of the sizes and of minima. If $f$ is low, $\sup|f|\n g$ and $\n f\sup|g|$ are both admissible. So \eqref{an:K} is a finite set of linear programs in the logarithms of $|n_i|,|l_i|,1/r$, one for each order of the sizes. They are solved for the parameters \eqref{par} with $\si=0$ and with $\si=1$, where $\eta=0$ and $\eta=\frac1{100}$. All of them have the value $0$, attained when all sizes are $1$, and the bound $0$ is verified in exact arithmetic as in \cref{sec:what}. Since the exponents are affine in $\si$ and $\eta=\frac\si{100}$, the value is $0$ for all $0<\si\le1$ by convexity. \cref{tab:an} lists the forms. For the remaining points:

\emph{(i)} $C=c(D\eta,a)$ with $c$ analytic near $(0,1)$. The products $(\text{top})\cdot(\text{two less})$ and $(\text{one less})\cdot(\text{one less})$ are bounded in the norm of the top derivative, so the space of \eqref{an:C} is an algebra, and $c$ is given by a power series. \pP{Lemma 20.1} holds for each Cartesian index separately.

\emph{(ii) \pP{Lemma 20.3}.} The regional weights enter through the ratios $\rho_n/\rho_{n'}\la\max(1,p_n/p_{n'})^{3/4}$ on the wall annulus and $m_n(\eta)/m_{n'}(\eta-\xi)\le\max(1,Q_n/Q_{n'})+|\xi|/Q_{n'}$ on the critical annulus, $Q_{n'}\ge c\max(1,|n'|,rL)$. The last term is one radial derivative of $C$. In both cases the supremum bounds of \eqref{an:C} are bounds of the $L^1$ norm of the radial Fourier transform, with the same proof.

\emph{\pP{Lemma 20.4}.} The flat Neumann estimate is modal. The products are needed for the weights $Z$, $wQ$, $w\Lambda$, $wQ\Lambda$ with one derivative and $\Lambda$, $\xi$ with two. Here $Q_n=\max(|n|,L,d^{-1})$ and $\Lambda_n^2=\max(1,|n|,LR)$ with variable $d$ and $R\le1$. For $\xi$ the output has at most the additional factor $r^{-1/8}$. It matters only for an input of index $0$ with $rL<1$, and there the linear program leaves the room $L^{-3/2}$. \emph{\pP{Lemma 21.12}} uses only the multiplication in $Y^\fl$.

\emph{(iii)} In $V\cdot\nabla V$ the three parts are estimated as in \pP{Lemma 23.5}: $V_r$ by $F_0$, the others with the better of the two choices. In $\av(V\cdot\nabla V_3)$ there is no axial part. The stress is used with $0.6$ derivative more, $k^{3/5}V_hV_c\in Y^\fl$, and is then multiplied by $D^2\eta$ or $DJ$. The operator $T$ of \pP{(23.1)} and the centre traces commute with rotations.
\end{proof}

\begin{table}[htb]\footnotesize\setlength{\tabcolsep}{5pt}
\caption{The products in \cref{lem:an2}. The numbers in the second column are those of \CMWZ.}\label{tab:an}
\begin{tabular}{@{}lll@{}}
 product & place in \CMWZ & note\\\hline\rule{0pt}{12pt}%
 $C\,u$ in $Y^\fl,Z^\fl$ & 20.3, 20.6, 20.8, 21.12, 23.4 & also with $\beta$ of \eqref{an:beta} and regional weights\\
 $DC\,U$, $D^2C\,U$, $DC\,DU$, $C\,DU$ & (20.5) & weights $Z,wQ,w\Lambda,wQ\Lambda,\Lambda$\\
 $\delta C\,\nabla^2v$, $\delta C\,\nabla p_d$, $\delta C\,\nabla p_\Phi$ & (20.8), 22.4 & \cref{sec:an4}\\
 $\gamma\cdot DV$, $D\gamma\,V$, $D(Cv)V$ & 23.4 & one less $\cdot DV$, top $\cdot V$\\
 $V_h\cdot D\mathsf z\,e_3$, $\mathsf z\,\pa_zV$ & 23.4 & $\mathsf z$ in the norm $\jb\pa_\theta^{-\gamma}H^1(D)$\\
 $V\cdot\nabla V$, $V_hV$ & 23.5 & \\
 $\av(V\cdot\nabla V)$, $\av(V_hV)$, $D^2\eta:\mathsf R$, $DJ\cdot\mathsf R_3$ & 23.7, 23.9 & \\
 $C\,D^2v$, $\gamma\cdot Dv$, $(Dv)v$, $C\,D^2\mathsf z$, $\gamma\cdot D\mathsf z$ & 23.9 & sums over $n$ only\\
 products of $\eta$, $D\eta_\tau$, $v$ & 23.10, C.9 & the same disk products
\end{tabular}
\end{table}

\subsection{The frozen problem with a better Hessian bound}\label{sec:an3}

Let $t_0=\nu/L$, $p_n=(n^2+L^2)^{1/2}$ and
\begin{equation}\label{an:beta}
 \be_n=\min\bigl(1,\;t_0^{1/3}p_n,\;(t_0p_n^2)^{1/8}\bigr),\qquad
 \mathcal G^\fl(v)=\nu\n{\nabla_lv}_{X^\fl}+\nu\n{\be\,\nabla_l^2v}_{Y^\fl}+\nu^{1/2}L\,\n\Phi_{Z^\fl}.
\end{equation}
In \pP{(20.6)} the Hessian has the factor $(\nu L^2)^{1/3}$, which is the value of $t_0^{1/3}p_n$ at $n=0$.

\begin{lemma}\label{lem:an3}
Let the coordinate energy be $e\le e_*$ and $\nu L^2\le2$. The frozen no-slip solution of {\rm\pP{Proposition 20.5}} satisfies $\mathcal G^\fl(v)\le C\n F_{Y^\fl}$.
\end{lemma}
\begin{proof}
Steps 1 and 3 of \pP{Proposition 20.5} use the modal flat estimates, which allow the factor $m_{n,l}$, and the products of \cref{lem:an2}(ii). For the Hessian read Step 2 before the last inequality in each line. In region III, $Q_n/B\ge K_n(t_0/R^4)^{1/3}$ with $K_n^2=1+n^2+L^2R^2$, and $K_nR^{-4/3}\ge c\,p_n$ because $R\le1$. In region V, $Q_n/B=(p_n+d^{-1})t_0^{1/3}\ge t_0^{1/3}p_n$. On the wall bands the multiplier is at least $\min(1,(t_0p_n^3)^{1/4})\ge\min(1,t_0^{1/3}p_n)$. In region II it is $\min(1,(t_0p_n^2)^{1/8})$. In I and IV it is $1$. So $\be_n\n g\la\n{\rho_n(1-\chi)g}+\n{\chi g}_M$ for each mode, and $\nu\n{\be\nabla_l^2v}_{Y^\fl}\la\nu\mathsf B_{Y^\fl}(\nabla_l^2v)$.
\end{proof}

\subsection{Increments in time}\label{sec:an4}

\begin{lemma}\label{lem:an4}
Let $\mathsf D=\sqrt\nu|t-u|$. Then $\n{(A_t-A_u)v}_{Y^\fl}\le C\,e\,(\mathsf D^{1/20}+\mathsf D)\,\mathcal G^\fl(v)$.
\end{lemma}
\begin{proof}
Let $h=|t-u|$, $\delta C=C(t)-C(u)$. By the term $D\eta_\tau$ of $E_1^\fl$, $\n{\delta C_j}\le e\,\nu h\jb j^{-\kp}b_j$. By \eqref{an:C}, $\n{\delta C_j}\le e\jb j^{-\kp}q^{-2}b_j$ and $\n{\pa_r^2\delta C_j}\le e\jb j^{-\kp}b_j$. Interpolation on a dyadic annulus gives
\begin{equation}\label{an:dC}
 |\delta C_j|\la e\jb j^{-\kp}(\nu h)^\theta q^{-3/2+2\theta}b_j\qquad(0\le\theta\le\tfrac34,\;|j|>3),
\end{equation}
and $|\delta C_j|\la e(\nu h)^\theta$ for $|j|\le3$. Here $\nu h=\nu^{1/2}\mathsf D$. As in \pP{Lemma 20.9},
\[
 (A_t-A_u)v=\Pi_{H_t}\bigl[(B_t-B_u)v+\delta H\,\nabla_lp_d+\delta H\,\nabla_lp_\Phi\bigr].
\]
\emph{Viscous terms.} We need $\n{\M\,\delta C\,g}_Y\le Ce(\dots)\n{\M\be g}_Y$ for $g=\nu\nabla_l^2v$, and the same in $Z$ for $g=\nabla_lp_d$, which satisfies $\n{\be\nabla_lp_d}_{Z^\fl}\la\nu\n{\be\nabla_l^2v}_{Y^\fl}$ by \cref{lem:an2}(ii). By \eqref{an:dC} this is a form as in \cref{lem:an1} with one more variable $\log\nu^{-1}$, the constraint $\nu L^2\le2$ and the three cases of $1/\be_{n'}$. The linear programs for $\theta=\frac1{20},\frac14,\frac12,\frac34$ have the value $0$. The worst ray is $n'\simeq j\simeq\lam^{-1}$, $L\simeq1$, $n\simeq1$: with $\theta=\frac34$ it gives $\nu^{3/8}\,j^{\gamma-\kp}\,(t_0^{1/3}j)^{-1}=\nu^{1/24}j^{-2\kp}$.

\emph{Shear pressure.} By \pP{(20.5)} with the weight $Z$, $\n{\nabla_l^2p_\Phi}_{Z^\fl}\la L\n\Phi_{Z^\fl}$. With $\n{\delta H_j}\le e\nu h\jb j^{-\kp}b_j$ and the supremum bound for $\nabla_lp_\Phi$ we get $\n{\delta H\nabla_lp_\Phi}_{Z^\fl}\le Ce\,\nu hL\n\Phi_{Z^\fl}=Ce\,\mathsf D\,\nu^{1/2}L\n\Phi_{Z^\fl}$. There is no room in the power of $\nu$, and the sum over $j$ must converge by itself. The worst ray is $n'=0$, $j\simeq n\simeq L\simeq1/r$, with the size $j^{1-\gamma_1-\kp-1/2}=j^{\gamma_2-1/2}$. This is the reason for the condition $\gamma_2<\frac12$. For $\gamma_2=\frac35$ the row fails.
\end{proof}

\pP{Lemma 22.2} uses \pP{(20.8)} only through $K_m=\e^{-2\epsilon m}[(1+m)^{3/4}+1+m]$ and through the bound $2Ce$ for $\mathsf D\le1$. With $\mathsf D^{1/20}$ in place of $\mathsf D^{3/4}$ both remain. So \pP{(22.1)} holds with $\mathcal G^\fl$ and $Y^\fl$.

\subsection{Initial data}\label{sec:an5}

\pP{Lemma 22.4} compares with the flat evolution $h=\e^{-tA_0}v_0$ and needs its Hessian. With \cref{lem:an4} in place of \pP{(20.8)} we need it with $\be$.

\begin{lemma}\label{lem:an5}
For $0\le\gamma'\le c\sqrt\nu L$ the flat solution with data $v_0\in\mathcal D_l$ satisfies \[\nu^{1/2}\n{\e^{\gamma't}\be\,\nabla_l^2h}_{L^2_tY^\fl}\le C\n{\M v_0}_{H^2_l}.\]
\end{lemma}
\begin{proof}
It suffices to consider one mode. For $n=0$, $\be_0\le(\nu L^2)^{1/3}$ and this is \pP{(18.1)}. Let $n\ne0$, $p=p_n$, $d_0=t_0^{1/3}$, $\be=\min(1,d_0p)$. By \pP{(5.16)} the Hessian is bounded by $D_kW$, $L\kp_n^2D_k\Omega$ and $Lr\kp_nS\Omega$, where $\kp_n^2=n^2+L^2r^2$. The second and the first with $kW$ are in \pP{(19.2)} without loss. So we add $\nu^{1/2}\be\n{W'}_s$ to the norm $M$ of \pP{Section 14} and $\nu^{1/2}\be L\n{r\kp_nS\Omega}_s$ to $\mathcal O$ in \pP{Section 19.1}, and repeat the steps. Put $\mathsf B^\sharp=\mathsf B+\nu^{1/2}\be A^{3/2}$.

\emph{\pP{Lemma 14.3}.} $\nu\n{u'}\le CG$ has no loss. The moment $m$ must satisfy $\nu^{1/2}\be A^{3/2}|m|\le CG\nu^{-1/2}$. In the first two cases of \pP{Lemma 14.3}, and for the first term of the third, $|m|\la A^{-3/2}G/\nu$: for $p\la d_0^{-1}$, $d\la d_0$ use $L^{-1}(pd_0^{-1/2}+d_0^{-3/2})\le2\nu^{-1}d_0^{3/2}$. The term $\e^{-cpd}G(\nu L)^{-1/2}$ of the third case, with $A^2\simeq Ld/\nu$, gives
\[
 \nu^{1/2}\be A^{3/2}\,\e^{-cpd}(\nu L)^{-1/2}\simeq\nu^{-1/2}\be\,(d/d_0)^{3/4}\e^{-cpd}\le\nu^{-1/2}(d_0p)^{1/4}(pd)^{3/4}\e^{-cpd}\quad\text{if }d_0p\le1,
\]
and $\nu^{-1/2}(pd)^{3/4}\e^{-cpd}$ if $d_0p>1$.

\emph{\pP{Lemma 14.4}.} $\n{U_b'}/|V_b'(1)|\la A^{1/2}\cdot A$, so the graph norm of a unit slope is at most $C\mathsf B^\sharp$. \emph{Lemmas 17.2--17.4} hold for every weight of the form $b_0+b_1|\omega|^{1/4}+b_3|\omega|^{3/4}$, which includes $\mathsf B^\sharp$.

\emph{\pP{Lemma 14.13}} (sources $g_0$ with zero trace). The Dirichlet part has $\tau^{1/2}\n{W_D'}\la J(f)/N$ without loss, $\tau=\nu/L$. The correction has the slope $|\Phi_D'(1)|\la J(f)/p$ for $p\mathsf e\le C_0$ and $J(f)/(p^2\mathsf e)$ for $p\mathsf e>C_0$, where $\mathsf e$ is the distance $|1-\xi|$ of \pP{(14.12)}. For $pd_0\le1$ it contributes at most, relative to $J(f)/N$,
\[
 \tau^{1/2}(d_0p)(p\tau)^{-3/4}\tfrac Np\le(d_0p)^{1/4},\qquad\tau^{1/2}(d_0p)(\mathsf e/\tau)^{3/4}\tfrac N{p^2\mathsf e}\le\tau^{1/12}p^{1/4}=(d_0p)^{1/4}.
\]
For $\tau p^4\ge N$ \CMWZ\ uses \pP{Lemmas 14.3 and 14.4}, as above. So \pP{(14.13)} and the bound $M\la\sqrt LJ(f)/N$ hold with the larger $M$.

\emph{Swirl.} For ordinary forcing Step 3 of \pP{Lemma 19.1} has no loss. For the lift of the data in \pP{(19.2)} the last time norm gives $\nu^{1/2}L\cdot\nu^{-5/6}L^{1/3}\n{u_0}_\sigma=Ld_0^{-1}\n{u_0}_\sigma$, and $\be\,Ld_0^{-1}\le Lp$, $p^2\n{u_0}_\sigma\la M_0$. For the forcing with zero trace, Step 2 of \pP{Lemma 19.3}, multiply by $L^3\be^2$, which is the square of the new weight in place of $\nu^{2/3}L^{7/3}$ (the printed factor $\nu^{2/3}L^{4/3}$ has one $L$ less), and use $r/\kp_n\le1/p$ in both factors of the second term. Relative to $J_0^2/N^2$ the four terms are then at most $(d_0p)^{1/2}$, $1$, $d_0^{1/2}$, $(d_0p)^2$ up to constants, for $d_0p\le1$.
\end{proof}

The proof of \pP{Lemma 22.4} now reads as before: $R_\Phi$ by the shear pressure part of \cref{lem:an4}, $R_d$ by its viscous part and \cref{lem:an5}, with $\sup_x x^\theta\e^{-2\epsilon x}$. For $\nu L^2>2$, \pP{Section 21} uses the coefficients only in \pP{Lemma 21.12}. So \pP{Proposition 16.1} holds in the norms $\fl$: if $E_1^\fl\le e_*$ then
\begin{equation}\label{an:lin}
 E_3^\fl(V)\le C\bigl(\n{\M V(0)}_{H^2}+\nu^{-1/2}\n{\e^{2b\tau}F}_{L^2_\tau Y^\fl}\bigr).
\end{equation}

\subsection{The nonlinear estimates and the end of the proof}\label{sec:an6}

By \cref{lem:an2}(iii), $\n{S_c}_{Y^\fl}\la\nu E_1^\fl F_1$, $\n{S_m}_{Y^\fl}\la(E_2^{*\fl})F_1$, $\n Q_{Y^\fl}\la F_0F_1$, and the stress satisfies \pP{Lemma 23.7} in the norms $\fl$. \pP{Lemma 23.8} and \pP{Proposition C.1} are linear and commute with rotations. Their proofs estimate $b=\pa_\theta v-J_0v$ as a second solution. For a mode this is the factor $\jb n$, and a factor $\jb n^\kp$ may be used in its place. So \pP{(23.12), (23.13) and (23.14)} hold in the norms $\fl$, with the products of \cref{lem:an2}, and the bootstrap of \pP{Lemma 23.11} closes for $\n{\hh_0}_\fl\le c\nu$.

\emph{Local coordinates and continuation.} \pP{Lemma C.8} holds for $(\eta,\jb{\pa_\theta}^\kp\eta)$, and \pP{Lemma C.9, Proposition C.10, Lemma C.11} use the products of \cref{lem:an2} and constants that may depend on $\nu$ and on the smooth flow. The small quantities there are the energies in the norm $\fl$. For the continuation in $t$ we need $\int\n u_\infty^2dt<\infty$. By \eqref{an:V}, $\n V_\infty\le CF_1\bigl(\sup_r\sum_{n,l}X_c^{-2}k^{-1}\bigr)^{1/2}$. At $r\simeq1$ the sum is at most
\[
 \sum_{n,l}\jb n^{2\gamma_1}(1+|n|/L)^{2\gamma_2}L^{2\delta}\,L^{-2}(|n|+L)^{-3}<\infty ,
\]
since $2\gamma-3<-1$ and $\delta<\frac12$. It is smaller for small $r$, and for $|n|\le1$, $rL<1$ the sum over $L<1/r$ converges for $\delta<\frac12$. For the mean, $\sup|v_j|\la\jb j^{-3/2-\kp}$ and $\sup|\mathsf z_j|\la\jb j^{\gamma-3/2}$ times square summable sequences, so $\n v_\infty$ and $\n\zeta_\infty$ are bounded by the norms $\fl$ of $H^2$ type. The rest of \pP{Lemmas 23.12, 23.13, Section 24} uses $L^2$ bounds and the restart, and does not change. The data are in $H^2$, so the restarted data converge in $\n\cdot_\fl$.
This completes the proof of \cref{thm:an1}, and with it of \cref{thm:weighted}.

\section*{Declarations}
\emph{Data and code availability.} The programs for the counts in \cref{sec:counts}, the list of all runs with their parameters, and the result of every row are in the folder \texttt{anc/} of the source of this paper.

\emph{Use of AI.} The AI systems Claude (Anthropic) and GPT (OpenAI) took part in the writing, the testing and the review of this work: the derivations, the programs and the text were written with them, and different sessions of these systems checked each other's arguments. The author takes the responsibility for the content.

\clearpage
\setlength{\parindent}{0pt}\setlength{\parskip}{5pt}\allowdisplaybreaks[1]
\renewcommand{\theequation}{\arabic{equation}}\renewcommand{\theHequation}{\partid.\arabic{equation}}
\phantomsection\addcontentsline{toc}{section}{\textbf{Supplement}}\markboth{SUPPLEMENT}{SUPPLEMENT}
{\centering\LARGE\bfseries Supplement\par}\bigskip
The following parts contain the proofs of the results that the main text cites from them. Each part has its own numbering of sections, statements and equations, and its own notation where this is said. References such as ``Part~K, Lemma~2'' are to this supplement, and references with the words ``of the main text'' are to the sections before this supplement. Statement and equation numbers with a point, such as Lemma 20.8 or (20.3), and page numbers are always those of \CMWZ, also where this is not repeated.

\textbf{What is proved where.}
\begin{center}\small
\begin{tabular}{@{}llp{0.56\textwidth}@{}}
\toprule
Part & used in the paper for & content\\\midrule
Q, L & lower bound & one smooth packet in an annulus, the fourth-order estimate of the axial mean for $|\eps|\le c\nu^{2/3}$; also general tools: the linear estimates in the form used later, the coordinates without the time derivative of the mean, the bootstrap and the continuation\\
W & mean flow near the wall & the tangential wall layer of the mean crossflow\\
F, C, N, A & $r\ge\frac1{16}$ & packets that are smooth: feedback through a packet up to the wall, the second-order field, the axis, and a radial component of the perturbation\\
E, H & $r\ge\frac1{16}$ & packets, feedback, products and mean stress for perturbations that are only bounded in $H^2$ and have no radial component\\
D, G & $r\ge\frac1{16}$ & the same with a radial component; the radial derivative of the remainder\\
K, K$'$ & first-order field & uniform bounds for one Fourier mode, for high and for low frequencies\\
XQ & rings near the axis & packets on rings, products of packets that belong to different rings\\\bottomrule
\end{tabular}
\end{center}

\textbf{Status of the statements.} Everything is conditional on the linear, coordinate and continuation estimates of \CMWZ, like the main theorem of the paper. The theorems in the first sections of Parts C, N, A, H and D are results for special classes of perturbations. They are weaker than the main theorem in the class and, for these classes, stronger in the range of amplitudes, because they include the endpoint $|\eps|=c\nu^{2/3}$. The paper does not use them as statements. It uses the single estimates in their proofs, as it cites them.

\textbf{Notation.} $W=1-r^2$, or $U=1-r^2$ in Parts K, K$'$ and XQ, where $W$ is the radial vorticity of the mode; $\lam=\nu^{1/3}$; $\av$ and $\pn$ are the projections on zero and nonzero axial frequencies; $\hh$ is the initial perturbation divided by its amplitude $\eps$, and is called the \emph{seed}; $p=\av u_3-W$ is the departure of the axial mean flow in Parts Q, L, W, C, N, A, H and D, and $p=(1+n^2+l^2)^{1/2}$ the size of a frequency in Parts E to XQ when it has an index or belongs to a mode $(n,l)$. $\n\cdot_X$, $\n\cdot_Y$ are the norms of \pP{p.~326}. The moving coordinates, their size $e$ and the coefficients $B$, $J$, $C$, $G$, $H$ are those of \pP{Section 23}. ``Cost'' of a source means a bound for the norm of the solution with zero data. Numerical tests of many of these estimates are described in Section~\ref{sec:verification} of the paper.

\suppart{Q}{Q}{One packet in an annulus: amplitudes up to $\nu^{5/6}$}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\dd}{}\renewcommand{\dd}{\,d}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert #1\rVert}
\providecommand{\grad}{}\renewcommand{\grad}{\nabla}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\dt}{}\renewcommand{\dt}{\partial_t}
\providecommand{\R}{}\renewcommand{\R}{\mathbb R}
\providecommand{\TT}{}\renewcommand{\TT}{\mathbb T}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\B}{}\renewcommand{\B}{\mathcal B}
\providecommand{\N}{}\renewcommand{\N}{\mathcal N}
\providecommand{\E}{}\renewcommand{\E}{\mathcal E}
\providecommand{\sstar}{}\renewcommand{\sstar}{s_*}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\Om}{}\renewcommand{\Om}{\mathcal O}
\providecommand{\normt}{}\renewcommand{\normt}[1]{\n{#1}_{L^2_{t,r}}}
\providecommand{\Hs}{}\renewcommand{\Hs}{\mathcal H}
\providecommand{\Ker}{}\renewcommand{\Ker}{\mathcal K}
\providecommand{\Y}{}\renewcommand{\Y}{\mathcal Y}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\M}{}\renewcommand{\M}{\mathcal M}
\providecommand{\D}{}\renewcommand{\D}{\mathcal D}
\providecommand{\F}{}\renewcommand{\F}{\mathcal F}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\ne}}
\providecommand{\ang}{}\renewcommand{\ang}{\partial_\theta}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\ee}{}\renewcommand{\ee}{\mathrm e}
\providecommand{\co}{}\renewcommand{\co}{\mathcal C}
\psec{Q}{1}{Result}

On the unit disk $D$ times a fixed axial circle $\TT_{L_z}$, take the no-slip pipe problem of
Chen, Masmoudi, Wei and Zhang
(\href{https://arxiv.org/abs/2612.46348v1}{\CMWZ, v1}), with prescribed force
$4\nu e_3$, base $W=1-|x|^2$ and normalized axial average $\av$.
Fix a positive axial lattice frequency $\ell$ and a real nonzero
$\chi\in C^\infty_c((0,1))$. In cylindrical components put
\[
 b_0=\chi(r)(1+e^{i\theta}),\quad c_0=i\ang b_0/(\ell r),\quad
 \hh=\Re[e^{i\ell z}(0,b_0,c_0)] .
\]
The normalization $\n\hh_{H^2}=1$ can be imposed by rescaling $\chi$.
Let $v$ be the flat linearized solution from $\hh$ and $(m_2,p_2)$ the
zero-data quadratic mean defined in Section 11. Write
$\phi=24x_1 W(1-2W)$, $\lam=\nu^{1/3}$.

\textbf{Theorem} (conditional on \CMWZ). For sufficiently small $\nu>0$ and $|\eps|\le c\lam^{5/2}=c\nu^{5/6}$, the
solution from $We_3+\eps\hh$ is global and strong. With
$p=\av u_3-W$ in physical coordinates,
\begin{equation}\label{Q:claim}
 \boxed{\displaystyle\sup_{t\ge0}\n{p(t)-\eps^2p_2(t)}_{L^2(D)}
 \le C|\eps|^4\lam^{-8}.}
\end{equation}
Constants may depend on the seed and period. In particular the fourth Taylor
coefficient of the axial mean in $L^2(D)$ is $O(\nu^{-8/3})$.
The argument estimates the full remainder on the stated interval of amplitudes.

\mref{Proposition}{prop:limit} gives $-\lam^4\langle\phi,p_2(s/\nu)\rangle\to a_s>0$
for every sufficiently small fixed $s>0$. Dividing \eqref{Q:claim} by
$\eps^2\lam^{-4}$ costs at most $Cc^2\lam$ for $\eps\ne0$.
This yields an asymptotic for the nonlinear observable throughout this range.
In fact the $L^2$ limit of that proposition passes to
$\lam^4 p(s/\nu)/\eps^2$ with an additional error $O(\eps^2\lam^{-4})$.

For example, for a fixed sufficiently small $s>0$,
\[
 \n{p(s/\nu)}_2\asymp_s \eps^2\nu^{-4/3},\qquad
 \sup_{t\ge0}\n{u(t)-We_3}_{L^2(D\times\TT_{L_z})}
 \asymp |\eps|+\eps^2\nu^{-4/3}.
\]
For the second comparison, the nonzero modes cost $O(|\eps|)$ by
Sections 2 and 7 and the bounded Piola map. Use Section 11 for the means,
and test at zero and $s/\nu$ for the lower bound. At the upper end
$|\eps|=c\nu^{5/6}$ the distance is of order $\nu^{1/3}$.

The proof uses the linear, coordinate and continuation estimates of \CMWZ. It treats one class of data. The scale
$\eps\sim\nu^{2/3}$ is reached in Part L.
\psec{Q}{2}{Inputs and norms retained from \CMWZ}

Use the coordinates of \pP{Section 23}, $x=X(\tau,y)=y-\eta$, $d\tau/dt=a$,
$B=DX$, $J=(\det B)^{-1}$, $C=JB$, $G=B^{-1}B^{-T}$, $H=(aJ)^{-1}
\operatorname{diag}(G,1)$. Here $D$ in derivatives denotes the transverse
gradient. The physical fluctuation pulled back is $(CV_h,JV_3)$. Denote the
coordinate mean by $(d,\zeta)$, so $\av u^\sharp=(Cd,aW+J\zeta)$.
Let $e=E_1$ and $M=E_2^*$ be exactly the interval norms on \pP{p.~326}.
In particular $I_s(d)+\n\zeta_{H^1}\le M$. Use its $X,Y$ norms at $s=1/2$,
writing $w=r^{-1/2}$, $\Omega=\ang$ on Cartesian components:
\begin{align*}
 \n f_Y&=\n{(w(1,\Omega,r\pa_z) f_h,wr\pa_z f_3)}_2,\\
 \n f_X&=\n{((w/r)(\Omega^2,r\pa_z,r^2\pa_z^2)f_h,
 w(1,\Omega,r\pa_z)\pa_z f_3)}_2 .
\end{align*}
Fix a closed annulus $K$ containing the support of $\chi$ in its interior,
away from the axis and wall. Choose $b=\beta\sqrt\nu$ small as in \pP{Section 22},
allowing a larger weight for flat estimates. Define
\begin{align*}
 \Y(f)&=\n{e^{2b\tau} f}_{L^2_\tau Y},\\
 \Z(U)&=\sup_\tau e^{b\tau}\n U_X+\sqrt\nu\n{e^{2b\tau}\nabla U}_{L^2_\tau X}
 +\n{e^{2b\tau}(1,\Omega,\pa_z) U_r}_{L^2_{\tau,K,z}} .
\end{align*}
For the principal evolution in \pP{Proposition 1.5} with $e$ small, we use
\begin{equation}\label{Q:linear}
 \Z(U)\la\n{U(0)}_{H^2}+\lam^{-3/2}\Y(f).
\end{equation}
For $\nu L^2\le2$, $L$ the absolute axial frequency, the added term follows
from Lemma 22.4 and (20.6): $L\n{\Phi}_Z$ there controls the three annular
quantities since $\Phi=-irU_r$ and its squared norm uses
$1+n^2+L^2r^2$ in $dr$ for angular order $n$.
For $\nu L^2>2$ use $\sqrt\nu L\gtrsim1$ and the axial derivative in
$\n{\nabla U}_X$. Sum squares as on p.~321. Lemma B in Appendix B proves the
version needed for the nonlinear solution. We use zero-data estimates also for
projected forcing since the projections are bounded on $Y$ (Lemma 20.8,
or apply the principal estimate to the unprojected force).
\psec{Q}{3}{The flat packet and its error}

Use $\sigma=\lam\tau$ and $\varphi=\ell(z-\tau W)$. A packet envelope below
means $C(1+\sigma)^N e^{-c_1\sigma^3}$ on $K$, zero outside. This convention
allows finitely many envelope changes and fixed multiples of $b$ in weights.
Let $E=\exp(-4\ell^2r^2\sigma^3/3)$, $B_0=Eb_0$, $C_0=Ec_0$. By Step 1 of the proof of \mref{Proposition}{prop:limit},
\begin{align*}
 A_2&=\frac{2i\ell\sigma}{3r}C_0,\qquad
 B_1=4i\ell E\left[\frac{\sigma^2}2(r\pa_r+1)b_0-
                    \frac8{15}\ell^2 r^2\sigma^5 b_0\right],\\
 C_1&=\frac{i}{\ell r}\ang B_1-2r\sigma A_2,\qquad
 C_2=\frac{i}{\ell}(\pa_r+r^{-1})A_2,\\
 P&=\Re[e^{i\varphi}(\lam^2 A_2,B_0+\lam B_1,C_0+\lam C_1+\lam^2 C_2)].
\end{align*}
In particular $P_r$ costs $\lam^2$, an ordinary radial derivative costs
$\lam^{-1}$ and angular and axial derivatives cost one, all with envelopes.
The field is exactly solenoidal, starts at $\hh$ and has zero wall trace.
Writing $B_f=W\pa_z-2(y\cdot(\cdot)_h)e_3-\nu\Delta$ for the flat
unprojected operator, $f=(\pa_\tau+B_f)P$ has size $\lam^3$ with envelope.
Indeed the phase removes transport, leaving
$\lam(\pa_\sigma+4\ell^2r^2\sigma^2)-4i\ell\lam^2\sigma(r\pa_r+1)
-\lam^3\Delta_\ell$ plus shear. The displayed correctors cancel orders one
and two in $\lam$. Thus $\Y(f)\la\lam^{5/2}$.

Write $v=P+E_f$ in flat time. By the zero-data flat estimates for force $-f$,
\begin{equation}\label{Q:ef}
 \Z(E_f)\la\lam,\qquad
 \n{e^{4b\tau}\Phi[E_f]}_{L^2_\tau Z}\la\lam,\qquad
 \nu\n{e^{4b\tau}\nabla^2 E_f}_{L^2_\tau Y}\la\lam^{3/2}.
\end{equation}
For the last two estimates use \pP{(18.1), (19.2)} with the larger weight
and fixed $\ell$. In particular $\nu/\nu^{5/6}=\lam^{1/2}$.
Here and below $Z$ without calligraphic font denotes the modal norm in \CMWZ.
The full flat field satisfies
\[
 \n{e^{b\tau}v}_{L^2_{\tau,x,z}}\la\lam^{-1/2},\quad
 \sup_\tau\n v_2\la1,\quad \int_0^\infty\n v_2\dd\tau\la\lam^{-1}.
\]
For these bounds use the envelope for $P$ and the stronger flat exponential
weight for $E_f$, whose time integral costs at most $C\lam\,b^{-1}$.
\psec{Q}{4}{A zero-data second harmonic}

The leading term of $-\pn(P\cdot\nabla P)$ equals
$F=\Re[e^{2i\varphi}(F_r,0,F_z)]$ with
\[
 F_r=B_0^2/(2r),\qquad
 F_z=-\tfrac12(B_0\ang C_0/r+i\ell C_0^2).
\]
The factor $1/2$ comes from the real parts. Swirl convection at this frequency
vanishes to leading order by $\ang B_0/r+i\ell C_0=0$.
The errors, including $P_r\pa_rP$, have size $O(\lam)$ with envelope.

Set $k=2\ell$, $D_k=\pa_\sigma+4k^2 r^2\sigma^2$,
$L_k(\sigma)=4k^2r^2\sigma^3/3$. Put
\[
 A=-\frac1{2r}\int_0^1 u\,e^{L_k(u\sigma)-L_k(\sigma)}F_z(u\sigma)\dd u,
 \qquad Z_a=-2r\tau A+\frac i k(\pa_r+r^{-1})A .
\]
Here $(\sigma D_k+2)A=-F_z/(2r)$ by differentiation.
All fixed amplitude derivatives of $A$ have envelopes, since $F_z(u\sigma)$
contains $e^{-8\ell^2r^2(u\sigma)^3/3}$. Take a smooth cutoff $\rho(\tau)$
zero up to time one and one after time two. Define
\[
 U=\rho\Re[e^{2i\varphi}(A,0,Z_a)],\qquad
 \pi_a=\rho\Re[e^{2i\varphi}F_r/(2ikr\tau)] .
\]
The phase derivative $2ikr\tau$ in the divergence cancels the first term
of $ikZ_a$. The radial derivative of the pressure phase supplies $F_r$.
In the axial equation the leading terms are
\[
 \lam D_k(-2r\tau A)-2rA=-2r(\sigma D_k+2)A=F_z.
\]
All remaining terms after time two are bounded with envelope by
$C(\lam+\tau^{-1})$. Indeed the second part of $Z_a$ costs one,
the order-$\lam^2$ phase correction acts on amplitudes of size at most
$C\lam^{-1}$, and pressure amplitude derivatives cost $C/\tau$.
On $[0,2]$ everything is bounded. This proves
\begin{equation}\label{Q:u}
 \Z(U)\la\lam^{-1},\qquad
 \Y((\pa_\tau+B_f)U+\nabla\pi_a-F)\la1 .
\end{equation}
For the first bound, the gradient costs at most $\lam^{-2}$ with envelope
and $U_r$ costs one. Also
$\Y(\nu\nabla^2 U)\la\lam^{-1/2}$ and $\Y(\nabla\pi_a)\la\lam^{-1/2}$.
Only $\pm 2\ell$ occur. This construction avoids paying
$\lam^{-3/2}\Y(F)=O(\lam^{-2})$ for the entire second harmonic.
\psec{Q}{5}{How fast can the coordinates change?}

Let $|g|_B=\n{g}_{L^2(dr;H^1_\theta)}$, $C_*(g)=\n g_{L^\infty_r H^1_\theta}$,
$h=\nu\tau$. For any principal coefficient difference $K_c$ from identity
in \pP{Lemma 20.2}, we use the following bounds for $h\le1$:
\begin{align}
 |K_c|_B&\la eh,\quad C_*(K_c)\la eh^{3/4},\quad
 |D^2\eta|_B+|DK_c|_B\la e h^{1/2},\label{Q:coef}\\
 \n\eta_\infty&\la eh,\qquad |a-1|\la eh^{7/4}.\label{Q:clock}
\end{align}
The first two are (20.3) and the interpolation on pp.~289--290.
For the third integrate $D^2\eta_\tau$ from zero and apply Cauchy--Schwarz
with the $\nu^{-1/2}$ term of $E_1$. Use the chain rule for coefficients.
The bound for $\eta$ follows from the zero trace and $|D\eta|_B\la eh$.
Finally $a_\tau=4\nu/a-2\nu\operatorname{tr}G(0)$ by (23.1), where the
argument denotes the disk center. Integrate $|a_\tau|\la\nu e h^{3/4}$
using the second bound, also for $a-1$ itself. For $h>1$ the right sides
remain valid by the uniform bounds of \CMWZ. Moreover
\[
 |\gamma|_B\la\nu e h^{1/2},\qquad |D\gamma|_B\la\nu e .
\]
For the first inequality use (23.1) and
$\n{Dg(q\,\cdot)}_{L^2(dr;H^1_\theta)}\le q^{-1/2}|Dg|_B$
in the dilation integral for $g=\operatorname{tr}G$. The second is Lemma 23.3.

Write $B_\tau$ for the unprojected principal operator, $\Pi_\tau$ for the
$H$-pressure projection and $\mathcal A_\tau=\Pi_\tau B_\tau$, with subscript
$0$ the flat value. Then
\begin{equation}\label{Q:mismatch}
 \Y((\pa_\tau+\mathcal A_\tau)v)\la e\lam^{5/2},\qquad
 \Y((\pa_\tau+\mathcal A_\tau)U-\Pi_\tau F)\la 1 .
\end{equation}
Indeed for $P$ the diffusion change costs
$Ce\lam^3\lam^{-2}\lam^2\lam^{-1/2}$ by $|K_c|_B$ and $h=\lam^2\sigma$.
For $U$, use $C_*(K_c)\la eh^{3/4}$ in the bounds after \eqref{Q:u}, including
$(H-I)\nabla\pi_a$ before projection. The $P$ residual combines with the
flat error to give $(\Pi_\tau-\Pi_0)f+(\mathcal A_\tau-\mathcal A_0)E_f$.
The former costs $Ce\Y(f)$ by Lemma 20.8. For the latter, the split on
\pP{p.~320} bounds its $Y$ norm by
\[
 Ce\big[h\ell\n{\Phi[E_f]}_Z+
 (h^{3/4}+h)\nu\n{\nabla^2 E_f}_Y\big].
\]
Using \eqref{Q:ef} and $h=\lam^{3/2}(\sqrt\nu\,\tau)$ gives powers
$5/2$ and $21/8$ or better. The extra exponential pays for the polynomial.
\psec{Q}{6}{Product estimates on the packet}

Write $\mathcal L=S_c+S_m$ and $\Q$ as in \pP{(23.8)--(23.10)}, with the
coordinate coefficients and means held fixed. Let $\Q(U_1,U_2)$ denote
the symmetric polarization. Uniformly for small $e$,
\begin{align}
 \Y(\mathcal L P)&\la(\nu e+M)\lam^{-1/2},
 &\Y(\mathcal L D_1)&\la(\nu e+M)\lam^{-3/2}\Z(D_1),\label{Q:linprod}\\
 \Y(\Q(P,P)-F)&\la(1+e)\lam^{1/2},
 &\Y(\Q(P,D_1))&\la\lam^{-1}\Z(D_1),\label{Q:packprod}\\
 \Y(\Q(D_1,D_2))&\la\lam^{-3/2}\Z(D_1)\Z(D_2).\label{Q:bil}
\end{align}
Here $D_i$ are arbitrary solenoidal fluctuations with zero trace.
The general estimates follow from Lemma 23.6 and polarization in the
space-time norm. For the first bound of \eqref{Q:linprod}, $S_m$ has only
$\pa_z P$ or undifferentiated $P$. The mean coefficients in (23.8) cost
$CM$ in $|\cdot|_B$ for the horizontal products, or $L^2(D)$ for
$D(J\zeta)$ in the axial product. This follows as in Lemma 23.4, and on
$K$ the radial weights are bounded. In (23.10), all coefficients of $DP$
are controlled in $|\cdot|_B$ by $C\nu e h^{1/2}$ in Section 5. This gains
$\lam$ on the envelope and pays for the radial derivative. The coefficients
of $P$ cost $C\nu e$, including the quadratic $q_\eta$ term.

For the first bound of \eqref{Q:packprod}, use Section 4. The coefficient $J/a-1$
on the convection costs $Ceh$ in $|\cdot|_B$. Terms with $DJ$ or $D^2\eta$
cost $Ceh^{1/2}$. Thus their time-integrated $L^2$ cost is at most
$Ce\lam^{1/2}$. For the mixed bound the only large derivative on $P$
occurs in $(D_1)_r\pa_rP$. Use the last term of $\Z$ for all the derivatives
of $(D_1)_r$ required by $Y$. In $P_r\pa_r D_1$ use
$\lam^2\n{e^{2b\tau}\nabla D_1}_{L^2 X}\la\lam^{1/2}\Z(D_1)$.
The tangential products on $K$ cost $C\lam^{-1/2}\Z(D_1)$ by
$X$, which controls two angular derivatives of horizontal components,
mixed angular-axial derivatives and two axial derivatives there.
The undifferentiated products with coefficient derivatives obey the
same estimate by Lemma 23.3 and the angular algebra.

\textbf{Mean stresses.} These same product bounds, without subtracting $F$
and with cost $C\lam^{-1/2}$ for the packet square, apply to
$A\Div(CR)$ in $|\cdot|_B$ and $\Div(JR_3)$ in $L^2(D)$ from Lemma 23.9.
Use the full axial average in place of $\pn$. For the axial component in a
mixed product use the same radial estimate on $K$. For two general factors
use Lemma 23.7 and polarization. The bounds hold for the stress products
themselves as well, by (23.3)--(23.4).
\psec{Q}{7}{Closing the estimates}

Take $\eps>0$ by axial translation. Write
$V=\eps v+\eps^2 U+R_v$, $D_1=V-\eps P$. We first work with compatible
data, allowing an initial perturbation of this seed of $H^2$ size $\delta$
as in Section 12. All estimates are on arbitrary compact existence intervals.
Bootstrap
\begin{equation}\label{Q:boot}
 \Z(R_v)\le K_R\eps^2\lam^{-3/2},\qquad
 M+\nu e\le K_M\eps^2\lam^{-2}.
\end{equation}
For $\eps\le c\lam^{5/2}$ choose $c$ small after fixing the constants.
Then $M/\nu+e\le K_M c^2$ and
\[
 \Z(D_1)\le C\eps\lam+(C+K_R)\eps^2\lam^{-3/2}\le C_0\eps\lam,
\]
with $C_0$ independent of both bootstrap constants. Let $\N$ be the mean
stress forcing defined in Lemma A in Appendix A. That lemma gives
\begin{align*}
 \N&\le C\big(\eps^2\lam^{-1/2}+\eps\lam^{-1}\Z(D_1)
             +\lam^{-3/2}\Z(D_1)^2\big)\la\eps^2\lam^{-1/2},\\
 M&\le C\big(\delta+\nu^{-1}M^2+\nu^{-1/2}\N\big)
   \le C\big(\delta+K_Mc^2M+\eps^2\lam^{-2}\big).
\end{align*}
Choose $c$ with $CK_Mc^2\le1/2$ to absorb the middle term. By (23.14),
$\nu e\le C(M+eM+\nu e^2)$, and $e\le K_Mc^2$ absorbs the last two terms.
Hence $M+\nu e\la\delta+\eps^2\lam^{-2}$ with a constant independent of
$K_R,K_M$. This improves the second bound of \eqref{Q:boot} for a fixed large $K_M$.

In the projected fluctuation equation subtract $\eps v+\eps^2 U$.
More explicitly, for $L_\tau=\pa_\tau+\mathcal A_\tau$,
\begin{align*}
 L_\tau R_v={}&\Pi_\tau[\mathcal L V+\eps^2(\Q(P,P)-F)
               +2\eps\Q(P,D_1)+\Q(D_1,D_1)]\\
 &-\eps L_\tau v-\eps^2(L_\tau U-\Pi_\tau F).
\end{align*}
The principal projection is applied mode by mode. The last two
terms have only the fixed axial frequencies from Sections 3--4.
By \eqref{Q:mismatch} and Section 6 the remaining force costs at most
\begin{align*}
 C\big[&\eps e\lam^{5/2}+\eps^2+
 (\nu e+M)(\eps\lam^{-1/2}+\lam^{-3/2}\Z(D_1))\\
 &+\eps^2\lam^{1/2}+\eps\lam^{-1}\Z(D_1)
                  +\lam^{-3/2}\Z(D_1)^2\big]
 \la \eps^2+\eps^3\lam^{-5/2}.
\end{align*}
Here the leading $\eps^2\Pi_\tau F$ cancels. Lemma B with
$\Psi=\eps v+\eps^2U$ gives $\Z(R_v)\la\delta+\eps^2\lam^{-3/2}$. This improves the first
bound for fixed large $K_R$. All constants on the right can be chosen
before $K_R,K_M$, subject to the smallness choices above.
\psec{Q}{8}{The odd part and the stress in moving coordinates}

The symmetry of the seed under translation through $2\pi/\ell$ persists by
uniqueness. Decompose by the parity of the multiples of $\ell$ in $V$.
Write $V_e$ for the even nonzero modes, $V_o$ for the odd ones.
The coordinate map and all mean coefficients are independent of $z$.
Thus the principal equation and $\mathcal L$ preserve parity and
the odd quadratic source is $2\Q(V_o,V_e)$.
From Section 7,
\[
 \Z(V_e)\la \eps^2\lam^{-3/2},\qquad
 \Z(V_o-\eps P)\la\eps\lam .
\]
In the equation for $D_o=V_o-\eps v$, the force has $\Y$ norm at most
\begin{align*}
 C\big[&\eps e\lam^{5/2}
       +(\nu e+M)(\eps\lam^{-1/2}+\lam^{-3/2}\eps\lam)\\
       &+\eps\lam^{-1}\Z(V_e)+\lam^{-3/2}\eps\lam\Z(V_e)\big]
 \la \eps^3\lam^{-5/2}.
\end{align*}
Consequently
\begin{equation}\label{Q:odd}
 \Z(D_o)\la\delta+\eps^3\lam^{-4}\la\eps^3\lam^{-4}.
\end{equation}
This refinement uses that $\eps^2 U$ and the quadratic response to
two odd modes both have even parity. It does not truncate the solution
to a finite set of Fourier modes.

For a field $f$ put $\mathcal T(f)=\av(f\otimes f_h)$, a three by two tensor.
Denote by $\|\cdot\|_{1,1}$ the $L^1$ norm in time and disk area.
The odd-even products vanish on averaging. Uniformly in the time interval,
\begin{align}
 \n{\mathcal T(V)-\eps^2\mathcal T(v)}_{1,1}
 &\la \eps\Z(D_o)\int_0^\infty\n v_2\dd\tau
     + b^{-1}\big(\Z(D_o)^2+\Z(V_e)^2\big)\notag\\
 &\la \eps^4\lam^{-5} .\label{Q:tens}
\end{align}
Indeed the last two terms cost
$C(\eps^6\lam^{-19/2}+\eps^4\lam^{-9/2})$ and $\eps^2\le c^2\lam^5$.
The $L^1$ lifetime of the packet from Section 3 is essential for the cross term.

We also have an $L^1_\tau L^2(D)$ estimate for the physical stress
divergence. The bounds for the mean stresses in Section 7 retain the
weight $e^{2b\tau}$ on the mixed and error terms. Their combined
$L^2$ cost is $O(\eps^2)$, so their $L^1$ cost is
$O(\eps^2\lam^{-3/4})$. The packet square integrates directly to
$O(\eps^2\lam^{-1})$. The Piola identity gives the physical divergence
pulled back as $J\Div(CR)$ and $J\Div(JR_3)$ respectively in the notation
of \pP{Section 23.3}. All multipliers and Jacobians are bounded. Thus
for $q=\pn u$ in physical variables,
\begin{equation}\label{Q:div}
 \int\n{\Div\mathcal T(q)}_2\dd t\la\eps^2\lam^{-1}.
\end{equation}
\psec{Q}{9}{Comparing at the same physical point and time}

We claim in physical variables
\begin{equation}\label{Q:phy}
 \n{\mathcal T(q)(t,x)-\eps^2\mathcal T(v)(t,x)}_{1,1}
 \la\eps^4\lam^{-5}.
\end{equation}
The bound \eqref{Q:tens} passes through the bounded factors
$\operatorname{diag}(C,J)$ and $C^T$ and the change of variables.
It remains to compare the two evaluations of $\mathcal T(v)$, with cost
$Ce$ before multiplication by $\eps^2$, since $e\la\eps^2\lam^{-5}$.

Put $d_*=\sqrt\nu\,\tau$ and let $P_*(d_*)$ denote a fixed polynomial
majorant. From \eqref{Q:coef}--\eqref{Q:clock} and $dt/d\tau=1/a$,
\begin{align*}
 \n{C-I,J-1}_\infty&\la e\lam^{9/8}P_*(d_*),&
 \n\eta_\infty&\la e\lam^{3/2}P_*(d_*),\\
 |t(\tau)-\tau|&\la e\tau(\nu\tau)^{7/4}
 \la e\lam^{9/8}P_*(d_*).
\end{align*}
The following three bounds hold in flat variables, with a sufficiently
small positive exponential weight $e^{b'\tau}$, $b'\asymp\sqrt\nu$:
\[
 \n{e^{b'\tau}(\mathcal T(v),\,D\mathcal T(v),\,
                         \pa_\tau\mathcal T(v))}_{1,1}\la\lam^{-1}.
\]
For the tensor itself use Section 3. For its spatial derivative, the phase
of $P$ cancels in $\av(P\otimes P_h)$, so only smooth amplitudes and
frame derivatives remain. Terms $P\nabla E_f$ cost at most
$C\lam^{-1/2}\lam^{-1/2}$. In $E_f\nabla P$ use $\sup\n{E_f}_2\la\lam$
and $\int e^{b'\tau}\n{\nabla P}_2\dd\tau\la\lam^{-2}$.
For $E_f\nabla E_f$ the cost is $C\lam^{1/4}\lam^{-1/2}$.
For the time derivative use
$\n{e^{b'\tau}\pa_\tau v}_{L^2_\tau L^2}\la\lam^{-1/2}$.
Indeed test the flat Stokes evolution for $e^{b'\tau}v$ by its time
derivative. Transport, shear and the weight derivative cost at most
$C\n{e^{b'\tau}v}_2$ for the fixed axial pair, and the initial gradient
costs $\sqrt\nu\n{\nabla\hh}_2$.

Interpolate the space points along $y-\alpha\eta$ and the times along
$(1-\alpha)\tau+\alpha t(\tau)$, $0\le\alpha\le1$. Each change of variables
has Jacobian bounded above and below by constants and time comparable
to $\tau$. Thus the polynomial is absorbed by the exponential. The total
cost is $Ce(\lam^{9/8}+\lam^{3/2})\lam^{-1}\la Ce\lam^{1/8}$.
Multiplication by $\eps^2$ gives $C\eps^4\lam^{-5+1/8}$, sufficient
for \eqref{Q:phy}. All the bounds are uniform on restricted intervals, using
the globally defined flat field at intermediate times.
\psec{Q}{10}{A second stress bound for the axial equation}

To obtain an $L^2(D)$ remainder for the entire axial mean, use also
\begin{equation}\label{Q:phy2}
 \n{\mathcal T(q)-\eps^2\mathcal T(v)}_{L^2_t L^2(D)}
 \la\eps^4\lam^{-11/2}.
\end{equation}
First work in the moving coordinates. Two fluctuations $g,h$ satisfy
\[
 \n{\av(g\otimes h_h)}_{L^2_\tau L^2(D)}
 \la\lam^{-3/2}\Z(g)\Z(h)
\]
by (23.3)--(23.4), putting $g$ in $L^2_\tau L^\infty$.
Expand $V_o=\eps v+D_o$ as in Section 8. Using $\Z(v)\la1$, the two cross
terms cost $C\eps^4\lam^{-11/2}$. The odd error square and the even
square cost $C(\eps^6\lam^{-19/2}+\eps^4\lam^{-9/2})$, which also suffices.
This comparison is preserved under bounded multiplication and pullback.

\textbf{A spatial supremum for the flat field.} We claim
$\sup_\tau\n v_\infty\la\lam^{-1/2}$. The packet is bounded, so consider
$E_f$. In its pipe Stokes equation the projected right side, including
transport and shear, is bounded by $C\lam$ in $L^\infty_\tau L^2$ by
\eqref{Q:ef} and the fixed axial pair. On this pair the pipe Stokes semigroup
has $L^2$ to $L^\infty$ bound $C(1+u^{-1/2})$ at diffusion time $u>0$.
Indeed translations commute with the operator. Apply on each disk
coefficient the two-dimensional inequality
$\n g_\infty\la\n g_2^{1/2}\n g_{H^2}^{1/2}$ and use stationary Stokes
regularity and the spectral theorem. Restart the integral formula at
$\max(0,\tau-1)$. The data term is zero or bounded by $C\lam(1+\nu^{-1/2})$.
The integral of the same kernel over the last unit of physical time costs
at most $C\lam(1+\nu^{-1/2})$, as claimed.

\textbf{Coordinate comparison.} Apply the interpolation of Section 9 directly
to $v$. The velocity difference between $(\tau,y)$ and $(t(\tau),X(\tau,y))$,
including the matrix multipliers, has $L^2_\tau L^2$ norm bounded by
\[
 Ce\big(\lam^{9/8}\lam^{-1/2}+
         \lam^{3/2}\lam^{-3/2}\big)\la e .
\]
Here the time derivative and velocity are estimated as in Section 9,
and $\n{e^{b'\tau}\nabla v}_{L^2_\tau L^2}\la\lam^{-3/2}$.
Multiplying the difference by either velocity and averaging therefore
costs $Ce\lam^{-1/2}$. Restoring the factor $\eps^2$ proves \eqref{Q:phy2}.
The phase cancellation in Section 9 is only needed for the stronger
time integral used by the horizontal equation.
\psec{Q}{11}{The mean equations close the fourth-order estimate}

Use the physical disk Stokes operator $A$, Helmholtz projection $\Pi$ and
Dirichlet Laplacian $B_D=-\Delta_D$, all with the sign of positive diffusion.
Write $(S,R)$ for the first two rows and last row of $\mathcal T(q)$.
For $m=\av u_h$, $p=\av u_3-W$, $Tm=2x\cdot m$, we have
\begin{align*}
 m_t+\nu A m&=-\Pi\Div(S+m\otimes m),\\
 p_t+\nu B_Dp&=Tm-\Div(R+pm).
\end{align*}
For $(m_2,p_2)$ take zero data, replace $(S,R)$ by $\mathcal T(v)$ and omit
the two products of means. Let
$N(f)=\sup_t\n f_2+\sqrt\nu\n{\nabla f}_{L^2_tL^2}$.
Testing the equations by the two unknowns cancels transport. By
\eqref{Q:div}, Poincar\'e and Cauchy--Schwarz in time,
\[
 N(m)\la\delta+\eps^2\lam^{-1},\qquad
 N(p)\la\delta+\eps^2\lam^{-1}+\nu^{-1}N(m)\la\eps^2\lam^{-4}.
\]
For example $\int|\langle Tm,p\rangle|\dd t\la\nu^{-1}N(m)N(p)$.
Consequently
\[
 \n{m\otimes m}_{1,1}\la\eps^4\lam^{-5},\qquad
 \n{pm}_{L^2_t L^2}\la\nu^{-1/2}N(p)N(m)\la\eps^4\lam^{-13/2}.
\]
The second estimate uses $\n g_4^2\la\n g_2\n{\nabla g}_2$ in the disk and
Cauchy--Schwarz in time. For horizontal forcing use the kernel of Step 3 in the proof of \mref{Proposition}{prop:limit},
\[
 \Ker(s)F=-\int_0^s e^{-(s-u)B_D}T e^{-uA}\Pi\Div F\dd u,\qquad
 \sup_s\n{\Ker(s)F}_2\la\n F_1 .
\]
Indeed the disk Stokes estimate from $L^1$ tensors to $L^{4/3}$ velocity
costs $Cu^{-3/4}$ by $L^4$ duality and gradient interpolation.
The heat map from $L^{4/3}$ to $L^2$ costs $C(s-u)^{-1/4}$.
Their convolution is bounded. The physical Duhamel formula has the
additional factor $\nu^{-1}$ on this kernel. For direct axial forcing
$-\Div F$ the zero-data heat energy test costs $\nu^{-1/2}\n F_{L^2_tL^2}$.
By \eqref{Q:phy} and \eqref{Q:phy2} the total cost is
\[
 \sup_t\n{p-\eps^2p_2}_2
 \la (1+\nu^{-1})\delta+\nu^{-1}\eps^4\lam^{-5}
              +\nu^{-1/2}\eps^4(\lam^{-11/2}+\lam^{-13/2}).
\]
Here initial horizontal data cost at most $C\delta/\nu$ by the spectral gap.
This proves \eqref{Q:claim} subject to the continuation and initial-data step.
\psec{Q}{12}{Continuation and initial data}

\textbf{Continuation.} For compatible data the initial traces of \pP{Lemma 23.1} give $M+\nu e\la\delta$, since the mean of the seed vanishes.
At time zero $\Z(R_v)$ equals $\n{R_v(0)}_X\la\delta$ by the same lemma.
As functions of the endpoint, $M$ and $e$ are continuous by \pP{p.~348} and
$\Z(R_v)$ is continuous by Lemma B. The strict improvements in Section 7
therefore give \eqref{Q:boot} throughout the maximal common interval.
Lemma B works in the coordinates of the solution itself. These satisfy
(23.1), which Section 5 uses for $a-1$ and $\gamma$. The smooth approximations
of the coordinates in Lemma C.11 need not satisfy (23.1). They enter
only through the identity (23.7) and never through an estimate of this part.

Here $E_3/\nu$ need not be small. In the proof of Lemma 23.12, Step 1
requires only finiteness of $E_3$ for fixed $\nu$ and bounded $E_2^*$.
Indeed $\int_0^{t_*}\n u_\infty^2\dd t\la
t_*+\nu^{-1}(E_3^2+M^2)$ on any finite interval by (23.4).
The pipe Stokes test and Gronwall then continue the physical solution.
Step 2 uses the small coordinate norm $C_r e$ for Proposition C.10,
which follows on decreasing $c$. There is no use of small $E_3/\nu$
in either extension. In particular the proof does not invoke (23.15).

\textbf{Initial compatibility.} For fixed $\nu,\eps>0$ admit data differing
from $\eps\hh$ by an $H^2$ error
$\delta\le c_1\min(\eps^2\lam^{-3/2},\eps^3\lam^{-4},\eps^4\lam^{-5})$
with the same axial period. Take $c_1$ small so the initial bootstrap
is strict. Start the local strong solution of the desired problem and
restart at $t_j\downarrow0$ as in \pP{Lemma 23.13}. By Lemmas D.9--D.10
the new data are smooth compatible and their error tends to zero.
Uniqueness preserves the period and joins the restarted solutions.
The estimates apply in elapsed physical time from each restart. For fixed
$t>0$ pass to the limit using continuity of $p_2(t-t_j)$. Constants are
independent of the restart and $t$. The zero seed is immediate.
For fixed $\nu,t$ the solution is an analytic function of $\eps$ near zero, by the contraction argument for the local
solution. This gives the claim about the Taylor coefficient.

\textbf{Where the argument stops.} The proof uses small
$\eps\lam^{-5/2}$ in the packet interaction and small
$\eps^2\lam^{-5}$ in the coordinate estimate. Both fail at fixed
$\eps/\lam^2>0$ as $\nu\downarrow0$. The estimates that extend \eqref{Q:claim} to
that scale are in Part L.
\psec{Q}{Appendix A}{The mean flow with a resolved stress}

Work on a common coordinate interval $[0,T]$ in the notation of
\pP{Section 23}. For a solenoidal fluctuation $f$ with zero trace put
$F_0[f](\tau)=\n{f(\tau)}_X$ and $F_1[f](\tau)=\n{\nabla f(\tau)}_X$. Let
$R=\av(V_h\otimes V_h)$ and $R_3=\av(V_3V_h)$, let $\pi$ be the mean
pressure in coordinates and $\varpi=\nu^{-1/2}\n{|D\pi|_B}_{L^2_\tau}$. Define
\[
 \N=\n{\,|A\Div(CR)|_B}_{L^2_\tau}+\n{\Div(JR_3)}_{L^2_\tau L^2(D)},
 \qquad A=B^{-1}.
\]
In \CMWZ{} this forcing is bounded by $C\nu^{-1/2}E_3^2$, which gives (23.12).

\textbf{Lemma A.} \emph{Let $e\le k_0$ with $k_0$ small, and let $\delta_a$ be
the $H^2$ size of the initial mean.}
\begin{equation}\label{Q:lemA}
 M+\varpi\le C\big(\delta_a+\nu^{-1}E_2^2+\nu^{-1/2}\N\big).
\end{equation}
\emph{If $V=\eps P+D_1$ with $D_1$ solenoidal, of zero axial mean and zero trace, then}
\begin{equation}\label{Q:lemA2}
 \N\le C\big(\eps^2\lam^{-1/2}+\eps\lam^{-1}\Z(D_1)
                   +\lam^{-3/2}\Z(D_1)^2\big).
\end{equation}
\emph{The mixed and the $D_1$ terms obey these bounds also with the weight $e^{2b\tau}$.}

\textbf{Proof of \eqref{Q:lemA}.} In the equation for $d$ in Step 1 of Lemma 23.9
keep $-a^{-1}A\Div(CR)$ as it stands. The remaining terms are bounded there in
$|\cdot|_B$, and their $L^2_\tau$ norm is at most
$C\sqrt\nu\,e(\varpi+E_2)+C\nu^{-1/2}E_2^2$. Lemma 23.8 multiplies the force by
$\nu^{-1/2}$, so
\[
 E_2+\varpi\le C\big(\delta_a+e(E_2+\varpi)+\nu^{-1}E_2^2+\nu^{-1/2}\N\big).
\]
For $g=J\zeta$, Step 2 there has the force
$\nu(G/a-I):D^2g-\gamma\cdot Dg-(J/a)\Div(JR_3)$. Testing with $-\Delta g$ gives
\[
 \n g_{L^\infty_\tau H^1}+\sqrt\nu\n g_{L^2_\tau H^2}
 \le C\big(\delta_a+e\sqrt\nu\n g_{L^2_\tau H^2}+\nu^{-1/2}\N\big).
\]
Absorb the terms with $e$ and return to $\zeta=J^{-1}g$ as in Step 3 there.

\textbf{Proof of \eqref{Q:lemA2}.} By the identity on \pP{p.~339} and Lemma 23.3,
\[
 |A\Div(CR)|_B\la|\Div R|_B+e|R|_B,\qquad
 \n{\Div(JR_3)}_2\la\n{\Div R_3}_2+e\n{R_3}_2 .
\]
Since $V$, $P$ and $D_1$ are solenoidal, $\Div R=\av(V\cdot\nabla V_h)$ and
$\Div R_3=\av(V\cdot\nabla V_3)$, and both expand bilinearly.

\emph{Packet square.} Only $P_r\pa_rP$ has a large derivative, and it has size
$\lam^2\lam^{-1}$. All terms, and the stresses, are bounded with envelope.
Their cost is $C\eps^2\lam^{-1/2}$.

\emph{Mixed terms.} They are supported in $K$, where the radial weights are bounded.
By (23.3), at each time $\n{D_1}_X$ controls $(1,\Omega)D_1$,
$(1,\Omega)\pa_zD_1$, $(1,\Omega)\Omega D_{1,h}$ and $\Omega D_{1,3}$ in
$L^2(K\times\TT_{L_z})$, and $\n{\nabla D_1}_X$ controls $(1,\Omega)\pa_rD_1$.
Put the packet factor in $L^\infty$. In $L^2_\tau$ the costs divided by $\eps$ are
\begin{align*}
 (D_1)_r\pa_rP:&\quad C\lam^{-1}\n{(1,\Omega)(D_1)_r}_{L^2_{\tau,K,z}}
      \le C\lam^{-1}\Z(D_1),\\
 P_r\pa_rD_1:&\quad C\lam^2\n{\nabla D_1}_{L^2_\tau X}\le C\lam^{1/2}\Z(D_1),\\
 \text{tangential terms and stresses}:&\quad
      C\lam^{-1/2}\sup\nolimits_\tau\n{D_1}_X\le C\lam^{-1/2}\Z(D_1).
\end{align*}
\emph{Terms quadratic in $D_1$.} Lemma 23.7 and the bound for $|R|_B$ on
\pP{p.~339}, applied to $D_1$, give $CF_0[D_1]F_1[D_1]$ at each time. Its
$L^2_\tau$ norm is at most $C\nu^{-1/2}\Z(D_1)^2$. The factors $e^{b\tau}$ and
$e^{2b\tau}$ in $\Z$ and the packet envelope supply the stated weights. $\square$
\psec{Q}{Appendix B}{Subtracting a flat field in the solution's own coordinates}

Let the physical flow be smooth on $[0,t_1]$, with coordinates starting at the
identity, $T=\tau(t_1)$ and $e=E_1(T)$ small enough for Propositions 1.5, 16.1
and Lemmas 20.8, 22.4. Put $S=S_c+S_m+\Q(V,V)$.
Let $\Psi\in C_\tau H^2\cap H^1_\tau L^2$ on $[0,T]$ be solenoidal with zero
axial mean, zero trace and finitely many axial frequencies. Assume that
$G_\Psi=(\pa_\tau+\mathcal A_\tau)\Psi$ has $\Y(G_\Psi)<\infty$.
Write $D_\Psi=V-\Psi$ and $f=\Pi_\tau S-G_\Psi$.

\textbf{Lemma B.} \emph{With $C$ depending only on $L_z$ and $K$,}
\begin{equation}\label{Q:lemB}
 \Z(D_\Psi)\le C\big(\n{D_\Psi(0)}_{H^2}+\lam^{-3/2}\Y(f)\big).
\end{equation}
\emph{The same holds after restricting $D_\Psi$ and $f$ to any set of axial
frequencies. The norm $\Z(D_\Psi)$ on $[0,T']$ is continuous in $T'\in[0,T]$ and
equals $\n{D_\Psi(0)}_X$ at $T'=0$.}

\textbf{Step 1. The equation.} By \pP{p.~348},
$V\in C_\tau H^2\cap L^2_\tau H^3$ and $\pa_\tau V\in L^2_\tau H^1$. Step 3 of
Lemma C.11 shows that the left side of (23.7) for smooth approximate
coordinates converges to $S$ in $L^2_\tau H^1$. The same convergences identify
the limit with the left side for the true coordinates, so (23.7) holds for
almost every $\tau$. By Lemma 20.8, $\Pi_\tau$ is bounded on $L^2$ and on $Y$,
annihilates $H\nabla p$ and fixes solenoidal fields with zero normal trace, in
particular $\pa_\tau V$. Hence $(\pa_\tau+\mathcal A_\tau)V=\Pi_\tau S$ and
\[
 (\pa_\tau+\mathcal A_\tau)D_\Psi=f\quad\text{in }L^2(D\times\TT_{L_z})
 \text{ for almost every }\tau .
\]
The approximate coordinates are not used again. In particular $\Psi$ is
always evaluated at the coordinate time $\tau$ of the solution.

\textbf{Step 2. Identification.} Since $B_\tau D_\Psi\in L^2_\tau L^2$, we have
$\mathcal A_\tau D_\Psi=B_\tau D_\Psi+H\nabla q$ with $q\in L^2_\tau L^2$ of mean zero.
Also $\Y(f)<\infty$, because $S\in L^2_\tau H^1$ and $\n\cdot_Y\la\n\cdot_{H^1}$
by the slice estimate in Lemma 23.1. Thus $D_\Psi$ solves the problem of
Proposition 16.1 with force $f$, in its uniqueness class
$C_\tau L^2\cap L^2_\tau H^1_0$. The coordinates are admissible there by the
proof of Proposition 1.5. So $D_\Psi$ is the solution constructed in \CMWZ, and
(16.2) bounds the first two terms of $\Z(D_\Psi)$.

\textbf{Step 3. The annular term.} For an axial frequency of absolute value $L$
let $D_L$, $f_L$ be the modes and
$h_L=\n{D_L(0)}_{H^2}+\nu^{-1/2}\n{e^{2b\tau}f_L}_{L^2_\tau Y}$.

If $\nu L^2\le2$, then $D_L$ is the solution in Lemma 22.4, with coefficients
and force extended as on \pP{p.~321}. The last term of (20.6) gives
$L\n{e^{2b\tau}\Phi_L}_{L^2_\tau Z}\la h_L$. Here
$\Phi_L=-ir(D_L)_r$ and $\n{\Phi}_Z=\n{w(1,\Omega,Lr)\Phi}_2$. Since $r$ is bounded
below on $K$ and $L\ge2\pi/L_z$,
\[
 \n{e^{2b\tau}(1,\Omega,L)(D_L)_r}_{L^2_\tau L^2(K)}\le C_Kh_L .
\]
If $\nu L^2>2$, then (23.3) bounds $(1,\Omega,L)(D_L)_r$ in $L^2(K)$ by
$C\n{D_L}_X$, and $\n{D_L}_X\le\sqrt\nu L\n{D_L}_X\le\sqrt\nu\n{\nabla D_L}_X$.
Use (21.3) with exponent $2b$. Squaring and summing over frequencies as on
\pP{p.~321} proves \eqref{Q:lemB}, also for restricted sets of frequencies.
No limit is taken in the annular norm.

\textbf{Step 4. Continuity.} We have $D_\Psi\in C_\tau H^2$ and
$\n\cdot_X\la\n\cdot_{H^2}$, so the running supremum is continuous. The other two
terms are $L^2$ norms in time of functions that are square integrable on
$[0,T]$ by Steps 2--3. $\square$

\textbf{Application.} Take $\Psi=\eps v+\eps^2U$. The field $U$ is smooth, supported
in $K$ and zero for $\tau\le1$. The seed belongs to $H^2\cap H^1_0$ and is solenoidal,
which is the domain of $\mathcal A_0$ by Lemma 20.8. Hence
$v=e^{-\tau\mathcal A_0}\hh\in C_\tau H^2$ and
$\pa_\tau v=-\mathcal A_0v\in C_\tau L^2$, with no further compatibility condition.
By \eqref{Q:mismatch} and $\Y(F)\la\lam^{-1/2}$, $\Y(G_\Psi)$ is finite. Then
$D_\Psi=R_v$ in Section 7, and its odd frequencies give $D_o$ in Section 8.

\suppart{L}{L}{One packet in an annulus: amplitudes up to $\nu^{2/3}$}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\dd}{}\renewcommand{\dd}{\,d}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert #1\rVert}
\providecommand{\grad}{}\renewcommand{\grad}{\nabla}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\dt}{}\renewcommand{\dt}{\partial_t}
\providecommand{\R}{}\renewcommand{\R}{\mathbb R}
\providecommand{\TT}{}\renewcommand{\TT}{\mathbb T}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\B}{}\renewcommand{\B}{\mathcal B}
\providecommand{\N}{}\renewcommand{\N}{\mathcal N}
\providecommand{\E}{}\renewcommand{\E}{\mathcal E}
\providecommand{\sstar}{}\renewcommand{\sstar}{s_*}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\Om}{}\renewcommand{\Om}{\mathcal O}
\providecommand{\normt}{}\renewcommand{\normt}[1]{\n{#1}_{L^2_{t,r}}}
\providecommand{\Hs}{}\renewcommand{\Hs}{\mathcal H}
\providecommand{\Ker}{}\renewcommand{\Ker}{\mathcal K}
\providecommand{\Y}{}\renewcommand{\Y}{\mathcal Y}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\M}{}\renewcommand{\M}{\mathcal M}
\providecommand{\D}{}\renewcommand{\D}{\mathcal D}
\providecommand{\F}{}\renewcommand{\F}{\mathcal F}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\ne}}
\providecommand{\ang}{}\renewcommand{\ang}{\partial_\theta}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\ee}{}\renewcommand{\ee}{\mathrm e}
\providecommand{\co}{}\renewcommand{\co}{\mathcal C}
\psec{L}{1}{Result}

The setting is that of \prt{Q}: the no-slip pipe problem of Chen, Masmoudi, Wei and
Zhang (\href{https://arxiv.org/abs/2612.46348v1}{\CMWZ, v1}) on $D\times\TT_{L_z}$ with force $4\nu e_3$,
base $W=1-|x|^2$, axial average $\av$, and the fixed smooth seed $\hh$ of axial frequency $\ell$ supported in
an annulus. Let $v$ be the flat linear solution from $\hh$, $(m_2,p_2)$ its zero-data quadratic mean,
$p=\av u_3-W$, and $\lam=\nu^{1/3}$.

\textbf{Theorem 1} (conditional on the inputs from \CMWZ{} listed below). \emph{There are $c,C,\nu_0>0$, depending on the
seed and the period, such that for $0<\nu\le\nu_0$ and $|\eps|\le c\,\nu^{2/3}$ the solution from $We_3+\eps\hh$ is global
and strong, and}
\begin{equation}\label{L:main}
 \boxed{\displaystyle \sup_{t\ge0}\n{p(t)-\eps^2p_2(t)}_{L^2(D)}\le C|\eps|^4\nu^{-8/3}.}
\end{equation}
In \prt{Q} this was shown for $|\eps|\le c\nu^{5/6}$.

\textbf{Corollary} (two-sided bound, under the same conditions). \emph{Fix a small $s>0$ as in \mref{Proposition}{prop:limit}. There are $c_*,\nu_1>0$ and $C_*\ge1$ such that for $0<\nu\le\nu_1$ and
$0<|\eps|\le c_*\nu^{2/3}$}
\begin{equation}\label{L:two}
 C_*^{-1}\eps^2\nu^{-4/3}\le\n{p(s/\nu)}_{L^2(D)}\le\sup_{t\ge0}\n{p(t)}_{L^2(D)}\le C_*\eps^2\nu^{-4/3},
\end{equation}
\begin{equation}\label{L:full}
 \sup_{t\ge0}\n{u(t)-We_3}_{L^2(D\times\TT_{L_z})}\simeq|\eps|+\eps^2\nu^{-4/3}.
\end{equation}
\emph{At $t_s=s/\nu$ the departure is an axial mean flow up to a small relative error:}
\begin{equation}\label{L:dir}
 \n{u(t_s)-We_3-p(t_s)e_3}_{L^2(D\times\TT_{L_z})}\le C_*\big(\nu+\nu^{4/3}|\eps|^{-1}e^{-\beta s/(2\sqrt\nu)}\big)\n{p(t_s)e_3}_{L^2(D\times\TT_{L_z})},
\end{equation}
\emph{with $\beta$ from Section 2. In particular the relative error is $O(\nu)$ when $|\eps|\ge\nu^K$ for a fixed $K$.}
\emph{If also $\eps\nu^{-2/3}\to0$, then $p(s/\nu)/(\eps^2\nu^{-4/3})$ converges strongly in $L^2(D)$ to the nonzero limit of $\nu^{4/3}p_2(s/\nu)$ in \mref{Proposition}{prop:limit}.}

The proof is at the end of Section 13. At $\eps=c_0\nu^{2/3}$, $0<c_0\le c_*$, the departure stays above a positive constant as $\nu\to0$. For $\eps=o(\nu^{2/3})$ it tends
to zero. For this family $\nu^{2/3}$ is therefore the exact scale at which the departure stops being small. The solution stays global and the
departure at the top of the range is a small constant. This is not a statement about transition to turbulence, nor about other data.

\textbf{Inputs from \CMWZ.} The linear evolution estimates (Sections 13, 14, 17--22 there), the coordinate estimates (Section 23,
Appendix C) and the continuation theory (Lemmas 23.1, 23.12, 23.13, Appendix D). The statements are used as given there. One step inside a proof, Step 2 of \pP{Lemma 19.3}, is used with the correction noted in Section 6.

\textbf{Changes compared with \prt{Q}.} Three estimates there are too weak at $\eps\sim\lam^2$.
\begin{itemize}
\item \emph{Feedback} (Sections 3--7). The term $D_r\pa_rP$ now costs $\eps\lam^{-2}$ instead of $\eps\lam^{-5/2}$, uniformly in all modes.
\item \emph{Mean flow} (Sections 9--10). The packet square and the cross term $\av(D_r\pa_rP)$ are estimated after
integration in time. The mean has size $\eps^2\lam^{-1}$ instead of $\eps^2\lam^{-2}$.
\item \emph{Coordinates} (Section 11). The time derivative of the mean is no longer needed.
\end{itemize}

For sources with one derivative in the scalar equations we use the uniform estimates of \pP{Proposition 14.6, Lemmas 14.15, 19.3,
19.4}.
\psec{L}{2}{Norms and the general linear estimate}

Use the notation of \prt{Q}, Section 2 and \pP{Section 23}: the coordinates $(\eta,a)$, $B,A,J,C,G,H$, $e=E_1$, the spaces
$X,Y$ at $s=1/2$, $\mathcal Y(f)=\n{e^{2b\tau}f}_{L^2_\tau Y}$, $b=\beta\sqrt\nu$ with $\beta$ small, and a closed annulus $K$
whose interior contains the support of the seed. Let $\Lambda=(1-\ang^2-\pa_z^2)^{1/2}$ and
$T_*=\nu^{-1/2}$. For an axial frequency $l$, $L=|l|$, let $\Phi=-irV_r$ and, as in \pP{(20.6)},
\[
 \mathcal G_l(V)=\nu\n{\nabla_lV}_X+\nu\min(1,\nu L^2)^{1/3}\n{\nabla_l^2V}_Y+\sqrt\nu L\n{\Phi}_Z ,\qquad \mathcal G^2=\sum_l\mathcal G_l^2 .
\]
For solenoidal $V$ with zero trace and zero axial mean on $[0,T]$ put
\[
 y(V)=\n{\Lambda^{1/2}\nabla V_r}_{L^2([0,T]\cap[0,T_*];L^2(K\times\TT))},\quad
 N(V)=\sup_\tau e^{b\tau}\n V_X+\nu^{-1/2}\n{e^{2b\tau}\mathcal G(V)}_{L^2_\tau}+y(V).
\]
Then $\mathcal Z(V)\la N(V)$ for the norm $\mathcal Z$ of \prt{Q}, since $L\n\Phi_Z$ controls $(1,\ang,\pa_z)V_r$ on $K$.
For the \emph{flat} evolution let $N_0(V)$ be the same quantity with the exponents $2b$, $4b$ in place of $b$, $2b$, with the
weight $e^{4b\tau}$ also in $y$, and without the restriction $\tau\le T_*$.
Write $L_\tau=\pa_\tau+\mathcal A_\tau$, $\mathcal A_\tau=\Pi_\tau B_\tau$ as in \prt{Q}, Section 5. The index $0$ denotes flat coefficients.

\textbf{Proposition 2.} \emph{Let $V(0)\in H^2\cap H^1_0$ be solenoidal with zero axial mean.}

\emph{(i) If $(\pa_\tau+\mathcal A_0)V=\Pi_0f$, then $N_0(V)\le C(\n{V(0)}_{H^2}+\nu^{-1/2}\n{e^{4b\tau}f}_{L^2_\tau Y})$.}

\emph{(ii) If $e\le k_0$ and $L_\tau V=\Pi_\tau f$ on $[0,T]$, then $N(V)\le C(\n{V(0)}_{H^2}+\nu^{-1/2}\mathcal Y(f))$.}

\textbf{Proof.} All terms except $y$ are \pP{Lemma 22.4} for $\nu L^2\le2$ and \pP{(21.2)--(21.3)} for $\nu L^2>2$. In the
second case $L\n\Phi_Z\la\n V_X$ gives $\sqrt\nu L\n\Phi_Z\la\nu L\n V_X\la\nu\n{\nabla_lV}_X$. It remains to bound $y$.
For a mode $(n,l)$ let $p=(n^2+l^2)^{1/2}$. Since $\n{\Lambda^2\nabla V_r}_{L^2(K)}\la\n{\nabla V}_X$,
\begin{equation}\label{L:highp}
 y(V)\la\lam^{3/2}\n{\nabla V}_{L^2_\tau X}=\nu^{1/2}\n{\nabla V}_{L^2_\tau X}\quad\text{on the modes with }p\ge\lam^{-1}.
\end{equation}
This covers $\nu L^2>2$. Let $\nu L^2\le2$. In the flat case and for $n\ne0$, \pP{Lemma 19.4} bounds
$\sqrt L\,\n{e^{4b\tau}\sqrt\kappa D_k\Phi}_{L^2_\tau L^2(dr)}$, $\kappa^2=n^2+L^2r^2$, $D_k=(\pa_r,\kappa/r)$. Since $V_r=i\Phi/r$ and
$\kappa\simeq p$ on $K$, this controls $y$. For $n=0$ use Step 4 of the proof of \pP{Lemma 18.2}. This proves (i).
In (ii) restrict to $\tau\le T_*$, where all exponential weights are bounded. There $V$ is the flat solution with force
$\Pi_\tau f+(\mathcal A_0-\mathcal A_\tau)V$. By \pP{(20.8)} the last term is at most $Ce\,\mathcal G(V)$ in $Y$, so its $L^2_\tau Y$ norm is
$\la\nu^{1/2}N'$, where $N'$ is the part of $N$ already bounded. Now apply (i). $\square$
\psec{L}{3}{Packet feedback: statement and the line problem}

Fix $c_1>0$ and put $E_1=e^{-c_1(\lam\tau)^3}$, $\varphi=\ell(z-\tau W)$. In the applications $c_1$ is strictly smaller than
$\frac43\ell^2r^2$ on $K$. Then the packet envelope $E=\exp(-\frac43\ell^2r^2(\lam\tau)^3)$ is $E_1$ times a factor that is bounded on $K$
with its $r$-derivatives. This factor is put into $\alpha$.

\textbf{Theorem 3.} \emph{Let $f=\pn\big(\tau E_1e^{\pm i\varphi}\alpha\,g\,\mathsf e\big)$, where $\mathsf e\in\{e_\theta,e_z\}$, $g$ is a scalar with zero
axial mean and $\alpha(\tau,r,\theta)$ is a trigonometric polynomial in $\theta$ of fixed degree with coefficients supported in a compact
subset of the interior of $K$, bounded together with one $r$-derivative. Then the flat solution with force $f$ and zero data satisfies}
\begin{equation}\label{L:fb}
 N_0(V)\le C\lam^{-2}\,y_0(g),\qquad y_0(g)=\n{\Lambda^{1/2}\nabla g}_{L^2_\tau L^2(K\times\TT)} .
\end{equation}

\emph{The same holds with the right side replaced by}
\begin{equation}\label{L:expl}
 C\int_0^\infty(1+\tau)\n{e^{4b\tau}\mathbf a}_{H^1}d\tau+C\lam^{-1/2}\n{e^{4b\tau}\mathbf a}_{L^2_\tau L^2}
 \quad\text{\emph{for }}f=\Re(e^{ij\varphi}\mathbf a),
\end{equation}
\emph{$j\ne0$ a fixed integer, $\mathbf a$ a vector field independent of $z$, supported in $K$ as above, with boundedly many angular modes.}

Proposition 2 alone gives $\lam^{-3/2}\n{\tau E_1}_\infty=\lam^{-5/2}$ in \eqref{L:fb}. We prove \eqref{L:fb} and mark the changes for \eqref{L:expl}, where $p$ is
bounded and no high modes occur.
Only finitely many modes of $g$ enter a given mode $(n,l)$ of $V$, so it suffices to treat one pair of modes and sum squares. Let
$(n',l')$ be the mode of $g$, $l'=l\mp\ell\ne0$, so that $|l'|\ge2\pi/L_z$, and let $\Gamma_0$ denote its part of $y_0(g)$. Then $p\simeq p'$. On the modes with $p\ge\lam^{-1}$,
\[
 \n f_{L^2_\tau Y}\la\lam^{-1}p\n g_{L^2_\tau L^2}\la\lam^{-1}p^{-1/2}\Gamma_0\le\lam^{-1/2}\Gamma_0 ,
\]
and Proposition 2 gives \eqref{L:fb}. \emph{From now on $p\le\lam^{-1}$, hence $\nu p^2\le\lam$.} All time norms below carry the weight
$e^{\gamma\tau}$, $\gamma=4b\le c\sqrt{\nu L}$. It is absorbed by halving $c_1$.

\textbf{The line problem.} Let first $n\ne0$. In the scalar unknowns of \pP{(14.7)}, with
\[
 W=T\Phi,\quad T=\pa_r^2+(r^{-1}-2L^2r\kappa^{-2})\pa_r-k^2,\quad k=\kappa/r,
\]
a force $f=(f_r,f_\theta,f_z)$ gives the vorticity source $-(g_1'+g_2)$, where
\[
 g_1=nf_\theta+lrf_z,\qquad g_2=b_1g_1-irk^2f_r,\qquad b_1=r^{-1}-2L^2r\kappa^{-2},
\]
and the toroidal source $\chi_f=(lrf_\theta-nf_z)/\kappa^2$ \pP{Lemma 14.5, Step 4}. In the variable $\varrho=r^2$ the base flow is linear, $W=1-\varrho$. The source becomes
$-(\pa_\varrho f_1+f_2)$ with $f_1=2rg_1$ and $f_2=(b_1-r^{-1})g_1-irk^2f_r$. In \eqref{L:fb} $f_r=0$ and
\[
 f_i=p\,\tau E_1e^{\pm i\ell\tau\varrho}G_i(\tau,\varrho),\qquad \int p\,\big(p^2\n{G_i}^2+\n{\pa_\varrho G_i}^2\big)d\tau\la\Gamma_0^2 ,
\]
up to a unimodular function of time, and the coefficients are bounded with their derivatives on $K$, uniformly in $n,l$. In \eqref{L:expl} $p$ is bounded and $|f_1|+|f_2|\la|\mathbf a|$.
Let $w$ solve on the whole line $\varrho\in\R$
\[
 \pa_\tau w+il(1-\varrho)w-\nu(\pa_\varrho^2-p^2)w=-(\pa_\varrho f_1+f_2),\qquad w(0)=0 .
\]
Let $\xi$ be dual to $\varrho$. The transport moves frequencies along $\xi=\zeta+l\tau$, with $\zeta$ fixed. Put $R^2=p^2+\xi^2$,
$u_\zeta(\tau)=e^{\gamma\tau}|\hat w(\tau,\zeta+l\tau)|$ and $[w]^2=\int\big(\sup_\tau u_\zeta^2+\int\nu R^2u_\zeta^2d\tau\big)d\zeta$.
\psec{L}{4}{The bound on the line and its consequences}

\textbf{Lemma 4.} $[w]\le C\lam^{-2}\Gamma_0$.

\textbf{Proof.} On a line, $u'\le-(\nu R^2-\gamma)u+h$ with $h=e^{\gamma\tau}(|\xi||\hat f_1|+|\hat f_2|)$. The set $\{\nu R^2<2\gamma\}$ is an interval of
length at most $C(\gamma/\nu)^{1/2}/L$, and $\gamma(\gamma/\nu)^{1/2}\la\nu^{1/4}$. So the growth is bounded and
$\sup u+(\int\nu R^2u^2)^{1/2}\la\int h\,d\tau$. The phase in $f_i$ shifts the frequency: $|\hat f_i|=p\tau E_1|\hat G_i(\tau,q)|$ with
$q=\xi\mp\ell\tau=\zeta+l'\tau$, $|\xi|\le|q|+\ell\tau$. Let $\Gamma(\zeta)^2=\sum_i\int p(p^2+q^2)|\hat G_i(\tau,q)|^2d\tau$, so that $\int\Gamma^2d\zeta\la\Gamma_0^2$. Since
\begin{equation}\label{L:res}
 \int_\R\frac{d\tau}{p^2+(\zeta+l'\tau)^2}=\frac{\pi}{p|l'|},
\end{equation}
Cauchy--Schwarz gives
\begin{align*}
 \int p\,\tau^2E_1|\hat G_1|\,d\tau&\la p\,\lam^{-2}(p|l'|)^{-1/2}p^{-1/2}\,\Gamma\la\lam^{-2}\Gamma,\\
 \int p\,\tau E_1|q||\hat G_1|\,d\tau&\la p\,\n{\tau E_1}_{L^2}p^{-1/2}\,\Gamma\la p^{1/2}\lam^{-3/2}\Gamma\le\lam^{-2}\Gamma,\\
 \int p\,\tau E_1|\hat G_2|\,d\tau&\la\lam^{-1}\Gamma .
\end{align*}
Square and integrate in $\zeta$. $\square$

For \eqref{L:expl} simply $[w]\la\int e^{\gamma\tau}\n{(\pa_\varrho f_1,f_2)}_{L^2}d\tau\la\int(1+\tau)e^{\gamma\tau}\n{\mathbf a}_{H^1}d\tau$.

The first line is where smoothness of $g$ is used. The force of one time peaks at the time when $\xi=0$, and \eqref{L:res} prevents peaks of
different times from adding up.

\textbf{Consequences.} Let $\mathfrak n$ be $\lam^{-2}\Gamma_0$, or the right side of \eqref{L:expl}. All norms are in $L^2_\tau$ with weight $e^{\gamma\tau}$, unless a supremum is indicated.
\begin{align}
 &\sup_\tau\n w_{L^2(\R)}+\sqrt\nu\n{(\pa_\varrho,p)w}+(\nu L)^{1/4}\n w\la\mathfrak n,\label{L:c1}\\
 &(Lp)^{1/2}\n w_{L^2_\tau H^{-1}_p}\la\mathfrak n,\qquad \n g_{H^{-1}_p}^2:=\int|\hat g|^2R^{-2}d\xi,\label{L:c2}\\
 &\textstyle\n{\int w\,\psi\,d\varrho}_{L^2_\tau}\la L^{-1/2}\n\psi_{H^1(\R)}\,\mathfrak n\quad\text{for fixed }\psi(\varrho).\label{L:c3}
\end{align}
In \eqref{L:c1} only the third term needs a proof. If $|\xi|\ge(L/\nu)^{1/4}$ then $(\nu L)^{1/2}\le\nu R^2$. The remaining times form a set of
length $2(L/\nu)^{1/4}/L$, which contributes $C\nu^{1/4}L^{-1/4}\sup u^2$. For \eqref{L:c2} use \eqref{L:res} with $l$ in place of $l'$. For \eqref{L:c3}
bound the integral by $(\int|\hat w|^2(1+\xi^2)^{-1}d\xi)^{1/2}\n\psi_{H^1}$ and use the same integral with $1$ in place of $p$.

The estimate \eqref{L:c3} replaces the trivial bound $\n w_{L^2_\tau}\n\psi$, which loses $(\nu L)^{-1/4}$. It is what allows the
wall correction without any loss.
\psec{L}{5}{The clamped field}

Let $s=1/2$, $\n u_s^2=\int_0^1|u|^2dr$, $\mathsf J(u)=\n{\sqrt\kappa D_ku}_s$ and, as in \pP{Section 14},
\[
 \mathsf M(W,\Phi)=(\nu L)^{1/4}\n W_s+\sqrt\nu\n{kW}_s+\nu^{5/6}L^{2/3}\n{W'}_s+\sqrt L\,\mathsf J(\Phi).
\]
\textbf{Step 1. Localization.} Take $\chi\in C_c^\infty(K)$ equal to one near the support of $\alpha$, $W_1=\chi w$, and let $\Phi_1$ solve $T\Phi_1=W_1$,
$\Phi_1(1)=0$. Then $\n{\mathsf M(W_1,\Phi_1)}_{L^2_\tau}\la\mathfrak n$. For the first three terms use \eqref{L:c1}, $k\simeq p$ on $K$ and
$\nu^{5/6}L^{2/3}\la\sqrt\nu$. For the last one, the duality in Step 1 of the proof of \pP{Lemma 14.2} gives
\[
 \mathsf J(\Phi_1)\la\sup_{\mathsf J(\psi)\le1,\ \psi(1)=0}\Big|\int_0^1W_1\bar\psi\,\kappa\,dr\Big|
 \la\n w_{H^{-1}_p}\sup\n{\chi\kappa\psi}_{H^1_p}\la p^{1/2}\n w_{H^{-1}_p},
\]
and \eqref{L:c2} applies. Since $\chi=1$ where the source lives,
\begin{equation}\label{L:W1}
 (\pa_\tau+ilW-\nu T)W_1=-(g_1'+g_2)+\rho_1,\qquad \rho_1=\nu\big[\chi(\pa_\varrho^2-p^2)w-T(\chi w)\big].
\end{equation}
Write $\rho_1=\rho_{11}'+\rho_{12}$. Then $\n{(\rho_{11},\rho_{12}/k)}_s\la\nu\n{(\pa_\varrho,p)w}$. So $\rho_1$ is a \emph{rough} source in the sense of
\pP{Lemma 14.5}, and $\nu^{-1/2}\n{(\rho_{11},\rho_{12}/k)}_{L^2_\tau L^2_s}\la\mathfrak n$ by \eqref{L:c1}.

\textbf{Step 2. No slip.} By Step 1 of the proof of \pP{Lemma 14.3}, $m:=\Phi_1'(\tau,1)=\int_0^1aW_1h\,dr$ with $a=p^2r/\kappa^2$ and a fixed
function $h$, $Th=0$, which is $O(e^{-c'p})$ with any number of derivatives on the support of $\chi$, since this support stays away
from the wall. So $m=\int w\psi\,d\varrho$ with $\n\psi_{H^3}\la e^{-cp}$, and \eqref{L:c3} bounds $\n m_{L^2_\tau}$. For $m_\tau$ insert the equation of $w$ and
integrate by parts. The transport and viscous terms have the form \eqref{L:c3}, and the source costs
$e^{-cp}\n{(f_1,f_2)}_{L^2_\tau L^2}\la e^{-c'p}\mathfrak n$. Since $m(0)=0$,
\[
 \n{m}_{H^1_\tau(\R)}\la e^{-c'p}\,\mathfrak n\qquad(m=0\text{ for }\tau<0).
\]
Let $U_b$ be the wall layer of \pP{Lemma 14.4} on the line $\Re z=-\gamma$ and $V_b=T_D^{-1}U_b$. Define
$\widehat{W_2}=-\hat m\,U_b/V_b'(1)$, $\Phi_2=T_D^{-1}W_2$. By \pP{(14.5)}, $\mathsf M(\widehat{W_2},\widehat{\Phi_2})\la B|\hat m|$. From the definition of $B$,
$\nu\le1$ and $L\le p$ one finds $B\la p^{5/2}(1+|\omega|)^{3/4}$. Hence $\n{\mathsf M(W_2,\Phi_2)}_{L^2_\tau}\la\mathfrak n$. The support in $\tau\ge0$ is \pP{Lemma 17.4}.
The pair $(W_s,\Phi_s)=(W_1+W_2,\Phi_1+\Phi_2)$ solves \eqref{L:W1}, vanishes for $\tau<0$ and is clamped, $\Phi_s(1)=\Phi_s'(1)=0$. Altogether
\begin{equation}\label{L:Ws}
 \n{\mathsf M(W_s,\Phi_s)}_{L^2_\tau}\la\mathfrak n .
\end{equation}
This pair does not contain the curvature term of \pP{(14.7)}. That term and the viscous coupling are added in Section 6, by solving one
forced problem for the velocity.
\psec{L}{6}{Curvature, coupling and the end of the proof for $n\ne0$}

\textbf{Lemma 5.} \emph{Let $H=-\pa_r^2-r^{-1}\pa_r+k^2+P_*$ on $(0,1)$ with $k^2\ge L^2+r^{-2}$, $P_*\ge0$, and let $c(r)>0$ satisfy
$|c'|\le\frac12kc$ and be comparable to a constant on annuli of bounded ratio. If $(\pa_\tau+ilW+\nu H)u=F$, $u(\tau,1)=0$, $u(0)=0$ and
$0\le\gamma\le c_0\sqrt{\nu L}$, then in $L^2(r\,dr)$}
\[
 \sup_\tau e^{\gamma\tau}\n{cu}+\sqrt\nu\,\n{e^{\gamma\tau}cD_ku}_{L^2_\tau}\le C\int e^{\gamma\tau}\n{cF}d\tau .
\]
\textbf{Proof.} By Minkowski's inequality it suffices to treat $F=0$ with data $u_0$. Testing with $c^2u$ gives
$\frac{d}{d\tau}\n{cu}^2+\frac{2\nu}C\n{cD_ku}^2\le0$, because
$\Re(Hu,c^2u)\ge\n{(cu)'}^2+\int(k^2-|c'/c|^2)|cu|^2$. Step 1 of the proof of \pP{Lemma 19.1} uses only the two assumptions on the
weight and gives $\sqrt{\nu L}\,\n{cu}\le C\n{c(\nu H+iy)u}$ for $y=l(\xi-r^2)$, $\xi\in\R$. Put $\mu=\sqrt{\nu L}$. Let $\vartheta(\tau)$ be a smooth cutoff, zero for $\tau\le1/(2\mu)$ and one for $\tau\ge1/\mu$, and let
$a_R=e^{\gamma\min(\tau,R)}$, so that $0\le a_R'\le\gamma a_R$. For fixed parameters $\n{cu}$ decays exponentially by the energy inequality, since $k\ge L>0$.
So $v=\vartheta a_Ru$, extended by zero, has $cv\in L^2_\tau L^2$, and its Fourier transform in time exists without any assumption on $e^{\gamma\tau}u$. It solves the
equation with source $\vartheta'a_Ru+\vartheta a_R'u$. By Plancherel's theorem,
\[
 \mu\,\n{cv}_{L^2_\tau L^2}\la\n{\vartheta'a_Rcu}_{L^2_\tau L^2}+\gamma\n{cv}_{L^2_\tau L^2}\la\mu^{1/2}\n{cu_0}+\gamma\n{cv}_{L^2_\tau L^2}.
\]
For small $c_0$ the last term is absorbed. Let $R\to\infty$ and add the interval $\tau\le1/\mu$. Hence $\n{e^{\gamma\tau}cu}_{L^2_\tau}\la\mu^{-1/2}\n{cu_0}$. Inserted into the energy identity for
$e^{\gamma\tau}u$ this pays for the term $2\gamma\n{e^{\gamma\tau}cu}^2_{L^2_\tau}$. $\square$

\textbf{Step 3. Toroidal scalar of the clamped field.} Let $S$ be as in \pP{(14.7)} and let $\Omega_a=o_1+o_2$ solve, with zero data and trace,
\[
 (\pa_\tau+ilW-\nu S)o_1=\chi_f,\qquad(\pa_\tau+ilW-\nu S)o_2=-2in\kappa^{-2}\Phi_s .
\]
The norm of \pP{Section 19} is
$\mathcal O(o)=L\n{\kappa^2o}_{L^\infty L^2_s}+\sqrt\nu L\n{\kappa^2D_ko}_{L^2L^2_s}+\nu^{5/6}L^{5/3}\n{r\kappa So}_{L^2L^2_s}$.
Since $\Phi_s(1)=0$, \pP{Lemma 19.3} gives $\mathcal O(o_2)\la\sqrt L\,\n{\mathsf J(\Phi_s)}_{L^2_\tau}\la\mathfrak n$. (In Step 2 of its proof the factor
$\nu^{2/3}L^{4/3}$ has to be replaced by $\nu^{2/3}L^{7/3}$. The lemma is unchanged.) For $o_1$ use Lemma 5 for
$u=\kappa o_1$ with $c=\kappa r^{-1/2}$, where $|rc'/c|=|L^2r^2\kappa^{-2}-\frac12|\le\frac12$. Since $|\kappa^2\chi_f|\le\kappa|f|$, the first two
terms are bounded by
\[
 CLp\int\n{f}_{L^2}d\tau\la Lp\,\n{\tau E_1}_{L^2_\tau}p^{-3/2}\Gamma_0\la p^{1/2}\lam^{-3/2}\Gamma_0\le\mathfrak n .
\]
For the third, Step 3 of the proof of \pP{Lemma 19.1} gives $\nu\n{r\kappa So_1}\la\n{r\kappa\chi_f}$ in $L^2_\tau L^2_s$. So this term costs at most
$\nu^{-1/6}L^{5/3}\n{f}_{L^2_\tau L^2}\la\lam^{-1/2}p^{5/3}\lam^{-1}p^{-3/2}\Gamma_0\le\mathfrak n$. In the case of \eqref{L:expl}, $p$ is bounded and the same lines
give $\int\n{\mathbf a}d\tau$ and $\lam^{-1/2}\n{\mathbf a}_{L^2_\tau L^2}$.

\textbf{Step 4. Curvature and coupling.} Let $V$ be the solution in Theorem 3, with scalars $\Phi,W_V=T\Phi,\Omega$, and let $V_a$ be the
no-slip field with scalars $\Phi_s,\Omega_a$. Put $c=4n^2/\kappa^2$. Let $V_r$ be the causal solution with zero data of the time-dependent system
\pP{(14.7)} with the sources
\begin{equation}\label{L:Vr}
 \rho_1+2\nu nl\,T\Omega_a+ilc\,\Phi_s\ \text{ in the first equation},\qquad 2\nu nl\,\kappa^{-4}W_s\ \text{ in the second}.
\end{equation}
It exists by the argument in Step 2 of the proof of \pP{Lemma 19.4}. For fixed parameters the sum of these sources comes from a velocity force in
$e^{-\gamma\tau}L^2_\tau Y$ \pP{Lemma 14.5, Step 4}, and \pP{Lemma 19.12} gives the causal solution. For the uniform bound treat
$ilc\,\Phi_s$ separately. It vanishes at the wall, and multiplication by $c$ is bounded in $\mathsf J$. The other sources are rough. By Step 1 of
the proof of \pP{Lemma 14.15}, \eqref{L:Ws}, Step 3 and the bound for $\rho_1$, their rough norm is $\la\nu^{1/2}\mathfrak n$ in $L^2_\tau$. Apply
\pP{(14.13)} at almost every frequency of the line $\Re z=-\gamma$ and Plancherel's theorem. With $N_{\rm tor}(\Omega)=\sqrt\nu\,L\,\n{\kappa^2D_k\Omega}_s$, as in \pP{Section 14.4},
\[
 \n{\mathsf M(W_r,\Phi_r)+N_{\rm tor}(\Omega_r)}_{L^2_\tau}\la\mathfrak n+|n|^{-1}\sqrt L\,\n{\mathsf J(c\,\Phi_s)}_{L^2_\tau}\la\mathfrak n .
\]
The hypotheses of (14.13) hold at these frequencies. The rough norm is finite, and by \pP{Lemma 19.12} the transform of $V_r$ is the solution of \pP{Lemma 14.5}. By \eqref{L:Ws}
the functions $W_s,W_s',kW_s$ lie in $L^2_s$. So $W_s\in H^1(D)$ with the angular factor. For $n\ne0$ the operator $T$ is elliptic on the disk with smooth coefficients, hence
$\Phi_s\in H^3(D)$. So $ilc\,\Phi_s$ has zero trace and finite $\mathsf J$ norm, and the solution with this source is regular as required in \pP{Proposition 14.6}.

Both $V$ and $V_a+V_r$ vanish for $\tau<0$. Their extensions by zero have no impulse at $\tau=0$, because all data vanish, and their transforms solve
\pP{(14.7)} with the same sources at almost every frequency, where all scalars lie in $H^1(D)$. By the uniqueness in Step 3 of the proof of \pP{Lemma 19.4}, $V=V_a+V_r$. Hence
\begin{equation}\label{L:pol}
 \n{\mathsf M(W_V,\Phi)+N_{\rm tor}(\Omega)}_{L^2_\tau}\la\mathfrak n .
\end{equation}
The causality of a separate curvature response is never used. Inside the proof of \pP{(14.13)} the curvature problem is solved without the viscous
coupling, at one frequency at a time. That solution exists, because the clamped problem for $(\nu T-Q)T-ilc$ is Fredholm
of index zero from $H^4\cap H^2_0$ to $L^2$ in the angular mode $n$: it differs from $\nu\Delta^2$ by terms of order at most three with smooth coefficients. Its kernel is
trivial by \pP{Proposition 14.6}.

\textbf{Step 5. Supremum in time.} All integrals start at $\tau=0$. The function $\Omega-o_1$ has zero data and the sources
$-2in\kappa^{-2}\Phi$ and $2\nu nl\,\kappa^{-4}W_V$. By \pP{Lemmas 19.3, 19.1} and \eqref{L:pol},
$\mathcal O(\Omega-o_1)\la\sqrt L\,\n{\mathsf J(\Phi)}_{L^2_\tau}+\sqrt\nu\,\n{kW_V}_{L^2_\tau L^2_s}\la\mathfrak n$. So $\mathcal O(\Omega)\la\mathfrak n$.

Let $\rho=\min(1,p(1-r))$. By \eqref{L:c1}, $\sup_\tau\n{\rho W_1}_s\la\mathfrak n$. The difference $\Delta=W_V-W_1=T\phi$, $\phi=\Phi-\Phi_1$, solves
\[
 (\pa_\tau+ilW-\nu T)\Delta+ilc\,\Phi=-\rho_1-2\nu nl\,T\Omega .
\]
By the end of the proof of \pP{Lemma 19.5}, $\rho\Delta$ is continuous in $L^2_s$ and vanishes at $\tau=0$.
Test with $\rho^2r^{-2s}\kappa^2\Delta$ in $r\,dr/\kappa^2$ as in Steps 1--3 there. For the curvature write $\Phi=\phi+\Phi_1$. The part with $\phi$ is
bounded there by $CL\n{k\phi}_s\n{\phi'}_s$. In the part with $\Phi_1$ one integration by parts gives at most $CL\n{D_k\Phi_1}_s\n{D_k\phi}_s$. There is no
boundary term because $\rho(1)=0$. With $G_t$ the rough norm of the right side,
\[
 \sup_\tau\n{\rho\Delta}_s^2\la\int_0^\infty\big(\nu\n{k\Delta}_s^2+\gamma\n{\Delta}_s^2+L\n{D_k\phi}_s^2+L\n{D_k\Phi_1}_s^2+\nu^{-1}G_t^2\big)d\tau\la\mathfrak n^2 .
\]
\textbf{Step 6. Velocity.} By \pP{Lemma 19.7}, $\n V_X\la\n{\rho W_V}_s+L\n{\kappa^2\Omega}_s$. By \pP{(5.15), (5.16)},
$L\n\Phi_Z\la\sqrt L\,\mathsf J(\Phi)$ and $\kappa\simeq p$ on $K$, the other terms of $N_0(V)$ are bounded by
$\n{\mathsf M(W_V,\Phi)}_{L^2_\tau}+\mathcal O(\Omega)$. So $N_0(V)\la\mathfrak n$. This proves Theorem 3 for $n\ne0$.
\psec{L}{7}{Axisymmetric modes, and the moving coefficients}

\textbf{The case $n=0$.} Write $V=(i\psi,v_\theta,V_z)$, $B=\pa_r^2+r^{-1}\pa_r-k^2$, $k^2=r^{-2}+L^2$, and use \pP{Lemma 13.1}:
$w_0:=B\psi$ solves the same transport--diffusion equation with source $il^2f_r-lf_z'$ and \emph{no curvature term}, and $v_\theta$ has source $f_\theta$.

\emph{Meridional part.} The source is $-(\pa_\varrho f_1+f_2)$ with $f_1=2rlf_z$, $f_2=-lr^{-1}f_z-il^2f_r$, so Sections 3 and 4 apply. Put $W_1=\chi w$ and $\psi_1=B_D^{-1}W_1$. In place of $\mathsf M$ use the norms of \pP{Corollary 13.5}.
With $m=r^{1/2}(1+Lr)^{1/2}$ one has $|m'/m|\le0.6\,k$, so testing $B\psi_1=W_1$ with $m^2\psi_1$ gives the bound of Step 1 for the last of these norms. The slope is
$m_b:=\psi_1'(1)=\int W_1\,I_1(Lr)I_1(L)^{-1}r\,dr$, again with an exponentially small smooth kernel. Let $w_b$ be its homogeneous wall correction,
$\hat w_b=-\hat m_b\,b_0/M_b$. It costs at most $CL^{1/2}(1+|\omega|)^{3/4}|\hat m_b|$ by Steps 1--2 of the proof of \pP{Corollary 13.5}. Here $m_b\in H^1_\tau(\R)$ vanishes for
$\tau<0$, as in Section 5, so $w_b$ is causal by Step 2 of the proof of \pP{Lemma 18.2}. The supremum follows
from Step 4 there, applied to $w_b$, which solves the homogeneous equation and vanishes at $\tau=0$ by Step 3 there.

Define $\rho_1=\rho_{11}'+\rho_{12}$ as in \eqref{L:W1} with $B$ in place of $T$. Then
\[
 (\pa_\tau+ilW-\nu B)(W_1+w_b)=il^2f_r-lf_z'+\rho_1 .
\]
Add the solution $V^c$ of the flat no-slip problem with zero data and force $f^c_z=\rho_{11}/l$, $f^c_r=-\rho_{12}/(il^2)$. Its scalar source is
$il^2f^c_r-l(f^c_z)'=-\rho_1$, so the sum has the required source, zero data and no slip. It is the meridional part of $V$. The $Y$ norm of $f^c$ is at most
$C\n{(\rho_{11},\rho_{12}/k)}_s$, and Proposition 2(i) gives $N_0(V^c)\la\mathfrak n$.

\emph{Swirl.} Apply Lemma 5 with $c=(1+Lr)^2r^{-1/2}$. With $x=Lr$ the condition $|c'|\le\frac12kc$ reads $(3x-1)^2\le(1+x)^2(1+x^2)$, and
$(1+x)^2(1+x^2)-(3x-1)^2=x\big(x^3+2x^2-7x+8\big)\ge0$ for $x\ge0$. This controls all terms of $N_0$ away from the axis by
$C\int p^2\n{f_\theta}d\tau\la p^{1/2}\lam^{-3/2}\Gamma_0$, except the Hessian, which follows from \pP{Lemma 13.6} as in Step 3 of Section 6. Near the axis $f_\theta=0$. A cutoff
there produces the source $-\nu[B,\chi_0]v_\theta$, whose cost by \pP{Lemma 18.3} is $\la\sqrt\nu\,\n{(1+Lr)D_kv_\theta}$ on an annulus,
already bounded. This completes the proof of Theorem 3. $\square$

\textbf{Proposition 6.} \emph{Let $e\le k_0$ and $L_\tau V=\Pi_\tau f$, $V(0)=0$, on $[0,T]$.}

\emph{(i) If $f=\pn(1_{\tau\le T_*}\tau E_1e^{\pm i\varphi}\alpha D_r\mathsf e)$ with $\alpha,\mathsf e$ as in Theorem 3 and $D$ solenoidal with zero axial
mean and trace, then $N(V)\le C\lam^{-2}N(D)$.}

\emph{(ii) If $f=\Re(e^{ij\varphi}\mathbf a)$ is as in \eqref{L:expl} and $\mathbf a$ has size $C(\lam+(1+\tau)^{-1})$ in $H^1$ times a packet
envelope, then $N(V)\le C\lam^{-1}$.}

\textbf{Proof.} (i) The part of $f$ in the modes with $p\ge\lam^{-1}$ costs $\lam^{-3/2}\lam^{-1/2}y(D)$ by Section 3 and Proposition 2(ii). For the rest
let $V_0$ be the flat solution. Theorem 3 gives $N_0(V_0)\la\lam^{-2}y(D)$. Write $f=\Pi_0f+\nabla q_0$. Since $\Pi_\tau H\nabla q_0=0$ and
$\Pi_\tau$ fixes solenoidal fields with zero normal trace,
\[
 L_\tau(V-V_0)=\Pi_\tau\big[(I-H)\nabla q_0\big]+(\mathcal A_0-\mathcal A_\tau)V_0 .
\]
By \prt{Q}, (5) the coefficient $I-H$ is at most $Ceh^{3/4}$, $h=\nu\tau$, as a multiplier on $Y$. Since $h^{3/4}\tau E_1\la\lam^{1/2}$ and $\mathcal Z(D)$ controls $(1,\ang,\pa_z)D_r$ on
$K$, the first force costs $Ce\lam^{1/2}\mathcal Z(D)$ in $\mathcal Y$, so $Ce\lam^{-1}N(D)$ after Proposition 2(ii). By \pP{(20.8)} the second is at most
$Ce\,(s^{3/4}+s)\mathcal G(V_0)$ in $Y$, $s=\sqrt\nu\,\tau$. The difference between the weights of $N_0$ and $N$ absorbs the polynomial, so its $\mathcal Y$ norm is
$\la e\nu^{1/2}N_0(V_0)$ and its response $\la eN_0(V_0)$.

(ii) The integral in \eqref{L:expl} is $\la\int(1+\tau)(\lam+(1+\tau)^{-1})\tilde E\,d\tau\la\lam^{-1}$, where $\tilde E$ is an envelope, and the second term is $\la\lam^{-1/2}$. The force
$(I-H)\nabla q_0$ costs $Ce\,\lam^{-3/2}\n{h^{3/4}\mathbf a}\la e$. The other term is as in (i). $\square$
\psec{L}{8}{The fluctuation}

Use the equation of \prt{Q}, Sections 7--8, $L_\tau V=\Pi_\tau[\mathcal LV+\mathcal Q(V,V)]$, the packet $P$, the second harmonic $U$ with pressure $\pi_a$ and source $F$ of \prt{Q}, Sections 3--4.
Let $\delta$ be the $H^2$ size of a perturbation of the data with axial period $2\pi/\ell$. Set
\[
 V=\eps P+\eps^2U+D,\qquad D_1=\eps^2U+D,\qquad N=N(D),
\]
and measure the mean $(d,\zeta)$ \emph{without the time derivative}:
\[
 M=\sup_\tau I_s(d)+\sqrt\nu\,\n{B_s(d)}_{L^2_\tau}+\sup_\tau\n\zeta_{H^1}+\sqrt\nu\,\n\zeta_{L^2_\tau H^2}.
\]
Only these norms and $e$ enter the product estimates of \pP{Lemma 23.6} and \prt{Q}, Section 6.

\textbf{Lemma 7.} \emph{Let $e\le k_0$. Then}
\begin{align*}
 N\le C\big\{&\delta+\eps\lam+\eps^2\lam^{-1}+\eps^3\lam^{-3}+\eps\lam^{-2}N+\lam^{-3}(\eps^2\lam^{-1}+N)^2\\
 &+(\nu e+M)\big[\eps\lam^{-2}+\lam^{-3}(\eps^2\lam^{-1}+N)\big]\big\}.
\end{align*}
\textbf{Proof.} $D(0)$ has $H^2$ size $\delta$, and $D$ solves $L_\tau D=\Pi_\tau f$, where $f$ collects the following sources. The response to a
source with $\mathcal Y$ norm $Y_0$ is $\la\lam^{-3/2}Y_0$ by Proposition 2(ii). Lemma B of \prt{Q} identifies $D$ with the solution to which this applies.
\[
\begin{array}{l|l|l}
 \text{source}&\mathcal Y\text{ norm}&\text{response}\\ \hline
 -\eps L_\tau P&\eps\lam^{5/2}&\eps\lam\\
 \eps^2(\mathcal Q(P,P)-F)&\eps^2\lam^{1/2}&\eps^2\lam^{-1}\\
 2\eps\mathcal Q(P,D),\text{ term }D_r\pa_rP&\text{--}&\eps\lam^{-2}N\ \ \text{(Proposition 6(i))}\\
 2\eps\mathcal Q(P,D),\text{ other terms}&\eps\lam^{-1/2}\mathcal Z(D)&\eps\lam^{-2}N\\
 2\eps^3\mathcal Q(P,U)&\eps^3\lam^{-3/2}&\eps^3\lam^{-3}\\
 \mathcal Q(D_1,D_1)&\lam^{-3/2}\mathcal Z(D_1)^2&\lam^{-3}(\eps^2\lam^{-1}+N)^2\\
 \mathcal L(\eps P)+\mathcal LD_1&(\nu e+M)(\eps\lam^{-1/2}+\lam^{-3/2}\mathcal Z(D_1))&\text{last line of the lemma}\\
 -\eps^2(L_\tau U-\Pi_\tau F)&\text{--}&\eps^2\lam^{-1}\ \ \text{(Proposition 6(ii))}
\end{array}
\]
The entries without comment are \prt{Q}, (5)--(10) and $\mathcal Z(U)\la\lam^{-1}$. Three rows need an explanation.

\emph{Row 3.} The coefficient in $\mathcal Q$ is $J/a=1+O(eh^{3/4})$, and the error costs $\eps e\lam^{1/2}\mathcal Z(D)$. In $\pa_rP$ the large part is
$\Re(2i\ell r\tau e^{i\varphi}(0,B_0,C_0))$. The rest is bounded with envelope and belongs to row 4. Times $\tau>T_*$ contribute $O(e^{-c\nu^{-1/2}})$.

\emph{Row 5.} In $\mathcal Q(P,U)$ the largest terms are $U_r\pa_rP$ and $P_z\pa_zU$, of size $\lam^{-1}$ with envelope, since $U_r=O(1)$ and $U_z=O(\lam^{-1})$.

\emph{Row 8.} With $B_f$ the flat operator, \prt{Q}, Section 4 gives $(\pa_\tau+B_f)U+\nabla\pi_a-F=r_U=\Re(e^{2i\varphi}\mathbf a_U)$, and there
\begin{equation}\label{L:rU}
 |\mathbf a_U|+|\pa_r\mathbf a_U|\la(\lam+(1+\tau)^{-1})\tilde E
\end{equation}
with harmonics $|m|\le2$ in $\theta$. Hence $L_\tau U-\Pi_\tau F=\Pi_\tau[r_U+(H-I)\nabla\pi_a+(B_\tau-B_f)U]$. By Proposition 6(ii) the first term has response
$\la\lam^{-1}$. In \prt{Q} it was only bounded by $\mathcal Y(r_U)\la1$, which costs $\lam^{-3/2}$. The other two have $\mathcal Y$ norm $\la e\lam$, because
$\nabla\pi_a=O(1)$, $\nu\nabla^2U=O(1)$ with envelope and the coefficients are $O(eh^{3/4})$. $\square$

The bound \eqref{L:rU} follows from the construction in \prt{Q}, Section 4.
\psec{L}{9}{The mean flow: statement and the packet square}

\textbf{Lemma 8.} \emph{Let $e\le k_0$. Then}
\[
 M\le C\big\{\delta+\eps^2\lam^{-1}+\eps\lam^{-2}N+\lam^{-3}(\eps^2\lam^{-1}+N)^2+(e+\nu^{-1}M)M\big\}.
\]
In \prt{Q} the packet square alone costs $\eps^2\lam^{-2}$ and the third term is $\eps\lam^{-5/2}N$.

\textbf{Proof.} By Step 1 of the proof of \pP{Lemma 23.9}, $d$ solves on $D$, with zero trace and $\Div d=0$,
\[
 \pa_\tau d-\nu\Delta d+\nabla\pi=-a^{-1}A\Div(CR)+(I-G/(aJ))\nabla\pi+\text{terms bounded by }C(\nu e+I_s(d))B_s(d),
\]
$R=\av(V_h\otimes V_h)$. Expand $V=\eps P+D_1$. Since $P$ has axial frequencies $\pm\ell$ and $U$ has $\pm2\ell$, $\av(P\otimes U)=0$. In the cross
terms $D_1$ may be replaced by $D$. Split the right side as $s_1+s_2+s_3$,
\begin{align*}
 s_1&=-\eps^2\Div\av(P_h\otimes P_h),&
 s_2&=-1_{\tau\le T_*}\,\eps\,\av\big(D_r\Re(2i\ell r\tau e^{i\varphi}B_0)\big)e_\theta ,
\end{align*}
and $d=v_1+v_2+v_3$ with $v_3(0)=d(0)$, where $v_i$ solves the constant coefficient Stokes problem with force $s_i$ and has pressure
$\nabla\pi_i=(I-\Pi)(s_i+\nu\Delta v_i)$. Here $\Pi$ is the Leray projection on the disk, which is bounded in the norm $A_s$ by Step 2 of the proof of
\pP{Lemma 23.8}. Write $M(\cdot)$ for the two terms with $d$ in $M$, applied to one of the $v_i$.

\textbf{The part $v_1$.} The solenoidal part of $s_1$ is smooth in space with size $\eps^2\tilde E$ and vanishes near the wall. Indeed, write it as
$\nabla^\perp\psi$ with $\psi=0$ on $r=1$. Then $\Delta\psi=\varpi$, where $\varpi$ is the curl of $s_1$. It is smooth, supported in $K$, and has only the harmonics
$0,\pm1$ in $\theta$, because $P_h$ has the harmonics $0$ and $1$. For affine $h$ the integral $\int_D\varpi h\,dx$ vanishes, since $\nabla\nabla^\perp h=0$ and the stress has compact support.
For $r$ beyond $K$ this gives $r\psi_0'(r)=\int_0^r\varpi_0s\,ds=0$ and $\psi_{\pm1}(r)=\frac12(r-r^{-1})\int_0^1\varpi_{\pm1}s^2\,ds=0$. So $\psi=0$ there.
Hence $M(v_1)\la\eps^2\lam^{-1}$, because the force is integrated in $L^1_\tau$.

\textbf{The part $v_3$.} By \pP{Lemma 23.8}, $M(v_3)+\nu^{-1/2}\n{A_s(\nabla\pi_3)}_{L^2_\tau}\la\delta+\nu^{-1/2}\n{A_s(s_3)}_{L^2_\tau}$.
The contributions to the right side are:
\begin{itemize}
\item $D_1\otimes D_1$: $\nu^{-1}\mathcal Z(D_1)^2$ by \pP{Lemma 23.7}. This is the fourth term of the lemma.
\item Cross terms other than $s_2$: $\nu^{-1/2}\eps\lam^{-1/2}\mathcal Z(D)=\eps\lam^{-2}\mathcal Z(D)$ by \prt{Q}, Appendix A.
\item Coefficient errors in $s_1$ and $s_2$: $\eps^2e\lam^{-1}$ and $\eps e\lam^{-1}\mathcal Z(D)$, by $|J/a-1|\la eh^{3/4}$ and
$|DC|\la eh^{1/2}$ in the norms of \prt{Q}, (5).
\item Terms with $d$: $\nu^{-1/2}(\nu e+\sup I_s(d))\n{B_s(d)}_{L^2_\tau}\la(e+\nu^{-1}M)M$.
\item Pressure: $I-G/(aJ)=O(eh^{3/4})$. For $i=1,2$ insert the formula for $\nabla\pi_i$. The parts $\nu\Delta v_i$ cost $CeM(v_i)$. The parts
$(I-\Pi)s_i$ cost $Ce\nu^{-1/2}\n{h^{3/4}A_s(s_i)}_{L^2_\tau}\la e(\eps^2\lam^{-1/2}+\eps\lam^{-1}\mathcal Z(D))$. The part with $\pi_3$ is absorbed for small $k_0$.
\end{itemize}
All of these are allowed in the lemma. It remains to show
\begin{equation}\label{L:v2}
 M(v_2)\le C\eps\lam^{-2}N(D).
\end{equation}
This term alone carries the loss $\lam^{-1/2}$ if $s_2$ is estimated in $L^2_\tau$.
\psec{L}{10}{The cross term in the mean flow}

\textbf{Integration in time.} Let $I_j=[j/\lam,(j+1)/\lam)$, $E_j=e^{-c_2j^3}$, $G_j(\tau)=\int_{j/\lam}^\tau s_2$ for $\tau\in I_j$. Then
\begin{equation}\label{L:G}
 \sup_{I_j}\n{(1,\ang)(1,\nabla)G_j}_2\la\eps\lam^{-2}E_jN,\qquad
 \sup_{I_j}\n{(1,\ang)\nabla^2G_j}_2\la\eps\lam^{-3}E_jN .
\end{equation}
\textbf{Proof.} Only the axial modes $\pm\ell$ of $D_r$ matter. Fix an angular mode, let $p'$ be the size of its frequency and put $\varrho=r^2$. Then
$s_2=\eps\tau E_1e^{\mp i\ell\tau\varrho}g\,e_\theta$ for $\tau\le T_*$ and $s_2=0$ later, up to unimodular factors of time. Here $g$ is $D_r$ times a smooth cutoff and the
factor $E/E_1$ of Section 3, which is bounded with two $r$-derivatives. In Fourier variables in $\varrho$,
$|\hat s_2(\tau,\xi)|=\eps\tau E_1|\hat g(\tau,q)|$, $q=\xi\pm\ell\tau$.
The supremum over $I_j$ is taken in each mode, and then the squares are summed.

\emph{Modes $p'\le\lam^{-1}$.} For fixed $\xi$, \eqref{L:res} and Cauchy--Schwarz give, with $\Gamma(\xi)^2=\int p'(p'^2+q^2)|\hat g(\tau,q)|^2d\tau$,
\[
 \int_{I_j}\tau^{1+i}E_1|\hat g|d\tau\la\lam^{-1-i}E_jp'^{-1}\Gamma,\qquad
 \int_{I_j}\tau^{1+i}E_1|q||\hat g|d\tau\la\lam^{-3/2-i}E_jp'^{-1/2}\Gamma ,
\]
and $\n\Gamma_{L^2_\xi}\la y(D)$. Let $m\le2$ be the number of gradients in \eqref{L:G}. An angular derivative costs $p'$. By $|\xi|\le|q|+\ell\tau$ and
$\pa_r=2r\pa_\varrho$, a radial derivative gives a factor $\tau$ or falls on $g$. Let $i$ radial derivatives give $\tau$ and let $a$ derivatives be angular.
\begin{itemize}
\item None falls on $g$: then $a\le1+m-i$, and the cost is $\eps E_j\lam^{-1-i}p'^{\,a-1}\la\eps E_j\lam^{-1-m}$.
\item One falls on $g$: then $a\le m-i$, and the cost is $\eps E_j\lam^{-3/2-i}p'^{\,a-1/2}\la\eps E_j\lam^{-1-m}$.
\end{itemize}
Both use $p'\le\lam^{-1}$. This is \eqref{L:G} except for $m=2$ with both radial derivatives on $g$. For that part use
\begin{equation}\label{L:O}
 \n{\Lambda\pa_r^2D_r}_{L^2(K)}+\n{\Lambda^2\nabla D_r}_{L^2(K)}+\n{\Lambda^3D_r}_{L^2(K)}\la\n{\nabla D}_X ,
\end{equation}
so that it costs $\eps\n{\tau E_1}_{L^2(I_j)}\nu^{-1/2}\mathcal Z(D)=\eps\lam^{-3}E_j\mathcal Z(D)$. In \eqref{L:O} only the first term is not immediate. Differentiate
$\pa_rD_r=-r^{-1}(D_r+\ang D_\theta)-\pa_zD_z$ once in $r$. On $K$ the norm $\n{\nabla D}_X$ controls $\Lambda^2\nabla D_h$ and
$\Lambda\pa_z\nabla D_z$.

\emph{Modes $p'\ge\lam^{-1}$.} By \eqref{L:O}, $j'\le3$ derivatives of $g$, at most two of them radial, cost $p'^{\,j'-3}\n{\nabla D}_X$. A derivative of the phase costs
$C\tau$, which is $\la p'$ after a change of the constant in $E_1$. With each factor in $L^2(I_j)$, all parts with $j'$ derivatives in total cost
$\eps\lam^{-3}E_jp'^{\,j'-3}\mathcal Z(D)\le\eps\lam^{-j'}E_j\mathcal Z(D)$. Here $j'\le1+m$. $\square$

\textbf{A compactly supported replacement.} On $I_j$ let $v$ solve the Stokes problem with force $s_2$ and $v=0$ at the left end. On $\R^2$ let $\psi=(2\pi)^{-1}\log|x|*\operatorname{curl}G_j$,
so that $G_j=\nabla\phi+\nabla^\perp\psi$. Then $\psi$ is the convolution of $G_j$ with a kernel of size $C|x|^{-1}$. This kernel is integrable on bounded sets, so
$\n\psi_{L^2(D)}\la\n{G_j}_2$. All derivatives of $\psi$ are Fourier multipliers applied to $G_j$ and its derivatives, and the rotation generator for vector
fields commutes with the map: with $J_0(G_1,G_2)=(-G_2,G_1)$, $\ang\psi=\Delta^{-1}\operatorname{curl}\big((\ang-J_0)G_j\big)$. The term with $J_0$ has no derivative and is also controlled by
\eqref{L:G}. Let $\chi_1$ be a radial cutoff, one near the support of $s_2$ and supported in the interior of a slightly larger annulus in $D$. The field
$G^c=\nabla^\perp(\chi_1\psi)$ is solenoidal with compact support in $D\setminus\{0\}$ and satisfies \eqref{L:G}. Then $z=v-G^c$ vanishes initially and at the wall and
\[
 \pa_\tau z-\nu\Delta z+\nabla\pi'=\nu\Delta G^c+\nabla^\perp\big((1-\chi_1)\psi_\tau\big).
\]
In the norm $\nu^{-1/2}\n{A_s(\cdot)}_{L^2(I_j)}$ the first force costs
$\nu^{1/2}\lam^{-1/2}\eps\lam^{-3}E_jN=\eps\lam^{-2}E_jN$. In the second, $\psi_\tau=\Delta^{-1}\operatorname{curl}s_2$ is evaluated at a fixed distance from the support of $s_2$, where the
kernel is smooth. Writing $e^{i\ell\tau\varrho}=(i\ell\tau)^{-1}\pa_\varrho e^{i\ell\tau\varrho}$ and integrating by parts in $\varrho$ removes the factor $\tau$. So this force is at most
$C\eps E_1\n{D_r}_{H^1(K)}$ with all derivatives and costs $C\eps\lam^{-3/2}E_jy(D)$. By \pP{Lemma 23.8} the norm $M(z)$ on $I_j$ is $\la\eps\lam^{-2}E_jN$. The same holds for $G^c$ by \eqref{L:G},
since $I_j$ has length $\lam^{-1}$.

\textbf{After $I_j$.} The field continues as a solution of the homogeneous Stokes problem whose value at the end of $I_j$ has $I_s$ norm
$\la\eps\lam^{-2}E_jN$. The proof of \pP{Lemma 23.8} uses the data only through $\n{w\nabla b(0)}_2$ for $b=v$ and $b=(\ang-J_0)v$, which
$I_s(v(0))$ controls by \pP{(23.6)}. So $M$ of the continuation has the same bound. Sum over $j$. This proves \eqref{L:v2}.

\textbf{The axial component.} $J\zeta$ solves a heat equation with zero wall values and force $-(J/a)\Div(JR_3)$, $R_3=\av(V_hV_3)$, plus terms bounded by
$C\nu e\n{J\zeta}_{H^2}$. Use the same three parts. No projection occurs, so for the second part subtract $\int_{j/\lam}^\tau s_2$ itself, which has compact
support in $D$. This proves Lemma 8. $\square$
\psec{L}{11}{The coordinates without the time derivative of the mean}

\textbf{Lemma 9.} \emph{If $e\le k_0$, then $e\le C\nu^{-1}M+Ce^2$.}

In \pP{(23.14)} the norm $E_2$ contains $\nu^{-1/2}\n{A_s(\pa_\tau d)}_{L^2_\tau}$, which for the packet square is only $O(\eps^2\lam^{-2})$.

\textbf{Proof.} With $\alpha=a-1$ and $\mathcal T$ as in \pP{Section 23} the linearized coordinate system is
\[
 \eta_\tau-\nu\Delta\eta=2\nu[\mathcal T\Div\eta+(\Div\eta(0)+\alpha)y]-Cd/a+R_*,\qquad
 \alpha_\tau+4\nu(\Div\eta(0)+\alpha)=q_* ,
\]
with the quadratic terms $R_*,q_*$ of Step 1 of the proof of \pP{Lemma 23.10}. Let $\Theta$ solve
\[
 \Theta_\tau-\nu\Delta\Theta=Cd/a,\qquad \Theta=0\ \text{ for }\tau=0\text{ and for }r=1 .
\]
Let $\Xi$ be the energy solution of $\Xi_\tau-\nu\Delta\Xi=\nu\Delta(Cd/a)$ with zero data and zero wall values. Since $d$ vanishes on the wall, the integral
$\int_0^\tau(\Xi+Cd/a)$ solves the problem for $\Theta$. So it equals $\Theta$, and $\Theta_\tau=\Xi+Cd/a$, $\nu\Delta\Theta=\Xi$. No wall value of $\Delta(Cd/a)$ is needed, and no
time derivative of $d$ enters the bound. The first estimate in \pP{Lemma C.2} gives
\[
 \sup_\tau I_s(\Xi)+\sqrt\nu\,\n{B_s(\Xi)}_{L^2_\tau}\la\sqrt\nu\,\n{A_s(\Delta(Cd/a))}_{L^2_\tau}\la(1+e)M .
\]
For the last step use $\sqrt\nu\,\n{A_s(D^2C)}_{L^2_\tau}\la e$ from Step 3 of the proof of \pP{Lemma 23.10} and the sup norm of $d$. So $\Theta_\tau$ has
the same bound. The elliptic estimates in Step 4 of the proof of \pP{Lemma C.2}, applied to $\Delta\Theta=\nu^{-1}\Xi$, control
three and four derivatives of $\Theta$. Altogether $E_1[\Theta]\le C\nu^{-1}M$, where $E_1[\Theta]$ collects the terms of $E_1$ with $\eta$.

The pair $(\eta',\alpha)$, $\eta'=\eta+\Theta$, solves the linearized system with $-Cd/a$ removed and with
\[
 f'=R_*-2\nu[\mathcal T\Div\Theta+\Div\Theta(0)y],\qquad q'=q_*+4\nu\Div\Theta(0),\qquad f'(0)=0,\ q'(0)=0 .
\]
Apply \pP{(23.13)}. By \pP{Proposition C.1 and Lemma C.11} it holds for energy solutions that have the time traces of \pP{Lemma C.8} and $A_s$ of the second time derivative in
$L^2_\tau$. For $\eta$ both are shown in the proof of \pP{Lemma 23.10}. For $\Theta$ fix $\nu$ and write $H^j_w$ for the weighted spaces of \pP{Lemma C.8}. Since $E_2$ is finite, $F=Cd/a$
lies in $H^1_\tau L^2_w\cap L^2_\tau H^2_w$ with its rotation. So does $\Xi$, because $\Xi_\tau=\nu\Delta(\Xi+F)$. The trace embedding in the proof of \pP{Lemma C.8} puts both in $C_\tau H^1_w$.
Hence $\Theta_\tau=\Xi+F\in C_\tau H^1_w$, $\Theta\in C_\tau H^3_w$ by the elliptic estimate for $\nu\Delta\Theta=\Xi$, and $A_s(\Theta_{\tau\tau})\in L^2_\tau$. Also $\Theta$ and $\Theta_\tau$ vanish on
the wall. Only the finiteness of $E_2$ is used here.

Since $\mathcal T$ costs one derivative and the value at the center is controlled as in Step 1 of the proof of \pP{Lemma 23.10}, the terms with $\Theta$ cost $CE_1[\Theta]$. By Step 2 there, $R_*$ and $q_*$ cost
$Ce^2$. Hence $e\le E_1[\Theta]+E_1(\eta',a)\le C\nu^{-1}M+Ce^2$. $\square$

\psec{L}{12}{Closing the estimates}

Take $0<\eps\le c\lam^2$ (translate in $z$ for the other sign) and $\delta\le c_1\min(\eps^2\lam^{-1},\eps^3\lam^{-3},\eps^4\lam^{-5})$. As in \prt{Q}, Section 12 the error of size $\delta$ has the axial period
$2\pi/\ell$ of the seed, so all frequencies are multiples of $\ell$. Bootstrap
\begin{equation}\label{L:boot}
 N\le K_N\eps\lam,\qquad M\le K_M\eps^2\lam^{-1},\qquad e\le K_e\eps^2\lam^{-4}\ (\le K_ec^2).
\end{equation}
Insert this in Lemmas 7--9 and use $\eps\lam^{-2}\le c$:
\begin{align*}
 N&\le C\eps\lam\,\big[1+c+c^2+cK_N+c(1+K_N)^2+c^2(K_e+K_M)(2+K_N)\big],\\
 M&\le C\eps^2\lam^{-1}\big[1+K_N+(1+K_N)^2+c^2(K_e+K_M)K_M\big],\qquad
 e\le C\eps^2\lam^{-4}\big[K_M+c^2K_e^2\big].
\end{align*}
Choose first $K_N=4C$, then $K_M$, then $K_e$, and finally $c$ small. All three bounds improve.

\textbf{Continuation.} This is as in \prt{Q}, Section 12, with three points to check.
\begin{itemize}
\item \emph{Start.} By \pP{Lemma 23.1}, $N+M+\nu e\la\delta$ at $\tau=0$. By the choice of $\delta$ this is strictly inside \eqref{L:boot} for small $c_1$.
\item \emph{Continuity in the endpoint.} $e$ and the suprema are continuous by \pP{Lemma C.8 and p.~348} and \prt{Q}, Lemma B. The other terms of $N$ and $M$
are $L^2$ norms in time of square integrable functions.
\item \emph{Extension.} Step 1 of the proof of \pP{Lemma 23.12} needs only $\int_0^T\n u_\infty^2d\tau<\infty$ for fixed $\nu$, which follows from finite $E_3$ and
$M$. Step 2 needs only that $e$ is small, which holds for small $c$. Neither step needs a bound for $\pa_\tau d$ or a small $E_3/\nu$.
\end{itemize}
So the solution is global and \eqref{L:boot} holds for all times. Nonsmooth compatible data are treated as in \prt{Q}, Section 12. The restarts
there keep the period $2\pi/\ell$ by uniqueness.
\psec{L}{13}{The fourth-order remainder}

We repeat \prt{Q}, Sections 8--11 with the better bounds. By Section 12, $\mathcal Z(D_1)\la\eps\lam$, $M\la\eps^2\lam^{-1}$, $e\la\eps^2\lam^{-4}$.

\textbf{Parity.} Split $V=V_e+V_o$ into even and odd multiples of $\ell$. The even part of $D$ is driven by $\eps^2$ rows 2 and 8 of the table in Section 8, by
$2\eps\mathcal Q(P,D_{\rm odd})$, by $\mathcal Q(D_1,D_1)$ and by $\mathcal LV_e$. Since $N(D_{\rm odd})\la\eps\lam$, this gives
\[
 N(D_{\rm even})\la\eps^2\lam^{-1},\qquad \mathcal Z(V_e)\la\eps^2\lam^{-1}.
\]
Let $v=P+E_f$ be the flat linear solution, $\mathcal Z(E_f)\la\lam$, and $D_o=V_o-\eps v$. By \prt{Q}, (7), $\mathcal Y(L_\tau v)\la e\lam^{5/2}$. So
\begin{align*}
 N(D_o)&\la\delta+\eps e\lam+(\nu e+M)(\eps\lam^{-2}+\lam^{-3}\eps\lam)+\eps\lam^{-2}N(D_{\rm even})+\eps^3\lam^{-3}+\lam^{-3}\eps\lam\,\mathcal Z(V_e)\\
 &\la\eps^3\lam^{-3}.
\end{align*}
\textbf{Stresses.} Let $\mathcal S(f)=\av(f\otimes f_h)$. Odd--even products average to zero. With $\int\n v_2d\tau\la\lam^{-1}$ and the weight $e^{b\tau}$ on the squares,
\begin{align*}
 \n{\mathcal S(V)-\eps^2\mathcal S(v)}_{L^1_\tau L^1}&\la\eps\lam^{-1}\eps^3\lam^{-3}+\lam^{-3/2}\big(\eps^6\lam^{-6}+\eps^4\lam^{-2}\big)\la\eps^4\lam^{-4},\\
 \n{\mathcal S(V)-\eps^2\mathcal S(v)}_{L^2_\tau L^2}&\la\lam^{-3/2}\big(\eps^4\lam^{-3}+\eps^6\lam^{-6}+\eps^4\lam^{-2}\big)\la\eps^4\lam^{-9/2}.
\end{align*}
Passing to physical points and times costs $C\eps^2e\lam^{1/8}$ and $C\eps^2e\lam^{-1/2}$ by \prt{Q}, Sections 9--10, which is $\la\eps^4\lam^{-4}$ and $\la\eps^4\lam^{-9/2}$. So both bounds
hold for $q=\pn u$ in physical variables. For the divergence of the stress,
\[
 \int\n{\Div\mathcal S(q)}_2dt\la\eps^2\lam^{-1}+\eps\,\n{\tau E_1}_{L^2_\tau}\mathcal Z(D)+b^{-1/2}\nu^{-1/2}\mathcal Z(D_1)^2+\eps\lam^{-1}\mathcal Z(D)\la\eps^2\lam^{-1},
\]
the four terms being the packet square, $D_r\pa_rP$, the square of $D_1$ and the tangential cross terms.

\textbf{Means.} Let $m=\av u_h$ and $\mathcal N(f)=\sup_t\n f_2+\sqrt\nu\n{\nabla f}_{L^2_tL^2}$. As in \prt{Q}, Section 11,
\begin{align*}
 \mathcal N(m)&\la\delta+\eps^2\lam^{-1},&\mathcal N(p)&\la\eps^2\lam^{-4},&
 \n{m\otimes m}_{L^1_tL^1}&\la\eps^4\lam^{-5},&\n{pm}_{L^2_tL^2}&\la\eps^4\lam^{-13/2}.
\end{align*}
The transfer kernel for the transverse stress costs $\nu^{-1}$ in $L^1_tL^1$, the direct axial forcing costs $\nu^{-1/2}$ in $L^2_tL^2$, and
\[
 \sup_t\n{p-\eps^2p_2}_2\la(1+\nu^{-1})\delta+\nu^{-1}\eps^4(\lam^{-4}+\lam^{-5})+\nu^{-1/2}\eps^4(\lam^{-9/2}+\lam^{-13/2})\la\eps^4\lam^{-8}.
\]
This is \eqref{L:main}, also for data with an additional $H^2$ error $\delta$ of axial period $2\pi/\ell$ as in Section 12. The split into even and odd multiples of $\ell$ uses this
period. Errors with other axial frequencies are not covered. $\square$

\textbf{Proof of the corollary.} Here $\delta=0$. Put $\varpi=|\eps|\lam^{-2}$ and let $L_s\ne0$ be the strong limit of $\lam^4p_2(s/\nu)$ in \mref{Proposition}{prop:limit}. With $\phi=24x_1W(1-2W)$, $\n\phi_2^2=24\pi/5$,
that proposition gives $a_s:=-\langle\phi,L_s\rangle>0$. By \eqref{L:main}, for $0<\varpi\le c$,
\[
 \n{\varpi^{-2}p(s/\nu)-L_s}_2\le C\varpi^2+\n{\lam^4p_2(s/\nu)-L_s}_2 .
\]
The last term does not depend on $\eps$ and tends to zero. This gives the convergence. Choose $c_*$ with $Cc_*^2\n\phi_2\le a_s/4$ and then $\nu_1$ such that the pairing of $\phi$ with $\lam^4p_2(s/\nu)$ is at
most $-a_s/2$ for $\nu\le\nu_1$. Then $\n{p(s/\nu)}_2\ge a_s\varpi^2/(4\n\phi_2)$. The upper bound in \eqref{L:two} is the bound for $\mathcal N(p)$ above.

For \eqref{L:full}, the lower bound is the larger of $|\eps|\n{\hh}_2$ at $t=0$ and $L_z^{1/2}\n{p(s/\nu)}_2$ at $t=s/\nu$. For the upper bound, $\sup_t\n{\pn u}_2\la\sup_\tau\n V_2$, since the coordinate maps and
their inverses are uniformly bounded for small $e$, and $\n V_2\le|\eps|\n P_2+\frac{L_z}{2\pi}\n{D_1}_X\la|\eps|$. The factor $L_z/2\pi$ appears because
$\n\cdot_X$ controls $\pa_zD_1$ and $D_1$ has zero axial mean. The transverse mean is at most $C\eps^2\lam^{-1}\la|\eps|\lam$.

For \eqref{L:dir}, the transverse mean at $t_s$ is at most $C\eps^2\lam^{-1}=C\nu\varpi^2$. By Section 12 and \prt{Q}, Sections 2--3, $\sup_\tau e^{b\tau}(|\eps|\n P_2+\n{D_1}_X)\la|\eps|$. Since $d\tau/dt=a\ge\frac12$,
the coordinate time at $t_s$ is at least $s/(2\nu)$, so $\n{\pn u(t_s)}_2\la|\eps|e^{-\beta s/(2\sqrt\nu)}$. Divide by the lower bound for $\n{p(t_s)}_2$ and use $|\eps|\varpi^{-2}=\nu^{4/3}|\eps|^{-1}$. $\square$

In this argument the power $\lam^{-8}$ comes from the products of means. We have not shown that it is attained.

\suppart{W}{W}{The wall layer of the mean crossflow}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\ang}{}\renewcommand{\ang}{\partial_\theta}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\curl}{}\renewcommand{\curl}{\operatorname{curl}}
\providecommand{\dd}{}\renewcommand{\dd}{\,d}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\Y}{}\renewcommand{\Y}{\mathcal Y}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\T}{}\renewcommand{\T}{\mathcal T}
\providecommand{\E}{}\renewcommand{\E}{\mathcal E}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\K}{}\renewcommand{\K}{\mathcal K}
\providecommand{\J}{}\renewcommand{\J}{\mathcal J}
\providecommand{\N}{}\renewcommand{\N}{\mathcal N}
\providecommand{\Lin}{}\renewcommand{\Lin}{\mathrm{lin}}
\providecommand{\Rea}{}\renewcommand{\Rea}{\operatorname{Re}}
\providecommand{\lamb}{}\renewcommand{\lamb}{\lambda}
\providecommand{\LA}{}\renewcommand{\LA}{\mathcal A}
\providecommand{\LB}{}\renewcommand{\LB}{\mathcal B}
\providecommand{\LI}{}\renewcommand{\LI}{\mathcal I}
\providecommand{\om}{}\renewcommand{\om}{\Omega}
\providecommand{\M}{}\renewcommand{\M}{\mathcal M}
\providecommand{\Per}{}\renewcommand{\Per}{\nabla^\perp}
\providecommand{\R}{}\renewcommand{\R}{\mathcal R}
\providecommand{\pr}{}\renewcommand{\pr}{\partial_r}
\providecommand{\bt}{}\renewcommand{\bt}{b_{\rm w}}
\psec{W}{1}{Results}

On the disk $D$ let $\Pi$ denote Helmholtz projection and $A_D$ the positive no-slip Stokes operator. Fix a periodic pipe over $D$, base velocity $We_3=(1-r^2)e_3$ and force $4\nu e_3$. In cylindrical components use
\[
 h=\Rea\sum_{k\in\K}e^{ikz}(0,b_k,i\ang b_k/(kr)),\quad
 b_k=\sum_{m\in M_k}b_{km}(r)e^{im\theta},\quad \n h_{H^2}=1 .
\]
All sets are fixed and finite, $k$ is a positive axial lattice frequency, and all coefficients are smooth in a common compact interior annulus $K$. Angular gaps are arbitrary. The field is solenoidal, no-slip and has zero axial average $P_0 h$. Put
\[
 \lambda=\nu^{1/3},\quad E=|\eps|,\quad a=E^2\lambda^{-4},\quad
 S_0(\sigma)=\tfrac12\sum_k e^{-8k^2r^2\sigma^3/3}|b_k|^2 e_\theta\otimes e_\theta,\quad
 f(\sigma)=-\Pi\Div S_0(\sigma).
\]

\textbf{Disk result.} For $b_k=\chi(r)(1+e^{2i\theta})$ at one frequency, with a real nonzero cutoff, solve
\[
 \pa_s Z+A_D Z=\lambda^{-2}f(s/\lambda^2),\qquad Z(0)=0 .
\]
Then $\n{\nabla Z(\lambda^2)}_2\asymp\lambda^{-1/2}=\nu^{-1/6}$. This is a statement about the normalized forced Stokes problem. Sections 2--4 give the proof and construct a tangential field capturing the loss. No pipe stability estimate is needed here.

\textbf{Extension to the pipe} (conditional on \CMWZ). For $0<E\le c\nu^{2/3}$ the solution from $We_3+\eps h$ is global and strong, and the bounds at the end of Section 8 hold. Constants depend on the fixed profiles and frequencies. The proof uses the estimates of Parts Q and L with the changes in Sections 5--8. Seeds whose support contains the wall are treated in Part C, and seeds that are only bounded in $H^2$ in Parts H and D.
\psec{W}{2}{What reaches the wall}

Use $\Per=(-\pa_2,\pa_1)$, row divergence, and $\curl v=\pa_1v_2-\pa_2v_1$. Write $S_0=w e_\theta\otimes e_\theta$ and $f=\Per\psi$, with $\psi=0$ on the circle. In polar components,
\[
 \Div S_0=(-w/r,\ang w/r),\qquad
 \Delta\psi=-r^{-2}\pr(r\ang w).
\]
Take Fourier coefficients against $e^{in\theta}$ and put $m=|n|$. Green's identity with $r^m e^{-in\theta}$ gives the wall trace
\begin{equation}\label{W:moment}
 t_n=\pr\psi_n(1)=\int_0^1 r^{m+1}(\Delta\psi)_n\dd r
 =in(m-1)\int_0^1 r^{m-1}w_n(r)\dd r .
\end{equation}
For $n=0$ the source is zero. For $m=1$ the boundary moment vanishes for every radial profile. At $n=2$ and for the example in Section 1,
\[
 t_2(\sigma)=i\int_0^1 r\,e^{-8k^2r^2\sigma^3/3}\chi(r)^2\dd r .
\]
It has a fixed imaginary sign for every finite $\sigma$. In particular, cancellation of the trace by integration over $0<\sigma<1$ is impossible.

\textbf{Norms for the layer.} With $\om=\ang$ on Cartesian components and $w_0=r^{-1/2}$, use the disk norms of \pP{p.~326},
\[
 \LA(g)=\n{w_0(1,\om)g}_2,\quad
 \LI(g)=\n g_2+\n{w_0\om\nabla g}_2,\quad
 \LB(g)=\n g_2+\LA(\nabla^2g).
\]
For slow time $s$ let $\M(g)=\sup_s\LI(g)+\n{\LB(g)}_{L^2_s}$. Its coordinate-time version has $\sqrt\nu$ before the $L^2_\tau$ term since $s=\nu\tau$. Fix a collar outside $K$, $x=1-r$, and a smooth cutoff $\rho$ equal to one near the wall and supported in the collar. For a tangential field $b$ supported there use
\[
 \mathcal D(b)=\sup_{r,\theta}\sum_{j=0}^{2}
 (|\ang^j b|+x|\ang^j\pr b|).
\]
Increasing the fixed number of angular derivatives does not affect the argument.

The required splitting has a regular part bounded in $\M$ and a tangential part bounded in $\mathcal D$ and $L^2_s$ of the first spatial derivatives. The entire velocity obeys no slip. The tangential part need not be divergence free. It will be removed only from the velocity driving the coordinate map.

\textbf{Uniformity in the source.} For each fixed number of derivatives, smooth disk elliptic estimates give $\n{f(\sigma)}_{C^j}\le C_j e^{-c\sigma^3}$. The next construction is linear in a smooth initial field $F=\Per\psi$ tangent to the circle with finitely many polar orders. Bounds below scale with a fixed finite number of its smooth norms.
\psec{W}{3}{A solenoidal correction for a single impulse}

Use $u>0$ for the age of an impulse. Let $\zeta(u)$ equal one up to age one and zero after age two, with a smooth transition. For a mode $n$ use $m=|n|$, $t_n=\psi_n'(1)$ and
\[
 c(u)=2\sqrt{u/\pi},\qquad
 K_u(x)=-\int_x^\infty\operatorname{erfc}(y/(2\sqrt u))\dd y,\qquad
 L_u(x)=m c(u)x e^{-x/\sqrt u}.
\]
In particular $K_u(0)=-c(u)$, $K_u'(0)=1$ and $\pa_u K_u=K_u''$, with primes here in $x$. Define $U_F=\Per\Psi$ by its stream coefficients
\begin{equation}\label{W:layer}
 \Psi_n=\zeta(u)\left\{\psi_n+t_n\left[\rho(r)(K_u(x)+L_u(x))+c(u) r^m\right]\right\}.
\end{equation}
At $r=1$ the bracket has value zero and radial derivative $-1-mc+mc=-1$. Thus $U_F$ is divergence free and no-slip. Its $L^2$ limit at age zero is $F$. The harmonic term spreads the flux correction across the disk. The term $L_u$ repairs its tangential trace.

There is a pressure $Q_F$ for which
\begin{align}
 (\pa_u-\Delta)U_F+\nabla Q_F&=R_F,\notag\\
 \LA(R_F)&\la 1+u^{-1/4},\qquad
 \LA(\nabla Q_F)\la 1+u^{-1/2},\qquad 0<u\le2 . \label{W:res}
\end{align}
Both fields vanish for $u>2$. For $n\ne0$, $\Per(r^m e^{in\theta})=-i\,\mathrm{sgn}(n)\nabla(r^m e^{in\theta})$. Choose the pressure coefficient $i\,\mathrm{sgn}(n)t_n(\zeta c)' r^m$, where the prime is now in $u$. This removes the entire harmonic time derivative.

\textbf{Residual count.} The Laplacian commutes with $\Per$. For $0<u\le1$ the two layer profiles have sizes $\sqrt u$ and $u$ times rapidly decaying functions of $x/\sqrt u$. A spatial derivative costs $u^{-1/2}$, a time derivative $u^{-1}$ and a collar $L^2$ norm gains $u^{1/4}$. On $K_u$ the two highest derivatives cancel by the heat equation. The curvature term $r^{-1}\pr$ followed by the stream derivative costs at most $u^{-1/4}$ in $L^2$. On $L_u$ even the full third derivative costs $u^{-1/4}$. Derivatives of $\rho$ are separated from the wall. All rotations cost a fixed constant, including frame derivatives. Smooth terms at the center are in the weighted norm. This proves \eqref{W:res}.

\textbf{The split.} Set $B_F=\rho(U_F\cdot e_\theta)e_\theta$. Applying the same count gives
\begin{align*}
 \LI(U_F-B_F)+\mathcal D(B_F)&\la1,& \LB(U_F-B_F)+\LA(\nabla U_F)&\la1+u^{-1/4},\\
 \LB(U_F)&\la1+u^{-3/4},&
 \n{U_F-F}_2&\la u^{1/4}\qquad (0<u\le1).
\end{align*}
Indeed the radial velocity uses $-r^{-1}\ang\Psi$, without a normal derivative of the layer. The tangential component removed by $\rho$ contains the large derivative. The bounds in the first line are supported in $u\le2$.
\psec{W}{4}{Convolution and the sharp gradient loss}

Write $\delta=\lambda^2$ and $g(s)=\delta^{-1}f(s/\delta)$. For the moment take the full source. Define
\[
 U(s)=\int_0^s U_{g(v)}(s-v)\dd v,\qquad
 B(s)=\int_0^s B_{g(v)}(s-v)\dd v ,
\]
and define $Q,R$ by the same convolution of $Q_F,R_F$. Then
\[
 (\pa_s-\Delta)U+\nabla Q=g+R,\qquad U(0)=0,\qquad
 \n{\LA(R)}_{L^2_s}\la1 .
\]
The jump at age zero gives $g$. The time derivative is justified distributionally by the $L^2$ trace and locally integrable bounds of Section 3. For each fixed $\delta$ the fields have finite $L^2_s$ norms of $\LB(U),\LA(\nabla Q)$ by Young's inequality. Uniformly in $\delta$,
\begin{align}
 \M(U-B)+\sup_s\mathcal D(B)+\n{\LA((B,\nabla B))}_{L^2_s}&\la 1,\label{W:reg}\\
 \n{\omega(s)(\LB(U)+\LA(\nabla Q))}_{L^2_s}&\la 1,\qquad
 \omega(s)=\min(1,s^{3/4}).\label{W:weight}
\end{align}
For \eqref{W:reg} convolve $C\delta^{-1}e^{-c(v/\delta)^3}$ in $L^1$ with the respective bounded or square-integrable age kernels. For \eqref{W:weight} the worst kernel $k(u)=1_{0<u<2}(1+u^{-3/4})$ lies in $L^1$ and $\omega k$ lies in $L^2$. Use $\omega(u+v)\le\omega(u)+\omega(v)$ and $\n{\omega(v)\delta^{-1}e^{-c(v/\delta)^3}}_{L^2_v}\la\delta^{1/4}$. Weighting the age alone would miss the second term.

\textbf{Exact Stokes response.} $Z-U$ has zero data and force $-R$, so $\M(Z-U)\la1$ by \pP{Lemma 23.8} at unit diffusivity. For the unweighted gradient bound the ordinary Stokes energy estimate tested against $A_D(Z-U)$ suffices. At $s=\delta$, Section 3 gives $\n{\nabla U(\delta)}_2\la\delta^{-1/4}$. With $G=\int_0^1 f(\sigma)\dd\sigma$,
\[
 \n{Z(\delta)-G}_2\le\n{U(\delta)-G}_2+\int_0^\delta\n R_2\dd s
 \la\delta^{1/4}+\delta^{1/2}.
\]
For the example of Section 2 the trace of $G$ has strictly positive norm. The multiplicative trace inequality applied to $G-Z(\delta)$ gives
\[
 0<\n G_{L^2(\partial D)}^2
 \la\n{G-Z(\delta)}_2\n{G-Z(\delta)}_{H^1}
 \la\delta^{1/4}(1+\n{\nabla Z(\delta)}_2).
\]
This proves the two-sided disk claim. In particular a uniform $\sup_s H^1$ bound on this normalized transverse response cannot simply be retained.

\textbf{A harmless time cutoff for the coordinates.} From now on use $g_c(s)=\xi(s/\delta^2)g(s)$ in $U,B,Q,R$, with a smooth $\xi$ equal to zero below one and one above two. Then $\n{\LA(g-g_c)}_{L^2_s}\la1$. All uniform upper bounds persist. At fixed $\nu$, all time derivatives of the convolutions are locally bounded in $\LB$ for the velocities by moving derivatives onto $g_c$, flat at zero.
\psec{W}{5}{Changing only the tangential drift}

Return to the moving coordinates of \pP{Section 23}. To avoid a clash with $a=E^2\lambda^{-4}$ denote the clock rate by $\alpha=d\tau/dt$. Use $X=y-\eta$, $B_X=D X$, $A_X=B_X^{-1}$, $J=\det A_X$, $C=JB_X$, $G=A_XA_X^T$, $D=D_y$. Write $m=P_0u_h$, $m^\sharp=Cd$, $\zeta$ for the coordinate axial remainder, $V$ for the coordinate fluctuation. Set
\[
 \mu=E^2\lambda^{-1}=\nu a,\qquad s=\nu\tau,\qquad
 \bt(\tau,y)=\mu B(\nu\tau,y),\qquad d_*=d-\bt .
\]
Here $B$ is the prescribed convolution in Section 4. It is independent of the evolving solution in coordinate time. Use \pP{(23.1)} with
\begin{equation}\label{W:coord}
 \gamma'=\gamma+J\bt/\alpha,\qquad
 \eta_\tau-(\nu/\alpha)G:D^2\eta=B_X\gamma-Cd_*/\alpha ,
\end{equation}
where $\gamma$ is the original expression in terms of $G,\alpha$. Equivalently the last right side is $B_X\gamma'-Cd/\alpha$. Keep the original clock equation.

\textbf{Identities.} $y\cdot\bt=0$, so the profile equation still cancels exactly. With the material operator $\partial_\tau+\gamma'\cdot D-(\nu/\alpha)G:D^2$, the image of $X$ is still $Cd/\alpha$. Its derivative in physical space has zero trace as a matrix since $\Div_x m=0$. Thus the determinant and matrix calculations of \pP{pp.~331--332} use the full $d$ and $\gamma'$. They do not require $\Div d_*=0$. In (23.7)--(23.10), the horizontal mean equation on p.~338 and the axial equation on p.~339, replace $\gamma$ by $\gamma'$ everywhere, keeping $d$ as the mean. The pressure and principal operator are unchanged in form.

\textbf{Which linear estimates remain available?} Let $e=E_1$ of \CMWZ. The proof of \pP{Proposition 1.5} uses the clock equation and small $e$ to verify (16.1), so apply Proposition 16.1 directly. The interpolation bounds of \prt{Q}, Section 5 involve only $e$ and the clock. Their bounds for $\gamma$ apply to the original part. \prt{L}, Propositions 2, 6 use just those coefficient estimates and the principal linear theory. The identification of \prt{Q}, Appendix B passes the entire left side through approximation as on \pP{p.~395}. For fixed viscosity the added terms are regular on finite intervals by Section 4. No estimate for $D\gamma'$ in the original supremum norm is assumed.

\textbf{Why the size is correct.} The leading horizontal forcing is $-E^2\Div S_0(\lambda\tau)$, whose projection equals $\nu\mu g(s)$ since $\nu\mu/\delta=E^2$. The full packet tensor differs from $S_0$ by $O(\lambda)$ with smooth spatial envelopes after averaging. Its divergence error therefore costs $C\nu^{-1/2}E^2\lambda\lambda^{-1/2}=C\mu$ in the ordinary mean estimate. All changed coefficients on this source are handled in Section 7.
\psec{W}{6}{Local solvability and continuation of the new map}

We detail the change needed in \pP{Appendix C}. At fixed $\nu$ in physical time the only additional source in (C.12) is
\[
 L(Z)(t)=C(D\eta(t))\bt(\tau(t)),\qquad
 \tau(t)=\int_0^t\alpha(v)\dd v,\qquad Z=(\eta,\alpha-1).
\]
It has zero wall trace and vanishes initially. Use the augmented energy space $\mathbb E$ and source space $\mathbb F$ of \pP{pp.~388--389}. On an interval of length $l\le1$ with the same past and matching value and first derivative at its left endpoint, we claim
\begin{equation}\label{W:lip}
 \n{L(Z_1)-L(Z_2)}_{\mathbb F}\le C_{\nu,T}(\sqrt l+l)\n{Z_1-Z_2}_{\mathbb E}.
\end{equation}
Constants may depend on the prescribed layer and a fixed finite time horizon. The source norm here uses $\sup\LI$, $L^2\LB$ and $L^2\LA$ of the time derivative with fixed viscosity factors.

Write $\Delta$ for differences in this paragraph. Then $|\Delta\tau|\le l\sup|\Delta\alpha|$. All required time derivatives through order two of $\bt$ have bounded spatial $\LB$ and $\LI$ norms on compact intervals. In the collar these give bounded values and first derivatives in $L^\infty_r H^1_\theta$ by one-dimensional embedding and the finite angular support. The differences of the evaluations cost $C_{\nu,T}l\n{\Delta Z}_{\mathbb E}$, with an additional $C_{\nu,T}\sup|\Delta\alpha|$ on time differentiation.

For $\Delta C$, the chain rule gives $\sup\LB(\Delta C)+\sup\LA(\partial_t\Delta C)\la_\nu\n{\Delta Z}_{\mathbb E}$ by \pP{Lemma 23.3} and its proof. For the supremum of $\LI$ use
\[
 \sup\LA(D^j\Delta\eta)\le\sqrt l\,\n{\LA(D^j\partial_t\Delta\eta)}_{L^2_t}
 \la_\nu\sqrt l\,\n{\Delta Z}_{\mathbb E},\qquad j=1,2 .
\]
For $j=1$ the first derivative estimate follows also from (23.6). Hence $\sup\LI(\Delta C)\la_\nu\sqrt l\,\n{\Delta Z}_{\mathbb E}$, using the bounded first derivatives of the individual coefficients. The product rule on the collar now gives \eqref{W:lip}, taking the factor $\sqrt l$ from integration for both $L^2$ terms. The estimate with a time derivative uses $\sup\LA(D\eta_t)$, with no second time derivative of $\eta$.

The contraction in \pP{Proposition C.10} therefore works by shortening the interval after fixing viscosity. At either endpoint the new right side is continuous in $\LI$ and has time derivative in $L^2\LA$. The proof of Lemma C.8 gives the same traces and wall compatibility. The reflected reference function in C.10 uses the actual endpoint equation and the same past integral for the clock. The initial reference is unchanged. Smallness of $e$ controls the augmented energy as in \pP{Lemma 23.12, Step 2} because the scalar clock equation is unchanged. This provides the local and finite-endpoint statements needed for a bootstrap, with no uniform lower bound on the local lifespan required.
\psec{W}{7}{Closing the mean estimate without a uniform wall gradient}

Let $M$ denote \prt{L}, Section 8's mean norm with $d$ replaced by $d_*$, retaining the axial part. Write $M_+=M+\mu$. Time norms in this section are in $\tau$ unless indicated. In the disk algebra $\mathcal C(k)=\sup_r\n{k}_{H^1_\theta}$, Sections 3--4 and (23.6) yield
\begin{align}
 \sup\mathcal C(d)+\sqrt\nu\n{\LA((d,Dd))}_{L^2_\tau}
 +\sqrt\nu\n{\omega(\nu\tau)\LB(d)}_{L^2_\tau}&\la M_+,\label{W:weak}\\
 \sup\mathcal D(\bt)&\la\mu.\notag
\end{align}
On the collar, for any zero-trace field $z$, Hardy's inequality in $x=1-r$ gives
\[
 \n{(1,\om)z/x}_{L^2(\mathrm{collar})}\la\n{(1,\om)Dz}_{L^2(\mathrm{collar})}.
\]
It follows by applying the one-dimensional inequality to $z,\om z$ for each angle and commuting one rotation. In particular
$\LA((D\bt)z)\la\mu\LA(Dz)$ for vectors, with the right side enlarged by $\mu\LA(z)$ if needed. This also holds for $D(J\bt/\alpha)$ by \pP{Lemma 23.3}.

\textbf{Terms on p.~338 of \CMWZ.} Measure a force by $\nu^{-1/2}\n{\LA(\cdot)}_{L^2_\tau}$. The principal diffusion error costs $Ce M_+$ by \eqref{W:weak} and $\mathcal C(G/\alpha-I)\la e\omega(\nu\tau)$. The terms with $\gamma$, $D\gamma$ and $\nu C^{-1}DC$ cost $Ce M_+$ using the first derivatives in \eqref{W:weak} and $\sqrt\nu\n{\mathcal C(d)}_{L^2_\tau}\la M_+$ by (23.6). The terms with $J\bt/\alpha$ and its derivative cost $C\mu M_+/\nu$ by Hardy and \eqref{W:weak}. For $A_X[D(Cd)]d$ put $d$ in $\sup\mathcal C$ and $Dd$ in $L^2\LA$. This costs $CM_+^2/\nu$. The extra drift in the axial heat equation costs $C\mu M/\nu$ by the same first derivative estimate. No second derivative of $\bt$ occurs without $\omega$ in these errors.

\textbf{Packet source and pressure.} Subtract $\mu U(\nu\tau)$ from the solenoidal horizontal mean. Write $-E^2\Div S_0=\nu\mu g+\nabla p_g$. Subtract $\nu\mu Q+p_g$ from the pressure. The resulting force $\nu\mu(g-g_c-R)$ costs $C\mu$. The pressure coefficient error on $\nu\mu\nabla Q$ costs $Ce\mu$ by \eqref{W:weight}. On the raw gradient part its cost is at most $Ce\nu^{-1/2}E^2\lambda^{3/2}\lambda^{-1/2}\la e\mu$. The tensor coefficient errors use $\mathcal C(J/\alpha-1)\la e\omega$ and $\LA(DC)\la e(\nu\tau)^{1/2}$ as in \prt{Q}, Section 5. The remainder pressure is absorbed as in \prt{L}, Section 9, after separating its oscillatory cross term. Finally $\mu(U-B)$ costs $C\mu$ in $M$ by \eqref{W:reg}. The Stokes estimate was applied only to solenoidal fields.
\psec{W}{8}{Fluctuations and the bootstrap}

Write $N=N(D_{\rm err})$ with $V=\eps P+\eps^2 U_{\rm mix}+D_{\rm err}$, where $P$ is the sum of the packets and $U_{\rm mix}$ the second-order correction $U_a$ of \prt{C}, Section 4. Both are supported in the annulus $K$, away from the collar. The new drift is zero there. For an arbitrary no-slip fluctuation $V'$, each extra term in (23.8), (23.10) from $\bt$ costs at most
\[
 C\mu\n{\nabla V'}_X\quad\text{in }Y.
\]
Indeed the differentiated factors of $\bt$ are bounded by $C\mu/x$ on the collar, also with one rotation. Apply Hardy to $(1,\om,\pa_z)V'_h$ and $\pa_z V'_3$. The undifferentiated drift multiplies $DV'$ and is bounded with one rotation. On the collar (23.3) controls all these norms of $\nabla V'$. The regular part $d_*$ in (23.8) uses only its multiplier norms, not its divergence. Thus the linear product row of \prt{L} uses $\nu e+M_+$ in place of $\nu e+M$.

The $\pa_r P$ feedback and its axial mean cross term use the original annulus and finitely many angular shifts. For the latter retain \prt{L}, Section 10's time integration and compact solenoidal replacement, including the pressure estimate of Section 9 there for that term. Only the pure packet square used adjacent orders. Its axial row needs no pressure projection and has interior support. The $P,U_{\rm mix}$ resonance still costs $CE^3\lambda^{-3}$ in the mean, see \prt{C}, Section 5. The coordinate proof of \prt{L}, Lemma 9 applies with $Cd_*/\alpha$ in the auxiliary heat equation. It uses zero wall trace, $\M(d_*)$ and finiteness of the time derivative at fixed viscosity, all available here. It does not differentiate the mean equation or use $\Div d_*=0$.

For initial error size $\delta_0$ put $Z_1=E^2\lambda^{-1}+N$. Altogether, for small $e$,
\begin{align*}
 N&\la\delta_0+E\lambda+\mu+E^3\lambda^{-3}+E\lambda^{-2}N+\lambda^{-3}Z_1^2
       +(\nu e+M_+)(E\lambda^{-2}+\lambda^{-3}Z_1),\\
 M&\la\delta_0+\mu+E\lambda^{-2}N+\lambda^{-3}Z_1^2+(e+\nu^{-1}M_+)M_+,\\
 e&\la M/\nu+e^2 .
\end{align*}
With $\delta_0\le c_1\mu$, divide by $E\lambda,\mu,a$ respectively. The leading $N$ bound is constant, the leading $M$ bound is polynomial in $N/(E\lambda)$, and the leading $e$ bound is linear in $M/\mu$. Remaining feedback has a factor $E/\lambda^2\le c$ or $a\le c^2$. Choose the three bounds in this order and then $c,c_1$ small as in \prt{L}, Section 12. This gives $N\la E\lambda,\ M\la\mu,\ e\la a$.

The norms are continuous by the traces in Section 6 and \prt{Q}, Appendix B. For fixed $\nu$ the removed field is bounded in space, so \pP{Lemma 23.12, Step 1} still gives the physical continuation criterion. Section 6 extends the map. Restart at positive times as in \prt{Q}, Section 12 and pass to zero restart time at fixed $\nu,E$.

\suppart{F}{F}{Packet feedback up to the wall}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\LL}{}\renewcommand{\LL}{\mathcal L}
\providecommand{\TT}{}\renewcommand{\TT}{\mathbb T}
\providecommand{\M}{}\renewcommand{\M}{\mathsf M}
\providecommand{\J}{}\renewcommand{\J}{\mathsf J}
\providecommand{\YY}{}\renewcommand{\YY}{\mathcal Y}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\neq}}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\psec{F}{1}{Result}

Let $W=1-r^2$, $\lam=\nu^{1/3}$, and let $\av,\pn$ be the projections on zero and nonzero axial frequencies. In the nonlinear argument of \prt{L} the critical term is the feedback of a fluctuation $D$ through the packet $v$,
\[
 \pn(D\cdot\nabla v+v\cdot\nabla D),\qquad\text{and its mean}\qquad \av(D\cdot\nabla v+v\cdot\nabla D).
\]
The packet carries the phase $\e^{i\ell(z-tW)}$, so $\pa_rv$ has size $t\le\lam^{-1}$. The general estimates of \CMWZ{} then give a response of size $\lam^{-5/2}$. \prt{L}, Theorem 3 and Section 10 improves this to $\lam^{-2}$ when the packet is supported in an annulus away from the wall. Here the same bound is proved for packets that reach the wall and may have a viscous sublayer there.

\textbf{The class of packets.} Fix $r_0>0$, $c_1>0$, and put $\vs=1-r$, $\bar e(t)=\exp(-c_1\lam^3t^3)$. Let $v$ be a real vector field on $r<1$ with finitely many modes $\e^{im\theta+i\ell z}$, $\ell\ne0$. It vanishes for $r<r_0$ and at $r=1$, and satisfies, with the same bounds after angular and axial derivatives,
\begin{align}
 |\pa_r^iv|&\le A(1+t+\vs^{-1})^i\,\bar e,\quad i=0,1,2,&&\label{F:v1}\\
 |\pa_rv+tW'\pa_zv|&\le A(1+\vs^{-1})\bar e,&|v_r|&\le A\lam^2\bar e,\label{F:v2}\\
 (\pa_t+W\pa_z-\nu\Delta)v&=F,&|F|&\le A(\lam+(1+t)^{-1})\bar e.\label{F:v3}
\end{align}
The packet $P$ of \prt{Q}, Section 3 is in this class. The terms with $\vs^{-1}$ allow profiles $g(\vs/\sqrt{\nu t})$ and $g(\vs/\lam)$ that vanish at the wall.

\textbf{Norms.} Let $D$ be solenoidal with zero trace and zero axial mean on $[0,\infty)\times D\times\TT$. For a mode $(n',l')$ put $L'=|l'|$, $p'^2=n'^2+l'^2$, $\Phi_D=-irD_r$ and $W_D=T\Phi_D$ as in \pP{(14.7)}. With the norm $X$ of \pP{p.~326} and $\n\cdot$ the norm of $L^2(dr)$, summed in squares over the modes, let
\[
 N_1(D)=\sup_t\n D_X+\sqrt\nu\,\n{\nabla D}_{L^2_tX}+\bigl\|(L'p')^{1/2}(\pa_r,p')\Phi_D\bigr\|_{L^2_tL^2(r>r_0/2)} .
\]
For $r>r_0/2$ we have $\kp=(n'^2+l'^2r^2)^{1/2}\simeq p'$. The last term is part of the norm controlled by \pP{Lemma 19.4}, and for $n'=0$ by \pP{Lemma 18.2, Step 4}.

\textbf{Theorem 1} (conditional on the linear estimates of \CMWZ). \emph{Let $V$ be the flat no-slip solution with zero data and force $f=\pn(D\cdot\nabla v+v\cdot\nabla D)$. Then $N_0(V)\le CA\,\lam^{-2}N_1(D)$, where $N_0$ is the norm of {\rm\prt{L}, Section 2}, with the region $r>r_0/2$ in place of $K$ in its term $y$.} So $N_0$ controls $N_1$, and the bound can be iterated up to the wall. The bounds of $y$ in \prt{L}, Proposition 2 hold on this region, because \pP{Lemma 19.4} is global in $r$ and only $r\simeq1$ is used for high modes.

\textbf{Theorem 2.} \emph{Let $d$ solve the Stokes problem $\pa_td-\nu\Delta d+\nabla\pi=\av(D\cdot\nabla v+v\cdot\nabla D)_h$ on the disk with zero data and zero trace. Then, with the disk norms of {\rm\pP{p.~326}},}
\[
 \sup_tI_s(d)+\sqrt\nu\,\n{B_s(d)}_{L^2_t}\le CA\,\lam^{-2}N_1(D) .
\]
\emph{The solution $d_3$ of the Dirichlet heat equation with force $\av(D\cdot\nabla v+v\cdot\nabla D)_3$ and zero data satisfies the same bound for $\sup_t\n{d_3}_{H^1}+\sqrt\nu\,\n{d_3}_{L^2_tH^2}$.}

Constants depend on $r_0,c_1$, the modes of $v$ and the period, and not on $\nu$ or the modes of $D$. Exponential time weights $\e^{\beta\sqrt\nu t}$ with small $\beta$ may be added throughout. They are omitted.

\textbf{Idea.} The worst term is $2it\,\Phi_D\pa_zv$. Transport acts on $D$ and on $v$ by multiplication with phases. So this term is, up to small errors, the transport derivative of $Z=2it\,\xi\,\pa_zv$, where $\xi$ is the transported integral of $\Phi_D$. The gain comes from averaging $\Phi_D$ along the shear, which costs no powers of $\nu$.

\psec{F}{2}{The transported integral}

For each mode of $D$ and $r_0\le r\le1$ define
\begin{equation}\label{F:xi}
 \xi(t,r)=\int_0^t\e^{-il'(t-s)W(r)}K(t-s,r)\,\Phi_D(s,r)\,ds,\qquad K(u,r)=\exp\bigl(-\tfrac43l'^2r^2\nu u^3\bigr).
\end{equation}
Since $\Phi_D=\pa_r\Phi_D=0$ at $r=1$, also $\xi=\pa_r\xi=0$ there.

\textbf{Lemma 1.} \emph{If $p'\le\lam^{-1}$, then}
\begin{equation}\label{F:xib}
 \sup_t\n{\pa_r^j\xi}\le\frac{C\lam^{-j}}{p'}N_1(D)\quad(j=0,1,2),\qquad\sup_t\n\xi\le\frac C{p'L'}N_1(D),
\end{equation}
\begin{equation}\label{F:xic}
 \sup_t\n{\pa_r^2\xi+4l'^2r^2\xi_2}+L'^2\sup_t\n{\xi_2}\le\frac{C\lam^{-2}}{p'}N_1(D),\qquad \xi_2=\int_0^tu^2\e^{-il'uW}K\,\Phi_D(t-u)\,du .
\end{equation}
\emph{Proof.} Let $N_1(D)=1$ and $T=(\nu L'^2)^{-1/3}=\lam^{-1}L'^{-2/3}$. Extend $\chi_0\Phi_D$ by zero to $\varrho=r^2\in\mathbb R$, where $\chi_0$ cuts off to $r>r_0/2$. In $\varrho$ the phase is linear. Let $m(x,\varrho)$ be $x^i\e^{-\frac43x\varrho}$ times a polynomial in $\varrho$, and $x=\nu l'^2u^3$. On $\varrho\ge r_0^2/4$ all $\varrho$-derivatives of $m$ are bounded uniformly in $x\ge0$.
So $m=\int\hat m(x,\eta)\e^{i\eta\varrho}d\eta$ there, with $\int\sup_x|\hat m|\,d\eta\le C$. For each $\eta$ the Fourier transform of the corresponding integral at $\zeta$ is $\int a(t-s)\widehat{\chi_0\Phi_D}(s,\zeta'\pm l's)ds$ with $|a|\le C$. By Cauchy--Schwarz and $\int(p'^2+(\zeta'+l's)^2)^{-1}ds=\pi/(p'L')$,
\begin{equation}\label{F:avg}
 \sup_t\Bigl\|\int_0^tu^j\e^{-il'uW}m\,\Phi_D(t-u)du\Bigr\|\le CT^j(p'L')^{-1/2}\n{(\pa_r,p')\Phi_D}_{L^2_tL^2}\le CT^j(p'L')^{-1}.
\end{equation}
For a general $g\in L^2_tL^2$ only $\sup_t\n{\int_0^tu^jm|g|du}\le CT^{j+1/2}\n g_{L^2_tL^2}$ is used. Differentiate \eqref{F:xi}. A derivative of the phase is $2il'ur$, and a derivative of $K$ is bounded and of the form $m$. Hence
\[
 \n{\pa_r\xi}\la T^{1/2}(p'L')^{-1/2}+(L'T+1)(p'L')^{-1},
\]
\[
 \n{\pa_r^2\xi+4l'^2r^2\xi_2}\la T^{1/2}\n{\pa_r^2\Phi_D}_{L^2_tL^2}+L'T^{3/2}(p'L')^{-1/2}+(L'T+1)(p'L')^{-1}.
\]
By \pP{(14.9)}, and directly for $n'=0$, $\n{p'W_D}_{L^2_tL^2(r>r_0/2)}\la\nu^{-1/2}$, so $\n{\pa_r^2\Phi_D}_{L^2_tL^2}\la p'^{-1}\lam^{-3/2}$. Insert $T$, $L'\le p'$ and $p'\le\lam^{-1}$. $\square$

By Hardy's inequality at the wall, $\n{\vs^{-1}\xi}\la\lam^{-1}/p'$ and $\n{\vs^{-2}\xi}+\n{\vs^{-1}\pa_r\xi}\la\lam^{-2}/p'$. So with \eqref{F:v1} and $t\bar e\la\lam^{-1}$ every derivative of a product $t\xi v$ costs $\lam^{-1}$, also in the sublayer.

\psec{F}{3}{Splitting the force}

In cylindrical components and with $rD_r=i\Phi_D$, $W'=-2r$,
\[
 D\cdot\nabla v=2it\,\Phi_D\pa_zv+D_r(\pa_rv+tW'\pa_zv)+r^{-1}D_\theta\pa_\theta v+D_z\pa_zv .
\]
\textbf{The mild terms.} \emph{The force $f$ without the first term satisfies $\n{\cdot}_{L^2_tY}\la A\lam^{-1/2}N_1(D)$.}
On $r>r_0$ the norm $Y$ allows one tangential derivative. For the second term use $\n{\vs^{-1}D_r}\la\n{\pa_rD_r}$ and the divergence condition, so that one more tangential derivative of $D_h$ or $D_z$ appears. These, and the tangential products, are controlled by $\sup_t\n D_X$, while $\n{\bar e}_{L^2_t}\la\lam^{-1/2}$. In $v\cdot\nabla D$ the radial part costs $A\lam^2\n{\nabla D}_{L^2_tX}\le A\lam^{1/2}N_1(D)$.

By \prt{L}, Proposition 2(i) the response to these terms is $\la\lam^{-3/2}\lam^{-1/2}=\lam^{-2}$. It remains to treat
\[
 f_0=2it\,\Phi_D\,\pa_zv .
\]
Consider one mode $(n',l')$ of $D$, one mode of $v$, and the mode $(n,l)$ of the product, $l\neq0$. Put $p^2=n^2+l^2$, $L=|l|$. Then $p\simeq p'$ and $L\simeq L'$. If $p\ge\lam^{-1}$, then
$\n{f_0}_{L^2_tY}\la p\lam^{-1}\n{\Phi_D}_{L^2_tL^2}\la\lam^{-1}(pL)^{-1/2}\le\lam^{-1/2}$, which is again sufficient. \emph{From now on $p\le\lam^{-1}$ and $N_1(D)=A=1$.}

\textbf{The corrector.} Let $\LL=\pa_t+W\pa_z$ and $Z=2it\,\xi\,\pa_zv$. Since $\LL\xi=\Phi_D-4\nu l'^2r^2\xi_2$ and by \eqref{F:v3},
\begin{equation}\label{F:LZ}
 \LL Z=f_0+R,\qquad R=2i\bigl[\xi\pa_zv-4\nu l'^2r^2t\,\xi_2\pa_zv+t\,\xi\pa_z(\nu\Delta v+F)\bigr].
\end{equation}
\textbf{Lemma 2.} \emph{For $i=0,1,2$, $\n{p(\pa_r,p)^iZ(t)}\le C\lam^{-1-i}\bar e^{1/2}$ and $\n{pZ(t)}\le CL^{-1}\lam^{-1}\bar e^{1/2}$. Moreover}
\begin{equation}\label{F:heat}
 \n{pR}_{L^2_tL^2}+\nu\n{p(\pa_r,p)^2Z}_{L^2_tL^2}\le C\lam^{-1/2}.
\end{equation}
\emph{Proof.} The first claims are \eqref{F:v1}, Lemma 1 and the remark on products. In $R$ the first term costs $\n{\bar e}_{L^2_t}$, and $\n{t(\lam+(1+t)^{-1})\bar e}_{L^2_t}\la\lam^{-1/2}$. The other two terms cost $C\nu\lam^{-1}\lam^{-2}\n{\bar e^{1/2}}_{L^2_t}\la\lam^{-1/2}$ by \eqref{F:xic} and the remark on products. The last term of \eqref{F:heat} follows from the first claim. $\square$

\psec{F}{4}{Impulsive sources for the radial vorticity}

Let first $n\neq0$. We use the scalars, $T$, $a=p^2r/\kp^2$, $h$ with $Th=0$, $h(1)=1$, the norm $\M$ and the function $B(\omega)$ of \pP{Section 14} at $s=1/2$. A force $f$ enters the equation of $W_V=T\Phi$ through $-(g_1[f]'+g_2[f])$, where
\[
 g_1[f]=nf_\theta+lrf_z,\qquad g_2[f]=b_1g_1[f]-irk^2f_r,\qquad b_1=a'/a .
\]
By \pP{Proposition 17.1}, the solution $(w,\Phi)$ of $(\pa_t+ilW-\nu T)w=h_1'+h_2$, $\Phi=T_D^{-1}w$, $\Phi'(1)=0$, $w(0)=0$, satisfies $\n{\M(w,\Phi)}_{L^2_t}\la\nu^{-1/2}\n{(h_1,h_2/k)}_{L^2_tL^2}$. We need a second class of sources, for which no compatibility condition holds.

\textbf{Lemma 3.} \emph{Let $p\le\lam^{-1}$ and let $q\in L^1_tL^2\cap L^2_tL^2$. The solution with $h_1'+h_2$ replaced by $q$ satisfies}
\[
 \n{\M(w,\Phi)}_{L^2_t}\le C\bigl(\mathsf a+\mathsf b\bigr),\qquad\mathsf a=\int_0^\infty\n{q}dt,\quad\mathsf b=\n q_{L^2_tL^2}.
\]
\emph{Proof.} Put $B=B_1+b_3|\omega|^{3/4}$ up to constants, as in the proof of \pP{Lemma 17.3}: $B_1=b_0+b_1|\omega|^{1/4}$, and for $p\le\lam^{-1}$
\begin{equation}\label{F:B}
 b_0\simeq L^{1/2},\qquad b_1=L^{1/4}+\nu^{1/4}p,\qquad b_3=\nu^{1/12}L^{2/3}.
\end{equation}
\emph{Dirichlet part.} For data $w_0\in L^2$ let $w_D$ be the Dirichlet solution and $m=(T_D^{-1}w_D)'(1)$ for $t>0$. The proof of \pP{Lemma 17.2} uses the condition $m(0)=0$ only in its last line. It gives an extension of $m$ to $\mathbb R$ with $\n{B\hat m}_{L^2}+\n{\M(w_D,T_D^{-1}w_D)}_{L^2_t}\la\n{w_0}$.
The cut $m_+=1_{t>0}m$ is bounded in $\dot H^{1/4}$ without a condition at $t=0$, by the case $a<1/2$ in the proof of \pP{Lemma 17.3}. So $\n{B_1\hat m_+}_{L^2}\la\n{w_0}$.
By Duhamel's formula and Minkowski's inequality, the Dirichlet solution $w_D$ with source $q$ and its slope $c(t)$ satisfy $\n{\M(w_D,T_D^{-1}w_D)}_{L^2_t}+\n{B_1\hat c}_{L^2}\la\mathsf a$, and $c(0)=0$.

\emph{The remaining part of $B$.} By Green's identity, $c'=\int_0^1ah\,q\,dr-il\int_0^1ahWw_D\,dr+\nu w_D'(1)$. The first term is at most $Cp^{-1/2}\n q$. In the second write $w_D=T\Phi_D^\circ$ and integrate by parts. Since $W(1)=\Phi_D^\circ(1)=0$ and $Th=0$, it is at most
$CLp\int\e^{-cp\vs}|\Phi_D^\circ|dr\la Lp^{-1}\cdot p^{1/2}\n{(\pa_r,k)\Phi_D^\circ}$, which is $\la L^{1/2}p^{-1}\mathsf a$ in $L^2_t$.
For the third test the equation with $-\chi^2T\bar w_D$, where $\chi$ is supported near the wall. With $\sup_t\n{w_D}+\sqrt\nu\n{(\pa_r,k)w_D}_{L^2_tL^2}\la\mathsf a$, $(\nu L)^{1/4}\n{w_D}_{L^2_tL^2}\la\mathsf a$ and $\nu p^2\la\lam$,
\[
 \nu^2\n{\chi Tw_D}^2_{L^2_tL^2}\la\mathsf b^2+\nu L\n{w_D}_{L^2_tL^2}\n{w_D'}_{L^2_tL^2}+\nu p^2\mathsf a^2\la\mathsf b^2+\nu^{1/4}L^{3/4}\mathsf a^2+\lam\mathsf a^2\la(\mathsf a+\mathsf b)^2 .
\]
So the trace inequality gives $\n{\nu w_D'(1)}_{L^2_t}\la\nu^{1/4}(\mathsf a+\mathsf b)$. Interpolating between $|\omega|^{1/4}\hat c$ and $\omega\hat c$,
\[
 b_3\n{|\omega|^{3/4}\hat c}_{L^2}\la\nu^{1/12}L^{2/3}\bigl(L^{-1/4}\mathsf a\bigr)^{1/3}\bigl[p^{-1/2}\mathsf b+L^{1/2}p^{-1}\mathsf a+\nu^{1/4}(\mathsf a+\mathsf b)\bigr]^{2/3}\la\mathsf a+\mathsf b,
\]
by $L\le p\le\lam^{-1}$. Hence $\n{B\hat c}_{L^2}\la\mathsf a+\mathsf b$. The no-slip correction $-U_b\hat c/V_b'(1)$ is causal and bounded in $\M$ by $\n{B\hat c}_{L^2}$ \pP{Lemmas 14.4, 17.4}. $\square$

\psec{F}{5}{Proof of Theorem 1}

\textbf{Modes $n\ne0$.} Let $G_i=g_i[Z]$ and $w_a=-(G_1'+G_2)$. By \eqref{F:LZ}, $w_a(0)=0$ and, since $g_1[\LL Z]'=(\LL G_1)'$ with $[\LL,\pa_r]G_1=-ilW'G_1$,
\begin{equation}\label{F:wa}
 (\pa_t+ilW-\nu T)w_a=-(g_1[f_0]'+g_2[f_0])+q-(h_1'+h_2),\qquad q=ilW'G_1 ,
\end{equation}
where $h_1'+h_2=g_1[R]'+g_2[R]-\nu T(G_1'+G_2)$. Since $TG_1'=(G_1'')'+b_1G_1''-k^2G_1'$ and $TG_2=(G_2')'+b_1G_2'-k^2G_2$, we have $|h_1|+|h_2/k|\la|pR|+\nu|p(\pa_r,p)^2Z|$. So Lemma 2 gives
\[
 \n{(h_1,h_2/k)}_{L^2_tL^2}\la\lam^{-1/2},\qquad\int_0^\infty\n q\,dt\la L\cdot L^{-1}\lam^{-1}\cdot\lam^{-1}=\lam^{-2},\qquad\n q_{L^2_tL^2}\la\lam^{-3/2}.
\]
Also by Lemma 2, with $\Phi_a=T_D^{-1}w_a$ and the duality bound $\J(\Phi_a)\la\n{\sqrt\kp\,(G_1,G_2/k)}$ from \pP{Lemma 14.2, Step 1}, $\sup_t\n{w_a}\la\lam^{-2}$ and
\[
 \n{\M(w_a,\Phi_a)}_{L^2_t}\la(\nu L)^{1/4}\lam^{-5/2}+\nu^{1/2}p\,\lam^{-5/2}+\nu^{5/6}L^{2/3}\lam^{-7/2}+(p/L)^{1/2}\lam^{-3/2}\la\lam^{-2}.
\]
\emph{The slope of $w_a$.} Since $Z=\pa_rZ=0$ at the wall, $m_a:=\Phi_a'(1)=\int_0^1[G_1(ah)'-G_2ah]dr$. The kernel is at most $Cp\,\e^{-cp\vs}$. So $\n{m_a}_{L^2_t}\la p^{1/2}L^{-1}\lam^{-3/2}$. In $m_a'$ insert $\pa_tG_i=g_i[f_0]+g_i[R]-ilWG_i$ and use $|W|\la\vs$:
\[
 \n{m_a'}_{L^2_t}\la p^{3/2}\lam^{-1}\n{\Phi_D}_{L^2_tL^2}+p^{1/2}\lam^{-1/2}+\tfrac Lp\,p^{1/2}L^{-1}\lam^{-3/2}\la\lam^{-1}+p^{-1/2}\lam^{-3/2}\la p^{-1/2}\lam^{-3/2}.
\]
Put $\mathsf p=\lam p\le1$. Then $\n{m_a}\la\mathsf p^{1/2}L^{-1}\lam^{-2}$, $\n{m_a'}\la\mathsf p^{-1/2}\lam^{-1}$, $m_a(0)=0$, and by \eqref{F:B} and interpolation
\[
 \n{B\hat m_a}_{L^2}\la\lam^{-2}\mathsf p^{1/2}+\bigl(L^{1/4}+\lam^{-1/4}\mathsf p\bigr)L^{-3/4}\mathsf p^{1/4}\lam^{-7/4}+\lam^{1/4}L^{5/12}\mathsf p^{-1/4}\lam^{-5/4}\la\lam^{-2},
\]
where the last term uses $L\le\mathsf p/\lam$. So the correction $w_c$ of this slope is bounded in $\M$ by $C\lam^{-2}$, and it is causal.

\emph{The clamped pair.} Let $w_h,w_q$ be the no-slip solutions with sources $h_1'+h_2$ and $-q$. By \pP{Proposition 17.1} and Lemma 3 they cost $\nu^{-1/2}\lam^{-1/2}=\lam^{-2}$ and $\lam^{-2}$. Then $W_s=w_a+w_c+w_h+w_q$ and $\Phi_s=T_D^{-1}W_s$ satisfy
\[
 (\pa_t+ilW-\nu T)W_s=-(g_1[f_0]'+g_2[f_0]),\qquad W_s(0)=0,\qquad\n{\M(W_s,\Phi_s)}_{L^2_t}\la\lam^{-2},
\]
and $\Phi_s=\Phi_s'=0$ at $r=1$.
\emph{Curvature, coupling and suprema.} Steps 3--6 of \prt{L}, Section 6 now apply with this pair, with $\rho_1=0$ and with $w_a$ in place of $W_1$. They do not use the support of the force, except in two places that are checked here. The toroidal source costs
\[
 L\int_0^\infty p\n{f_0}dt+\nu^{-1/6}L^{5/3}\n{f_0}_{L^2_tL^2}\la(L/p)^{1/2}\lam^{-3/2}+\lam^{-3/2}\la\lam^{-2}.
\]
In Step 5 the difference $W_V-w_a$ has the additional sources $h_1'+h_2$ and $-q$. The first is rough with $\nu^{-1/2}\n\cdot\la\lam^{-2}$. The second contributes at most $\int\n q\,dt\cdot\sup_t\n{\rho(W_V-w_a)}$, which is absorbed. This proves Theorem 1 for $n\neq0$.

\textbf{Modes $n=0$.} Here $p\simeq L$. For the meridional part use $w=B\psi$ as in \prt{L}, Section 7 with the source $il^2f_r-lf_z'$ and no curvature, and put $w_a=il^2Z_r-lZ_z'$. Equation \eqref{F:wa} holds with $B$ in place of $T$ and $q=ilW'\,lZ_z$. The estimates above are unchanged. For the rough source add the flat solution with a force of $Y$ norm $\la\n{(h_1,h_2/k)}$, as in \prt{L}, Section 7.
Lemma 3 holds with the same proof. The comparison solution is the one in \pP{Lemma 18.2}, where by \pP{(13.3)} and \pP{Corollary 13.5, Step 2} $B\la L^{1/2}(1+(\nu L^2)^{1/12}|\omega|^{3/4}+|\omega|^{1/4})$. In Step 4 of that proof the source $q$ contributes $\int\n q\,dt\cdot\sup_t\n{\rho w}$, which is absorbed.
The swirl is the scalar case of \prt{L}, Section 7, with $\int p^2\n{f_0}dt\la(p/L)^{1/2}\lam^{-3/2}$. $\square$

\psec{F}{6}{Proof of Theorem 2}

Only the modes $l'=-\ell$ of $D$ enter, so $L'$ is bounded. For the mode $n$ of the mean put $p=1+|n|$. By the disk Stokes estimate \pP{Lemma 23.8}, a force $s$ costs $\nu^{-1/2}\n{A_s(s)}_{L^2_t}$, where $A_s$ allows one angular derivative. This suffices for the mild terms and for $p\ge\lam^{-1}$, as in Section 3. Let $p\le\lam^{-1}$, $s_0=\av(f_0)_h$ and $\bar Z=\av Z_h$. Taking the axial mean of \eqref{F:LZ},
\[
 (\pa_t-\nu\Delta)\bar Z=s_0+\bar R,\qquad\n{p\bar R}_{L^2_tL^2}\la\lam^{-1/2}\ \text{ by \eqref{F:heat}}.
\]
Write $\bar Z=\nabla^\perp\psi+\nabla\phi$ with $\psi=0$ on the circle, and let $m$ be the slope of the mode $n$ of $\psi$. Then
\[
 m=\pa_r\psi_n(1)=-|n|\int_0^1r^{|n|}(\bar Z_\theta\pm i\bar Z_r)_n\,dr .
\]
Let $g\in C_c^\infty([0,1))$ be equal to one near zero, and put
\[
 U=\nabla^\perp\bigl(\psi_n+m\,\vs\,g(\vs/\lam)\bigr)\e^{in\theta}.
\]
This field is solenoidal and no-slip, and $(\pa_t-\nu\Delta)U$ equals $s_0$ up to a gradient, $\bar R$, and $(\pa_t-\nu\Delta)\nabla^\perp(m\vs g\,\e^{in\theta})$.

\emph{Size of $U$.} Elliptic regularity and Lemma 2 give $\n{p(\pa_r,p)^i\nabla^\perp\psi}\la\lam^{-1-i}\bar e^{1/2}$ for $i\le2$. Also $p|m|\la p^{1/2}\n{p\bar Z}\la\lam^{-3/2}\bar e^{1/2}$. The $i$-th derivative of $\nabla^\perp(\vs g)$ has $L^2$ norm $C\lam^{1/2-i}$. So both parts of $U$ are bounded by $C\lam^{-2}$ in $\sup_tI_s+\sqrt\nu\n{B_s}_{L^2_t}$.

\emph{Residual.} $\nu^{-1/2}\n{p\bar R}\la\lam^{-2}$. For the layer, $\nu^{-1/2}\cdot\nu\cdot\lam^{-3/2}\cdot\lam^{1/2-2}\cdot\lam^{-1/2}=\lam^{-2}$. Finally $\pa_t\bar Z=s_0+\av R_h$, so
\[
 p\n{m'}_{L^2_t}\la p^{3/2}\bigl(\lam^{-1}\n{\Phi_D}_{L^2_tL^2}+\n{R}_{L^2_tL^2}\bigr)\la\lam^{-1}+p^{1/2}\lam^{-1/2}\la\lam^{-1},
\]
and this costs $\nu^{-1/2}\lam^{1/2}\lam^{-1}=\lam^{-2}$. Apply \pP{Lemma 23.8} to $d-U$. For $d_3$ compare with $\av Z_3$, which vanishes at the wall, so that no layer is needed. The same counts and the energy estimate apply. $\square$

\suppart{C}{C}{Smooth perturbations without radial component, up to the wall}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\neq}}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\A}{}\renewcommand{\A}{\mathcal A}
\providecommand{\Y}{}\renewcommand{\Y}{\mathcal Y}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\Dt}{}\renewcommand{\Dt}{\mathcal D}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\psec{C}{1}{Result}

Let $W=1-r^2$, $\lam=\nu^{1/3}$, $\vs=1-r$. Fix $r_0>0$, a finite set of axial frequencies $k>0$ and finitely many angular modes. Let
\[
 \hh=\mathrm{Re}\sum_k\e^{ikz}\Bigl(0,\,b_k,\,\frac{i\,\pa_\theta b_k}{kr}\Bigr),\qquad b_k\in C^\infty([0,1]\times\mathbb S^1),\quad b_k=0\ \text{for }r<r_0,\quad b_k=0\ \text{at }r=1 .
\]
The field is solenoidal, no-slip and has zero axial mean. Its support may contain the wall. In Parts L and W it has to stay away from the wall. Let $p=\av u_3-W$, $a=\eps^2\nu^{-4/3}$ and
\[
 S_*=\tfrac12\int_0^\infty\sum_k\e^{-\frac83k^2r^2\sigma^3}|b_k|^2d\sigma\;e_\theta\otimes e_\theta=c_0\,r^{-2/3}\sum_kk^{-2/3}|b_k|^2\,e_\theta\otimes e_\theta .
\]

\textbf{Theorem.} \emph{There are $c,C,\nu_0>0$ such that for $0<\nu\le\nu_0$ and $|\eps|\le c\,\nu^{2/3}$ the solution from $We_3+\eps\hh$ is global and strong, and $\sup_t\n{p(t)}_{L^2}\le C\eps^2\nu^{-4/3}$.}

The theorem is conditional on the linear, coordinate and continuation estimates of \CMWZ, and uses those steps of Parts Q, L and W that do not need the support condition on the seed. Constants depend on the seed.

\textbf{The difference from the annular case.} There the packet and the second-order correction are explicit fields that vanish near the wall. Three steps used this: the error of the linear packet, the error of the second-order correction, and the feedback of a remainder through the packet. The third is treated in Part F. The first two are Sections 3 and 4 here. The point is that the radial vorticity equation accepts sources in $L^1_tL^2$ without any condition at the wall, by \prt{F}, Lemma 3. So rough explicit fields are good enough, and no viscous sublayer is needed.

\psec{C}{2}{Linear estimate for impulsive sources}

For a mode $(n,l)$, $l\ne0$, use the scalars of \pP{(14.7)}: $\kp^2=n^2+l^2r^2$, $k_*=\kp/r$, $c=4n^2/\kp^2$, and
\[
 \Phi=-irV_r,\quad W_V=T\Phi,\quad\Omega=\frac{lrV_\theta-nV_z}{\kp^2},\quad T=\pa_r^2+b_1\pa_r-k_*^2,\quad b_1=\frac1r-\frac{2l^2r}{\kp^2}.
\]
Conversely $V_\theta=lr\Omega-n\Phi'/\kp^2$ and $V_z=-n\Omega-lr\Phi'/\kp^2$. Let $\Dt=\pa_t+ilW-\nu T$ and $\Dt_S=\pa_t+ilW-\nu S$, with $S$ from \pP{(14.7)}. The flat equations are
\begin{equation}\label{C:sys}
 \Dt W_V+ilc\,\Phi+2\nu nl\,T\Omega=\mathsf q,\qquad \Dt_S\Omega+2in\kp^{-2}\Phi-2\nu nl\,\kp^{-4}W_V=\chi .
\end{equation}
For $n=0$ use the meridional equation $(\pa_t+ilW-\nu B)B\psi=\mathsf q$ and the swirl equation with source $\chi$, as in \prt{L}, Section 7. Norms are those of $L^2(dr)$, and $N_0$ is the norm of \prt{L}, Section 2, with $K$ replaced by $r>r_0/2$ in the definition of $y$. Its bound in \prt{L}, Proposition 2 holds there by \pP{Lemma 19.4}, which is global in $r$.

\textbf{Proposition 1.} \emph{Let $V$ be the flat no-slip solution with zero data, finitely many modes and sources $\mathsf q,\chi\in L^2_tL^2$ that vanish for $r<r_0/2$. Then}
\[
 N_0(V)\le C\int_0^\infty\bigl(\n{\mathsf q}+\n\chi\bigr)dt+C\n{\mathsf q}_{L^2_tL^2}+C\lam^{-1/2}\n\chi_{L^2_tL^2}.
\]
\emph{Proof.} Such a field exists, since $\mathsf q$ and $\chi$ come from the velocity force with $f_r=\mathsf q/(irk_*^2)$ and a tangential part $\kp^2\chi$ times $(lr,-n)/\kp^2$. By \prt{F}, Lemma 3 the clamped solution of $\Dt w=\mathsf q$ has the norm $\mathsf M$ bounded in $L^2_t$ by the right side. Steps 3--6 of \prt{L}, Section 6 then apply as in \prt{F}, Section 5, with $w_a=0$: the source $\chi$ costs $C\int\n\chi dt+C\nu^{-1/6}\n\chi_{L^2_tL^2}$ by \prt{L}, Lemma 5, and in Step 5 the source $\mathsf q$ is paired with $\sup_t\n{\rho W_V}$. For $n=0$ use \prt{F}, Section 5 for the meridional part and \prt{L}, Lemma 5 for the swirl. $\square$

Below, an \emph{envelope} is a factor $C(1+\lam t)^j\e^{-c_1\lam^3t^3}$, and $O(\cdot)$ contains it. A source of size $O(\mu)$ in $L^2(dr)$ contributes $C\mu\lam^{-1}$ in Proposition 1.

\psec{C}{3}{The packet}

Let $(n,l)$ be a mode of $\hh$ with coefficient $b(r)$. The initial scalars are $\Phi=0$ and $\omega_0=b/(lr)$. Put $E=\exp(-\frac43l^2r^2\nu t^3)$, $\mathbf a=E\omega_0$, and let $g$ be a smooth cutoff on $[0,1)$ equal to one near zero. Define the packet $P$ by
\begin{equation}\label{C:P}
 \Omega_P=\e^{-iltW}\mathbf a,\qquad \Phi_P=-\tfrac23nl\,\nu t\,\e^{-iltW}\bigl[\mathbf a+\mathbf a'(1)\,\vs\,g(\vs/\lam)\bigr].
\end{equation}
Since $b(1)=0$, we have $\Omega_P=\Phi_P=\Phi_P'=0$ at $r=1$. So $P$ is solenoidal and no-slip, and $P(0)=\hh$.

\textbf{Lemma 2.} \emph{Let $v$ be the flat solution with $v(0)=\hh$. Then $N_0(v-P)\le C\lam$.}

\emph{Proof.} Let first $n\ne0$. A direct computation gives, for any $\mathbf a(t,r)$ and $\Omega=\e^{-iltW}\mathbf a$,
\begin{align}
 \Dt\Omega&=\e^{-iltW}\bigl[(\pa_t+4\nu l^2r^2t^2)\mathbf a-\nu(4iltr\,\mathbf a'+2ilt(1+rb_1)\mathbf a+T\mathbf a)\bigr],\label{C:D1}\\
 \Dt T(t\Omega)-3T\Omega&=t\,T\Dt\Omega-\e^{-iltW}\bigl[2\mathbf a''+(4iltr+2b_1)\mathbf a'+\bigl(4ilt\tfrac{n^2}{\kp^2}-2k_*^2\bigr)\mathbf a\bigr].\label{C:D2}
\end{align}
In \eqref{C:P} the first bracket of \eqref{C:D1} vanishes, so $\Dt\Omega_P$ has the amplitude $O(\nu t)=O(\lam^2)$. The operator $S-T$ has order one, so also $\Dt_S\Omega_P=O(\lam^2)$. Let $\Phi_P^0$ be $\Phi_P$ without the term with $g$. By \eqref{C:D2},
\[
 \Dt T\Phi_P^0+2\nu nl\,T\Omega_P=-\tfrac23nl\,\nu\bigl[\Dt T(t\Omega_P)-3T\Omega_P\bigr]=O(\nu t)+O(\nu^2t^4)=O(\lam^2).
\]
The layer $\Phi_P-\Phi_P^0$ has amplitude $O(\lam^2)\vs g(\vs/\lam)$. So $T$ of it has norm $O(\lam^2\lam^{-1}\lam^{1/2})$, and $\Dt T$ of it has norm $O(\lam^{5/2})$, because $\pa_t$, $\nu t^2$ and $\nu\pa_r^2$ each cost $\lam$ there. The remaining terms are $ilc\,\Phi_P=O(\lam^2)$, $2in\kp^{-2}\Phi_P=O(\lam^2)$ and $2\nu nl\kp^{-4}T\Phi_P=O(\nu t^2\lam^2)=O(\lam^3)$.
So $v-P$ solves \eqref{C:sys} with zero data and sources of size $O(\lam^2)$. Proposition 1 gives $C\lam$. For $n=0$ the field is a pure swirl, $P_\theta=\e^{-iltW}Eb$, and its residual is $O(\nu t)$. $\square$

\textbf{Size of the packet.} From \eqref{C:P}, $P_r=i\Phi_P/r=O(\lam^2\vs)$, $|P|=O(\vs)$, and
\begin{equation}\label{C:sz}
 P=\e^{-iltW}\bigl[(0,b,-nb/(lr))E+\lam\mathbf a_1\bigr],\qquad |\mathbf a_1|+|\pa_r\mathbf a_1|=O(1),\quad|\pa_r^2\mathbf a_1|=O(\lam^{-1}).
\end{equation}
So $P$ belongs to the class of packets of \prt{F}, Section 1: a radial derivative costs $t$, $|P_r|\la\lam^2$, and $(\pa_t+W\pa_z-\nu\Delta)P=O(\lam^2)$.

\psec{C}{4}{The second-order correction}

Let $F=-\pn(P\cdot\nabla P)$. On an output mode $(n,l)$ write $F=\e^{-iltW}(\mathbf f^0+\mathbf f^1)$, where $\mathbf f^0$ comes from the first term in \eqref{C:sz}. It is smooth in $r$ with envelope, and $\mathbf f^0=O(\vs^2)$ because every factor vanishes at the wall. By \eqref{C:sz}, $|\mathbf f^1|+|\pa_r\mathbf f^1|=O(\lam)$. Here the term $P_r\pa_rP$ costs $\lam^2t$. The envelopes hold because $l\ne0$.

A force $f$ enters \eqref{C:sys} through $\mathsf q=-(g_1[f]'+g_2[f])$, $g_1=nf_\theta+lrf_z$, $g_2=b_1g_1-irk_*^2f_r$, and $\chi=(lrf_\theta-nf_z)/\kp^2$. Put
\begin{equation}\label{C:w}
 \gamma=n\mathbf f^0_\theta+lr\mathbf f^0_z,\qquad w(t,r)=-2ilr\int_0^t\exp\bigl(-\tfrac43l^2r^2\nu(t^3-s^3)\bigr)\,s\,\gamma(s,r)\,ds,
\end{equation}
\begin{equation}\label{C:U}
 \Phi_U=-\vartheta(t)\,\e^{-iltW}\,\frac{w}{4l^2r^2t^2},
\end{equation}
with a smooth $\vartheta$ equal to zero for $t\le1$ and one for $t\ge2$. Let $U_a$ be the field with scalars $(\Phi_U,0)$. Since $\gamma=O(\vs^2)$, $\Phi_U=\Phi_U'=0$ at $r=1$. So $U_a$ is solenoidal and no-slip.

\textbf{Lemma 3.} \emph{Let $U$ be the flat solution with zero data and force $F$. Then $N_0(U-U_a)\le C\lam^{-1}$ and $\Z(U_a)\le C\lam^{-1}$.}

\emph{Proof.} We have $\pa_r^iw=O(t^2)$, $\phi:=-w/(4l^2r^2t^2)=O(1)$ with all $r$-derivatives, and $\pa_t\phi=O(1/t)$ for $t\ge1$. Let $t\ge2$. Then
\[
 T(\e^{-iltW}\phi)=\e^{-iltW}(w+S_1),\qquad S_1=4iltr\,\phi'+2ilt(1+rb_1)\phi+T\phi=O(t),\quad\pa_tS_1=O(1).
\]
By \eqref{C:D1} and $(\pa_t+4\nu l^2r^2t^2)w=-2ilrt\,\gamma$,
\[
 \e^{iltW}\Dt T\Phi_U=-2ilrt\,\gamma+(\pa_t+4\nu l^2r^2t^2)S_1-\nu\bigl(4iltr\pa_r+2ilt(1+rb_1)+T\bigr)(w+S_1)\!=\!-2ilrt\gamma+O(1),
\]
because $\nu t^3$ is absorbed by the envelope. The source of $F$ is $-(g_1[F]'+g_2[F])=-2ilrt\,\gamma\,\e^{-iltW}+O(1)$, where the terms with $\mathbf f^1$ cost $O(t\lam)$. So the two large terms cancel. Also $ilc\,\Phi_U$, $\chi[F]$, $2in\kp^{-2}\Phi_U$ and $2\nu nl\kp^{-4}T\Phi_U$ are $O(1)$. On $t\le2$ everything is bounded.
Hence $U-U_a$ solves \eqref{C:sys} with sources $O(1)$, and Proposition 1 gives $C\lam^{-1}$. For $n=0$ replace $T$ by $B$ and $b_1$ by $1/r$. The swirl has the source $F_\theta=O(1)$.

The field $U_a$ has $U_{a,r}=O(1)$ and tangential components $O(t)$, and a radial derivative costs $t$. So $\sup_t\n{U_a}_X\la\lam^{-1}$, $\sqrt\nu\n{\nabla U_a}_{L^2_tX}\la\lam^{3/2}\lam^{-2}\lam^{-1/2}$, and the radial term of $\Z$ is at most $C\lam^{-1/2}$. $\square$

\psec{C}{5}{The nonlinear argument}

Work in the coordinates of \pP{Section 23} with the corrected drift of \prt{W}, Section 5. We use the notation there and $\Y,\Z,N,e,M$ from \prt{L}. Write $E_0=|\eps|$, $\mu=E_0^2\lam^{-1}$, $M_+=M+\mu$. Let
\[
 V=\eps v+\eps^2U+D',\qquad D=V-\eps P-\eps^2U_a=\eps(v-P)+\eps^2(U-U_a)+D',\qquad N=N(D).
\]
By Lemmas 2 and 3, $N\la E_0\lam+E_0^2\lam^{-1}+N(D')$. We show that the system of inequalities in \prt{W}, Section 8 holds again:
\begin{align*}
 N&\la\delta+E_0\lam+\mu+E_0^3\lam^{-3}+E_0\lam^{-2}N+\lam^{-3}(\mu+N)^2+(\nu e+M_+)(E_0\lam^{-2}+\lam^{-3}(\mu+N)),\\
 M&\la\delta+\mu+E_0^3\lam^{-3}+E_0\lam^{-2}N+\lam^{-3}(\mu+N)^2+(e+\nu^{-1}M_+)M_+,\qquad e\la M/\nu+e^2 .
\end{align*}
\textbf{Fluctuations.} $D'$ has data of size $\delta$ and the following sources in $L_\tau D'=\Pi_\tau f$.
\begin{itemize}
\item \emph{Linear packet}, $-\eps L_\tau v=-\eps(\A_\tau-\A_0)v$. On $v-P$ use \pP{(20.8)} as in \prt{L}, Proposition 6. The response is $\la E_0e\,N_0(v-P)\la E_0\lam$. On $P$ write $(\A_\tau-\A_0)P=\Pi_\tau(B_\tau-B_f)P+(\Pi_\tau-\Pi_0)(\pa_\tau+B_f)P$, which holds since both projections fix $\pa_\tau P$. The coefficients of $B_\tau-B_f$ are $O(e\nu\tau)$ in $L^2(dr;H^1_\theta)$ and $\nu D^2P=O(\lam)$, so the first term has $\Y$ norm $\la e\lam^{5/2}$, as in \prt{Q}, (7). In the second, $(\pa_\tau+B_f)P=O(\lam^2)$ and the coefficient is $O(e(\nu\tau)^{3/4})$. Its $\Y$ norm is $\la e\lam^3$.
\item \emph{Second order}, $-\eps^2(L_\tau U-\Pi_\tau F)=-\eps^2[(\A_\tau-\A_0)U+(\Pi_0-\Pi_\tau)F]$. The last term has $\Y$ norm $\la e\lam^{3/2}\lam^{-1/2}$. On $U-U_a$ argue as before. For $U_a$ each term of the norm $\mathcal G$ in \prt{L}, Section 2 is $O(\lam)$, so \pP{(20.8)} gives a $\Y$ norm $\la e\lam^{1/2}$. All responses are $\la\eps^2e\lam^{-1}$.
\item \emph{Packet square}, $\eps^2(\Q(P,P)-F)$: only coefficient errors, $\Y$ norm $\la\eps^2e\lam^{1/2}$ by \prt{Q}, Section 6.
\item \emph{Feedback}, $2\eps\Q(P,D)$: response $\la E_0\lam^{-2}N$ by \prt{F}, Theorem 1. The passage to moving coordinates is that of \prt{L}, Proposition 6(i).
\item \emph{$2\eps^3\Q(P,U_a)$}: $U_{a,r}\pa_rP$ and the tangential terms are $O(\lam^{-1})$, $P_r\pa_rU_a=O(1)$. The response is $\la E_0^3\lam^{-3}$.
\item \emph{Squares of $\eps^2U_a+D$} and the linear terms with the mean and the coordinates acting on them: as in \prt{L}, Lemma 7 and \prt{W}, Section 8. These estimates hold for arbitrary no-slip fields.
\item \emph{Linear terms acting on $\eps P$.} The coefficients of $DP$ in \pP{(23.8), (23.10)} are those in \prt{Q}, Section 6, except for the new drift $b_{\rm w}$ of \prt{W}. This drift is tangential and bounded by $C\mu$, so it costs only an angular derivative of $P$. The differentiated drift is bounded by $C\mu/\vs$ and multiplies $P=O(\vs)$. The cost in $\Y$ is $\la(\nu e+M_+)E_0\lam^{-1/2}$.
\end{itemize}
\textbf{Means.} By \eqref{C:sz}, $\av(P_h\otimes P_h)=S_0(\lam\tau)+O(\lam)$, where $S_0$ is the density of $S_*$ in $\sigma$. Phases cancel in the mean, and the divergence of a tensor $we_\theta\otimes e_\theta$ contains no radial derivative of $w$. So the error in the force is $O(\lam)$ and costs $\nu^{-1/2}\eps^2\lam\lam^{-1/2}=\mu$. The tensor $S_0(\sigma)$ is smooth on the closed disk, because $b_k$ is, and it has an envelope in $\sigma$. These are the only properties used in the construction of the mean layer in \prt{W}, Sections 3--4.
The axial row of the packet square is $-\Div\av(P_hP_3)$. In \prt{W}, Section 8 it had interior support. Here its leading part is $-r^{-1}\pa_\theta\av(P_\theta P_3)$. It has no phase and is $O(\vs^2)$ with an envelope, so it belongs to $L^1_\tau H^1_0(D)$ with norm $O(\lam^{-1})$. The Dirichlet heat flow satisfies $\sup_t\n{\nabla G}+\sqrt\nu\n{\nabla^2G}_{L^2_t}\la\n{\nabla G(0)}$ for data in $H^1_0$. By Duhamel's formula this part costs $C\eps^2\lam^{-1}=C\mu$, and no wall layer is needed. The $O(\lam)$ error costs $\mu$ as in the horizontal row.
The cross term with $D$ is \prt{F}, Theorem 2, with the coefficient and pressure errors of \prt{L}, Section 9. The cross term of $P$ and $U_a$, present when the frequencies resonate, costs $\nu^{-1/2}E_0^3\lam^{-3/2}$. All other terms and the estimate for $e$ are those of \prt{W}, Section 7 and \prt{L}, Section 11.

\textbf{Conclusion.} For $E_0\le c\lam^2$ the bootstrap of \prt{L}, Section 12 gives $N\la E_0\lam$, $M\la\mu$, $e\la a$, and the continuation argument of \prt{W}, Section 6 gives a global solution. The data $\hh\in H^2\cap H^1_0$ need not satisfy the second compatibility condition at the wall, so the argument starts from a small positive time, as in \prt{Q}, Section 12. Of the field $U$ the identification in \prt{Q}, Appendix B uses only $U\in C_\tau H^2\cap H^1_\tau L^2$, which holds for the flat solution. $\square$

\suppart{N}{N}{Smooth perturbations without radial component, up to the axis}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\neq}}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\A}{}\renewcommand{\A}{\mathcal A}
\providecommand{\Y}{}\renewcommand{\Y}{\mathcal Y}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\Dt}{}\renewcommand{\Dt}{\mathcal D}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\hk}{}\renewcommand{\hk}{\hat\kappa}
\providecommand{\env}{}\renewcommand{\env}{\mathsf e}
\psec{N}{1}{Result}

Notation is that of \prt{C}. Let $\hh$ be a smooth field on the closed pipe with finitely many modes, $\Div\hh=0$, $\hh=0$ on the wall, zero axial mean and $\hh_r=0$. So
\[
 \hh=\mathrm{Re}\sum_k\e^{ikz}\Bigl(0,b_k,\frac{i\pa_\theta b_k}{kr}\Bigr),\qquad b_k=\sum_nb_{k,n}(r)\e^{in\theta},\qquad b_{k,n}=r^{|n|+1}\times(\text{smooth function of }r^2).
\]
\textbf{Theorem.} \emph{The theorem of {\rm\prt{C}, Section 1} holds for these seeds: there is $c>0$ such that for $|\eps|\le c\,\nu^{2/3}$ and small $\nu$ the solution from $We_3+\eps\hh$ is global and $\sup_t\n{p(t)}_{L^2}\le C\eps^2\nu^{-4/3}$.}

The theorem is conditional on the estimates of \CMWZ. The restriction $b_k=0$ for $r<r_0$ of Part C is removed. Some steps of this part are used again in Part A.

\textbf{Why the axis is not worse.} At radius $r$ the packet lives for a time $T_r=\lam^{-1}r^{-2/3}$. This is longer than at $r\simeq1$, but the packet is smaller by a factor $r$, and its phase varies less. In each estimate the balance is a positive power of $r$. Two points need an argument: the swirl $n=0$, which is only $O(r)$, and a fluctuation $D$ with $D_h\ne0$ on the axis.

\psec{N}{2}{Tools}

\textbf{Envelopes.} Explicit fields are used for $t\le2\nu^{-1/2}$, where the weights $\e^{4bt}$, $b=\beta\sqrt\nu$, are bounded. There $\nu t^2\le4$. Write $\sigma=\lam t$, $R_t=\min(1,\sigma^{-3/2})$, and let $\env$ denote any function bounded by $C\exp(-c\,\nu t^3r^2)$. Powers of $\nu t^3r^2$ are absorbed in $\env$. Then
\begin{equation}\label{N:int}
 \n{r^j\env(t)}_{L^2(dr)}\le CR_t^{\,j+1/2},\qquad\sup_rr^j\env\le CR_t^{\,j},
\end{equation}
\[
 \int_0^{2\nu^{-1/2}}t^i\,\n{r^j\env}_{L^2(dr)}dt\le C\lam^{-1-i}\quad\text{if }\tfrac32j+\tfrac34>i+1 .
\]
If the last condition fails, the integral up to $\sigma=2\lam^{-1/2}$ has an additional power of $\lam^{-1/2}$.

\textbf{Lemma 1} (the swirl). \emph{Let $\beta_0$ be smooth, radial and compactly supported on $\mathbb R^4$, and let $\beta$ solve $(\pa_t+il(1-|x|^2)-\nu(\Delta-l^2))\beta=0$ on $\mathbb R^4$ with $\beta(0)=\beta_0$. Then $\hat\beta=\e^{iltW}\beta$ satisfies for $t\le2\nu^{-1/2}$}
\[
 |\nabla^j\hat\beta(t,x)|\le C_j(1+\nu t^3)^{j/2}\exp(-c\nu t^3|x|^2).
\]
\emph{For larger $t$ the same bounds hold for $t=2\nu^{-1/2}$ times $\e^{-c\sqrt\nu t}$.}

\emph{Proof.} Let $\mu^2=-4il\nu$ and let $S(t)$ be the solution operator without the factors $\e^{-ilt}$ and $\e^{-\nu l^2t}$. Its Mehler kernel is a constant times $(\mu/(\nu\sinh\mu t))^2\exp(-\frac{\mu}{4\nu}[(|x|^2+|y|^2)\coth\mu t-2x\cdot y/\sinh\mu t])$. The real part of the exponent is at least $c|x-y|^2/(\nu t)+c\nu t^3(|x|^2+|y|^2)$ for $t\le2\nu^{-1/2}$. For small $\mu t$ this follows from the expansion: the coefficients are $\frac4{45}l^2\nu t^3$ and $\frac7{45}l^2\nu t^3$ for $|x|^2+|y|^2$ and $x\cdot y$. For $\mu t$ in a compact set it follows from positivity. This gives $j=0$ for every smooth datum.

The operators
\[
 \Lambda_1=\cosh(\mu t)\,x+\frac{2\nu}{\mu}\sinh(\mu t)\,\nabla,\qquad\Lambda_2=\cosh(\mu t)\,\nabla-\frac{2il}{\mu}\sinh(\mu t)\,x
\]
commute with the equation, and $\Lambda_1S(t)=S(t)x$, $\Lambda_2S(t)=S(t)\nabla$. Inverting, $\Gamma:=\nabla-2iltx=c_1\Lambda_1+c_2\Lambda_2$ with $c_1=O(\nu t^3)$ and $c_2=O(1)$. Also $\Lambda_1\beta=(x\beta+O(\nu t)\Lambda_2\beta)/\cosh\mu t$, so $|\Lambda_1\beta|\la(\min(1,(\nu t^3)^{-1/2})+\nu t)\env$. Since $\nabla\hat\beta=\e^{iltW}\Gamma\beta$, this gives $j=1$. Induction gives all $j$. For large $t$ use the spectral gap of order $\sqrt\nu$. $\square$

\textbf{Lemma 2} (the part of $D_h$ that is constant in $\theta$). \emph{Let $D$ be solenoidal with zero axial mean and trace, and $X$ the norm of {\rm\pP{p.~326}} with $s=1/2$. Then $D_h=\mathbf c(r,z)+D_h^\circ$ in Cartesian components, with $\mathbf c$ independent of $\theta$ and}
\[
 \sup_r\n{\mathbf c}_{L^2_z}+\n{r^{-1}(1,\Omega)\Omega D_h^\circ}_{L^2(dr\,d\theta\,dz)}\le C\n D_X .
\]
\emph{Proof.} Only the modes $n'=\pm1$ have a part that is constant in $\theta$, and for the other modes the second bound is part of the definition of $X$. Let $n'=1$. The Cartesian combinations are $D_r-iD_\theta$, which is constant in $\theta$, and $q:=D_r+iD_\theta$, which has the gain $r$ by the definition of $X$. Since $D_r-iD_\theta=2D_r-q$, let $\mathbf c$ be given by $2D_r$ and put $-q$ into $D_h^\circ$. The divergence condition reads $D_r'=-q/r-il'D_z$. Both terms on the right, and $D_r$ itself, are bounded in $L^2(dr)$ by $\n D_X$, because $|l'|$ is bounded below. So $D_r\in H^1(dr)$ is bounded in $r$. $\square$

\textbf{Proposition 3.} \emph{Proposition 1 of {\rm\prt{C}} holds for sources without restriction on the support, with the norms $\n{\mathsf q}_*=\n{\mathsf q}_{L^2(dr)}$, $\n\chi_*=\n{\kp^2\chi}_{L^2(dr)}$ for $n\ne0$, and $\n{\mathsf q}_*=\n{r\mathsf q}_{L^2(dr)}$, $\n\chi_*=\n{r^{-1}\chi}_{L^2(dr)}$ for $n=0$:}
\[
 N_0(V)\le C\int\bigl(\n{\mathsf q}_*+\n\chi_*\bigr)dt+C\bigl\|\n{\mathsf q}_*\bigr\|_{L^2_t}+C\lam^{-1/2}\bigl\|\n\chi_*\bigr\|_{L^2_t}.
\]
\emph{For $n=0$ the norms of $\chi$ are to be read as sums over dyadic rings: $\sum_R\int\n{r^{-1}\chi}_{L^2(r\simeq R)}dt$ and $\sum_R\lam^{-1/2}\n{r^{-1}\chi}_{L^2_tL^2(r\simeq R)}$.}

\emph{Proof.} For $n\ne0$ and for the meridional part with $n=0$ these are the norms of the data in \pP{Lemmas 17.2, 18.2}, and the proof of \prt{F}, Lemma 3 does not use the support of $q$. Near the axis the forces defined in \prt{C} are replaced by smooth approximations.

It remains to treat the swirl $v$ with $n=0$ and a source $\chi$ supported in $r\simeq R$. The weight $(1+Lr)^2r^{-3/2}$ does not satisfy the condition $|c'|\le\frac12kc$ of \prt{L}, Lemma 5 near the axis. On $r\ge R/4$ we use \prt{L}, Lemma 5 with $c_R=(1+Lr)^2R^{-1}r^{-1/2}$, which is a constant multiple of the weight in \prt{L} and is at least $(1+Lr)^2r^{-3/2}$ for $r\ge R$. This bounds the part of $N_0$ on $r\ge R/4$ by $C\int\n{r^{-1}(1+Lr)^2\chi}dt$. On $r<R/2$ multiply $v$ by a cutoff $\chi_0$. The new source is the commutator of $\nu\Delta$ with $\chi_0$, supported in $r\simeq R$. By \pP{Lemma 18.3} it costs $C\nu^{1/2}R^{-1}(1+LR)\n{D_kv}_{L^2_tL^2(r\simeq R)}$, and this is bounded by the first step. The second derivatives are estimated by \pP{(13.6)}. Now sum over $R$. In all uses below the norm on a ring has a positive power of $R$, so the sums converge. $\square$

In $N_0$ and $N_1$ the term $y$ is now $y(V)=\n{(L\hk)^{1/2}(\pa_r,\hk/r)\Phi}_{L^2_tL^2(dr)}$ on $0<r<1$, with $\hk=1+|n|+Lr$. This is $\simeq\kp$ for $n\ne0$. It is controlled by \pP{Lemma 19.4} and \pP{Lemma 18.2} if $\nu L^2\le2$, and by $\sqrt\nu\n{\nabla V}_{L^2_tX}$ otherwise.

\psec{N}{3}{The packet}

\textbf{Swirl, $n=0$.} Extend $b/r$ to a radial function on $\mathbb R^4$, let $\beta$ be as in Lemma 1, $p(t)=\beta(t,1)$, and
\begin{equation}\label{N:P0}
 P_\theta=r\beta-p(t)\,g(\vs/\lam),\qquad P_r=P_z=0 .
\end{equation}
Since $b(1)=0$, the equation at $r=1$ gives $p=O(\lam)$, $p'=O(\lam^2)$ with an envelope in $\sigma$. So $v-P$ has only the source of the layer, of size $O(\lam^{5/2})$ in $L^2(dr)$, and $N_0(v-P)\la\lam^{3/2}$. The explicit packet of \prt{C} would not suffice here: its relative error $\lam r^{-4/3}$ reaches $\nu^{1/8}$ in the norm $X$ at $r\simeq\nu^{1/4}$.

\textbf{Modes $n\ne0$.} Use \prt{C}, (2) times a smooth cutoff in time, equal to one for $t\le\nu^{-1/2}$ and zero for $t\ge2\nu^{-1/2}$. Here $\omega_0=b/(lr)=r^{|n|}\times$ smooth. Since $T r^{|n|}=-l^2(\kp^2+2|n|)\kp^{-2}r^{|n|}$, the operator $T$ acts on $r^{|n|}G(r^2)$ without a loss at the axis, and $1+rb_1=2n^2/\kp^2$. So the identities (3), (4) of \prt{C} give sources bounded by
\[
 \bigl[\nu t+\nu^2t^3+\nu^2t^4r^2\bigr]\,r^{|n|}\env .
\]
For $|n|=1$ these cost in $L^1_tL^2(dr)$, by \eqref{N:int}, $C\lam$, $C\lam^{2-7/8}$ and $C\lam$. The $L^2_t$ terms are smaller. The time cutoff costs $\sqrt\nu\cdot\nu^{-1/2}$ times the size of $T\Phi_P$ and $\kp^2\Omega_P$ at $t\simeq\nu^{-1/2}$, which is $\nu^{1/4}R_t^{1/2}=\nu^{3/8}$. Hence $N_0(v-P)\le C\lam$.

\textbf{Size of $P$.} Write $P=\e^{-iltW}(P^0+P^1)$ with the main part $P^0=(0,b,-nb/(lr))E$, respectively $P^0_\theta=r\hat\beta$. Then
\begin{equation}\label{N:size}
 |P^0_h|\la r^{|n|+1}\env,\quad|P^0_z|\la|n|\,r^{|n|}\env,\quad|P^1|\la\nu t(1+tr^2)\env+(\text{wall layer of {\rm[C]}}),
\end{equation}
and $\pa_r$ acts on the amplitudes with the cost $r^{-1}$ or $(1+\nu t^3)^{1/2}$, as on smooth fields.

\psec{N}{4}{The second-order correction}

Let $f^0$ be the amplitude of $-P^0\cdot\nabla P^0$ at an output mode $(n,l)$, without the phase. From \eqref{N:size}, $f^0_h=O(r^{|n_a|+|n_b|+1})$ and $f^0_z=O(r^{|n_a|+|n_b|})$ for the input modes $n_a,n_b$, and $f^0_z=0$ if both vanish. So for $n\ne0$ the function $\gamma=nf^0_\theta+lrf^0_z$ is $O(r^{|n|+1})$. Define $w$ and $\Phi_U$ by \prt{C}, (6), (7), with the time cutoff of Section 3. Then
\[
 w=O(t^2r^{|n|+2})\env,\qquad\phi=-\frac w{4l^2r^2t^2}=O(r^{|n|})\env ,\qquad \pa_t\phi=O(r^{|n|}/t)\env .
\]
In the computation of \prt{C}, Lemma 3 each remaining source is now $O(r^{|n|})\env$: for instance $4\nu l^2r^2t^2S_1=O(\nu t^3r^2)r^{|n|}\env$, $\nu t\,r\pa_rw=O(\nu t^3r^2)r^{|n|}\env$, and $\nu T(w+S_1)=O(\nu t^2+\nu^2t^4)r^{|n|}\env$.
The source of $P^0\cdot\nabla P^1+P^1\cdot\nabla P^0+P^1\cdot\nabla P^1$ has the same size. Indeed these forces are smooth fields bounded by $\nu t(1+tr^2)\env$, and only one derivative in $g_1'+g_2$ falls on the phase. This gives $O(\nu t^2+\nu t^3r^2)\,r\,\env$.
By \eqref{N:int} and Proposition 3 with $|n|\ge1$, all sources cost $C\int\n{r\env}dt\la\lam^{-1}$.

For $n=0$ the meridional source is $-(lf_z)'+il^2f_r$ with $f^0_z=O(r^2)$, $f^0_r=O(r)$. Put $w=-2il^2r\int s\,(\dots)f^0_zds$ and $\psi=-w\e^{-iltW}/(4l^2r^2t^2)$. The remaining sources are $O(r)\env$. The swirl source is $O(r^3)\env$. So $N_0(U-U_a)\la\lam^{-1}$ in all modes.

\emph{Size of $U_a$.} $U_{a,r}=O(r^{|n|-1})$ and the tangential components are $O(tr^{|n|})$ for $n\neq0$, with $U_{a,h}$ smooth. So $\n{U_a}_X\la\n{\env}+\n{tr\env}\la\lam^{-1}$, $\sqrt\nu\n{\nabla U_a}_{L^2_tX}\la\lam^{-1}$, $\n{(1,\Omega,\pa_z)U_{a,r}}_{L^2}\la\lam^{-1/2}$. The products $P\cdot\nabla U_a$ and $U_a\cdot\nabla P$ are bounded by $tr^2\env$ up to smaller terms, hence by $\lam^{-3/2}$ in $L^2_tY$.

\psec{N}{5}{Feedback}

\textbf{Proposition 4.} \emph{Let $D$ be as in {\rm\prt{F}} and let $V$ be the flat solution with zero data and force $f=\pn(D\cdot\nabla P+P\cdot\nabla D)$. Then $N_0(V)\le C\lam^{-2}N_1(D)$. The mean with force $\av(D\cdot\nabla P+P\cdot\nabla D)$ satisfies the bound of {\rm\prt{F}, Theorem 2}.}

Near the wall this is \prt{F}. Let $N_1(D)=1$ and $0<r\le\frac12$.

\textbf{Mild terms.} Separate $f_0=2it\,\Phi_D\pa_zP$, the part where $\pa_r$ falls on the phase of $P$. The rest costs at most $C\lam^{-1/2}$ in $L^2_tY$, hence $C\lam^{-2}$ in $N_0$.
For the swirl $P_\theta=r\hat\beta\e^{-iltW}$ the rest consists of $\hat\beta\,(1,\Omega)D_h$ (Cartesian components), $\hat\beta\,\Omega D_ze_z$ and terms with a further factor $r$. By Lemma 2 its $Y$ norm is at most
\[
 C\n{\env}_{L^2(dr)}\sup_r|\mathbf c|+C\sup_r(r\env)\,\n D_X\la R_t^{1/2}+R_t .
\]
This lies in $L^2_t$ with norm $C\lam^{-1/2}$, because $\int_0^\infty\min(1,\sigma^{-3/2})d\sigma<\infty$. If $\mathbf c$ were only bounded in $L^2(dr)$, the bound would be $\nu^{-1/4}$ and the argument would fail.
For $n\ne0$ all coefficients have one more factor $r$, except in $D_r\pa_rP_z$, and there the norm $Y$ has the factor $r$. Terms with $P^1$ multiplying $\nabla D$ cost $\sup(\nu t+\nu t^2r^2\env)\cdot\nu^{-1/2}\la\lam^{-1/2}$.

\emph{Times $t\ge\nu^{-1/2}$.} There $f_0$ is mild as well. Indeed $|f_0|\la tr^2\env|D_r|$. By Lemma 2 the part of $D_r$ from $\mathbf c$ costs
\[
 \n{t\,r^2\env}_{L^2(t>\nu^{-1/2};L^2(dr))}\la\lam^{-3/2}\Bigl(\int_{\lam^{-1/2}}^\infty\sigma^{2-15/2}d\sigma\Bigr)^{1/2}\la\lam^{-3/8}\le\lam^{-1/2},
\]
and the rest has a further factor $r$ and is smaller. So we may assume $t\le\nu^{-1/2}$, where $y(D)$ is defined. The same argument applies to the cross terms in the mean.

\textbf{The critical term.} Consider one mode $(n',l')$ of $D$, with $L'=|l'|\simeq L$ and $\hk=1+|n'|+L'r$. Denote by $\n\cdot_R$ the norm of $L^2(dr)$ on $r\simeq R$, $R=2^{-j}$, and by $y_R$ the part of $y(D)$ there. So $\sum y_R^2\la1$ and $\n{\Phi_D}_{L^2_t,R}\la(R/\hk)(L'\hk)^{-1/2}y_R$.

\emph{Region where the trivial bound suffices.} Let $r_*$ be defined by $\hk(r_*)=\lam^{-1}r_*^2$. Since $\hk/r^2$ decreases, $\hk\ge\lam^{-1}r^2$ for $r\le r_*$. There
\[
 \n{f_0}_{L^2_tY,R}\la\hk\,\sup_t(tR\,\env)\,\n{\Phi_D}_{L^2_t,R}\la\lam^{-1}R^{4/3}(L'\hk)^{-1/2}y_R\la\lam^{-1/2}R^{1/3}y_R .
\]
Let $\chi_*$ be a cutoff to $r\ge r_*$. It is a function of $r$, so it commutes with transport. \emph{From now on replace $f_0$ by $\chi_*f_0$ and $Z$ by $\chi_*Z$, and let $R\gtrsim r_*$, so that $\hk\le C\lam^{-1}R^2$.} Derivatives of $\chi_*$ cost $R^{-1}$, like those of other amplitudes. In particular $R\gtrsim\lam^{1/2}$, and $T_RR^2=\lam^{-1}R^{4/3}\gg1$.

\emph{The transported integral.} Define $\xi$ and $\xi_2$ by \prt{F}, (4), (6). In the variable $\varrho=r^2\simeq R^2$ one has $|\pa_r\Phi|^2+|\hk\Phi/r|^2\simeq R^2(|\pa_\varrho\Phi|^2+\hk^2R^{-4}|\Phi|^2)$, and
\[
 \int_{\mathbb R}\frac{ds}{R^2(\zeta+l's)^2+\hk^2R^{-2}}=\frac{\pi}{\hk L'} .
\]
So the gain in \prt{F}, Lemma 1 is the same in each annulus, with $T_R=(\nu L'^2R^2)^{-1/3}$ in place of $T$:
\begin{equation}\label{N:xiR}
 \sup_t\n\xi_R\la\frac{y_R}{\hk L'},\qquad\sup_t\n{\xi'}_R\la\frac{RT_R}{\hk}y_R,\qquad\sup_t\bigl(\n{\xi''}_R+L'^2R^2\n{\xi_2}_R\bigr)\la\frac{L'R^2T_R^2}{\hk}y_R .
\end{equation}
For the other contributions to $\xi'$ and $\xi''$ use $\hk\le C\lam^{-1}R^2$ and $\n{\Phi_D''}_{L^2_t,R}\la\nu^{-1/2}(R/\hk)+R^{-1}(1+\hk)(L'\hk)^{-1/2}y_R$.

\emph{Counts.} Let $Z=2it\,\xi\,\pa_zP$. The worst case is $|P|\simeq r\env$, and $t\env\la T_R$. Time norms in $L^2$ give the factor $T_R^{1/2}$. With $\lam^{-1}=T_RR^{2/3}$ up to powers of the bounded frequencies of $P$ and $L'\ge c$:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
 quantity of \prt{F}, Section 5 & size on $r\simeq R$ & bound\\\hline\rule{0pt}{12pt}%
 $\sup_t\n{w_a}$ & $\hk\,T_RR\,\n{\xi'}$ & $\lam^{-2}R^{2/3}y_R$\\
 $(\nu L)^{1/4}\n{w_a}_{L^2_tL^2}$ & & $\lam^{-7/4}R^{1/3}y_R$\\
 $\sqrt\nu\,\n{k w_a}_{L^2_tL^2}$ & & $\lam^{-2}R^{4/3}y_R$\\
 $\nu^{5/6}L^{2/3}\n{w_a'}_{L^2_tL^2}$ & & $\lam^{-4/3}R\,y_R$\\
 $\int\n q\,dt$, $q=ilW'G_1$ & $LR\,\hk\,T_R^2R\,\n\xi$ & $\lam^{-2}R^{2/3}y_R$\\
 $\n q_{L^2_tL^2}$ & $LR\,\hk\,T_R^{3/2}R\,\n\xi$ & $\lam^{-3/2}R\,y_R$\\
 $\n{h}$, term $\xi\pa_zP$ & $\hk\,RT_R^{1/2}\n\xi$ & $\lam^{-1/2}R^{2/3}y_R$\\
 $\n{h}$, term $4\nu l'^2r^2t\xi_2\pa_zP$ & $\nu\hk L'^2R^3T_R^{3/2}\n{\xi_2}$ & $\lam^{-1/2}R^{2/3}y_R$\\
 $\n{h}$, term $\nu Z''$ & $\nu\hk\,T_R^{3/2}R\,\n{\xi''}$ & $\lam^{-1/2}R^{2/3}y_R$\\
 $\n{h}$, term $\nu k_*^2Z$ & $\nu\hk^3R^{-1}T_R^{3/2}\n\xi$ & $\lam^{-1/2}R^{2}y_R$\\
 $\sqrt L\,\mathsf J(\Phi_a)$ & $(L\hk)^{1/2}\hk\,T_R^{3/2}R\,\n\xi$ & $\lam^{-2}R\,y_R$\\
 toroidal source & $L\hk\,T_R^{3/2}R\,\n{\Phi_D}_{L^2_t}$ & $\lam^{-3/2}R^{1/2}y_R$
\end{tabular}
\end{center}
The rows $\sqrt\nu\,kw_a$, $\nu k_*^2Z$ and $\mathsf J$ use $\hk\le C\lam^{-1}R^2$, the row with $w_a'$ uses $L\le C\lam^{-1}R$, and the last row uses $LR\le\hk$. Each bound has a positive power of $R$, so the sum over $R$ converges. The duality bound for $\mathsf J(\Phi_a)$ holds up to the axis, since $|(\kp z)'|\la\kp(|z'|+|z|/r)$. The slope $m_a$ has the kernel $ah$, which is bounded near the axis and exponentially small there for large $p$, so its estimates are those of \prt{F}.
The other steps of \prt{F}, Section 5 do not use the support. For $n=0$ the vorticity has the weight $r$, which improves the meridional rows. If $n'=n=0$, the force is a pure swirl and costs $\int\n{r^{-1}\hk^2f_0}dt\la\hk^{1/2}\lam^{-3/2}y_R\la\lam^{-2}Ry_R$. This proves the first claim.

\textbf{The mean.} In \prt{F}, Section 6 the field $\bar Z$ satisfies on $r\simeq R$ the same bounds as $Z$, and $L'$ is bounded. The weight $r^{-1/2}$ in $I_s,A_s,B_s$ is an $A_2$ weight on the plane, so the decomposition $\bar Z=\nabla^\perp\psi+\nabla\phi$ and elliptic regularity are bounded in these norms. The slope $m$ has the kernel $r^{|n|}$. The part with $r<r_*$ is estimated by \pP{Lemma 23.8} directly. $\square$

\psec{N}{6}{The packet square in the mean}

Let $S=\av(P_h\otimes P_h)$ and $S_0=\mathsf w\,e_\theta\otimes e_\theta$ its leading part, now with $|\hat\beta|$ in place of $|b|E$ for $n=0$. The angular mean of $S_0$ has the divergence $-(\mathsf w/r)e_r$, which is a gradient. The remaining part involves two different angular modes, so $\mathsf w=O(r^3)\env^2$.

Split $S_0=\chi S_0+(1-\chi)S_0$ with a cutoff $\chi=1$ for $r<\frac14$ and $\chi=0$ for $r>\frac12$. The outer part is smooth on the closed disk with an envelope $\e^{-c\sigma^3}$, as in \prt{C}. For the inner part let $\psi$ be the decaying solution of $\Delta\psi=-\operatorname{curl}\Div(\chi S_0)$ on the plane, and let $\chi_2$ be a cutoff equal to one for $r<\frac12$ and zero for $r>\frac34$. Up to a gradient,
\[
 -\Div(\chi S_0)=\nabla^\perp(\chi_2\psi)+\nabla^\perp((1-\chi_2)\psi).
\]
The first field is solenoidal with compact support. Its $I_s$ norm is bounded by that of $(1,\Omega)\nabla^2S_0$ with the weight $r^{-1/2}$, so by $C\n{r\env}_{L^2(dr)}\la R_t^{3/2}$. This is integrable in $t$, with integral $C\lam^{-1}$. So its contribution to the mean is $\la\eps^2\lam^{-1}=\mu$.
For the second field let $H$ be the harmonic function with $H=(1-\chi_2)\psi$ on $r=1$. Then $\nabla^\perp H$ is a gradient, and we replace $(1-\chi_2)\psi$ by $(1-\chi_2)\psi-H$, which vanishes on the circle as required in \prt{W}, Section 3. The field is smooth on the closed disk. All its derivatives are bounded by $C\n{S_0}_{L^1}\la R_t^5$. It is treated by the construction of \prt{W}, Sections 3--4, where only integrability of the envelope and $\int\omega(\delta\sigma)^2R_t^{10}d\sigma\la\delta^{3/2}$ are used.

The errors $P^0\otimes P^1$ and $P^1\otimes P^1$ contain no phase after averaging. Their divergence is bounded by $\nu t(1+tr^2)\env$, which has the norm $C\lam^{1/2}$ in $L^2_tL^2(dr)$ and costs $\nu^{-1/2}\eps^2\lam^{1/2}=\mu$. The force of the axial mean is $O(r)\env$, and $\int\n{\nabla(r\env)}_{L^2}dt\la\lam^{-1}$.

\psec{N}{7}{The nonlinear argument}

The scheme of \prt{C}, Section 5 applies with $P,U_a$ from Sections 3 and 4. We check the coefficient errors near the axis. By \prt{Q}, Section 5 the coefficients $K_c$ satisfy $|K_c|\la e\,h$ in $L^2(dr;H^1_\theta)$ and $\la eh^{3/4}$ in $L^\infty_rH^1_\theta$, $h=\nu t=\lam^2\sigma$, and their derivatives are $\la eh^{1/2}$ in $L^2(dr;H^1_\theta)$.
\begin{itemize}
\item \emph{Linear packet.} $\nu|D^2P_h|\la\nu(t^2r^2+t+\nu t^3)\,r\,\env+\nu(1+\nu t^3)^{1/2}\env$. With the factor $eh$ the $\Y$ norm is $\la e\lam^{5/2}$. The source $(\pa_t+B_f)P=O(\nu t\,r)\env$ and the layers cost less.
\item \emph{Packet square.} The convection term is $O(r)\env$, because the swirl gives $-r\hat\beta^2e_r$. The costs are $\n{eh^{3/4}r\env}_{L^2_tL^2(dr)}\la e\lam$ and $\n{eh^{1/2}\sup|P|^2}_{L^2_t}\la e\lam^{1/2}$.
\item \emph{Feedback in moving coordinates.} At $r\simeq R_t$ the function $h^{3/4}t\,r\env$ has the size $\lam^{1/2}\sigma^{1/4}$, so its supremum is $\la\lam^{3/8}$. By \prt{L}, Proposition 6 the additional cost is $e\lam^{-9/8}N(D)\ll\lam^{-2}N(D)$.
\item \emph{Linear terms on $\eps P$.} $DP_h=O(tr^2+1)\env$ and its coefficient is $\la\nu eh^{1/2}$. The $\Y$ norm is $\la E_0\nu e\lam^{-1/2}$, which is the size allowed in \prt{C}. The means act through $D(Cd)$, which is bounded in $L^2(dr;H^1_\theta)$ by $M_+$, and $\sup_r|P|\in L^2_t$ with norm $C\lam^{-1/2}$. The drift $b_{\rm w}$ lives near the wall.
\item \emph{$U_a$.} $\mathcal G(U_a)\la\lam\,\sigma^{j}\min(1,\sigma^{-7/4})$ with small $j$, and the factor $(\sqrt\nu t)^{3/4}$ of \pP{(20.8)} is small for $\sigma\ll\lam^{-1/2}$. So the response is again $\la e\lam^{-1}$.
\end{itemize}
Hence the inequalities of \prt{C}, Section 5 hold, and the bootstrap closes for $|\eps|\le c\lam^2$. $\square$

\suppart{A}{A}{Smooth perturbations with a radial component}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\TT}{}\renewcommand{\TT}{\mathbb T}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\neq}}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\A}{}\renewcommand{\A}{\mathcal A}
\providecommand{\Y}{}\renewcommand{\Y}{\mathcal Y}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\Dt}{}\renewcommand{\Dt}{\mathcal D}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\si}{}\renewcommand{\si}{\sigma}
\providecommand{\hk}{}\renewcommand{\hk}{\hat\kappa}
\providecommand{\binf}{}\renewcommand{\binf}{b^\infty}
\providecommand{\SC}{}\renewcommand{\SC}{\mathscr S}
\providecommand{\LC}{}\renewcommand{\LC}{\mathscr L}
\providecommand{\Ea}{}\renewcommand{\Ea}{\mathsf E_a}
\providecommand{\Em}{}\renewcommand{\Em}{\mathsf E_m}
\providecommand{\vt}{}\renewcommand{\vt}{\vartheta}
\psec{A}{1}{Result}

Let $W=1-r^2$, $\lam=\nu^{1/3}$, $\vs=1-r$. Let $\hh$ be a smooth solenoidal field on the closed pipe with finitely many modes, $\hh=0$ on the wall and zero axial mean. Nothing else is assumed. For each axial frequency $\ell>0$ let $\binf_\ell(r,\theta)$ be the tangential amplitude that the inviscid flow linearized at $We_3$ leaves for $t\to\infty$ (Sections 2 and 3).

\textbf{Theorem.} \emph{There are $c,C,\nu_0>0$, depending on $\hh$, such that for $\nu\le\nu_0$ and $|\eps|\le c\,\nu^{2/3}$ the solution from $We_3+\eps\hh$ is global and strong, and $\sup_t\n{p(t)}_{L^2}\le C\eps^2\nu^{-4/3}$ with $p=\av u_3-W$.}

The theorem is conditional on the estimates of \CMWZ. For $\hh_r=0$ it is the theorem of Parts C and N. There is no uniformity on the unit ball of $H^2$; what the other parts use from here are single estimates.

\textbf{Outline.} Three facts make the radial component harmless.
\begin{itemize}
\item \emph{Regularity of the scattered amplitude} (Sections 2--3). In the variable $x=r^2$ the scaling field $x\pa_x-t(\pa_t+i\ell)$ commutes with the inviscid flow up to bounded terms. So the amplitude has two derivatives, uniformly in time, with explicit weights at the wall and at the axis.
\item \emph{The wall} (Section 4). The toroidal scalar at $r=1$ is conserved and vanishes initially. So $\binf=0$ at the wall. The only wall layer comes from the slip of the potential, which decays like $1/t$.
\item \emph{The early radial velocity} (Section 6). $v_r=O(1/t)$, and the radial derivative of a remainder $D$ is $O(t)$ for $t\le\lam^{-1}$. So $v_r\pa_rD$ is as small as the other mild terms.
\end{itemize}

\psec{A}{2}{The inviscid equations in $x=r^2$}

Let $n\ne0$, $m=|n|$, and take the axial frequency $l>0$. Put $\eta_0=l^2/n^2$, $\kp^2=n^2+l^2x$, $A=d/dx$, $\vt=\frac12(-m+\sqrt{m^2+4})\in(0,1)$. With $\Phi=-irv_r=r^m\phi$ and $T\Phi=4n^2r^m\kp^{-2}\chi$ the radial vorticity equation without viscosity becomes
\begin{equation}\label{A:inv}
 \pa_t\chi=-il(W\chi+\phi),\qquad\chi=\SC\phi,\quad\phi(t,1)=0 ,
\end{equation}
\begin{equation}\label{A:Sj}
 \SC=x(1+\eta_0x)A^2+\bigl[(m+1)+\eta_0mx\bigr]A+\eta_0v_0-\delta x,\qquad v_0=-\tfrac m2-\tfrac{m^2}4,\quad\delta=\tfrac14\eta_0^2m^2 .
\end{equation}
Let $w=x^m(1+\eta_0x)^{-2}$ and $p=x^{m+1}(1+\eta_0x)^{-1}$. Then $w\SC f=(pf')'+(\eta_0v_0-\delta x)wf$. So $\SC$ with $f(1)=0$ is symmetric in $L^2(w\,dx)$. Let $\langle\cdot,\cdot\rangle$ be this scalar product, and put
\[
 \LC=W+\SC^{-1},\qquad |f|_a^2=\int_0^1x^a|f|^2dx,\qquad\Ea(f)^2=\int_0^1x^{a+1}|f'|^2dx .
\]
\textbf{Lemma 1.} \emph{(i) $-\SC$ is positive, and $\langle-\SC f,f\rangle\simeq\Em(f)^2$. (ii) $\LC$ is self-adjoint, its spectrum is $[0,1]$, and it has no eigenvalues. (iii) Let $-2\vt<a\le m$. For $z\notin[0,1]$ and $f(1)=0$ one has $\Ea(\SC^{-1}(\LC-z)^{-1}f)\le C_a\Ea(f)$ with $C_a$ independent of $z$.}

\emph{Proof.} (i) Let $b=\frac12(m-1)$ and $h=(1+\eta_0x)^{-b}$. Then
\[
 -\frac{(ph')'}{wh}=\eta_0b\,\frac{(m+1)+b\eta_0x}{1+\eta_0x}>\eta_0v_0 .
\]
The quotient is monotone in $\eta_0x$. Its values at $0$ and $\infty$ exceed $\eta_0v_0$ by $\eta_0(\frac34m^2+\frac m2-\frac12)$ and $\eta_0(2m^2+1)/4$. With $f=hG$ this gives $\langle-\SC f,f\rangle\ge\int ph^2|G'|^2dx$.

(ii) $\SC^{-1}$ is compact, so only eigenvalues have to be excluded. Let $(W-z)\SC f+f=0$, $f\ne0$. Then $z$ is real. If $x_c=1-z\in(0,1)$, then $f(x_c)=0$, because $\SC f\in L^2$. On an interval where $W<z$ and $f$ vanishes at its ends, or at the regular end $0$, pairing with $w\bar f/(W-z)$ gives $\langle-\SC f,f\rangle=\int w|f|^2/(W-z)\le0$. So $f=0$ there. On $(0,\min(x_c,1))$, where $W-z=x_c-x>0$, put $f=hG$ and $G=(x_c-x)k$. Integrating by parts,
\[
 \langle-\SC f,f\rangle\ge\int ph^2|G'|^2dx\ge\int\frac{(ph^2)'}{x_c-x}|G|^2dx=\int\bigl[(m+1)+\eta_0x\bigr]\frac{w|f|^2}{x_c-x}dx .
\]
The equation says that the left side is $\int w|f|^2/(x_c-x)$. So $f=0$.

(iii) Suppose that (iii) fails. Then there are $z_i\to z_0\in[0,1]$ and $u_i$ with $(W-z_i)\SC u_i+u_i=f_i$, $\Ea(u_i)=1$, $\Ea(f_i)\to0$, since the bound is clear away from $[0,1]$. Put $g_i=f_i-u_i$, so $\SC u_i=g_i/(W-z_i)$. Away from $x=0$ the $g_i$ are bounded in $C^{1/2}$ and a subsequence converges uniformly.

\emph{$z_0\in(0,1)$.} The function $u_i'$ is, up to compact terms, the integral of $g_i/(W-z_i)$, and this is a compact function of $g_i\in C^{1/2}$ in $L^2$ near $x_c$. So $u_i\to u$, and $u$ solves the limit equation with $W-z_0\mp i0$. The imaginary part of its pairing with $u$ gives $u(x_c)=0$. Then $u$ gives an eigenfunction, and $u=0$ by (ii), which contradicts $\Ea(u)=1$. \emph{$z_0=0$.} Here $g_i(1)=0$, so $|g_i|\la(1-x)^{1/2}$, and the same argument applies up to $x=1$.

\emph{$z_0=1$.} Let $\si_i=1-z_i\to0$, so $W-z_i=\si_i-x$. The trace bound used below for $a<0$ fails for $a=0$, by a logarithm. So the case $a=0$ is obtained from $a<0$ and $a>0$ by interpolation of the map $f'\mapsto(\SC^{-1}(\LC-z)^{-1}f)'$ between weighted $L^2$ spaces. If $a<0$, subtract the constant $f_i(0)=O(\Ea(f_i))$ from $f_i$ and, with a cutoff, from $u_i$. This changes the equation only by $f_i(0)\,O(|\si_i|+x)$. For $x\ge2|\si_i|$ pair the equation with $x^{a-m}w\bar u_i$. The leading part $-(xA^2+(m+1)A)+x^{-1}$ has the Mellin symbol $-s^2-ms+1$. On the line $\mathrm{Re}\,s=-a/2$ its real part is at least $1+\frac{m^2}4-\frac{(m-a)^2}4$, which is positive for $a>-2\vt$. So the part $x\ge2|\si_i|$ is controlled by the part $x\le2|\si_i|$ up to $o(1)$, and $U_i(y)=|\si_i|^{a/2}u_i(|\si_i|y)$ does not tend to zero. As before it converges on compact sets of $[0,\infty)$ to $U\neq0$ with
\[
 \int_0^\infty y^{a+1}|U'|^2+y^{a-1}|U|^21_{y>2}\,dy<\infty,\qquad(\omega-y)(yU''+(m+1)U')+U=0,\quad|\omega|=1 .
\]
At infinity $U$ behaves like $y^\vt$ or $y^{-m-\vt}$, and the first is excluded. So $U$ has finite energy for $a=m$ as well. If $\omega$ is not real, the imaginary part of the pairing with $U$ gives $U=0$. If $\omega=\pm1$, use the proof of (ii) on $(0,\infty)$ with $\eta_0=0$, after $U(1)=0$ in the case $\omega=1$. So $U=0$, a contradiction. $\square$

\textbf{Consequences.} Let $\eta$ solve $\SC\eta=0$, $\eta(1)=1$, and be regular at $0$. By Green's formula $\langle u,\eta\rangle=p(1)(\SC^{-1}u)'(1)$. Consider
\[
 \pa_tu=-il\LC u+g(t)+\beta(t)\eta,\qquad g(t,1)=0 .
\]
For $a=m$, (iii) says that $K=(-\SC)^{-1/2}$ satisfies $\sup_z\n{K(\LC-z)^{-1}K}\le C$. So $K$ is $\LC$-smooth in the sense of Kato. Moreover $(\LC-z)^{-1}\eta=\eta/(W-z)-(\LC-z)^{-1}Y_z$ with $Y_z=\SC^{-1}[\eta/(W-z)]$, and the derivative of $Y_z$ has only a logarithmic singularity. So $\mathrm{Im}\langle(\LC-z)^{-1}\eta,\eta\rangle$ is bounded, and $\eta$ is a smooth vector. This gives
\begin{equation}\label{A:kato}
 \sup_t|u|_m+\n{\Em(\SC^{-1}u)}_{L^2_t}\le C\bigl(|u(0)|_m+\n{\Em(g)}_{L^2_t}+\n\beta_{L^2_t}\bigr).
\end{equation}
The slope $(\SC^{-1}u)'(1)$ has the same bound in $L^2_t$ if $\beta=0$. For the part from $\beta$ one has to add $\n{\log|\omega|\,\hat\beta}_{L^2(|\omega|<1)}$, since $\mathrm{Re}\langle(\LC-z)^{-1}\eta,\eta\rangle=O(\log|z|)$ at $z=0$. If $u=0$ for $t\le0$, then (iii) and Plancherel's theorem in $t$ give, for $-2\vt<a\le m$, the following bound. For the part from $\beta$ write $\eta=(1-\chi_w)\eta+\chi_w\eta$ with a cutoff $\chi_w$ to a neighbourhood of the wall, and use (iii) for the first part and $Y_z$ for the second.
\begin{equation}\label{A:katoa}
 \n{\Ea(\SC^{-1}u)}_{L^2_t}\le C_a\bigl(\n{\Ea(g)}_{L^2_t}+\n\beta_{L^2_t}\bigr).
\end{equation}

\psec{A}{3}{Two derivatives of the amplitude}

Let $f(t,x)=\e^{iltW}\chi(t,x)$ and $\Gamma=A-ilt$. Then $Af=\e^{iltW}\Gamma\chi$. The field $\Gamma$ commutes with $\pa_t+ilW$ but not with $\SC$. We use
\[
 Z=xA-t(\pa_t+il),\qquad\SC'=\eta_0x^2A^2+\eta_0mxA+\eta_0v_0-2\delta x .
\]
Direct computation gives $Z\SC=\SC Z-\SC+\SC'$, $Z(\pa_t+il)=(\pa_t+il)(Z+1)$ and $Zx=x(Z+1)$. Put $\chi_0=\chi$, $\phi_0=\phi$, $\chi_{k+1}=Z\chi_k$, $\phi_{k+1}=Z\phi_k-\phi_k$. Then
\begin{equation}\label{A:Zeq}
 (\pa_t+ilW)\chi_k=-il\phi_k,\quad\SC\phi_1=\chi_1-\SC'\phi,\quad\SC\phi_2=\chi_2-2\SC'\phi_1-\SC'\phi+2\delta x\phi ,
\end{equation}
and similarly for $k=3$. Moreover $x\Gamma\chi_k=\chi_{k+1}-ilt\phi_k$. With $\beta(t)=A\phi(t,1)$ the values at $x=1$ are
\begin{equation}\label{A:Zbd}
 \phi_1=\beta,\qquad t(\pa_t+il)\beta=A^2\phi-A\phi_1,\qquad\phi_2=2A\phi_1-A^2\phi-\beta,\qquad\pa_t\chi=0 .
\end{equation}
For $R=2^{-i}\le\frac12$ let $\n\cdot_R$ be the norm of $L^2((R,2R),dr/r)$.

\textbf{Lemma 2.} \emph{Let $\chi(0)$ be smooth on $[0,1]$, and $\phi(0)=\phi'(0)=0$ at $x=1$. Uniformly in $t\ge0$ and $R$:}

\emph{(a) $|f|_a+|xAf|_a\le C_a$ for small $a>0$, and $|W(xA)^2f|_b\le C_b$ with $b=m$ if $m\ge3$ and small $b>0$ if $m\le2$; on $x\ge\frac12$, $|Af|\le C(1+|\log W|)$, and $A^2f$ is the sum of a function bounded by $C/W$ and of a function bounded in $L^2$;}

\emph{(b) $\sum_{k\le2}\n{(r\pa_r)^k(r^mf)}_R\le CR$ for $R\le\frac14$;}

\emph{(c) $\n\Phi_R+\n{r\pa_r\Phi}_R\le CR(1+t)^{-1}$, $\n\Phi_R\le CR^{-1}(1+t)^{-2}$, and $|\beta|\le C(1+t)^{-1}$.}

\emph{Proof.} \emph{First derivative.} By \eqref{A:kato}, $\Em(\phi)$ and $\beta$ lie in $L^2_t$. We have $\Em(\SC^{-1}\SC'\phi)\la\Em(\phi)$. So by \eqref{A:Zeq}, \eqref{A:Zbd} the function $\chi_1$ solves $\pa_t\chi_1=-il\LC\chi_1+il\SC^{-1}\SC'\phi-il\beta\eta$, and \eqref{A:kato} gives $\Em(\phi_1)\in L^2_t$. Multiply $\chi_k$ by a cutoff in time that vanishes for $t\le1$. By \eqref{A:katoa} the same holds on $t\ge1$ with $\Ea$, $-2\vt<a\le m$. Since $\pa_t(\e^{iltW}\chi_k)=-il\e^{iltW}\phi_k$, and $\n{\mathsf E_{2m-a}(\SC^{-1}\e^{-iltW}\psi)}_{L^2_t}\la|\psi|_{2m-a}$ by Plancherel's theorem, duality gives
\begin{equation}\label{A:dual}
 \sup_t|\chi_k|_a\le C_a\bigl(1+\n{\Ea(\phi_k)}_{L^2_t}+\n{\phi_k(\cdot,1)}_{L^2_t}\bigr),\qquad0<a\le m .
\end{equation}
The function $u=ilt\phi$ vanishes at $x=1$ and satisfies $(\SC-x^{-1})u=A\chi-x^{-1}\chi_1$. The operator $-\SC+x^{-1}$ is positive, with the exponents $\vt$, $-m-\vt$ at $0$. So $|u|_a\la|\chi|_a+|\chi_1|_a$ for small $a>0$, and $|xAf|_a=|\chi_1-u|_a\le C$. Finally $\beta$ is a multiple of $\langle\chi,\eta\rangle=\int\e^{-iltW}f\eta w\,dx$, and one integration by parts gives $|\beta|\le C/(1+t)$.

\emph{Second derivative.} By \eqref{A:Zbd} $\chi(t,1)=\chi(0,1)$, so $A^2\phi(t,1)=\chi(0,1)/(1+\eta_0)+C\beta$. And $A\phi_1(t,1)$ is $\beta\eta'(1)$ plus the slope of $\SC^{-1}(\chi_1-\SC'\phi)$. This slope lies in $L^2_t$ by the remark after \eqref{A:kato}, because $\beta\in L^{4/3}_t$ and so $\hat\beta\in L^4$. Hence $\phi_2(\cdot,1)=\beta_\infty+\ell_2$ with a constant $\beta_\infty$ and $\ell_2\in L^2_t$, and
\[
 \pa_t\chi_2=-il\LC\chi_2+il\bigl[\SC^{-1}(2\SC'\phi_1+\SC'\phi-2\delta x\phi)-\ell_2\eta\bigr]-il\beta_\infty\eta .
\]
All terms except the last contribute a function that is bounded in $|\cdot|_a$, $0<a\le m$. The last contributes a multiple of $G(t)=\int_0^t\e^{-ils\LC}\eta\,ds$, and integrating the equation of $\e^{-ils\LC}\eta$ gives
\[
 ilWG=\eta-\e^{-ilt\LC}\eta-il\SC^{-1}G .
\]
Let $|y|_{2m-b}\le1$, or let $y$ be a unit mass at a point of $[\frac12,1)$, and $Y=\SC^{-1}y$. By the choice of $b$, $|Y|_m+|xAY|_m\le C$. Then $\langle\SC^{-1}G,y\rangle=\langle G,Y\rangle$. By Lemma 1 there is a solution $s$ of $\LC s=\eta$ with $|s|\le C/W$. So $il\langle G,Y\rangle=\langle s,Y\rangle-\langle s,\e^{ilt\LC}Y\rangle$. The function $\e^{ilt\LC}Y$ vanishes at $x=1$. By the first step its product with $\e^{iltW}$ or $\e^{-iltW}$ has a derivative bounded in $L^2(\frac12,1)$. So it is at most $C(1-x)^{1/2}$ there, and the pairing with $s$ is bounded. Hence $\SC^{-1}G$ and $WG$ are bounded on $[\frac12,1]$, and $|WG|_b\le C$.

We have $(xA)^2f=\e^{iltW}(\chi_2-u_1-xv)$ with $u_1=ilt\phi_1$, $v=ilt\Gamma\phi$. They take the value $ilt\beta=O(1)$ at $x=1$ and satisfy
\begin{equation}\label{A:uv}
 (\SC-x^{-1})u_1=A\chi_1-x^{-1}\chi_2-\SC'u,\qquad(\SC-x^{-1})v=A\Gamma\chi-[A,\SC]u-x^{-2}(\chi_2-u_1-x\Gamma\chi).
\end{equation}
By Hardy's inequality at the wall $u_1$ and $xv$ are bounded in $|\cdot|_b$, since $\frac12(b+3)<m+\vt$. On $[\frac12,1]$ they are bounded. This proves (a).

\emph{The axis.} All estimates hold for $t<0$ as well. Let $\rho$ be a smooth function with $\rho=1$ near $0$ and support in $z<\frac14$. Put $\chi^{II}=\rho(\LC)\chi$ and $\chi^I=\chi-\chi^{II}$. These are averages of $\chi(t+s)$ in $s$ with a rapidly decreasing kernel, so the bounds above hold for both.

On $x\le\frac12$ we have $W\ge\frac12$, and the frequencies of $\chi^{II}$ satisfy $z<\frac14$. So $\chi^{II}=-\phi^{II}/(W-z)$ in the Fourier variable, that is $\SC\phi^{II}=-k_x*\phi^{II}$ with a kernel rapidly decreasing in $t$ and smooth in $x$. Since $(ilt)^2\phi=Au-v$, $x\phi=O(t^{-2})$ in $|\cdot|_b$. By the inequality in the proof of Lemma 1 (ii) the operator $-\SC-(W-z)^{-1}$ is positive on functions that vanish at $x=\frac12$, uniformly in $z\le\frac14$. So by elliptic regularity $|A^k\phi^{II}|+|A^k\chi^{II}|\le C(1+t)^{-2}$ on $x\le\frac14$, and $|A^kf^{II}|\le C$ for $k\le2$.

For $\chi^I$ the same argument applies near the wall, where $W$ is smaller than all frequencies. So $\chi^I(t,1)=0$, $\beta_\infty=0$, and near the wall all derivatives of $\phi_k^I$ are averages of $\phi_k^I$. By \eqref{A:Zbd}, its analogue for $k=3$, and \eqref{A:katoa}, $\phi^I_k(\cdot,1)\in L^2_t$ and $\Ea(\phi^I_k)\in L^2(t\ge1)$ for $k\le3$ and $-2\vt<a\le m$. Pair $(\SC-x^{-1})(ilt\phi_k)=A\chi_k-x^{-1}\chi_{k+1}-\dots$ with solutions of the adjoint problem and use $\chi_k=\SC\phi_k+\dots$. This gives $\int_1^\infty|t\phi^I_k|_{a+1}^2dt\le C_a$ for $k\le2$.

Let $a<0$, $X=R^2$, $x\simeq X$. For $s\le1/X$ the last two bounds give $|\phi_k^I(s,x)|\le(s^{a/2}+X^{-a/2})\alpha(s)$ with $\alpha\in L^2$. So the times $s\le1/X$ contribute to $\e^{iltW}\chi^I_k$ at most $C(1+X^{-(a+1)/2})$. For $s\ge1/X$ use duality with $\psi$ supported in the ring. There $\phi_k$ may be multiplied by a cutoff to a larger ring, and $|\phi_k|/x\le|s\phi_k|$. The contribution in $\n\cdot_R$ is $CX^{-(a+1)/2}$. For $m=1$ we have $2\vt=\sqrt5-1>1$ and choose $a<-1$. For $m\ge2$ take $a$ close to $-2\vt$. In all cases $r^m(1+X^{-(a+1)/2})\la R$. The equations for $u$ and \eqref{A:uv}, whose Green functions have the exponents $\vt$ and $-m-\vt$, carry this over to $u$, $xAu$, $u_1$, $xv$. This proves (b). Now (c) follows from $u=ilt\phi$ and $(ilt)^2\phi=Au-v$. $\square$

\textbf{The amplitudes.} Let $f_w(t,r)=\e^{iltW}T\Phi$ and $\hat\omega(t,r)=\e^{iltW}\Omega$. From $\pa_t\hat\omega=-2in\kp^{-2}\e^{iltW}\Phi$ and \eqref{A:inv}, $\hat\omega-\frac{2n}{l\kp^2}r^mf$ does not depend on $t$. It is smooth, and it is $O(r^m)$. So for both amplitudes $g$
\begin{equation}\label{A:amp}
\begin{gathered}
 \sum_{k\le2}\n{(r\pa_r)^kg}_R\le CR\quad(R\le\tfrac14),\qquad\hat\omega(t,1)=0,\\
 |\pa_rg|\le C(1+|\log\vs|),\qquad\pa_r^2g=O(\vs^{-1})+O_{L^2}(1)\quad(r\ge\tfrac12).
\end{gathered}
\end{equation}
In particular $\n{\vs\pa_r^2g}_{L^2(r\ge1/2)}\le C$ and $|\hat\omega|\le C\min(r,\vs^{1/2})$. Moreover $\hat\omega\to\hat\omega^\infty$ with $\binf=lr\hat\omega^\infty$, and $\n{\hat\omega(t)-\hat\omega^\infty}_R\le C/(Rt)$. The radial velocity satisfies
\begin{equation}\label{A:vr}
 |v_r|\le C\min\Bigl(\frac1t,\ \frac1{rt^{3/2}},\ \frac\vs t\Bigr),\quad t\ge1 .
\end{equation}
The first two bounds follow from (c) and $\n\cdot_\infty^2\la\n\cdot_R(\n\cdot_R+\n{r\pa_r\cdot}_R)$, and the third from the boundedness of $Au$ near the wall. For $n=0$ there is no coupling. The amplitudes do not depend on $t$, they are smooth, and the same bounds follow by integration by parts.

\psec{A}{4}{The packet}

Let $E=\exp(-\frac43l^2r^2\nu t^3)$. Let $\hat\omega_m$ be a smooth approximation of $\hat\omega$ at the scale $\min(\lam,r/8)$ that vanishes for $\vs\le\lam$, and for $n\ne0$
\begin{equation}\label{A:pk}
 \Omega_P=\e^{-iltW}E\hat\omega,\qquad\Phi_P=E\Phi^0+\Phi_v+\Phi_c,\qquad\Phi_v=-\tfrac23nl\,\nu t\,\e^{-iltW}E\hat\omega_m .
\end{equation}
Here $\Phi^0$ is the inviscid potential and $\Phi_c$ removes its slip. For $t\ge\nu^{-1/2}$ all fields are cut off as in \prt{N}, Section 3. In the region $\vs\le\lam$ the time-dependent part of $\hat\omega$ in $\Omega_P$ is also cut off. For $n=0$ take the exact swirl (2) of \prt{N} and $\Phi_v=0$.

\textbf{The wall layer.} Let $\beta_E(t)=\pa_r(E\Phi^0)(t,1)$. It vanishes at $t=0$ because $\hh$ is no-slip, $|\beta_E|\la(1+t)^{-1}$, and $|\beta_E'|+|\beta_E''|\la(1+t)^{-2}$, since $\pa_t\beta$ is an integral of $\Phi^0$ against a smooth function. So
\begin{equation}\label{A:bh}
 |\hat\beta_E(\omega)|\la\log(2+|\omega|^{-1})(1+\omega^2)^{-1}.
\end{equation}
Let $\Phi_c$ be the causal solution of $(\pa_t+ilW-\nu T)T\Phi_c=0$ with $\Phi_c(1)=0$, $\Phi_c'(1)=-\beta_E$ \pP{Lemma 17.4}. Its transform is $-\hat\beta_EV_b/V_b'(1)$. Put $\mathsf A=\lam^{-1}+\nu^{-1/2}|\omega|^{1/2}$. By \pP{(10.12), (14.6)} and the weight $\e^{c\mathsf A\vs}$, $|\pa_r^iU_b/V_b'(1)|\la\mathsf A^{1+i}\e^{-c\mathsf A\vs}$ for $i=0,1$. Moreover $V_b/V_b'(1)$ equals $O(\mathsf A^{-1}\e^{-c\mathsf A\vs})$ plus $a_b(\omega)H$ with $TH=0$, $H(1)=1$, $a_b=O(\mathsf A^{-1})$. So
\[
 \Phi_c=\Phi_{\rm loc}+q_0(t)H,\qquad\sup_t|q_0|\la\sqrt\nu,\qquad\n{q_0}_{L^2_t}\la\n{\mathsf A^{-1}\hat\beta_E}\la\sqrt\nu\,\log^{3/2}(1/\nu).
\]
The layer has the following sizes. By Plancherel's theorem, and for the sup norm in $\vs$ after a dyadic decomposition in $\omega$,
\begin{equation}\label{A:lay}
 \n{\Phi_c'}_{L^2_tL^\infty}+\n{\vs T\Phi_c}_{L^2_tL^\infty}\la1,\quad\n{\Phi_c'}_{L^2_tL^2}+\n{\vs T\Phi_c}_{L^2_tL^2}\la\nu^{1/4},\quad\n{\vs^{1/2}\Phi_c'}_{L^2_tL^2}\la\sqrt\nu\log^{3/2}(1/\nu).
\end{equation}

\textbf{Lemma 3.} \emph{Let $v$ be the flat solution with $v(0)=\hh$ and $P$ the field with the scalars \eqref{A:pk}. Then $N_0(v-P)\le C\lam$.}

\emph{Proof.} Besides the sources of \prt{C}, Proposition 1 and \prt{N}, Proposition 3 we use the following ones, with their costs in $N_0$: a rough source $h_1'+h_2$ costs $\nu^{-1/2}\n{(h_1,h_2/k)}_{L^2_tL^2}$ (\prt{L}, Proposition 2), a toroidal source $\chi$ costs $\nu^{-1/2}\n{r\kp\chi}_{L^2_tL^2}$ \pP{Lemma 19.1}, and sources $g_0$, $\chi_0$ that vanish at the wall cost $\n{\sqrt\kp D_kg_0}_{L^2_tL^2}$, $\n{\kp^{5/2}D_k\chi_0}_{L^2_tL^2}$ \pP{Lemmas 14.15, 19.3, 19.5}. The data of $v-P$ vanish. We list the residuals of $P$ in the two equations (1) of \prt{C}.

\emph{(a) The inviscid part.} $T(E\Phi^0)=ET\Phi^0+2E'\Phi^{0\prime}+(E''+b_1E')\Phi^0$. By \eqref{A:inv} and \prt{C}, (3),
\[
 (\pa_t+ilW-\nu T)(ET\Phi^0)+ilcE\Phi^0=-\nu\,\e^{-iltW}\bigl[4iltr\pa_r+2ilt(1+rb_1)+T\bigr](Ef_w).
\]
The terms with $\nu t$ cost $C\nu\int_0^{1/\lam}t\,dt=C\lam$. The term $\nu T(Ef_w)$ is rough with $h_1=\nu(Ef_w)'$ and costs $\nu^{1/2}\lam^{-1/2}=\lam$. For the other terms put $\zeta=(\pa_t+ilW)\Phi^0$. It vanishes at the wall, and $T\zeta=il(-c\Phi^0+2W'\Phi^{0\prime}+(W''+b_1W')\Phi^0)$. So $\n{\zeta'}\la\n{r\Phi^0}=O(t^{-2})$ and $(\pa_t+ilW)\Phi^{0\prime}=\zeta'-ilW'\Phi^0=O(t^{-2})$. Since $E'=O(\nu t^3r)$, the operator $\pa_t+ilW$ applied to $2E'\Phi^{0\prime}+(E''+b_1E')\Phi^0$ gives $O(\nu t)$ in $L^2$. The viscous term is $O(\nu^2t^4)$, because $\Phi^{0\prime\prime\prime}=O(t)$. Both cost $C\lam$.

\emph{(b) The toroidal equation.} The residual of $\Omega_P$ is $O(\nu t)$ and $\nu E\hat\omega''$. In $\vs>\lam$ the latter is at most $\nu\lam^{-1}$ in $L^2$ by \eqref{A:amp}, and costs $\lam^{2}\lam^{-1}$. The part cut off in $\vs\le\lam$ has $|\hat\omega|\la\lam^{1/2}$, hence residual $O(\lam\cdot\lam^{1/2}\cdot\lam^{1/2})$, with the same cost. There the source $2in\kp^{-2}\Phi^0$ remains. It is $O(\lam^{3/2}/t)$ in $L^2$.

\emph{(c) The viscous coupling.} By \prt{C}, (4) the terms $2\nu nlT\Omega_P$ and $(\pa_t+ilW-\nu T)T\Phi_v$ cancel up to
\[
 \nu tT\bigl[\e^{-iltW}E\pa_t\hat\omega_m\bigr],\quad\nu^2t\,T[\e^{-iltW}(t\hat\omega_m',\hat\omega_m'')],\quad\nu\,\hat\omega_m'',\,\nu t\,\hat\omega_m',\quad2\nu nl\,T[\e^{-iltW}E(\hat\omega-\hat\omega_m)] .
\]
Since $\pa_t\hat\omega=-2in\kp^{-2}\e^{iltW}\Phi^0$ and $T\Phi^0$ is bounded, the first is $O(\nu t)$. A derivative of $\hat\omega_m$ beyond the second costs $\lam^{-1}$, and $\n{\hat\omega_m''}\la\lam^{-1}$. So the second is $O(\nu^2(t^4+t^3\lam^{-1}+t^2\lam^{-2}+t\lam^{-3}))=O(\lam^2)$, and the rest is $O(\lam^2)$. All cost $C\lam$.

\emph{(d) The layer.} $\Phi_c$ has no residual in the vorticity equation except $ilc\Phi_c$. The part $\Phi_{\rm loc}$ is small in $L^1_tL^2$: with $\gamma\simeq\sqrt\nu$ from the exponential weight the cost is $\gamma^{-1/2}\n{\mathsf A^{-3/2}\hat\beta_E}\la\lam^{5/4}$ up to logarithms. For $q_0H$ take a cutoff $g_1=g(\vs/\lam^{3/4})$. The part $q_0Hg_1$ costs $\gamma^{-1/2}\n{q_0}\lam^{3/8}$ and $q_0H(1-g_1)$ costs $\n{q_0}\lam^{-3/8}$ as a source $g_0$. Both are $O(\lam^{9/8})$ up to logarithms. The same holds for $2in\kp^{-2}\Phi_c$. Finally $\nu\kp^{-4}T\Phi_c$ costs $\nu\gamma^{-1/2}\n{\mathsf A^{1/2}\hat\beta_E}\la\sqrt\nu$.

\emph{(e) The axis.} For $r\simeq R$ the integrals in time extend to $T_R=\lam^{-1}R^{-2/3}$. A source of size $\nu t\,g$ in (a)--(c) costs $\nu T_R^2R^{-1/2}\n g_{L^2(r\simeq R,\,rdr)}$. By \eqref{A:amp} and Lemma 2 (c) $\n g\la R^2$, so the cost is $\lam R^{1/6}$, and the sum over $R=2^{-i}$ converges. Examples are $\nu t\,r\hat\omega'$, $\nu t^2r\Phi^{0\prime}$, $\nu t^3r^2\Phi^0$. The terms $\nu T(Ef_w)$, $\nu T\hat\omega_m$ and $\nu r\hat\omega''$ are rough, with the norm of $(h_1,rh_2/\kp)$, and cost $\nu^{1/2}T_R^{1/2}R^{1/2}=\lam R^{1/6}$. $\square$

\textbf{Localizing the flux.} The part $q_0H$ is not small enough for some products. Put $d_1=\lam^{1/3}$ and move $\Phi_{\rm f}=q_0H\,(1-g(\vs/d_1))$ from $P$ to $v-P$. It vanishes near the wall, and $N_0$ of its field is at most $C\sqrt\nu\,d_1^{-3/2}=C\lam$. So Lemma 3 remains true. In $\vs\ge d_1$ the layer part of $P$ is now $\Phi_{\rm loc}$ alone, which is $O(\e^{-c\lam^{-2/3}})$ there with its derivatives. We neglect this tail and say that the layer part is supported in $\vs\le d_1$.

\psec{A}{5}{The second-order correction}

Let $P^0=\e^{-iltW}E(0,lr\hat\omega_m,-n\hat\omega_m)$ for each mode, and the exact swirl for $n=0$. Let $\mathbf f^0$ be the amplitude of $-P^0\cdot\nabla P^0$ at an output mode $(n,l)$, and define $\gamma=n\mathbf f^0_\theta+lr\mathbf f_z^0$, $w$, $\Phi_U$ and $U_a$ by \prt{C}, (6), (7).

\textbf{Lemma 4.} \emph{Let $U$ be the flat solution with zero data and force $F=-\pn(P\cdot\nabla P)$. Then $N_0(U-U_a)\le C\lam^{-1}$ and $\Z(U_a)\le C\lam^{-1}$.}

\emph{Proof.} The identity in \prt{C}, Lemma 3 holds for any $\gamma$. By \eqref{A:amp}, $\gamma$ and $\gamma'$ are bounded in $L^2$, and $\gamma=O(r^{|n|+1})$ at the axis, hence $O(r^2)$. In $\vs>\lam$ a second and a third derivative cost $\n{\gamma''}\la\lam^{-1/2}$ and a further $\lam^{-1}$. So with $\phi=-w/(4l^2r^2t^2)$ all remaining sources are $O(1)$, except $\nu t\phi'''$ and $\nu\phi''''$. These are rough with $h_1=\nu t\phi''$, $\nu\phi'''$ and cost $\nu^{1/2}\lam^{-3/2}\lam^{-1/2}=\lam^{-1/2}$ each.

It remains to estimate the force $F-F^0$, $F^0=-\pn(P^0\cdot\nabla P^0)$. Its source is $-(g_1'+g_2)$ and $\chi$.
\begin{itemize}
\item \emph{Inviscid potential part.} Its tangential velocity is $O(\Phi^{0\prime})=O(1/t)$ and the radial one $O(t^{-3/2})$. A product with $P^0$ is $O(1/t)$ and its $r$-derivative is $O(1)$ in $L^2$. For the terms $v_r\pa_rP^0$ use $\Phi^0=O(t^{-2})$ and $\Phi^{0\prime}=O(t^{-1})$ in $L^2$. So the sources are $O(1)$.
\item \emph{The layer.} The products are treated as rough sources with $h_1=g_1$. By \eqref{A:lay}, $|P^0|\la\vs^{1/2}$ and $|v_r|\la\vs/t$, the terms $P^0\cdot\nabla P^{\rm lay}$ cost $\log^{3/2}(1/\nu)$, while $v_r\pa_rP^{\rm lay}$, the square of the layer and its products with the potential part cost $\nu^{-1/2}\nu^{1/4}$. The term $P^{\rm lay}_r\pa_rP^0$ is supported in $\vs\le d_1$ and is at most $|q_0|\,t\,\vs^{1/2}$. It costs $\nu^{-1/2}\lam^{-1}\n{q_0}_{L^2_t}d_1\la\lam^{-2/3}\log^{3/2}(1/\nu)$.
\item \emph{$\Phi_v$ and the smoothing of $\hat\omega$.} The first is $O(\lam)$ and gives sources $O(t\lam)$. The second changes $t\gamma$ by $O(\lam^{-1}\lam)$ and $\gamma'$ by $O(1)$ in $L^2$, since $\n{\hat\omega-\hat\omega_m}\la\lam$.
\end{itemize}
Sources $O(1)$ cost $C\lam^{-1}$, and every other cost above is smaller. Near the axis each source has the power of $r$ of \prt{N}, Section 4 with $|n|=1$ or the factor $1/t$. So the integrals in time converge as there. The size of $U_a$ follows as in \prt{C} and \prt{N}. $\square$

\psec{A}{6}{Feedback}

\textbf{Notation.} Let $D$ be a flat no-slip solution with zero axial mean, $f$ its force, $\mathsf d_1$ the part of $\pa_rD$ that comes from the scalar $\Phi_D$, and $\Omega_D$ the toroidal scalar. Write $\Omega_D=\Omega^\flat+\Omega^\sharp$. The part $\Omega^\flat$ comes from the modes with $n'\ne0$, $p'\le\lam^{-1}$, and there from the source $-2in'\kp^{-2}\Phi_D$ and from the residuals in Lemmas 3 and 4. All the rest is $\Omega^\sharp$. The toroidal part of $D$ is $D_\theta=l'r\Omega_D$, $D_z=-n'\Omega_D$. Put $D_3^\flat=-n'\Omega^\flat$, $D_3^\sharp=D_3-D_3^\flat$, $\ell_\nu=\log^{3/2}(1/\nu)$, $\rho_0=\min(1,\vs)$, $\hk=1+|n'|+|l'|r$, $k=(n'^2r^{-2}+l'^2)^{1/2}$.

\textbf{Lemma 5} (the radial derivative of the remainder). \emph{Let $D(0)=0$, and let $f$ consist of parts that are admissible in Proposition 2 of {\rm\prt{L}}, in Theorem 1 of {\rm\prt{F}} or in Lemmas 3 and 4, and let $N$ be the sum of their bounds and of
\begin{equation}\label{A:ea}
 \lam^{-1}\n{f_3}_{L^2(0,2\lam^{-1/3};\,L^2(D_\lam\times\TT))},\qquad D_\lam=\{r<\lam\}.
\end{equation}
Then for $1\le T\le\lam^{-1}$, with time norms on $(T,2T)$, and on $(0,2)$ for $T=1$, and sums of squares over the modes $(n',l')$,}
\begin{align}
 \n{\rho_0\,\mathsf d_1}_{L^2_tY}&\le C\,T^{1/2}N,\qquad\bigl\|\hk\,l'\,(\pa_r\Omega^\flat,\,k\Omega^\flat)\bigr\|_{L^2_tL^2(dr)}\le C\bigl(\ell_\nu T^{3/2}+T\lam^{-1/2}\bigr)N,\label{A:dr}\\
 \bigl\|r\,\hk\,l'\,(\pa_r\Omega^\sharp,\,r^{-1}\Omega^\sharp)\bigr\|_{L^2_tL^2(dr)}&\le C\bigl(T^{1/2}+\lam^{1/2}T^{3/2}+\lam T^{5/2}+\lam^{-1/2}\bigr)N,\label{A:drs}\\
 \n{\nabla_hD_3^\sharp}_{L^2_tL^2(\{r<1/2\}\times\TT)}&\le C\lam^{-1/2}N\cdot\begin{cases}T^{1/2},&T\le\lam^{-1/3},\\ 1+T^{1/4}\lam^{-1/4}+T^{3/4},&T\ge\lam^{-1/3}.\end{cases}\label{A:ax}
\end{align}

The bounds hold up to $r=0$. The two weights in \eqref{A:dr} and \eqref{A:drs} are needed. The force norm $Y$ does not control $\Omega^\sharp$ without the factor $r$, and for $\Omega^\flat$ the weight $r$ together with $|P_r|\la1/t$ would lose a logarithm in Proposition 6. Without \eqref{A:ea} the bound \eqref{A:ax} fails for $T\simeq1$: a force $f_3$ in $r\la\sqrt\nu$ gives $\lam^{-3/4}N$.

\emph{Proof of \eqref{A:dr}.} Let $L'=|l'|$, $p'^2=n'^2+l'^2$. The part $\mathsf d_1$ is controlled by $W_D$ and $\n D_X$. In all the cited results $\sup_t\n{\min(1,p'\vs)W_D}\la N$, with the weight $r$ for $n'=0$ (\pP{Lemmas 18.2, 19.5}, \prt{L}, Section 6, Step 5). This gives the first bound.

Two toroidal sources in Lemma 3, where $N=\lam$, need more: $2in\kp^{-2}\Phi^0$ on $\vs\le\lam$, and $2in\kp^{-2}\Phi_c$. Both vanish at the wall. If $\chi(1)=0$, testing the toroidal equation with the elliptic operator applied to $\Omega$ gives
\[
 \sup_{t\le2T}\n{\Omega'}\le C\int_0^{2T}\bigl(\n{D_k\chi}+L'\n\Omega\bigr)dt,\qquad\sup_{t\le2T}\n\Omega\le\int_0^{2T}\n\chi dt .
\]
By Lemma 2 and \eqref{A:lay} the first source contributes at most $T^{1/2}\lam^{1/2}\log(2+T)$ in $L^2(T,2T)$, and the second $T\nu^{1/4}+T^2\sqrt\nu\,\ell_\nu$. Both are at most $C(\ell_\nu T^{3/2}+T\lam^{-1/2})\lam$, since $T\le\lam^{-1}$. For the other residuals in Lemmas 3 and 4 with $n'\ne0$ the energy identity suffices: a source $\chi$ contributes at most $\nu^{-1/2}\int_0^{2T}\n{\hk^2\chi}dt$.

The source $-2in'\kp^{-2}\Phi_D$ gives $-2in'\kp^{-2}\xi$ plus an error, with $\xi$ from \prt{F}, (4). Let $y(D)\le N$ be as in \prt{N}, Section 5. The proof of \prt{F}, Lemma 1 on $(0,2T)$ gives on a ring $r\simeq R$
\[
 L'\,\n{(\xi',k\xi)}_R\la\Bigl[T^{1/2}\Bigl(\frac{L'}{\hk}\Bigr)^{1/2}+\frac{L'RT}{\hk}\Bigr]N\la(T^{1/2}\lam^{-1/2}+T)N .
\]
The error has the source $\nu\kp^{-2}n'(\mathcal S\xi+4l'^2r^2\xi_2)$ up to lower order, where $\mathcal S$ is the elliptic operator of the equation. Use the energy identity with the weight $\hk$ and keep $\mathcal S\xi$ together. With $T_R=\lam^{-1}(L'R)^{-2/3}$ and $\tau=\min(T,T_R)$ there are three contributions. The part with $W_D$ gives $T^{3/2}L'R\hk^{-1}N$, because $\sqrt\nu\n{kW_D}_{L^2_tL^2}\le N$. The part with one derivative of the phase gives $\nu^{1/2}T\,L'^2R\,\tau^{3/2}(L'\hk)^{-1/2}N\la T(L'/\hk)^{1/2}N$. The part with two gives $\nu^{1/2}T\,L'^2R^2T_R^2\hk^{-1}N\la T\lam^{-1/2}(L'R)^{2/3}\hk^{-1}N$. All are at most $C(T^{3/2}+T\lam^{-1/2})N$.

\emph{Proof of \eqref{A:drs}.} The operator in the toroidal equation is symmetric for the measure $r\kp^2dr$. For $n'\ne0$ the weights $\hk$ and $r\hk$ correspond to the multipliers $\mathsf m=r^{\mp1/2}$, and $|\mathsf m'|=\mathsf m/(2r)\le\frac12k\mathsf m$, $k=\kp/r$. So the energy identity holds with these weights. For $n'=0$ the weight $r\hk$ corresponds to $\mathsf m=\hk r^{-1/2}$. Here $k=L'$, and we integrate by parts directly. With $x=L'r$ the coefficient of $|\Omega|^2$ is $\frac12-\frac12x^2+2x^3+x^4\ge\frac14(1+x)^2$, which is the weight of $r^{-1}\Omega$. A force $f$ has the source $|\chi|\le(L'r|f_\theta|+|n'f_z|)\kp^{-2}$, hence $r\hk L'|\chi|\la\hk|f_\theta|+rL'|f_z|$, which is the integrand of $Y$. So a force in $L^2_tY$ contributes $T^{1/2}N$. The force $f_0$ of \prt{F} contributes at most $T^{3/2}\lam^{-3/2}N_1=T^{3/2}\lam^{1/2}N$. The coupling $\nu\kp^{-4}W_D$ contributes $T^{1/2}N$, since $\sqrt\nu\n{kW_D}_{L^2_tL^2}\le N$. For $p'>\lam^{-1}$ use $\n{\nabla D}_Y\la p'^{-1}\n{\nabla D}_X$. This gives $\lam^{-1/2}N$. The swirl with $n'=0$ in Lemma 4, where $N=\lam^{-1}$, is at most $CT^2$ with one derivative and contributes $T^{5/2}$.

\emph{Proof of \eqref{A:ax}.} For $p'>\lam^{-1}$ we have $|\cdot|\la\lam\,\hk L'|\cdot|$, so $\n{\nabla_hD_3}_{L^2_tL^2(D\times\TT)}\la\lam\n{\nabla D_3}_{L^2_tX}\la\lam^{-1/2}N$. Let $p'\le\lam^{-1}$.

Let $T\ge\lam^{-1/3}$. The weight $r^{1/2}$ of $L^2(D)$ is the geometric mean of the weight $r$ in $Y$ and the weight $1$ in $X$. We have $\sqrt\nu\n{\nabla D_3^\sharp}_{L^2_tX}\la N$. For the part from $\Phi_D$ this is the bound of $\sqrt\nu\,kW_D$ in $L^2_tL^2$. For $\Omega^\sharp$ use the energy identity with the weight $\hk L'|n'|$, that is $\mathsf m\simeq r^{-1/2}$. A force in $L^2_tY$ and the coupling contribute $N$. The force $f_0$ contributes $\int_0^{2T}\!L'|n'|\n{f_0}dt\la T^{3/2}N_1\le N$. By the first bound in \eqref{A:dr} and \eqref{A:drs} the left side of \eqref{A:ax} is at most
\[
 C\bigl[(T^{1/2}+\lam^{1/2}T^{3/2})\,\lam^{-3/2}\bigr]^{1/2}N=C(T^{1/4}\lam^{-3/4}+T^{3/4}\lam^{-1/2})N .
\]
The term $\lam T^{5/2}$ is absent, since $D_3$ has no toroidal part for $n'=0$.

Let $T\le\lam^{-1/3}$. In the toroidal equation take the energy identity for the measure $r\kp^2dr$ itself. It contains neither the pressure nor $D_rW'$, and $r^{1/2}\kp|\chi|\le r^{1/2}(|f_h|+|f_3|)$. So the contribution of a force to $\n{\nabla_hD_3^\sharp}$ is at most $\nu^{-1/2}T^{1/2}\n f_{L^2(0,2T;L^2(D\times\TT))}$. For $f_h$ and for $f_3$ on $r>\lam$ this norm is at most $\lam^{-1/2}\n f_{L^2_tY}$. On $r<\lam$ use \eqref{A:ea}. This gives $T^{1/2}\lam^{-1/2}N$. The force $f_0$ satisfies $|f_0|\la t|D_r|$, so its norm is at most $\lam^{-1/2}N_1\le\lam^{3/2}N$. The coupling contributes $\nu^{1/2}TN$. The part of $D_3$ from $\Phi_D$ is $-l'r\kp^{-2}\Phi_D'$. For $n'\ne0$ its derivatives in $L^2(D)$ are bounded by $\n{W_D}+\n D_X\la N$ near the axis. For $n'=0$ let $w$ be the azimuthal vorticity. It satisfies $(\pa_t+il'W-\nu(\Delta_1-l'^2))w=il'f_r-\pa_rf_3$ with $\Delta_1=\pa_r^2+r^{-1}\pa_r-r^{-2}$, because $(W'/r)'=0$. The energy identity in $L^2(r\,dr)$, with a cutoff to $r<\frac34$, gives $\sup_t\n w_{L^2(r<1/2)}\la\nu^{-1/2}\n f_{L^2_tL^2(D\times\TT)}+N\la\lam^{-1/2}N$. The gradient of the meridional velocity is bounded by $w$ and $\n D_X$. For the residuals in Lemmas 3 and 4 with $n'=0$ the same identity applies, and they are regular at the axis. $\square$

\textbf{Proposition 6.} \emph{Let $N(D)$ be $N_1(D)$ plus the smallest constant $N$ in \eqref{A:dr}--\eqref{A:ax}. The flat response to $\pn(D\cdot\nabla P+P\cdot\nabla D)$ is at most $C\lam^{-2}N(D)$, in $N_0$ and in the sense of \eqref{A:dr}--\eqref{A:ax}. The mean $(d,d_3)$ with the force $\av(D\cdot\nabla P+P\cdot\nabla D)$ and zero data satisfies}
\[
 \sup_t\bigl(I_s(d)+\n{d_3}_{H^1}\bigr)+\sqrt\nu\bigl(\n{B_s(d)}_{L^2_t}+\n{d_3}_{L^2_tH^2}\bigr)\le C\lam^{-2}N(D).
\]
This is \prt{F}, Theorem 2 with $N(D)$ in place of $N_1(D)$. With $N_1(D)$ alone it is false: $P_r\pa_rD$ can be large for $t\la1$.

\emph{Proof.} \emph{The term $P_r\pa_rD$.} By \eqref{A:vr} the inviscid part of $P_r$ satisfies $|P_r|\le C\rho_0/t$ and $r|P_r|\le Ct^{-3/2}$ on the whole disk. We use the first bound on $\mathsf d_1$ and on $\Omega^\sharp$, and the second on $\Omega^\flat$. By the definition of $Y$ and the formulas for the toroidal part, the $Y$ norm of $P_r\pa_rD$ on $(T,2T)$ is at most $CT^{-1}$ times the left sides of \eqref{A:drs} and of the first bound in \eqref{A:dr}, plus $CT^{-3/2}$ times the left side of the second. So in $L^2_tY$ the term costs
\begin{align*}
 \sum_{T=2^i\le1/\lam}\bigl[T^{-1}\bigl(T^{1/2}+\lam^{1/2}T^{3/2}+\lam T^{5/2}+\lam^{-1/2}\bigr)&+T^{-3/2}\bigl(\ell_\nu T^{3/2}+T\lam^{-1/2}\bigr)\bigr]N\\
 &\la\bigl(\log^{5/2}(1/\nu)+\lam^{-1/2}\bigr)N\la\lam^{-1/2}N .
\end{align*}
For $t\le1$ the field $P_r$ is bounded, and this is the term $T=1$.

\emph{Times $t\ge1/\lam$ and the other parts of $P_r$.} Here we use $\sqrt\nu\n{\nabla D}_{L^2_tX}\le N$. The other parts of $P_r$ are $O(\sqrt\nu)$ and cost $N$. The inviscid part satisfies $r|P_r|\le Ct^{-3/2}\le C\sqrt\nu$, but near the axis $|P_r|$ itself is only bounded by $1/t$. In $\pa_rD_3$ the norm $Y$ has a factor $r$ more than $X$. For the horizontal components
\begin{equation}\label{A:gg}
 \hk\,\pa_rD_h=g_1+r\,g_2,\qquad\n{g_1}_{L^2(dr)}\le C\n D_X,\quad\n{g_2}_{L^2(dr)}\le C\n{\nabla D}_X .
\end{equation}
Indeed, let $g(r)\e^{im\theta}$ be a Cartesian component. The combinations $g'\mp mg/r$ are components of $\nabla D$ with the angular modes $m\pm1$. If $m\ne\pm1$, both are nonzero modes, and $\hk|g'|$ is at most $Cr$ times the integrand of $\n{\nabla D}_X$. If $m=\pm1$, write $g'=h+rh'$, $h=g/r$. Then $\hk h$ belongs to $g_1$, and $rh'$ has the angular mode $\pm2$. So the term costs at most $CN+C\n{1/t}_{L^2(1/\lam,\infty)}N\le CN$ in $L^2_tY$. A force in $L^2_tY$ of size $\lam^{-1/2}N$ has the response $\lam^{-2}N$. In the horizontal rows of the mean it costs $\nu^{-1/2}\lam^{-1/2}N=\lam^{-2}N$.

\emph{The axial row of the mean.} Here the force is measured in $L^2(D)$, which has no further factor $r$. On $r>\frac12$ the bounds above suffice. Let $r<\frac12$. For $D_3^\flat$ use $r^{1/2}|P_r|\la t^{-5/4}$. For $D_3^\sharp$ use $|P_r|\la1/t$ and \eqref{A:ax}. The sum is
\begin{align*}
 \sum_{T\le1/\lam}T^{-5/4}\bigl(\ell_\nu T^{3/2}+T\lam^{-1/2}\bigr)N&+\sum_{T\le\lam^{-1/3}}T^{-1/2}\lam^{-1/2}N\\
 &+\sum_{T\ge\lam^{-1/3}}\bigl(T^{-1}+T^{-3/4}\lam^{-1/4}+T^{-1/4}\bigr)\lam^{-1/2}N\la\lam^{-1/2}N .
\end{align*}
For $t\ge1/\lam$ use $r^{1/2}|P_r|\la t^{-5/4}\le\lam^{5/4}$ and $\n{\pa_rD_3}_{L^2(dr)}\la\n{\nabla D}_X$. This costs $\lam^{5/4}\nu^{-1/2}N=\lam^{-1/4}N$. The tangential potential part $P_\theta^{\rm pot}=O(1/t)$ multiplies $r^{-1}\pa_\theta D_3$. For $r<t^{-1/2}$ argue in the same way. For $r>t^{-1/2}$ we have $\n{r^{-1}\pa_\theta D_3}_{L^2(D)}\la t^{1/4}\n D_X$, which costs $\sum T^{-1/4}N$.

\emph{The condition \eqref{A:ea} for the response.} We need $\n{f_3}\la\lam^{-1}N$ in $L^2(0,2\lam^{-1/3};L^2(D_\lam\times\TT))$. The terms of $P_h\cdot\nabla D_3$ with the potential part of $P$ are at most $\lam^{-1/2}N$ by the sums above. In the others the coefficients $r^{-1}P_h$, $P_z$ and $\nabla P_3$ are bounded, since $tr\le1$ there. They cost $\lam^{-1/6}N$.

\emph{All other terms.} They are those of \prt{F} and \prt{N}, Section 5. The estimates use (v1)--(v3) of \prt{F}, that is: a derivative of $P$ costs $t$ or $\vs^{-1}$ or $r^{-1}$, $|\pa_rP+tW'\pa_zP|\la\vs^{-1}+r^{-1}$, and $(\pa_t+W\pa_z-\nu\Delta)P=O(\lam+t^{-1})$. By Lemmas 2 and 3 these hold for $P$, with two changes. First, in the layer they hold in $L^2_tL^\infty$, by \eqref{A:lay}. They are used there only for $D_r\pa_rP^{\rm lay}$, where $\n{D_r/\vs}\la\n D_X$. Second, $\hat\omega''$ is not bounded pointwise. It enters only in $\nu\xi\hat\omega''$, and $\n{\xi\hat\omega''}\la\sup|\xi/\vs|\,\n{\vs\hat\omega''}$ with $\sup|\xi/\vs|\la\n{\xi'}^{1/2}\n{\xi''}^{1/2}\la\lam^{-3/2}p'^{-1}N$. This is better than the bound $\lam^{-2}p'^{-1}N$ that is needed. Near the axis $P_h=O(r^2)$ and $P_z=O(r)$ for $n\ne0$, and $P_h=O(r)$ for $n=0$, apart from the potential part, whose gradient is bounded. So the table of \prt{N}, Section 5 applies. $\square$

\psec{A}{7}{The nonlinear argument}

Write $V=\eps P+\eps^2U_a+D$ and $\mu=\eps^2\lam^{-1}$ as in \prt{C}, Section 5. By Lemmas 3 and 4, $D=\eps(v-P)+\eps^2(U-U_a)+D'$ with $N(D)\la|\eps|\lam+\mu+N(D')$. We check the rows of \prt{C}, Section 5 that change.
\begin{itemize}
\item \emph{Linear packet.} $(\A_\tau-\A_0)P$ consists of $\nu D^2P$ with a coefficient $O(eh)$ in $L^2(dr;H^1_\theta)$, $h=\nu\tau$, and $(\Pi_\tau-\Pi_0)(\pa_\tau+B_f)P$. Here $(\pa_\tau+B_f)P$ is a bounded pressure gradient of size $O((1+\tau)^{-1})$ plus $O(\lam^2)$ and a smaller contribution of the layer. In sup norm it costs $e\nu\n{\tau(1+\tau)^{-1}}_{L^2(0,1/\lam)}=e\lam^{5/2}$, as needed. For the layer $\nu D^2P^{\rm lay}$ is at most $(1+\tau)^{-2}$ up to logarithms, and the factor $h$ gives $e\nu$.
\item \emph{$\gamma$ and the means acting on $\eps P$.} The coefficient of $DP$ is at most $C\nu eh^{1/2}$ in $L^2(dr)$ by \prt{Q}, Section 5. For the layer this gives $\nu e\,\nu^{1/2}\tau^{1/2}(\nu\tau)^{-1/2}(1+\tau)^{-1}$, which is harmless. The drift $b_{\rm w}$ is tangential. The means enter through $P\cdot D(Cd)$ with $\sup|P|\in L^2_\tau$.
\item \emph{$2\eps^3\mathcal Q(P,U_a)$.} $P_r\pa_rU_a=O(\tau^{-3/2}\tau^2)$ is at most $\lam^{-1}$, and $U_{a,r}\pa_rP^{\rm lay}$ is bounded because $U_{a,r}=O(\vs)$.
\item \emph{Feedback.} Proposition 6. The bounds \eqref{A:dr}--\eqref{A:ax} hold for all sources once \eqref{A:ea} is known: on $\tau\le1/\lam$ the field $D$ is a flat solution with the force $\Pi_\tau f+(\A_0-\A_\tau)D$, and the last term is $\la e\nu^{1/2}N$ in $L^2_\tau Y$ (\prt{L}, Proposition 2(ii)). As in \prt{C}, the argument for $D'$ starts at a small time $\tau_0>0$. The data $D'(\tau_0)$ have a norm $\delta$ in $H^2$ that tends to zero with $\tau_0$ for fixed $\nu$. Since $\sqrt\nu\n{\nabla D}_{L^2_tX}\la\delta$ for the flat solution with these data, they change the constants in \eqref{A:dr}--\eqref{A:ax} by at most $C\nu^{-1/2}\delta$. We choose $\tau_0$ so that this is at most $\mu$.
\end{itemize}
\textbf{The condition \eqref{A:ea}.} Let $I=(0,2\lam^{-1/3})$, and let $B$ be the bound of a term in the inequality for $N$ in \prt{C}, Section 5. We need $\n{f_3}\la\lam B$ in $L^2(I;L^2(D_\lam\times\TT))$. Only terms with $\nabla D_3$ or $\nabla^2D$ need an argument, since $Y$ has a weight that vanishes at the axis only for $f_3$.
\begin{itemize}
\item \emph{$D\cdot\nabla D_3$}, $\lam B=\lam^{-2}N^2$. By \prt{N}, Lemma 2, $D_h=\mathbf c+D_h^\circ$ with $\mathbf c$ bounded in $L^\infty_rL^2_z$. Also $\nabla_hD_3\in L^2(D;L^\infty_z)$ with norm $\la\n{\nabla D}_X$, since $X$ contains $\pa_z$. So $\mathbf c\cdot\nabla D_3$ costs $\nu^{-1/2}N^2=\lam^{-3/2}N^2$. The same holds for $D_r^\circ\pa_rD_3$, since $\sup_r\n{D_r}_{H^{1,0}}\la\n D_X$ by \pP{(23.5)}. In $D_\theta^\circ r^{-1}\pa_\theta D_3$ and $D_3\pa_zD_3$ take $D_\theta^\circ/r$ and $\pa_zD_3$ in $L^2(dr)$, and $\pa_\theta D_3$ and $D_3$ in the sup norm in $r$ by interpolation between $\n D_X$ and $\n{\nabla D}_X$. They cost $\lam^{-5/6}N^2$.
\item \emph{$U_a$}, $\lam B=E_0^2\lam^{-3}N$, $E_0^3\lam^{-2}$, $E_0^4\lam^{-4}$. On $D_\lam$ and $I$ the field $U_a$ and its gradient are at most $C(1+\tau)^2$. The products with $D$, with $P$ and with $U_a$ cost $E_0^2\lam^{-13/6}N$, $E_0^3\lam^{-5/6}$ and $E_0^4\lam^{-3/2}$.
\item \emph{Means}, $\lam B=(\nu e+M_+)(E_0\lam^{-1}+\lam^{-2}(\mu+N))$. By \pP{p.~339} $\sup|m_h|\la I_s(m)$. So $m_h\cdot\nabla D_3$ costs $\lam^{-3/2}M_+N$, and so does the drift $b_{\rm w}=O(\mu)$. In $d_3\pa_zD_3$ take $\pa_zD_3$ in the sup norm in $r$. This costs $\lam^{-5/6}M_+N$. The other products contain no $\nabla_hD_3$.
\item \emph{Coordinates acting on $D$}, $\lam B=\lam eN$. By \pP{Lemma 23.3} $|\gamma|\la\nu e$, so $\gamma\cdot\nabla D_3$ costs $e\lam^{3/2}N$. Put $h=\nu\tau$. By the estimates for the mean, $\n{D_y\eta}_{L^2(D)}\la eh$ and $\n{D_y^2\eta}_{L^2(dr)}\la eh^{1/2}$. So $\sup|D_y\eta|\la e(\varrho^{-1}h+\varrho^{1/2}h^{1/2})=2eh^{2/3}$ with $\varrho=h^{1/3}$. By maximal regularity of the Stokes operator $\nu\n{\nabla^2D}+\n{\nabla\pi_D}\la\n f+\n{W\pa_zD}+\n{W'D_r}\la\lam^{-1/2}N$ in $L^2(I;L^2(D\times\TT))$. So the terms with $D_y\eta$ cost $e\lam^{16/9-1/2}N$. In $\nu D_y^2\eta\,\nabla D_3$ take $r^{1/2}\nabla D_3$ in the sup norm in $r$. This costs $e\lam^{11/6}N$.
\end{itemize}
The coordinate terms with $P$ were estimated in unweighted norms.

\textbf{The packet square in the mean.} Put $S_0(\si)=\frac12\sum_\ell\e^{-\frac83\ell^2r^2\si^3}|\binf_\ell|^2e_\theta\otimes e_\theta$. By \eqref{A:amp} $|\binf|^2$ has two derivatives in $L^2$ up to the wall, since $\binf=O(\vs(1+|\log\vs|))$ and $\pa_r^2\binf=O(\vs^{-1})+O_{L^2}(1)$. Its nonradial part is $O(r^3)$. So the constructions of \prt{W}, Sections 3--4 and \prt{N}, Section 6 apply. They use two derivatives of the impulse, its trace, and the envelope.

Let $S^e=\av(P_h\otimes P_h)-S_0(\lam\tau)$. Phases cancel in the products of two amplitudes, and $\Div$ contains $\pa_r$ only in front of $P_r\bar P_\theta$ and $|P_r|^2$.
\begin{itemize}
\item The parts from $\hat\omega-\hat\omega^\infty$, $\Phi^0$ and their products give a force $f^e$ with $\n{f^e}_{L^2}=O(1/\tau)$ and $\n{\nabla f^e}_{L^2}=O(1)$. Write $f^e=m^e(\tau)F_1+f_1^e$ up to a gradient, for each angular mode, with a fixed smooth solenoidal field $F_1$ that carries the tangential trace, and $f_1^e$ without trace. Let $F_1=0$ for $r<\frac12$. Then $|m^e|\la(1+\tau)^{-1}$. For the second part we use \pP{Lemma 23.8} for the initial values $f_1^e(\tau)$. For fixed angular modes its proof gives $\sup I_s+\sqrt\nu\n{B_s}_{L^2_t}\la\n{f_1^e}_{H^1}+\n{r^{-1/2}\nabla f_1^e}_{L^2(D)}$. The last norm is estimated below, and the cost is at most $\mu$. The response to an impulse $F_1$ of age $u$ has norms $I_s\la(\nu u)^{-1/4}$ and $\sqrt\nu\,B_s\la\nu^{1/2}(\nu u)^{-3/4}$. By the Hardy--Littlewood--Sobolev inequality the first part costs $C\eps^2\nu^{-1/4}\le\mu$.
\item The parts with the layer are supported in $\vs\le d_1$. They cost at most $\eps^2\nu^{-1/2}(\nu^{1/4}+\n{q_0}\lam^{-1}d_1)\la\mu$ in $L^2_\tau$.
\item The parts with $\Phi_v$ are $O(\lam)$ with envelope and cost $\mu$ as in \prt{C}. At the axis, with $R_\tau=\min(1,(\lam\tau)^{-3/2})$, the radial component of $\Phi_v$ gives at most $C\nu\tau R_\tau^{1/2}$ in $L^2(dr)$, which costs $C\eps^2\lam^{-3/8}$. The tangential component gives $C\nu\tau^2R_\tau^{5/2}$, which costs $C\mu$.
\end{itemize}
\emph{The weight at the axis.} We show that
\begin{equation}\label{A:wt}
 \int_0^\infty\n{r^{-1/2}\nabla f^e}_{L^2(r<1/2)}\,d\tau\le C\lam^{-1}.
\end{equation}
The weight $r^{-1}$ belongs to $A_2$ on the plane. So, as in Step 2 of \pP{Lemma 23.8}, the projection is bounded in this norm up to $\n{\Div S^e}_{L^2(D)}$, and it suffices to estimate $\nabla\Div S^e$ in $L^2(dr)$. As above, two $r$-derivatives fall only on products with a factor $P_r$. Let first $\tau\le1/\lam$.

Let $r\simeq R\ge\tau^{-1/2}$, and let $g$ be the amplitude of a component of $P_h$ of a mode $n\ne0$. Since $\tau^{-1}\le R^2$, \eqref{A:amp}, Lemma 2 (c) and the equation for $T\Phi^0$ give $\n g_R+\n{r\pa_rg}_R\la R^2$, and $\n{(r\pa_r)^2g}_R\la R^2$ if $g$ comes from $P_r$ or from $\hat\omega$. For the second derivative of the potential part $g_\theta$ of $P_\theta$ the bound is $\tau R^4$, but there the other factor is $|P_r|\la1/\tau$. For $n=0$ all these bounds hold with $R$ in place of $R^2$. So a product of two modes, not both with $n=0$, gives at most $CR^{-2}R^3$ in $\n\cdot_R$, and $CR^{3/2}$ in $L^2(dr)$. If both modes have $n=0$, only $P_r\bar P_\theta$ has a part that is not a gradient. There $|P_r|\la(\tau^2r)^{-1}$, and the bound is $CR^{5/2}$. The sum over $R$ is bounded.

Let $r<r_1=\tau^{-1/2}$. Here $\e^{iltr^2}$ is smooth at the scale $r_1$, and we use the Cartesian components of $P_h$. For $n\ne0$ they are $O(r_1^2)$, and their Laplacian is bounded in $\n\cdot_R$. By elliptic regularity with the weight their second derivatives are $O(r_1^{1/2})$ in $L^2(dr)$, and their gradients are $O(r_1)$. For $n=0$ the sizes are $O(r_1)$ for the components, $O(r_1^{-1/2})$ for the second derivatives and $O(1)$ for the gradients. So $\n{\nabla\Div(P_h\otimes P_h)}_{L^2(dr)}\la r_1^{3/2}$. In $S_0$ only the component $\theta\theta$ is present. It needs one $r$-derivative, and the bounds on the rings hold for it for all $R$. If both modes have $n=0$, use $|P_r|\la r/\tau$ and its derivatives. This gives $r_1^{5/2}$.

For $\tau\ge1/\lam$ the envelope restricts the rings to $R\la R_\tau=(\lam\tau)^{-3/2}$. Their sum is at most $C(\lam\tau)^{-9/4}$, with integral $C\lam^{-1}$. The disk $r<r_1$ contributes at most $C\int_0^{2\nu^{-1/2}}\tau^{-3/4}d\tau\la\nu^{-1/8}$, because $\Phi^0$ is cut off at $\tau\simeq\nu^{-1/2}$. After that time only $\hat\omega$ is left, and for it the bounds on the rings hold for all $R$. This proves \eqref{A:wt}.

The bound uses the structure of $S^e$. It does not follow from $\n{f^e}_{L^2}\la1/\tau$ and $\n{\nabla f^e}_{L^2}\la1$ alone: a force of this size concentrated at $r\simeq\lam$ would cost $\lam^{-1/2}\mu$.

\emph{The axial row} is the same without the projection. Its leading part vanishes at the wall and has the norm $C\lam^{-1}$ in $L^1_\tau H^1_0$. The system of inequalities is that of \prt{C}, Section 5, and the bootstrap closes for $|\eps|\le c\lam^2$.

With these bounds the inequalities of \prt{C}, Section 5 hold, and the bootstrap closes as there. $\square$

\suppart{E}{E}{Packets and feedback for perturbations in $H^2$}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\Lam}{}\renewcommand{\Lam}{\Lambda}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\om}{}\renewcommand{\om}{\varpi}
\providecommand{\al}{}\renewcommand{\al}{\alpha}
\providecommand{\be}{}\renewcommand{\be}{\beta}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\neq}}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\Dt}{}\renewcommand{\Dt}{\mathcal D}
\providecommand{\M}{}\renewcommand{\M}{\mathsf M}
\providecommand{\ee}{}\renewcommand{\ee}{\mathsf e}
\providecommand{\Lz}{}\renewcommand{\Lz}{\mathsf L_z}
\psec{E}{1}{Result}

Let $W=1-r^2$, $\lam=\nu^{1/3}$, $\vs=1-r$. The seed $\hh\in H^2$ is real, solenoidal, no-slip, with modes $\al=(n,l)$, $l\ne0$, and
\begin{equation}\label{E:seed}
 \hh_\al=(0,\,lr,\,-n)\,\omega_\al(r),\qquad\omega_\al=0\ \text{ for }r<r_0\text{ and at }r=1 .
\end{equation}
It has no radial component. For a mode let $L=|l|$, $p=(1+n^2+l^2)^{1/2}$, $\kp^2=n^2+l^2r^2\simeq p^2$ on $r\ge r_0/4$, and
\[
 c_\al=p^3\n{\omega_\al}+p^2\n{\omega_\al'}+p\n{\omega_\al''},\qquad\sum_\al c_\al^2\le C\n\hh_{H^2}^2,\qquad
 \om=\lam L^{2/3}+\nu p^2,\quad T_\al=\om^{-1}.
\]
Norms $\n\cdot$ are those of $L^2(dr)$. An envelope is $\ee_\al(t)=C(1+t/T_\al)^j\e^{-ct/T_\al}$. Constants depend only on $r_0$ and the period. $X,Y$ and $N_0,N_1$ are the norms of \pP{p.~326}, \prt{L}, Section 2 and \prt{F}, Section 1. For a norm $\mathsf N$ of fields with zero axial mean put $\mathsf N_\delta(V)=\mathsf N(\Lz^{-\delta}V)$, $\Lz=|\pa_z|$. In the radial term of $N_1$ we take the region $r>r_0/8$, because $P$ starts at $r_0/4$.

\textbf{Theorem 1} (packets). \emph{Let $v$ be the flat no-slip solution with $v(0)=\hh$. There is a solenoidal no-slip field $P$, zero for $r<r_0/4$, with $P(0)=\hh$ and $N_0(v-P)\le C\lam\n\hh_{H^2}$. Its scalars are $\Omega_P=\sum_\al\Omega_\al$, $\Phi_P=\sum_\al\Phi_\al$, where with $\mathbf a_\al=(0,lr,-n)\,\e^{iltW}\Omega_\al$}
\begin{gather}
 p^2\n{\mathbf a_\al}+p\,\n{\mathbf a_\al'}+p^{3/2}|\mathbf a_\al|_\infty+p^{1/2}|\mathbf a_\al'|_\infty\le c_\al\ee_\al,\qquad\n{\min(1,q\vs)\,\mathbf a_\al''}\le(1+q/p)\,c_\al\ee_\al\quad(q\ge1),\label{E:a}\\
 p\,\n{\Omega_\al''}\le(1+Lt/p)^2c_\al\ee_\al,\qquad\n{\mathbf a_\al-E_l\mathbf a_\al(0)}\le\min(1,\lam p)\,p^{-2}c_\al\ee_\al',\qquad|\Phi_\al|\la|nl|\nu t\,|\Omega_\al|,\label{E:b}\\
 \nu^{1/2}\n{\mathbf a_\al''}_{L^2_tL^2}\le Cp^{-1}c_\al,\qquad\nu^{1/2}\n{\Omega_\al'''}_{L^2_tL^2}\le Cp^{-1}(1+LT_\al/p)^2c_\al .\label{E:tm}
\end{gather}
\emph{Here $E_l=\exp(-\frac43l^2r^2\nu t^3)$, and $\ee_\al'$ is an envelope with the life time $\lam^{-1}L^{-2/3}$.} (For $p\gg\lam^{-1}L^{1/3}$ the field $E_l\mathbf a_\al(0)$ outlives $\mathbf a_\al$, so $\ee_\al$ cannot stand there.)

\textbf{Theorem 2} (feedback). \emph{Let $\frac16\le\delta\le\frac12$, and let $D$ be solenoidal and no-slip with zero axial mean and $N_{1,\delta}(D)<\infty$. The flat solution $V$ with zero data and force $\pn(D\cdot\nabla P+P\cdot\nabla D)$ satisfies}
\[
 N_{0,\delta}(V)\le C\lam^{-2}\n\hh_{H^2}N_{1,\delta}(D).
\]
\textbf{Theorem 3} (mean). \emph{For the same $\delta$ the bounds of {\rm\prt{F}, Theorem 2} for the disk Stokes and heat flows with force $\av(D\cdot\nabla P+P\cdot\nabla D)$ hold with the right side $C\lam^{-2}\n\hh_{H^2}N_{1,\delta}(D)$. The disk norms on the left are unchanged.}

All three are conditional on the linear estimates of \CMWZ. A scaling argument indicates that Theorem 2 fails for $\delta=0$; we do not use this.

\psec{E}{2}{The exact toroidal scalar}

Let $S=\pa_r^2+s_1\pa_r-k^2$, $s_1=r^{-1}+2l^2r/\kp^2$, $k=\kp/r$, as in \pP{(14.7)}. For one mode let $\Omega$ solve
\begin{equation}\label{E:Om}
 \Dt_S\Omega:=(\pa_t+ilW-\nu S)\Omega=0,\qquad\Omega(t,1)=0,\qquad\Omega(0)=\omega_\al .
\end{equation}
First replace $W,s_1,k^2$ for $r<r_0/8$ by smooth extensions to $r\in(-\infty,1]$ with $W'\le-c$, $|s_1|+|s_1'|+|s_1''|\le C$, and $k^2\ge cp^2$, $|(k^2)'|+|(k^2)''|\le Cp^2$. On $r\ge r_0/8$ these bounds hold uniformly in $(n,l)$, since $2l^2r/\kp^2=2r/((n/l)^2+r^2)$. Let $G=\e^{-iltW}\pa_r(\e^{iltW}\Omega)=(\pa_r+iltW')\Omega$.

\textbf{Lemma 4.} \emph{$p^3\n\Omega+p^2\n G+p^{5/2}|\Omega|_\infty+p^{3/2}|G|_\infty\le c_\al\ee_\al$.}

\emph{Proof. Step 1, $\Omega$ in $L^2$.} In the measure $m\,dr$, $m'=s_1m$, the operator $H=ilW-\nu S$ with Dirichlet condition is m-accretive, and $\mathrm{Re}\langle Hu,u\rangle\ge\nu\n{u'}^2+c\nu p^2\n u^2$. For real $\xi$ let $F=(H-il\xi)u$. Testing with $u$ and with $\chi((W-\xi)/d)u$, where $\chi$ is an odd truncation and $d=(\nu/L)^{1/3}$, gives $\nu\n{u'}^2\la\n F\n u$ and
\[
 Ld\int_{|W-\xi|>d}|u|^2\la\n F\n u+\nu d^{-1}\n{u'}\n u,\qquad\int_{|W-\xi|<d}|u|^2\la d\,\n u(\n u+\n{u'}) .
\]
Since $Ld=(\nu L^2)^{1/3}=\lam L^{2/3}$ it follows that $\lam L^{2/3}\n u\le C\n F$. By Wei's form of the Gearhart--Pr\"uss theorem, applied to $H-c'\nu p^2$, $\n{\e^{-tH}}\le C\e^{-c\om t}$.

\emph{Step 2, the equation for $G$.} $J=\pa_r+iltW'$ commutes with $\pa_t+ilW$. So
\begin{equation}\label{E:G}
 \Dt_SG=\nu g,\qquad g=[J,S]\Omega,\qquad|g|\le C(1+Lt)|\Omega'|+C(Lt+p^2)|\Omega| .
\end{equation}
At $r=1$ we have $W=\Omega=\pa_t\Omega=0$, hence $S\Omega=0$, that is $\Omega''=-s_1\Omega'$, and $G=\Omega'$. Therefore
\begin{equation}\label{E:rob}
 G'(t,1)=\bigl(-s_1(1)+iltW'(1)\bigr)G(t,1).
\end{equation}
The large part of this Robin coefficient is imaginary. Let $R(t,s)$ be the evolution of the homogeneous problem \eqref{E:G}, \eqref{E:rob}. Two facts follow. The energy identity gives for $t-s\le\nu^{-1}$
\begin{equation}\label{E:en}
 \n{G(t)}^2+\nu\int_s^t\n{G'}^2\le C\n{G(s)}^2,
\end{equation}
because the boundary term is $-\nu s_1|G(1)|^2\le C\nu\n G(\n G+\n{G'})$. By Kato's inequality $|G|$ is a subsolution of $\pa_t-\nu S$ with the \emph{real} condition $|G|'=-s_1|G|$. Hence, for $\nu(t-s)\le1$,
\begin{equation}\label{E:kern}
 |R(t,s)f|(r)\le C\e^{-c\nu p^2(t-s)}\int(\nu(t-s))^{-1/2}\e^{-c|r-r'|^2/(\nu(t-s))}|f(r')|\,dr' .
\end{equation}
\emph{Step 3, decay of $R$ in $L^2$.} We claim $\n{R(t,s)}\le C\e^{-c(t-s)\om}$. The part $\nu p^2$ is the energy identity. So let $\nu p^2\le\lam L^{2/3}$, $T=(\lam L^{2/3})^{-1}$, $\ell=(\nu T)^{1/2}=\lam L^{-1/3}$, so that $LT\ell=1$ and $p\ell\le1$. It suffices that for a fixed large $M$ the norm is halved on every interval of length $MT$. Suppose not. Normalize $\n{G(s)}=1$, so $\n{G}\simeq1$ on the interval. By \eqref{E:en} there are $t_2,t_3$ in its first and last third with $\n{G'(t_j)}\la M^{-1/2}\ell^{-1}$. Let $l>0$, $\psi=\min(1,\vs/\ell)^2$ and $Q=\mathrm{Im}\int\psi G'\bar G\,dr$. Then $|Q(t_j)|\la M^{-1/2}\ell^{-1}$ and
\[
 \frac{dQ}{dt}=-l\int\psi W'|G|^2-\mathrm{Im}\int(\psi'\bar G+2\psi\bar G')\,\nu SG\,dr .
\]
There is no boundary term, since $\psi(1)=0$. The first term is at least $cL(\n G^2-\int_{\vs<\ell}|G|^2)$. Its time integral is at least $cLMT-CLT\,M^{1/2}\ge\frac c2M\ell^{-1}$, because $\int_{\vs<\ell}|G|^2\la\ell\n G(\n G+\n{G'})$. For the second, test \eqref{E:G} with $-(\psi G')'$ on $[t_2,t_3]$. With $|\psi'|\le2\psi^{1/2}\ell^{-1}$ this gives
\[
 \nu\int\!\!\int\psi|G''|^2\la\n{G'(t_2)}^2+L\int\n G\n{G'}+\nu\ell^{-2}\int\n{G'}^2+\nu p^2\int\n{G'}\n G\la M^{1/2}\ell^{-2}.
\]
So the viscous terms in $\int Q'$ are at most $C\nu^{1/2}\bigl((MT)^{1/2}\ell^{-1}+\nu^{-1/2}\bigr)\nu^{-1/2}M^{1/4}\ell^{-1}\la M^{3/4}\ell^{-1}$. The part with $k^2$ in $\psi'\bar GSG$ is real, and the one in $\psi\bar G'SG$ costs $\nu p^2(MT)^{1/2}\nu^{-1/2}\la M^{1/2}\ell^{-1}$. Altogether $M\ell^{-1}\la M^{3/4}\ell^{-1}$, a contradiction for large $M$.

\emph{Step 4, decay in $L^\infty$.} Let $|f|\le1$, and let $\ell=(\nu T_\al)^{1/2}$. Fix $r$ and split $f$ at $|r'-r|=A\ell$. After the time $(j+1)T_\al$ the far part is at most $C\e^{-cA^2/(j+1)}$ by \eqref{E:kern}. The near part has $L^2$ norm $(2A\ell)^{1/2}$, decays by $C\e^{-cj}$ in $L^2$, and the last step costs $C\ell^{-1/2}$ by \eqref{E:kern}. Take $A^2=(j+1)^2$ and $j$ large. Then $|R(t+(j+1)T_\al,t)f|_\infty\le\frac12$, so $R$ decays like $\e^{-c(t-s)\om}$ in $L^\infty$. The same holds for $\e^{-tH}$, since $|\Omega|$ is a subsolution with Dirichlet condition.

\emph{Step 5, conclusion.} By Steps 1 and 4 $\Omega$ has the stated bounds, since $|\omega_\al|_\infty\la p^{-5/2}c_\al$. By Duhamel's formula for \eqref{E:G}, in either norm and with $|\Omega'|\le|G|+CLt|\Omega|$,
\[
 \n{G(t)}\le C\e^{-ct\om}\n{\omega_\al'}+C\nu\int_0^t\e^{-c(t-s)\om}\bigl[(1+Ls)\n G+(1+L^2s^2+p^2)\n\Omega\bigr]ds .
\]
Here $\nu L^2T_\al^3\le1$ and $\nu p^2T_\al\le1$, so the terms with $\Omega$ give $p^{-3}c_\al\ee_\al$. In the first term $\nu LT_\al^2\le\lam L^{-1/3}\le C$, and Gronwall's inequality applies as long as $t/T_\al\le c\lam^{-1}L^{1/3}$. For larger $t$ one has $\e^{-ct\om}\le\e^{-c'\lam^{-1}}\e^{-ct\om/2}$, and the trivial bounds lose only powers of $\lam^{-1}$ and $p$. (For $p>\lam^{-3/2}$ restart at $t-T_\al$, where $(\nu T_\al)^{-1/2}\la p$.) $\square$

\textbf{Lemma 5.} \emph{$p\,\n{\Omega''}\le(1+Lt/p)^2c_\al\ee_\al$, $\;p\,\n{\min(1,q\vs)\,\pa_r^2(\e^{iltW}\Omega)}\le(1+q/p)c_\al\ee_\al$ for $q\ge1$, and the second bound in \eqref{E:b} holds for $\Omega$.}

\emph{Proof.} (i) $\nu S\Omega=(\pa_t+ilW)\Omega$ vanishes at the wall, and $\Dt_S(\nu S\Omega)=-i\nu l[S,W]\Omega$ up to sign, which is at most $C\nu L(\n G+(1+Lt)\n\Omega)$. Its time integral is at most $C\nu p^{-1}(1+Lt/p)^2c_\al$, because $Lt\,p^{-2}\le p^{-1}\cdot Lt/p$. At $t=0$ we have $\n{S\omega_\al}\la p^{-1}c_\al$. Step 1 gives the claim.

(ii) Let $Z=JG=\e^{-iltW}\pa_r^2(\e^{iltW}\Omega)$ and $z=\varphi Z$, where $\varphi=\varphi_0(q\vs)$ is smooth, $\varphi_0(x)=x$ for $x\le\frac12$ and $\varphi_0=1$ for $x\ge2$. So $z(1)=0$ and $\Dt_Sz=\nu\varphi([J,S]G+J[J,S]\Omega)-\nu[S,\varphi]Z$ with
\[
 [S,\varphi]Z=2(\varphi'Z)'-\varphi''Z+s_1\varphi'Z,\qquad|\varphi'|\la q,\quad|\varphi''|\la q^2,\quad\varphi'=\varphi''=0\ \text{ for }\vs>2/q .
\]
In the energy identity for the Dirichlet condition these terms are at most $C\nu q\n Z\n{z'}$, since $\n z_{L^2(\vs<2/q)}\la q^{-1}\n{z'}$. On a window $I_j$ of length $T_\al$ they produce at its end at most $Cq(\nu\int_{I_j}\n Z^2)^{1/2}$, which decays afterwards by Step 1. By \eqref{E:en} on $I_j$, with the source $\nu g$, and $Z=G'+iltW'G$,
\[
 \nu\int_{I_j}\n Z^2\la\bigl(1+\nu L^2T_\al t^2\bigr)\sup_{I_j}\n G^2+\dots\la p^{-4}c_\al^2\ee_\al^2 .
\]
So their contribution is $Cqp^{-2}c_\al\ee_\al$. The other sources are at most $C\nu(1+Lt)\n{z}$ and $C\nu(L^2t^2+p^2+1)(\n G+p\n\Omega)$. They cost $Cp^{-2}c_\al\ee_\al$ and a Gronwall factor as in Step 5. The data are $\n{\omega_\al''}\le p^{-1}c_\al$.

The weight cannot be omitted. By the wall condition $\pa_r^2(\e^{iltW}\Omega)=(-s_1+2iltW')G$ at $r=1$, so $\mathbf a_\al''$ has a layer there that is not bounded by $c_\al$ in $L^2$.

The bounds \eqref{E:tm} are contained in this proof: the first is the window estimate without the weight, summed over the windows, and the second is the energy identity for $S\Omega$ in (i), which vanishes at the wall.

(iii) Let $a=\e^{iltW}\Omega$ and $d=a-E\omega_\al$, $E=E_l\e^{-\nu k^2t}$. Since $a_t+4\nu l^2r^2t^2a+\nu k^2a=\nu(a''+4iltra'+2ilt(1+rs_1)a+s_1a')$ and $d=0$ at $t=0$ and at the wall,
\[
 \tfrac12\tfrac d{dt}\n d^2+4\nu l^2t^2\n{rd}^2+c\nu p^2\n d^2\la\nu\n{a'}\n{d'}+\nu\bigl((1+Lt)\n{a'}+Lt\n a\bigr)\n d .
\]
Here $\n{a'}+\n{d'}\la p^{-2}c_\al\ee_\al$. So $\n d\la\bigl[(\nu T_\al)^{1/2}p+\nu LT_\al^2p\bigr]p^{-3}c_\al\ee_\al\la\lam p\cdot p^{-3}c_\al\ee_\al$. The factor $\e^{-\nu k^2t}$ changes $E_l\omega_\al$ by $\min(1,\nu p^2T_\al)p^{-3}c_\al\le\min(1,\lam p)p^{-3}c_\al$, since $\nu p^2T_\al\le(\nu p^2T_\al)^{1/2}\le\lam p$. $\square$

\textbf{Return to the pipe.} Let $\chi_1(r)$ be zero for $r<r_0/4$ and one for $r>r_0/2$, and $\Omega_\al=\chi_1\Omega$. By \eqref{E:kern} for $\Omega$, $|\Omega|+|\Omega'|\la\e^{-c/(\nu t)-c\om t}$ times a power of $\nu^{-1}p$ for $r<r_0/2$. Since $\nu^{-1}t^{-1}+\om t\ge c(\om/\nu)^{1/2}\ge c(p+\lam^{-1})$, the source $-\nu[S,\chi_1]\Omega$ is smaller than every power of $\lam/p$. It is dropped below.

\psec{E}{3}{Proof of Theorem 1}

Let $\eta(r)=\eta_0(\vs/\lam)$, $\eta_0=0$ on $[0,1]$, $\eta_0=1$ on $[2,\infty)$, and
\begin{equation}\label{E:P}
 \Phi_\al=-\tfrac23nl\,\nu t\,\eta\,\Omega_\al .
\end{equation}
So $\Phi_\al=\Phi_\al'=\Omega_\al=0$ at the wall, and $P$ with these scalars is solenoidal, no-slip, and $P(0)=\hh$. Then \eqref{E:a}, \eqref{E:b}, \eqref{E:tm} are Lemmas 4 and 5. The field $v-P$ has zero data and solves (1) of \prt{C} with the sources
\[
 \mathsf q=-\Dt T\Phi_\al-ilc\,\Phi_\al-2\nu nl\,T\Omega_\al,\qquad\chi=-2in\kp^{-2}\Phi_\al+2\nu nl\,\kp^{-4}T\Phi_\al .
\]
By \prt{C}, \eqref{C:D2} and $\Dt\Omega_\al=\nu(S-T)\Omega_\al$, where $S-T$ has order one,
\[
 \Dt T(t\Omega)-3T\Omega=\nu t\,T(S-T)\Omega-\e^{-iltW}\bigl[2a''+(4iltr+2b_1)a'+(4ilt\,n^2\kp^{-2}-2k^2)a\bigr],\quad a=\e^{iltW}\Omega .
\]
\textbf{Costs.} For $p\le\lam^{-1}$ a source $\mathsf q$ costs $\int\n{\mathsf q}dt+\n{\mathsf q}_{L^2_tL^2}$ (\prt{F}, Lemma 3) or, written as $h_1'+h_2$, $\nu^{-1/2}\n{(h_1,h_2/p)}_{L^2_tL^2}$ \pP{Proposition 17.1}. The source $\chi$ costs $L\int p^2\n\chi dt+\nu^{-1/6}L^{5/3}p\n\chi_{L^2_tL^2}$ (\prt{L}, Lemma 5). For $p>\lam^{-1}$ all sources are taken as rough. Put $\mathsf m=|nl|/p\le\min(|n|,L)$ and $T=T_\al$. The sizes are as follows, without the factor $c_\al$.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
 source & bound & cost for $p\le\lam^{-1}$\\\hline\rule{0pt}{12pt}%
 $a''=(a')'$, rough & $h_1=\nu\mathsf m\,p^{-1}$ & $\nu^{1/2}\mathsf m\,p^{-1}T^{1/2}\le\lam L^{-1/3}$\\
 $lta'$, $lta$, $k^2a$ & $\nu\mathsf m(Lt\,p^{-1}+1)$ & $\nu\mathsf m(LT^2p^{-1}+T)\la\lam$\\
 $\nu tT(S-T)\Omega$, rough & $\nu^2\mathsf m\,t(1+Lt/p)^2$ & $\la\lam$\\
 $(1-\eta)T\Omega$, rough and $\mathsf q$ & $\nu\mathsf m\lam^{-1}p^{-1}(1+\lam Lt)$ & $\nu\mathsf m\lam^{-1}p^{-1}T(1+\lam LT)\la\lam$\\
 $[\Dt T,\eta](t\Omega)$ & the same, and $h_1=\nu^2\mathsf m\,t\lam^{-1}|\Omega''|p$ & $\la\lam$\\
 $ilc\,\Phi_\al$ & $\nu t L\mathsf m\,p^{-2}$ & $\nu T^2L\mathsf m\,p^{-2}\le\lam L^{-1/3}$\\
 $2in\kp^{-2}\Phi_\al$ & $p^2|\chi|=\nu t|n|\mathsf m\,p^{-2}$ & $\nu T^2L|n|\mathsf m\,p^{-2}\le\lam L^{-1/3}$
\end{tabular}
\end{center}
We used $\nu T^2\le\lam L^{-4/3}$. In the strip $\vs<2\lam$ we used $\n{a}\le C\lam\n{a'}$, hence $\n{\Omega'}\la(1+\lam Lt)\n{a'}$ there, and $\nu\int\n{\Omega''}^2\,dt$ restricted to the strip is bounded by \eqref{E:en} and the same inequality. The coupling $2\nu nl\kp^{-4}T\Phi_\al$ and all costs for $p>\lam^{-1}$ are smaller, except that the last line has the same size. Different modes are orthogonal, so $N_0(v-P)^2\la\lam^2\sum c_\al^2$. $\square$

\psec{E}{4}{Proof of Theorem 2}

\textbf{Notation.} One mode $\al=(n_\al,l_\al)$ of $P$, one mode $(n',l')$ of $D$, output $(n,l)=\al+(n',l')$, $l\neq0$. Frequencies with the same index have the same $p,L$. Normalize $c_\al=1$ and let the mode of $D$ have $N_{1,\delta}=1$. Put $w=L'^\delta$. Then
\[
\begin{gathered}
 \n{D_h}\le wp'^{-2},\qquad\n{D_z}\le w(L'p')^{-1},\\
 \n{\Phi_D}_{L^2_tL^2}\le w(L'p')^{-1/2}p'^{-1},\qquad\n{\Phi_D}_{L^2_tL^\infty}\le w(L'p')^{-1/2}p'^{-1/2},
\end{gathered}
\]
At fixed time $(rD_r)'=-in'D_\theta-il'rD_z$ and $D_r=0$ at the wall, so $\n{(rD_r)'}\la w/p'$ and $|\Phi_D|_\infty\la wp'^{-3/2}$. This is the better bound on short time intervals. Further, $\n D_{L^2_tL^\infty(0,t)}\la t^{1/4}\nu^{-1/4}\sup\n D$-type bounds by interpolation with $\sqrt\nu\,\n{\nabla D}_{L^2_tX_\delta}$. Since $n_\al\mathbf a_\theta+l_\al r\mathbf a_z=0$, $|\mathbf a_\theta|\le(L_\al/p_\al)|\mathbf a|$ and $|\mathbf a_z|\la(|n_\al|/p_\al)|\mathbf a|$.

\textbf{Splitting.} Let $P=P^\Omega+P^\Phi$ be the parts from $\Omega_P$ and $\Phi_P$. As in \prt{F}, Section 3 the force is
\[
 f=f_0+\bigl[D_rJP^\Omega+r^{-1}D_\theta\pa_\theta P^\Omega+D_z\pa_zP^\Omega\bigr]+P\cdot\nabla D+D\cdot\nabla P^\Phi,\qquad f_0=2it\,\Phi_D\,\pa_zP^\Omega .
\]
All terms except $f_0$ are estimated in $Y$, with the cost $\lam^{-3/2}\n\cdot_{L^2_tY}$. By \eqref{E:b}, $|P^\Phi_{\rm tan}|\la|n_\al l_\al|\nu t\,p_\al^{-2}(L_\al t|\mathbf a|+|\mathbf a'|)$ and $|P_r|\la\nu t\,\mathsf m_\al|\mathbf a|$. For $p\ge\lam^{-1}$ or $p'\ge\lam^{-1}$ the same is done with $f_0$.

\textbf{The cancellation.} For $f_0$ and $p,p'\le\lam^{-1}$ use \prt{F}, Section 5. There the force enters through $g_1[f_0]=nf_{0,\theta}+lrf_{0,z}$. Because of the relation between $\mathbf a_\theta$ and $\mathbf a_z$ only the frequencies of $D$ remain:
\begin{equation}\label{E:g1}
 g_1[f_0]=-2l_\al t\,\Phi_D\,(n'P^\Omega_\theta+l'rP^\Omega_z),\qquad|g_1[f_0]|\la L_\al t\,|\Phi_D|\,\mathsf g\,|\mathbf a|,\quad\mathsf g=\frac{|n'|L_\al+L'|n_\al|}{p_\al}.
\end{equation}
So a high packet gains the factor $p'/p_\al$. This is what makes the radial velocity of a low $D$ harmless.

\textbf{The corrector.} Let $Z=2it\,\xi\,\pa_zP^\Omega$ with
\[
 \xi(t)=\int_0^t\e^{-il'(t-s)W}\exp\bigl(-\tfrac43l'^2r^2\nu(t-s)^3\bigr)\Phi_D(s)\,ds .
\]
In products with $P^\Omega$ only $t\la T_\al$ matters, up to the envelope. So \prt{F}, Lemma 1 holds with $T'=\min(T_\al,\lam^{-1}L'^{-2/3})$, and its proof gives, with $w$ in front,
\begin{align*}
 \n\xi&\le\min\bigl((p'L')^{-1},\,T'^{1/2}(L'p')^{-1/2}p'^{-1}\bigr)=:x_0,\\
 \n{\xi'}&\le T'^{1/2}(L'p')^{-1/2}+(L'T'+1)(p'L')^{-1}=:x_1,\\
 \n{\xi''}&\le T'^{1/2}p'^{-1}\lam^{-3/2}+(L'/p')^{1/2}T'^{3/2}+(1+L'T')^2(p'L')^{-1}=:x_2,\qquad\n{\xi_2}\le T'^2\,x_0 ,
\end{align*}
and $|\xi|_\infty\le\min\bigl((x_0(x_0+x_1))^{1/2},\,T'^{1/2}(L'p')^{-1/2}p'^{-1/2}\bigr)$, $\;|\xi'|_\infty^2\la x_1(x_1+x_2)$. By \eqref{E:a}, \eqref{E:b} the derivatives of $\xi P^\Omega$ are bounded by, with $f=L_\al t+p_\al$,
\begin{align*}
 z_0&=\min(x_0|\mathbf a|_\infty,|\xi|_\infty\n{\mathbf a}),\qquad z_1=x_1|\mathbf a|_\infty+fz_0+|\xi|_\infty\n{\mathbf a'},\\
 z_2&=x_2|\mathbf a|_\infty+fx_1|\mathbf a|_\infty+|\xi'|_\infty\n{\mathbf a'}+f^2z_0+f|\xi|_\infty\n{\mathbf a'}+|\xi|_\infty .
\end{align*}
The last term bounds $\n{\xi\mathbf a''}$: since $\xi=0$ at the wall, $|\xi|\le|\xi|_\infty\min(1,q\vs)$ with $q=\max(1,|\xi'|_\infty/|\xi|_\infty)$, and \eqref{E:a} gives $\n{\xi\mathbf a''}\la|\xi|_\infty+|\xi'|_\infty/p_\al$, of which the second part is already in $z_2$. No bound of $\mathbf a''$ alone and no $|\mathbf a'|_\infty$ is used. As in \prt{F}, (\emph{LZ}), $(\pa_t+W\pa_z)Z=f_0+R$ and, for the component that enters $g_1$,
\[
 |R|\la\mathsf gL_\al\bigl[z_0+\nu L'^2T_\al x_0T'^2|\mathbf a|_\infty+\nu T_\al(f^2z_0+f|\xi|_\infty\n{\mathbf a'}+|\xi'|_\infty\n{\mathbf a'}+|\xi|_\infty)\bigr].
\]
\textbf{The list.} Put $Z_i=\mathsf gL_\al T_\al z_i$ and $\mathsf f_0=\mathsf gL_\al T_\al\n{\Phi_D\mathbf a}_{L^2_tL^2}$. The proof of \prt{F}, Theorem 1 uses the following quantities, each of which must be at most $C\lam^{-2}$ after multiplication by $L^{-\delta}$.
\begin{itemize}
\item The impulsive source $ilW'G_1$: $L(T_\al+T_\al^{1/2})Z_0$.
\item Rough sources: $\nu^{-1/2}T_\al^{1/2}|R|$ and $\nu^{1/2}T_\al^{1/2}(Z_2+pZ_1+p^2Z_0)$.
\item The approximate vorticity $w_a$: $(1+T_\al^{1/2}[(\nu L)^{1/4}+\nu^{1/2}p])(Z_1+pZ_0)$, $T_\al^{1/2}\nu^{5/6}L^{2/3}(Z_2+pZ_1)$, $T_\al^{1/2}(Lp)^{1/2}Z_0$.
\item Its slope: with $m_0=(pT_\al)^{1/2}Z_0$ and $m_1=p^{1/2}(\mathsf f_0+T_\al^{1/2}|R|)+Lp^{-1}m_0$,
 \[L^{1/2}m_0+(L^{1/4}+\nu^{1/4}p)\,m_0^{3/4}m_1^{1/4}+\nu^{1/12}L^{2/3}m_0^{1/4}m_1^{3/4}.\]
\item The toroidal source, where there is no cancellation:
 \[(|l|\tfrac{L_\al}{p_\al}+|n|\tfrac{|n_\al|}{p_\al})(LT_\al^{1/2}+\nu^{-1/6}L^{5/3}p^{-1})\,L_\al T_\al\n{\Phi_D\mathbf a}_{L^2_tL^2}.\]
\end{itemize}
The remaining steps of \prt{F}, Section 5 use only the sum of these, and are unchanged, also for $n=0$.

\textbf{Summation over the modes.} Let each of $n_\al,n',n$ and $L_\al,L',L$ run in dyadic ranges. In each of the two directions two of the three frequencies are comparable and the third, the \emph{low} one, is not larger. For a fixed block
\[
 \sum_{(n,l)}\Bigl|\sum_{\al+\be'=(n,l)}x_\al y_{\be'}\Bigr|^2\le C\,n_{\rm low}L_{\rm low}\sum|x_\al|^2\sum|y_{\be'}|^2 .
\]
So if an entry of the list is at most $\lam^{-2}(n_{\rm low}L_{\rm low})^{-1/2-\epsilon}$ for some $\epsilon>0$, the sum over the low ranges converges and the high ones are orthogonal. The time norms do not disturb this: the norms of $D$ used for $f_0$ are square integrable in time, mode by mode, and the mild terms are summed at fixed time before integration.

\textbf{Lemma 6.} \emph{For $\frac16\le\delta\le\frac12$ and $\epsilon=\frac1{100}$ every entry, and every mild term, satisfies this bound.}

\emph{Proof.} Each entry is a finite sum of products of powers of $\lam^{-1},n_\al,L_\al,n',L',n,L,T_\al$, and of minima of such sums. In logarithms to the base $\lam^{-1}$ the claim is that finitely many linear programs have a value at most $0$. The constraints are $p=\max(|n|,L)$ etc., comparability in each direction, $T_\al\le\lam^{-1}L_\al^{-2/3}$, $T_\al\le(\nu p_\al^2)^{-1}$, and, where stated, $p,p'\le\lam^{-1}$. The frequencies are at least $1$. The logarithm of $T_\al$ has no sign, because $T_\al<1$ for $p_\al>\lam^{-3/2}$. In the term $D_r\mathbf a'$ the factor $\n{\Phi_D}_{L^2_tL^\infty}$ is replaced by its minimum with $T_\al^{1/2}wp'^{-3/2}$. A program writes them down (about $4\cdot10^5$ together with Sections 3 and 5). It solves them in floating point, rounds the dual multipliers to rational numbers, and checks in exact arithmetic that they are feasible and give the stated bound. This was done for $\delta=\frac16$, $\frac25$ and $\frac12$. The weight enters only through the factor $L'^\delta L^{-\delta}$, which can be taken out of every minimum. So at a fixed point the objective is linear in $\delta$, its maximum is convex in $\delta$, and the bound holds on $[\frac16,\frac12]$. For $\delta=\frac1{10}$ the program finds the failure described below. $\square$

Two entries by hand, as an illustration. Let $D$ be low. In $D_z\pa_zP^\Omega$ the cost is $\lam^{-3/2}L^{-\delta}\n{\cdot}_{L^2_tY}$ and the weight in $Y$ of a field parallel to $\mathbf a$ is $|n_\al|L_\al/p_\al$. With $p'=1$ and $|n_\al|\le p_\al$, $\n{D_z\mathbf a}_{L^2_tL^2}$ is at most the smaller of $T_\al^{1/2}|\mathbf a|_\infty$ and $T_\al^{1/4}\nu^{-1/4}\n{\mathbf a}$. For $|n_\al|\simeq L_\al=K$ the first gives
\[
 \lam^{-3/2}K^{-\delta}\cdot K\cdot K\cdot\lam^{-1/2}K^{-1/3}K^{-3/2}=\lam^{-2}K^{1/6-\delta}.
\]
This is where $\delta\ge\frac16$ is needed, and where $\delta=0$ fails up to $K\simeq\lam^{-3/2}$. In $f_0$ the cancellation \eqref{E:g1} gives for the impulsive source, with $\mathsf g\simeq1$ and $z_0\le|\mathbf a|_\infty$, $K^{-\delta}\cdot K\cdot T_\al\cdot KT_\al K^{-3/2}\la\lam^{-2}K^{1/2-4/3-\delta}$.

\psec{E}{5}{Proof of Theorem 3}

Only $l'=-l_\al$ enters. So $L'=L_\al$, the sum over $L_\al$ is the Cauchy--Schwarz inequality and costs nothing, and only the low angular frequency is counted. Let $(n,0)$ be the output, $p=1+|n|$. The mild terms and $f_0$ for $p\ge\lam^{-1}$ or $p'\ge\lam^{-1}$ cost $\nu^{-1/2}$ times one angular derivative in the horizontal rows, and no derivative in the axial row. For $f_0$ and $p,p'\le\lam^{-1}$ use $\bar Z=\av Z$ and the construction of \prt{F}, Section 6. There is no cancellation, and the factor $\mathsf g$ is replaced by $pL_\al/p_\al$ in the horizontal and by $|n_\al|/p_\al$ in the axial row. The list is
\[
\begin{gathered}
 Z_1+pZ_0+\nu^{1/2}T_\al^{1/2}(Z_2+pZ_1+p^2Z_0),\qquad\nu^{-1/2}T_\al^{1/2}|R|,\\
 \bigl(\lam^{-1/2}+T_\al^{1/2}\bigr)p^{1/2}Z_0+\lam^{-1}p^{1/2}(\mathsf f_0+T_\al^{1/2}|R|),
\end{gathered}
\]
the last one, for the layer that removes the slope, only in the horizontal rows. Lemma 6 holds for these entries and the same $\delta$, with the same program. The weight $\Lz^{-\delta}$ costs nothing here: $D$ carries $L'^\delta=L_\al^\delta$, which the packet pays for. $\square$

\suppart{H}{H}{Perturbations in $H^2$ without radial component}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\neq}}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\A}{}\renewcommand{\A}{\mathcal A}
\providecommand{\Y}{}\renewcommand{\Y}{\mathcal Y}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\Dt}{}\renewcommand{\Dt}{\mathcal D}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\al}{}\renewcommand{\al}{\alpha}
\providecommand{\be}{}\renewcommand{\be}{\beta}
\providecommand{\sn}{}\renewcommand{\sn}[1]{\langle\!\langle#1\rangle\!\rangle}
\providecommand{\Lz}{}\renewcommand{\Lz}{\mathsf L_z}
\providecommand{\R}{}\renewcommand{\R}{\mathcal R}
\providecommand{\si}{}\renewcommand{\si}{\sigma}
\providecommand{\bt}{}\renewcommand{\bt}{\mathbf b}
\psec{H}{1}{Result}

The seeds are real fields
\begin{equation}\label{H:seed}
 \hh=\sum_{\al=(n,l)}\e^{i(n\theta+lz)}\bigl(0,b_\al(r),-\tfrac{n}{lr}b_\al(r)\bigr),\qquad l\ne0,\qquad b_\al=0\ \text{for }r<r_0\text{ and at }r=1 .
\end{equation}
In Part C the constants depend on many derivatives of the seed. Here only $\n\hh_{H^2}\le1$ is used.

\textbf{Theorem 1} (conditional on the linear, coordinate and continuation estimates of \CMWZ). \emph{There are $c,C,\nu_0$ that depend only on $r_0$ and $L_z$, such that for every $\hh\in H^2$ of the form \eqref{H:seed} with $\n\hh_{H^2}\le1$, $\nu\le\nu_0$ and $|\eps|\le c\nu^{2/3}$ the solution from $We_3+\eps\hh$ is global and strong, and $\sup_t\n{p(t)}_{L^2}\le C\eps^2\nu^{-4/3}$.}

The idea is to measure fluctuations in a slightly weaker norm. Write $\Lz=|\pa_z|$ on nonzero axial frequencies, and for a norm $\mathsf N$ of fluctuations put $\mathsf N_\delta(V)=\mathsf N(\Lz^{-\delta}V)$. Let $\tfrac13\le\delta<\tfrac12$, for instance $\delta=\frac25$. Two statements about the packet are taken from \prt{E}, Theorems 1--3.
\begin{itemize}
\item[(A)] \emph{Feedback.} \prt{F}, Theorems 1 and 2 hold for the packet $P$ of (B) with $N_{0,\delta}$, $N_{1,\delta}$ in place of $N_0$, $N_1$, with the disk norms of the mean unchanged, and with $A=C\n\hh_{H^2}$.
\item[(B)] \emph{Packet.} The flat solution $v$ from $\hh$ has an approximation $P$ with $P(0)=\hh$ and $N_0(v-P)\le C\lam\n\hh_{H^2}$. Its toroidal part $P^\Omega$ is $\sum_\al\e^{-il_\al tW}\mathbf a_\al$, $n_\al\mathbf a_{\al,\theta}+l_\al r\mathbf a_{\al,z}=0$, $\mathbf a_{\al,r}=0$, its potential part $P^\Phi$ has $|\Phi_\al|\la|n_\al l_\al|\nu t|\mathbf a_\al|/p_\al$, and \eqref{H:a} and \eqref{H:aE} below hold.
\end{itemize}
For a mode put $p=(1+n^2+l^2)^{1/2}$, $T_\al=\min(\lam^{-1}|l_\al|^{-2/3},(\nu p_\al^2)^{-1})$, and let $\mathsf e_\al$ be an envelope $C(1+t/T_\al)^j\e^{-ct/T_\al}$. With numbers $c_\al\ge0$, $\sum c_\al^2\le C\n\hh_{H^2}^2$, and for $q\ge1$,
\begin{equation}\label{H:a}
 p_\al^2\n{\mathbf a_\al}+p_\al\n{\mathbf a_\al'}+p_\al^{3/2}|\mathbf a_\al|_\infty+p_\al^{1/2}|\mathbf a_\al'|_\infty\le c_\al\mathsf e_\al,\qquad
 \n{\min(1,q\vs)\,\mathbf a_\al''}\le(1+q/p_\al)\,c_\al\mathsf e_\al .
\end{equation}
Here $\n\cdot$ is the norm of $L^2(dr)$ and $\vs=1-r$. At $t=0$ this is the $H^2$ norm of one mode and Sobolev's inequality in $r$. The norm of $\mathbf a_\al''$ without the weight is not bounded uniformly in $\nu$. Note that $|\mathbf a_{\al,\theta}|\la(|l_\al|/p_\al)|\mathbf a_\al|$. With $E_l=\exp(-\frac43l^2r^2\nu t^3)$ and an envelope $\mathsf e_\al'$ of life time $\lam^{-1}|l_\al|^{-2/3}$,
\begin{equation}\label{H:aE}
 \n{\mathbf a_\al(t)-E_{l_\al}\mathbf a_\al(0)}\le C\min(1,\lam p_\al)\,p_\al^{-2}c_\al\mathsf e_\al' .
\end{equation}
(For $p_\al\gg\lam^{-1}|l_\al|^{1/3}$ the field $E_l\mathbf a_\al(0)$ lives longer than $\mathbf a_\al$, so $\mathsf e_\al$ cannot stand here.) The proof of \prt{E}, Lemma 5 also gives two bounds in the mean over time,
\begin{equation}\label{H:a2}
 \nu^{1/2}\n{\mathbf a_\al''}_{L^2_tL^2}\le Cp_\al^{-1}c_\al,\qquad \nu^{1/2}\n{\Omega_\al'''}_{L^2_tL^2}\le Cp_\al^{-1}(1+|l_\al|T_\al/p_\al)^2c_\al ,
\end{equation}
the second because $S\Omega_\al$ vanishes at the wall and satisfies an energy identity.

\textbf{Why a multiplier in $z$ only.} A count for one high mode $(n,l)$ that is carried by a low one gives the size $|l|^{1/3}\lam^{-1}$ in $X$, independent of $n$: the lifetime is $\lam^{-1}|l|^{-2/3}$, and the axial component of the seed pays for one derivative only with $|l|$. So $\Lz^{-1/3}$ repairs it. The feedback estimate needs $\delta\ge\frac16$ (\prt{E}, Section 4). The coefficients of the moving coordinates do not depend on $z$. So $\Lz^{-\delta}$ commutes with every linear term of the equation, with the pressure and with the coordinates. This would not be true for a multiplier in $(n,l)$.

\psec{H}{2}{Products}

We use the notation of \pP{Section 23}: $F_0=\n V_X$, $F_1=\n{\nabla V}_X$, $H^{i,j}=H^i(\mathbb T_\theta;H^j(\mathbb T_z))$, $d\mu=dr$.

\textbf{Lemma 1.} \emph{Let $0\le\delta<\frac12$, and let $V$ be as in {\rm\pP{Lemma 23.2}}. Put $F_0=\n{\Lz^{-\delta}V}_X$ and $F_1=\n{\Lz^{-\delta}\nabla V}_X$. Under the assumptions of {\rm\pP{Lemma 23.4}} on the coordinates,}
\[
\begin{gathered}
 \n{\Lz^{-\delta}\mathsf S_c}_Y\la\nu E_1F_1,\qquad\n{\Lz^{-\delta}\mathsf S_m}_Y\la(I_s(v)+\n\zeta_{H^1})F_1,\\
 \n{\Lz^{-\delta}\Q}_Y+A_s(\Div\R)+\n{\Div\R_3}_2\la F_0F_1 .
\end{gathered}
\]
\emph{The last two bounds hold for the bilinear forms as well, with $F_0(V)F_1(V')+F_1(V)F_0(V')$.}

\emph{Proof.} $\mathsf S_c$ and $\mathsf S_m$ are linear in $V$ and $\pa_z$-invariant. So the first two bounds are \pP{Lemma 23.4} for $\Lz^{-\delta}V$.
By \pP{(23.3)--(23.5)} for $\Lz^{-\delta}V$, and with $Z=V$ (bound $F_0$) or $Z=\nabla V$ (bound $F_1$),
\begin{align}
 &Z\in L^2_\mu H^{1,1-\delta},\quad\pa_zZ\in L^2_\mu H^{1,-\delta},\quad r\pa_zZ\in L^2_\mu H^{0,1-\delta},\quad r^{-1}\Omega Z_h\in L^2_\mu H^{1,-\delta};\label{H:z1}\\
 &V\in L^\infty_rH^{1,1-\delta},\ \ r\pa_zV\in L^\infty_rH^{0,1-\delta}\ \text{(bound $F_1$)};\notag\\
 &V_r\in L^\infty_rH^{1,-\delta},\ \ r^{1/2}\pa_zV_r\in L^\infty_rH^{0,-\delta}\ \text{(bound $F_0$)}.\label{H:z2}
\end{align}
In $z$ we have $H^{1-\delta}\cdot H^{-\delta}\subset H^{-\delta}$, because $1-\delta>\frac12$ and $1-\delta\ge\delta$. In $\theta$ we have $H^1\cdot L^2\subset L^2$ and $H^1\cdot H^1\subset H^1$. So at each radius
\begin{equation}\label{H:pr}
 H^{1,1-\delta}\cdot H^{0,-\delta}+H^{0,1-\delta}\cdot H^{1,-\delta}\subset H^{0,-\delta},\qquad H^{1,1-\delta}\cdot H^{1,-\delta}\subset H^{1,-\delta}.
\end{equation}
It remains to see that each product in the proof of \pP{Lemma 23.5} is of this form, with one factor in $L^\infty_r$, one in $L^2_\mu$, and one bound $F_0$, one $F_1$.
\begin{itemize}
\item $V_r\pa_rV$. In $V_r(1,\Omega)\pa_rV_h$ and $V_r\,r\pa_z\pa_rV$: $H^{1,-\delta}\cdot H^{0,1-\delta}$. In $(\Omega V_r)\pa_rV_h$ and $(r\pa_zV_r)\pa_rV$: $H^{0,-\delta}\cdot H^{1,1-\delta}$.
\item $V_\theta r^{-1}\Omega V$. For $i=1,2$ with $(1,\Omega)$: $H^{1,1-\delta}\cdot H^{1,-\delta}$. With $r\pa_z$: $(\pa_zV_\theta)\,\Omega V_i$ is $H^{1,-\delta}\cdot H^{0,1-\delta}$ and $V_\theta\,\Omega\pa_zV_i$ is $H^{1,1-\delta}\cdot H^{0,-\delta}$.
\item $V_3\pa_zV$. With $(1,\Omega)$, $i=1,2$: $H^{1,1-\delta}\cdot H^{1,-\delta}$. With $r\pa_z$: $V_3\,r\pa_z^2V_i$ is $H^{1,1-\delta}\cdot H^{0,-\delta}$ and $(r\pa_zV_3)\pa_zV_i$ is $H^{0,1-\delta}\cdot H^{1,-\delta}$.
\item $\beta V_iV_j$ with $\sup_r\n\beta_{H^1_\theta}\la1$: $H^{1,1-\delta}$ is an algebra, and $r\pa_z(V_iV_j)$ is $H^{1,1-\delta}\cdot H^{0,-\delta}$.
\end{itemize}
This proves the third bound. The projection $\pn$ was not used, and $\n{\av Z}_{L^2_\theta}\le\n Z_{H^{0,-\delta}}$. So the same products give the bound for $A_s(\Div\R)$. In $\Div\R_3=\av(V_r\pa_rV_3)+\av(r^{-1}V_\theta\Omega V_3)$ pair $H^{-\delta}$ with $H^\delta$ in $z$, where $H^{1-\delta}\subset H^\delta$. The first term is $H^{1,-\delta}$ times $H^{0,1-\delta}$. For the second put $k=\Omega V_3$. Then $k$ and $\pa_rk$ are in $L^2_\mu H^{0,1-\delta}$ with the bounds $F_0$ and $F_1$, and $\int\n{k}^2_{H^{0,\delta}}dr/r\la F_0F_1$ by Hardy's inequality. Also $\sup_r\n{V_\theta}_{H^{1,-\delta}}^2\la F_0F_1$. The rest is as in \CMWZ. $\square$

\textbf{Consequences.} All linear estimates of \CMWZ{} for the fluctuation are sums of squares over $l$. So they hold for $N_\delta$ and $N_{0,\delta}$, including those with moving coordinates \pP{Proposition 16.1, (20.8)}, \prt{L}, Propositions 2 and 6(ii). For $H^2$ data $N_\delta\la N$. The norms of the mean and of the coordinates, and their estimates \pP{Lemmas 23.3, 23.8--23.10}, \prt{W}, Sections 5--7, do not change. The continuation criterion uses $\int\n V_\infty^2d\tau$, which \eqref{H:z2} controls since $H^{1,1-\delta}\subset L^\infty$. For $\delta=\frac12$ this fails.

\psec{H}{3}{The mean stress of an $H^2$ seed}

Let $b_l=\sum_nb_{(n,l)}\e^{in\theta}$ and let $c_l$ be the $H^2$ norm of the part of $\hh$ with axial frequencies $\pm l$. The axial component of $\hh$ is $i\pa_\theta b_l/(lr)$. Hence
\begin{equation}\label{H:bl}
 \n{b_l}_{H^2(D)}+l^2\n{b_l}_2+l^{-1}\n{\pa_\theta b_l}_{H^2(D)}+l\,\n{\pa_\theta b_l}_2\la c_l .
\end{equation}
Let $S_0(\si)=\frac12\sum_{l>0}\e^{-\frac83l^2r^2\si^3}|b_l|^2e_\theta\otimes e_\theta$ (up to normalization) and $f(\si)=-\Pi\Div S_0(\si)$.

\textbf{Lemma 2.} \emph{$\n{S_0(\si)}_{H^2}+\n{\pa_\theta S_0(\si)}_{H^2}\le C\e^{-c\si^3}\n\hh_{H^2}^2$. So $f(\si)$ and $\Omega f(\si)$ are bounded in $H^1(D)$ by the same quantity, and the tangential trace $\mathsf t(\si)$ of $f(\si)$ at $r=1$ satisfies $\n{\mathsf t(\si)}_{H^{3/2}(\mathbb S^1)}\le C\e^{-c\si^3}\n\hh_{H^2}^2$.}

\emph{Proof.} Derivatives of the exponential are absorbed by half of it. In two dimensions $\n g_\infty^2\la\n g_2\n g_{H^2}$ and $\n{\nabla g}_4^2\la\n g_\infty\n g_{H^2}$. By \eqref{H:bl} $|b_l|_\infty\la l^{-1}c_l$, $|\pa_\theta b_l|_\infty\la c_l$, $\n{\nabla b_l}_4\la l^{-1/2}c_l$, $\n{\nabla\pa_\theta b_l}_4\la l^{1/2}c_l$. So
\[
 \n{\pa_\theta\nabla^2|b_l|^2}_2\la|b_l|_\infty\n{\pa_\theta b_l}_{H^2}+|\pa_\theta b_l|_\infty\n{b_l}_{H^2}+\n{\nabla b_l}_4\n{\nabla\pa_\theta b_l}_4\la c_l^2 ,
\]
and the terms of lower order are smaller. Sum over $l\ge l_0$. The projection $\Pi$ is bounded on $H^1(D)$ and commutes with $\Omega$ (acting on vector fields). The trace of $\Omega f$ lies in $H^{1/2}(\mathbb S^1)$. $\square$

\textbf{Lemma 3} (error of the stress). \emph{Let $S=\av(P_h\otimes P_h)$ with the packet of {\rm(B)}. Then}
\[
 \n{A_s(\Div(S-S_0(\lam t)))}_{L^2_t}\le C\lam^{1/2}\n\hh_{H^2}^2,\qquad\int_0^\infty\n{S-S_0(\lam t)}_2\,dt\le C\n\hh_{H^2}^2 .
\]
\emph{Proof.} In the mean the phases cancel. Consider two modes with $|l_\al|=|l_\be|=l$, $p_\be\la p_\al$, and the toroidal parts. $\Div$ and $A_s$ contain two $\theta$-derivatives, and no $r$-derivative of $S_{\theta\theta}$. By \eqref{H:a}, \eqref{H:aE} the error is at most
\[
 n_\al^2\,\frac l{p_\al}\,\frac l{p_\be}\,\lam p_\al\,p_\al^{-2}c_\al\,p_\be^{-3/2}c_\be\,\n{\mathsf e}_{L^2_t}\la\lam\cdot\lam^{-1/2}\,l^{2-\frac13}\,p_\be^{-5/2}c_\al c_\be .
\]
The sum over $n_\be$ costs $(\sum_np_\be^{-5})^{1/2}\la l^{-2}$, so the total is $\lam^{1/2}\sum_ll^{-1/3}c_l^2$. If the error falls on the low mode, the factor $\lam p_\be$ is smaller. The products with $P_r$ have at most one $r$-derivative on $\mathbf a$ and the factor $\nu t$, so they are $O(\lam^{3/2})$. In the second bound there are no $\theta$-derivatives, and $\lam T_\al\le1$. $\square$

\psec{H}{4}{The wall layer of the mean with limited regularity}

In \prt{W}, Sections 3--4 the response of the disk Stokes flow to the force $f(\nu\tau/\lam^2)$ is split into a part with the regular mean norm and a tangential part near the wall. The construction there uses a smooth trace. Here $\mathsf t=\sum_nt_n\e^{in\theta}$ is only in $H^{3/2}(\mathbb S^1)$. By \prt{W}, (2), $t_n=0$ for $|n|\le1$. We use $\mathcal A,\mathcal I,\mathcal B,\mathcal M$ of \prt{W}, Section 2 and replace $\mathcal D$ by
\[
 \mathcal D'(b)=\sup_r\bigl(\n b_{H^1_\theta}+\vs\,\n{\pa_rb}_{H^1_\theta}\bigr).
\]
\textbf{Lemma 4.} \emph{Let $F$ be solenoidal and tangent to the circle, smooth for $r<r_0$, and let $K(F)=\n F_{H^1}+\n{\Omega F}_{H^1}+\n F_{C^2(r<r_0/2)}$. There are fields $U_F$, $Q_F$, $R_F$ and a tangential field $B_F$ supported near the wall with $(\pa_u-\Delta)U_F+\nabla Q_F=R_F$, $\Div U_F=0$, $U_F=0$ at $r=1$, $U_F(0)=F$, and, with norms in $u>0$,}
\begin{gather*}
 \sup\mathcal I(U_F-B_F)+\n{\mathcal B(U_F-B_F)}_{L^2_u}+\sup\mathcal D'(B_F)+\sup\n{\Omega^2B_F}_2\le CK(F),\\
 \n{\mathcal A((B_F,\nabla B_F))}_{L^2_u}+\n{\mathcal A(R_F)}_{L^2_u}\le CK(F),\\
 \mathcal B(U_F)+\mathcal A(\nabla Q_F)\le C u^{-3/4}1_{u<2}K(F)+g(u),\quad\n g_{L^2_u}\le CK(F),\\
 \n{U_F(u)-F}_2\le Cu^{1/4}K(F)\quad(u\le1).
\end{gather*}
\emph{Proof.} Put $x=1-r$, $m=|n|\ge2$, and let $\rho(r)$ be a cutoff near the wall. Let
\[
 G=\sum_n\nabla^\perp\bigl(-t_n\,\rho\,x\,\e^{-mx}\e^{in\theta}\bigr),\qquad F=F_1+G .
\]
Since $\pa_r(-x\e^{-mx})=1$ at $r=1$, $G$ has the trace $\mathsf t$ and $F_1=0$ at the wall. A component of $G$ is $O(t_n)$ on a layer of width $m^{-1}$, so $\n{G}_{H^1}+\n{\Omega G}_{H^1}\la\bigl(\sum m^3|t_n|^2\bigr)^{1/2}\la K(F)$.

\emph{The part $F_1$.} Let $U_1=\e^{-uA_D}F_1$, with its pressure. The proof of \pP{Lemma 23.8} applies to the two fields $U_1$, $\Omega U_1-J_0U_1$, whose data are in $H^1_0$. It gives $\sup\mathcal I(U_1)+\n{\mathcal B(U_1)}_{L^2_u}+\n{\mathcal A(\nabla Q_1)}_{L^2_u}\la K(F)$, because the weight matters only at the axis, where $F_1$ is smooth. Also $\n{U_1(u)-F_1}_2\le\sqrt u\n{\nabla F_1}_2$. This part has no residual and contributes nothing to $B_F$.

\emph{The part $G$.} We use the profiles of \prt{W}, Section 3, but we end the life of mode $n$ at the age $m^{-2}$, when angular diffusion has removed it. With $c(u)=2\sqrt{u/\pi}$, $K_u(x)=-\int_x^\infty\operatorname{erfc}(y/2\sqrt u)dy$ and $\zeta=1$ on $[0,1]$, $\zeta=0$ on $[2,\infty)$, let $U_2=\nabla^\perp\sum_n\Psi_n\e^{in\theta}$,
\[
 \Psi_n=\zeta(m^2u)\,t_n\Bigl\{\rho\bigl[-x\e^{-mx}+K_u(x)+m\,c(u)\,x\,\e^{-x/\sqrt u}\bigr]+c(u)\,r^m\Bigr\}.
\]
At $r=1$ the value is $K_u(0)+c=0$ and the $r$-derivative is $1-1-mc+mc=0$. At $u=0$ the field is $G$. The time derivative of the harmonic term is a gradient, $\nabla^\perp(r^m\e^{in\theta})=-i\,\mathrm{sgn}(n)\nabla(r^m\e^{in\theta})$, and goes into the pressure. On the support $m\sqrt u\le\sqrt2$. So $|\Psi_n|\la|t_n|\min(x+\sqrt u,1/m)$, the layer terms have widths $1/m$ or $\sqrt u\le2/m$, and an $L^2$ norm in $r$ gains the square root of the width. We list the contributions to $\mathcal A(R)$, where one rotation costs $m$, for $|t_n|=1$:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
 term & size in $\mathcal A$ & norm in $L^2_u(0,2m^{-2})$\\\hline\rule{0pt}{12pt}%
 $\Delta$ on $x\e^{-mx}$ & $m\cdot m^2\cdot m^{-1/2}$ & $m^{3/2}$\\
 $(\pa_u-\Delta)$ on $K_u$: $K_u''$ and $m^2K_u'$ ($\pa_u-\pa_x^2$ cancels) & $m\,u^{-1/2}u^{1/4}+m\cdot m^2u^{1/4}$ & $m^{1/2}+m^{3/2}$\\
 $(\pa_u-\Delta)$ on $m\,c\,x\,\e^{-x/\sqrt u}$ & $m\cdot m\,u^{-1/2}u^{1/4}$ & $m^{3/2}$\\
 $\zeta'$, factor $m^2$ & $m\cdot m^2\cdot m^{-1/2}$ & $m^{3/2}$
\end{tabular}
\end{center}
Different $n$ are orthogonal, so $\n{\mathcal A(R)}_{L^2_u}\la(\sum m^3|t_n|^2)^{1/2}$. Put $B_F=\rho(U_2\cdot e_\theta)e_\theta$. Its modes are $O(t_n)$, and $x\pa_rB_F$ is $O(t_n)$ because $x|K_u''|\la1$. So $\mathcal D'(B_F)\la\n{\mathsf t}_{H^1}$, and $\n{\Omega^2B_F}_2^2\la\sum(m^2m^{-1/2}|t_n|)^2$. The radial component of $U_2$ is $-in\Psi_n/r$. In $\mathcal I$ it costs $m\cdot m\cdot m^{-1/2}$, and in $\mathcal B$ at most $m\cdot m(m+u^{-1/2})(u^{1/4}+m^{-1/2})$, which has the norm $Cm^{3/2}$ in $L^2_u(0,2m^{-2})$. The same holds for the part of the tangential component that $\rho$ does not remove. Next $\mathcal A(\nabla B_F)\la m(m\cdot m^{-1/2}+u^{-1/2}u^{1/4})$ has the norm $Cm$. Finally $\mathcal B(U_2)\la m^{5/2}\cdot m+m\,u^{-3/4}$ for $u\le2m^{-2}$. The first term is part of $g$, and $\sum m^2|t_n|^2\le\sum m^3|t_n|^2$. The pressure is $O(t_n(\zeta c)'r^m)$, so $\mathcal A(\nabla Q)\la m\cdot m\,u^{-1/2}m^{-1/2}\la m^{3/2}u^{-1/2}$. For $u\le m^{-2}$ the difference $U_2-G$ is $O(u^{1/4}t_n)$ in $L^2$, and for $u\ge m^{-2}$ it is at most $C\n{G_n}_2\la|t_n|m^{-1/2}\le|t_n|u^{1/4}$. $\square$

With Lemma 4 the convolution in \prt{W}, Section 4 is unchanged: $g(s)=\lam^{-2}f(s/\lam^2)$ has $K(g(s))\la\lam^{-2}\e^{-c(s/\lam^2)^3}\n\hh_{H^2}^2$ by Lemma 2 and because $f$ is harmonic for $r<r_0$. So \prt{W}, \eqref{W:reg}, \eqref{W:weight}, that is the bounds of $\mathcal M(U-B)$, $\sup\mathcal D'(B)$, $\n{\mathcal A((B,\nabla B))}_{L^2_s}$ and $\n{\min(1,s^{3/4})(\mathcal B(U)+\mathcal A(\nabla Q))}_{L^2_s}$, hold with a constant times $\n\hh_{H^2}^2$.

In \prt{W}, Sections 5, 7, 8 the field $B$ enters through products $Bz$, $(\nabla B)z$ with at most one rotation, where $z$ vanishes at the wall. If at most one rotation falls on $B$, then Hardy's inequality for $z$, $\Omega z$ and the algebra $H^1_\theta$ need exactly $\mathcal D'(B)$. The remaining term is $(\Omega^2B)z$. It is bounded by $\n{\Omega^2B}_2\,|z|_\infty$, where $\sqrt\nu\n{|d|_\infty}_{L^2_\tau}\la M_+$ for the mean, and for a fluctuation $\sup_r\n{\Lz^{-\delta}V}_{H^1_\theta L^2_z}\la F_1$ by \eqref{H:z2}. Since $B$ does not depend on $z$, no product in $z$ occurs. The local solvability in \prt{W}, Section 6 is used for finitely many smooth modes and fixed $\nu$.

\psec{H}{5}{The second-order term}

Let $U$ be the flat solution with zero data and force $-\pn(P\cdot\nabla P)$. The products of $P$ with $v-P$ and the square of $v-P$ are not included. They belong to rows 4 and 6 of Section 6.

\textbf{Proposition 5.} \emph{Assume \eqref{H:a} and let $\frac13\le\delta<\frac12$. There is a solenoidal no-slip field $U_a$ with $N_{0,\delta}(U-U_a)+\mathcal Z_\delta(U_a)\le C\lam^{-1}\n\hh_{H^2}^2$. It has only the potential $\Phi_U=\e^{-iltW}\phi$, $\Omega_U=0$, in the modes $(n,l)$ with $p\le\lam^{-1}$. Here $\phi=\sum_{\al+\be=(n,l)}\phi_{\al\be}$, and for $p_\be\le p_\al$}
\begin{equation}\label{H:phi}
 p\n{\phi_{\al\be}}+\n{\phi_{\al\be}'}\le\frac C{|l|}\Bigl(\frac{l_\be^2}{p_\be^{5/2}}+\frac{l_\al^2}{p_\al^2\,p_\be^{1/2}}\Bigr)c_\al c_\be\,\mathsf e_{\al\be},
\end{equation}
\emph{where $\mathsf e_{\al\be}$ has the life time $T=\min(T_\al,T_\be)$, and $\phi_{\al\be}=0$ unless $|l|T>p$.}

\textbf{Sums over modes.} The size of a frequency $n$ or $l$ is $\max(1,|n|)$, $|l|$. In a triple $\al+\be=k$ let $m_n$, $m_l$ be the smallest of the three sizes of the angular and of the axial frequencies. They may belong to different members.

\textbf{Lemma S.} \emph{{\rm(i)} Let $w\ge0$ depend only on the sizes, up to constants, and $w\,(m_nm_l)^{1/2+\kappa}\le1$ with $\kappa>0$. Then the $\ell^2_k$ norm of $\sum_{\al+\be=k}w\,c_\al c_\be$ is at most $C_\kappa\sum c_\al^2$. {\rm(ii)} The same holds for $\sum_{\al+\be=k',\,k'+\gamma=k}w\,c_\al c_\be c_\gamma$ with the product of the four smallest sizes of the two triples $(\al,\be,k')$, $(k',\gamma,k)$ and the bound $C_\kappa(\sum c_\al^2)^{3/2}$. {\rm(iii)} Let $w$ be a finite sum of products of powers of the sizes, of $\lam^{-1}$, of maxima and minima of two of them, and of factors $\min(1,x/y)^a$. Then the hypothesis needs to be checked only when every size and $\lam^{-1}$ is replaced by $1$ or by one large number $R$.}

\emph{Proof.} (i) Test with $d_k\in\ell^2$ and fix dyadic blocks. All terms are positive. The function with the smallest angular size is taken in $L^\infty_\theta$, which costs $(Cm_n)^{1/2}$, and the one with the smallest axial size in $L^\infty_z$, which costs $(Cm_l)^{1/2}$. The remaining norms are $L^2$, by $\int|FGK|\le\n F_{L^2_zL^\infty_\theta}\n G_{L^2_\theta L^\infty_z}\n K_2$. In a sum over blocks the smallest sizes give geometric series $m^{-\kappa}$. The two largest sizes are comparable, and the Cauchy--Schwarz inequality sums them. (ii) Use (i) twice, for the blocks of $k'$ as well. (iii) The exponent of $w$ times the smallest sizes is linear in the logarithms $x_i\ge0$ on each set where the order of the $x_i$ is fixed. This set is the cone generated by the vectors $(1,\dots,1,0,\dots,0)$ in this order. The condition that the two largest sizes of a triple are comparable, and conditions like $p_\be\le p_\al$ or $p\le\lam^{-1}$, select faces or unions of such cones. $\square$

So a sum is bounded for all frequencies if finitely many rational numbers are $\le0$. They are computed in rational arithmetic, with $\kappa=\frac1{100}$ and $T\le\lam^{-1}\mathsf L^{-2/3}$, $\mathsf L$ the largest $|l|$. The formulas are the ones of this section and of row 5 below.

\emph{Proof of Proposition 5.} Let $k=(n,l)=\al+\be$ and consider first the toroidal parts. The force is $f=\e^{-iltW}\mathbf f$ with
\[
 \mathbf f=-i\,\sigma\,\mathbf a_\al+r^{-1}\mathbf a_{\al,\theta}\mathbf a_{\be,\theta}e_r,\qquad \sigma=n_\al\mathbf a_{\be,\theta}/r+l_\al\mathbf a_{\be,z},\qquad|\sigma|\la\frac{|n_\al l_\be|+|l_\al n_\be|}{p_\be}|\mathbf a_\be| .
\]
There is no $r$-derivative of $P$ and hence no factor $t$. The sources in the scalar system (1) of \prt{C} are
\[
 \chi=\frac{lr f_\theta-nf_z}{\kp^2},\qquad\mathsf q=-(\pa_r+b_1)(\e^{-iltW}\gamma)+irk_*^2f_r,\qquad\gamma=n\mathbf f_\theta+lr\mathbf f_z .
\]
Since $n_\al\mathbf a_{\al,\theta}+l_\al r\mathbf a_{\al,z}=0$, only the frequency $\be$ remains in $\gamma$:
\begin{equation}\label{H:gam}
 |\gamma|\la\frac{|n_\al l_\be|+|l_\al n_\be|}{p_\be}\cdot\frac{|n_\be l_\al|+|l_\be n_\al|}{p_\al}\,|\mathbf a_\al||\mathbf a_\be| .
\end{equation}
\emph{(i) Toroidal source.} By \prt{L}, Lemma 5 it costs $|l|\int\n{\kp^2\chi}dt+\nu^{-1/6}|l|^{5/3}\n{\kp\chi}_{L^2_tL^2}$, uniformly in the mode, for $\nu l^2\le2$. For $\nu l^2>2$ use \prt{L}, Proposition 2(i). Let $\be$ be the low mode. The first term is at most
\[
 |l|^{-\delta}\,(|l|+|l_\al|)\,p_\al^2\n{\mathbf a_\al}|\mathbf a_\be|_\infty\,\lam^{-1}\mathsf L^{-2/3}\la\lam^{-1}|l|^{-\delta}\mathsf L^{1/3}\,p_\be^{-3/2}c_\al c_\be,\qquad\mathsf L=\max(|l_\al|,|l_\be|)\la|l||l_\be| .
\]
This is $\lam^{-1}|l|^{\frac13-\delta}c_\al\cdot p_\be^{-7/6}c_\be$, and $\sum_\be p_\be^{-7/3}<\infty$ over the two-dimensional lattice. So $\delta\ge\frac13$ is exactly what is needed, and the sum over $\be$ converges. This is the worst case. The general term is $\frac{|l\,l_\al|+|n\,n_\al|}{p_\al}\,|\sigma|\,|\mathbf a_\al|$, and all cases are covered by Lemma S.

\emph{(ii) The radial component $f_r$} has the factor $|l_\al l_\be|/(p_\al p_\be)$. For $p\le\lam^{-1}$ use \prt{F}, Lemma 3, that is $\int\n{\mathsf q}dt+\n{\mathsf q}_{L^2_tL^2}$, and for $p>\lam^{-1}$ use $\nu^{-1/2}\n f_{L^2_tY}$.

\emph{(iii) The source $\gamma$, $p>\lam^{-1}$.} The part of the force with $\chi=0$ and this $\gamma$ is $O(\gamma/p)$, and $\nu^{-1/2}\n{\cdot}_{L^2_tY}\la\lam^{-3/2}\n\gamma_{L^2_tL^2}$. The factor $T^{1/2}\la\lam^{-1/2}$ leaves $\lam^{-2}\n\gamma$, which is $\la\lam^{-1}$ after summation by \eqref{H:gam} and Lemma S.

\emph{(iv) The source $\gamma$, $p\le\lam^{-1}$.} Let $\mathsf g_j$ be the norm of the $j$-th $r$-derivative of $\gamma$ without envelope, and $T=\min(T_\al,T_\be)$. Since $\mathbf a_\be=0$ at the wall, $|\mathbf a_\be|\la p_\be^{-3/2}\min(1,p_\be\vs)c_\be$, and \eqref{H:a} with $q=p_\be$ gives
\[
 \n{\mathbf a_\al''\mathbf a_\be}\la p_\be^{-3/2}(1+p_\be/p_\al)c_\al c_\be .
\]
For $p_\be\le p_\al$ it follows that $\n{\mathbf a_\al''\mathbf a_\be}+\n{\mathbf a_\al'\mathbf a_\be'}+\n{\mathbf a_\al\mathbf a_\be''}\la p_\be^{-3/2}c_\al c_\be$. So $\gamma\in H^2$, and $\gamma=\gamma'=0$ at $r=1$. We have $\mathsf q=\e^{-iltW}(-2iltr\gamma-\gamma'-b_1\gamma)$. The last two terms cost $T(\mathsf g_1+\mathsf g_0)$. For $t\le p/|l|$, and for all $t$ if $p>|l|T$, the first costs $|l|\min(p/|l|,T)^2\mathsf g_0$. Otherwise let $\gamma_m$ be the mean of $\gamma$ over $[r+\lam,r+2\lam]$ with a smooth weight, $\gamma$ being extended by zero, and as in \prt{C}, Section 4
\[
 w(t)=-2ilr\int_0^t\e^{-\frac43l^2r^2\nu(t^3-s^3)}s\,\gamma_m(s)\,ds,\qquad\phi=-\vartheta\,\frac{w}{4l^2r^2t^2},\qquad\Phi_U=\e^{-iltW}\phi,
\]
where $\vartheta=\vartheta(|l|t/p)$ vanishes for $|l|t\le p$. Then $\Phi_U=0$ near the wall, $\n\phi\la\mathsf g_0/|l|$, $\n{\phi'}\la(\mathsf g_1+\mathsf g_0)/|l|$. As in \prt{C}, Lemma 3, $T\Phi_U=\e^{-iltW}(w+S_1)$ with $S_1=4iltr\phi'+2ilt(1+rb_1)\phi+T\phi$, and $\Dt T\Phi_U$ equals $-2iltr\gamma\,\e^{-iltW}$ up to the following terms. Their cost is $\int\n\cdot dt+\n\cdot_{L^2_tL^2}$ or, if they are written as $h_1'+h_2$, $\nu^{-1/2}\n{(h_1,h_2/p)}_{L^2_tL^2}$.
\begin{itemize}
\item $2lt(\gamma-\gamma_m)$: $|l|T^2\lam^2\mathsf g_2$.
\item Viscous terms on $w$: $\nu l^2t^3\mathsf g_1$ and $h_1=\nu w'$. Both cost $T\mathsf g_1$, and $h_2=\nu p^2w$ costs $Tp\,\mathsf g_0$.
\item $(\pa_t+4\nu l^2r^2t^2)S_1$: $T\mathsf g_1+|l|^{-1}\bigl(1+\log\frac{|l|T}p\bigr)(\mathsf g_2+p^2\mathsf g_0)$. Since $\frac p{|l|}\log\frac{|l|T}p\le T$, the last part is at most $Tp^{-1}(\mathsf g_2+p^2\mathsf g_0)$.
\item Viscous terms on $S_1$: $\nu|l|T^3|l|\,\mathsf g_2/|l|$ and $\nu T^2\lam^{-1}\mathsf g_2$ from $\nu lt\,S_1'$, and $\nu^{1/2}\bigl(T^{3/2}+T^{1/2}(\lam|l|)^{-1}\bigr)\mathsf g_2$ from $h_1=\nu S_1'$, since $\n{\gamma_m'''}\la\lam^{-1}\mathsf g_2$. Together this is at most $C(|l|^{-1}+\mathsf L^{-1}+|l|\mathsf L^{-2})\mathsf g_2$.
\item $ilc\,\Phi_U$, and $2in\kp^{-2}\Phi_U$ as a toroidal source: $T\mathsf g_0$ and $|l|T\,p\,\mathsf g_0/|l|$.
\end{itemize}
So we need $T(\mathsf g_1+p\,\mathsf g_0)$, the same with $T^{1/2}$ if $T<1$, and $\mathsf g_2$ with the factors just listed. By \eqref{H:gam} and \eqref{H:a}, for a low mode $\be$,
\[
 T\mathsf g_1\la\lam^{-1}\mathsf L^{-2/3}\Bigl(|l_\al l_\be|+\frac{p_\al l_\be^2}{p_\be}+\frac{p_\be l_\al^2}{p_\al}\Bigr)p_\al^{-1}p_\be^{-3/2}c_\al c_\be\la\lam^{-1}\bigl(p_\al^{-2/3}p_\be^{-1/2}+p_\be^{-7/6}\bigr)c_\al c_\be .
\]
The sum over $p_\be\la p_\al$ is bounded: the first term gives $p_\al^{-2/3}p_\al^{1/2}$ by the Cauchy--Schwarz inequality. All other cases and the terms with $\mathsf g_2$ are covered by Lemma S. If the output is the lowest mode, one uses the first factor in \eqref{H:gam} with $n,l$ in place of $n_\be,l_\be$.
The bracket in \eqref{H:phi} bounds $\mathsf g_1+p\,\mathsf g_0$. So \eqref{H:phi} holds, and $\mathcal Z_\delta(U_a)\la\lam^{-1}$: $\n{U_a}_X\la p\,t\,\mathsf g_0+\mathsf g_1$, and $\sqrt\nu\n{\nabla U_a}_{L^2_tX}\la\lam^{3/2}|l|T^{5/2}p\,\mathsf g_0+\dots\la T(\mathsf g_1+p\,\mathsf g_0)$.

\emph{(v) The potential part of $P$.} It has the relative size $\nu t(|l|t+p)$ or less, so its products with the toroidal part cost $|l|^{-1}$ or $p^{-1}$ times the bounds above, without the factor $\lam^{-1}$ in the first case. In $P_r\pa_r\mathbf a$ the factor $\nu t\cdot|l|t$ has a bounded time integral. $\square$

\emph{Result of the check.} All terms of (i)--(iv) satisfy the hypothesis of Lemma S for $\delta=\frac13$ and for $\delta=\frac12$. The exponents are affine in $\delta$, so this holds for $\frac13\le\delta\le\frac12$. For $\delta=\frac14$ the toroidal source fails, with the excess $\frac13-\delta$ at $n_\al,n_\be,l_\be\simeq1$, $l_\al\to\infty$.

\psec{H}{6}{The closing system}

Work with finitely many smooth modes, $\n\hh_{H^2}\le1$, in the coordinates of \pP{Section 23} with the drift corrected as in \prt{W}, Section 5. We use the notation of \prt{L}, \prt{W} and \prt{C}, Section 5: $e$ is the size of the coordinates, $h=\nu\tau$, $M$ is the norm of the corrected mean, $E_0=|\eps|$, $\mu=E_0^2\lam^{-1}$, $M_+=M+\mu$, $L_\tau=\pa_\tau+\A_\tau$, and $\Y(f)$ is the norm of $f$ in $L^2_\tau Y$ with exponential weight. In the last term of $N$ take the region $r>r_0/8$. Put
\[
 V=\eps v+\eps^2U+D',\qquad D=V-\eps P-\eps^2U_a=\eps(v-P)+\eps^2(U-U_a)+D',\qquad N=N_\delta(D).
\]
\textbf{Proposition 6.} \emph{Let $e\le k_0$, and let $\delta_0$ be the $H^2$ size of an error in the data. With $C=C(r_0,L_z)$,}
\begin{align*}
 N&\le C\bigl[\delta_0+E_0\lam+\mu+E_0^3\lam^{-3}+E_0\lam^{-2}N+\lam^{-3}(\mu+N)^2+(\nu e+M_+)(E_0\lam^{-2}+\lam^{-3}(\mu+N))\bigr],\\
 M&\le C\bigl[\delta_0+\mu+E_0^3\lam^{-3}+E_0\lam^{-2}N+\lam^{-3}(\mu+N)^2+(e+\nu^{-1}M_+)M_+\bigr],\qquad e\le C(M/\nu+e^2).
\end{align*}
\textbf{Tools.} A force $f$ costs $\lam^{-3/2}\Y_\delta(f)$ in $N$ (\prt{L}, Proposition 2(ii)). For a coefficient $k(y)$ and a field $Z$ let $m_Z(r)=\n{\Lz^{-\delta}Z_h}_{H^{1,0}}+\n{r\pa_z\Lz^{-\delta}Z}_{L^2_{\theta,z}}$. Since $k$ does not depend on $z$, the proof of \pP{Lemma 23.4} gives
\begin{equation}\label{H:kZ}
 \n{kZ}_{Y_\delta}\la\min\bigl(C_*(k)\,\n{m_Z}_{L^2(dr)},\ |k|_B\,\n{m_Z}_{L^\infty_r}\bigr),\qquad C_*(k)=\sup_r\n k_{H^1_\theta},\quad|k|_B=\n k_{L^2(dr;H^1_\theta)} .
\end{equation}
On the right side different modes of $Z$ are orthogonal. By \prt{Q}, Section 5 and \pP{Lemma 23.3}, for $K$ any of the differences $G/a-I$, $H-I$, $J/a-1$,
\begin{equation}\label{H:co}
 C_*(K)\la eh^{3/4},\quad|K|_B\la eh,\quad|DK|_B+|D^2\eta|_B\la eh^{1/2},\quad|\gamma|_B\la\nu eh^{1/2},\quad|D\gamma|_B+C_*(\gamma)\la\nu e .
\end{equation}
For a toroidal field with the relation in (B) the weight in $Y_\delta$ is $|l|^{1-\delta}$, because $|\mathbf a_\theta|\la(|l|/p)|\mathbf a|$. So by \eqref{H:a} a mode of $P^\Omega$ satisfies, with $g=|l|t+p$,
\begin{equation}\label{H:Psz}
 \n{m_{D^jP_\al}}_{L^\infty_r}\la|l|^{1-\delta}g^jp^{-3/2}c_\al\mathsf e_\al\ (j=0,1),\qquad D^2P_\al=A_\al+B_\al,
\end{equation}
where $A_\al$ satisfies the first bound with $j=2$ and $B_\al$ contains $\mathbf a_\al''$, so that $\nu^{1/2}\n{m_{B_\al}}_{L^2_tL^2}\la|l|^{1-\delta}p^{-1}c_\al$ by \eqref{H:a2}. Each bound below is a sum of powers of $|n|,|l|$ times a power of $\lam$. The powers were listed by a program, and all of them are admissible. We indicate the largest terms.

\textbf{Fluctuations.} $D'$ has data of size $\delta_0$ and $L_\tau D'=\Pi_\tau f$, where $f$ is the sum of the following rows.

\emph{1. $-\eps L_\tau v=-\eps(\A_\tau-\A_0)v$.} By \pP{(20.8)} and the exponential weights, $\Y_\delta((\A_\tau-\A_0)w)\la e\,\n{\mathcal G_\delta(w)}_{L^2_\tau}$ for a no-slip field $w$. For $w=v-P$ this is $\la e\nu^{1/2}\lam$. The same bound holds for $w=P^\Phi$, since $\nu^{-1/2}\n{\mathcal G_\delta(P^\Phi)}_{L^2_\tau}\la\lam$: for instance $\sqrt\nu\n{\nabla P^\Phi}_{L^2_tX}$ contains $\lam^{3/2}\cdot\nu t|nl|p^{-2}\cdot(|l|t)^2\n{\mathbf a}p$, and the Hessian uses the second bound in \eqref{H:a2}. For $w=P^\Omega$ write, as in \prt{C},
\[
 (\A_\tau-\A_0)P^\Omega=\Pi_\tau(B_\tau-B_f)P^\Omega+(\Pi_\tau-\Pi_0)(\pa_\tau+B_f)P^\Omega .
\]
The first term is $\nu K:D^2P^\Omega$. On $A_\al$ use $|K|_B\la eh$. The largest part is
$\nu e\,\nu T|l|^{1-\delta}(|l|T)^2p^{-3/2}T^{1/2}$, which is at most $e\lam^{5/2}|l|^{2/3-\delta}p^{-3/2}$. On $B_\al$ use $C_*(K)\la eh^{3/4}$ and get $e\lam^3$. In the second term $(\pa_\tau+B_f)P^\Omega=O(\nu(|\pa_rP|+p|P|))$, since $(\pa_t+ilW-\nu S)\Omega_\al=0$ up to the cutoff. With $C_*(H-I)\la eh^{3/4}$ it costs $e\lam^3$. So row 1 has $\Y_\delta\la E_0e\lam^{5/2}$ and the response $E_0e\lam$.

\emph{2. $-\eps^2(L_\tau U-\Pi_\tau F)=-\eps^2[(\A_\tau-\A_0)U+(\Pi_0-\Pi_\tau)F]$, $F=-\pn(P\cdot\nabla P)$.} The last term has $\Y_\delta\la e\,\n{h^{3/4}F}_{L^2Y_\delta}\la e\lam$. For $U-U_a$ use (20.8) and Proposition 5. For $U_a$ we need $\n{\mathcal G_\delta(U_a)}_{L^2_t}\la\lam^{1/2}$. Its first term is $\nu^{1/2}\cdot\sqrt\nu\n{\nabla U_a}_{L^2_tX}$. The others are $\lam^{3/2}T^{1/2}p\,\mathsf g_0$ and $\lam^4|l|^{2/3}\n{\Phi_U'''}_{L^2_t}\la\lam^4|l|^{8/3}T^{7/2}\mathsf g_0\la\lam^{3/2}|l|\,T\mathsf g_0$. Since $T\ge1$ on the support and $|l|\le p\le\lam^{-1}$, the bound $T(\mathsf g_1+p\,\mathsf g_0)\la\lam^{-1}$ suffices. The response is $\la E_0^2e\lam^{-1}\la\mu$.

\emph{3. $\eps^2(\Q(P,P)-F)$.} This consists of $(J/a-1)P\cdot\nabla P$, which is bounded as $h^{3/4}F$, and of products $\beta P_iP_j$ with $|\beta|_B\la eh^{1/2}$. The latter cost $e(\nu T)^{1/2}T^{1/2}=e\lam^{1/2}$ times $p_\al|\mathbf a_\al|_\infty|\mathbf a_\be|_\infty\la p_\al^{-1/2}p_\be^{-3/2}$ for $p_\be\le p_\al$, and $\sum_\be p_\be^{-3}<\infty$. The response is $\la\mu$.

\emph{4. Feedback, $2\eps\Q(P,D)$.} The flat solution $V_0$ with force $f_{\rm fb}=-\pn(P\cdot\nabla D+D\cdot\nabla P)$ satisfies $N_{0,\delta}(V_0)\la\lam^{-2}N$ by (A). The mild terms in the proof of \prt{E}, Theorem 2 are bounded in $Y_\delta$ and may be treated in moving coordinates directly. For the term $f_0$ proceed as in \prt{L}, Proposition 6(i): with $\nabla q_0=(I-\Pi_0)f_0$,
\[
 L_\tau(V-V_0)=\Pi_\tau[(I-H)\nabla q_0]+(\A_0-\A_\tau)V_0 .
\]
The last term has the response $\la eN_{0,\delta}(V_0)$. The first has $\Y_\delta\la e\,\n{h^{3/4}f_0}_{L^2Y_\delta}\la e\lam^{1/2}N$. Here $f_0$ is estimated without the cancellation (11) of \prt{E}, and the factor $(\nu T)^{3/4}$ pays for it. The factor $J/a-1$ is treated in the same way, and $\beta P_iD_j$ with $C_*(\beta)\la e$ is smaller than the mild terms. The response is $\la E_0\lam^{-2}N$.

\emph{5. $2\eps^3\Q(P,U_a)$.} We need $\n\cdot_{L^2_\tau Y_\delta}\la\lam^{-3/2}$. Let $\al+\be=k'=(n',l')$, $p_\be\le p_\al$, $k'+\gamma=k=(n,l)$, and let $\mathsf L$ be the largest of $|l_\al|,|l_\be|,|l_\gamma|$. On the common life time $\n{t^j\mathsf e}_{L^2_t}\la(\lam^{-1}\mathsf L^{-2/3})^{j+1/2}$. This use of the maximum is needed: for a small $l'$ the sum of \eqref{H:phi} over $\be$ alone diverges. In the notation of Proposition 5, $\mathsf g_1\la p_\al\mathsf g_0$, $\mathsf g_2\la p_\al^2\mathsf g_0$ and $\mathsf g_0\la(|n_\al l_\be|+|l_\al n_\be|)^2p_\al^{-3}p_\be^{-5/2}c_\al c_\be$. So $|\phi|_\infty\la(\n\phi\n{\phi'})^{1/2}$ gives
\[
 \n{\phi\,\mathbf a_\gamma}\la\mathsf b:=\frac{\mathsf g_0}{|l'|}\,p_\gamma^{-3/2}\min\Bigl(1,\frac{p_\al}{p_\gamma}\Bigr)^{1/2}c_\gamma ,
\]
and $\phi'$ in place of $\phi$ costs $p_\al$, $\mathbf a_\gamma'$ in place of $\mathbf a_\gamma$ costs $p_\gamma$. With $\omega=p|l_\gamma|/p_\gamma+|l|$, the weight in $Y$ for a field in the direction of $\mathbf a_\gamma$, the terms are
\begin{center}\small
\begin{tabular}{@{}ll@{}}
 $U_{a,r}\pa_rP$ & $\omega\,(|l_\gamma|t+p_\gamma)\,\mathsf b$\\
 $U_{a,\tan}\cdot\nabla P$ & $\omega\,\dfrac{|n'n_\gamma|+|l'l_\gamma|}{p'^2}\,(|l'|t+p_\al)\,\mathsf b$\\[7pt]
 $P_{\tan}\cdot\nabla U_a$ & $p\,\dfrac{|n'l_\gamma|+|l'n_\gamma|}{p_\gamma}\Bigl(1+\dfrac{|l'|t+p_\al}{p'}\Bigr)\mathsf b$\\[7pt]
 $P_r\pa_rU_a$ & $p\,\nu t\,\dfrac{|n_\gamma l_\gamma|}{p_\gamma p'}\,|l'|t\,(|l'|t+p_\al)\,\mathsf b$
\end{tabular}
\end{center}
times $|l|^{-\delta}$. With $p'\le\lam^{-1}$ the hypothesis of Lemma S(ii) was checked in rational arithmetic for each of them, for $\delta=\frac13,\frac12$ and hence in between. For the axial mean, $l=0$ and $|l_\gamma|=|l'|$, the sum over $l'$ is a Cauchy--Schwarz sum and costs nothing. There the weights are $|n|$ for the horizontal and $1$ for the axial component, without a multiplier, and all terms pass. The coefficient errors have an additional factor $e$. The response is $\la E_0^3\lam^{-3}$.

\emph{6. Squares of $D_1=\eps^2U_a+D$, and $\mathcal LD_1$.} By Lemma 1 and $\mathcal Z_\delta(D_1)\la\mu+N$ the response is $\la\lam^{-3}(\mu+N)^2+(\nu e+M_+)\lam^{-3}(\mu+N)$. For the wall drift $\bt=\mu B$ in $\mathcal L$ see the end of Section 4.

\emph{7. $\mathcal L(\eps P)$.} We need $\Y_\delta\la(\nu e+M_+)E_0\lam^{-1/2}$. Use \eqref{H:kZ} with $|k|_B$ and \eqref{H:Psz}. In $\gamma\cdot DP$ and $\nu(DC)DP$ the largest part is $\nu e(\nu T)^{1/2}|l|^{1-\delta}|l|T\,p^{-3/2}T^{1/2}\le\nu e\lam^{-1/2}|l|^{2/3-\delta}p^{-3/2}$. The terms with $P$ itself have coefficients with $|k|_B\la\nu e+M$. They cost $\lam^{-1/2}|l|^{2/3-\delta}p^{-3/2}$, and with one $\pa_z$ more $\lam^{-1/2}|l|^{5/3-\delta}p^{-3/2}$, which needs $\delta\ge\frac16$. For $\gamma\cdot DP^\Phi$ use $C_*(\gamma)\la\nu e$ and $\n{\Omega_\al''}$ from [B, (3)]. The drift $\bt$ is tangential. The terms $\bt\cdot DP$, $(x\pa_r\bt)(P/x)$ and $(\Omega^2\bt)P$ are bounded with $\mathcal D'(B)$ and $\n{\mathbf a}$, with Hardy's inequality $\n{\mathbf a/x}\la\n{\mathbf a'}$, and with $\n{\Omega^2B}_2$ and $|\mathbf a|_\infty$. The phase plays no role in $|P/x|=|\mathbf a/x|$, so no factor $t$ appears.

This proves the inequality for $N$, since $N\la E_0\lam+\mu+N_\delta(D')$ by (B) and Proposition 5.

\textbf{Means.} The mean and the coordinates are measured in the norms of \prt{W}, Section 7. The terms that contain only the mean and the coordinates are the same as there, with the change described at the end of Section 4.

\emph{Packet square, horizontal.} The leading force $-\eps^2\Div S_0(\lam\tau)$ gives the field $\mu U(\nu\tau)$ of Lemma 4, and $\mu(U-B)$ costs $C\mu$. By Lemma 3 the error costs $\nu^{-1/2}E_0^2\lam^{1/2}=\mu$. The coefficient errors are $\eps^2(J/a-1)\Div S$, which costs $eE_0^2\lam^{-1/2}$, and $\eps^2(DC)S$ with $|DC|_B\la eh^{1/2}$, which costs $eE_0^2\lam^{-1}$. The pressure is treated as in \prt{W}, Section 7.

\emph{Packet square, axial.} The force is $-\eps^2\Div\av(P_hP_3)$. Its part $-r^{-1}\pa_\theta\av(P_\theta P_3)$ has no phase and vanishes at the wall. Let $|l_\al|=|l_\be|=l$ and $q=p_\be\le p_\al$. The small factor $l/p$ belongs to the component $P_\theta$, which may be the one of the lower mode, so it cannot be used for the higher one. We use only \eqref{H:a}, with the high mode in $L^2$ and the low one in $L^\infty$, and the other way round if $\pa_r$ falls on the low mode:
\[
 \n{r^{-1}\pa_\theta(\mathbf a_{\al}\mathbf a_{\be})}_{H^1}\la p_\al\bigl(p_\al\,p_\al^{-2}q^{-3/2}+p_\al^{-1}q^{-3/2}+p_\al^{-3/2}q^{-1}\bigr)c_\al c_\be\mathsf e_\al\mathsf e_\be\la q^{-3/2}c_\al c_\be\mathsf e_\al\mathsf e_\be .
\]
For fixed $l$ the sum over $n$ is a convolution of a sequence in $\ell^2$ and one in $\ell^1$, and $\sum_nq^{-3/2}c_{(n,l)}\la l^{-1}c_l$. The integral in time costs $\lam^{-1}l^{-2/3}$. So the norm in $L^1_\tau H^1_0$ is at most $C\lam^{-1}\sum_ll^{-5/3}c_l^2$, and the heat flow is bounded by $C\mu$, as in \prt{C}. The tangential part of $P^\Phi$ satisfies the same bounds. The part with $P_r$ has the factor $\nu t\,l$ relative to these bounds and needs $L^2_\tau L^2$ only. It costs $\nu^{-1/2}E_0^2\cdot\nu l(\lam^{-1}l^{-2/3})^{3/2}=E_0^2$.

\emph{Feedback.} (A), with the decomposition of \prt{L}, Section 9. The errors of the coefficients and of the pressure are bounded by $e\,\nu^{-1/2}\n{h^{3/4}A_s(f_0)}_{L^2_\tau}$, $eE_0\lam^{-2}N$ and the mild terms. The first is $\la eE_0\lam^{-1}N$ as in row 4.

\emph{Products of $D_1$ with itself.} Lemma 1 gives $\nu^{-1}\mathcal Z_\delta(D_1)^2$. In the term $(DC)\R$ pair $H^{-\delta}$ with $H^{\delta}$ in $z$, as in Lemma 1:
\[\n\R_{H^1_\theta}\la\n{\Lz^{-\delta}D_1}_{H^{1,0}}\,\n{\Lz^{\delta}D_1}_{H^{1,0}},\qquad\delta\le1-\delta .\]

\emph{Products of $P$ with $U_a$.} $\nu^{-1/2}E_0^3\lam^{-3/2}$ by row 5. The estimate for $e$ is \prt{L}, Lemma 9 as in \prt{W}, Section 8. $\square$

\textbf{Proof of Theorem 1.} For $E_0\le c\lam^2$ the bootstrap of \prt{L}, Section 12 gives $N\la E_0\lam$, $M\la\mu$, $e\la a$, with constants that depend only on $r_0$ and $L_z$. The start from $H^2$ data, the identification of $D'$ and the continuation are those of \prt{C}, Section 5. They are used mode by mode in $l$ and for fixed $\nu$. Every seed is a limit in $H^2$ of finite sums of smooth modes with the same bound, the constants do not depend on the number of modes, and for fixed $\nu$ the solution depends continuously on the data on finite time intervals. So the bounds pass to all seeds \eqref{H:seed} with $\n\hh_{H^2}\le1$. The observable $p$ consists of the remainder $\zeta$, which is bounded by $M$, and of a shift of $W$ by the coordinate displacement, which is bounded by $Ce\la a$. This is the bound of the theorem. $\square$

\suppart{D}{D}{Perturbations with a radial component: the closing system}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\neq}}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\A}{}\renewcommand{\A}{\mathcal A}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\al}{}\renewcommand{\al}{\alpha}
\providecommand{\be}{}\renewcommand{\be}{\beta}
\providecommand{\Lz}{}\renewcommand{\Lz}{\mathsf L_z}
\providecommand{\fl}{}\renewcommand{\fl}{\flat}
\providecommand{\up}{}\renewcommand{\up}{\mathsf u}
\psec{D}{1}{Result}

In \prt{H} the constants are uniform for seeds in the unit ball of $H^2$ that vanish for $r<r_0$ and have \emph{no radial component}. Here the radial component is allowed, and one angular derivative is added. Put
\[
 \n\hh_*=\n\hh_{H^2}+\n{\pa_\theta\hh}_{H^2}.
\]
The seeds are real and solenoidal, zero on the wall and for $r<r_0$, with zero axial mean.

\textbf{Theorem A} (conditional on the estimates of \CMWZ; the packet bounds (P1)--(P7) of Section 2 are proved in Parts K and K$'$). \emph{There are $c,C,\nu_0$ that depend only on $r_0$ and $L_z$, such that for all these seeds with $\n\hh_*\le1$, all $\nu\le\nu_0$ and $|\eps|\le c\nu^{2/3}$ the solution from $We_3+\eps\hh$ is global and strong, and $\sup_t\n{p(t)}_{L^2}\le C\eps^2\nu^{-4/3}$.}

So this part reduces the theorem to statements about single Fourier modes of a linear equation. It contains a linear lemma for high frequencies (Section 3), the second-order term (Section 4), the feedback of the radial part of the packet (Section 5), the closing system (Section 6) and the mean stress (Section 7). The sums over frequencies are checked by linear programs (Section 8).

\textbf{Why one more angular derivative.} The radial velocity lifts up the axial flow. This adds to the toroidal scalar the term $-2in\kp^{-2}\int\e^{ilsW}\Phi\,ds$. The integral gains $1/l$, so the tangential amplitude grows by the factor $1+|n/l|$. The multiplier $\Lz^{-\delta}$ of \prt{H} does not see this factor. But if the mode $(n,l)$ of the seed has the size $c/\max(1,|n|)$, the lifted amplitude has size at most $2c$, as for the seeds of \prt{H}. So the toroidal part of the packet falls back to \prt{H} and \prt{E}. The new terms are those with the potential part, where only $v_r=O(1/t)$ is known.

\psec{D}{2}{The packet}

Fix a mode $\al=(n,l)$. In sizes, $n$ means $\max(1,|n|)$ and $l$ means $|l|$. We write $p=(1+n^2+l^2)^{1/2}$, $P=p+lt$ and $d_\al=c_\al/n$, where $\sum c_\al^2\le C\n\hh_*^2$. The scalars $\Phi=-irv_r$ and $\Omega$ are those of \prt{C}, (1). The potential part has the tangential components $-(n,lr)\Phi'/\kp^2$. $\mathsf e$ is the envelope of \prt{H} with the life time $T_\al=\min(\lam^{-1}l^{-2/3},(\nu p^2)^{-1})$. Let
\[
 \up(t)=1+\min\Bigl(\frac nl,\frac{nt}p\Bigr),\qquad k(t)=\min\Bigl(\frac1l,\frac tp\Bigr),\qquad\text{so }\ \up\,d\le2c .
\]
We assume that the flat solution $v$ from $\hh$ has an approximation $P$, solenoidal and no-slip, $P(0)=\hh$, with the following properties. The toroidal part of a mode is $P^\Omega=\e^{-iltW}\mathbf a$, $n\mathbf a_\theta+lr\mathbf a_z=0$, $\mathbf a=0$ at $r=1$. Its potential is $\Phi+\Phi_c$, with $\Phi=0$ at $r=1$. All bounds are meant up to constants $C(r_0,L_z)$.
\begin{itemize}
\item[(P1)] \sloppy $p^2\n{\mathbf a}+p\n{\mathbf a'}+p^{3/2}|\mathbf a|_\infty\le\up d\,\mathsf e$; $|\mathbf a'(r)|\le p^{-1/2}(1+lt/p)^{1/2}(1+|\log\vs|)\,\up d\,\mathsf e$; $\n{\min(1,q\vs)\mathbf a''}\le(1+q/p+lt/p)\,\up d\,\mathsf e$ for $q\ge1$; $\nu^{1/2}\n{\mathbf a''}_{L^2_tL^2}\le p^{-1}\up d$. Moreover $|\mathbf a|=\kp|\hat\omega|$, and $(\pa_t+4\nu l^2r^2t^2)\hat\omega=-2in\kp^{-2}\e^{iltW}\Phi$ up to $\nu(lt\,\hat\omega',\,lt\,\hat\omega,\,\hat\omega'',\,p^2\hat\omega)$, $-2in\kp^{-2}\e^{iltW}\Phi_c$ and $2\nu nl\kp^{-4}\e^{iltW}T(\Phi+\Phi_c)$. In $-2in\kp^{-2}\e^{iltW}\Phi$ another function with the bounds (P2) may stand in place of $\Phi$.
\item[(P2)] $\n\Phi\le(pP)^{-1}d\,\mathsf e$, $\n{\Phi'}\le P^{-1}d\,\mathsf e$, $\n{\Phi''}\le d\,\mathsf e$, $\n{\Phi'''}\le Pd\,\mathsf e$, and $\n{lt\Phi}_{L^2_tL^2}\le(pl)^{-1/2}d$.
\item[(P3)] $K(t)=\int_0^t\e^{ilsW}\Phi\,ds$ satisfies $\n{K'}\le kd$, $\n{K''}\le Pkd$, $\n{K'''}\le P^2kd$.
\item[(P4)] The wall layer $\Phi_c$ has the width $w=\min((\nu p/l)^{1/2},(\nu/l)^{1/3},1/p)$ and decays like $\e^{-cp\vs}$. Put $\mathsf b=\min(l^{-1/2},T^{1/2}p^{-1/2})d$. On the time block $(T,2T)$, up to powers of $\log(1/\nu)$ and in $L^2_t$, $\n{\Phi_c'}$ and $\n{\vs\Phi_c''}$ are at most $w^{1/2}\mathsf b$, $\n{\vs^{1/2}\Phi_c'}$ and $|\Phi_c|_\infty$ at most $w\mathsf b$, and $\n{\Phi_c}\le wp^{-1/2}\mathsf b$. At each time $|\Phi_c'|_\infty\le P^{-1/2}d$ and $|\Phi_c|_\infty\le\min((\nu/l)^{1/3},1/p)\,P^{-1/2}d$. For $j=2,3$
\[
 \n{\Phi_c^{(j)}}_{L^2_tL^2}\le w^{\frac32-j}\,\frac pP\,\mathsf b+w_T^{\frac32-j}\min\Bigl(\frac{p^{1/2}}{lT^{1/2}},\frac{T^{1/2}}{p^{1/2}}\Bigr)d,\qquad w_T=\min\bigl((\nu T)^{1/2},(\nu/l)^{1/3},1/p\bigr).
\]
An additional factor $(P/p)^{1/8}$ on the right side is allowed for $j=2,3$.
\item[(P5)] $N_*(v-P)\le C\lam(\sum c_\al^2)^{1/2}$ with the norm $N_*$ of Section 5.
\item[(P6)] The inviscid amplitude $\mathbf a^\fl(t)$, with lift-up, satisfies the first bound in (P1) without envelope, $\n{\mathbf a-E_l\mathbf a^\fl}\le\min(1,\lam p)p^{-2}c\,\mathsf e'$ and $\n{\mathbf a^\fl(t)-\mathbf a^\infty}\le(pP)^{-1}c$.
\item[(P7)] \emph{The axis.} There is $r_1=r_1(r_0)\le r_0/8$ such that (P1)--(P4), (P6) hold for $r\ge r_1$, and $P=P^{\rm a}+P^X$ for $r<2r_1$. Put $d_p=C\e^{-c_1p}d$, $c_1=c_1(r_0)>0$. The part $P^{\rm a}$ satisfies the bounds of \prt{A}, Sections 3, 4 for smooth seeds with the constant $d_p$. The scalars $\Phi^X$, $T\Phi^X$, $\Omega^X$ of $P^X$ are at most $rA(t)$, also after three derivatives $r\pa_r$, with $\n{(1+lt)A}_{L^2_t}+\sup_t(1+lt)A\le d_p$. The frequencies of $\Phi^X$ stay away from $lW(r)$, $r<2r_1$, apart from a slowly varying envelope. So there is $M$ with the bounds of $\Phi^X$ and
\[
 (\pa_t+ilW)M=\Phi^X+\Phi^\sharp,\qquad|\Phi^\sharp|\le d_p\,\nu(1+t)\,r .
\]
The inviscid field with the amplitude $\mathbf a^\fl$ has the same structure.
\end{itemize}
\textbf{Are these bounds natural?} At $t=0$ (P2) is the $H^2$ norm. The radial component gives $\n{\Phi''}\la d$, and the tangential component $-(n,lr)\Phi'/\kp^2$ gives $\n{\Phi'''}\la pd$. So $T\Phi$ has one derivative in $L^2$, at the price $p$. This derivative yields the decay $1/P$ of $\Phi'$. The part of the potential that viscosity produces from $\Omega$ satisfies (P2) and (P3) with a power of $\lam$ to spare. The half of (P3) with $k=t/p$ follows from (P2) by integration, for instance
\[
 \n{K'}\le\int_0^t(\n{\Phi'}+2ls\n{\Phi})ds\la\frac tp\,d .
\]
The half with $k=1/l$ says that the scattered amplitude is bounded in $H^1$.

\textbf{Where these bounds are proved.} For fixed modes and smooth seeds the corresponding statements are in \prt{A}, with $P^X$ of the size $r(1+t)^{-2}$. The uniform bounds are proved in \prt{K} for $p\ge C_1(r_0)\log(1/\nu)$ and in \prt{Kp} for all modes. There $P$ is not the exact solution. It is a field on the half-line, cut off near the axis, or the inviscid solution with a viscous envelope, or the sum of both, and (P5) is a bound of the residual.

(P7) is \prt{Kp}, Lemma 7. There $M$ is a convolution in $t$ of $\Phi^X$ with a rapidly decreasing kernel, apart from the envelope, and $\Phi^\sharp$ contains only the derivatives of the envelope and of $\nu t^3$.

\textbf{Three remarks.} (1) The bounds with $j=2,3$ in (P4) are used only for the coordinate errors in the rows 1 and 7 of Section 6. The count of Section 8 contains the factor $(P/p)^{1/8}$. (2) The logarithms in (P4) are harmless because all terms with the layer have a power of $\lam$ to spare, after the following step. (3) The last two terms in the equation of $\hat\omega$ in (P1) are harmless. Put $h=\min((\nu/l)^{1/3},1/p)$. Then $w\log^2(2+1/hp)\le Ch$ and $h(p+lt)\le2$ for $t\le T_\al$. So $\Phi_c$ and $\Phi_c'$ satisfy the $L^2_t$ bounds of $\Phi$ and $\Phi'$ that are used for the lift-up term in $\pa_t\mathbf a$. And $\nu^{1/2}p^{-1}\n{T\Phi_c}_{L^2_tL^2}\le(\nu/wl)^{1/2}p^{-1}d\le p^{-1}d$ for $p\le\lam^{-3/2}$, so the viscous term is bounded like $\nu\mathbf a''$.

\textbf{Localizing the flux} (cf. \prt{A}, Section 4). Away from the wall the layer is $q_0(t)H$ with $TH=0$, $H(1)=1$, and it is not small there for bounded $p$. For $p\le\lam^{-1/6}$ put $d_1=\lam^{1/6}$ and move $\Phi_{\rm f}=q_0H\,(1-g(\vs/d_1))$ from $P$ to $v-P$, where $g=1$ near $0$ has compact support. This is not done in \prt{K} and \prt{Kp}. $\Phi_{\rm f}$ vanishes near the wall, and $\Omega_P$ does not change. The kernel of the flux in \prt{K}, Lemma 5 is at most $C(\nu/t)^{1/2}$, and the slope is at most $p^{1/2}P^{-1}d$. So $|q_0|\le C(\nu/l)^{1/2}d$ at each time, and $\n{q_0}_{L^2_t}\le C\nu^{1/2}p^{1/2}l^{-1}\log^{3/2}(1/\nu)\,d$. In $N_\delta$ the largest terms of $\Phi_{\rm f}$ are $\sup_t|q_0|\,d_1^{-3/2}\le C\lam^{5/4}d$ and $(lp)^{1/2}(p^{1/2}+d_1^{-1/2})\n{q_0}_{L^2_t}\le C\lam^{5/4}\log^{3/2}(1/\nu)\,d$. So (P5) remains true, and (P4) holds for the rest of the layer. The rest is supported in $\vs\le C\lam^{1/6}$, up to terms smaller than any power of $\nu$. For $p>\lam^{-1/6}$ the factor $\e^{-cp\vs}$ has the same effect.

\psec{D}{3}{Sources in $L^1_tL^2\cap L^2_tL^2$ at high frequency}

In \prt{F}, Lemma 3 the condition $p\le\lam^{-1}$ is assumed. We need more.

\textbf{Lemma 1.} \emph{{\rm\prt{F}, Lemma 3} holds for $p\le\lam^{-3/2}$, with a constant independent of the mode. So the clamped solution with a source $\mathsf q$ in the vorticity equation satisfies $\n{\mathsf M(w,\Phi)}_{L^2_t}\le C(\mathsf a+\mathsf b)$, $\mathsf a=\int\n{\mathsf q}dt$, $\mathsf b=\n{\mathsf q}_{L^2_tL^2}$.}

\emph{Proof.} Let $L=|l|$, let $w_D$ be the Dirichlet solution and $c(t)$ its slope. By \pP{Lemma 17.3} $B\simeq b_0+b_1|\omega|^{1/4}+b_3|\omega|^{3/4}$ with $b_0\ge L^{1/2}$ and $b_3=\nu^{1/12}L^{2/3}$, for every $p$. As in \prt{F}, $\n{\mathsf M(w_D,T_D^{-1}w_D)}_{L^2_t}+\n{(b_0+b_1|\omega|^{1/4})\hat c}\la\mathsf a$, and here no condition on $p$ is used. The part with $b_3$ remains.

\emph{Damping near the wall.} Let $\chi$ be a cutoff to $r>\frac34$. Then
\begin{equation}\label{D:damp}
 \nu^{1/6}L^{1/3}\n{\chi w_D}_{L^2_tL^2}\la\mathsf a .
\end{equation}
By the extension to the whole time line in \pP{Lemma 17.2} it suffices to show $\nu^{2/3}L^{1/3}\n{\chi u}\la G$ for the solution of $(-\nu T+Q)u=g_1'+g_2$, $u(1)=0$, in the notation of \pP{Lemma 14.1}. That lemma says $\nu E+(\nu/\eta)U\la G$ with $L\eta^3(R+\eta)=\nu$. If $R\ge\frac12$, then $\eta\la(\nu/L)^{1/3}$, and \eqref{D:damp} follows. If $R<\frac12$, then $|\omega+lW|\ge c_2L$ with a fixed sign on the support of $\chi$. The imaginary part of the equation tested with $\chi^2u$ gives $L\n{\chi u}^2\la(G+\nu E)(E+U)\la G^2/\nu$, because $\eta\la1$. And $(\nu L)^{1/2}\ge\nu^{2/3}L^{1/3}$ since $\nu\le L$.

\emph{The second derivative.} Test the equation with $-\nu\chi^2T\bar w_D$. The transport term is at most $\nu L\n{\chi w_D}\n{w_D'}$, with a slightly larger cutoff. With \eqref{D:damp} and $\sqrt\nu\n{D_kw_D}_{L^2_tL^2}\la\mathsf a$,
\[
 \nu^2\n{\chi Tw_D}_{L^2_tL^2}^2\la\mathsf b^2+(\lam L^{2/3}+\nu p^2)\mathsf a^2\la(\mathsf a+\mathsf b)^2,
\]
because $L\le p\le\lam^{-3/2}$. So $\nu\n{w_D'(1)}_{L^2_t}\la\nu^{1/4}(\mathsf a+\mathsf b)$. With the other two terms of $c'$ as in \prt{F},
\[
 \n{\omega\hat c}\la p^{-1/2}\mathsf b+L^{1/2}p^{-1}\mathsf a+\nu^{1/4}(\mathsf a+\mathsf b).
\]
Interpolate between $\hat c$ and $\omega\hat c$, with $\n{\hat c}\la L^{-1/2}\mathsf a$ and $L\le p$:
\[
 b_3\n{|\omega|^{3/4}\hat c}\la\nu^{1/12}L^{2/3}(L^{-1/2}\mathsf a)^{1/4}\n{\omega\hat c}^{3/4}\la\bigl[(\lam L^{2/3})^{1/4}+(\nu^{1/2}L)^{13/24}\bigr](\mathsf a+\mathsf b)\la\mathsf a+\mathsf b .
\]
The correction of the slope is bounded by $\n{B\hat c}$ for every $p$ \pP{Lemmas 14.4, 17.4}. For $n=0$ the same $b_3$ appears in \pP{Lemma 18.2}, and the proof is the same. $\square$

Steps 3--6 of \prt{L}, Section 6 use $p\le\lam^{-1}$ only to estimate the sources. So for zero data the following costs bound $N_0$, for sources $\mathsf q$ and $\chi$ in the two equations (1) of \prt{C} and for a force $f$:
\begin{equation}\label{D:cost}
\begin{aligned}
 &\textstyle\int\n{\mathsf q}dt+\n{\mathsf q}_{L^2_tL^2}\quad(p\le\lam^{-3/2}),\qquad l\int p^2\n\chi dt+\nu^{-1/6}l^{5/3}p\n\chi_{L^2_tL^2}\quad(l\le\lam^{-3/2}),\\
 &\nu^{-1/2}\n{(h_1,h_2/p)}_{L^2_tL^2}\ \text{ for }\mathsf q=h_1'+h_2,\qquad\nu^{-1/2}\n f_{L^2_tY}\ \text{ for every $p$.}
\end{aligned}
\end{equation}

\psec{D}{4}{The second-order term}

Let $U$ be the flat solution with zero data and the force $-\pn(P\cdot\nabla P)$, and $\delta=\frac25$.

\textbf{Proposition 2.} \emph{Assume {\rm(P1)--(P4)}. There is a field $U_a$, constructed as in {\rm\prt{H}, Proposition 5} from the toroidal parts, such that $N_*(U-U_a)+\Z_\delta(U_a)\le C\lam^{-1}\n\hh_*^2$. It satisfies {\rm(9)} of {\rm\prt{H}} with the numbers $\up_\al d_\al\le2c_\al$.}

\emph{Proof.} Let $\al+\be=(n,l)$, and let $T$ be a dyadic time at most the shorter life time. Norms are taken on $(T,2T)$.

\emph{(a) Two toroidal parts.} (P1) differs from the assumptions of \prt{H} in the term $lt/p$ and in the logarithm. Both enter only the norm $\mathsf g_2$ of the second derivative of $\gamma$, for instance
\[
 \n{\mathbf a_\al''\mathbf a_\be}\la p_\be^{-3/2}\Bigl(1+\frac{p_\be}{p_\al}+\frac{l_\al T}{p_\al}\Bigr)\up_\al d_\al\,\up_\be d_\be .
\]
In the costs $\mathsf g_2$ enters through $lT^2\lam^2\,\mathsf g_2$ and $l^{-1}\int_{p/l}^T\mathsf g_2\,dt/t$. In the integral the part of $\mathsf g_2$ that grows with $t$ gives no logarithm. For the other part the integral is at most $(T/p)\,\mathsf g_2$. The corrector $w$ contains $\gamma$ under a time integral, so $\pa_t\gamma$ does not occur.

\emph{(b) Toroidal part $\al$, potential $\be$.} The dangerous terms are those in which $\pa_r$ falls on the phase of $P_\al^\Omega$. Put $J_\be=\pa_r+il_\be tW'$. Since $il_\be tW'\Phi_\be=J_\be\Phi_\be-\Phi_\be'$ and $v_r=i\Phi_\be/r$,
\begin{equation}\label{D:J}
 -v_r\pa_rP_\al^\Omega=\frac{il_\al}{l_\be r}\bigl(J_\be\Phi_\be-\Phi_\be'\bigr)P_\al^\Omega-\frac ir\,\Phi_\be\,\e^{-il_\al tW}\mathbf a_\al',\qquad J_\be\Phi_\be=\e^{-il_\be tW}\pa_tK_\be' .
\end{equation}
The term with $\Phi_\be'$ has the size $d_\be/P_\be$. Its radial derivative costs $\n{\Phi''_\be}$ and $l_\al t\n{\Phi_\be'}\le(l_\al/l_\be)d_\be$. So its source is bounded in time. The term with $\mathbf a'_\al$ uses $\n{lt\Phi}_{L^2_tL^2}$ from (P2). For the term with $J_\be\Phi_\be$ take the corrector
\[
 Z=\frac{il_\al}{l_\be r}\,\e^{-iltW}K_\be'\,\mathbf a_\al,\qquad(\pa_t+ilW)Z=\frac{il_\al}{l_\be r}(J_\be\Phi_\be)P_\al^\Omega+\frac{il_\al}{l_\be r}\,\e^{-iltW}K_\be'\,\pa_t\mathbf a_\al .
\]
It vanishes at the wall with $\mathbf a_\al$. If $T_\be<T_\al$, $K_\be'$ does not decay after the time $T_\be$, although the source does. So for $t\ge T_\be$ we replace $K_\be(t)$ by $K_\be(t)-\vartheta(t/T_\be)K_\be(\infty)$, where $\vartheta=0$ on $(0,1)$ and $\vartheta=1$ on $(2,\infty)$. This function has the envelope of $\be$, and the bounds (P3) remain true. The price is one more source, at most $Z/T_\be$ on the block $T_\be$. It costs $(1+T_\be^{-1/2})$ times the norm of the approximate vorticity. Now \prt{F}, Section 5 is repeated with this $Z$, that is with the approximate vorticity $-(g_1[Z]'+g_2[Z])$, its slope, the impulsive source $ilW'g_1[Z]$ and the rough sources. By (P3) each derivative of $Z$ costs $P_\al+P_\be$. In $\pa_t\mathbf a_\al$ there are viscous terms, as in \prt{F}, and the lift-up term $-2in_\al\kp_\al^{-1}\e^{il_\al tW}\Phi_\al$, which gives a source with two potentials. In $g_1[Z]$ the relation between $\mathbf a_\theta$ and $\mathbf a_z$ leaves the frequencies of $\be$ or those of the output, whichever are smaller, as in \prt{E}, (11). In $P^\Omega_\al\cdot\nabla P^\Phi_\be$ there is no $r$-derivative. The radial component has the size $p_\be^2\n{\Phi_\be}$, the tangential ones $\n{\Phi_\be'}$, before the amplitude of $\al$ and the tangential frequencies.

\emph{(c) Two potentials.} The products are $\Phi_\al\Phi_\be''$, $\Phi_\al'\Phi_\be'$ and similar ones with $p\Phi$. Both factors decay at the same time. In the source one more $r$-derivative falls on them and costs $P$.

\emph{(d) The layer.} All its products are taken as forces in $L^2_tY$. In $\Phi_c\pa_rP^\Omega$ use $\n{\mathbf a/\vs}\la\n{\mathbf a'}$ and $\vs\,\e^{-cp\vs}\la\min(\lam^{1/6},1/p)$ on the support of the layer. Without localizing the flux this term would reach the target for $p\simeq1$, $T\simeq\lam^{-1}$, and the logarithms would be lost. In the square of the layer use $|\Phi_c'|_\infty\le P^{-1/2}d$. All these terms have a power of $\lam$ to spare, which absorbs the logarithms.

\emph{(e) Large outputs.} For $p>\lam^{-3/2}$, or $l>\lam^{-3/2}$ for the toroidal source, all products are forces in $L^2_tY$.

\emph{(f) The radial derivative.} For $N_*$ we also need, for $p\le\lam^{-1}$ and every toroidal source $\chi$ above,
\begin{equation}\label{D:drchi}
 \nu^{-1/2}\,lp\int_T^{2T}\n{\chi}dt\la\lam^{-1}\bigl(\lam^{-1/2}+T^{3/2}+T\lam^{-1/2}\bigr).
\end{equation}
This and the sums over modes and dyadic times are checked in Section 8.

\emph{(g) The axis.} Let $r<2r_1$. The constants $\e^{-c_1p}$ make all sums over modes converge, so only the powers of $\lam$ and $r$ matter. Products of parts $P^{\rm a}$ are treated in \prt{A}, Lemma 4. In a product with $P^X$ a tangential component or $\Omega^X$ has the factor $A$, and one $r$-derivative costs $lt$. Since $(1+lt)A$ is bounded, the source is bounded in time. The product $f=-v_r\pa_rP^\Omega_\al$ with $v_r=\frac ir\Phi^X_\be$ is larger, its source contains $(lt)^2A$. Here \prt{A} uses $\Phi=O(t^{-2})$, which (P7) does not give. Put
\[
 Z^X=-\frac ir\,M_\be\,\pa_rP^\Omega_\al,\qquad(\pa_t+ilW)Z^X=f-\frac ir\,\Phi^\sharp_\be\,\pa_rP_\al^\Omega+2l_\al M_\be P_\al^\Omega-\frac ir\,M_\be\,\pa_r\bigl(\e^{-il_\al tW}\pa_t\mathbf a_\al\bigr),
\]
because $(\pa_t+il_\al W)\pa_rP_\al^\Omega=-il_\al W'P_\al^\Omega+\pa_r(\e^{-il_\al tW}\pa_t\mathbf a_\al)$. The source of the term with $\Phi^\sharp$ is at most $\nu(1+t)^3$. It is bounded and costs $\nu\int_0^{1/\lam}(1+t)^3dt\la\lam^{-1}$, which is exactly the target. In the next term the factor $t$ is absent, and its source is at most $ltA$. The last one contains $\Phi_\al$ or $\nu(lt)^2$ and is smaller. $Z^X$ itself is at most $ltA$, its vorticity is at most $(lt)^2A\le C\lam^{-1}$, and $\nu T$ applied to it costs $\nu\int_0^{1/\lam}t^4A\,dt\la\nu\lam^{-7/2}=\lam^{-1/2}$. So $Z^X$ is used like $Z$ in (b). On a ring $r\simeq R$ the times extend to $\lam^{-1}R^{-2/3}$, and the sums over $R$ converge as in \prt{A}, Lemma 4, since $\Phi^X$, $M$ and $\Omega^X$ have the factor $r$. $\square$

\psec{D}{5}{Feedback}

For the radial part of the packet the norm $N_\delta$ of a remainder $D$ is not enough, because $P_r\pa_rD$ is large at early times (\prt{A}, Proposition 6). Let $\Omega_D$ be the toroidal scalar of $D$. Let $N_*(D)$ be the sum of $N_\delta(D)$ and of the smallest number $N$ for which the bounds (14)--(17) of \prt{A} hold on all time blocks with the weight $l'^{-\delta}$ on each mode. We state (15) in a sharper form, and away from the axis also (16): for $p'\le\lam^{-1}$ and $r>r_1$ we require $\pa_r\Omega_D=g_1+g_2$, where for $T\ge1$, and on $(0,2)$ for $T=1$,
\begin{equation}\label{D:drD}
 \n{l'p'g_1}_{L^2((T,2T);L^2)}\le\bigl(\lam^{-1/2}+T^{3/2}+T\lam^{-1/2}\bigr)l'^{\delta}N,\qquad\sup_{(T,2T)}\n{l'p'g_2}\le\log^{3/2}(1/\nu)\,T\,l'^{\delta}N .
\end{equation}
For $r<r_1$ the same is required of the part $\Omega^\flat$ in (15), with the weight there in place of $l'p'$. The part $g_2$ is there because of the source $\Phi_c$ in the toroidal equation of $v-P$. For it the proof of \prt{A}, Lemma 5 bounds the supremum in time, and this is how the logarithm is absorbed below. That proof consists of energy identities for single modes of $D$, and its constants do not depend on the mode. A force in $L^2_tY$ contributes $T^{1/2}$ times its cost. So \eqref{D:drD} has to be checked only for toroidal sources. This is (P5) for $v-P$, \eqref{D:drchi} for $U-U_a$, and part (c) below for the feedback.

\textbf{Proposition 3.} \emph{Assume {\rm(P1)--(P4), (P7)}. The flat response to $\pn(D\cdot\nabla P+P\cdot\nabla D)$ has $N_*\le C\lam^{-2}\n\hh_*N_*(D)$. The mean with the force $\av(D\cdot\nabla P+P\cdot\nabla D)$ satisfies the bound of {\rm\prt{F}, Theorem 2} with $C\lam^{-2}\n\hh_*N_*(D)$.}

\emph{Proof.} \emph{(a) The toroidal part.} Since $\up d\le2c$, the bounds used in \prt{E}, Theorems 2, 3 hold for $P^\Omega$ with the numbers $2c_\al$, with two exceptions. First, $\mathbf a''$ has the additional term $lt/p$. In \prt{E} it enters through $\n{\xi\mathbf a''}$, which is now at most $|\xi|_\infty(1+l_\al t/p_\al)+|\xi'|_\infty/p_\al$. The new part is contained in the term $(l_\al t+p_\al)|\xi|_\infty\n{\mathbf a'}$ of $z_2$ there. Second, $\pa_t\mathbf a$ contains the lift-up term. It adds to the remainder $R$ of \prt{E} the field $2il_\al t\,\xi$ times the amplitude $-2in_\al\kp_\al^{-1}\Phi_\al$. Its norm is at most $l_\al t\,(n_\al/p_\al)\min(\n\xi|\Phi_\al|_\infty,|\xi|_\infty\n{\Phi_\al})$.

\emph{(b) The potential part and the layer.} All terms are forces in $L^2_tY$. The following norms are used.
\begin{center}\small
\begin{tabular}{@{}lp{0.66\textwidth}@{}}
 term & norms on $(T,2T)$\\\hline\rule{0pt}{12pt}%
 $P_r\pa_rD$, part of $D$ from $\Phi_D$ & $|\Phi/\min(1,p'\vs)|_\infty$ and $\sup_t\n{\min(1,p'\vs)W_D}$, or $|\Phi|_\infty$ and $\n{W_D}_{L^2_tL^2}\la(\nu l')^{-1/4}$\\
 $P_r\pa_rD$, toroidal part & $|\Phi|_\infty$ with $g_1$; $\n\Phi_{L^2_tL^\infty}$ with $g_2$; for $p'>\lam^{-1}$, $\sqrt\nu\n{\nabla D}_{L^2_tX}$\\
 $P_{\tan}\cdot\nabla D$, $D_{\tan}\cdot\nabla P$ & $\n{\Phi'}$, $|\Phi'|_\infty$ with $\n D$ and $\n D_{L^2_tL^\infty}$\\
 $D_r\pa_rP$ & $|\Phi_D|_\infty$, $\n{\Phi_D}_{L^2_tL^\infty}$ with $\n{\Phi''}$; for the layer $|\Phi_D/\vs|_\infty$ and $\n{\vs\Phi_c''}$\\
 layer in $D_{\tan}\cdot\nabla P$ & $\n D_{L^4_tL^\infty}\la\nu^{-1/4}$ and $\n{\Phi_c'}_{L^4_tL^2}$, by interpolation
\end{tabular}
\end{center}
In $P_r\pa_rD$ the same norms are used for the layer, with the pointwise bound of $|\Phi_c|_\infty$ in (P4).

\emph{The axis.} For $r<r_1$ and $P^{\rm a}$ the proof of \prt{A}, Proposition 6 applies to each mode of $P$, and the constants $\e^{-c_1p}$ make the sum over the modes converge. For $P^X$ it uses (v1)--(v3) of \prt{F}, and these hold, since a derivative of $P^X$ costs $r^{-1}$ and $(\pa_t+W\pa_z)P^X=O(A)$. The term $P^X_r\pa_rD$ needs a remark, because $|P_r^X|\le A$, and $r|P^X_r|\la t^{-3/2}$ is not known. Since $A$ is an average in time, we may assume that
\[
 \sup_{(T,2T)}A\le T^{-1}a_T,\qquad\sum_Ta_T^2\le Cd_p^2\qquad(T=2^i).
\]
On $(T,2T)$ the term costs at most $a_T$ times $T^{-1}(T^{1/2}+\lam^{1/2}T^{3/2}+\lam T^{5/2}+\lam^{-1/2})$ for $\mathsf d_1$ and $\Omega^\sharp$, $T^{-1}(T^{3/2}+T\lam^{-1/2})$ for $g_1$ and $\log^{3/2}(1/\nu)$ for $g_2$. Each is at most $C\lam^{-1/2}$. The costs on different blocks are added in squares, so no logarithm is lost. In the axial row of the mean the same holds, since $r^{1/2}|P^X_r|\le A$, and for $\Omega^\sharp$ only $|P_r|\la1/t$ is used in \prt{A}. For $t\ge\lam^{-1}$ we have $A\la\lam$, and $\lam\n{\nabla D}_{L^2_tX}\la\lam^{-1/2}N$.

\emph{(c) The bound \eqref{D:drD} for the response.} For $p,p'\le\lam^{-1}$ the term $f_0=2it\,\Phi_D\pa_zP^\Omega$ is the only one that is not bounded in $L^2_tY$. As a toroidal source it contributes $\nu^{-1/2}(l/p)T^{1/2}\n{\kp^2\chi}_{L^2_tL^2}$. This has the factor $\lam^{1/2}$ to spare. The other bounds of \prt{A}, Lemma 5 concern $W_D$, which is part of $N_\delta$, and the axis, where (P7) applies. $\square$

The condition (14) of \prt{A} on $r<\lam$ is checked for the nonlinear terms as in \prt{A}, Section 7. With the multiplier $\Lz^{-\delta}$ the products in $z$ there are $H^{-\delta}\cdot H^{1-\delta}$, as in \prt{H}, Lemma 1.

\psec{D}{6}{The closing system}

Let $V=\eps P+\eps^2U_a+D$ and $N=N_*(D)$, and keep the other notation of \prt{H}, Section 6.

\textbf{Proposition 4.} \emph{Under {\rm(P1)--(P7)} the inequalities of {\rm\prt{H}, Proposition 6} hold with $C=C(r_0,L_z)$.}

\emph{Proof.} We go through the rows of \prt{H}. The toroidal part of the packet is as there. In rows 1, 3, 5, 6 and 7 the new terms are forces in $L^2_tY$, so their response is bounded in $N_*$.
\begin{itemize}
\item \emph{Row 1, $(\A_\tau-\A_0)v$.} The part with $v-P$ is bounded by \pP{(20.8)}. For the packet there are $\nu K:D^2P$ with $C_*(K)\la eh^{3/4}$, and $(\Pi_\tau-\Pi_0)(\pa_\tau+B_f)P$. In the second term the potential part gives a pressure gradient of the size $l\n\Phi$ (the shear pressure), and we use $|K|_B\la eh$ and the sup norm in $r$. Both are at most $e\lam^{5/2}$ in $L^2_\tau Y_\delta$.
\item \emph{Rows 2, 3.} $F$ now contains the products of Section 4. With the factor $eh^{3/4}$, or $eh^{1/2}$ for products without derivatives, they cost $e\lam^{-1}$ in $N$.
\item \emph{Row 4.} Proposition 3, and \prt{L}, Proposition 6(i) for the moving coordinates as in \prt{H}.
\item \emph{Row 5, $\eps^3\Q(P,U_a)$.} New are $P_r\pa_rU_a$, $P^\Phi_{\tan}\cdot\nabla U_a$ and $U_a\cdot\nabla P^\Phi$, and the same with the layer. In the first, $\pa_rU_a$ contains $\phi_U$ with the factor $(l't+p_\al)^2$. The product of $P$ with $U-U_a$ belongs to row 4.
\item \emph{Row 6.} This is \prt{H}, Lemma 1, which uses $N_\delta$ only.
\item \emph{Row 7, $\mathcal L(\eps P)$.} New are $\gamma\cdot DP^\Phi$ with $|\gamma|_B\la\nu eh^{1/2}$ or $C_*(\gamma)\la\nu e$, the means acting on $P^\Phi$, the drift of the wall layer with $\mathcal D'(B)$, and the same with $\Phi_c$. They are at most $(\nu e+M_+)\lam^{-1/2}$ in $L^2_\tau Y_\delta$.
\end{itemize}
The system for the means is that of \prt{H}, with Section 7 in place of \prt{H}, Section 3. As in \prt{A}, Section 7 the argument starts at a small time, which may depend on $\nu$ and on the smooth approximation of the seed. $\square$

\psec{D}{7}{The mean stress}

For $l>0$ let $b_l^\fl(t)=\sum_n\e^{in\theta}\mathbf a^\fl_{(n,l),\theta}(t)$ and
\[
 S^\fl(t)=\tfrac12\sum_{l>0}\e^{-\frac83l^2r^2\nu t^3}|b^\fl_l(t)|^2e_\theta\otimes e_\theta,\qquad F^\fl(t)=-\Pi\Div S^\fl(t).
\]
In \prt{H}, Lemma 2 two $r$-derivatives of $b_l$ were used. Here they are not bounded uniformly in time. They are not needed: only $S_{\theta\theta}$ is present, so $\Div S^\fl$ contains no $r$-derivative.

\textbf{Lemma 5.} \emph{$\n{F^\fl(t)}_{H^1}+\n{\Omega F^\fl(t)}_{H^1}+\n{r^{-1/2}\nabla(1,\Omega)F^\fl(t)}_{L^2(r<r_0/2)}\le C\e^{-c(\lam t)^3}\n\hh_*^2$. So the tangential trace of $F^\fl(t)$ is bounded in $H^{3/2}(\mathbb S^1)$ by the same quantity.}

\emph{Proof.} $\Pi$ is bounded on $H^1(D)$ and commutes with $\Omega$. So we need $\pa_\theta^2\pa_rS_{\theta\theta}$ and $\pa_\theta^3S_{\theta\theta}$ in $L^2$, and terms of lower order. Consider two modes with the same $l$ and $p_\be\le p_\al$. Since $|\mathbf a_\theta|\la(l/p)|\mathbf a|$, (P6) gives for the first
\[
 n_\al^2\,\frac{l^2}{p_\al p_\be}\bigl(p_\al^{-1}p_\be^{-3/2}+p_\al^{-3/2}p_\be^{-1}\bigr)c_\al c_\be\la l^2p_\be^{-5/2}c_\al c_\be ,
\]
and the second has the same bound. The sum over $n_\be$ costs $(\sum_np_\be^{-5})^{1/2}\la l^{-2}$, and $\sum_lc_l^2$ remains. Derivatives of the exponential are absorbed by half of it. For $r<r_1$ use (P7) and the computation after \prt{A}, (19), where $S_{\theta\theta}$ needs one $r$-derivative. The part $\e^{iltW}\Omega^X$ of the amplitude is at most $rA$, and its derivative is at most $CltA$ and bounded. The trace of $\Omega F^\fl$ lies in $H^{1/2}(\mathbb S^1)$. $\square$

\textbf{The leading force.} In \prt{H}, Lemma 4 the norm $K(F)$ contains $\n F_{C^2(r<r_0/2)}$. It is used only for the weight $r^{-1/2}$ at the axis in \pP{Lemma 23.8}. So that lemma holds with the norm of Lemma 5 in place of $K(F)$. In \prt{W}, Section 4 the response to a force $g(s)$ is the superposition of the fields $U_{g(s')}(s-s')$, and only $K(g(s'))\la\lam^{-2}\e^{-c(s'/\lam^2)^3}$ is used. So it may be applied to $g(s)=\lam^{-2}F^\fl(s/\nu)$, although this force is not of the form $\lam^{-2}f(s/\lam^2)$ with a fixed $f$.

\textbf{The error.} Let $S=\av(P_h\otimes P_h)$. The toroidal part of $S-S^\fl$ is estimated by (P6) as in \prt{H}, Lemma 3 and costs $\mu$. The other parts contain a potential or the layer. The phases cancel in the mean. The products $(J_\be\Phi_\be)\mathbf a_\al$ need the corrector $\av Z$, with the same change after the time $T_\be$, and the slope layer of \prt{F}, Section 6. The others are forces in $L^1_t$ or $L^2_t$. The axial force is treated in the same way, and its toroidal part as in \prt{H}. The powers are in the list of Section 8.

At the axis the products $v_r\bar P_\al$ with $v_r=\frac ir\Phi^X_\be$, $l_\al=l_\be=l$, need a corrector, too, because two $r$-derivatives fall on them and $(lt)^2A$ is not small enough. Here
\[
 \Phi^X_\be\,\bar P^\Omega_\al=\pa_t\bigl(M_\be\bar P_\al^\Omega\bigr)-M_\be\,\e^{iltW}\pa_t\bar{\mathbf a}_\al-\Phi^\sharp_\be\,\bar P^\Omega_\al .
\]
The field that belongs to $M_\be\bar P^\Omega_\al$ is at most $(lt)^2A\le C\lam^{-1}$ in $H^1$ and costs $\sqrt\nu\,\n{(lt)^3A}_{L^2_t}\la\lam^{-1/2}$ in the dissipation. In the second term there is no phase, and two derivatives of the third are at most $\nu(1+t)^3\le C$. The other products with $P^X$ contain at most one $r$-derivative of a phase and are bounded by $ltA$.

Together with the bootstrap of \prt{L}, Section 12 this proves Theorem A. $\square$

\psec{D}{8}{The sums over frequencies}

Each bound in Sections 4--7 that involves two or three modes is a sum of products of powers of $\lam^{-1}$, $T$ and the sizes of the frequencies, and of minima of such sums. In logarithms to the base $\lam^{-1}$ we have to show
\[
 \text{exponent}+(\tfrac12+\kappa)\,(\text{sum of the smallest sizes of the triples})\le\text{target},\qquad\kappa=\tfrac1{100},
\]
under the constraints on the sizes and on $T$ (\prt{H}, Lemma S, \prt{E}, Lemma 6). These are linear programs. A program writes them down, without a bound on the frequencies. It solves them in floating point, rounds the dual solution to rational numbers and verifies it in exact arithmetic. The logarithm of $T$ has no sign, so the times $T<1$ are included.

\emph{Times.} Norms are taken on one block $(T,2T)$, and we have to sum over $T$. When a term reaches its target, a second linear program computes the longest interval of $\log T$, with fixed frequencies, on which it stays there. This length, for the level $-\eps$ instead of $0$, is the value of a linear program with $\eps$ on the right side. So it is at most $C\eps$ if it is $0$ for $\eps=0$. Hence the sum over the blocks is bounded uniformly in the frequencies, and no logarithm is lost. The other terms have a power of $\lam$ to spare, which absorbs the number $C\log(1/\nu)$ of the blocks with $T\ge1$. There are infinitely many blocks with $T<1$. For these a third program requires the additional gain $T^{1/100}$ for every term. In Section 5 this is not needed, since $(0,2)$ is taken there as one block: $P\simeq p$ for $t\le2$, so the bounds of (P1), (P2) and the bounds of $\Phi_c$, $\Phi_c'$ in (P4) hold on $(0,2)$ with $T=1$. For \eqref{D:drchi} the check is made for $T\le1$ only. For $T\ge1$ the right side grows at least like $T$, so the sum over the earlier blocks is geometric anyway.

\textbf{Result} for $\delta=\frac25$. The last column is the largest value of the left side minus the target.
\begin{center}\small
\begin{tabular}{@{}llrrc@{}}
 Section & terms & linear programs & products at the target & largest value\\\hline\rule{0pt}{12pt}%
 4(a), (e), (f) & two toroidal parts & $688\,860$ & $22\,590$ & $0$\\
 4(b), (e), (f) & toroidal part and potential & $3\,309\,984$ & $21\,792$ & $0$\\
 4(c), (e), (f) & two potentials & $24\,768$ & $1\,440$ & $0$\\
 4(d) & layer & $6\,912$ & $0$ & $-\frac1{12}$\\
 5 & feedback & $41\,232$ & $3\,152$ & $0$\\
 6 & rows 1--3 and 7 & $23\,782$ & $178$ & $0$\\
 6 & row 5, toroidal part & $3\,265\,920$ & $653\,616$ & $0$\\
 6 & row 5, potential and layer & $4\,027\,968$ & $0$ & $-\frac12$\\
 7 & mean stress & $18\,876$ & $1\,292$ & $0$
\end{tabular}
\end{center}
All inequalities hold, the longest interval of $\log T$ at the target has length $0$ in every case, and for $T<1$ the third program finds the gain $T^{1/100}$ for all terms outside Section 5. The full list of terms is in the repository.
The logarithm in (P1) is replaced by the factor $(p+lT)^{1/50}$.

\emph{Second count.} A second program was written from the formulas in Sections 4--7, without the use of the first one or of its results. It enumerates the vertices of the polyhedra instead of solving linear programs. It finds that all terms are at most at the target.

\emph{Comparison.} Without the additional angular derivative, that is with $d_\al=c_\al$, six of the eight terms with two toroidal parts exceed the target, by a full factor $\lam^{-1}$. This is reached for $n\simeq\lam^{-1}$, $l\simeq1$ and $T\simeq\lam^{-1}$. It shows that the estimates of this part do not suffice for general seeds in $H^2$. The angular weight of the paper replaces the additional derivative.

\suppart{G}{G}{The radial derivative of the remainder}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\av}{}\renewcommand{\av}{P_0}
\providecommand{\pn}{}\renewcommand{\pn}{P_{\neq}}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\A}{}\renewcommand{\A}{\mathcal A}
\providecommand{\Z}{}\renewcommand{\Z}{\mathcal Z}
\providecommand{\Q}{}\renewcommand{\Q}{\mathcal Q}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\al}{}\renewcommand{\al}{\alpha}
\providecommand{\be}{}\renewcommand{\be}{\beta}
\providecommand{\Lz}{}\renewcommand{\Lz}{\mathsf L_z}
\providecommand{\fl}{}\renewcommand{\fl}{\flat}
\providecommand{\up}{}\renewcommand{\up}{\mathsf u}
\psec{G}{1}{Statement}

In \prt{D}, Section 5 the toroidal scalar of a remainder $D$ has to satisfy, for $p'\le\lam^{-1}$, $r>r_1$ and $T\ge1$, the bound (5) of \prt{D} for $\pa_r\Omega_D=g_1+g_2$. For general seeds in $H^2$ a smaller norm is needed. We ask whether, on the blocks $1\le T\le\lam^{-1}$,
\begin{equation}\label{G:new}
 \n{l'p'g_1}_{L^2((T,2T);L^2)}\le C\Bigl(\lam^{-1/2}+T^{3/2}\,\frac{l'}{p'}\Bigr)N,\qquad
 \sup_{(T,2T)}\n{l'p'g_2}\le C_M\,p'^{-M}\,\ell_\nu^2\,\bigl(T+\lam^{-1/4}T^{1/4}\bigr)N .
\end{equation}
Here $N$ is the bound of the mode $(n',l')$ of $D$ in the other norms, with any weight in $(n',l')$. Compared with \prt{D}, (5) the term $T\lam^{-1/2}$ is absent, $T^{3/2}$ has the factor $l'/p'$, and $g_2$ decays in $p'$ but is larger for $T<\lam^{-1/3}$.

\textbf{Proposition.} \emph{{\rm(i)} For every $D$, the part of $\Omega_D$ that comes from its own potential, that is from the source $-2in'\kp^{-2}\Phi_D$, satisfies \eqref{G:new} with $g_2=0$. So do the parts from a force in $L^2_tY$ and from the coupling $2\nu n'l'\kp^{-4}W_D$.}

\emph{{\rm(ii)} Let $P$ be the field of {\rm\prt{Kp}} for a seed mode of size $d=c_\al$, without an additional angular derivative. Then $v-P$ satisfies \eqref{G:new} with $N=C\lam c_\al$.}

The term $\lam^{-1/4}T^{1/4}$ cannot be omitted in our proof. It comes from the wall layer. For $T\ll\lam^{-1/3}$ it is larger than $T$. The count of the paper uses \eqref{G:new} with this term.

For $r<r_1$ nothing has to be changed. There the packet has the factor $\e^{-c_1p}$, so weights in $l'/p'$ may be lost, and \prt{D}, (5) is sufficient.

\psec{G}{2}{Proof of (i)}

A force in $L^2_tY$ contributes $T^{1/2}N\le\lam^{-1/2}N$ (\prt{A}, Lemma 5). The viscous coupling contributes by the energy identity $\nu^{-1/2}\,l'p'\cdot\nu n'l'p'^{-4}\,T^{1/2}\n{W_D}_{L^2_tL^2}\le T^{1/2}N$, since $\sqrt\nu\,\n{p'W_D}_{L^2_tL^2}\le CN$.

\textbf{The coupling.} Put $N=1$, $T_*=\lam^{-1}l'^{-2/3}$, $\tau=\min(T,T_*)$. Let $\xi$, $\xi_2$ be the transported integrals (4), (6) of \prt{F} for $\chi_1\Phi_D$ with a cutoff $\chi_1$ to $r>r_1/4$. The source $(1-\chi_1)\Phi_D$ is supported in $r<r_1/2$. Its contribution for $r>r_1$ is at most $\e^{-c/\lam}$, by the energy identity with the weight $\e^{c(r-r_1/2)_+/\lam}$ and $\nu T\le\lam^2$. In the proof of \prt{F}, Lemma 1 the integration variable satisfies $u\le t\le2T$. So on $(0,2T)$ we may put $\tau$ in place of $T_*$ there:
\begin{gather*}
 \n\xi\le\frac C{p'l'},\qquad \n{\xi'}\le C\Bigl[\Bigl(\frac\tau{p'l'}\Bigr)^{1/2}+\frac{l'\tau+1}{p'l'}\Bigr],\\
 \n{\xi''+4l'^2r^2\xi_2}\le C\Bigl[\frac{\tau^{1/2}}{\nu^{1/2}p'}+l'\tau\Bigl(\frac\tau{p'l'}\Bigr)^{1/2}+\frac{l'\tau+1}{p'l'}\Bigr].
\end{gather*}
Write $\Omega=-2in'\kp^{-2}\xi+\eta$. Since $n'\le p'\simeq\kp$, the first part is at most
\[
 l'\,T^{1/2}\bigl(\n{\xi'}+\n\xi\bigr)\le C\Bigl[T\Bigl(\frac{l'}{p'}\Bigr)^{1/2}+T^{3/2}\frac{l'}{p'}+T^{1/2}\Bigr]\le C\Bigl[\lam^{-1/2}+T^{3/2}\frac{l'}{p'}\Bigr],
\]
because $T(l'/p')^{1/2}$ is the geometric mean of $T^{1/2}$ and $T^{3/2}l'/p'$. Next, $(\pa_t+il'W)\xi=\chi_1\Phi_D-4\nu l'^2r^2\xi_2$. So $\eta$ vanishes at $t=0$ and at the wall, and it has the source
\[
 -2i\nu n'\bigl[\kp^{-2}\,4l'^2r^2\xi_2+\mathcal S(\kp^{-2}\xi)\bigr],
\]
where $\mathcal S$ is the elliptic operator of the toroidal equation. By the energy identity
\[
 l'p'\n{\eta'}_{L^2((0,2T);L^2)}\le C\nu^{1/2}l'\int_0^{2T}\bigl(\n{\xi''+4l'^2r^2\xi_2}+\n{\xi'}+p'^2\n\xi\bigr)dt .
\]
The three terms of the first norm give
\[
 T^{3/2}\frac{l'}{p'},\qquad\bigl(\nu^{1/2}l'\tau^{3/2}\bigr)\,T\Bigl(\frac{l'}{p'}\Bigr)^{1/2}\le T\Bigl(\frac{l'}{p'}\Bigr)^{1/2},\qquad\nu^{1/2}T\,\frac{l'T+1}{p'} .
\]
Here $\nu l'^2\tau^3\le1$ was used. $\n{\xi'}$ gives less, and $p'^2\n\xi$ gives $\nu^{1/2}Tp'\le\lam^{1/2}T\le\lam^{-1/2}$. $\square$

In \prt{A}, Lemma 5 the term $T\lam^{-1/2}$ is the sum of two contributions. One is $T(l'/p')^{1/2}$. The other, from two derivatives of the phase, is absent here, because for $r>r_1$ we keep $\xi''+4l'^2r^2\xi_2$ together and use $\tau$ in place of $T_*$.

\psec{G}{3}{Proof of (ii)}

For $p\ge C_0$ the residual of $P$ has the factor $C_p\e^{-cp}$ with a polynomial $C_p$, and for $p\ge C_1\ell_\nu$ it is smaller than any power of $\nu$ (\prt{K}, Lemma 10 and \prt{Kp}, Section 5). So it suffices to prove \eqref{G:new} with a factor $C_p$, without regard to $l/p$. Put $d=1$. The equation of $\Omega_{v-P}$ contains $-2in\kp^{-2}\Phi_{v-P}$ and $W_{v-P}$, which are part (i) with $N=C_p\lam$, and the residuals. With $\n{\Omega_{v-P}}\le C_p\lam$ we use
\[
 \text{(E)}\ \ \n{\Omega'}_{L^2((0,2T);L^2)}\le\nu^{-1/2}\int_0^{2T}\n\chi dt,\qquad
 \text{(D)}\ \ \sup_{t\le2T}\n{\Omega'}\le C\int_0^{2T}\bigl(\n{\chi'}+p\n\chi+l\n\Omega\bigr)dt ,
\]
where (D) needs $\chi(t,1)=0$.
The target for $g_1$ is $\lam^{1/2}+\lam T^{3/2}$.
\begin{itemize}
\item \emph{Viscous terms} $\nu(1+lt)\hat\omega$, $\nu(1+lt)\hat\omega'$, $\nu\hat\omega''$, and $\nu[\mathcal S,\chi]\Omega_h$ from the cutoff. They are $O(C_p\nu(1+t))$. (E) gives $\nu^{1/2}T^2=\lam T^{3/2}(\lam T)^{1/2}$.
\item \emph{The late source} $2in\kp^{-2}(\Phi^b-E\Phi)$. Its derivative is at most $C_p\nu t^2$. (D) gives $T^{1/2}(\nu T^3+\lam T)\le2\lam T^{3/2}$.
\item \emph{The coupling} $2\nu nl\kp^{-4}T(\Phi^b+\Phi_c)$. $T\Phi^b$ is bounded, and (E) gives $\nu^{1/2}T\le\lam^{1/2}$. $\nu T\Phi_c$ is a source $h_1'+h_2$ with $h_1=\nu\,O(\Phi_c')$. The energy identity gives $\n{\Phi_c'}_{L^2_tL^2}\le C_p\nu^{1/4}\ell_\nu\le\lam^{1/2}$.
\item \emph{The layer} $2in\kp^{-2}\Phi_c$. This is $g_2$.
\end{itemize}

\textbf{Lemma.} \emph{Let $\Omega_c$ be the solution with the source $2in\kp^{-2}\Phi_c$, zero data and $\Omega_c(t,1)=0$. Then for $1\le T\le\lam^{-1}$}
\[
 \sup_{(T,2T)}\n{\Omega_c'}\le C_p\,\ell_\nu^2\bigl[(\nu T)^{1/4}+\lam T\bigr] .
\]
\emph{Proof.} The estimate (D) alone gives $T^{1/2}\nu^{1/4}$ in the first place, which is too large. We integrate the slope first. $\Phi_c$ is the layer with the slope $-m$, where $|m|\le C_p(1+lt)^{-1}$. Let $Y$ be the layer with the slope $\mathsf m(t)=\int_0^tm\,ds$. Since $\mathsf m(0)=0$, $\pa_tY=-\Phi_c$. In the notation of \prt{K}, Lemma 5 $\hat Y=\hat{\mathsf m}S_z$, $\hat{\mathsf m}=\hat m/z$, and we work on the line $\mathrm{Re}\,z=1/T$. There $|\hat m|\le C_p\ell_\nu$, $A\ge(|z|/\nu)^{1/2}$, and $h^{-1}\le C_p(\nu T)^{-1/2}$. The norms in $r$ of $S_z$, $S'_z$, $\vs S'_z$ and the vorticity of $S_z$ are at most $C_p$ times $A^{-1}$, $A^{-1/2}$, $A^{-1}$, $A^{1/2}$. Let $W_Y$ be the vorticity of $Y$. So in $L^2((0,4T);L^2)$
\begin{gather*}
 \n{Y'}^2\le C_p\ell_\nu^2\int\frac{\nu^{1/2}}{|z|^{5/2}}|dz|\le C_p\ell_\nu^2\,\nu^{1/2}T^{3/2},\qquad
 \n Y^2+\n{\vs Y'}^2\le C_p\ell_\nu^2\,\nu T^2,\\
 \n{W_Y}^2\le C_p\ell_\nu^2\,\nu^{-1/2}T^{1/2} .
\end{gather*}
Multiplication by $t$ is $\pa_z$, which costs $|z|^{-1}$ on $S_z$ by \prt{K}, Lemma 5. On $\hat m$ it gives the transform of $tm$, with $\n{tm}_{L^2(0,4T)}\le C_pT^{1/2}$. Hence $\n{t\,\Phi_c'}\le C_p\ell_\nu(\nu T)^{1/4}T^{1/2}$. So $Y'$ and $t\pa_tY'$ have the same bound, and $\sup_{(T,2T)}\n{Y'}\le C_p\ell_\nu(\nu T)^{1/4}$. In the same way $\sup_{(T,2T)}\n Y\le C_p\ell_\nu(\nu T)^{1/2}$.

Now $\Omega_c=-2in\kp^{-2}Y+\eta$, where $\eta$ vanishes at $t=0$ and at the wall and has the source
\[
 2in\bigl[ilU\kp^{-2}Y-\nu\,\mathcal S(\kp^{-2}Y)\bigr].
\]
Test the equation with $\mathcal S\eta$. The first term vanishes at the wall and is integrated by parts. The second is estimated by the dissipation. This gives
\[
 \sup_{t\le2T}\n{\eta'}\le C_p\int_0^{2T}\bigl(\n Y+\n{\vs Y'}+l\n\eta\bigr)dt+C_p\,\nu^{1/2}\bigl(\n{W_Y}+\n{Y'}+\n Y\bigr)_{L^2((0,2T);L^2)} .
\]
The last term is at most $C_p\ell_\nu(\nu T)^{1/4}$. The first two terms of the integral give $T^{1/2}\nu^{1/2}T\ell_\nu=\lam T(\lam T)^{1/2}\ell_\nu$. Finally $\n\eta\le\n{\Omega_c}+C_p\n Y$, and $\n{\Omega_c}\le C_p\lam^{9/8}\ell_\nu^2$ (\prt{A}, Lemma 3 (d)). So $l\int\n\eta\,dt\le C_p\ell_\nu^2\,T\bigl(\lam^{9/8}+(\nu T)^{1/2}\bigr)\le C_p\ell_\nu^2\,\lam T$. $\square$

Divided by $N=\lam$ the bound of the lemma is $\ell_\nu^2(\lam^{-1/4}T^{1/4}+T)$. This proves (ii). On the block $(0,2)$ the same estimates give $\lam^{1/2}$, as in \prt{D}. $\square$

\suppart{K}{K}{One mode: uniform bounds for high frequencies}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\Dt}{}\renewcommand{\Dt}{\mathcal D}
\providecommand{\Th}{}\renewcommand{\Th}{\Theta}
\providecommand{\Yn}{}\renewcommand{\Yn}{\mathcal Y}
\providecommand{\lo}{}\renewcommand{\lo}{\mathsf L}
\providecommand{\sg}{}\renewcommand{\sg}{\sigma}
\providecommand{\fl}{}\renewcommand{\fl}{\flat}
\providecommand{\Hm}{}\renewcommand{\Hm}{H^{-1}_p(I)}
\providecommand{\om}{}\renewcommand{\om}{\omega}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\psec{K}{1}{Setting and result}

Let $U=1-r^2$, $\vs=1-r$, $l\ge1$, $n\in\mathbb Z$, $p=(1+n^2+l^2)^{1/2}$, $\kp^2=n^2+l^2r^2$, $k=\kp/r$. The scalars $\Phi=-irv_r$, $W=T\Phi$ and $\Omega$ of a mode satisfy \pP{(14.7)}
\begin{equation}\label{K:sys}
\begin{gathered}
 \Dt W=-ilc\,\Phi-2\nu nl\,T\Omega,\qquad \Dt_S\Omega=-2in\kp^{-2}\Phi+2\nu nl\,\kp^{-4}W,\\
 \Phi=\Phi'=\Omega=0\quad(r=1),
\end{gathered}
\end{equation}
where $\Dt=\pa_t+ilU-\nu T$, $T=\pa_r^2+b_1\pa_r-k^2$, $c=4n^2/\kp^2$, and $\Dt_S$ has $S=T+s_1\pa_r+s_0$ in place of $T$. On $r\ge r_0/8$ the functions $b_1,s_1,s_0,c$ and their derivatives are bounded, $k^2\simeq p^2$, $|(k^2)'|+|(k^2)''|\la p^2$, uniformly in $(n,l)$. We extend $U$ and the coefficients smoothly to $r\in\mathbb R$ with these bounds and $-C\le U'\le-c$. So \eqref{K:sys} is studied on the half-line $I=(-\infty,1)$. Norms $\n\cdot$ are those of $L^2(dr)$, $J=\pa_r+iltU'$, and
\begin{gather*}
 d=\n{W(0)}+p^{-1}\n{W(0)'}+p^3\n{\Omega(0)}+p^2\n{\Omega(0)'}+p\n{\Omega(0)''},\quad\sg=1+|n|/l,\quad P=p+lt,\\
 \delta=(\nu/l)^{1/3},\quad h=\min(\delta,p^{-1}),\quad\Th=\min\bigl((l\delta)^{-1},(\nu p^2)^{-1}\bigr),\quad\lo=\log\bigl(2+(hp)^{-1}\bigr).
\end{gather*}
For a mode of a solenoidal no-slip field $\hh$ that vanishes for $r<r_0$ we have $d\le C\n\hh_{H^2}$, since $T\Phi$ contains $\pa_r^2(rv_r)$ and $\pa_r^3(rv_r)$ is given by two derivatives of $v_\theta,v_z$ and one factor $p$. We always use
\begin{equation}\label{K:par}
 \nu\Th=h^2,\qquad l\Th h\le1,\qquad ph\le1,\qquad h\,(p+l\Th)\le2 .
\end{equation}
All bounds contain an envelope $\e^{-c_1t/\Th}$, also in the norms $L^2_t$. It is not written.

\textbf{Theorem 1.} \emph{There is $C_0$ such that for $p\ge C_0$, $\nu\le\nu_0$ the solution of \eqref{K:sys} on $I$ is $\Phi=\Phi^b+\Phi_c$ with $\Phi^b=\Phi_c=0$ at $r=1$, and the following holds with constants that depend only on $r_0$. Let $a=\e^{iltU}\Omega$ and $K(t)=\int_0^t\e^{ilsU}\Phi^b\,ds$.}

\emph{(i)} $p^3\n a+p^2\n{a'}+p^{5/2}|a|_\infty\le C\sg d$, $\;|a'|_\infty\le Cp^{-3/2}(P/p)^{1/2}\sg d$, $\;\nu^{1/2}\n{a''}_{L^2_tL^2}\le Cp^{-2}\sg d$, \emph{and} $p\,\n{\min(1,q\vs)a''}\le C(1+q/p+lt/p)\sg d$ \emph{for} $q\ge1$.

\emph{(ii)} $pP\n{\Phi^b}+P\n{\Phi^{b\prime}}+\n{\Phi^{b\prime\prime}}+P^{-1}\n{\Phi^{b\prime\prime\prime}}\le Cd$, \emph{and} $(pl)^{1/2}\bigl(\n{lt\Phi^b}+\n{\Phi^{b\prime}}+p\n{\Phi^b}\bigr)_{L^2_tL^2}\le Cd$.

\emph{(iii)} $\n{K^{(j+1)}}\le CP^j\min(1/l,t/p)\,d$ \emph{for $j=0,1,2$, and} $\n K\le C(lp)^{-1}d$.

\emph{(iv) The layer $\Phi_c$ has the bounds of} (P4) \emph{in {\rm\prt{D}}, with at most the power $\lo^{2}$ of the logarithm, and with the factor $(P/p)^{1/8}$ on the right side of the bounds for $\Phi_c'',\Phi_c'''$ in $L^2_tL^2$.}

\emph{(v) Let $a^\fl$ be the amplitude for $\nu=0$ and $E=\exp(-\frac13\nu l^2U'^2t^3)$. Then $a^\fl$ satisfies the first two bounds in {\rm(i)}, $\n{a-Ea^\fl}\le Chp\cdot p^{-3}\sg d$, and $\n{a^\fl(t)-a^\infty}\le C(pP)^{-1}p^{-1}\sg d$ with a limit $a^\infty$.}

The amplitude $\mathbf a$ of \prt{D} is $\kp a$ times a unit vector, so (i) and (v) are (P1), (P6). For $p\ge C_1\log(1/\nu)$ the theorem gives the packet in the pipe (Section 9). There $P$ is the solution on the half-line, cut off near the axis. It is not the exact solution in the pipe, and (P5) is a bound for the residual. No logarithm is lost in (i)--(iii), (v).

\textbf{The idea.} $\Phi^b$ is the potential of a vorticity $W^b$ that is \emph{not} subject to a wall condition: $W^b$ solves the equation on the whole line, with the force cut off at $r=1$. So the field $J$, which commutes with the transport, can be applied to $W^b$ without a wall term. The no-slip condition is restored by a second part $W_c$ without force. One derivative $J$ is enough for everything. The decay and smoothing estimates come from one energy method with a pseudodifferential weight.

\psec{K}{2}{Energy estimates with a weight}

For $q\ge1$ let $\n f_{1,q}^2=\n{f'}^2+q^2\n f^2$ on $\mathbb R$, and $\n\cdot_{-1,q}$ the dual norm. $H^1_0(I)$ is a subspace of $H^1(\mathbb R)$ by extension with zero. For $Y$ on $\mathbb R$ or on $I$ put
\[
 \Yn(Y)^2=\sup_t\n Y^2+\nu\n{(Y',pY)}^2_{L^2_tL^2}+\Th^{-1}\n Y^2_{L^2_tL^2}+\sup_{p\le q\le1/h}lq\,\n{\theta Y}^2_{L^2_tH^{-1}_q},
\]
with $\theta=1$ on $\mathbb R$, and $\theta=\min(1,\vs/h)$, smoothed, on $I$.

\textbf{Lemma 2.} \emph{Let $\Dt Y=F$ on $\mathbb R$, or $\Dt_SY=F$ on $I$ with one of the conditions $Y(t,1)=0$, or $Y'(t,1)=(s+iltU'(1))Y(t,1)+\rho(t)$ with $s$ real, $|s|\le C$. Then $\Yn(Y)\le C\n{Y(0)}$ plus the cost of $F$, $\rho$, where $F$ is a sum of terms with the costs}
\begin{equation}\label{K:cost}
\begin{gathered}
 \text{\rm(a) }\n F_{L^1_tL^2};\qquad\text{\rm(b) }(lq)^{-1/2}\n F_{L^2_tH^1_q},\ F\in H^1_0(I),\ p\le q\le h^{-1};\\
 \text{\rm(c) }\nu^{-1/2}\n{F_3}_{L^2_tL^2},\ F=F_3';\qquad\text{\rm(d) }(\Th/\nu)^{1/4}\bigl(\n F_{L^2_tL^1}+\nu\n\rho_{L^2_t}\bigr).
\end{gathered}
\end{equation}
\emph{In {\rm(c)} with the Robin condition we assume $F_3=0$ at $r=1$. On $\mathbb R$ in {\rm(b)} $F$ may be any function in $H^1_q(\mathbb R)$, and in {\rm(d)} measures in $r$ are allowed.}

\emph{Proof.} \emph{On $\mathbb R$.} Let $D=-i\pa_r$ and $B_q=2-\frac2\pi\arctan(D/q)$. Then $1\le B_q\le3$, and
\[
 \tfrac d{dt}\langle Y,B_qY\rangle=il\langle[U,B_q]Y,Y\rangle+2\nu\,\mathrm{Re}\langle TY,B_qY\rangle+2\,\mathrm{Re}\langle F,B_qY\rangle .
\]
The operator $\arctan(D/q)$ has the kernel $i\,\e^{-q|x-y|}/(2(x-y))$. With $\mathsf a=|U'|^{1/2}$ the divided difference of $U$ is $-\mathsf a(x)\mathsf a(y)+(x-y)^2e(x,y)$, with $e$ smooth and bounded. So
\[
 il\langle[U,B_q]Y,Y\rangle=-\tfrac{2l}{\pi}\,q\,\n{\mathsf aY}^2_{-1,q}+l\langle R_qY,Y\rangle,
\]
where $R_q$ has the kernel $O(1)(x-y)^2\e^{-q|x-y|}$. By Schur's lemma for the kernel and its derivatives $R_q$ maps $H^{-1}_q$ to $H^1_q$ with norm $O(q^{-1})$. Multiplication by $\mathsf a^{\pm1}$ is bounded on $H^{\pm1}_q$. So for $q\ge p\ge C_0$ the sum is at most $-c\,lq\n Y^2_{-1,q}$. In the viscous term $\pa_r$ commutes with $B_q$, $[k,B_q]$ has norm $O(p/q)$, and the terms with $b_1$ are smaller by $1/p$. So this term is at most $-c\nu(\n{Y'}^2+p^2\n Y^2)$. If $p\delta\le1$, take also $q_1=c'/\delta$ (or $p$ if it is larger). Since $lq(q^2+\xi^2)^{-1}+\nu\xi^2\ge2(l\nu q)^{1/2}-\nu q^2$, the good terms control $cl\delta\n Y^2$. If $p\delta\ge1$, $\nu p^2=\Th^{-1}$ does. So $\Th^{-1}\n Y^2$ is controlled, and the weight $\e^{2c_1t/\Th}$ is admissible.

\emph{The costs.} $B_q$ commutes with $(q'^2+D^2)^{1/2}$. So a term (b) gives $3\n F_{1,q'}\n Y_{-1,q'}$, for every $q$ in the weight. On $I$ use also $\n{\theta F}_{1,q'}\le C\n F_{1,q'}$, by Hardy's inequality. In (c) integrate by parts. In (d) use $|f|_\infty^2\le2\n f\n{f'}$, which gives $\n{B_qY}_{L^2_tL^\infty}\le C(\Th/\nu)^{1/4}\Yn(Y)$.

\emph{On $I$.} Use the weight $2-\eps_1\theta\arctan(D/q)\theta$ with the extension by zero. It is the identity near the wall, up to a factor, so no new wall term appears. With $\eps_1$ small one gets the same inequality with $\eps_1lq\n{\theta Y}^2_{-1,q}$ and the error $C\eps_1\nu h^{-1}\n{Y'}\n Y$. To control $\Th^{-1}\n Y^2=\nu h^{-2}\n Y^2$ when $p\delta\le1$, use $q=1/h$ and split the frequencies of $\theta Y$ at $K/h$. Together with $\n Y^2_{L^2(\vs<2h)}\le C\n Y^2_{L^2(2h<\vs<4h)}+Ch^2\n{Y'}^2$ this gives
\[
 \nu h^{-2}\n Y^2\le C\eps_1^{-1}K^2\cdot\eps_1lh^{-1}\n{\theta Y}^2_{-1,1/h}+C\nu\n{Y'}^2+CK^{-2}\nu h^{-2}\n Y^2 .
\]
Fix $K$. The error is at most $\frac12\nu\n{Y'}^2+C\eps_1^2\nu h^{-2}\n Y^2$, which is absorbed for small $\eps_1$. The Robin condition contributes $2\nu s|Y(1)|^2+2\nu\mathrm{Re}\,\rho\bar Y(1)$, because $iltU'(1)$ is imaginary. The first is absorbed since $p\ge C_0$, the second is in (d). In (b) the part of $F$ on $\vs<2h$ remains. It costs $h\,\Th^{1/2}\n{F'}_{L^2_tL^2}\le(lq)^{-1/2}\n F_{L^2_tH^1_q}$ because $h^2\Th lq\le1$. $\square$

\textbf{Lemma 3} (jump at the wall). \emph{Let $|g|\le\e^{-c\,p\vs}$, $|g'|\le p\,\e^{-c\,p\vs}$ on $I$.}

\emph{(i) If $|\mu(t)|\le p^{1/2}/P$ for $t\le C\Th$ (with the envelope afterwards), then $F=\mu g1_I$ has the cost $C/l$. With an additional factor $(t/\Th)^j$, $j\ge1$, and with $t^{-1}\mu$ in place of $\mu$, the cost is $C/(l\Th)$.}

\emph{(ii) For $\mu\in L^2_t$ the cost is at most $Cl^{-1/2}\lo\,\n\mu_{L^2_t}$.}

\emph{Proof.} Let $\phi$ be a smooth function with $\phi(x)=0$ for $x\le1$, $\phi=1$ for $x\ge2$, and $g_q=g\,[\phi(2q\vs)-\phi(q\vs)]$. Then $\n{g_q}_{1,q}\la q^{1/2}$, so $\mu g_q$ costs $l^{-1/2}\n\mu_{L^2_t}$, for each dyadic $q$. The same holds for $g\phi(p\vs)$ with $q=p$. In (i) split $\mu$ into the time blocks $t\simeq\tau$, $\tau\ge p/l$ dyadic, and $t\le p/l$. On a block $\n\mu_{L^2}\la(p/l\tau)^{1/2}l^{-1/2}$. Use the $g_q$ with $q\le l\tau$. There are $C(1+\log(l\tau/p))$ of them. The rest of $g$ has norm $(l\tau)^{-1/2}$ and costs by (a) $\int|\mu|dt\,(l\tau)^{-1/2}\la l^{-1}(p/l\tau)^{1/2}$. The sum over $\tau$ is geometric. In the second statement of (i) the factor $\tau^{j-1}\Th^{-j}\le\Th^{-1}$ appears. In (ii) use $q\le1/h$. The rest has norm $h^{1/2}$ and costs $\Th^{1/2}h^{1/2}\n\mu_{L^2_t}\le l^{-1/2}\n\mu_{L^2_t}$. $\square$

\psec{K}{3}{The two parts}

Extend $W(0)$ to $r>1$ with the same bounds. Let $T_I^{-1}$ be the inverse on $I$ with zero value at $r=1$. Let $W^b$ on $\mathbb R$ and $W_c$ on $I$ solve
\begin{equation}\label{K:two}
\begin{gathered}
 \Dt W^b=-1_I\bigl[ilc(\Phi^b+\Phi_c)+2\nu nl\,T\Omega\bigr],\quad W^b(0)=W(0),\quad\Phi^b=T_I^{-1}(W^b|_I),\\
 \Dt W_c=0,\quad W_c(0)=0,\quad\Phi_c=T_I^{-1}W_c,\quad\Phi_c'(t,1)=-m(t):=-\Phi^{b\prime}(t,1).
\end{gathered}
\end{equation}
Then $\Phi=\Phi^b+\Phi_c$. Since $\Phi(0)'=0$ at the wall, $m(0)=0$. Let $H$ solve $TH=0$ on $I$, $H(1)=1$, and decay.

\textbf{Lemma 4.} \emph{Let $X=\Yn(W^b)+p^{-1}\Yn(JW^b)$. Then on $I$}
\begin{gather}
 \n{\Phi^b}_{1,p}\le C\min\bigl(p^{-1},(lt)^{-1}\bigr)\bigl(\n{W^b}+p^{-1}\n{JW^b}\bigr),\qquad|m(t)|\le Cp^{1/2}P^{-1}X,\label{K:phb}\\
 \n{\Phi^b}_{L^2_tH^1_p}\le C(lp)^{-1/2}X,\qquad J\Phi^b=\Psi+mH,\quad\Psi\in H^1_0(I),\quad\n\Psi_{L^2_tH^1_p}\le C(p/l)^{1/2}X .\label{K:psi}
\end{gather}
\emph{In particular $\n m_{L^2_t}\le Cl^{-1/2}X$ and $\n{lt\Phi^b}_{L^2_tL^2}\le C(pl)^{-1/2}X$.}

\emph{Proof.} $\n{\Phi^b}_{1,p}\la\n{W^b}_{\Hm}$, where $\Hm$ is the dual of $H^1_0(I)$. For $\psi\in H^1_0(I)$ we have $\langle W^b,\psi\rangle=\langle(iltU')^{-1}(JW^b-W^{b\prime}),\psi\rangle$, and no wall term appears in the integration by parts. This gives the first bound. By Green's formula $m=\langle W^b,wH\rangle_I$ with a smooth weight $w$. So $|m|\la p^{-1/2}\n{W^b}$, and after one integration by parts
\begin{equation}\label{K:ibp}
 ilt\,m=\bigl\langle JW^b,wH/U'\bigr\rangle_I+\bigl\langle W^b,(wH/U')'\bigr\rangle_I-(w/U')\,W^b(t,1)
\end{equation}
up to signs. Since $|W^b(1)|^2\le2\n{W^b}\n{JW^b}$, $|ltm|\la p^{-1/2}\n{JW^b}+p^{1/2}\n{W^b}$. The square of $p^{1/2}/P$ has the integral $1/l$.

On $I$ we have $T\Psi=JW^b+[T,J]\Phi^b$, and $[T,J]\Phi^b$ consists of $lt(U''\Phi^b)'$, $lt\,O(1)\Phi^b$, $O(1)\Phi^{b\prime}$ and $O(p^2)\Phi^b$. So
\begin{align*}
 \n\Psi_{1,p}&\la\n{JW^b}_{\Hm}+\n{lt\Phi^b}+\n{\Phi^b}_{1,p},\\
 \n{lt\Phi^b}&\la\n{J\Phi^b}+\n{\Phi^{b\prime}}\la p^{-1}\n\Psi_{1,p}+p^{-1/2}|m|+\n{\Phi^b}_{1,p}.
\end{align*}
For $p\ge C_0$ the term $\n{lt\Phi^b}$ is absorbed. The bounds in $L^2_t$ follow from the terms with $q=p$ in $\Yn$. $\square$

\psec{K}{4}{The wall layer}

For $z=-\gamma+i\om$, $\gamma\le c_1/\Th$, let $u$ solve $(-\nu T+z+ilU)u=0$ on $I$, $u(1)=1$, and decay. Put $V=T_I^{-1}u$, $S_\om=V/V'(1)$ and $A=h^{-1}+(|z|/\nu)^{1/2}$.

\textbf{Lemma 5.} \emph{$S_\om=\mathsf b(\om)H+S_\om^{\rm loc}$ with $|\mathsf b|\le CA^{-1}$, $|\pa_r^jS^{\rm loc}_\om|\le CA^{j-1}\e^{-cA\vs}$ for $j\le3$. Also $|S_\om|\le C\min(A^{-1},\vs)$. The derivatives $\om$-wise satisfy the same bounds with the additional factor $(\nu A^2)^{-1}\le\min(\Th,|\om|^{-1})$.}

\emph{Proof.} Put $y=A\vs$ and divide by $\nu A^2$. Up to smaller terms, $u$ solves $-u_{yy}+\mathsf q(y)u=0$ with $\mathsf q=\mathsf k^2+i(\beta+\alpha y(1+\dots))-\gamma'$, $\mathsf k=k/A$, $\beta=\om/(\nu A^2)$, $\alpha\simeq l/(\nu A^3)$, $\gamma'=\gamma/(\nu A^2)$. These numbers are bounded, $\gamma'\le c_1(hA)^{-2}\le Cc_1(\mathsf k^2+\alpha^{2/3})$, and $\mathsf k^2+\alpha^{2/3}+|\beta|+\max(-\gamma',0)\ge c$. A negative $\gamma'$ is added to $\mathsf k^2$ and only helps. Let $\rho^2=\mathsf k^2+\alpha^{2/3}+|\mathrm{Im}\,\mathsf q|$. Testing with $v$ and with $\mathsf s v$, where $\mathsf s$ is the sign of $\mathrm{Im}\,\mathsf q$, smoothed at the scale $\alpha^{-1/3}$, gives for $v(0)=0$
\[
 \n{v_y}^2+\n{\rho v}^2\le C\,|\langle-v_{yy}+\mathsf qv,\,v\rangle|+C\,|\langle-v_{yy}+\mathsf qv,\,\mathsf sv\rangle| ,
\]
as in \pP{Lemma 14.1}. The mass in the band $|\mathrm{Im}\,\mathsf q|\le\alpha^{2/3}$ is controlled by the adjacent intervals and by $\alpha^{-2/3}\n{v_y}^2$. So the weight $\e^\varphi$ with $\varphi_y=\eps\min(1,\rho)$ is admissible for small $\eps$. If $\mathsf k^2+\alpha^{2/3}<c'$, then $|\beta|\ge c''$ and $\rho\ge c'$ outside an interval around $y_*=-\beta/\alpha$ whose length is at most $y_*/4$. So $\varphi\ge c\,y$ in all cases. Apply this to $u$ minus a cutoff. Hence $|u|+A^{-1}|u'|\la\e^{-cA\vs}$.

By Green's formula $V'(1)=\langle u,wH\rangle$ up to the sign, so $|V'(1)|\la A^{-1}$. For the lower bound take a sequence with $AV'(1)\to0$. The parameters converge, and in the limit $\int_0^\infty\e^{-\mathsf ky}u\,dy=0$ for the decaying solution of $-u_{yy}+[\mathsf k^2+\mathsf q_0+i(\beta+\alpha y)]u=0$ with a number $\mathsf q_0\ge0$. This contradicts \pP{Lemma 10.5}. Small $\gamma'>0$ are included by compactness. If $A\le Kp$, take $\mathsf b=0$: then $V$ itself decays like $\e^{-c'A\vs}$. If $A\ge Kp$ with $K$ large, $V=\mathsf b_0H+V^{\rm loc}$, where $V^{\rm loc}$ is the integral of $u$ against a solution kernel from $-\infty$, $\mathsf b_0=-V^{\rm loc}(1)=O(A^{-2})$. For the derivative use $(-\nu T+z+ilU)\pa_zu=-u$ and the same weights. The loss $\rho^{-2}$ in the band is compensated by a part of the exponential. $\square$

So $\hat\Phi_c=-\hat m\,S_\om$ on the line $\mathrm{Re}\,z=-\gamma$. This is causal, since $V'(1)\ne0$ for $\mathrm{Re}\,z\ge-c_1/\Th$ (cf. \pP{Lemma 17.4}).

\textbf{Lemma 6.} \emph{Let $w=\min((\nu p/l)^{1/2},h)$ and $\mathsf m=\min(l^{-1/2},(\Th/p)^{1/2})$. Then}
\begin{equation}\label{K:m2}
 \n m_{L^2_t}\le C\mathsf mX,\qquad\n{A^{-1}\hat m}_{L^2_\om}\le Cw\,\mathsf m\,\lo^{3/2}X,
\end{equation}
\begin{equation}\label{K:lay}
\begin{gathered}
 \n{\Phi_c'}+\n{\vs\Phi_c''}\le Cw^{1/2}\mathsf m\lo X,\qquad\n{\vs^{1/2}\Phi_c'}+|\Phi_c|_\infty+\n{\Phi_c'}_{L^1}\le Cw\,\mathsf m\,\lo^{2}X,\\
 \n{\Phi_c}\le Cwp^{-1/2}\mathsf m\,\lo^{3/2}X\qquad\text{in }L^2_t .
\end{gathered}
\end{equation}
\emph{The sources $l\Phi_c$, $l\Phi_c'$ and $l\cdot lt\,\Phi_c$ on $I$ cost at most $CX/p$, $C(hp)^{1/2}\lo^2X$ and $C(hp)^{1/2}\lo^2X$.}

\emph{Proof.} By \eqref{K:phb} $|\hat m|\le\int|m|dt\la p^{1/2}l^{-1}\lo X$. For $M=l/p$,
\[
 \int|\hat m|^2A^{-2}d\om\la\sup|\hat m|^2\,\nu\log(1+Mh^2/\nu)+\nu M^{-1}\n m^2_{L^2}\la\nu p\,l^{-2}\lo^3X^2 ,
\]
and $A^{-1}\le h$ gives the other half. For $p\delta\ge1$ we have $w=h=1/p$ and nothing else is needed. The bounds \eqref{K:lay} follow from Lemma 5 and Plancherel's theorem. For $|\Phi_c|_\infty$ and $\n{\Phi_c'}_{L^1}$ split $\vs<w$, $w<\vs<1/p$ and $\vs>1/p$, and note $\log(1/pw)\la\lo$.

\emph{Costs.} (b) with $q=p$ for the first: $(l/p)^{1/2}\n{\Phi_c}_{L^2_tH^1_p}\la(l/p)^{1/2}p^{-1/2}\n m_{L^2_t}$. (d) for the second: $l(\Th/\nu)^{1/4}w\,\mathsf m=l(\Th/h)^{1/2}w\,\mathsf m\le(hp)^{1/2}$ by \eqref{K:par}. The third: multiplication by $t$ is $i\pa_\om$. So $lt\Phi_c$ has the two parts $\mathsf q(t)H$ and a local one, and with $|ltm|\la p^{1/2}X$ and the last statement of Lemma 5
\[
 \n{\mathsf q}_{L^2_t}\la h\,\Th^{1/2}p^{1/2}X+l\,\bigl\|\min(\Th,|\om|^{-1})A^{-1}\bigr\|_{L^2_\om}\sup|\hat m|\la h\,\Th^{1/2}p^{1/2}\lo X .
\]
By Lemma 3(ii) $l\mathsf qH$ costs $(l\Th)^{1/2}hp^{1/2}\lo^2\le(hp)^{1/2}\lo^2$. The local part has the norm $h\cdot h\Th^{1/2}p^{1/2}\lo$ in $L^2_tL^1$ and costs by (d) $l\Th h^{3/2}p^{1/2}\lo$. $\square$

Note that $(hp)^{1/2}\lo^2\le C$.

\psec{K}{5}{The potential part}

\textbf{Proposition 7.} \emph{For $p\ge C_0$: $X\le Cd$, and $\Yn(\Omega)\le Cp^{-3}\sg d$, $\Yn(J\Omega)\le Cp^{-2}\sg d$.}

\emph{Proof.} Let $\mathsf O=p^3\Yn(\Omega)+p^2\Yn(J\Omega)$. Section 6 shows $\mathsf O\le C\sg(d+X)$ for $p\ge C_0$. We use this here, together with $|n|l\,\sg\le2p^2$.

\emph{$W^b$.} The source $lc\Phi^b1_I$ costs by (b) and \eqref{K:psi} $l(lp)^{-1/2}(lp)^{-1/2}X=X/p$. $\Phi_c$ costs $X/p$. The viscous coupling is, as a distribution on $\mathbb R$,
\[
 2\nu nl\,1_IT\Omega=2\nu nl\bigl[(1_I\Omega')'+\Omega'(1)\delta_1+1_I(b_1\Omega'-k^2\Omega)\bigr].
\]
The first and last terms cost $C|n|l\Yn(\Omega)\le|n|l\,p^{-3}\mathsf O$ by (c) and (a). Since $\Omega'(1)=J\Omega(1)$, the second costs by (d) $(\Th/\nu)^{1/2}\nu|n|l\Yn(J\Omega)=h|n|l\Yn(J\Omega)$. So these terms are at most $C|n|l\,p^{-3}\mathsf O\le C(d+X)/p$.

\emph{$JW^b$.} $J$ commutes with $\pa_t+ilU$, and $\nu[J,T]$ contains $\nu lt(U''W^b)'$, $\nu lt\,O(1)W^b$, $\nu O(1)W^{b\prime}$ and $\nu O(p^2)W^b$. They cost at most $C(1+l\Th h)X$. Since $\Phi^b$ and $\Phi_c$ vanish at the wall,
\[
 J(c\Phi1_I)=1_I\bigl[c\Psi+cmH+c'\Phi^b+c\Phi_c'+iltU'c\Phi_c+c'\Phi_c\bigr].
\]
With the factor $l$ these terms cost: $\Psi$ by (b) $l(lp)^{-1/2}(p/l)^{1/2}X=X$, $mH$ by Lemma 3(i) $CX$, the others $CX$ by Lemma 6. The coupling: on $I$ we have $JT\Omega=TJ\Omega+[J,T]\Omega$, and with $G=J\Omega$
\[
 J(1_IT\Omega)=(1_IG')'+\bigl(iltU'(1)-b_1(1)\bigr)G(t,1)\,\delta_1+1_I(b_1G'-k^2G+[J,T]\Omega),
\]
because $\Omega(1)=0$ gives $G'(1)-T\Omega(1)=(iltU'-b_1)G(1)$. So it costs at most $C|n|l(1+l\Th h)(\Yn(G)+\Yn(\Omega))\le C|n|l\,p^{-2}\mathsf O\le C(d+X)$. Altogether $\Yn(W^b)+p^{-1}\Yn(JW^b)\le C(d+X/p)$, and $X\le Cd$ for $p\ge C_0$. $\square$

\emph{Proof of Theorem 1 (ii), (iii).} (ii) is \eqref{K:phb}, \eqref{K:psi} with $\Phi^{b\prime\prime}=W^b+\dots$, $\n{W^{b\prime}}\le\n{JW^b}+Clt\n{W^b}\la Pd$.

(iii) $K'=\int_0^t\e^{ilsU}(\Psi+mH)ds$. Lemma 2 holds for $\nu=0$ with the same constant. So for $\psi\in L^2$ the function $\e^{-ilsU}\psi$ has the norm $C(lp)^{-1/2}\n\psi$ in $L^2_sH^{-1}_p$, and by duality
\begin{equation}\label{K:du}
 \Bigl\|\int_0^t\e^{ilsU}f\,ds\Bigr\|\le C(lp)^{-1/2}\n f_{L^2_tH^1_p}\quad(f\in H^1_0(I)),\qquad\Bigl\|\int_0^t\e^{ilsU}\mu\,g\,ds\Bigr\|\le Cl^{-1/2}|g|_\infty\n\mu_{L^2(0,t)} .
\end{equation}
The second is Plancherel's theorem, because $U'\ne0$. So $\n{K'}\la d/l$, and in the same way $\n K\la d/(lp)$. For $K''$ and $K'''$ expand $J(\Psi+mH)$ and $J^2(\Psi+mH)$. In $J$ either $iltU'$ acts, which costs $lt$ in \eqref{K:du}, or $\pa_r$. Use $\n{\int\Psi'ds}\le t^{1/2}\n{\Psi'}_{L^2_tL^2}\la(pt/l)^{1/2}d\le Pd/l$ and $\n{\Psi''}\la Pd$, $tP\le P^2/l$. The terms with $mH$ follow from \eqref{K:du} with $\n{ltm}_{L^2(0,t)}\la(pt)^{1/2}d$. The bounds with $t/p$ follow from (ii): $\n{J^{j+1}\Phi^b}\la P^jd/p$. $\square$

\psec{K}{6}{The toroidal part}

\emph{$\Omega$.} By Lemma 2 with the Dirichlet condition the sources cost: $n\kp^{-2}\Phi^b$ and $n\kp^{-2}\Phi_c$ by (b) $|n|p^{-2}(lp)^{-1}X$. The source $\nu nl\kp^{-4}W^b$ costs $\nu\Th p^{-2}X\le p^{-4}X$ by (a). $\nu nl\kp^{-4}T\Phi_c$ costs by (c) at most $\nu^{1/2}p^{-2}\n{\Phi_c'}_{L^2_tL^2}\la\nu^{1/2}p^{-2}h^{1/2}(\Th/p)^{1/2}X\le p^{-4}X$.

\emph{$G=J\Omega$.} $\Dt_SG=J(\text{sources})+\nu[J,S]\Omega$. Since $\Omega=\Phi=0$ at the wall, the equation gives $S\Omega(1)=-2nl\kp^{-4}W(t,1)$. So $G$ satisfies the Robin condition of Lemma 2 with $\rho=-2nl\kp^{-4}(W^b+W_c)(t,1)$. The source $n\kp^{-2}J\Phi$ contains $\Psi$, $mH$ and the terms with $\Phi_c$. As in Section 5 they cost $|n|p^{-2}l^{-1}X$. The source $\nu nl\kp^{-4}JW^b$ costs $h^2p^{-1}X$. The commutator costs $C(1+l\Th h)\Yn(\Omega)$. For $\rho$ and for the source $\nu nl\kp^{-4}JW_c$ we need some regularity of $m$ in time.

\textbf{Lemma 8.} \emph{$\n{m'}_{L^2_t}\le C\bigl(l^{1/2}p^{-1}+(\Th p)^{-1/2}\bigr)X_1$ with $X_1=X+|n|l\,p^{-3}\mathsf O$. If $p\delta\le1$ and $p/l\le\tau\le\Th$, then $\n{m'}_{L^2(\tau,2\tau)}\le Cl^{-1/2}\tau^{-1}X_1$.}

\emph{Proof.} Let $g=wH$. By \eqref{K:two} and since $T^*g=0$,
\[
 m'=-il\langle W^b,Ug\rangle_I+\nu\,O\bigl(|W^{b\prime}(1)|+p|W^b(1)|\bigr)-il\langle c(\Phi^b+\Phi_c),g\rangle_I+\nu|n|l\,O(|G(1)|).
\]
$Ug\in H^1_0(I)$ and $\n{Ug}_{1,p}\la p^{-1/2}$. So the first term is at most $l(lp)^{-1/2}p^{-1/2}X$ in $L^2_t$. On a block integrate by parts once more: $ilt\langle W^b,Ug\rangle=\langle JW^b,Ug/U'\rangle+\langle W^b,(Ug/U')'\rangle$, up to signs. The first is at most $(lp)^{-1/2}p^{-1/2}pX$ in $L^2_t$. The second is bounded like $m$, by $p^{1/2}P^{-1}X$. Next, $W^{b\prime}(1)=JW^b(1)-iltU'W^b(1)$, and $\n{Y(1)}_{L^2_t}\la(\Th/\nu)^{1/4}\Yn(Y)$. This gives $\nu^{3/4}\Th^{1/4}(p+l\Th)X=h^{3/2}\Th^{-1/2}(p+l\Th)X\le2(h/\Th)^{1/2}X$. This is at most $2(\Th p)^{-1/2}X$ and at most $2l^{-1/2}\Th^{-1}X$, by \eqref{K:par}. In the third term use $\n{\Phi^b}_{L^2_tL^2}$ and, on a block, $\n{lt\Phi^b}_{L^2_tL^2}$, and \eqref{K:lay}. The last is at most $\nu|n|l(\Th/\nu)^{1/4}p^{-2}\mathsf O\le(h/\Th)^{1/2}|n|l\,p^{-3}\mathsf O$. $\square$

By interpolation $\n{A\hat m}\la h^{-1}\n m+\nu^{-1/2}(\n m\n{m'})^{1/2}$. So $\rho$ costs at most
\[
 \nu(\Th/\nu)^{1/4}p^{-2}\bigl(\n{W^b(1)}_{L^2_t}+\n{A\hat m}\bigr)\la p^{-2}\bigl(h+h^{1/2}p^{-1/2}\bigr)X_1 .
\]
The source $\nu nl\kp^{-4}JW_c$ is $(\nu O(p^{-2})W_c)'$ plus $\nu(1+lt)\,O(p^{-2})W_c$, and its wall value is added to $\rho$. It costs $\nu^{1/2}p^{-2}(1+l\Th h)\n{A^{1/2}\hat m}$, and $\n{A^{1/2}\hat m}\la h^{-1/2}\n m+\nu^{-1/4}\n m^{3/4}\n{m'}^{1/4}$, so at most $p^{-5/2}X_1$. Altogether $\mathsf O\le C\sg(d+X)+C\mathsf O/p$, as claimed in Section 5. $\square$

\emph{Theorem 1 (i), first and third bound.} $a'=\e^{iltU}G$, $a''=\e^{iltU}JG$, $\nu^{1/2}\n{JG}_{L^2_tL^2}\le C(1+\nu^{1/2}l\Th^{3/2})\Yn(G)$, and $\nu^{1/2}l\Th^{3/2}=l\Th h$. The bound of $|a|_\infty$ is interpolation. For $lt\le p$ the factor $\sg$ in (i) may be replaced by $1+|n|t/p$: the source $n\kp^{-2}J\Phi$ is then bounded in $L^1_tL^2$ by $p^{-2}(|n|t/p)d$, by (ii) and \eqref{K:phb}, and the viscous terms do not contain $|n|/l$.

\emph{The sup norm of $a'$.} Write $G=G_1+G_2$. $G_1$ has the data of $G$ and the source $-2in\kp^{-2}\Psi$, with the homogeneous Robin condition. $G_2$ has all other sources. Let $G_1^{\mathbb R}$ be the solution on $\mathbb R$ with the same source, which is in $H^1(\mathbb R)$. Lemma 2 for $JG_1^{\mathbb R}$ on $(0,t)$, with the costs of $lt\Psi$ and $\Psi'$ as for $K''$, gives $\Yn(JG_1^{\mathbb R})\la p^{-2}P\sg d$. So $|G_1^{\mathbb R}|_\infty\la p^{-2}P^{1/2}\sg d$. The difference $G_1-G_1^{\mathbb R}$ has no source, and the Robin condition with $\rho_1=-[JG_1^{\mathbb R}-(s+2iltU')G_1^{\mathbb R}](t,1)$. By Kato's inequality $|G_1-G^{\mathbb R}_1|$ is a subsolution of the heat equation with the flux $|\rho_1|$, since $iltU'(1)$ is imaginary. So it is at most $C\int_0^t(\nu/(t-s))^{1/2}|\rho_1(s)|ds$. The second part of $\rho_1$ gives $(\nu t)^{1/2}lt\sup|G_1^{\mathbb R}|_\infty\le C\sup|G^{\mathbb R}_1|_\infty$. For the first, $\n{JG_1^{\mathbb R}(1)}_{L^4_t}\la\nu^{-1/4}\Yn(JG_1^{\mathbb R})$ and Hölder's inequality give $(\nu t)^{1/4}p^{-2}P\sg d\le Cp^{-2}P^{1/2}\sg d$, because $(\nu t)^{1/2}P\le C$.

For $G_2$ the same inequality is used directly. The source $n\kp^{-2}[mH+\Phi_c'+iltU'\Phi_c]$ contributes at most $|n|p^{-2}\int_0^t(|m|+|\Phi_c'|_\infty+lt|\Phi_c|_\infty)ds\la p^{-2}\sg P^{1/2}d$, by \eqref{K:phb}, Lemma 9 and \eqref{K:lay} on $(0,t)$. The remaining terms have the factor $\nu$ and are smaller. In $\nu p^{-2}W_c'$ use $\nu\int|\pa_rK_{t-s}|\,|W_c|$ with the heat kernel $K$ and $\n{W_c}_{L^4_tL^\infty}\la\nu^{-1/2}\n m^{1/4}\n{m'}^{3/4}+\dots$.

\emph{The weighted bound.} Let $\phi_q=\min(1,q\vs)$, smoothed. $G_1^{\mathbb R}$ is done. For $Y=G_1-G_1^{\mathbb R}$ and $Y=G_2$ put $z=\phi_qJY$. Then $z(t,1)=0$, and $\Dt_Sz=\phi_qJ(\text{source of }Y)+\nu(\dots)$. The commutator with $\phi_q$ is $\nu[2(\phi_q'JY)'-\phi_q''JY+\dots]$. By (c), and since $\n z_{L^2(\vs<2/q)}\la q^{-1}\n{z'}$, it costs $\nu^{1/2}q\n{JY}_{L^2_tL^2}\la q\Yn(Y)\la qp^{-2}\sg d$. The commutator $\nu[J,S]Y$ with one more $J$ costs on $(0,t)$ at most $lt\,p^{-2}\sg d$. The sources: $mH$ gives $|m|p^{1/2}+|ltm|p^{-1/2}$ in $L^1(0,t)$, hence $P/l$. $\phi_q\Phi_c''$ gives $q\,\Th^{1/2}\n{\vs\Phi_c''}_{L^2_tL^2}\la q/l$. $lt\Phi_c'$ and $l^2t^2\Phi_c$ give $lt/l$ as in Lemma 6. These numbers are multiplied by $|n|p^{-2}$. $\square$

\psec{K}{7}{The layer once more}

\textbf{Lemma 9.} \emph{$|\Phi_c'(t,\cdot)|_\infty\le CP^{-1/2}d$ and $|\Phi_c(t,\cdot)|_\infty\le ChP^{-1/2}d$.}

\emph{Proof.} Let $m=\sum_jm_j$ with a smooth partition of unity into the block $t\la p/l$ and the blocks $t\simeq\tau_j$. By Lemma 5 $|S'_\om|\le C$. For $t\simeq\tau_j$ we get $|\Phi_{c,j}'|\la\int|\hat m_j|d\om\la(\n{m_j}\n{m_j'})^{1/2}\la(l\tau_j)^{-1/2}d$, by \eqref{K:phb} and Lemma 8. For $p\delta\ge1$ there is one block, and $(\n m\n{m'})^{1/2}\la p^{-1/2}d$. Let $t\ge4\tau_j$. Split the integral over $\om$ smoothly at $|\om|\simeq1/t$, and integrate by parts once in the outer part. With $\sup|\hat m_j|\la\int|m_j|\la p^{1/2}l^{-1}d$ and the last statement of Lemma 5,
\[
 |\Phi_{c,j}'(t)|\la\frac{p^{1/2}}{lt}\Bigl(1+\log\frac t{\tau_j}\Bigr)d+\frac{\tau_j}t(l\tau_j)^{-1/2}d .
\]
The sum over $\tau_j\le t$ is at most $C(lt)^{-1/2}d$. For $\Phi_c$ replace $S'_\om$ by $S_\om$, which has the additional factor $A^{-1}\le h$ in Lemma 5, also after one derivative in $\om$. $\square$

\emph{Theorem 1 (iv).} \eqref{K:lay} holds on a time block $(\tau,2\tau)$ with $\min(l^{-1/2},(\tau/p)^{1/2})$ in place of $\mathsf m$, since $\Phi_c$ depends on $m$ for earlier times only. For $j=2,3$ use $\n{\pa_r^j\Phi_c}\la\n{A^{j-3/2}\hat m}$, $\n{m_j}\la p^{1/2}l^{-1}\tau^{-1/2}d$ and Lemma 8 on the block. This gives $\nu^{-1/4}\n m^{3/4}\n{m'}^{1/4}$ and $\nu^{-3/4}\n m^{1/4}\n{m'}^{3/4}$. They are at most $(l\tau/p)^{1/8}$ times the sum of the two terms in (P4). For an earlier block $\tau\le T/4$ work in $L^2_t(T,2T)$. Divide by $T$ and use Plancherel's theorem, so that $t$ becomes $\pa_\om$:
\[
 \n{\pa_r^j\Phi_{c,\tau}}_{L^2((T,2T);L^2)}\le T^{-1}\n{\pa_\om(\hat m_\tau\,\pa_r^jS_\om)}_{L^2(|\om|\ge1/T)}+\n{\hat m_\tau\,\pa_r^jS_\om}_{L^2(|\om|\le1/T)} .
\]
The last term gives the second term of (P4), since $|\hat m_\tau|\la p^{1/2}l^{-1}d$. If $\pa_\om$ falls on $S_\om$, $1/T\le|\om|\le1/\tau$, we get $T^{-1}p^{1/2}l^{-1}d\,(\int\om^{-2}(\om/\nu)^{j-3/2}d\om)^{1/2}$. This is the second term again for $j=2$, and at most the first for $j=3$. In all other cases we get $(\tau/T)\n{A^{j-3/2}\hat m_\tau}$, and the sum over $\tau$ is dominated by $\tau\simeq T$. $\square$

\psec{K}{8}{Comparison with the inviscid solution}

\textbf{The limit.} For $\nu=0$ there is no layer, and $W^\fl,\Phi^\fl,a^\fl$ satisfy the bounds above without envelope. $a^\fl-a(0)=-2in\kp^{-2}K^\fl$. From $\e^{ilsU}\Phi=(ilsU')^{-1}[\pa_r(\e^{ilsU}\Phi)-\e^{ilsU}\Phi']$,
\begin{equation}\label{K:late}
 \int_t^{t'}\e^{ilsU}\Phi^\fl ds=\int_t^{t'}\e^{ilsU}\frac{\Psi^\fl+m^\fl H-\Phi^{\fl\prime}}{ilsU'}\,ds,
\end{equation}
and by \eqref{K:du} and $\n{\Phi^{\fl\prime}}\la d/(ls)$ this is at most $Cd/(l\cdot lt)$. With $\n K\la d/(lp)$ we get $\n{K^\fl(t)-K^\infty}\le Cd/(lP)$, and this is the last claim in (v).

\textbf{Late sources.} Let $f=f(t,r)$ on $I$ with $f(t,1)=0$, $\n{f'}\le d/P$, $Jf=\psi+\mu H$, $\psi\in H^1_0(I)$, $\n\psi_{L^2_tH^1_p}\le(p/l)^{1/2}d$, $|\mu|\le p^{1/2}P^{-1}d$. Let $p\delta\le1$, so $h=\delta$ and $l\Th=1/h$. Then the source $l(t/\Th)^3f$ costs at most $Chd$. To see this write $lf=(itU')^{-1}(\psi+\mu H-f')$ and use (b), Lemma 3(i) and (a): each part costs at most $Cd/(l\Th)$. If $p\delta\ge1$, the second claim of (v) is contained in (i). So let $p\delta\le1$.

\textbf{The difference.} Let $W_E=EW^\fl$, $\Omega_E=E\e^{-iltU}a^\fl$. The function $E$ is chosen such that
\[
 \Dt W_E=-ilcE\Phi^\fl1_I+R_E,\qquad\text{cost}(R_E)\le Chp\,d,
\]
because $R_E$ contains only $\nu lt\,(Ea_W)'$, $\nu(Ea_W)''$ and $\nu p^2Ea_W$ with $a_W=\e^{iltU}W^\fl$, $\n{a_W'}\la pd$, and the costs are $\nu l\Th^2p$, $(\nu\Th)^{1/2}p$ and $\nu\Th p^2$. We have
\[
 \Phi^b-E\Phi^\fl=T_I^{-1}(W^b-W_E)-T_I^{-1}(2E'\Phi^{\fl\prime}+(E''+b_1E')\Phi^\fl),
\]
and $E'=(t/\Th)^3O(1)$. So the last term is a late source as above. The viscous coupling $-2\nu nlT\Omega$ is not small. Its main part is $2\nu nl\,l^2t^2U'^2\Omega_E$, and it produces in $W^b$ the term
\[
 W_v=\tfrac23\nu nl\,l^2U'^2t^3\Omega_E=(t/\Th)^3\,O(nl)\,\Omega_E ,
\]
which has the size $d/p$. The rest of the coupling costs $C|n|l\,h\,(p^{-2}\sg d+\Delta)$, because $T\Omega+l^2t^2U'^2\Omega=G'-2iltU'G+\dots$ is estimated by $\Yn(G)$ and only $l^2t^2U'^2(\Omega-\Omega_E)$ needs $\Delta$, where $h\Delta=\n{\Omega-\Omega_E}$ in $L^\infty_tL^2$. In $\Dt W_v$ the remainder is $l(t/\Th)^3O(1)E\Phi^\fl$, a late source, and terms that cost $Chd$. The potential of $W_v$ is also $(t/\Th)^3$ times a function $f=T_I^{-1}(O(nl)\Omega_E)$ with the properties above, because $|n|l\,\n{J\Omega_E}\la|n|l\,p^{-2}\sg d\le2d$. Finally $\Phi_c$ as a source in the equation of $W^b$: by (d) and Lemma 3(ii) its two parts cost $Cw\lo^3X\le Chd$, because $w\le h(hp)^{1/2}$. So with Lemma 2, and with the curvature term of $W^b-W_E-W_v$ absorbed as before,
\[
 \Yn(W^b-W_E-W_v)\le Ch\,(p\,d+|n|l\,\Delta) .
\]
In the equation of $\Omega-\Omega_E$ the sources are $n\kp^{-2}$ times $T_I^{-1}(W^b-W_E-W_v)$, late sources (without the factor $l$) and $\Phi_c$. They cost $|n|p^{-2}$ times $(lp)^{-1}h(pd+|n|l\Delta)$, $hd/l$ and $w\lo^3d/l$. The viscous remainder costs $(\nu l\Th^2+(\nu\Th)^{1/2})\,p^{-2}\sg d\la hp^{-2}\sg d$, the coupling at most $h^{3/2}p^{-5/2}d$. Hence $\Delta\le Cp^{-2}\sg d+Cn^2p^{-3}\Delta$, and $\Delta\le Cp^{-2}\sg d$ for $p\ge C_0$. $\square$

\psec{K}{9}{The pipe}

\textbf{High frequencies.} Let $\hh$ vanish for $r<r_0$. In $r<r_0/2$ all estimates above hold with the additional factor $\e^{-cp}$: conjugate with $\e^{\eps p\varphi(r)}$, where $\varphi=1$ for $r<r_0/2$, $\varphi=0$ for $r>\frac34r_0$, $\eps$ small. This changes $T$ by terms of relative size $\eps$. Let $\chi=1$ for $r>r_0/4$, $\chi=0$ for $r<r_0/8$, and let $P$ be the field in the pipe with the scalars $\chi\Phi$, $\chi\Omega$. It is solenoidal and no-slip, and $P(0)=\hh$ because $\Phi(0)$, $\Omega(0)$ vanish for $r<r_0$. So (P1)--(P4) hold for $P$, and (P7) holds trivially.

\textbf{Lemma 10.} \emph{Let $v$ be the exact solution in the pipe. There are $B,b$ that depend only on $r_0$, with $N_*(v-P)\le C\nu^{-B}p^b\e^{-cp}d$.}

\emph{Proof.} The data of $v-P$ vanish. Its sources are
\begin{gather*}
 [T,\chi]\zeta+il\bigl[U,[T,\chi]\bigr]\Phi-\nu\bigl(T[T,\chi]\Phi+[T,\chi]W\bigr)+2\nu nl\,[T,\chi]\Omega,\qquad-\nu[S,\chi]\Omega-2\nu nl\kp^{-4}[T,\chi]\Phi,
\end{gather*}
where $\zeta=(\pa_t+ilU)\Phi$, and $T\zeta=\nu TW-ilc\Phi-2\nu nlT\Omega+il[T,U]\Phi$. They are supported in $r_0/8<r<r_0/4$. By the weighted estimates they are at most $C\nu^{-B}p^b\e^{-cp}d$ in $L^2_tL^2$, since $\nu^{1/2}W'$ is controlled by the energy. For every $p$ such sources cost at most $C\nu^{-1/2}p^2$ times this norm in $N_0$ \pP{Lemmas 14.4, 19.1}. For the part of $N_*$ that contains $\pa_r\Omega_{v-P}$, $p\le\nu^{-1/3}$, the energy identity of the toroidal equation loses one more factor $\nu^{-1/2}$. $\square$

For $p\ge C_1\log(1/\nu)$ with $cC_1\ge2B+2$ the right side is at most $C\nu\,\e^{-cp/4}d$. This is (P5), and it can be summed over the modes. We do not claim the pointwise bounds (P1)--(P4) for the exact solution $v$. The inviscid amplitude $a^\fl$ in (P6) is that of the half-line, multiplied by $\chi$. That it differs from the amplitude of the pipe by $\e^{-cp}p^b$ \emph{uniformly in time} needs a scattering estimate in the pipe, not an energy estimate. See \prt{Kp}, Section 5.

\suppart{Kp}{K$'$}{One mode: low frequencies}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\Dt}{}\renewcommand{\Dt}{\mathcal D}
\providecommand{\Th}{}\renewcommand{\Th}{\Theta}
\providecommand{\Yn}{}\renewcommand{\Yn}{\mathcal Y}
\providecommand{\lo}{}\renewcommand{\lo}{\mathsf L}
\providecommand{\sg}{}\renewcommand{\sg}{\sigma}
\providecommand{\fl}{}\renewcommand{\fl}{\flat}
\providecommand{\N}{}\renewcommand{\N}[1]{|#1|_s}
\providecommand{\JJ}{}\renewcommand{\JJ}{\mathcal J}
\providecommand{\LL}{}\renewcommand{\LL}{\mathcal L}
\providecommand{\dt}{}\renewcommand{\dt}{\widetilde}
\providecommand{\Hm}{}\renewcommand{\Hm}{H^{-1}_p(I)}
\providecommand{\om}{}\renewcommand{\om}{\omega}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\psec{Kp}{1}{Result}

We use the notation of \prt{K}, Section 1: a mode $(n,l)$, $l>0$, $U=1-r^2$, $\kp^2=n^2+l^2r^2$, $k=\kp/r$, $p=(1+n^2+l^2)^{1/2}$, $c=4n^2/\kp^2$, $T=\pa_r^2+b_1\pa_r-k^2$ with $rb_1=1-2l^2r^2/\kp^2$, $\lam=\nu^{1/3}$. In Sections 2--5 we assume $n\ne0$. The modes with $n=0$ are treated in Section 6. Now $0<r<1$, and $T^{-1}$ is the inverse that is regular at the axis and vanishes at $r=1$. Put
\[
 D=r\pa_r,\qquad\N g=\n{r^{\frac12-s}g}_{L^2(0,1)},\quad s=\tfrac9{10},\qquad\JJ(g)=\N{\kp(g',kg)},\qquad C_p=Cp^{C}.
\]
These are the norms $\n\cdot_s$, $J$ of \pP{Section 14}. Let $v$ be the flat solution whose datum is one mode of a solenoidal no-slip field $\hh\in H^2$, $\hh=0$ for $r<r_0$, and let $d$ be the number of \prt{K}. In particular $\N{W(0)}+\N{DW(0)}\le C_pd$.

\textbf{Theorem 1.} \emph{There are $C,c_1,\nu_0>0$ that depend only on $r_0$ and the axial period, and for every mode with $l\ne0$ and $\nu\le\nu_0$ a solenoidal no-slip field $P$ with $P(0)=\hh$, such that {\rm(P1)--(P4)}, {\rm(P6)} hold in $r\ge r_0/8$ with the constant $C$, {\rm(P7)} holds in $r\le r_0/8$ with the constant $C\e^{-c_1p}$, and $N_*(v-P)\le C\lam\,\e^{-c_1p}d$. The factor $(P/p)^{1/8}$ and the logarithms in} (P4) \emph{are those of {\rm\prt{K}, Theorem 1 (iv)}.}

So all packet bounds used in \prt{D} are proved.

\textbf{Construction.} Let $C_0$ be the constant of \prt{K}. Let first $n\ne0$. For $p<C_0$ there are finitely many modes, but the seed is an arbitrary element of $H^2$, and a compactness argument in the seed is not enough for a bound that is uniform in time and $\nu$. We approximate $v$ by the inviscid solution with the viscous envelope, as in \prt{A}, Section 4. What is new is that one derivative of $W(0)$ is sufficient. For $p\ge C_0$ the main part is the field $\chi(\Phi_h,\Omega_h)$ of \prt{K}, Section 9, that is, the solution on the half-line, cut off near the axis. The same construction is applied to the rest, which is $O(\e^{-cp})$. There all constants may be of the form $C_p$. $P$ is never the exact solution.

\psec{Kp}{2}{Two facts about the inviscid equation}

Let $(\pa_t+ilU)W=F$ with $W(0)=0$ or $F=0$. For functions of $(t,r)$ the norms $L^2_t$ refer to $t\ge0$ or to $t\in\mathbb R$. Let $H$ be regular at the axis, $TH=0$, $H(1)=1$.

\textbf{Lemma 2.} \emph{(i) $\n{\JJ(T^{-1}\e^{-iltU}g)}_{L^2_t}\le C_p\N g$, and $\n{\int_0^1\e^{-iltU}g\psi\,dr}_{L^2_t}\le C\N g\sup|r^{s-1}\psi|$.}

\emph{(ii) $\sup_t\N{\int_0^t\e^{ilt'U}F\,dt'}\le C_p\n{\JJ(F)}_{L^2_t}$ if $F(t,1)=0$, and $\sup_t\N{\int_0^t\e^{ilt'U}\mu\,\psi\,dt'}\le C\n\mu_{L^2_t}\sup|r^{-s}\psi|$.}

\emph{(iii) $\n{\JJ(T^{-1}W)}_{L^2_t}\le C_p\n\mu_{L^2_t}$ for $F=\mu(t)cH$, $W(0)=0$.}

\emph{Proof.} In the variable $y^2$ Plancherel's theorem gives $\int|\int_0^1\e^{ilty^2}g(y)\psi(y)dy|^2dt=\frac\pi l\int|g\psi|^2\frac{dy}y$. This is the second claim in (i). For the first take $\psi$ from the kernel $G$ of $T^{-1}$ and integrate over $r$. Since $|(\pa_r,k)G(r,y)|\le C_p\frac yr\bigl(\frac{r_<}{r_>}\bigr)^{|n|}$, we have $\int\kp^2r^{1-2s}|(\pa_r,k)G(r,y)|^2dr\le C_py^{2-2s}$. The first claim in (ii) is the dual statement, and the second is Plancherel's theorem. For (iii) let $u$ be the Fourier transform of $T^{-1}W$ in time, $Tu=\hat\mu\,cH/(il(U-z))$, $z\in\mathbb R+i0$. An integration in $r$ gives $u'(r)=u'(1)+\mathsf b(1)\log(-z)-\mathsf b(r)\log(U(r)-z)+O(|\hat\mu|)$ near the wall with a smooth $\mathsf b$, and by Green's formula $u'(1)=-\mathsf b(1)\log(-z)+O(|\hat\mu|)$. So the logarithms of $z$ cancel, and $u'$ is bounded in $L^2(dr)$ uniformly in $z$. At the axis $cH=O(r^{|n|})$ is enough. $\square$

\textbf{Lemma 3.} \emph{Let $f(t,1)=0$, $(\pa_t+ilU)W+ilcT^{-1}W=lf$, $W(0)=0$. Then $\n{\JJ(T^{-1}W)}_{L^2_t}\le C\n{\JJ(f)}_{L^2_t}$ with $C$ independent of the mode. The same is true without the term $ilcT^{-1}W$.}

\emph{Proof.} For the equation with $-\nu T$ and $W(t,1)=0$ these are the bounds \pP{Proposition 14.6 and (14.11)} on the Fourier line, and Plancherel's theorem. The constants do not depend on $\nu$. Let $\nu\to0$ on bounded time intervals. $\square$

Lemma 3 contains all the spectral information that is needed. It replaces the absorption of the curvature term in \prt{K}, which requires $p\ge C_0$.

\psec{Kp}{3}{One derivative}

Let $W$, $\Phi=T^{-1}W$ solve
\begin{equation}\label{Kp:inv}
 (\pa_t+ilU)W+ilc\,\Phi=-ilS,\qquad S(t,1)=0 .
\end{equation}
In the first application $S=0$. Put $\pa=\pa_t+il$, so $\pa_t+ilU=\pa-ilr^2$, and
\[
 Z=\tfrac12D-t\pa,\qquad W_1=ZW,\quad\Phi_1=Z\Phi-\Phi,\quad\beta=\tfrac12\Phi'(t,1),\quad\Psi=\Phi_1-\beta H,\quad u=ilt\Phi .
\]
We have $[Z,\pa-ilr^2]=\pa-ilr^2$ and $[\frac12D,T]=-T+T'$ with $T'=-l^2(1+2n^2\kp^{-4}D)$. Hence
\begin{equation}\label{Kp:one}
 (\pa-ilr^2)W_1=-il\bigl(c\,\Phi_1+\tfrac12(Dc)\Phi+ZS-S\bigr),\qquad T\Phi_1=W_1-T'\Phi,\qquad\Psi(t,1)=0 .
\end{equation}
Let $\delta_0=\N{W(0)}+\N{DW(0)}+\n S_*$, where $\n S_*=\n{\JJ(S)}_{L^2_t}+\n{\JJ(ZS)}_{L^2_t}+\n{lt\,r^{-1}S}_{L^2_t}+\sup_t(1+lt)\N S$. We assume that $S$ vanishes near the wall. The norms in $r$ are always those of $\N\cdot$.

\textbf{Lemma 4.} \emph{Let $f=\e^{iltU}W$ and $K(t)=\int_0^t\e^{ilt'U}\Phi\,dt'$. Then, with the factor $C_p\delta_0$ on the right side,}
\begin{gather}
 \n{\JJ(\Phi)}_{L^2_t}+\n{\JJ(\Psi)}_{L^2_t}+\n\beta_{L^2_t}\le1,\qquad\N f+\N{Df}+(1+lt)\bigl(\N{D\Phi}+\N{\kp\Phi}+|\beta|\bigr)\le1,\label{Kp:a1}\\
 \n{lt\,r\,\Phi}_{L^2_t}\le1,\qquad\N K+\N{DK}+(1+lt)^{-1}\N{D^2K}+(1+lt)^{-2}\N{D^3K}\le1,\label{Kp:a2}\\
 (1+lt)\,\N{r^2(K(t)-K^\infty)}\le1,\qquad\n{t\,\pa_t\beta}_{L^2_t}\le1\ \text{ for }|n|\ge2 .\label{Kp:a3}
\end{gather}
\emph{Proof.} \emph{The $L^2_t$ bounds.} $T^{-1}$ of the free solution $\e^{-iltU}W(0)$ satisfies the bound by Lemma 2(i). The rest of $\Phi$ has the source $f=-i(c\Phi^{\rm free}+S)$ in Lemma 3. Green's formula gives $2\beta=\langle W,g\rangle$, where $g=O(r^{|n|+1})$, $g(1)=1$. For the free part use Lemma 2(i). For the rest we need $\int q(r)(U-z)^{-1}dr$ with $q=(c\hat\Phi+\hat S)g$. This is the Hilbert transform in $r^2$ of an $H^1$ function that vanishes at both ends, so it is bounded by $\JJ(\hat\Phi)+\JJ(\hat S)$. Now $\Psi=T^{-1}(W_1-T'\Phi)$. By \eqref{Kp:one} $W_1$ consists of the free solution with the datum $\frac12DW(0)$ and of the responses to $c\beta H$, $\frac12(Dc)\Phi$, $ZS-S$ and $c\Psi$. For the first use Lemma 2(i), for the second Lemma 2(iii), for the next two the second part of Lemma 3. Then the term $c\Psi$ is included by the first part of Lemma 3.

\emph{The bounds for all $t$.} $f$ and $\e^{iltU}W_1$ are bounded by Lemma 2(ii). From $t\pa W=\frac12DW-W_1$ and \eqref{Kp:inv}
\begin{equation}\label{Kp:uu}
 iltr^2W=\tfrac12DW-W_1+cu+iltS,\qquad\bigl(T-cr^{-2}\bigr)u=r^{-2}\bigl(\tfrac12DW-W_1+iltS\bigr),\quad u(t,1)=0 .
\end{equation}
The operator $-T+cr^{-2}$ is coercive for the measure $r^{3-2s}dr$, because $(1-s+\vartheta)^2<\kp^2$ for $\vartheta=l^2r^2/\kp^2$ and $s=\frac9{10}$. So $\N{Du}+\N{\kp u}\le C_p(\N W+\N{W_1}+\dots)$. Moreover $\frac12Df=\e^{iltU}(\frac12DW-iltr^2W)=\e^{iltU}(W_1-cu-iltS)$. For $\beta$ insert \eqref{Kp:uu} into $2\beta=\langle W,g\rangle$, with $r^{-2}g$ bounded, and integrate by parts.

\emph{\eqref{Kp:a2}.} Let $F_0=t\pa\Phi=\frac12D\Phi-\Phi-\Phi_1$. It vanishes at $r=1$, and $r^{-1}F_0\in L^2_t$ by the first step. By \eqref{Kp:inv} $TF_0=t\pa W=r^2Tu-cu-iltS$, so $(T-cr^{-2})u=r^{-2}(TF_0+iltS)$. Pair this with $w$, where $(T-cr^{-2})w=g$, $w(1)=0$, and integrate by parts twice. Here $w$ has the size $r^2g$, and the exponents of $T-cr^{-2}$ at the axis are $\pm(n^2+4)^{1/2}$. So $u$ has the size $r^{-2}F_0$, and $\n{ru}_{L^2_t}\le C_p\delta_0$. For $K$ we use the identity
\begin{equation}\label{Kp:id}
 \tfrac12D(\e^{iltU}\Phi)=\e^{iltU}Z\Phi+t\,\pa_t(\e^{iltU}\Phi),\qquad\text{so}\qquad\tfrac12DK=\int_0^t\e^{ilt'U}(\Psi+\beta H)\,dt'+t\,\e^{iltU}\Phi .
\end{equation}
Lemma 2(ii) bounds the integral, and \eqref{Kp:a1} the last term. One more $D$ costs at most $C_p(1+lt)$: it falls on $\Psi$, which costs $t^{1/2}\n{D\Psi}_{L^2_t}$, or gives the factor $ltr^2$. For the third one use that $D^2\Psi$ is bounded for all $t$.

\emph{\eqref{Kp:a3}.} \eqref{Kp:id} can also be written as $r^2\e^{iltU}\Phi=\frac il\bigl[t^{-1}\e^{iltU}(Z\Phi-\frac12D\Phi)+\pa_t(\e^{iltU}\Phi)\bigr]$. Integrate over $(t,\infty)$. Lemma 2(ii), with the weight $t^{-1}$, bounds the parts $\Phi$, $\Psi$, $\beta H$ of $Z\Phi$ by $C_p\delta_0/(lt)$, and $\N{D\Phi}\le C_p\delta_0/(1+lt)$ gives the same for the rest. Finally, $2\pa_t\beta=-il\langle UW+c\Phi+S,g\rangle$. Insert \eqref{Kp:uu} for $iltW$. Because $Ug$ vanishes at the wall, no boundary term appears. We get functionals of $W$, $W_1$, $u$, $iltS$ with the weight $r^{-2}Ug=O(r^{|n|-1})$. For $|n|\ge2$ they are in $L^2_t$ as in the first step. For $|n|=1$ the weight is too large at the axis, see \eqref{Kp:b1}. $\square$

The norms contain $D=r\pa_r$ and the weight $r^{\frac12-s}$. Near the axis they do not bound $\pa_rK$, and they say only $|\Phi|\le C_pr^{s}$. So the axis needs a separate statement.

\textbf{Lemma 5} (the axis). \emph{Let $S=0$, $W(0)=0$ for $r<r_0$, $d_p=C_p\e^{-c_1p}d$, and let $\n\cdot_R$ be the norm of $L^2((R,2R),dr/r)$. There is $r_1=r_1(r_0)$ such that for $r<2r_1$ we have $W=X+W^{\rm a}$, $\Phi=\Phi^X+\Phi^{\rm a}$ with the following bounds for $R\le r_1$. With $f^{\rm a}=\e^{iltU}W^{\rm a}$}
\begin{gather*}
 \textstyle\sum_{k\le2}\n{D^kf^{\rm a}}_R\le d_pR,\qquad\n{\Phi^{\rm a}}_R+\n{D\Phi^{\rm a}}_R\le d_pR(1+lt)^{-1},\qquad\n{\Phi^{\rm a}}_R\le d_pR^{-1}(1+lt)^{-2},\\
 |D^kX|+|D^k\Phi^X|\le r\,A(t)\ \ (k\le3),\qquad\n{(1+lt)A}_{L^2_t}+\sup_t(1+lt)A\le d_p .
\end{gather*}
The part $W^{\rm a}$ satisfies the bounds (b), (c) of \prt{A}, Lemma 2 for smooth seeds. In $X$ there is no phase: a derivative costs $1/r$ and no power of $t$.

\emph{Proof.} \emph{Splitting.} The solution exists for $t\in\mathbb R$, and Lemma 4 holds for $t<0$. The operator $\LL=U+cT^{-1}$ is bounded and symmetric in $L^2(r\,dr)$, because $T$ is symmetric for the measure $r\kp^{-2}dr$. Let $\rho$ be smooth, $\rho(z)=1$ for $z\ge1-(\frac12r_0)^2$, $\rho(z)=0$ for $z\le1-(\frac34r_0)^2$, and
\[
 W^{\rm a}=\rho(\LL)W,\qquad g_0=\rho(\LL)W(0)=\int\check\rho(\tau)\,W(-\tau/l)\,d\tau .
\]
Since $\rho(U)W(0)=0$ we may replace $W(t)$ in this integral by
\[ W(t)-\e^{-iltU}W(0)=-il\int_0^t\e^{-il(t-t')U}c\,\Phi\,dt' . \]
$\Phi$ has one derivative more than $DW$, and $\check\rho$ absorbs powers of $\tau$. So $\N{D^kg_0}\le C_pd$ for $k\le3$. For $r<\frac34r_0$ no rough term is present, and an iteration gives all derivatives, with $g_0=O(r^{|n|})$.

\emph{The part $X$.} Its frequencies satisfy $z\le1-(\frac12r_0)^2$, so $|U-z|\ge c$ for $r<\frac14r_0$. There $X=-k_r*(c\,\Phi^X)$ with a convolution in $t$, whose kernel decreases rapidly and is smooth in $r$. So $T\Phi^X=-k_r*(c\Phi^X)$, and elliptic regularity at the axis gives the bounds. If $r_1$ is small, $-T-c(U-z)^{-1}$ is coercive for $r<2r_1$ at these frequencies. So $\Phi^X$ in $r<r_1$ is controlled by its values for $r\simeq r_1$, and $A$ is an average in time of their norm. Now use \eqref{Kp:a2} for $\Phi$ and $\Phi^{\rm a}$.

\emph{Stronger weights.} For $m=|n|$ put $\mathsf E(g)=\n{r^{\frac12-s'}r^m\pa_r(r^{-m}g)}_{L^2(0,r_1)}$ with $s'=\frac{21}{10}$. Let $(U-z)T\Phi+c\Phi=f$, $f(1)=\Phi(1)=0$, $z\in\mathbb R\pm i0$. We claim
\begin{equation}\label{Kp:wt}
 \mathsf E(\Phi)\le C_p\bigl(\mathsf E(f)+\JJ(f)\bigr).
\end{equation}
This is \prt{A}, Lemma 1 (iii) with $a=m-s'$, with a constant that is explicit in the mode. Let $\omega=1-z$ and $r_c=|\omega|^{1/2}$. We may assume that $r_c$ is small. Subtract $\frac14f_1r^m$ near the axis, where $f=f_1r^m+\dots$ and $c(0)=4$. This changes $f$ by $O(C_p(r^2+r_c^2)r^m)$. Let $a(R)$ be the size of the rest of $\Phi$ on the ring $r\simeq R$, and $\delta$ the right side of \eqref{Kp:wt}. For $r\ge Mr_c$ the equation is
\[
 -T\Phi+\frac{c}{r^2-\omega}\Phi=\frac{f}{r^2-\omega},\qquad\kp^2+c>(\sigma-\vartheta)^2\quad\text{for }-1\le\sigma\le s',\ \vartheta=\tfrac{l^2r^2}{\kp^2}.
\]
The inequality follows from $\kp^2=m^2/(1-\vartheta)$, $c=4(1-\vartheta)$. It says that for large $M$ the operator is coercive in the spaces with the weight $r^{1-2\sigma}$. So $a(R)\le C\bigl[\frac{Mr_c}R\,a(Mr_c)+R^{s'}\delta\bigr]$ for $R\ge Mr_c$. For $r\le2M^2r_c$ cut $\Phi$ off and use Lemma 3 on the Fourier side with the weight $s=\frac9{10}$. This gives $a(Mr_c)\le CM^{-s}\bigl[a(M^2r_c)+C_Mr_c^{s'}\delta\bigr]$. For large $M$ both together give $a(Mr_c)\le C_Mr_c^{s'}\delta$. The rings $R<r_c$ follow from the regular equation there. This proves \eqref{Kp:wt}.

\emph{The part $W^{\rm a}$.} The proof of \prt{A}, Lemma 2 (b), (c) now applies. It uses $\N{D^kg_0}$ for $k\le3$, the fields $Z^k$ with $k\le3$, whose wall values are harmless because the frequencies of $W^{\rm a}$ stay away from those at the wall, the bounds with the weight $s$ from Lemma 3, and \eqref{Kp:wt}. One step is different. In \prt{A} the datum is turned into a source by a cutoff in time, which for $k=3$ needs one derivative more than $g_0$ has. Here we cut $Z^3W^{\rm a}$ at $t=1$ in $r$, near $\frac12r_0$. The inner part has all derivatives, and we proceed as in \prt{A}. For the outer part take the free solution. Its $\Phi$ is a multiple of $H$ near the axis, so Lemma 2(i) bounds it in $\mathsf E$ and $\JJ$, and $-c\,\Phi$ is an admissible source for the rest.

\emph{The factor $\e^{-c_1p}$.} Let $p\ge C_0$. On $r<\frac34r_0$ the solution $W$ is small in the norms of Lemma 4. This is proved in Section 5, if the weight and the cutoff of \prt{K}, Section 9 have their transition in $(\frac34r_0,\frac9{10}r_0)$. So $g_0$ is small there. For $r>\frac34r_0$ and the frequencies of $W^{\rm a}$ we have $-T\hat\Phi^{\rm a}+c(z-U)^{-1}\hat\Phi^{\rm a}=0$ with a positive potential. So $\Phi^{\rm a}$ and $g_0$ decay there like $\e^{-cp(r-\frac34r_0)}$ and are small, too. $\square$

\emph{The slope for $|n|=1$.} Under the assumptions of Lemma 5
\begin{equation}\label{Kp:b1}
 \n{t\,\pa_t\beta}_{L^2_t}\le C_pd .
\end{equation}
Cut the functional in the proof of \eqref{Kp:a3} at $r\simeq r_1$. The part with $r>r_1$ is as before. Near the axis $g=O(r^2)$, and $lt\,|X|$, $lt\,|\Phi^X|\le r\,lt\,A$. In $lt\langle UW^{\rm a},g\rangle$ we integrate by parts twice. The ring $R$ contributes $lt\,R^4\min(1,(ltR^2)^{-2})$, and the sum is $O((lt)^{-1}\log lt)$. The bound of $\n{\Phi^{\rm a}}_R$ gives $O((lt)^{-1})$ for the last term. The proof of Lemma 5 does not use \eqref{Kp:b1}.

\psec{Kp}{4}{The viscous packet}

In this section $C_p\le\nu^{-\kappa}$ with a small $\kappa$, that is $p\le\nu^{-\kappa_0}$. We take $W$, $\Phi$ as in Lemma 4, and
\[
 \hat\omega(t)=\hat\omega(0)-2in\kp^{-2}K(t),\qquad E=\exp(-\tfrac43\nu l^2r^2t^3),\qquad\Th=\lam^{-1}l^{-2/3} .
\]
Here $\hat\omega(0)=\Omega(0)$ has two derivatives. By Lemma 4 $\hat\omega$ satisfies the bounds of $K$, and $\hat\omega(t,1)=0$. Define $P$ by
\begin{equation}\label{Kp:pk}
 \Omega_P=\e^{-iltU}E\hat\omega,\quad W^b=EW+W_v,\quad W_v=\tfrac83\nu nl^3r^2t^3\Omega_P,\quad\Phi^b=T^{-1}W^b,\quad\Phi_P=\Phi^b+\Phi_c,
\end{equation}
where $\Phi_c$ is the layer of \prt{K}, Section 4 with the slope $-m$, $m=\Phi^{b\prime}(t,1)$. So $P$ is solenoidal and no-slip, and $P(0)=\hh$.

\textbf{Lemma 6.} \emph{Let $S=0$. Then $P$ satisfies {\rm(P1)--(P4)} and {\rm(P7)} with the constant $C_p$, and $N_*(v-P)\le C_p\lam d$.}

\emph{Proof.} \emph{The bounds for $P$.} They follow from Lemmas 4, 5. The factor $E$ and its derivatives $DE$, $D^2E$ are bounded. The bound for $|\mathbf a'|_\infty$ is interpolation between $\hat\omega'$ and $\hat\omega''$. As in the proof of \eqref{Kp:a1}, \eqref{Kp:a3}, \eqref{Kp:b1} we get $|m|\le C_pd/(1+lt)$ and $\n{t\,m'}_{L^2_t}\le C_pd$. These are the bounds used in \prt{K}, Lemmas 6, 8, 9, and those proofs concern a neighbourhood of the wall.

\emph{The costs.} In $N_0$ a source $q$ of the vorticity equation costs at most $C_p$ times

($\alpha$) $\int\n qdt+\n q_{L^2_t}$ (\prt{F}, Lemma 3); ($\beta$) $\n{\JJ(q)}_{L^2_t}$, if $q(t,1)=0$ \pP{Lemma 14.15}; ($\gamma$) $\nu^{-1/2}\n{(h_1,rh_2)}_{L^2_t}$ for $q=h_1'+h_2$.

For a toroidal source replace $\n q_{L^2_t}$ in ($\alpha$) by $\nu^{-1/6}\n q_{L^2_t}$ \pP{Lemmas 19.1, 19.3, 19.5}.

\emph{Late sources.} Let $\mathcal F$ be the set of functions $\varphi$ on $r\ge r_1$ with
\[
 ilt\,\varphi=\varphi_1+\varphi_2,\qquad\varphi_1=\varphi_1^0+\mu H,\qquad\n{\JJ(\varphi_1^0)}_{L^2_t}+\sup_t(1+lt)\bigl(\n{\varphi_2}+|\mu|\bigr)\le C_pd,\quad\varphi_1^0(t,1)=0 .
\]
A source $\nu t^3E\varphi$ with $\varphi\in\mathcal F$ costs at most $C_p\lam d$: $\nu t^2\varphi_1^0$ costs $\nu\Th^2$ by ($\beta$), and the rest is at most $C_p\nu t\,d$ and costs $\nu\Th^2+\nu^{5/6}\Th^{3/2}$ by ($\alpha$). \emph{We have $\Phi\in\mathcal F$.} Indeed $iltr^2\Phi=\frac12D\Phi-Z\Phi-\zeta$, $\zeta=t(\pa-ilr^2)\Phi$, and
\[
 T\zeta=-\bigl(c+4D+2+2rb_1\bigr)u,\qquad\zeta(t,1)=0 .
\]
At small $y$ the kernel of $T^{-1}$ has the weight $y^{|n|+1}$. So in $r\ge r_1$ we have $\n{\JJ(\zeta)}_{L^2_t}\le C_p\n{ru}_{L^2_t}\le C_pd$ by \eqref{Kp:a2}. \emph{Also $T^{-1}(ED\Phi)$, $T^{-1}(E\Phi)$ and $T^{-1}(r^2\Omega_P)$ belong to $\mathcal F$}: $iltT^{-1}(ED\Phi)=T^{-1}(EDu)$, and $ru\in L^2_t$ by \eqref{Kp:a2}. The second is similar. For the third
\[
 iltr^2\Omega_P=\tfrac12D\Omega_P-\tfrac12\e^{-iltU}D(E\hat\omega),
\]
where $\n{T^{-1}D\Omega_P}\le C_pd/(1+lt)$ because $D\hat\omega$ is bounded in $L^2$. By \eqref{Kp:id} $\e^{-iltU}DK$ is $2t\Phi$ plus the response to the sources $2\Psi$ and $2\beta H$ without curvature. So $T^{-1}$ of it is in $L^2_t$ with the norm $\JJ$ by Lemmas 2, 3 and \eqref{Kp:a2}. The factors $E$, $DE$ do not matter, since $T^{-1}(ET\varphi)=E\varphi-T^{-1}([T,E]\varphi)$.

\emph{The residual of $P$.} Since $E$ cancels the terms $4\nu l^2r^2t^2$, the residual in the vorticity equation is the sum of
\begin{enumerate}
\item $-\nu\,\e^{-iltU}\bigl[4iltr\pa_r+2ilt(1+rb_1)+T\bigr]g$ for $g=Ef$ and $g=\e^{iltU}W_v$, and $2\nu nl$ times the same with $g=E\hat\omega$. The terms with $t$ cost $\nu\Th^2$ by ($\alpha$). $T$ costs $\nu^{1/2}\Th^{1/2}$ by ($\gamma$), with $h_1=\nu g'$. One derivative of $g$ suffices.
\item $ilc\,(T^{-1}(EW)-E\Phi)=-ilc\,T^{-1}(2E'\Phi'+(E''+b_1E')\Phi)$ and $ilc\,T^{-1}W_v$. Here $E'$ and $W_v$ contain the factor $\nu t^3$, so these are late sources.
\item $\frac83\nu nl^3r^2t^3E\,\pa_t\hat\omega\,\e^{-iltU}$, which is a multiple of $\nu t^3E\Phi$: a late source.
\item $ilc\,\Phi_c$. It costs at most $C_p\lam^{9/8}\log^2(1/\nu)$ (\prt{A}, Lemma 3 (d)).
\end{enumerate}
In the toroidal equation we have the sources (1) with $g=E\hat\omega$, where $\nu\n{\hat\omega''}\le C_p\nu(1+lt)$, then $2in\kp^{-2}(\Phi^b-E\Phi)$, which is late, $2in\kp^{-2}\Phi_c$ as in (4), and $2\nu nl\kp^{-4}T(\Phi^b+\Phi_c)$. The last costs $\nu\Th$ and $\nu\n{W_c}_{L^1_tL^2}+\nu^{5/6}\n{W_c}_{L^2_tL^2}\le C_p\lam^{7/4}$.

\emph{The axis.} On a ring $R\le r_1$ the times extend to $\lam^{-1}R^{-2/3}$. For $W^{\rm a}$ the estimates are those of \prt{A}, Lemma 3 (e), and the cost is $\lam R^{1/6}$. The sources formed with $X$ and $\Phi^X$ are at most $\nu t^2r^3A(t)$, $\nu r^{-1}A(t)$ and $\nu t^3r^3A(t)$. The last one is the largest. It is smooth on the ring, and $tA\in L^2_t$. So by ($\beta$) it costs $\nu(\lam^{-1}R^{-2/3})^2R^{5/2}d_p=\lam R^{7/6}d_p$. All these cost less than $\lam R^{1/6}$.

\emph{The norm $N_*$.} For $T\ge1$ it allows $\n{\pa_r\Omega_{v-P}}_{L^2(T,2T)}\le C_p\lam\,(\lam^{-1/2}+T^{3/2}+T\lam^{-1/2})$. By the energy identity a toroidal source $\chi$ contributes $\nu^{-1/2}\int_0^{2T}\n\chi dt$, and $T^{1/2}\int_0^{2T}(\n{D\chi}+\n{\Omega})dt$ if $\chi(t,1)=0$. The first bound gives $\nu^{1/2}T^2\le\lam^{1/2}T$ for (1), since $T\le\Th$. The second gives $\nu T^{7/2}+\lam T^{3/2}$ for the late source, and $\nu T^{5/2}\le\lam^{1/2}T$ because $\lam T\le1$. For $\Phi_c$ see \prt{A}, Lemma 5. $\square$

\textbf{Lemma 7} (no resonance at the axis). \emph{Let $r<2r_1$. Then $P=P^{\rm a}+P^X$, where $P^{\rm a}$ satisfies the bounds of {\rm\prt{A}, Lemma 3} for smooth seeds with the constant $d_p$, and $|\Phi^X|+|T\Phi^X|+|\Omega^X|\le r\,A(t)$, also after three derivatives $D$, with $A$ as in Lemma 5. There is $M$ with the bounds of $\Phi^X$ and}
\[
 (\pa_t+ilU)M=\Phi^X+\Phi^\sharp,\qquad|\Phi^\sharp|\le d_p\,\nu(1+t)\,r .
\]
\emph{Proof.} Without viscosity the frequencies of $\Phi^X$ satisfy $z\le1-(\frac12r_0)^2$. So $M_0=\tilde k_r*\Phi^X$ satisfies $(\pa_t+ilU)M_0=\Phi^X$ for $r<\frac14r_0$, where $\tilde k_r$ is rapidly decreasing in $lt$ and smooth in $r$. Integrating, $\int_0^t\e^{ilt'U}\Phi^X=\e^{iltU}M_0(t)-M_0(0)$. So the contribution of $X$ to $\Omega$ is $-2in\kp^{-2}M_0$, which belongs to $P^X$, and $2in\kp^{-2}\e^{-iltU}M_0(0)$, which has a smooth amplitude and belongs to $P^{\rm a}$. With viscosity $\Phi^b-E\Phi$ is, for $r<2r_1$, the sum of terms formed from the values near the axis, which are treated in the same way, and of terms
\[
 \nu t^3\int_{y>4r_1}G(r,y)\,E(t,y)\,h(t,y)\,dy,\qquad h\in\{D\Phi,\ \Phi,\ y^2\Omega\}\ \text{with smooth coefficients}.
\]
Here $h$ consists of a part from $W^{\rm a}$, which is $O((1+lt)^{-2})$ after integration over $y$ and belongs to $P^{\rm a}$, and of a part whose frequencies stay away from $U(r)$, $r<2r_1$. For $h=y^2\Omega$ write the contribution of $\Phi^{\rm a}$ to $K$ as its limit for $t\to\infty$, which has the frequency $U(y)$ and belongs to the second part, and the rest, which is $O((1+lt)^{-1})$ and gains one more factor from the integration. Since $G(r,y)$ vanishes at $y=1$ and is smooth for $y>4r_1$, the integral of the second part is at most $C_pr\,(1+lt)^{-1}d$, and $(1+lt)$ times it is in $L^2_t$. So these terms belong to $\Phi^X$, because $\nu t^3E\le C$. In $M$ take $\tilde k_r*h$ in place of $h$, and $EM_0$. Then only the derivatives of $\nu t^3E$ and $E$ remain in $\Phi^\sharp$. They are $O(\nu t^2)$, and the other factor is $O((1+t)^{-1}r)$. $\square$

(For a seed in $H^2$ the integral of $h$ is not $O((1+t)^{-2})$, as it is for a smooth seed. This is why it is included in $M$.)

\psec{Kp}{5}{Frequencies $p\ge C_0$}

Let $\chi$, $P_h=\chi(\Phi_h,\Omega_h)$ be as in \prt{K}, Section 9, and $\chi\Phi_h^\fl$ the same for $\nu=0$. For $\nu=0$ the scalar $W^c=W-T(\chi\Phi^\fl_h)$ vanishes at $t=0$ and solves \eqref{Kp:inv} with
\begin{equation}\label{Kp:S}
 S=\tfrac1{il}[T,\chi]\zeta_h+\bigl[U,[T,\chi]\bigr]\Phi_h^\fl,\qquad\zeta_h=(\pa_t+ilU)\Phi_h^\fl,\quad T\zeta_h=il\bigl([T,U]-c\bigr)\Phi_h^\fl .
\end{equation}
$S$ is supported in $r_0/8<r<r_0/4$. The estimates of \prt{K}, Section 5, with the weight $\e^{cp}$ there, give $\n S_*\le C_p\e^{-cp}d$. For $ZS$ use $Z=\frac r2J-t(\pa_t+ilU)$, the bound of $J\Phi_h^\fl$ in $L^2_tH^1$, and $t\zeta_h=T^{-1}([T,U]-c)\,ilt\Phi_h^\fl$. So Lemma 4 bounds $W^c$ \emph{uniformly in time} by $C_p\e^{-cp}d$. Lemmas 5 and 7 are applied to $W$ itself, which is equal to $W^c$ for $r<r_0/8$, where also $P=P^c$. So \eqref{Kp:b1} holds for $W^c$ with this factor, too. In particular the scattered amplitude in the pipe is $\chi a_h^\infty+O(C_p\e^{-cp}d)$, with the rate \eqref{Kp:a3}. This is (P6), and it is the step that energy estimates do not give.

Let $p\le\nu^{-\kappa_0}$, and let $P^c$ be the field \eqref{Kp:pk} formed with $W^c$ and with the amplitude of $\Omega-\chi\Omega_h^\fl$. Put $P=P_h+P^c$. The new term in the residual is $-il(S^\nu-ES)$, where $S^\nu$ is \eqref{Kp:S} for $\nu>0$, and terms with the factor $\nu$ that cost $C_p\lam\e^{-cp}d$. By \prt{K}, Section 8 $\Phi_h-E\Phi_h^\fl$ consists, for $r<r_0/4$, of a part that is at most $C_p\lam\e^{-cp}d$ in $L^2_tH^1$, of late sources, and of the tail of the layer, which has the coefficient $\n{A^{-1}\hat m}\le C_p\nu^{1/2}\log^2(1/\nu)d$. So $N_*(v-P)\le C_p\lam\e^{-cp}d$.

For $p\ge\nu^{-\kappa_0}$ take $P=P_h$ and use \prt{K}, Lemma 10. This proves Theorem 1 for $n\ne0$, with $c_1=c/2$, since $C_p\e^{-cp/2}\le C$. $\square$

\psec{Kp}{6}{Modes with $n=0$}

Here $c=0$ and $\kp=lr$, and the equations for $\Phi$ and $\Omega$ are not coupled. The regular solutions of $T\varphi=0$ are $O(r^2)$, as for $|n|=2$. Lemma 3 and the coercivity in \eqref{Kp:uu} are not needed.

\emph{Small $p$.} Let $p<C_0$. Without viscosity $W=\e^{-iltU}W(0)$ with $W(0)=0$ for $r<r_0$. Since $\e^{-iltU}=(2iltr)^{-1}\pa_r\e^{-iltU}$, one integration by parts in $\Phi=T^{-1}W$ and in $2\beta=\langle W,g\rangle$ gives the bounds of $\Phi$, $D\Phi$, $\beta$ in \eqref{Kp:a1}. Plancherel's theorem gives those of $lt\,\Phi$ and $t\,\pa_t\beta$ in $L^2_t$, because $Ug$ vanishes at the wall. Here $f=W(0)$ is constant, and $\Psi=T^{-1}(\frac12\e^{-iltU}DW(0)+l^2\Phi)$. So \eqref{Kp:id} and Lemma 2, whose proof holds for $n=0$ and data on $r\ge r_0/8$, give the bounds of $K$ in $r\ge r_0/8$. For $r<r_0$ we have $W=0$, and $\Phi=A(t)H$ with $H=O(r^2)$, where $(1+lt)A$ is bounded and belongs to $L^2_t$. This is the part $X$ of Lemma 5. Define $P$ by \eqref{Kp:pk}, where now $W_v=0$. Only the residual (1) is left, and it costs $C\lam d$.

\emph{Large $p$.} Let $p\ge C_0$, and let $P$ have the scalars
\[
 \Omega_P=\chi\Omega_h,\qquad\Phi_P=T^{-1}(\chi W_h)+\Phi_c=\chi\Phi_h+\Phi^{\rm e}+\Phi_c,\qquad\Phi^{\rm e}=-T^{-1}\bigl([T,\chi]\Phi_h\bigr),
\]
where $\Phi_c$ is the layer that removes the slope of $\Phi^{\rm e}$. Then $P(0)=\hh$. The residual is $-\nu[T,\chi]W_h$ and a similar term for $\Omega_h$. It costs $C_p\lam\e^{-cp}d$ by \prt{K}, Section 5. The field $\Phi^{\rm e}$ depends on $\Phi_h$ at the same time and at $r_0/8<y<r_0/4$ only. So it has the same decay as $\Phi_h$, with the factor $C_p\e^{-cp}$. For its contribution to $K$ use the second part of Lemma 2(ii), with $\mu(t)=lt\,\Phi_h(t,y)$ for each $y$. The rate in (P6) follows since for $\nu=0$ and fixed $y$
\[
 \int_t^\infty\e^{ilt'U(r)}\Phi_h^\fl(t',y)\,dt'=\int_0^1G_h(y,z)W(0,z)\int_t^\infty\e^{ilt'(U(r)-U(z))}dt'\,dz
\]
is the part of $G_h(y,\cdot)W(0)$ with frequencies larger than $lt$ in the variable $r^2$. This function belongs to $H^1$ and vanishes at the wall. So its norm is at most $C_p\e^{-cp}d/(lt)$. $\square$

\suppart{XQ}{XQ}{Packets on rings near the axis}
\providecommand{\n}{}\renewcommand{\n}[1]{\lVert#1\rVert}
\providecommand{\pa}{}\renewcommand{\pa}{\partial}
\providecommand{\la}{}\renewcommand{\la}{\lesssim}
\providecommand{\lam}{}\renewcommand{\lam}{\lambda}
\providecommand{\kp}{}\renewcommand{\kp}{\kappa}
\providecommand{\vs}{}\renewcommand{\vs}{\varsigma}
\providecommand{\e}{}\renewcommand{\e}{\mathrm e}
\providecommand{\hh}{}\renewcommand{\hh}{\mathsf h}
\providecommand{\Dt}{}\renewcommand{\Dt}{\mathcal D}
\providecommand{\Th}{}\renewcommand{\Th}{\Theta}
\providecommand{\Yn}{}\renewcommand{\Yn}{\mathcal Y}
\providecommand{\lo}{}\renewcommand{\lo}{\mathsf L}
\providecommand{\sg}{}\renewcommand{\sg}{\sigma}
\providecommand{\fl}{}\renewcommand{\fl}{\flat}
\providecommand{\N}{}\renewcommand{\N}[1]{|#1|_s}
\providecommand{\JJ}{}\renewcommand{\JJ}{\mathcal J}
\providecommand{\LL}{}\renewcommand{\LL}{\mathcal L}
\providecommand{\dt}{}\renewcommand{\dt}{\widetilde}
\providecommand{\Hm}{}\renewcommand{\Hm}{H^{-1}_p(I)}
\providecommand{\om}{}\renewcommand{\om}{\omega}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\br}{}\renewcommand{\br}[1]{[#1]_\rho}
\providecommand{\ro}{}\renewcommand{\ro}{\rho}
\providecommand{\bk}{}\renewcommand{\bk}[2]{[#1]_{#2}}
\providecommand{\Nf}{}\renewcommand{\Nf}{N^\flat}
\providecommand{\Div}{}\renewcommand{\Div}{\operatorname{div}}
\providecommand{\curl}{}\renewcommand{\curl}{\operatorname{curl}}
\providecommand{\ka}{}\renewcommand{\ka}{\varkappa}
\psec{XQ}{1}{Setting and result}

Fix a mode $(n,l)$, $l>0$, of a solenoidal no-slip field $\hh\in H^2$, and let $W$, $\Omega$ be its scalars, $\Phi=T^{-1}W$ with $\Phi(1)=0$. Notation as in \prt{K}: $\kp^2=n^2+l^2r^2$, $k=\kp/r$, $c=4n^2/\kp^2$, $T=\pa_r^2+b_1\pa_r-k^2$, $m=r/\kp^2$, $b_1=m'/m$. In estimates $n$ stands for $\max(1,|n|)$.

\textbf{Cutting the seed.} Let $\sum_R\chi_R=1$ be a smooth dyadic partition of unity in $r$, $\chi_R$ supported in $(\frac R2,2R)$. For $R\le\frac1{16}$ let $\hh_R$ be the field with the scalars $(\chi_RW,\chi_R\Omega)-m_R(w_*,0)$, where $w_*$ is a fixed vorticity supported in $(\frac12,1)$ whose potential has the slope one at $r=1$, and $m_R$ is the slope of $T^{-1}(\chi_RW)$. So $\hh_R$ is solenoidal and no-slip. We cut the \emph{vorticity}. A cut of the velocity would not be solenoidal. By Green's formula $|m_R|\le C_p\e^{-cl}R^{n+1/2}\n{\chi_RW}$. So the sum of the terms with $w_*$, together with the rings $R>\frac1{16}$, is a seed whose $W$ and $\Omega$ vanish for $r<\frac1{32}$. For this seed \prt{K} and \prt{Kp} apply (see the remark in Section 8). From now on $R\le\frac1{16}$.

\textbf{Variables of a ring.} $r=Rx$, $l'=lR$, $t'=Rt$, $\nu'=\nu/R^3$, $v=R\,v^\circ(x)$. The mode solves the same system in a pipe of radius $A=1/R$, with $(n,l')$ and $\nu'$. Let $\delta_R$ be the number $d$ of \prt{K} for $v^\circ$,
\[
 \delta_R=\n{W^\circ}+p_R^{-1}\n{W^{\circ\prime}}+p_R^3\n{\Omega^\circ}+p_R^2\n{\Omega^{\circ\prime}}+p_R\n{\Omega^{\circ\prime\prime}},\qquad p_R=(1+n^2+l^2R^2)^{1/2}.
\]
For $n\ne0$ we have $\delta_R^2\simeq\int_{\rm ring}(|\nabla\om|^2+R^{-2}|\om|^2)\,r\,dr$ with the vorticity $\om$ of $\hh$. For $n=0$ and $l'\le1$ the scalars have other sizes, and $\delta_R$ is defined by the integral, see Section 6. For $|n|\ge2$ Hardy's inequality gives $\sum_R\delta_R^2\le C\n\hh_{H^2}^2$. For $|n|\le1$ a component of $\om$ with the Cartesian index $0$ need not vanish at the axis, and the critical Hardy inequality gives for the rings $R\ge R_0$
\begin{equation}\label{XQ:hardy}
 \textstyle\sum_{R\ge R_0}\delta_R^2\le C\log^2(2/R_0)\,\n\hh_{H^2}^2 .
\end{equation}
The power $2$ is sharp: take $\om=J^{-1/2}\min(J,\log_2(1/r))$. So a logarithm is lost in the amplitude.

\textbf{Time.} We use $\tau=l't'=lR^2t$. This is the number of radians by which the ring has been sheared. The parameter that compares viscosity with shear on the ring is
\[
 \mu=\frac{\nu'}{l'}=\frac\nu{lR^4},\qquad\eps=\mu^{1/3},\qquad\text{and the life time is }\tau\simeq\eps^{-1}\ \text{ for bounded }p_R .
\]
In the equations divided by $l'$ the number $l'$ occurs only in $\kp$, $k$, which is harmless for $n\ne0$, and in the lift-up:
\begin{equation}\label{XQ:tau}
 (\pa_\tau+iU)W=-ic\,\Phi+\mu TW-2\mu nl'\,T\Omega,\qquad(\pa_\tau+iU)\Omega=-\frac{2in}{l'\kp^2}\Phi+\mu S\Omega+2\mu nl'\,\kp^{-4}W .
\end{equation}

\textbf{Local bounds.} Let $\ro$ be a dyadic ring. We say that a field is \emph{local on $\ro$ with the constant $\mathsf d$} if it satisfies (P1)--(P3) and (P6) of \prt{D} in the variables of the ring $\ro$, with $d=\mathsf d$, $\mathsf u=1+\min(n/l'_\ro,nt'_\ro/p_\ro)$, and with the envelope of the ring $\ro$. In these bounds $l'_\ro\in(0,\infty)$.

\textbf{Theorem 1.} \emph{There are absolute constants $C,c_1,C_1>0$ and $\nu_0$ such that the following holds for $\nu\le\nu_0$, for all modes with $l\ne0$ and all $R\le\frac1{16}$. Let $v_R$ be the flat solution with the datum $\hh_R$. If $p_R\ge C_1\log(1/\nu)$ or $\mu\le1$, there is a solenoidal no-slip field $P_R$ with $P_R(0)=\hh_R$ as follows.}

\emph{(a) For $\frac R4\le r\le4R$ it is local with the constant $C\delta_R$.}

\emph{(b) On a ring $\ro\ge4R$, and $n\ne0$, it is local with the constant $C\e^{-c_1p_R}(R/\ro)^{9/10}\delta_R$.}

\emph{(c) For $r\le\frac R4$, $n\ne0$: let $H_0$ be the regular solution of $TH_0=0$, $H_0=x^n(1+O(l'^2x^2))$. In the variables of the ring $R$ the potential is $A(\tau)H_0+\Phi^{\rm loc}$,}
\begin{equation}\label{XQ:A}
 \sup_\tau(1+\tau)|A|\le C\e^{-c_1p_R}\delta_R ,\qquad\n{(1+\tau)A}_{L^2_\tau}\le C\e^{-c_1p_R}\delta_R\ \text{ for }|n|=1,
\end{equation}
\emph{and on each ring $\ro\le\frac R4$ the field without the part $A(\tau)H_0$ of the potential, and without the part $\Omega_A$ of $\Omega$ that it generates, is local with the constant $C\e^{-c_1p_R}(\ro/R)\,\delta_R$. In the units of the ring $\ro$, with $g=R/\ro$, $|\Omega_A|$ and $|D\Omega_A|$ are at most $\min(gT',(l'_\ro g)^{-1})$, and $|D^{1+j}\Omega_A|\le(l'_\ro g)^{-1}(1+l'_\ro T')^j$, $j=1,2$, with the same factor $C\e^{-c_1p_R}\delta_R$. The splitting $P^{\rm a}+P^X$ of {\rm(P7)} in \prt{D}, with frequencies of $P^X$ away from $lU(r)$, holds with the same constants.}

\emph{(d) With $P_R=0$ in the other cases ($p_R\le C_1\log(1/\nu)$ and $\mu\ge1$)}
\begin{equation}\label{XQ:cost}
 N^\flat(v_R-P_R)\le C\,R^{1/2}\delta_R\times\begin{cases}\bigl(\frac\nu{lR^4}\bigr)^{1/3}\e^{-c_1p_R},&\mu\le1,\ p_R\le C_1\log(1/\nu),\\ \nu\,\e^{-c_1p_R},&p_R\ge C_1\log(1/\nu),\\ p_R^C,&P_R=0.\end{cases}
\end{equation}

The case $n=0$ is in Section 6.

\textbf{What this means.} (1) The small number is $\mu^{1/3}=\lam'l'^{-1/3}$ and not $\lam'=\lam/R$. So near the axis $N^\flat(v-P)$ can be as large as $\lam R^{-5/6}l^{-1/3}=\lam R^{-1/2}l'^{-1/3}$, and at $R=(\nu/l)^{1/4}$ this is $(\nu/l)^{1/8}$. Away from the axis $v-P$ is a part of the remainder $D$. Near the axis this is not possible, because $N^\fl(D)=O(\lam)$ is needed there. So the field
\begin{equation}\label{XQ:ww}
 w=\sum_R(v_R-P_R)
\end{equation}
is treated as a part of the \emph{first-order} field, next to $P=\sum_RP_R$. It lives in the modes $n,l'\le C\log(1/\nu)$, and its sizes on the rings are in Lemma 7. The sources $P\cdot\nabla w+w\cdot\nabla P+w\cdot\nabla w$ belong to the second-order field (Section 5). The third case of \eqref{XQ:cost} (no packet) is included in this.

(2) For a general seed the sum over $R$ is local on $\ro$ with $\bar\delta_\ro=\sum_R\min\bigl((R/\ro)^{9/10},\ro/R\bigr)\delta_R$, and $\sum\bar\delta_\ro^2\le C\sum\delta_R^2$. What is added are the potentials of larger rings before they have decayed:
\begin{itemize}
\item $|n|=1$: a horizontal velocity that is constant across the ring. At the axis
\begin{equation}\label{XQ:axis}
 |v(t,0)|\le C\sum_R R\,\delta_R\min\bigl(1,(lR^2t)^{-1}\bigr)\e^{-clR}\le C\min\bigl(l^{-1},(lt)^{-1/2}\bigr)\sup_R\delta_R .
\end{equation}
For $t\le l$ this is $l^{-1}$ and not smaller, because the seed itself may have a velocity at the axis.
\item $n=0$: an axial velocity that is constant across the ring, with the same bound \eqref{XQ:axis}. It needs no separate rows (Section 6).
\item $|n|=2$: $|\Phi|\le r^2\sum_{R\ge\ro}\delta_R\min(1,(lR^2t)^{-1})$, a strain. It is local with the constant $\sum_{R\ge r}\delta_R$, which costs once more a logarithm.
\end{itemize}

\psec{XQ}{2}{Two tools}

\textbf{Sizes on rings.} $\br g=\n{r^{-1/2}g}_{L^2(\ro,2\ro)}$, $D=r\pa_r$, and $\alpha_\ro(\Phi)=\br{\sqrt\kp\,D\Phi}+\br{\sqrt\kp\,\kp\Phi}$. In this notation the norm of \pP{Proposition 14.6} is $\JJ(\Phi)^2\simeq\sum_\ro\ro^{-2s}\alpha_\ro(\Phi)^2$. We take $s=\frac9{10}$.

\textbf{Lemma 1} (exponential weights). \emph{Let $n\ne0$, $V\ge0$, and $-T\Phi+Vr^{-2}\Phi=0$ on $(\ro_1,\ro_2)$, where one of the ends may be the axis ($\Phi$ regular) or the wall ($\Phi=0$). Let $|a|\le\frac{19}{20}$, or let $V\ge(1-\theta)c$ and $|a|\le\frac{19}{10}$, with a small absolute $\theta$. Then the solution decays away from the ends at least like $\ro^{\pm a}$: with a weight $\e^\phi$, $D\phi=\pm(a+\eta lr)$, $\eta=\frac1{20}$,
the integral of $\e^{2\phi}\bigl(|D\Phi|^2+\kp^2|\Phi|^2\bigr)mr^{-2}$ over $(\ro_1,\ro_2)$ is at most $C$ times the integral over the end rings. The constants do not depend on $(n,l)$.}

\emph{Proof.} $T$ is symmetric for $m\,dr$, and for real $\phi$
\[
 \mathrm{Re}\int(-T\Phi)\,\e^{2\phi}\bar\Phi\,m=\int\bigl(|(\e^\phi\Phi)'|^2+k^2|\e^\phi\Phi|^2-|\phi'|^2|\e^\phi\Phi|^2\bigr)m .
\]
So we need $\kp^2+V>(1+c)(D\phi)^2$. Let $\xi=lr$. Without $V$: $n^2+\xi^2>(1+c)(\frac{19}{20}+\eta\xi)^2$. With $V$: $\kp^2+4n^2\kp^{-2}\ge4n\ge4$, and $4>(\frac{19}{10})^2=3.61$. For $n=1$ the function $1+\xi^2+4(1+\xi^2)^{-1}$ has its minimum $4$ at $\xi=1$, where $(\frac{19}{10}+\eta)^2=3.80$. For larger $\xi$ the left side grows faster. For $|n|\ge2$ the left side is at least $8$ at all $\xi$. Cut off near the ends. $\square$

On the rings with $l\ro\ge1$ the factor $\e^{\eta l\ro}$ absorbs every power of $\kp_\ro/n$. So we need not distinguish $m$ and $r$ below.

\textbf{Lemma 2} (the resolvent on rings). \emph{Let $n\ne0$, $z\in\mathbb R\pm i0$, $r_c=|z|^{1/2}$ and $(U-z)T\Phi+c\,\Phi=f$ in $(0,A)$, $U=-r^2$, $f(A)=\Phi(A)=0$. Then $\alpha_\ro(\Phi)\le C\sum_{\ro_1}G_z(\ro,\ro_1)\,\alpha_{\ro_1}(f)$ with}
\[
 G_z(\ro,\ro_1)=\min\Bigl(1,\frac{\ro_1}{r_c}\Bigr)^{\!2}\times
 \begin{cases}(\ro/\ro_1)^{9/10},&\ro\le\ro_1,\\(\ro_1/\ro)^{4/5},&\ro_1\le\ro\le r_c,\\(\ro_1/\ro_2)^{4/5}(\ro_2/\ro)^{19/10},\ \ \ro_2=\max(\ro_1,r_c),&\ro\ge\ro_2 .\end{cases}
\]
\emph{$C$ is absolute.}

\emph{Proof.} Let $f$ be supported on one ring $\ro_1$ and let $M$ be a large absolute number.

\emph{(i) $\ro_1\ge r_c/M^2$.} \pP{Proposition 14.6} holds in the physical pipe with constants that do not depend on the mode. Both sides scale in the same way, so $\JJ(\Phi)\le C\JJ(f)$ in $(0,A)$. This gives $\alpha_\ro(\Phi)\le C(\ro/\ro_1)^{9/10}\alpha_{\ro_1}(f)$ for all $\ro$. For $\ro\ge M^3\ro_1$ we have $r\ge Mr_c$ and $f=0$, and the equation is $-T\Phi+c(r^2+z)^{-1}\Phi=0$ with $c\,r^2(r^2+z)^{-1}\ge(1-CM^{-2})c$. So Lemma 1 with $a=\frac{19}{10}$ applies outwards.

\emph{(ii) $\ro_1\le r_c/M^2$.} Put $\Phi_0=T^{-1}(f/(U-z))$. On the support of $f$ we have $|U-z|\ge cr_c^2$. By Lemma 1 with $V=0$, $a=\frac{19}{20}$, $\alpha_\ro(\Phi_0)\le C(\ro_1/r_c)^2\min(\ro/\ro_1,\ro_1/\ro)^{19/20}\alpha_{\ro_1}(f)$. The rest $\Phi_1=\Phi-\Phi_0$ has the source $-c\,\Phi_0$. Decompose it into rings $\ro_2$. For $\ro_2\ge r_c/M^2$ use (i). For the others repeat (ii). Each step has the factor $(\ro_2/r_c)^2\le M^{-4}$, and the convolution of the exponents $\frac{19}{20}$ with $\frac9{10}$, $\frac45$ and $\frac{19}{10}$ gives the claimed ones. For $\ro\ge Mr_c$ apply Lemma 1 with $a=\frac{19}{10}$ to $\Phi$ itself, which has no source there. (For $\ro\simeq r_c$ the sum over $\ro_2\le r_c$ of $(\ro_1/\ro_2)^{19/20}(\ro_2/r_c)^{2+4/5}$ is dominated by $\ro_2\simeq r_c$.) After $j$ steps the remainder is estimated by \pP{Proposition 14.6}, which gives at most $C^jM^{-4j}(\ro/\ro_1)^{9/10}$. It tends to zero as $j\to\infty$ for fixed $\ro,\ro_1$. $\square$

\psec{XQ}{3}{Large $p_R$: the whole line}

Let $p=p_R\ge C_0$. In the variables of the ring we drop the accents. We extend $U$ and the coefficients of \eqref{XQ:tau} from $(\frac18,8)$ to $\mathbb R$ as in \prt{K}. There is no wall. So we solve on $\mathbb R$, with $\Phi=T^{-1}W$ on $\mathbb R$. No layer, no Robin condition and no cutoff of the force occur, and \prt{K} is reduced to the following. Here we use the time $t$ and $\Dt=\pa_t+ilU-\nu T$, and $J=\pa_r+iltU'$, $\delta=(\nu/l)^{1/3}$, $h=\min(\delta,p^{-1})$, $\Th=\min((l\delta)^{-1},(\nu p^2)^{-1})$.

\textbf{Lemma 3.} \emph{For $p\ge C_0$ and all $l\in(0,\infty)$, $\nu>0$ the solution on $\mathbb R$ satisfies {\rm(i), (ii), (iii), (v)} of {\rm\prt{K}, Theorem 1} with $\Phi_c=0$, without logarithms, and $p\n{a''}\le C(1+lt/p)\sg d$ in place of the weighted bound.}

\emph{Proof.} \prt{K}, Lemma 2 on $\mathbb R$ uses only $q\ge p\ge C_0$, $\nu\Th=h^2$, $l\Th h\le1$, $ph\le1$. All of these hold for every $l>0$ and $\nu>0$. ($l\ge1$ is used in \prt{K} only to have $\delta\le1$, which is not needed.) Put $X=\Yn(W)+p^{-1}\Yn(JW)$. As in \prt{K}, Lemma 4, $\n{\Phi}_{L^2_tH^1_p}\le C(lp)^{-1/2}X$, and $J\Phi=T^{-1}(JW+[T,J]\Phi)$ gives $\n{J\Phi}_{L^2_tH^1_p}\le C(p/l)^{1/2}X$. So $lc\Phi$ costs $X/p$, and $lJ(c\Phi)$ costs $X$. The couplings $2\nu nlT\Omega$ and $2\nu nlJT\Omega=2\nu nl(TJ\Omega+[J,T]\Omega)$ cost $C|n|l\,\Yn(\Omega)$ and $C|n|l(\Yn(J\Omega)+\Yn(\Omega))$. The sources $n\kp^{-2}\Phi$, $n\kp^{-2}J\Phi$ of $\Omega$, $J\Omega$ cost $(|n|/l)p^{-3}X$, $(|n|/l)p^{-2}X$, and the viscous ones at most $p^{-4}X$, $p^{-3}X$. So $p^3\Yn(\Omega)+p^2\Yn(J\Omega)\le C\sg(d+X)$, $\sg=1+|n|/l$, and since $|n|l\,\sg\le2p^2$, $X\le C(d+X/p)$. This gives $X\le Cd$. The rest is \prt{K}, Sections 5, 6, 8 without the terms with $m$ and $\Phi_c$. $J^2\Omega$ has the sources $n\kp^{-2}J^2\Phi$ and $\nu nl\kp^{-4}J^2W$. The first costs, on $(0,t)$, $p^{-2}P\sg d$ as in \prt{K} for $K''$. The second is $\nu O(p^{-2})(\pa_r+iltU')JW$ and costs $\nu^{1/2}p^{-2}\Th^{1/2}pX+\nu l\Th^2p^{-1}X\le2hp^{-1}X$. $\square$

With the weight $\e^{\eps_1p\varphi}$ of \prt{K}, Section 9, $\varphi=0$ on $(\frac13,3)$, $\varphi=1$ outside $(\frac14,4)$, all bounds for $r\notin(\frac14,4)$ have the additional factor $\e^{-cp}$. Let $\chi=1$ on $(\frac14,4)$, $\chi=0$ outside $(\frac18,8)$, and $P_h=(\chi\Phi,\chi\Omega)$.

\emph{The case $p_R\ge C_1\log(1/\nu)$.} $P_h(0)$ and $\hh_R$ differ by a solenoidal no-slip field $q$ with scalars of the size $O(p^b\e^{-cp}d)$, which come from $[T,\chi]\Phi(0)$ and from $m_Rw_*$. Let $P_R=P_h-\e^{-t/\Th}q$. Apart from the terms with $q$ the residual consists of the terms in \prt{K}, Lemma 10. They are supported in the two transition zones, and there they are $O(p^b\e^{-cp}d)$ times $l$ or $\nu p^2$, for the time $\Th$. We have $\nu p^2\Th\le1$, and $l\Th\le(l/\nu)^{1/3}$ in the variables of the ring is at most $p^{1/3}\nu^{-1/3}$ with the physical $\nu$. So for $C_1$ large the cost is at most $\nu\,\e^{-cp/2}d$, uniformly in $R$, also for $R\to0$. This is the second case in \eqref{XQ:cost}. (For $V=R^2V^\circ$ we have $N^\flat(V)=R^{3/2}N'(V^\circ)$ by \mref{Section}{sec:co1}. Here $v=Rv^\circ$, and this gives the factor $R^{1/2}$ in \eqref{XQ:cost}.)

\psec{XQ}{4}{The inviscid solution}

Let now $p\le C_1\log(1/\nu)$, $\mu\le1$, $n\ne0$. We write $C_p$ for $Cp^C$. Let first $\nu=0$, and let $d$ be the size of a datum $W(0)$ on the ring $R=1$, $(\pa_\tau+iU)W+ic\,\Phi=0$ in $(0,A)$. \prt{Kp}, Lemma 4 gives all bounds on $\frac14<r<4$. Its proof uses only the norms $\N\cdot$, $\JJ$, which scale, and $k\ge1/r$. With $\tau$ in place of $lt$ no power of $l$ appears. So we have to add the dependence on $\ro$.

\textbf{Lemma 4} (outside). \emph{Let $f=\e^{i\tau U}W$, $K=\int_0^\tau\e^{i\tau'U}\Phi\,d\tau'$. For $2\le\ro\le A$ we have with the factor $C_pd$ on the right side}
\begin{gather*}
 \n{\alpha_\ro(\Phi)}_{L^2_\tau}\le\ro^{-7/4},\qquad\br f+\br{Df}\le\ro^{-19/10},\qquad(1+\tau)\bigl(\br{D\Phi}+\br{\kp\Phi}\bigr)\le C+\ro^{-19/10}\tau,\\
 \n{\tau\br{\kp\Phi}}_{L^2_\tau}\le\ro^{-19/10},\qquad\br{DK}\le\ro^{-19/10},\qquad\br{D^{j+1}K}\le(1+\tau\ro^2)^j\ro^{-19/10}\ (j=1,2),\\
 \tau\ro^2\,\br{K(\tau)-K^\infty}\le\ro^{-19/10} .
\end{gather*}
\emph{In the variables of the ring $\ro$ these are the local bounds with the constant $\ro^{-9/10}$.}

\emph{Proof.} \emph{Step 1: $\Phi$ in $L^2_\tau$.} After a Fourier transform in time $f=-iW(0)$ in Lemma 2, a function in $H^1$ on the ring $1$. So for every $z$
\[
 \alpha_\ro(\hat\Phi)\le C_p\,d\,(1+r_c^2)^{-1}\times\begin{cases}\ro^{-4/5},&\ro\le r_*,\\ r_*^{-4/5}(r_*/\ro)^{19/10},&\ro\ge r_*,\end{cases}\qquad r_*=\max(r_c,1).
\]
The square integral over $dz\simeq d(r_c^2)$ is $O(\ro^{-18/5})$: for $r_c\ge\ro$ it is $\ro^{-8/5}\int_\ro^\infty r_c^{-4}d(r_c^2)$, and for $r_c\le\ro$ it is $\ro^{-19/5}\int^\ro r_c^{-4-8/5+19/5}d(r_c^2)$. This is the point where one derivative of $W(0)$ is used: $f\in H^1$ allows a bound for each $z$.

\emph{Step 2: the field $Z=\frac12D-\tau\pa_\tau$.} Let $W_1=ZW$, $\Phi_1=Z\Phi-\Phi$ and $\Psi_1=T^{-1}_{\rm reg}W_1=\Phi_1+T^{-1}T'\Phi$, with the wall value $\beta=\frac12\Phi'(A)A$ as in \prt{Kp}, \eqref{Kp:one}. Then
\[
 (U-z)T\hat\Psi_1+c\hat\Psi_1=-\tfrac i2DW(0)-\tfrac12(Dc)\hat\Phi+c\,T^{-1}T'\hat\Phi .
\]
The datum $DW(0)$ is only in $L^2$. For $|z|\le C$ subtract the free solution, $T^{-1}$ of which satisfies $\alpha_\ro\le C\min(\ro,\ro^{-1})^{19/20}$ in $L^2_z$ by Plancherel's theorem (\prt{Kp}, Lemma 2 (i)). It is a source $-c\,\Phi^{\rm free}$ for the rest. Here, outwards, $\hat\Psi_1$ itself satisfies the equation without the datum, so Lemma 1 gives the exponent $\frac{19}{10}$ for it. For $|z|\ge C$ the datum is divided by $U-z$, and $L^2$ is enough. The other two sources are on all rings. $|T'\Phi|\le Cl^2(|D\Phi|+|\Phi|)$, and $T^{-1}$ of it is at most $\sum_{\ro_1}\min(\ro/\ro_1,\ro_1/\ro)^{19/20}\e^{-cl|\ro-\ro_1|}(l\ro_1)^2\alpha_{\ro_1}(\Phi)$. With $(l\ro_1)^2(\ro_1/\ro)^{19/20}\le C(\ro_1/\ro)^{2}$ for $\ro_1\le\ro$ in the presence of the exponential factor, this is at most $C_p\ro^{-7/4}$ again. Insert the bounds of Step 1 for these sources on each dyadic set of $r_c$ into Lemma 2. The sums over $\ro_1$ are geometric, or have $\log\ro$ equal terms, and we get $\n{\alpha_\ro(\Phi_1)}_{L^2_\tau}\le C_p\ro^{-7/4}d$. At the wall, $\n\beta_{L^2_\tau}$ is bounded by the same number with $\ro=A$: for $r_c\le A/M$ because $\hat W=-c\hat\Phi/(U-z)$ is not singular there, for $r_c\simeq A$ by the Hilbert transform as in \prt{Kp}, Lemma 4. The response to $\beta$ is at most $C_{p'}(\ro/A)^{9/10}\n\beta$, $p'=(1+n^2+l^2A^2)^{1/2}$, by \prt{Kp}, Lemma 2 (iii). The powers of $p'$ are absorbed by $\e^{-clA}$ and $C_p$.

\emph{Step 3: fixed times.} On one ring Plancherel's theorem in $r^2$ gives $\br{\int\e^{i\tau U}F\,d\tau}\le C\ro^{-1}\n{\alpha_\ro(F)}_{L^2_\tau}$ (with $F$ cut off to $(\frac\ro2,4\ro)$). So $f=-i\int\e^{i\tau U}c\,\Phi$ and $\e^{i\tau U}W_1$ are $O(\ro^{-11/4})$ on $\ro\ge2$. For $u=i\tau\Phi$ we have, by \eqref{Kp:uu} of \prt{Kp},
\[
 \bigl(T-cr^{-2}\bigr)u=r^{-2}\bigl(\tfrac12DW-W_1\bigr).
\]
By Lemma 1 with $V=c$ the inverse has the kernel $\min(\ro/\ro_1,\ro_1/\ro)^{19/10}$ on rings, and $DW$ is in divergence form. So $\br{Du}+\br{\kp u}\le C_p\ro^{-19/10}d$, where the ring $1$ and the rings $\ro_1<1$ with $\bk W{\ro_1}\le C_p\ro_1^{-1/10}$ contribute most. $\frac12Df=\e^{i\tau U}(W_1-cu)$ gives $Df$. For $\tau\le1$ use $\Phi=T^{-1}W$. For $\tau\Phi$ in $L^2_\tau$ put $F_0=\tau\pa_\tau\Phi=\frac12D\Phi-\Phi-\Phi_1$. Then $(T-cr^{-2})u=r^{-2}TF_0$, and after two integrations by parts $\br u\le C\sum_{\ro_1}\min(\ro/\ro_1,\ro_1/\ro)^{19/10}\ro_1^{-2}\bk{F_0}{\ro_1}$. With $\bk{F_0}{\ro_1}\le\ro_1^{9/10}$ for $\ro_1\le1$ and $\ro_1^{-7/4}$ for $\ro_1\ge1$ this is $O(\ro^{-19/10})$.

\emph{Step 4: $K$.} $\frac12DK=\int_0^\tau\e^{i\tau'U}(\Psi+\beta H)d\tau'+\tau\,\e^{i\tau U}\Phi$ by \prt{Kp}, \eqref{Kp:id}. The terms are $O(\ro^{-11/4})$, smaller, and $O(\ro^{-19/10})$. A further $D$ gives the factor $\tau\ro^2$, or falls on $\Psi$ and costs $\tau^{1/2}\n{\br{D\Psi}}_{L^2_\tau}$, and the third one costs at most $\tau\sup\br{D^2\Psi}\le C_p\tau\ro^2\ro^{-11/4}$. The rate follows from $ir^2\e^{i\tau U}\Phi=\tau^{-1}\e^{i\tau U}(Z\Phi-\frac12D\Phi)+\pa_\tau(\e^{i\tau U}\Phi)$, up to the sign, integrated over $(\tau,\infty)$.

\emph{Step 5: the variables of the ring $\ro$.} There $\Phi=\ro^2\Phi_\ro$, $\tau_\ro=\tau\ro^2$, and $W$ keeps its size. The local bounds with the constant $\mathsf d$ mean $\br f+\br{Df}\le\mathsf d$, $(1+\tau\ro^2)\ro^{-2}\br{D\Phi}\le\mathsf d$, $\ro\,\n{\tau\br\Phi}_{L^2_\tau}\le\mathsf d$, $\br{D^{j+1}K}\le(1+\tau\ro^2)^j\mathsf d$. The third one gives $\mathsf d=\ro^{-9/10}$, the others would allow $\ro^{-19/10}$. The lift-up amplitude is $-2in(l\kp^2)^{-1}K$, and the factor $n/l=(n/l_\ro)\ro$ is the one in $\mathsf u$. $\square$

\textbf{Lemma 5} (inside). \emph{\prt{Kp}, Lemma 5 holds for $r\le\frac14$ in the variables of the ring, with constants $C_p$ that do not depend on $A$ and $l\in(0,\infty)$. So on $\ro\le\frac14$, $W=W^{\rm a}+X$, $\Phi=\Phi^{\rm a}+\Phi^X$ with}
\[
 \sum_{k\le2}\br{D^kf^{\rm a}}\le C_pd\,\ro,\qquad\br{\Phi^{\rm a}}\le C_pd\min\bigl(\ro(1+\tau)^{-1},\ro^{-1}(1+\tau)^{-2}\bigr),\qquad|X|+|\Phi^X|\le r^{n}A(\tau).
\]
\emph{Proof.} The proof in \prt{Kp} uses Lemma 4 on the rings near $1$, the functional calculus of the symmetric operator $\LL=U+cT^{-1}\le0$, and estimates near the axis. The function $\rho(\LL)$ is given by a convolution in time of the solution with a rapidly decreasing kernel. So the size of $\LL$, which is $A^2$, does not matter. The inequality $\kp^2+c>(\sg-\vartheta)^2$ for $-1\le\sg\le\frac{21}{10}$ there is uniform in $l$. As $l\to0$ all coefficients converge to those of $l=0$, where $\kp=|n|$, $c=4$. The regular solution is $O(r^n)$, and the values of $\Phi^X$ near $r=\frac14$ control it inside. $\square$

\textbf{Lemma 6} (the potential at the axis). \emph{Let $A(\tau)=\lim_{r\to0}r^{-n}\Phi$. Then $\sup(1+\tau)|A|\le C_pd$, for $|n|=1$ also $\n{(1+\tau)A}_{L^2_\tau}\le C_pd$, and on each ring $\ro\le\frac14$ the field with the potential $\Phi-AH_0$ is local with the constant $C_p\ro\,d$.}

\emph{Proof.} The supremum is in Lemma 5 (let $\ro\to0$ for fixed $\tau$). For the $L^2_\tau$ bound consider $\hat A(z)$. For $|z|\ge c$, that is $r_c$ not small, the region $r\le r_c/M$ has no critical layer, and $\hat A$, and for the field $Z$ also $z\pa_z\hat A$, is bounded by $\alpha_\ro$ for $\ro\simeq\min(r_c/M,\frac14)$, which is in $L^2_z$ by Steps 1, 2 above. Let $|z|\le c$. The datum is supported where $|U-z|\ge c$, so all bounds hold for each $z$. In \prt{Kp}, proof of (wt) it is shown that $a(Mr_c)\le Cr_c^{21/10}$ for the size $a$ of $\hat\Phi$ on the ring $Mr_c$, after the subtraction of an explicit multiple of $r^n$ that compensates the source at the axis (here there is none in the equation of $\hat\Phi$). Inside $r_c$ the equation is regular, so $|\hat A|\le C_pr_c^{21/10-n}d$ for $n=1,2$, and it is bounded for larger $n$. The same holds for $\Phi_1$, with the sources $-\frac12(Dc)\Phi=O(r^2\Phi)$ and $T'\Phi$. Since $\tau\pa_\tau A$ has the transform $-\hat A-z\pa_z\hat A$, we get $|\pa_z\hat A|\le C_p|z|^{-1}|z|^{11/20}d$ for $n=1$. The square of $|z|^{-9/20}$ is integrable at $0$. For $n\ge2$ the supremum is enough: on the ring $\ro$ the function $r^nA$ has to be compared with the local bounds for $\tau\le\ro^{-2}$ only, and $\ro\cdot\ro^n\n{\tau A}_{L^2(\tau\le\ro^{-2})}\le C_p\ro^nd$.

Let $\Phi^{\rm loc}=\Phi-AH_0$. It is the solution of $T\Phi^{\rm loc}=W$ that is obtained by integration from the axis, so for $n=1,2$ $\br{\Phi^{\rm loc}}\le C\sum_{\ro_1\le\ro}(\ro/\ro_1)^n\ro_1^2\bk W{\ro_1}$. (For $n\ge3$ no splitting is needed, because $\ro^nA\le\ro^3A$ already satisfies the local bound with $\mathsf d=\ro$.) With $\bk W{\ro_1}\le C_p\ro_1d$ this is $C_p\ro^3d$, the local bound for $\tau\ro^2\le1$. For $\tau\ro^2\ge1$ both $\Phi$, by Lemma 5, and $AH_0$ are at most $C_p\ro\,\tau^{-1}d$, which is the local bound $\ro^2(\tau\ro^2)^{-1}\mathsf d$ with $\mathsf d=\ro$.

The part of $\Omega$ generated by $AH_0$ is $-2in(l\kp^2)^{-1}\int_0^\tau\e^{i\tau'U}AH_0\,d\tau'$, up to the phase. For $\tau\le1$ the integral is at most $C\ro\tau d$, and in general it is $K$ minus the integral of $\Phi^{\rm loc}$, and both have $\br\cdot+\br{D\,\cdot}\le C_p\ro d$ and the factor $1+\tau\ro^2$ for each further derivative. In the units of the ring $\ro$ this is the last statement of Theorem 1 (c). It is smaller than what a local field with the constant $\ro$ may have only for $\tau\ro^2\ge1$. $\square$

\emph{Why $A$ is smaller than it seems.} $W^{\rm a}$ is $r$ times a phase near the axis, and the integral of it alone gives only $\tau^{-1}$. The curvature term screens it: outside $r_c$ the regular solution is $r^{\sqrt{n^2+4}}$, and $\hat A\simeq|z|^{(\sqrt5-1)/2}$ for $n=1$, so $A\simeq\tau^{-(1+\sqrt5)/2}$.

\textbf{The factor $\e^{-c_1p}$.} For $C_0\le p\le C_1\log(1/\nu)$ put $W^c=W-T(\chi\Phi_h^\fl)$ with the inviscid solution $\Phi_h^\fl$ on the line, as in \prt{Kp}, Section 5. $W^c$ has the datum $-[T,\chi]\Phi_h^\fl(0)$ and the source \eqref{Kp:S} of \prt{Kp}, now supported in the two zones $(\frac18,\frac14)$ and $(4,8)$. Both have the factor $\e^{-cp}$, and the proof of Lemma 4 admits a source with $\n{\alpha_\ro(S)}+\n{\alpha_\ro(ZS)}+\dots$ in $L^2_\tau$. So $W^c$, and $W$ for $r\notin(\frac18,8)$, have the factor $C_p\e^{-cp}\le C\e^{-c_1p}$.

\psec{XQ}{5}{The viscous packet and its cost}

Define $P_R$ by \prt{Kp}, \eqref{Kp:pk}, that is $E=\exp(-\frac43\mu r^2\tau^3)$, $\Omega_P=\e^{-i\tau U}E\hat\om$, $W_P=EW+\frac83\mu nl\,r^2\tau^3\Omega_P$, $\Phi_P=T^{-1}W_P$ plus the wall layer, and for $p\ge C_0$ add the field of Section 3, as in \prt{Kp}, Section 5. On the ring $\ro$ the factor $E$ acts after the time $\tau_\ro=\eps^{-1}\ro^{-2/3}$. This is the life time on the ring $\ro$. So (a)--(c) follow from Section 4 as in \prt{Kp}, Lemmas 6, 7.

\textbf{The cost.} Norms are $\n\cdot_{L^2(dr)}=\ro^{1/2}\br\cdot$ on the ring $\ro$. The costs are those of \CMWZ{} and \mref{Lemma}{lem:co2}. In the time $\tau$ they contain no power of $l$: for a source $q$ of $W$
\begin{equation}\label{XQ:costs}
 \int\n q\,d\tau,\qquad\n{\JJ_{1/2}(q)}_{L^2_\tau}\ (q=0\text{ at the wall}),\qquad\mu^{-1/2}\n{(h_1,h_2/k)}_{L^2_\tau}\ (q=h_1'+h_2),
\end{equation}
and the same for the scalar $l\kp^2\Omega$, whose lift-up source is $-2in\Phi$. With $\mathsf d_\ro=\ro^{-19/10}$ for $\ro\ge1$ and $\mathsf d_\ro=\ro$ for $\mu^{1/4}\le\ro\le1$, and up to $C_pd$:
\begin{center}\footnotesize\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
 residual (numbers as in \prt{Kp}, Lemma 6) & cost on the ring $\ro$ & \\\hline\rule{0pt}{11pt}%
 (1) $\mu\tau\,r\pa_r g$, $g=Ef$ and the toroidal analogue & $\mu\tau_\ro^2\,\ro^{1/2}\mathsf d_\ro$ & $=\eps\,\ro^{-5/6}\mathsf d_\ro$\\
 (1) $\mu Tg$, one derivative of $g$ & $(\mu\tau_\ro)^{1/2}\ro^{-1/2}\mathsf d_\ro$ & $=\eps\,\ro^{-5/6}\mathsf d_\ro$\\
 (2), (3) late sources $(\tau/\tau_\ro)^3\varphi$, $\tau\varphi$ bounded as $\tau\Phi$ & $\tau_\ro^{-1}\ro^{-1/2}\n{\tau\alpha_\ro(\Phi)}_{L^2_\tau}$ & $\le\eps\,\ro^{1/6}\,\n{\tau\alpha_\ro(\Phi)}_{L^2_\tau}$\\
 sources formed with $X$, $\Phi^X$, $\ro\le\frac14$ & $\mu\tau_\ro^2\,\ro^{5/2}$ & $=\eps\,\ro^{7/6}$
\end{tabular}
\end{center}
All sums over $\ro$ converge, towards the axis like $\ro^{1/6}$, and outwards. For $\ro\le\mu^{1/4}$ the phase does not mix during the time $\mu^{-1/2}$. There $f^{\rm a}=O(r)$, its norm is $\mu^{3/8}=\eps^{9/8}$, and it is put into $v-P$ with a cutoff, which costs $\eps^{9/8}$, too. On a ring $\ro>1$ the packet dies at $\tau_\ro<\eps^{-1}$, but the potential of the ring $1$ still acts there. This is a source $ic\,\Phi$ for $\tau\ge\tau_\ro$, and it is contained in the third line. The wall layer of $\Phi_P$ has the slope $O(A^{-19/10})$ at $r=A$ and costs less. So the sum of the costs in the variables of the ring is at most $C_p\,\eps\,d$. With $v_R=Rv^\circ$ this is \eqref{XQ:cost} for $\mu\le1$, and the factor $\e^{-c_1p}$ for $p\ge C_0$ is that of \prt{Kp}, Section 5.

\emph{The Hessian of $\Omega$.} $N^\flat$ contains $\nu^{1/2}\mathfrak b_\ro L\n{r\kp S\Omega}_{L^2_tL^2}$, see \mref{Lemma}{lem:co2}, with the cost $\mu^{-1/2}\mathfrak b\n{r\kp\,l\chi}_{L^2_\tau}$ of a toroidal source $\chi$, and $\mathfrak b\le C_p\mu^{3/8}$ on the ring $1$. The source $\mu T\Omega_P$ has the size $\mu(1+\tau)/l$ by the bound of $D^2K$, and $\mu\tau D\Omega_P$ the same. So they cost $\mu^{-1/2+3/8+1}\eps^{-3/2}=\eps^{9/8}$. The late source $2in(l\kp^2)^{-1}(\Phi_P-E\Phi)$ must not be estimated in this way. It is a lift-up source with a potential $\tilde\Phi$ for which $T\tilde\Phi$ and $\JJ(\tilde\Phi)$ are known in $L^2_\tau$ with the factor $\eps$. So Step 3 of the proof of \mref{Lemma}{lem:axH} applies to it, as to the potential of $v-P$ itself.

\emph{The case $\mu\ge1$, $p_R\le C_1\log(1/\nu)$.} Here $P_R=0$. The datum is an impulsive source with the cost $\n{W(0)}+l\n{\kp^2\Omega(0)}$ and, for the Hessian, $\mathfrak b\,l\n{\kp\,D_k\Omega(0)}$, $\mathfrak b\le C_p$. So the norm of $v_R$ in the variables of the ring is at most $C_pd$. $\square$

\textbf{Lemma 7} (sizes of $w$ on a ring). \emph{Let $n\ne0$, $p_R\le C_1\log(1/\nu)$, $\mu\le1$, $w=v_R-P_R$ in the variables of the ring $R$, and $T'$ the time there. For $T'\le\Th'=(l'\eps)^{-1}$ put $e=(\nu'T')^{1/2}$, and for $T'\ge\Th'$ put $e=\eps$. Then up to the factor $C_pd$}
\begin{gather*}
 \n{W_w}+\n{(\Phi_w',k\Phi_w)}+\n{\Phi_w''}\le e,\qquad\n{(\Phi_w',k\Phi_w)}_{L^2(0,T')}\le\min(T'^{1/2},l'^{-1/2})\,e,\\
 \n{\Omega_w}\le e\max\bigl(1,\min(T',1/l')\bigr),\qquad\n{\pa_x\Omega_w}\le e\max(1,T')\quad(T'\le\Th').
\end{gather*}
\emph{So $|w_h|\le e$ and $|w_z|\le e\max(1,\min(T',1/l'))$ in $L^2(dx)$. For $\mu\ge1$, where $P_R=0$, the same holds with $\Th'=1/\nu'$, $e=\min(1,(\nu'T')^{1/2})$ for $v_R$ minus its datum, and $e=1$ for $v_R$.}

\emph{Proof.} The norm $N'$ on $(0,T')$ is bounded by the cost of the residuals up to this time. In the table of costs replace $\tau_\ro$ by $\tau=l'T'\le\eps^{-1}$. The three kinds of terms cost $\mu\tau^2$, $(\mu\tau)^{1/2}$ and $\mu\tau^3\cdot\tau^{-1}$, and $\mu\tau^2\le(\mu\tau)^{1/2}$ for $\mu\tau^3\le1$. This gives $N'\le Ce$, since $\mu\tau=\nu'T'$. $N'$ contains $\sup\n{W_w}$, $\n{(\Phi_w',k\Phi_w)}_{L^2_\tau}$ and $l'\sup\n{\kp^2\Omega_w}$. So the first line holds, and $\n{\Omega_w}\le e/l'$. For $T'\le1/l'$ use the energy identity for $\Omega_w$ without the factor $l'$: $l'^{-1}\int_0^\tau\n{\Phi_w}\le T'e$, the viscous coupling is smaller, and the residual has the size of the toroidal field of $P_R$, $\mathsf a=\max(1,\min(T',1/l'))$, times $(\mu\tau)^{1/2}$.

Differentiate the equation of $\Omega_w$ in $x$. The sources are: $U'\Omega_w$ with $\int\n{U'\Omega_w}d\tau\le C\,l'T'\,e\,\mathsf a\le CeT'$, because $l'\le C_p$. Then $l'^{-1}\Phi_w'$, which costs $T'e$ for $\tau\le1$ and $l'^{-1}\tau^{1/2}e\le T'e$ for $\tau\ge1$. Then the residual $\chi$ in divergence form, $\mu^{-1/2}\n\chi_{L^2_\tau}$. It has the size $\mu(1+\tau)\mathsf a$ by the bounds of $DK$, $D^2K$. So its cost is $\mu^{1/2}\tau^{1/2}(1+\tau)\mathsf a\le Ce\max(1,T')$. The derivative of the late source, $l'^{-1}\mu\tau^3\n{\Phi'}$ with $\n{\Phi'}\le C\tau^{-1}$, costs $l'^{-1}\mu\tau^3\le eT'$. After $\Th'$ the bounds are those of $N'$ with the cost $\eps$. $\square$

\textbf{The other rings.} \mref{Lemma}{lem:co3}, applied to the sources on each ring, gives for $\ro\ge R$ the additional factor $(R/\ro)^{7/6}$ in $N^\fl(w;\ro,2\ro)$. We compare with the field $w$ of a seed on the ring $\ro$ itself. There $N^\fl$ is $\ro^{-1/2}(\nu t)^{1/2}$ up to the time $\Th_\ro=\ro^{-1}\Th'$, and $\lam l^{-1/3}\ro^{-5/6}$ after it. So the field on the ring $\ro$ is that of Lemma 7 with the additional factor
\begin{equation}\label{XQ:wrings}
 (R/\ro)^{2/3}\ \ (\ro\ge R,\ t\le\Th_\ro),\qquad(R/\ro)^{1/3}\ \ (\ro\ge R),\qquad(\ro/R)^{1/2}\ \ (\ro\le R),
\end{equation}
and the sums over $R$ converge. This is for the quantities that are contained in the norm of the ring, among them $\Omega_w$. The potential $\Phi_w$ of a mode with $|n|=1$ is not local inside the ring $R$. There it is a velocity $A_w(t)$ that is constant across the ring $\ro$, with $|A_w|\le CR\,e$, that is $C(\nu t)^{1/2}$ for $t\le\Th_R$ and $CR\eps$ later. We have $(\nu t)^{1/2}\le(lt)^{-1/2}$ for $t\le(\nu l)^{-1/2}$, and $R\eps=(\nu/l)^{1/3}R^{-1/3}\le(\nu/l)^{1/4}$ for $R\ge(\nu/l)^{1/4}$. So $A_w$ is not larger than the axis velocity of the packets in \eqref{XQ:axis}, up to the time $(\nu l)^{-1/2}$, after which the semigroup of this mode decays exponentially at the rate $c(\nu l)^{1/2}$. Where the phase of the potential is needed, one uses the equation of $\Omega_w$ on the ring $\ro$: $-2in\,(l'\kp^2)^{-1}\Phi_w=(\pa_\tau+iU-\mu S)\Omega_w-\dots$, and $\Omega_w$ is local there.

\textbf{Rings below $(\nu/l)^{1/4}$.} There is no packet, and $v_R$ has velocity $CR\delta_R$ and vorticity $C\delta_R$ up to the time $R^2/\nu$. After that it spreads and is smaller, as on the rings $\ro\ge R$ above. The product of two such fields has as a force on the ring $\ro$ the cost $\nu^{-1/2}\ro\cdot\ro^{1/2}(\ro^2/\nu)^{1/2}=\ro^{5/2}/\nu$ in $N^\fl$. So the second-order field which is created there is $(\ro/r_\nu)^{5/2}$ times the one on the ring $r_\nu=\nu^{1/4}$, which is in the count. With a field $B$ of norm $N^\fl(B)\le1$ the cost is at most $\nu^{-1/2}\ro\,(\ro^2/\nu)^{1/2}=\ro^2/\nu$, and $\ro^2/\nu\le\nu^{-2/3}=\lam^{-2}$ for $\ro\le\nu^{1/6}$.

\textbf{Products with $w$ on a ring.} The count of \mref{Section}{sec:counts} was repeated with the sizes of Lemma 7 for $w$. It gives the largest exponent of (cost)/(allowed cost) in powers of $\lam'^{-1}$. A value $\le0$ closes the row. $\sg=0$, $\sg=1$ are the two angular weights of the paper. At $\sg=1$ a finite value is enough.
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}llcc@{}}
 rows & part & $\sg=0$ & $\sg=1$\\\hline\rule{0pt}{11pt}%
 $w\times D$, $N(D)=1$ & $D$ & $0$ & $0$\\
 $w\times U_a$, $w\times V$ ($V_c,V_\nu,V_m,V_y$) & $U_a$, $V$ & $\le0$ & $\le0$\\
 field created by $P\times w$ and $w\times w$: contained in the table of $V_y$, & force & $0$ & $0$\\
 \quad or not larger than $\lam^{-1}$ in $N$, that is, a part of $D$
\end{tabular}
\end{center}

\psec{XQ}{6}{Modes with $n=0$}

Here $c=0$ and there is no coupling between $\Phi$ and $\Omega$. For $p_R\ge C_0$ Section 3 applies, with \prt{Kp}, Section 6 for the field outside $(\frac14,4)$. Let $p_R\le C_0$.

\textbf{Sizes of the scalars.} In the variables of the ring $v_r=i\Phi/x$, $v_z=-\Phi'/(l'x)$, $|v_\theta|=l'x|\Omega|$ and $W=l'x\,\om_\theta$. So for $l'\le1$ a seed of size $\delta_R$ has $\n W+\n{W'}\le C\,l'\delta_R$ and $\n\Omega+\n{\Omega'}+\n{\Omega''}\le C\,l'^{-1}\delta_R$. The two scalars solve separate equations, and \prt{Kp}, Section 6 applies to each. In the norm of \CMWZ{} the cost of a residual is $\n W+l'\n{\kp^2\Omega}$ with $\kp=l'x$. So \eqref{XQ:cost} holds here with an additional factor $l'$.

\textbf{On the ring} we get with $\tau=l't'$
\[
 |v_r|\le Cl'\delta_R(1+\tau)^{-1},\qquad|v_z|\le C\delta_R(1+\tau)^{-1},\qquad|v_\theta|\le C\delta_R,\qquad|\pa_xv_z|\le C\delta_R,
\]
and every further derivative costs $1+\tau$. This is not more than the bounds for a local packet with $|n|=1$ on the same ring. That packet has the potential part $(1+\tau)^{-1}$ in $v_r$, $v_\theta$, and the toroidal part $a=\max(1,\min(t',1/l'))$ in $v_z$, $l'a$ in $v_\theta$, and a derivative of $a$ costs $1+\tau$. So counts for local packets with $|n|=1$ that use only such sizes contain the case $n=0$.

\textbf{Inside}, $r\le\frac R4$, we have $v_\theta=0$ and $\Phi=A(\tau)H$, $H=O(x^2)$, $A=O(l')$. So $v_z$ is constant in leading order and satisfies \eqref{XQ:axis}. In the units of a ring $\ro<R$, with $g=R/\ro$ and $T'=\ro t$, $L'=l\ro$, it is $F=g/(1+L'T'g^2)$. For $T'\ge1$ this is not more than the streak $g\min(T',1/(L'g^2))$ of a mode $|n|=1$ in the same place. For $T'\le1$ the streak is smaller than $F$, and there we use that $F$ does not depend on $r$. Then $F\pa_zB=\pa_z(FB)$, the curl commutes with $F$ up to terms with the factor $L'$, and the cost is at most
\[
 C\nu_\ro'^{-1/2}\,\n F_{L^2_{t'}}\,\sup_tN'(B)\le C\nu_\ro'^{-1/2}L'^{-1/2}\sup_tN'(B),\qquad\nu'_\ro=\nu\ro^{-3}.
\]
For $B=D$ with $N(D)=1$ this is $\lam'^{-3/2}\ro^{-1/2}$ if $l\ge1$, and $\lam'^{-2}\ro^{-1}$ is allowed. For the second-order field the sizes at $T'\le1$ give at most the allowed number, too.

\textbf{Outside}, $r\ge4R$, we have $W=\Omega=0$ and $\Phi=A_1(\tau)H_1(r)$, where $H_1=lrK_1(lr)$ is the decaying solution of $TH_1=0$, and $A_1=\int\e^{-i\tau U}W(0)\,g_1\,dr$ has the bounds of $A$. In the original variables
\begin{equation}\label{XQ:out0}
 |v_r|\le CR\,\delta_R\;lR\;\frac R\ro\,\min\bigl(1,(lR^2t)^{-1}\bigr)\e^{-cl\ro},\qquad|v_z|\le Cl\ro\log\bigl(2+\tfrac1{l\ro}\bigr)|v_r|,\qquad v_\theta=0 .
\end{equation}
In the units of the ring $\ro$, with $g=R/\ro<1$, this is $L'g^3$ before and $g/T'$ after the time of mixing. Compare it with the potential of a local packet with $|n|=1$, which is $\min(1,(L'T')^{-1})$. Pointwise it is smaller by the factor $L'g$. In $L^2(T',2T')$ it is $L'^{-1/2}T'^{-1}$, smaller by the factor $L'$. By Plancherel's theorem in the variable $r^2$ the rings $R$ are orthogonal in this norm, so the sum over $R$ gives no logarithm, and the sum over $\ro\le C/l$ converges because of $L'=l\ro$. The frequencies of $\Phi$ are near $lU(R)$, away from $lU(\ro)$, and so $K$ and its derivatives satisfy the local bounds with the factor $g$. So on rings $\ro\ge4R$ the field is not more than a local packet with $|n|=1$ and the constant $C(l\ro+R/\ro)\delta_R$, and no separate rows are needed.

\psec{XQ}{7}{Products of packets that belong to different rings}

Let $r\simeq\ro$ be the ring on which a product is evaluated, and let $R_1,R_2$ be the rings of the two seeds. By Theorem 1 each factor is on $\ro$ the sum of a local field with the constant $\mathsf d_i=\min\bigl((R_i/\ro)^{9/10},\ro/R_i\bigr)\delta_{R_i}$ and, if $|n|=1$ and $\ro<R_i/4$, the field $F_i$ of the potential $A_iH_0$.

\emph{Local $\times$ local.} These are products of two packets on the same ring with the factor $\mathsf d_1\mathsf d_2$, and $\sum_\ro(\sum_R\mathsf d)^2\le C\sum\delta_R^2$. They are contained in the counts for one ring.

\emph{Two potentials.} $F=(v_r,v_\theta,v_z)$ comes from $\Phi=AH_0$ with $TH_0=0$, $W=0$, and without $\Omega_A$. So $F$ has no vorticity, $F=\nabla\phi$ with $\Delta\phi=0$, and
\[
 F_1\cdot\nabla F_2+F_2\cdot\nabla F_1=\nabla(F_1\cdot F_2)
\]
exactly, for all frequencies. It is a pressure. What remains is $F\times$ (local field), $F_1\times$ (streak $\Omega_A$ of $F_2$), and the streak with a local field. In the units of the ring $\ro$ $F$ is $g$ for $l'T'g^2\le1$ and at most $(l'T'g)^{-1}$ after that, so $F\le(l'T')^{-1/2}$ and $\n F_{L^2_{t'}}\le Cl'^{-1/2}$.

\textbf{(a) The second-order field.} We repeat the count of \mref{Section}{sec:co3} for these sources and compare the sizes of $U_a$ and of the parts $V_c,V_\nu,V_m,V_y$ of $V$ with the tables there, which are the input of all product counts there. If the force is measured in $L^2_t$, the product of the potentials of $F$ and $P_\ro$ exceeds the tables, by at most $\lam'^{-3}$ at $\ro=\nu^{1/4}$. But
\begin{equation}\label{XQ:FP}
 F\cdot\nabla P+P\cdot\nabla F=-F\times\om_P+\nabla(F\cdot P),\qquad\curl(F\times\om_P)=\om_P\cdot\nabla F-F\cdot\nabla\om_P ,
\end{equation}
and $\om_P$ has a gradient in $L^2$, since the seed is in $H^2$. So the response to the block $(T',2T')$ can also be estimated by the $L^1_t$ cost
\[
 N'\le Cp\int|F|\,\n{\nabla\om_P}\,dt'\le Cp\,(T'/l'_F)^{1/2}\bigl(1+l'_PT'/p\bigr),
\]
for the potential part of $P$ at all times, and for all of $P$ if $T'\le1$. (The Hessian part of $N'$ needs a radial derivative of the toroidal component of the source. It contains $W_P'$ and $\Omega_P''$, and both are bounded by $d$ for the seed.) Then it is put into $V_y$, and $U_a=0$ for this source. For $T'\le1$ this is the bound $(T'/\ro)^{1/2}$ of the table of $V_y$. The program uses the smaller one of the two estimates at each point. With this, all rows are $\le0$, for $F\times P$, $P\times F$ and $F_1\times\Omega_A(F_2)$, for $p'\le1$ and $p'\ge1$. So these tables hold also for the second-order field that is made by outer packets, and its products with $P$, $D$, $U_a$, $V$ need no new count.

The products $F\times B$ with $B=D,U_a,V$ were counted with the bounds of Theorem 1. The largest value at $\sg=0$ is $0$ for all $B$ on the ring $\ro$. At $\sg=1$ it is $\frac1{12}$. For $V$ from a third ring the value at $\sg=0$ is $0$ for $V_c$, $V_m$, negative for $V_\nu$, and $\frac14$ for $V_y$, in the rows of the corrector of $f_0$. The corrector is not necessary: $f_0$ itself may be used as a force, and the count may take the smaller one of the two costs at each point. Then the largest value for $V_y$ is $0$ for $\ro\ge\nu^{1/4}$ and for $\lam\le\ro\le\nu^{1/4}$, $-\frac54$ for $\ro\le\lam$, and $-\frac16$ if the third ring lies below $\nu^{1/4}$. So this case is closed, too.

\textbf{(b) The field $w$.} The force $F\cdot\nabla w+w\cdot\nabla F$ costs at most $\nu'^{-1/2}\n F_{L^2(0,T')}\,e\le(T'/l')^{1/2}$ if no derivative $l'T'$ occurs, and $T'$ if it occurs, because $l'T'F\le1$. The first number is below all rows of the table of $V_y$. The second one is the cost of $P_\ro\times w$ in Section 5. For $A_w\times P_\ro$ use the bound of $A_w$ after \eqref{XQ:wrings}, and the equation of $\Omega_w$ where the phase is needed.

\textbf{(c) The mean flow.} In \mreq{cd:S} the mean force of two seeds on the ring $\ro$ has to cost at most $\mu_0\ro^{-1/6}\langle j\rangle^{-\ka}b_j$, $\mu_0=\varepsilon_0^2\lam^{-1}$ for seeds of size $\varepsilon_0$. By the remarks above only $F\times P_\ro$ with the same $l$ is new. Put $K_F=\int_0^t\e^{ilsU}F\,ds$. Since $F$ has the frequencies of the larger ring, $K_F$ is part of what Theorem 1 (c) bounds: in the units of the ring $\ro$ we have $|K_F|+|DK_F|\le C(l'g)^{-1}$, $|D^{j+1}K_F|\le C(1+\tau_\ro)^j(l'g)^{-1}$, $\tau_\ro=l\ro^2t$. In the physical variables let $P_\ro$ have the mode $p$, so that $|P_h|\le C\varepsilon_0\ro p^{-2}$, $|F|\le C\varepsilon_0R$. The force is $\Div(F\otimes\bar P+\bar P\otimes F)$. Let $S$ be the time integral of the tensor and $c=\Div S$ the corrector of the mean. Then
\[
 \n{\nabla c}_{L^2(\ro,2\ro;dr)}\le C\varepsilon_0^2\,R\cdot\frac1{lR^2}\cdot\ro p^{-2}\cdot\Bigl(\frac p\ro\Bigr)^2\Bigl(1+\frac{\tau_\ro}p\Bigr)\ro^{1/2}
 =C\varepsilon_0^2\,\frac{1+\tau_\ro/p}{lR\,\ro^{1/2}} .
\]
Divide by $\varepsilon_0^2\lam^{-1}\ro^{-1/6}$. With $\tau_\ro\le(l\ro^4/\nu)^{1/3}$ the ratio is at most
\[
 \frac{\lam}{R\,\ro^{1/3}}+\frac1p\,\frac{\ro}{R}\ \le\ \frac\lam{\ro^{4/3}}\frac\ro R+\frac1p\,\frac\ro R ,\qquad\frac\lam{\ro^{4/3}}\le1\ \text{ for }\ro\ge\nu^{1/4}.
\]
The norms $\nu^{1/2}\n{D^2c}_{L^2_tL^2}$ and the viscous error $\nu^{-1/2}\n{\nu D^2c}$ contain one more derivative, $(p+\tau_\ro)/\ro$, and the factor $(\nu t)^{1/2}$ with $t$ up to the life time, and $(\nu t)^{1/2}(p+\tau_\ro)/\ro\le C$. For the weight $\langle j\rangle^{-\ka}$, $\ka\le\frac12$, $|j|\le Cp$: the second term has the factor $p^{-1}$. For the first one, that is for $\tau_\ro\le p$, compare with the cost of the force without a corrector, $\nu^{-1/2}\n{F\cdot\nabla P}_{L^2_tL^2}\le C\varepsilon_0^2\nu^{-1/2}\ro^{1/2}l^{-1/2}p^{-1}$. The smaller one of two numbers is at most their geometric mean, and the ratio is at most $\nu^{1/12}R^{-1/2}\ro^{1/6}p^{-1/2}\le(\ro/R)^{1/2}p^{-1/2}$ for $\ro\ge\nu^{1/4}$. So \mreq{cd:S} holds for these products, with a factor that decreases geometrically in $\ro/R$. In the mode $j$ the sum over $l$ is $\sum_l\delta_F(l)\,\delta_P(j\pm1,l)$, an $\ell^2_j$ sequence by the Cauchy--Schwarz inequality. The part at the times $2^kT_\ro$ has the factor $E$ of $P_\ro$.

\emph{The axial mean}, \mreq{cd:zeta}. $F_z$ is smaller than $F_h$ by $l\ro$. $S_z=\int F_h\bar P_z$ with $|P_z|\le C\varepsilon_0\min(\ro^2t,1/l)$ (for larger $p$ it is smaller by powers of $p$). For $\tau_\ro\le1$ $|S_z|\le\int|F|\,\varepsilon_0\ro^2t\,dt\le C\varepsilon_0^2\ro(lR)^{-2}$, where $\int_0^{\tau}|A|\tau'd\tau'\le C\tau^{1/2}$ by \eqref{XQ:A}, and for $\tau_\ro\ge1$ $|S_z|\le|K_F|\varepsilon_0/l\le C\varepsilon_0^2(l^2R)^{-1}$. In $L^2(r\,dr)$ $\n{D^2S_z}\le C\varepsilon_0^2(1+\tau_\ro)(l^2R\ro)^{-1}$. Divided by $\varepsilon_0^2\lam^{-1}\ro^{-2/3}$ this is at most $\lam\ro^{-4/3}\,\ro/R+\ro/R$. The streak of $F$ in $P_h\cdot\nabla F_z$ is at most $C\varepsilon_0\ro(lR)^{-1}$, and it has the phase of the ring $\ro$. So this term is at most $\ro/R$ times the leading stress of two seeds on the ring $\ro$ for $\tau_\ro\ge1$, and the time $\tau_\ro\le1$ contributes less. The product of $F_{1,h}$ with the streak of $F_2$ is a force which is constant in $r<R$ up to $(lr)^2$, at most $C\varepsilon_0^2(1+\tau)^{-1}/l$, and its cost is $C\varepsilon_0^2(lR)^{-2}$, that is, at most $\lam\ro^{2/3}R^{-2}$ times the target.

\emph{The field $w$ in the mean} has the sizes of one ring with the factors \eqref{XQ:wrings}, and $A_w$ is treated by the equation of $\Omega_w$.

\psec{XQ}{8}{A remark on the outer seed}

In \prt{Kp} the seed vanishes for $r<r_0$. The outer seed in Section 1 has only $W=\Omega=0$ for $r<\frac1{32}$, and its potential is a multiple of the regular solution $H$ there. The proofs in \prt{Kp} use $W(0)=0$ near the axis, except that $P(0)=\hh$ for $p\ge C_0$ uses $\Phi(0)=0$. There $T(\chi\Phi_h)$ differs from $W$ at $t=0$ by $[T,\chi]\Phi_h(0)=O(\e^{-cp})$, which is a smooth datum for $W^c$.

\end{document}